\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Friedrich Schottky}
\newcommand{\DestPrefix}{Schottky-1880-}
\newcommand{\PdfTitle}{Friedrich Schottky, Abriss einer Theorie der Abel'schen Functionen von drei Variabeln, 1880. Original text with an AI translation into English}
\newcommand{\PdfSubject}{A theory of the Abelian functions of three variables built on the theta functions, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newunicodechar{…}{\ldots}
\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{×}{\ensuremath{\times}}
\let\epsilon\varepsilon \let\phi\varphi \let\kappa\varkappa \let\rho\varrho
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\newcommand{\so}[1]{#1}
\DeclareMathOperator{\ldot}{.}
\newcommand{\dcdot}{\mathinner{\cdot\cdot}\penalty700 }
\newcommand{\dldot}{\ldot\ldot\,}
\newcommand{\Int}[2]{\int\limits_{\makebox[1pt][l]{$\scriptstyle #1$}}^{\makebox[1pt][l]{$\scriptstyle #2$}}}
\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\makeatletter\newcommand{\FArow}[1]{\ifmeasuring@\else\FA{#1}\fi}\makeatother
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\newcommand{\SumS}[1]{\mathop{S}\limits_{#1}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\AtBeginDocument{\let\RowOfSection\SRow \renewcommand{\SRow}[4]{\ifnum\pdfstrcmp{#1}{2-7}=0 \newpage\fi\RowOfSection{#1}{#2}{#3}{#4}}}
\newcommand{\TitleOfPrint}[8]{\par\vskip 26pt{\centering\color{Ink}{\large #1\par}\vskip 9pt{\small #2\par}\vskip 9pt{\LARGE #3\par}\vskip 10pt{\large #4\par}\vskip 13pt{\small #5\par}\vskip 10pt{\large #6\par}\vskip 3pt{\footnotesize #7\par}\vskip 17pt{\small #8\par}}\vskip 24pt}
\newcommand{\ErrLine}[2]{\par\vskip 3pt\noindent\hangindent=4.2em\hangafter=1\makebox[4.2em][l]{\Go{\Here-p-#1}{\Abbr{S.}{P.}~#1}}#2\par}
\UnitName{de}{1}{Einleitung}
\UnitName{de}{2}{Erster Theil}
\UnitName{de}{3}{Zweiter Theil}
\UnitName{de}{4}{Nachtrag}
\UnitName{de}{5}{Berichtigungen}
\UnitName{en}{1}{Introduction}
\UnitName{en}{2}{First part}
\UnitName{en}{3}{Second part}
\UnitName{en}{4}{Supplement}
\UnitName{en}{5}{Errata}

\begin{document}
\Drop{cover}{0}{Friedrich Schottky}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1880}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Friedrich Schottky}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Abriss einer Theorie der Abel'schen Functionen von drei Variabeln\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Outline of a Theory of Abelian Functions of Three Variables\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large A theory of the Abelian functions of three variables that starts from the theta functions and does not presuppose the theory of algebraic integrals. Relations between theta functions lead to a plane curve of the sixth order with seven double points and to the plane quartic with its 28 double tangents. The arguments then appear as sums of integrals of the first kind on this curve. A supplement treats the hyperelliptic case.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig 1880}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-5}{The author's list of errata}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same part in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{I, 1}{[Titel und Einleitung]}{[Title and introduction]}
\URow{2}{I}{1--35}{Erster Theil \ [Die Theta-Functionen und ihre Constanten]}{First part \ [The theta functions and their constants]}
\SRow{1-1}{§~1}{[Die Theta-Function und ihre charakteristische Gleichung]}{[The theta function and its characteristic equation]}
\SRow{1-2}{§~2}{[Theta-Functionen $r$ter Ordnung]}{[Theta functions of the $r$th order]}
\SRow{1-3}{§~3}{[Grade und ungrade Theta-Functionen $r$ter Ordnung]}{[Even and odd theta functions of the $r$th order]}
\SRow{1-4}{§~4}{[Die Indices und die Systeme primitiver Indices]}{[The indices and the systems of primitive indices]}
\SRow{1-5}{§~5}{[Das Additionstheorem]}{[The addition theorem]}
\SRow{1-6}{§~6}{[Die Nullwerthe der graden und die Anfangsglieder der ungraden Functionen]}{[The zero values of the even functions and the initial terms of the odd ones]}
\SRow{1-7}{§~7}{[Weitere Relationen unter den Moduln]}{[Further relations among the moduli]}
\SRow{1-8}{§~8}{[Darstellung der Moduln durch unabhängige Grössen]}{[The moduli in terms of independent quantities]}
\SRow{1-9}{§~9}{[Die Anfangsglieder der Functionen $\Theta_{\kappa\lambda}$]}{[The initial terms of the functions $\Theta_{\kappa\lambda}$]}
\URow{3}{II}{35--146}{Zweiter Theil \ [Die algebraische Darstellung der Functionen]}{Second part \ [The algebraic representation of the functions]}
\SRow{2-1}{§~1}{[Die Functionen $\sigma$; Producte ungrader Theta-Functionen]}{[The functions $\sigma$; products of odd theta functions]}
\SRow{2-2}{§~2}{[Drei Relationen zwischen den ungraden $\sigma$-Functionen]}{[Three relations among the odd $\sigma$-functions]}
\SRow{2-3}{§~3}{[Darstellung der Producte $\sigma_\kappa\sigma_\lambda\sigma_{\kappa\lambda}$ durch sechs Grössen $L$]}{[The products $\sigma_\kappa\sigma_\lambda\sigma_{\kappa\lambda}$ in terms of six quantities $L$]}
\SRow{2-4}{§~4}{[Die Grössen $\phi$, $\chi$, $\psi$]}{[The quantities $\phi$, $\chi$, $\psi$]}
\SRow{2-5}{§~5}{[Beschränkung der Argumente; die Functionen $F$, $G$, $H$]}{[Restriction of the arguments; the functions $F$, $G$, $H$]}
\SRow{2-6}{§~6}{[Die Gleichung $L = 0$]}{[The equation $L = 0$]}
\SRow{2-7}{§~7}{[Die Curve sechster Ordnung mit sieben Doppelpunkten]}{[The curve of the sixth order with seven double points]}
\SRow{2-8}{§~8}{[Lineare Relationen zwischen den 28 Functionen $H_m$]}{[Linear relations among the 28 functions $H_m$]}
\SRow{2-9}{§~9}{[Die Gleichung vierter Ordnung $M = 0$ und die 28 Doppeltangenten]}{[The equation of the fourth order $M = 0$ and the 28 double tangents]}
\SRow{2-10}{§~10}{[Eine Relation zwischen den Differentialen der Grössen $H$]}{[A relation between the differentials of the quantities $H$]}
\SRow{2-11}{§~11}{[Relationen zwischen graden und ungraden $\sigma$-Functionen]}{[Relations between even and odd $\sigma$-functions]}
\SRow{2-12}{§~12}{[Die Grössen $\omega_{\kappa\lambda\mu}$ und die linearen Functionen $M_{\beta,\alpha\kappa}$]}{[The quantities $\omega_{\kappa\lambda\mu}$ and the linear functions $M_{\beta,\alpha\kappa}$]}
\SRow{2-13}{§~13}{[Bestimmung der Grössen $P_{\alpha\kappa}$; die Functionen $\Omega_\kappa$ und $J$]}{[Determination of the quantities $P_{\alpha\kappa}$; the functions $\Omega_\kappa$ and $J$]}
\SRow{2-14}{§~14}{[Der Quotient zweier grader $\sigma$-Functionen]}{[The quotient of two even $\sigma$-functions]}
\SRow{2-15}{§~15}{[Der Quotient einer ungraden und einer graden $\sigma$-Function]}{[The quotient of an odd and an even $\sigma$-function]}
\SRow{2-16}{§~16}{[Bestimmung der Constanten $k^2$]}{[Determination of the constant $k^2$]}
\SRow{2-17}{§~17}{[Darstellung der Argumente durch Integrale erster Gattung]}{[The arguments as integrals of the first kind]}
\SRow{2-18}{§~18}{[Die Nullpunkte der $\sigma$-Functionen]}{[The zeros of the $\sigma$-functions]}
\SRow{2-19}{§~19}{[Zusammenfassung; die Factoren $\eta$]}{[Summary; the factors $\eta$]}
\SRow{2-20}{§~20}{[Producte von $\sigma$-Quotienten als algebraische Functionen]}{[Products of $\sigma$-quotients as algebraic functions]}
\SRow{2-21}{§~21}{[Die Abel'schen Functionen]}{[The Abelian functions]}
\SRow{2-22}{§~22}{[Darstellung der allgemeinen $\sigma$-Functionen durch Wurzelfunctionen]}{[The general $\sigma$-functions in terms of root functions]}
\SRow{2-23}{§~23}{[Umkehrung des Satzes von §~20; das Abel'sche Theorem]}{[Converse of the theorem of §~20; Abel's theorem]}
\SRow{2-24}{§~24}{[Darstellung der $\sigma$-Functionen durch Determinanten in $x$, $y$, $z$]}{[The $\sigma$-functions as determinants in $x$, $y$, $z$]}
\URow{4}{}{147--162}{Nachtrag. Ueber die hyperelliptischen Functionen dreier Variabeln}{Supplement. On the hyperelliptic functions of three variables}
\URow{5}{}{162}{Berichtigungen}{Errata}
\par\vskip 6pt\noindent{\small The print has no table of contents. Titles in square brackets are ours; in the book these parts and sections have a number only. The numbering of the sections starts again in the second part.\par}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Titel und Einleitung}
\TitleOfPrint{\Pg{I}Abriss einer Theorie}{der}{Abelschen Functionen}{von drei Variabeln}{von}{Dr.\ Friedrich Schottky,}{Privatdocent an der Universität zu Breslau.}{Leipzig,\par Druck und Verlag von B.\ G.\ Teubner.\par 1880.}

\HEAD{\Pg{1}Abriss einer Theorie der \so{Abel}'schen Functionen dreier Variabeln.}
In der vorliegenden Arbeit ist der Versuch gemacht, aus den Sätzen, welche über die allgemeinen \Example{61}Theta-Functionen beliebig vieler Variabeln gelten, und unabhängig von der Theorie der algebraischen Integrale, zu einer Theorie der \Example{1}Abel'schen Functionen dreier Variabeln zu gelangen. Die Lösung dieser Aufgabe ist von Herrn \so{Weber} in der Abhandlung: "`Theorie der Abel'schen Functionen vom Geschlecht~3, Berlin 1876"' begonnen worden, und ich würde ausgehen können von dem auf S.~37 der angeführten Schrift aufgestellten \Example{3}Additionstheorem. \Example{36}Indessen sei es gestattet, die Grundeigenschaften der Theta-Functionen, auf denen dasselbe beruht, hier noch einmal darzustellen, und zwar mit Anwendung der Methoden und Bezeichnungen von Herrn \so{Weierstrass}, der mich zu dieser Arbeit angeregt hat. Der Inhalt der drei ersten Paragraphen rührt von Herrn \so{Weierstrass} her.

\setcounter{footnote}{0}\PaperStart{2}{Erster Theil}
\PartTitle{Erster Theil.}{}
\Sect{1-1}{§~1.}{}{§ 1 [Die Theta-Function und ihre charakteristische Gleichung]}

Die allgemeinste Theta-Function von $\rho$ \Example{8}Veränderlichen $(u_1,\, u_2\cdots u_{\rho})$ ist definirt durch eine Reihe von der Form:
\[
\sum_{(n_1,\, n_2\dcdot n_{\rho})}
[e^{\overline{G}(u_1\dcdot u_\rho;\, n_1\dcdot n_{\rho})}],
\]
wo $\overline{G}(u_1\cdots u_{\rho};\, n_1\cdots n_\rho)$ eine \Example{25}ganze Function zweiten Grades der $2\rho$ Grössen $(u_1\cdots u_{\rho}$, $n_1\cdots n_{\rho})$ bedeutet, und für $(n_1\cdots n_{\rho})$ alle Systeme ganzer Zahlen zu setzen sind. Diese Function $\overline{G}$ lässt sich auf die Form bringen\footnote{Diese Umformung ist nur dann unmöglich, wenn die Determinante der ${\rho}^2$ Grössen $\frac{\partial^2\overline{G}} {\partial u_{\alpha} \partial n_{\beta}} (\alpha,\beta = 1,\, 2\cdots\rho)$ verschwindet; welchen Fall wir ausschliessen.}:
\begin{align*}
& \overline{G}(u_1\cdots u_\rho;\, n_1 \cdots n_\rho)\\
= G(u_1\cdots u_\rho;\, n_1 + & \nu_1 \cdots n_\rho + \nu_\rho)
+ 2\pi i \sum^{\rho}_{\alpha=1}[\mu_{\alpha}(n_{\alpha} + \nu_{\alpha})] + C,
\end{align*}
\Pg{2} wo $G(u_1\cdots u_\rho,\, n_1+\nu_1\cdots n_\rho+\nu_\rho)$ eine \Example{31}homogene Function zweiten Grades von $u_1\cdots u_\rho$, $n_1+\nu_1 \cdots n_\rho+\nu_\rho$ ist, und $\mu_1\cdots \mu_\rho$, $\nu_1\cdots \nu_\rho$, $C$, $2\rho+1$ Constanten bedeuten. Die $\dfrac{2\rho(2\rho+1)}{2}$ Coefficienten der homogenen Function $G$ betrachten wir als unveränderliche Grössen, $\mu_1\cdots \mu_\rho$, $\nu_1\cdots \nu_\rho$ dagegen als \Example{49}veränderliche Parameter, und bezeichnen die Summe
\FA{2-1}\[
\tag{1}
 \sum[e^{G(u_1\cdots;\, n_1+\nu_1\cdots)
  + 2\pi i\sum\mu_\alpha (n_\alpha + \nu_\alpha)}]
 \text{ durch }
 \Theta (u_1\cdots u_\rho;\, \mu_1,\nu_1\cdots \mu_\rho,\nu_\rho),
\]
oder, abgekürzt, durch
\[
\Theta (u_1\cdots u_\rho;\, \mu,\,\nu).
\]

Dies ist dann, bis auf einen constanten Factor, welcher noch hinzutreten kann, die allgemeinste $\Theta$-Function. Die \Example{47}nothwendige und hinreichende Bedingung für die Convergenz der Reihe ist, dass der reelle Theil von $G(0\cdots 0,\, \nu_1\cdots \nu_\rho)$ für alle reellen Werthe von $\nu_1\cdots \nu_\rho$ einen negativen Werth habe.

Zwei verschiedene Theta-Functionen lassen sich nun auf folgende Weise zu einander in Beziehung setzen. Es seien
\[
w_1',\, w_2'\cdots w_\rho';\, \nu_1',\, \nu_2'\cdots \nu_\rho'
\]
$2\rho$ neue unabhängige Grössen; alsdann lässt sich, wenn wir die linearen Ausdrücke
\[
  \begin{aligned}
  &\frac{\partial}{\partial w_\alpha'}
   G(w_1'\cdots \nu_1'\cdots ) \text{ mit }
   G(w_1'\cdots \nu_1'\cdots )_\alpha, \\
  &\frac{\partial}{\partial \nu_\alpha'}
   G(w_1'\cdots \nu_1'\cdots ) \text{ mit }
   G(w_1'\cdots \nu_1'\cdots )_{\rho+\alpha},
  \end{aligned}
  \quad (\alpha=1,\, 2\cdots \rho)
\]
bezeichnen, $G(u_1+w_1'\cdots n_1+\nu_1+\nu_1'\cdots )$ in dieser Weise entwickeln:
\begin{multline*}
  G(u_1+w_1'\cdots n_1+\nu_1+\nu_1'\cdots ) = G(w_1'\cdots \nu_1'\cdots )   \\
  + \sum_{\alpha=1}^\rho \left[ u_\alpha G(w_1'\dcdot \nu_1'\dcdot )_\alpha \right.
  + \left. (n_\alpha + \nu_\alpha) G(w_1'\dcdot \nu_1'\dcdot )_{\rho + \alpha} \right]
  + G(u_1\dcdot n_1+\nu_1\dcdot);
\end{multline*}
oder, da
\[
  G(w_1'\dcdot \nu_1'\dcdot )
  = \tfrac{1}{2}
    \sum_{\alpha=1}^\rho
     [ w'_\alpha G(w_1'\dcdot \nu_1'\dcdot )_\alpha
     + \nu_\alpha' G(w_1'\dcdot \nu_1'\dcdot )_{\rho + \alpha} ]
\]
ist:
\begin{multline*}
  G(u_1 + w_1'\dcdot n_1 + \nu_1 + \nu_1'\dcdot ) \\
 = \sum_{\alpha=1}^\rho
     \left[ \left( u_\alpha + \tfrac{1}{2}w_\alpha' \right)
            G(w_1'\dcdot \nu_1'\dcdot )_\alpha
          + (n_\alpha + \nu_\alpha + \tfrac{1}{2}\nu_\alpha')
            G(w_1'\dcdot \nu_1'\dcdot )_{\rho+\alpha}
     \right]   \\
   + G(u_1\dcdot n_1 + \nu_1\dcdot ).
\end{multline*}
Daraus folgt, wenn wir $\nu_\alpha'$ mit $-\nu_\alpha'$ \Example{67}vertauschen, und dann $n_\alpha + \nu_\alpha'$ für $n_\alpha$ setzen: \Pg{3}
\begin{align*}
  &G(u_1 + w_1' \dcdot n_1 + \nu_1 \dcdot)
 = G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)   \\
 + \sum_{\alpha=1}^{\rho} [
   &(u_{\alpha} + \tfrac{1}{2}w_{\alpha}')
  G(w_1' \dcdot - \nu_1' \dcdot)_{\alpha}
 + (n_{\alpha} + \nu_{\alpha} + \tfrac{1}{2}\nu_{\alpha}')
  G(w_1' \dcdot - \nu_1' \dcdot)_{\rho+\alpha} ].
\end{align*}

Wir setzen nun
\FA{3-2}\[
\tag{2}
 G(w_1' \dcdot - \nu_1' \dcdot)_{\rho+\alpha}
     = 2\pi i \mu_{\alpha}', \quad
 G(w_1' \dcdot - \nu_1' \dcdot)_{\alpha}
     = 2\overline{\eta}_{\alpha}',
\]
und $2\overline{\omega}_{\alpha}'$ für $w_{\alpha}'$. Alsdann ergiebt sich:
\begin{align*}
  G(u_1 + 2\overline{\omega}_1' \dcdot n_1 + \nu_1 \dcdot)
 &= G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)   \\
 &+ 2 \pi i \sum_{\alpha=1}^{\rho}
    \left[ \mu_{\alpha}'(n_{\alpha}+ \nu_{\alpha}
                                        + \nu_{\alpha}')\right]\\
 &+ \sum_{\alpha=1}^{\rho} \left[
    2\overline{\eta}_{\alpha}'
            ( u_{\alpha} + \overline{\omega}_{\alpha}' )
          - \pi i \mu_{\alpha}' \nu_{\alpha}' \right].
\end{align*}
Daher:
\begin{align*}
  G(u_1 + 2\overline{\omega}_1' \dcdot n_1 + \nu_1 \dcdot)
      &+ 2 \pi i \sum_{\alpha=1}^{\rho}
           \left[ \mu_{\alpha}(n_{\alpha}+ \nu_{\alpha}) \right]   \\
 = G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)
  &+ 2 \pi i \sum_{\alpha=1}^{\rho}
     \left[ (\mu_{\alpha} + \mu_{\alpha}')
            (n_{\alpha}+ \nu_{\alpha}+ \nu_{\alpha}' )\right] \\
  - 2 \pi i \sum_{\alpha=1}^{\rho} \mu_{\alpha} \nu_{\alpha}'
  &+ \sum_{\alpha=1}^{\rho} \left[
 2\overline{\eta}_{\alpha}' (u_{\alpha} + \overline{\omega}_{\alpha}')
              - \pi i \mu_{\alpha}' \nu_{\alpha}' \right].
\end{align*}
Aus dieser Umformung des Exponenten in dem Reihen-Ausdruck der Function $\Theta (u_1 + 2\overline{\omega}_1' \dcdot; \mu, \nu)$ folgt:
\FA{3-3}\begin{gather*}
\tag{3}
  e^{- \sum\limits_{\alpha=1}^{\rho} \left[ 2\overline{\eta}_{\alpha}' (u_{\alpha} + \overline{\omega}_{\alpha}') - \pi i \mu_{\alpha}' \;\; {}_{\alpha} \right.\Sic{1}}
 \, \Theta (u_1 + 2 \overline{\omega}_1' \dcdot; \mu, \nu)   \\
   = e^{-2 \pi i \sum \mu_{\alpha} \nu_{\alpha}'}
 \, \Theta (u_1 \dcdot;\, \mu + {\mu}',\, \nu + \nu').
\end{gather*}
Wir fassen jetzt $\mu_1' \dcdot \mu_{\rho}'$, $\nu_1' \dcdot \nu_{\rho}'$ als unabhängige Grössen auf. Dann ergiebt sich aus dem Gleichungssystem \FR{3-2}{(2)}, dass die Grössen $ 2\overline{\omega}_{\alpha}'$, $2\overline{\eta}_{\alpha}'$ lineare homogene Functionen derselben sind:
\FA{3-4}\[
\tag{4}
\begin{aligned}
 2\overline{\omega}'_\alpha = \sum_{\beta=1}^{\rho}
  [ 2\mu_{\beta}' \omega_{\alpha \beta}
       &+ 2\nu_{\beta}' \omega_{\alpha \beta}' ], \quad
 2\overline{\eta}'_\alpha = \sum_{\beta=1}^{\rho}
  \left[ 2\mu_{\beta}' \eta_{\alpha \beta}
       + 2\nu_{\beta}' \eta_{\alpha \beta}' \right]   \\
  &(\alpha = 1,\, 2 \dcdot \rho).
\end{aligned}
\]
Den Ausdruck
\[
 \sum_{\alpha=1}^{\rho} \left[
    2\overline{\eta}_{\alpha}'
            ( u_{\alpha} + \overline{\omega}_{\alpha}' )
          - \pi i \mu_{\alpha}' \nu_{\alpha}' \right],
\]
welcher eine lineare Function der $\rho$ Variabeln $u$, dagegen eine quadratische Function der $2\rho$ Grössen $\mu',\, \nu'$ ist, bezeichnen wir durch $\eta(u_1 \cdots u_{\rho};\, \mu',\, \nu')$; wir erhalten dann: \Pg{4}
\FA{4-3p}\[
\tag{3$'$}
 e^{-\eta(u_1\dcdot;\, \mu',\, \nu')}
 \, \Theta (u_1+2{\overline{\omega}'_1}\dcdot;\, \mu,\, \nu)
= e^{-2\pi i\sum\mu_\alpha \nu'_\alpha}
  \, \Theta (u_1\dcdot;\, \mu + \mu',\,\nu + \nu').
\]

Die $4\rho^2$ Grössen $2\omega_{\alpha\beta}$, $2\omega'_{\alpha\beta}$, $2\eta_{\alpha\beta}$, $2\eta'_{\alpha\beta}$, welche hier als Coefficienten eines Systems linearer Functionen definirt sind, sind ganzzahlige rationale Functionen der $\dfrac{2\rho(2\rho+1)}{2}$ Coefficienten von $G$. Es müssen daher zwischen ihnen $\dfrac{2\rho(2\rho-1)}{2}$ Relationen bestehen. Diese erhalten wir auf folgende Weise.

Es seien $\mu_1\dcdot \mu_\rho$, $\nu_1\cdots \nu_\rho$ und $\mu_1'\dcdot \mu_\rho'$, $\nu_1'\cdots \nu_\rho'$ zwei Systeme von je $2\rho$ unabhängigen Grössen, und
\begin{align*}
2\overline{\omega}_\alpha
&= \sum_{\beta=1}^\rho [ 2\mu_\beta \omega_{\alpha\beta}
  + 2\nu_\beta \omega_{\alpha\beta}'],
& 2\overline{\eta}_\alpha &= \sum_{\beta=1}^\rho [ 2\mu_\beta \eta_{\alpha\beta}
  + 2\nu_\beta \eta_{\alpha\beta}'], \\
2\overline{\omega}_\alpha' &= \sum_{\beta=1}^\rho [ 2\mu_\beta'\omega_{\alpha\beta}
  + 2\nu_\beta'\omega_{\alpha\beta}'],
& 2\overline{\eta}_\alpha' &= \sum_{\beta=1}^\rho [ 2\mu_\beta'\eta_{\alpha\beta}
  + 2\nu_\beta'\eta_{\alpha\beta}'].
\end{align*}
Alsdann folgt, da die beiden Gleichungssysteme \FR{3-2}{(2)} und \FR{3-4}{(4)} gleichzeitig bestehen:
\begin{align*}
G(2\overline{\omega}_1\dcdot  - \nu_1\dcdot )_{\rho+\alpha}
 &= 2\pi i\mu_\alpha, &
G(2\overline{\omega}_1\dcdot  - \nu_1\dcdot )_\alpha
 &= 2\overline{\eta}_\alpha,\\
G(2\omega_1'\Sic{2}\dcdot  - \nu_1'\dcdot )_{\rho+\alpha}
 &= 2\pi i\mu_\alpha', &
G(2\overline{\omega}_1'\dcdot  - \nu_1'\dcdot )_\alpha
 &= 2\overline{\eta}_\alpha'.
\end{align*}
Nun ist, nach einem bekannten Satz über die \Example{55}quadratischen Formen:
\[ \begin{split}
  \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha'
      G(2\overline{\omega}_1\dcdot -\nu_1\dcdot )_\alpha
    - \nu_\alpha'
      G(2\overline{\omega}_1\dcdot -\nu_1\dcdot )_{\rho+\alpha} ] \\
= \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha
      G(2\overline{\omega}_1'\dcdot - \nu_1'\dcdot )_\alpha
    - \nu_\alpha
      G(2\overline{\omega}_1'\dcdot - \nu_1'\dcdot )_{\rho+\alpha}].
\end{split} \]
Folglich:
\FA{4-5}\[
\tag{5}
 \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha' \cdot 2\overline{\eta}_\alpha
    - 2\overline{\omega}_\alpha \cdot 2\overline{\eta}_\alpha' ]
 = 2\pi i\sum_{\alpha=1}^\rho
    [ \mu_\alpha \nu_\alpha' - \mu_\alpha' \nu_\alpha].
\]
Indem wir diese Gleichung specialisiren, erhalten wir:
\FA{4-6}\begin{align*}
 \sum_{\alpha=1}^{\rho}
   [ 2\omega_{\alpha\beta} \cdot 2\eta_{\alpha\gamma}
   - 2\eta_{\alpha\beta} \cdot 2\omega_{\alpha\gamma} ] &= 0  \\
\tag{6}
  \sum_{\alpha=1}^\rho
    [ 2\omega_{\alpha\beta}' \cdot 2\eta_{\alpha\gamma}'
    - 2\eta_{\alpha\beta}' \cdot 2\omega_{\alpha\gamma}' ] &= 0  \\
  \sum_{\alpha=1}^\rho
    [ 2\omega_{\alpha\beta}' \cdot 2\eta_{\alpha\gamma}
    - 2\eta_{\alpha\beta}' \cdot 2\omega_{\alpha\gamma} ] &=
  \begin{cases}
  2\pi i & \text{wenn $\beta = \gamma$,} \\
  \phantom{00}0 & \text {wenn $\beta \lessgtr \gamma$.}
  \end{cases}
\end{align*}

Es sei jetzt $(p_1\cdots p_\rho,\,q_1\cdots q_\rho)$ ein beliebiges System von $2\rho$ ganzen Zahlen, und \Pg{5}
\begin{gather*}
  2\widetilde{\omega}_\alpha= \sum_{\beta=1}^\rho
  [2p_\beta\omega_{\alpha\beta} + 2q_\beta\omega_{\alpha\beta}\Sic{3}], \quad
  2\widetilde{\eta}_\alpha= \sum
  [2p_\beta\eta_{\alpha\beta} + 2q_\alpha\eta_{\alpha\beta}'\Sic{4}]\\
  \hfill (\alpha=1,\,2\dcdot\rho).
\end{gather*}
Dann folgt aus der Formel~\FR{4-3p}{(3$'$)}:
\[
  e^{-\eta(u_1\dcdot;\, p,\, q)}
  \, \Theta (u_1+2\widetilde{\omega}_1\dcdot;\, \mu,\, \nu)=
  e^{-2\pi i\sum(\mu_\alpha q_\alpha)}
  \, \Theta (u_1\dcdot;\, \mu+p,\, \nu+q).
\]
Es ist aber, wie unmittelbar aus der analytischen Darstellung der Theta-Function hervorgeht, für ganze Zahlen $p$, $q$:
\FA{5-7}\[
\tag{7}
  \, \Theta (u_1\dcdot;\, \mu+p,\, \nu+q)=
  e^{2\pi i\sum p_\alpha\nu_\alpha}
  \, \Theta (u_1\dcdot;\, \mu,\, \nu).
\]
Daher erhalten wir:
\FA{5-8}\[
\tag{8}
  e^{-\eta(u_1\dcdot;\, p,\, q)}
  \, \Theta (u_1+2\widetilde{\omega}_1\dcdot;\, \mu,\, \nu)=
  e^{2\pi i\sum(p_\alpha\nu_\alpha - q_\alpha\mu_\alpha)}
  \, \Theta (u_1\dcdot;\, \mu,\, \nu).
\]

Dies ist die \Example{12}charakteristische Gleichung der Function $\Theta (u_1\dcdot u_\rho;\, \mu,\,\nu)$. Wissen wir von einer Function $F(u_1\dcdot u_\rho)$, dass sie für alle endlichen \Example{69}Werthsysteme der Variabeln \Example{11}den Charakter einer ganzen rationalen Function besitzt, und für \Example{70}willkürliche ganze Zahlen $p$, $q$ der Gleichung~\FR{5-8}{(8)} genügt, so ist
\[
  F(u_1\dcdot u_\rho)=\text{Const.}\,
  \, \Theta (u_1\dcdot u_\rho;\, \mu,\,\nu).
\]
Vorausgesetzt ist hierbei, dass die Grössen $2\omega_{\alpha\beta}$, $2\omega_{\alpha\beta}'$, $2\eta_{\alpha\beta}$, $2\eta_{\alpha\beta}'$ die Gleichungen~\FR{4-6}{(6)} befriedigen. Dies ist ein bekannter Satz.

\Sect{1-2}{§~2.}{}{§ 2 [Theta-Functionen rter Ordnung]}

Bilden wir jetzt ein Product von $r$ Theta-Functionen:
\[
  \, \Theta (u_1\dcdot;\, \mu^{(1)},\, \nu^{(1)})
  \, \Theta (u_1\dcdot;\, \mu^{(2)},\, \nu^{(2)})\cdots
  \, \Theta (u_1\dcdot;\, \mu^{(r)},\, \nu^{(r)})= \Pi(u_1\dcdot u_\rho),
\]
so folgt aus \FR{5-8}{(8)}, dass dieser Ausdruck der Bedingung
\FA{5-9}\[
\tag{9}
  e^{-r\eta(u_1\dcdot u_\rho;\, p,\, q)}
  \Pi(u_1+2\widetilde{\omega}_1\dcdot)=
  e^{2\pi i\sum(p_\alpha\nu_\alpha-q_\alpha\mu_\alpha)}
  \Pi(u_1\dcdot u_\rho)
\]
genügt, wo
\[
\nu_\alpha
= \nu_\alpha^{(1)} + \nu_\alpha^{(2)}+ \dcdot + \nu_\alpha^{(r)}, \quad
\mu_\alpha
= \mu_\alpha^{(1)} + \mu_\alpha^{(2)}+ \dcdot + \mu_\alpha^{(r)}
\]
ist. Dieselbe Gleichung gilt offenbar für das Product
\[
  \, \Theta (u_1+v_1^{(1)}\dcdot;\, \mu^{(1)},\, \nu^{(1)})\,
  \, \Theta (u_1+v_1^{(2)}\dcdot;\, \mu^{(2)},\, \nu^{(2)})\cdots\,
  \, \Theta (u_1+v_1^{(r)}\dcdot;\, \mu^{(r)},\, \nu^{(r)}),
\]
wo $v_1^{(1)}\dcdot v_\rho^{(1)}\cdots v_1^{(r)}\dcdot v_\rho^{(r)}$ $r\rho$ Constanten sind, die nur den $\rho$ Bedingungen:
\[
  v_\alpha^{(1)}+v_\alpha^{(2)}+\cdots+v_\alpha^{(r)}=0 \quad
  (\alpha=1,\, 2\dcdot\rho)
\]
zu genügen brauchen. Jede Function, die für alle endlichen Werthe von $u_1\dcdot u_\rho$ den Charakter einer ganzen rationalen Function besitzt, und die in der Gleichung~\FR{5-9}{(9)} ausgesprochene Bedingung erfüllt, nennen \Pg{6} wir eine $\Theta $-Function $r^{\text{ter}}$ Ordnung mit der Charakteristik $(\mu,\,\nu)$. Für diese gilt der folgende \Example{24}Fundamentalsatz:

\AtKey{\Here-th-I}I. \quad \emph{Alle $\Theta $-Functionen $r^{ter}$ Ordnung, welche dieselbe Charakteristik haben, lassen sich linear und homogen durch $r^\rho$ unter ihnen ausdrücken.}

Es sei $\Pi(u_1\dcdot u_\rho)$ irgend eine solche Function, die der Gleichung \FR{5-9}{(9)} genügt. Wir können aus dieser ein ganzes System von Ausdrücken bilden, deren jeder dieselbe Gleichung erfüllt. Wir bezeichnen zu diesem Zweck mit $\mu_1'\dcdot\mu_\rho',\, \nu_1'\dcdot\nu_\rho'$ ein System von $2\rho$ willkürlichen Grössen, und setzen:
\FA{6-10}\[
\tag{10}
\begin{aligned}
  2\overline{\omega}'_\alpha= \sum_{\beta=1}^\rho
  [2\mu'_\beta\omega_{\alpha\beta}+
  2\nu_\beta'\omega_{\alpha\beta}'], \quad 2\overline{\eta}_\alpha'=
  \sum_{\beta=1}^\rho [2\mu_\beta'\eta_{\alpha\beta}+
  2\nu_\beta'\eta_{\alpha\beta}'],\\
  e^{-r\eta(u_1\dcdot;\, \mu',\, \nu')} \Pi(u_1+2\overline{\omega}_1'\cdots)=
  \Pi(u_1\dcdot;\, \mu',\, \nu').\\
\end{aligned}
\]

Wenn für $\mu',\, \nu'$ ganze Zahlen $p,\, q$ gesetzt werden, so ist der Gleichung~\FR{5-9}{(9)} zufolge:
\FA{6-11}\[
\tag{11}
  \Pi(u_1\dcdot;\, p,\, q)= e^{2\pi i\sum(p_\alpha\nu\Sic{5}
  - q_\alpha\mu_\alpha)} \Pi(u_1\cdots).
\]
Sind jetzt $\mu_1''\dcdot\mu_\rho'',\, \nu_1''\dcdot\nu_\rho''$ $2\rho$ neue Variable und $2\overline{\omega}_\alpha'',\, 2\overline{\eta}_\alpha''$ die entsprechenden linearen Functionen derselben, so folgt aus Gleichung \FR{6-10}{(10)}:
\begin{align*}
  \Pi(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')&=
  e^{-r\eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')}
    \Pi(u_1+2\overline{\omega}_1'+2\overline{\omega}_1''\cdots),\\
  \Pi(u_1+2\overline{\omega}_1'+2\overline{\omega}_1''\cdots)&=
  e^{r\eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')}
    \Pi(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'').
\end{align*}
Nun ist
\begin{align*}
    \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')&=
  \sum[(2\overline{\eta}_\alpha'+2\overline{\eta}_\alpha'')
  (u_\alpha+\overline{\omega}_\alpha'+\overline{\omega}_\alpha'')\\
  & \qquad \qquad
  -\pi i(\mu_\alpha'+\mu_\alpha'')(\nu_\alpha'+\nu_\alpha'')],\\
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')&=
  \sum[2\overline{\eta}_\alpha'(u_\alpha+2\overline{\omega}_\alpha''+
  \overline{\omega}_\alpha')- \pi i\mu_\alpha'\nu_\alpha'],\\
  \eta(u_1\dcdot;\, \mu'',\, \nu'')&=
  \sum[2\overline{\eta}_\alpha''(u_\alpha+\overline{\omega}_\alpha'')- \pi
  i\mu_\alpha''\nu_\alpha''].
\end{align*}
Daraus folgt:
\begin{gather*}
  \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')-
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')-
  \eta(u_1\dcdot;\, \mu'',\, \nu'')\\
  =\sum[2\overline{\eta}_\alpha''\overline{\omega}_\alpha'-
  2\overline{\eta}_\alpha'\overline{\omega}_\alpha''- \pi
  i(\mu_\alpha'\nu_\alpha''+\mu_\alpha''\nu_\alpha')].
\end{gather*}
Es ist aber nach Formel~\FR{4-5}{(5)}
\[
  \sum[2\overline{\eta}_\alpha''\overline{\omega}_\alpha'-
  2\overline{\eta}_\alpha'\overline{\omega}_\alpha'']= \pi
  i\sum[\mu_\alpha''\nu_\alpha'-\mu_\alpha'\nu_\alpha''].
\]
Folglich:
\begin{gather*}
  \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')-
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')\\
  =\eta(u_1\dcdot;\, \mu'',\, \nu'')- 2\pi i\sum(\mu_\alpha'\nu_\alpha'').
\end{gather*}
\Pg{7} Demnach ergiebt sich:
\FA{7-12}\[
\tag{12}
\begin{aligned}
 &\phantom{={}}\ e^{-r\eta(u_1 \dcdot;\, \mu'',\, \nu'')}
    \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, \mu',\, \nu')   \\
 &= e^{-2\pi ir\sum({\mu'_{\alpha}} {\nu''_{\alpha}})}
    \Pi(u_1 \dcdot;\, \mu'+\mu'',\, \nu'+\nu'').
\end{aligned}
\]

Setzen wir hier für $\mu'$, $\nu'$ ganze Zahlen $p$, $q$, so ist nach Formel~\FR{6-11}{(11)}
\[
  \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, p,\, q)
= e^{2\pi i\sum(p_{\alpha}\nu_{\alpha} - q_{\alpha}\mu\Sic{6})}
  \Pi(u_1 + 2\overline{\omega}_1'' \cdots).
\]
Da aber
\[
  e^{-r\eta(u_1 \dcdot;\, \mu'',\, \nu'')}
  \Pi(u_1 + 2\overline{\omega}_1'' \cdots)
  = \Pi(u_1 \dcdot;\, \mu'',\, \nu'')
\]
ist, so folgt:
\FA{7-13}\[
\tag{13}
 \Pi(u_1 \dcdot;\, \mu''+p,\, \nu''+q)
= e^{2\pi i\sum[ p_{\alpha}(\nu_{\alpha} + r\nu_{\alpha}'')
               - q_{\alpha}\mu_{\alpha} ]}
  \Pi(u_1 \dcdot;\, \mu'',\, \nu'').
\]
Aus diesen beiden Gleichungen~\FR{7-12}{(12)} und \FR{7-13}{(13)} entspringt nun, indem wir für $\mu''$, $\nu''$ ganze Zahlen $p$, $q$ setzen, die charakteristische Gleichung für die Function $\Pi(u_1 \dcdot;\, \mu',\, \nu')$:
\FA{7-14}\[
\tag{14}
\begin{aligned}
&\phantom{=xyz} e^{-r\eta(u_1 \dcdot;\, p,\, q)}
  \Pi(u_1 + 2\widetilde{\omega}_1 \dcdot;\, \mu',\, \nu')   \\
&= e^{2\pi i\sum[ p_{\alpha} (\nu_{\alpha} + r{\nu'_{\alpha}})
               - q_{\alpha} (\mu_{\alpha} + r{\mu'_{\alpha}}) ]}
  \Pi(u_1 \dcdot;\, \mu',\, \nu').
\end{aligned}
\]
Diese Formel lehrt zugleich, dass, wenn wir die Grössen $\mu'$, $\nu'$ als rationale Zahlen mit dem Nenner $r$ annehmen, die Functionen $\Pi(u_1 \dcdot;\, \mu',\, \nu')$ sämmtlich die Gleichung~\FR{5-9}{(9)} befriedigen. Wir setzen nun die Grössen $\nu'$ sämmtlich gleich Null, dagegen
\[
 {\mu'_{\alpha}} = \frac{\delta_{\alpha}}{r}, \quad
 (\alpha = 1,\,2 \dcdot \rho),
\]
wo jede der Zahlen $\delta_1,\, \delta_2 \dcdot \delta_{\rho}$ einen der Werthe $0,\, 1,\, 2 \dcdot r-1$ haben soll. Da es $r^{\rho}$ solche Systeme giebt, erhalten wir somit $r^{\rho}$ verschiedene Functionen $\Pi(u_1 \dcdot; \dfrac{\delta}{r},\, 0)$. Wir setzen ferner in der Gleichung~\FR{7-12}{(12)} für $\nu''_1 \dcdot \nu''_{\rho}$ ganze Zahlen, für $\mu''_1 \cdots \mu''_{\rho}$ irgendwelche rationale Zahlen mit dem Nenner $r$. Dann erhalten wir:
\begin{gather*}
  2\overline{\omega}_{\alpha}''
= \sum \left[ 2p_{\beta} \frac{\omega_{\alpha\beta}}{r}
            + 2q_{\beta} \omega_{\alpha\beta}' \right], \quad
  2\overline{\eta}_{\alpha}''
= \frac{1}{r}\sum \left[ 2p_{\beta} \eta_{\alpha\beta}
            + 2q_{\beta} r\eta_{\alpha\beta}' \right],   \\
  e^{-r\eta(u_1 \dcdot;\, \frac{p}{r},\,  q)}
  \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, \frac{\delta}{r},\, 0)
= \Pi(u_1 \dcdot;\, \frac{\delta + p}{r},\, q).
\end{gather*}
Setzen wir nun
\[
  \frac{\delta_{\alpha} + p_{\alpha}}{r}
= \frac{\delta'_{\alpha}}{r} + P_{\alpha},\,
  (\alpha = 1,\, 2 \dcdot \rho),
\]
wo ${\delta'_1} \dcdot {\delta'_{\rho}}$ wiederum Zahlen der Reihe $0,\, 1 \dcdot r-1$, und $P_1 \dcdot P_{\rho}$ ganze Zahlen sind, so ist nach Formel~\FR{7-13}{(13)}: \Pg{8}
\[
  \Pi(u_1\dcdot;\, \frac{\delta+p}{r},\, q)
= e^{2\pi i\sum
     \left[ \frac{\delta_\alpha+p_\alpha - \delta_\alpha'}{r}
             \nu_\alpha - q_\alpha\mu_\alpha  \right]}
  \Pi(u_1\dcdot;\, \frac{\delta'}{r},\, 0).
\]
Folglich:
\FA{8-15}\[
\tag{15}
\begin{split}
&\quad e^{-r\eta(u_1\dcdot;\, \frac{p}{r},\, q)}
  e^{-2\pi i\sum\frac{\delta_\alpha\nu_\alpha}{r}}
  \Pi(u_1+2\overline{\omega}_1''\dcdot;\, \frac{\delta}{r},\, 0)\\
&= e^{2\pi i\sum
      \left( \frac{p_\alpha\nu_\alpha}{r}-q_\alpha\mu_\alpha \right)}
   e^{-2\pi i\sum\frac{\delta_\alpha'\nu_\alpha}{r}}
   \Pi(u_1\dcdot;\, \frac{\delta'}{r},\, 0).
\end{split}
\]
Wenn wir in dieser Formel für $\delta_1,\delta_2\dcdot\delta_\rho$ alle $r^\rho$ verschiedenen Zahlsysteme setzen, so durchlaufen $\delta_1'\dcdot\delta_\rho'$ dieselben Werthe. Setzen wir also
\[
  \sum_{(\delta)}
  \left[ e^{-2\pi i\sum \frac{\delta_\alpha\nu_\alpha}{r}}
         \Pi(u_1\dcdot;\, \frac{\delta}{r},\, 0)\right]
= S(u_1\dcdot u_\rho),
\]
(die Summe erstreckt über alle $r^\rho$ Systeme der Zahlen $\delta$), so ist
\FA{8-16}\[
\tag{16}
  e^{-r\eta(u_1\dcdot;\, \frac{p}{r},\, q)}
  S(u_1+2\overline{\omega}_1''\cdots)
= e^{2\pi i\sum
     \left( \frac{p_\alpha\nu_\alpha}{r} - q_\alpha\mu_\alpha
     \right)}
  S(u_1\cdots).
\]
Wir setzen jetzt
\[
  2\widetilde{\omega}_\alpha
= \sum[2p_\beta\frac{\omega_{\alpha\beta}}{r}
      + q_\beta\omega_{\alpha\beta}'\Sic{7}], \quad
  2\widetilde{\eta}_\alpha
= \sum[2p_\beta\eta_{\alpha\beta}
      + 2q_\beta r\eta_{\alpha\beta}'].
\]
Dann ist
\begin{gather*}
  2\overline{\omega}_\alpha''= 2\widetilde{\omega}_\alpha, \quad
  2\overline{\eta}_\alpha''
= \frac{1}{r} \cdot 2\widetilde{\eta}_\alpha,\\
  r\eta(u_1\dcdot;\, \frac{p}{r},\, q)
= \sum[ 2\widetilde{\eta}_\alpha(u_\alpha+\widetilde{\omega}_\alpha)
      - \pi ip_\alpha q_\alpha ].
\end{gather*}
Daraus geht hervor, dass die Formel~\FR{8-16}{(15)}\Sic{8} vollständig übereinstimmt mit der in \FR{5-8}{(8)} gegebenen charakteristischen Gleichung der Function $\Theta (u_1\dcdot;\, \mu,\, \nu)$, wenn wir in derselben die Grössen $\nu_\alpha$ ersetzen durch $\dfrac{\nu_\alpha}{r}$, $\omega_{\alpha\beta}$ durch $\dfrac{\omega_{\alpha\beta}}{r}$, $\eta_{\alpha\beta}'$ durch $r\eta_{\alpha\beta}'$. Da aber die Relationen~\FR{4-6}{(6)} bestehen bleiben, wenn wir die Grössen $\omega_{\alpha\beta}$, $\omega_{\alpha\beta}'$, $\eta_{\alpha\beta}$, $\eta_{\alpha\beta}'$ ersetzen durch: $\dfrac{\omega_{\alpha\beta}}{r}$, $\omega_{\alpha\beta}'$, $\eta_{\alpha\beta}$, $r\eta_{\alpha\beta}'$, so ist durch die Gleichung~\FR{8-16}{(15)}\Sic{9}, dem zuletzt in \Go{\Here-s-1-1}{§~1} angeführten Satz zufolge, $S(u_1\dcdot u_\rho)$ bis auf einen constanten Factor vollständig bestimmt, und zwar
\[
  S(u_1\dcdot u_\rho) = \text{Const. }
  \, \Theta ^r \left(u_1\dcdot u_\rho;\, \mu,\, \frac{\nu}{r} \right),
\]
wo $\Theta ^r(u_1\dcdot u_\rho;\, \mu,\, \dfrac{\nu}{r})$ diejenige Function ist, die aus $\Theta (u_1\dcdot u_\rho;\, \mu,\, \dfrac{\nu}{r})$ durch die angegebene Vertauschung der Grössen $\omega$ und $\eta$ entsteht. Wir erhalten also: \Pg{9}
\FA{9-17}\[
\tag{17}
\sum_{(\delta)}
  \left[
    e^{-2\pi i\sum\left(\frac{\delta_\alpha \nu_\alpha}{r}\right)}
    \Pi(u_1\dcdot; \frac{\delta}{r}, 0)
  \right]
  =
  \text{Const. }
  \, \Theta ^r \left(u_1\dcdot u_\rho;\, \mu, \frac{\nu}{r} \right).
\]

Die Gleichung~\FR{8-15}{(15)} bleibt ungeändert, wenn wir $\nu_1\dcdot\nu_\rho$ um beliebige ganze Zahlen vermehren. Daraus folgt, dass auch die Gleichung:
\FA{9-18}\[
\tag{18}
\sum_{(\delta)}
  \left[e^{-2\pi i \sum
  \left[\frac{\delta_\alpha(\nu_\alpha+n_\alpha)}{r}\right]}
  \Pi(u_1\dcdot;\, \frac{\delta}{r},\, 0)\right]
= (n_1\dcdot n_\rho)
  \, \Theta ^r \left(u_1\dcdot u_\rho; \mu, \frac{\nu+n}{r} \right)
\]
besteht. Hier geben wir jeder der Zahlen $n$ die Werthe $0,\, 1 \dcdot r-1$, und summiren über die $r^\rho$ verschiedenen Systeme. Dann ist
\[
   \sum_{(n)}
   \left[
      e^{-2\pi i\sum\frac{\delta_\alpha n_\alpha}{r}}
   \right]
\]
$=0$, wenn irgend eine der Zahlen $\delta_1 \dcdot \delta_\rho$ von $0$ verschieden ist, dagegen $=r^\rho$, wenn alle diese Zahlen gleich $0$ sind. Daraus ergiebt sich:
\FA{9-19}\[
\tag{19}
   \Pi(u_1\dcdot u_\rho) =
   r^{-\rho} \sum_{(n)}
   \left[
      (n_1\dcdot n_\rho)\, \Theta ^r
      \left(
         u_1\dcdot u_\rho;\, \mu,\, \frac{\nu+n}{r}
      \right)
   \right].
\]
Hiermit ist der aufgestellte Satz bewiesen. Denn es ist $\Pi(u_1\dcdot u_\rho)$ dargestellt durch $r^\rho$ bestimmte Functionen. Jede derselben ist (wie aus \FR{9-18}{(18)} hervorgeht) eine Theta-Function $r^{\text{ten}}$ Grades mit der Charakteristik $(\mu,\, \nu)$. Zwischen diesen $r^\rho$ Grössen besteht keine lineare Gleichung. Denn aus der Formel~\FR{9-19}{(19)} lässt sich rückwärts die Gleichung~\FR{9-18}{(18)} ableiten; nehmen wir also in \FR{9-19}{(19)} $\Pi(u_1\dcdot u_\rho)=0$ an, so folgt aus \FR{9-18}{(18)}, dass die sämmtlichen Coefficienten $(n_1\dcdot n_\rho)$ gleich $0$ sein müssen.

\Sect{1-3}{§~3.}{}{§ 3 [Grade und ungrade Theta-Functionen rter Ordnung]}

Wir machen jetzt die Voraussetzung, dass $\Pi(u_1\dcdot u_\rho)$ eine grade oder eine \Example{27}ungrade Function ist:
\FA{9-20}\[
\tag{20}
   \Pi(-u_1\dcdot -u_\rho)=
   \kappa\Pi(u_1\dcdot u_\rho); \quad
   \kappa=± 1.
\]
Geben wir in der Gleichung~\FR{5-9}{(9)} den Grössen $u_1\dcdot u_\rho$; $p_1\dcdot p_\rho$; $q_1\dcdot q_\rho$ die entgegengesetzten Werthe, so erhalten wir, da
\[
   \eta(-u_1\dcdot -u_\rho;\, -p,\, -q)=
   \eta(u_1\dcdot u_\rho;\, p,\, q)
\]
ist:
\[
   \kappa e^{-r\eta(u_1\dcdot u_\rho;\, p,\, q)}
   \Pi(u_1+2\widetilde{\omega}_1 \dcdot)=
   \kappa e^{2\pi i\sum(-p_\alpha \nu_\alpha+q_\alpha\mu_\alpha)}
   \Pi(u_1\dcdot u_\rho).
\]
Daraus folgt, dass, wenn die Voraussetzung~\FR{9-20}{(20)} erfüllt sein soll, der Ausdruck
\[
   2\sum(p_\alpha\nu_\alpha-q_\alpha\mu_\alpha)
\]
für alle ganzzahligen Werthe der Grössen $p$, $q$ selbst eine ganze Zahl sein muss. Es müssen deshalb $\mu_1\dcdot\mu_\rho$, $\nu_1\dcdot\nu_\rho$ die Hälften ganzer \Pg{10} Zahlen sein. Da die Gleichung~\FR{5-9}{(9)} nicht geändert wird, wenn wir zu $\mu_1 \dcdot \mu_{\rho}$, $\nu_1 \dcdot \nu_{\rho}$ beliebige ganze Zahlen hinzufügen, so können wir annehmen, dass jede der Grössen $\mu_1 \dcdot \mu_{\rho}$, $\nu_1 \dcdot \nu_{\rho}$ den Werth~$0$ oder~$\tfrac{1}{2}$ hat.

Es ist nun
\[
   \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum_{(n)}
   \left[ (n_1 \dcdot n_{\rho}) \, \Theta ^r
     \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+n}{r}\right)
   \right].
\]

Hieraus folgt, wenn wir den Variabeln $u_1 \dcdot u_{\rho}$ die entgegengesetzten Werthe geben, da, wie aus der analytischen Darstellung dieser Function ersichtlich ist,
\begin{gather*}
   \, \Theta (-u_1 \dcdot -u_{\rho}; -\mu, -\nu)
 = \, \Theta (u_1 \dcdot u_{\rho}; \mu, \nu),   \\
   \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum_{(n)}
   \left[ \kappa(n_1 \dcdot n_{\rho})
          \, \Theta ^r
          \left( u_1 \dcdot u_{\rho}; -\mu, \frac{-(\nu+n)}{r}
          \right)
   \right].
\end{gather*}

Wir können nun setzen:
\[
  -\mu_{\alpha} = \mu_{\alpha} + p_{\alpha}, \quad
   \frac{-\nu_{\alpha} - n_{\alpha}}{r}
 = \frac{\nu_{\alpha} + n'_{\alpha}}{r} + q_{\alpha}, \quad
  (\alpha = 1,\, 2 \dcdot \rho),
\]
wo $p_1 \dcdot p_{\rho}$, $q_1 \dcdot q_{\rho}$ ganze Zahlen, und $(n'_1 \dcdot n'_{\rho})$ ein bestimmtes zu $(n_1 \dcdot n_{\rho})$ conjugirtes System von Zahlen ist, deren jede einen der Werthe $0,\, 1,\, 2 \dcdot r-1$ hat. Es ist dann nach Formel~\FR{5-7}{(7)}:
\[
  \, \Theta ^r\left( u_1 \dcdot u_{\rho};\,
                 -\mu, \frac{-\nu - n}{r} \right)
=
  e^{2\pi i \sum p_{\alpha}\left(\frac{\nu_{\alpha} + n'_{\alpha}}{r}\right)}
  \, \Theta \left( u_1 \dcdot u_{\rho};\,
               \mu, \frac{\nu + n'}{r} \right)\Sic{10}.
\]
Daher erhalten wir:
\[
 \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum
   \left[ \kappa(n_1 \dcdot n_{\rho})
          e^{-4\pi i \sum \mu_{\alpha}
              \left(\frac{n_{\alpha}' + \nu'_{\alpha}\Sic{11}}{r}\right)}
          \, \Theta \left( u_1 \dcdot u_{\rho};
                        \mu, \frac{\nu + n'}{r}
                 \right)\Sic{12}
   \right].
\]
Diese Formel muss mit der ursprünglichen identisch sein; daraus ergiebt sich:
\FA{10-21}\[
\tag{21}
  ({n'_1} \dcdot {n'_{\rho}})
= \kappa(n_1 \dcdot n_{\rho})
  e^{-4\pi i \sum
      \frac{\mu_{\alpha}(n'_{\alpha} + \nu_{\alpha} )}{r}}.
\]
Die Systeme $(n)$ und $(n')$ sind verbunden durch die $\rho$ \Example{14}Congruenzen:
\[
 n_{\alpha} + n'_{\alpha} + 2\nu_{\alpha} \equiv 0 \bmod r.
\]
Es sind nun zwei Fälle zu unterscheiden. Entweder das System $(n')$ fällt zusammen mit dem System $(n)$. Diese sich selbst conjugirten Systeme bezeichnen wir durch $(a)$. Für dieselben ist
\[
 2a_{\alpha} + 2\nu_{\alpha} \equiv 0 \bmod r.
\]
Oder es fällt $(n)$ nicht mit $(n')$ zusammen. Diese paarweise vorkommenden Systeme bezeichnen wir durch $(b)$ und $(b')$; es ist dann: \Pg{11}
\FA{11-22}\[
\tag{22}
\begin{aligned}
   &r^{\rho} \Pi(u_1 \dcdot u_{\rho})
=\sum_{(a)}\left[ (a_1 \dcdot a_{\rho})
    \, \Theta ^r \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+a}{r}\right)
             \right]   \\
+\sum_{(b)} & \left[  (b_1 \dcdot b_{\rho}) \left\{
    \, \Theta ^r \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+b}{r}\right)
+\kappa\, \Theta ^r\left(u_1 \dcdot u_{\rho};
    -\mu, \frac{-\nu-b}{r} \right) \right\} \right].
\end{aligned}
\]
Bezeichnen wir mit $\alpha$ die Anzahl der Systeme $(a)$, so ist die Anzahl der Glieder in der zweiten Summe $= \dfrac{r^{\rho} - \alpha}{2} $. Die Coefficienten $(a_1 \dcdot a_{\rho})$ sind, wie aus \FR{10-21}{(21)} hervorgeht, nur dann von $0$ verschieden, wenn
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 = \kappa
\]
ist. Es sind jetzt verschiedene Fälle zu unterscheiden:

I. \quad Es sei $r$ grade und alle Grössen $ \mu_{\alpha}, \nu_{\alpha}$ gleich Null. Dann sind die Systeme $(a)$ bestimmt durch die Congruenzen
\[
  2 a_{\alpha} \equiv 0 \bmod r.
\]

Es kann also $a_{\alpha} = 0$, und $a_{\alpha} = \frac{r}{2} $ gesetzt werden. Die Anzahl $\alpha$ der Systeme $a$ ist demnach $= 2^{\rho}$. Es ist aber
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 = 1;
\]
folglich $(a_1 \dcdot a_{\rho}) = 0$, wenn $\kappa = -1 $. Daraus ergiebt sich, dass die Anzahl $m$ der Functionen, durch welche $ \Pi(u_1 \dcdot u_{\rho})$ dargestellt ist, $= \dfrac{r^{\rho} - 2^{\rho}}{2}$ ist, wenn $\Pi$ eine ungrade, und $ = \dfrac{r^{\rho} + 2^{\rho}}{2}$, wenn $\Pi$ eine grade Function ist.

II. \quad Es sei $r$ grade, und nicht alle Grössen $ \mu_{\alpha},\, \nu_{\alpha} = 0$. \\ Dann sind die Congruenzen
\[
  2a_{\alpha} + 2\nu_{\alpha}  \equiv  0\bmod r
\]
unlösbar; es ist also $\alpha = 0$, und daher $ m = \dfrac{r^{\rho}}{2}.$

III. \quad Es sei $r$ ungrade.\\ Dann erlauben die Congruenzen
\[
  2a_{\alpha} + 2\nu_{\alpha}  \equiv  0\bmod r
\]
eine einzige Lösung; nämlich
\begin{align*}
 a_{\alpha} &= 0 \text{ wenn } \nu_{\alpha} = 0,   \\
 a_{\alpha} &= \frac{r-1}{2} \text{ wenn }\nu_{\alpha}= \tfrac{1}{2}.
 \end{align*}
In jedem Falle ist also
\[
  a_{\alpha} + \nu_{\alpha} = r \nu_{\alpha},
\]
folglich
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 =   (-1)^{\sum 4\mu_{\alpha} \nu_{\alpha}}.
\]
\Pg{12} Es ist also $m=\dfrac{r^\rho+1}{2}$, wenn $\kappa(-1)^{\sum4\mu_\alpha\nu_\alpha}=+1$, und $m=\dfrac{r^\rho-1}{2}$, wenn $\kappa(-1)^{\sum4\mu_\alpha\nu_\alpha}=-1$ ist.

\Sect{1-4}{§~4.}{}{§ 4 [Die Indices und die Systeme primitiver Indices]}

Wir haben gesehen, dass nur solche Theta-Functionen grade oder ungrade sein können, deren Charakteristik durch rationale Zahlen mit dem Nenner $2$ gebildet wird. Gleichzeitig geht aus der Definition in \Go{\Here-s-1-2}{§~2} hervor, dass die Charakteristik nicht geändert wird, wenn wir jede der Grössen, aus denen sie besteht, um eine ganze Zahl vermehren. Wir setzen deshalb:
\[
  \mu_\alpha=\tfrac{1}{2} \delta_\alpha, \quad
  \nu_\alpha=\tfrac{1}{2} \epsilon_\alpha, \quad (\alpha=1,\, 2\dcdot\rho),
\]
und setzen fest, dass jede dieser Grössen $\delta$, $\epsilon$ den Werth $0$ oder $1$ haben soll. Es ist dann:
\[
  \, \Theta (-u_1\dcdot-u_\rho,\, \tfrac{1}{2} \delta,\, \tfrac{1}{2}\epsilon)=
  \, \Theta (u_1\dcdot
  u_\rho;\, \tfrac{1}{2} \delta-\delta,\, \tfrac{1}{2}\epsilon-\epsilon).
\]
Dies ist aber, der Formel~\FR{5-7}{(7)} zufolge,
\[
  =(-1)^{\sum\epsilon_\alpha\delta_\alpha} \, \Theta (u_1\dcdot
  u_\rho;\, \tfrac{1}{2} \delta,\, \tfrac{1}{2} \epsilon).
\]
Mithin ist $\Theta (u_1\dcdot u_\rho;\, \tfrac{1}{2} \delta,\, \tfrac{1}{2} \epsilon)$  eine grade oder ungrade Function, je nachdem $\sum\epsilon_\alpha\delta_\alpha$ eine grade oder ungrade Zahl ist. Demnach unterscheiden wir grade und ungrade Charakteristiken. Jede dieser $4^\rho$ Charakteristiken bezeichnen wir durch einen Index; speciell diejenige, in der die sämmtlichen Grössen $\delta,\, \epsilon$ gleich Null sind, durch den Index 0.

Greift man eine Reihe von Indices: $a,\, b\dcdot\, e$ willkürlich heraus, so giebt es einen bestimmten Index $m$ von der Beschaffenheit, dass
\begin{align*}
  \delta_\alpha^a+\delta_\alpha^b+\dcdot+\delta_\alpha^e&\equiv
  \delta_\alpha^m\bmod{2},\\
  \epsilon_\alpha^a+\epsilon_\alpha^b+\dcdot+\epsilon_\alpha^e&\equiv
  \epsilon_\alpha^m\bmod{2}.
\end{align*}
Wir sagen dann: der Index $m$ entsteht durch \Example{74}Zusammensetzung von $a,\, b\dcdot\, e$ und bezeichnen dies dadurch, dass wir setzen: $m=a b\dcdot\, e$. Die Reihenfolge der Zusammensetzung ist hiernach gleichgültig; ferner ist klar, dass zwei gleiche Indices sich in der Zusammensetzung \Example{58}aufheben, und dass eine Zusammensetzung mit dem Index $0$ keine Aenderung hervorbringt. Demnach ist $ab=ba$, $abb=a$, $0a=a$.

Zu jedem Index $a$ gehört ein bestimmtes System \Example{29}halber Perioden:
\[
  \omega_\alpha^a=\sum_\beta(\delta_\alpha^a\omega_{\alpha\beta}+
  \epsilon_\alpha^a\omega'_{\alpha\beta}\Sic{13}), \quad
  \eta_\alpha^a=\sum_\beta(\delta_\alpha^a\eta_{\alpha\beta}
  =\epsilon_\alpha^a\eta'_{\alpha\beta}\Sic{14}).
\]
Die Function
\[
  \eta(u_1\dcdot u_\rho;\, \tfrac{1}{2}\delta^a,\, \tfrac{1}{2}\epsilon^a)
\]
werde bezeichnet durch $\eta(u_1\dcdot u_\rho)_a$. Es folgt dann aus der Gleichung \FR{4-3p}{$(3')$}: \Pg{13}
\begin{gather*}
  e^{-\eta(u_1 \dcdot u_\rho)b\Sic{15}}
  \, \Theta (u_1+\omega_1^b\dcdot;\, \tfrac{1}{2}\delta^a,\, \tfrac{1}{2}\epsilon^a)\\
  = e^{-\frac{\pi i}{2}\sum\epsilon_\alpha^b\delta_\alpha^a}
  \, \Theta (u\dcdot\Sic{16};\, \tfrac{1}{2}\delta^a+\tfrac{1}{2}\delta^b,\,
  \tfrac{1}{2}\epsilon^a+\tfrac{1}{2}\epsilon^b).
\end{gather*}
Nun ist
\[
  \tfrac{1}{2}\delta_\alpha^a
 +\tfrac{1}{2}\delta_\alpha^b
 =\tfrac{1}{2}\delta_\alpha^{ab}+p_\alpha, \quad
  \tfrac{1}{2}\epsilon_\alpha^a
 +\tfrac{1}{2}\epsilon_\alpha^b
 =\tfrac{1}{2}\epsilon_\alpha^{ab}+q_\alpha,
\]
wo $p_1\dcdot p_\rho,\, q_1\dcdot q_\rho$ ganze Zahlen bedeuten; demnach ist
\[
  \, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^a+\tfrac{1}{2}\delta^b,
  \tfrac{1}{2}\epsilon^a+\tfrac{1}{2}\epsilon^b)=
  e^{\frac{\pi i}{2}\sum\epsilon_\alpha^{ab}
    (\delta_\alpha^a+\delta_\alpha^b-\delta_\alpha^{ab})}
  \, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^{ab},\tfrac{1}{2}\epsilon^{ab}).
\]
Daraus geht hervor:
\FA{13-23}\[
\tag{23}
  e^{-\eta(u_1\dcdot u_\rho)_b}
  \, \Theta (u_1+\omega_1^b\dcdot;\tfrac{1}{2}\delta^a,\tfrac{1}{2}\epsilon^a)
  = i^{b;a}\, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^{ab}, \tfrac{1}{2}\epsilon^{ab}),
\]
wo $b;a$ eine bestimmte von den Indices $a, b$ abhängige Zahl bedeutet, dargestellt durch:
\FA{13-24}\[
\tag{24}
  b;a=\sum_\alpha \left[-\epsilon_\alpha^b\delta_\alpha^a+
  \epsilon_\alpha^{ab}
  (\delta_\alpha^a+\delta_\alpha^b-\delta_\alpha^{ab})\right].
\]

Man erkennt nun leicht, dass es auf mannichfache Weise möglich sein wird, $2\rho$ \Example{53}primitive Indices auszuwählen, durch deren sämmtliche \Example{13}Combinationen alle $4^\rho$ Indices, mit Ausnahme des Index $0$, dargestellt werden können. Am einfachsten bietet sich zunächst dasjenige System dar, welches den primitiven Perioden entspricht. Wir bezeichnen durch den Index $a_\alpha$ diejenige Charakteristik, in der sämmtliche Grössen $\epsilon_1,\epsilon_2\dcdot\epsilon_\rho$ gleich Null sind, und ebenso alle Grössen $\delta_1,\delta_2\dcdot\delta_\rho$, mit Ausnahme von $\delta_\alpha$; ebenso durch $b_\alpha$ diejenige Charakteristik, in der $\epsilon_\alpha=1$, alle übrigen Grössen $\delta_1,\delta_2\dcdot\delta_\rho$, $\epsilon_1,\epsilon_2\dcdot\epsilon_\rho$ aber gleich Null sind. Es ist dann klar, dass durch die Combinationen dieser $2\rho$ Indices der Index $0$ nicht, dagegen alle übrigen Indices, und zwar nur auf eine Weise, dargestellt werden können. Zur Vereinfachung führen wir ausser diesen $2\rho$ primitiven noch die zusammengesetzten Indices ein:
\[
  a_1b_1=c_1, \quad a_2b_2=c_2\cdots a_\rho b_\rho=c_\rho.
\]
Es sei nun $m$ ein beliebiger Index, und zunächst dargestellt durch eine Combination der primitiven $a_1\dcdot a_\rho, b_1\dcdot b_\rho$. Wenn in diesem Ausdruck $a_1$ und $b_1$, oder $a_2$ und $b_2$, u.~s.~f.\ gleichzeitig vorkommen, so ersetzen wir diese Paare durch $c_1,\, c_2$ u.~s.~f.\ Dadurch erhalten wir einen Ausdruck, der aus höchstens $\rho$ Gliedern besteht, und das Kriterium, ob $m$ ein grader oder ungrader Index ist, ist offenbar folgendes: $m$~ist grade, wenn die Anzahl der in dem reducirten Ausdruck von $m$ vorkommenden Grössen $c$ eine grade, und ungrade, wenn diese Anzahl ungrade ist. So ist z.~B.\ der Index $a_1b_1b_2=c_1b_2$ ungrade, $a_1b_4c_2c_3$ dagegen grade. Wir suchen jetzt eine andere Bezeichnungsweise, bei der die graden und ungraden Indices in gesonderten Gruppen auftreten. \Pg{14}

Wir nehmen zuerst an, es sei $\rho$ eine ungrade Zahl, und definiren das folgende System von $2\rho + 1$ Indices:
\FA{14-25}\[
\tag{25}
\begin{array}{lllll}
&\alpha_1 = a_1 \, c_2 \, c_3 \, \dotfill{} c_{\frac{\rho+1}{2}}
  &\beta_1 = b_1 \, c_2 \, c_3 \, \dotfill  c_{\frac{\rho+1}{2}}\\
&\alpha_2 = a_2 \, c_3 \, c_4 \, \dotfill c_{\frac{\rho+3}{2}}
  &\beta_2 = b_2 \, c_3 \, \dotfill c_{\frac{\rho+3}{2}} \\
&\dotfill&\dotfill                           \\
&\alpha_{\frac{\rho+1}{2}} = a_{\frac{\rho+1}{2}} \,
  c_{\frac{\rho+3}{2}} \, c_{\frac{\rho+5}{4}}\Sic{17} \, \dcdot  c_\rho
 &\beta_{\frac{\rho+1}{2}} = b_{\frac{\rho+1}{2}} \,
  c_{\frac{\rho+3}{2}} \, \dcdot c_\rho \\
 &\alpha_{\frac{\rho+2}{2}}\Sic{18} = a_{\frac{\rho+3}{2}} \,
 c_{\frac{\rho+5}{2}} \, \dotfill c_1
 &\beta_{\frac{\rho+3}{2}} = b_{\frac{\rho+3}{2}} \,
   c_{\frac{\rho+5}{2}} \, \dotfill c_1 \\
 &\dotfill&\dotfill \\
&\alpha_\rho = a_\rho \, c_1 \, c_2 \, \dotfill c_{\frac{\rho-1}{2}}
&\beta_\rho = b_\rho \, c_1 \, c_2 \, \dotfill c_{\frac{\rho-1}{2}}
\end{array}
\]
\[
  \gamma = c_1 \, c_2 \, c_3 \, \dcdot c_\rho.
\]
Verstehen wir unter $c_{\rho+\lambda}$ dasselbe wie $c_\lambda$, so ist allgemein:
\[
\begin{aligned}
  \alpha_\lambda &= a_\lambda \, c_{\lambda+1} \, c_{\lambda+2} \,
  c_{\lambda+3} \dcdot c_{\lambda+\frac{\rho-1}{2}}  \\
  \beta_\lambda &= b_\lambda \, c_{\lambda+1} \, c_{\lambda+2} \,
  c_{\lambda+3} \dcdot c_{\lambda+\frac{\rho-1}{2}} \\
  \gamma &= c_1 \, c_2 \, c_3 \cdots \cdots \cdots \cdots c_{\rho-1} \, c_\rho.
\end{aligned}
\quad (\lambda = 1,\, 2 \dcdot \rho)
\]
Diese $2 \rho + 1$ Indices sind hier dargestellt in der reducirten Form.  Man erkennt daher sofort, dass $\gamma$ ungrade ist; $\alpha_{\lambda}$ und $\beta_{\lambda}$ sind grade oder ungrade, je nachdem $\dfrac{\rho-1}{2}$ eine grade oder ungrade Zahl ist; d.~h.\ grade, wenn $\rho \equiv 1\bmod4$, ungrade, wenn $\rho \equiv 3\bmod 4$.

Wir bilden jetzt die Combinationen dieser Grössen. Combiniren wir zunächst $\gamma$ und $\alpha_\lambda$, so heben sich die in beiden Indices vorkommenden Grössen $c_{\lambda+1}$, $c_{\lambda+2}\dcdot$ $c_{\lambda+\frac{\rho-1}{2}}$ auf, $c_\lambda$ verbindet sich mit $a_\lambda$ zu $b_\lambda$. Der reducirte Index $\gamma \, \alpha_\lambda$ enthält also $\dfrac{\rho -1}{2}$ Grössen $c$. Dasselbe gilt von $\gamma \, \beta_\lambda$. Mithin sind auch $\gamma \, \alpha_\lambda$ und $\gamma \, \beta_\lambda$ grade, wenn $\rho \equiv 1\bmod 4$, ungrade, wenn $\rho \equiv 3\bmod 4$.

Wir combiniren jetzt zwei verschiedene der Grössen $\alpha_1,\,\alpha_2 \dcdot \alpha_\rho$, $\beta_1,\, \beta_2\dcdot \beta_\rho$. Zunächst ist offenbar $\alpha_\lambda \beta_\lambda = c_\lambda$ ungrade, und $\gamma \alpha_\lambda \beta_\lambda$ grade. Setzen wir jetzt
\begin{align*}
  \overline{\alpha}_\lambda & = \overline{a}_\lambda \,
  c_{\lambda+1} \, c_{\lambda+2} \, \dcdot \,
  c_{\lambda+\frac{\rho-1}{2}}, \\
  \overline{\alpha}_\mu & = \overline{a}_\mu \,
  c_{\mu+1} \,  c_{\mu+2} \, \dcdot \,
  c_{\mu+\frac{\rho-1}{2}}.
\end{align*}
Es soll $\lambda\lessgtr \mu$  sein; $\overline{a}_\lambda$ soll sowohl $a_\lambda$ als $b_\lambda$,\, $\overline{a}_\mu$ sowohl $a_\mu$ als $b_\mu$ bedeuten können. Es sei
\[
  \lambda \equiv \mu + \nu\bmod\rho.
\]
\Pg{15} Wir können annehmen, dass $\nu$ eine Zahl der Reihe $1,\, 2 \dcdot \dfrac{\rho -1}{2}$ ist (andernfalls vertauschen wir $\lambda$ und $\mu$). Dann ist
\begin{align*}
  \overline{\alpha}_\mu & =  \overline{a}_\mu c_{\mu+1} \, c_{\mu+2}
 \dcdot  c_{\mu+\frac{\rho -1}{2}},\\
  \overline{\alpha}_{\mu+\nu} & =  \overline{a}_{\mu+\nu} \, c_{\mu+\nu+1}
 \dcdot  c_{\mu+\nu+\frac{\rho -1}{2}}.
\end{align*}
Da die Zahl $\mu + \nu$ in der Reihe $\mu+1 \dcdot \mu + \dfrac{\rho -1}{2}$  vorkommt, so können wir $\overline{\alpha}_\mu$ zerlegen in
\[
\overline{\alpha}_\mu = \left( \overline{a}_\mu \, c_{\mu+1} \dcdot  c_{\mu+\nu-1\vphantom{\frac{1}{2}}} \right)
\left( c_{\mu+\nu} \, c_{\mu+\nu+1} \dcdot c_{\mu+\frac{\rho -1}{2}} \right),
\]
$\overline{\alpha}_{\mu+\nu}$ in:
\[
\overline{\alpha}_{\mu+\nu} = \left( \overline{a}_{\mu+\nu} \,
c_{\mu+\nu+ 1} \dcdot  c_{\mu+\frac{\rho -1}{2}} \right) \cdot
                          \left( c_{\mu+\frac{\rho +1}{2}} \dcdot
c_{\mu+\nu+\frac{\rho -1}{2}} \right).
\]
Wir erhalten also, da sich $\overline{a}_{\mu+\nu}$ mit $c_{\mu+\nu}$ zu $\overline{b}_{\mu+\nu}$ ergänzt:
\[
  \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu} =
 \overline{a}_\mu \, \overline{b}_{\mu+\nu} \,  c_{\mu+1} \dcdot
 c_{\mu+\nu-1} \, c_{\mu+\frac{\rho +1}{2}} \dcdot
 c_{\mu+\nu+\frac{\rho -1}{2}}.
\]
Dieser Index ist in seiner reducirten Form, und enthält $2 \nu-1$ Grössen $c$. Es ist also $\overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$ ungrade. Bildet man endlich $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$, so heben sich diese $2\nu-1$ Grössen $c$ fort, und $c_\mu, \, c_{\mu+\nu}$ ergänzen sich mit $\overline{a}_\mu \, \overline{b}_{\mu+\nu}$ zu $\overline{b}_\mu \, \overline{a}_{\mu+\nu}$. Der reducirte Ausdruck von $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$ enthält also $\rho-(2 \nu-1)-2$ Grössen $c$; mithin ist $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$  ein grader Index.

Bezeichnen wir jetzt die Indices $\alpha_1,\, \alpha_2\, \dcdot \, \alpha_\rho,\, \beta_1,\, \beta_2\, \dcdot \, \beta_\rho$ in irgend einer Reihenfolge durch $m_1,\, m_2 \dcdot m_{2\rho}$, und $\gamma$ durch $m$, so ist, wie wir bewiesen haben:
\begin{gather*}
m \text{ ungrade. } m_\kappa m_\lambda \text{ ungrade. } m m_\kappa m_\lambda \text{ grade } \\
(\kappa < \lambda).
\end{gather*}
\begin{align*}
m_\kappa \text{ und } m m_\kappa \text{ grade für } \rho &\equiv 1\bmod 4, \\
\text{ ungrade für } \rho &\equiv 3\bmod 4.
\end{align*}
$m_1,\, m_2 \dcdot m_{2\rho}$ ist, wie aus \FR{14-25}{(24)}\Sic{19} hervorgeht, ein vollständiges System primitiver Indices, und
\[
m =   m_1 m_2 \dcdot m_{2\rho}.
\]
Wir bezeichnen nun in dem ersten Fall $\rho \equiv 1 \bmod 4$
\[
  m,\, m_1,\, m_2 \dcdot m_{2\rho}
\]
in irgend einer Reihenfolge durch die Zahlen:
\[
  1,\, 2,\, 3 \dcdot 2\rho+1
\]
und setzen ausserdem $m=\epsilon$. Dann ist \Pg{16}
\begin{align*}
&\epsilon  \text{ ungrade}, \\
&\epsilon \kappa   \text{ grade }  (\kappa = 1,\, 2 \dcdot 2\rho +1), \\
&\epsilon \kappa \lambda \text{ grade }  (\kappa, \lambda = 1,\, 2 \dcdot 2\rho + 1; \,
    \kappa\lessgtr \lambda).
\end{align*}
In dem zweiten Falle $\rho \equiv 3 \bmod 4$  bezeichnen wir ebenfalls die Indices
\[ m,\, m_1,\, m_2 \dcdot m_{2\rho}\]
durch die Zahlen
\[ 1,\, 2,\, 3 \dcdot 2\rho+1,\]
setzen aber $\epsilon = 0$. Dann ist
\begin{align*}
&\epsilon \text{ grade}, \\
&\epsilon \kappa \text{ ungrade }(\kappa = 1,\, 2 \dcdot 2\rho +1),\\
&\epsilon \kappa\lambda    \text{ ungrade }(\kappa, \lambda = 1,\, 2 \dcdot 2\rho+1; \,
    \kappa\lessgtr \lambda).
\end{align*}

Nehmen wir jetzt an, dass $\rho$  eine grade Zahl ist; dann setzen wir $\rho = \rho' + 1$ und bilden aus  $a_1,\,a_2\dcdot a_{\rho'}$, $b_1,\,b_2\dcdot b_{\rho'}$ die Grössen $m,\, m_1,\, m_2 \dcdot\, m_{2\rho'}$.  Wir haben jetzt wieder die Fälle zu unterscheiden: $\rho\equiv 2 \bmod 4$, und $\rho\equiv  0 \bmod 4$; oder $\rho' \equiv 1 \bmod 4$  und $\rho' \equiv 3 \bmod 4$.

Im ersten Falle $\rho \equiv 2 \bmod 4$  bezeichnen wir mit
\[ 1,\, 2,\, 3 \dcdot  2\rho + 1\]
die Indices
\[ m_1,\, m_2\dcdot m_{2\rho'}; \quad ma_{\rho}, mb_{\rho}, mc_{\rho},\]
und setzen ausserdem
\[c_{\rho} =\epsilon.\]

Dann ist  $\epsilon$ ungrade. $\epsilon \kappa$  ist ebenfalls ungrade für $\kappa=1,\, 2  \dcdot 2 \rho +1$. Denn da  $m_{\kappa}$ grade ist, und weder $a_{\rho}$, noch $b_{\rho}$, noch $c_{\rho}$ enthält, so ist $c_{\rho}m_{\kappa}$  ungrade; ferner, da $m$ ungrade ist, und $a_{\rho},\, b_{\rho},\, c_{\rho}$ nicht enthält, so ist auch $c_{\rho}ma_{\rho}=mb_{\rho}$,  $c_{\rho}mb_{\rho}=ma_{\rho}$, $c_{\rho}m c_{\rho}=m$ ungrade. Ferner ist $\epsilon \kappa \lambda$ stets grade. Denn da $m_{\kappa} m_{\lambda}$ ungrade ist, so ist $c_{\rho}m_{\kappa} m_{\lambda}$ grade; da $mm_{\kappa}$  grade ist, so sind auch $c_{\rho} m a_{\rho} m_{\kappa}=b_{\rho}m m_{\kappa}$, $c_{\rho}m b_{\rho} m_{\kappa}=a_{\rho} m m_{\kappa}$, und $c_{\rho}mc_{\rho}m_{\kappa}=m m_{\kappa}$ grade. Endlich ist $c_{\rho}ma_{\rho}mb_{\rho}=0$, $c_{\rho}ma_{\rho}mc_{\rho}=b_{\rho}$, $c_{\rho}mb_{\rho}mc_{\rho}=a_{\rho}$; also auch diese Indices sind grade. Demnach ist für diesen Fall:
\begin{align*}
&\epsilon \text{ ungrade}, \\
&\epsilon \kappa \text{ ungrade }(\kappa = 1,\, 2 \dcdot 2\rho +1),\\
&\epsilon \kappa\lambda    \text{ grade }(\kappa, \lambda = 1,\, 2 \dcdot 2\rho+1; \,
    \kappa\lessgtr \lambda).
\end{align*}

Es bleibt  noch der Fall übrig: $\rho\equiv 0$ oder $\rho'\equiv 3\bmod 4$. In diesem setzen wir $\epsilon=0$, und bezeichnen mit $1,\, 2 \dcdot 2\rho+1 $ die Indices:
\[
c_{\rho}m,\, c_{\rho}m_1,\, c_{\rho}m_2 \dcdot c_{\rho}m_{2\rho'}; \
    a_{\rho},\, b_{\rho}.
\]
Diese sind sämmtlich grade, da $m,\, m_1 \dcdot m_{2\rho'}$ ungrade sind. Die Combinationen  je zweier verschiedenen sind aber ungrade. Denn erstens \Pg{17} ist offenbar $a_{\rho} b_{\rho} = c_{\rho}$ ungrade. Wenn wir zweitens $a_{\rho}$ und $b_{\rho}$ mit den übrigen combiniren, so erhalten wir
\[
b_{\rho} m,\, b_{\rho} m_1\text{ etc.};\qquad a_{\rho} m,\, a_{\rho} m_1 \text{ etc.}
\]
Diese sind ungrade, da $m, m_1$ etc.\ ungerade sind. Combiniren wir drittens die Grössen $c_{\rho} m,\, c_{\rho} m_1\dcdot c_{\rho} m_{2\rho'}$ unter einander, so erhalten wir:
\[
mm_1,\, mm_2,\text{ etc.}\qquad m_1m_2,\, m_1m_3,\, m_2m_3\,\cdot\,\cdot
\]
Dass diese ungrade sind, haben wir schon bei Erörterung des Falles $\rho \equiv 3\bmod 4$ gesehen. Wir erhalten also:
\begin{align*}
&\epsilon \text{ grade},\\
&\epsilon\kappa \text{ grade }(\kappa = 1,\, 2\dcdot2\rho + 1),\\
&\epsilon\kappa\lambda \text{ ungrade }(\kappa,\, \lambda = 1,\, 2\dcdot2\rho + 1;\,
    \kappa\lessgtr\lambda).
\end{align*}
Wir bezeichnen jetzt, wenn $n$ ein beliebiger Index ist, mit $[n]$ eine Grösse, welche $= 0$ oder $1$ ist, je nachdem $n$ ein grader oder ungrader Index ist. Diese Grösse wird dargestellt durch die Summe:
\[
[n]\equiv \sum^{\rho}_{\alpha = 1}(\epsilon^n_{\alpha}\delta^n_{\alpha})\bmod 2.
\]
Es handelt sich jetzt darum, wenn $a$ ein Index ist, der durch eine bestimmte Anzahl $k$ von einander verschiedener Indices der Reihe $1,\, 2\,\cdot \,\cdot\, 2\rho + 1$ ausgedrückt ist, den Werth von [$\epsilon a$] zu finden. Hierzu ist ein \Example{33}Hülfssatz nöthig.

Es seien $l,\, m,\, n$ drei beliebige Indices; dann ist
\[
[lmn]\equiv\sum^{\rho}_{\alpha=1}
    \left[\epsilon^{lmn}_{\alpha}\delta^{lmn}_{\alpha}\right]\bmod 2,
\]
oder, da
\begin{align*}
\epsilon^{lmn}_{\alpha}&\equiv\epsilon^l_{\alpha} + \epsilon^m_{\alpha}+\epsilon^n_{\alpha}\bmod 2,\\
\delta^{lmn}_{\alpha}&\equiv\delta^l_{\alpha} + \delta^m_{\alpha}+\delta^n_{\alpha}\bmod 2,\\
[lmn]&\equiv\sum^{\rho}_{\alpha=1}\left[\left(\epsilon^n_{\alpha}
 + \epsilon^m_{\alpha}\Sic{20} + \epsilon^n_{\alpha}\right)
\left(\delta^l_{\alpha} + \delta^m_{\alpha} + \delta^n_{\alpha}\right)\right].
\end{align*}
Diese Summe kann in folgender Weise geschrieben werden:
\begin{align*}
&\sum^{\rho}_{\alpha=1}\left[
\left(\epsilon^m_{\alpha}+\epsilon^n_{\alpha}\right)
\left(\delta^m_{\alpha}+\delta^n_{\alpha}\right) +
\left(\epsilon^n_{\alpha}+\epsilon^l_{\alpha}\right)
\left(\delta^n_{\alpha}+\delta^l_{\alpha}\right) +
\left(\epsilon^l_{\alpha}+\epsilon^m_{\alpha}\right)
\left(\delta^l_{\alpha}+\delta^m_{\alpha}\right)\right] \\
 - &\sum^{\rho}_{\alpha=1}\left[
\epsilon^l_{\alpha}\delta^l\Sic{21}
+ \epsilon^m_{\alpha}\delta^m_{\alpha} +
\epsilon^n_{\alpha}\delta^n_{\alpha}\right].
\end{align*}
Mithin ist
\[
[lmn]\equiv[mn]+[nl]+[lm]+[l]+[m]+[n]\bmod 2.
\]

\Pg{18} Es sei nun $a$ ein Index, der durch eine Combination von $k$ verschiedenen Indices der Reihe $1,\, 2 \dcdot 2\rho + 1$ entsteht. Zwei dieser in $a$ vorkommenden Indices seien $\kappa$, $\lambda$; dann ist $a = \kappa \lambda a'$, wo $a'$ zwei Indices weniger enthält. Es ist nun, wenn man in der letzten Formel $l = \epsilon a',\, m = \kappa,\, n = \lambda$ setzt:
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right] + \left( \kappa \lambda \right)\Sic{22}
 + \left[ \epsilon a'  \right] + \left[ \kappa \right]
 + \left[ \lambda \right].
\]
Gleichzeitig ist aber
\[
 \left[ \epsilon \kappa \lambda \right]  \equiv
  \left[ \epsilon \kappa \right] + \left[ \epsilon \lambda \right]
 + \left[ \kappa \lambda \right] + \left[ \epsilon \right]
 + \left[ \kappa \right] + \left[ \lambda \right].
\]
Mithin
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right]
 + \left[ \epsilon a' \right]
 + \left[ \epsilon \kappa \lambda \right]
 + \left[ \epsilon \kappa \right]
 + \left[ \epsilon \lambda \right] + \left[ \epsilon \right].
\]
Nun ist in allen vier Fällen $ \epsilon \kappa \lambda $ grade, wenn $\epsilon$ ungrade ist, und umgekehrt; ferner $\epsilon \kappa,\, \epsilon \lambda $ gleichzeitig grade oder ungrade; daher ist
\[
 \left[ \epsilon \kappa \lambda \right]
 + \left[ \epsilon \kappa \right]
 + \left[ \epsilon \lambda \right] + \left[ \epsilon \right]  \equiv  1 \bmod 2;
\]
mithin
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right]
 + \left[ \epsilon a' \right] + 1.
\]
Wenn wir nun bewiesen haben, dass für alle Combinationen $a'$ von der Ordnung $k-2$, $\left[ \epsilon a' \right]$ denselben Werth hat, und dass dasselbe gilt für alle Combinationen $a'\kappa$, $a'\lambda$ etc.\ von der Ordnung $k-1$, so geht aus dieser Formel hervor, dass auch für alle Combinationen $a$ von der Ordnung $k$  $\left[ \epsilon a \right]$ denselben Werth hat; und zwar ist dieser Werth entgegengesetzt dem von $\left[\epsilon a'\right]$. Es hat also, wenn $\kappa$, $\lambda$, $\mu$, $\nu$ etc.\ irgend welche verschiedene Indices der Reihe
\[
  1,\, 2,\, \dcdot 2\rho + 1
\]
sind, $\left[ \epsilon \kappa \lambda \mu \right]$ den entgegengesetzten Werth von $\left[ \epsilon \kappa \right], \left[ \epsilon \kappa \lambda \mu \nu \right]$ den entgegengesetzten Werth von $\left[ \epsilon \kappa \lambda \right]$ und denselben wie $\left[ \epsilon \right]$, u.~s.~f.\ Mit Hülfe dieses Resultats ergiebt nun die Betrachtung der vier verschiedenen Fälle, dass $\epsilon a$ ein grader Index ist, wenn $a$ durch eine Combination von $\rho$ oder $\rho + 1$ verschiedenen primitiven Indices entsteht. Daraus geht sofort hervor, dass $\epsilon a$ ein grader Index ist, wenn die Anzahl $k$ der Glieder, aus denen $a$ besteht, $\equiv \rho$ oder $\equiv \rho +1 \bmod 4$ ist, dagegen ein ungrader, wenn $k \equiv \rho - 1$ oder $ \equiv \rho + 2 \bmod 4$ ist. Somit ist folgender Satz bewiesen:

II. \quad \emph{Es ist möglich, ein System primitiver Indices
\[
  1,\, 2,\, 3 \dcdot 2\rho + 1
\]
und einen ausgezeichneten $\epsilon$ so zu wählen, dass $\epsilon a$ ein grader Index ist, wenn die Anzahl der primitiven Indices, aus denen a zusammengesetzt ist, $\equiv \rho$ oder $\equiv \rho + 1 \bmod 4$ ist, dagegen ein ungrader, wenn diese Anzahl $\equiv \rho + 2$ oder $\equiv \rho - 1 \bmod 4$ ist.}

Durch die Combination aller primitiven Indices geht, wie alle vier Fälle zeigen, der Index $0$ hervor. Demnach kann jeder Index auf zweifache \Pg{19} Weise in der Form $\epsilon a$ dargestellt werden: $m = \epsilon a$, und $m = \epsilon a'$. In $a$ und $a'$ zusammen sind dann alle $2\rho +1$ Indices enthalten; daher enthält die eine Combination stets weniger als $\rho + 1$, die andere stets mehr als $\rho$ Glieder, die eine Combination eine grade Anzahl, die andere eine ungrade.

\Sect{1-5}{§~5.}{}{§ 5 [Das Additionstheorem]}

Wir wählen für $\rho = 3$ ein System primitiver Indices
\[
  1,\, 2,\, 3 \dldot 7
\]
in der Art, wie im vorigen \S\ angegeben wurde, indem wir $\epsilon = 0$ annehmen (diese Indices bezeichnen wir zum Unterschiede von den allgemeinen durch griechische Buchstaben). Es lassen sich dann alle $64$ Indices durch die $64$ Combinationen $0$, $\kappa$, $\kappa \lambda$, $\kappa \lambda \mu$ darstellen, und zwar sind durch die $28$ Combinationen $\kappa$ und $\kappa \lambda$ die ungraden, durch die $36$ Combinationen $0$ und $\kappa \lambda \mu$ die graden dargestellt. Indessen kann auch jeder Index durch eine höhere Combination ausgedrückt werden; es ist nämlich, wenn
\[
 \kappa,\, \lambda,\, \mu,\, \alpha,\, \beta,\, \gamma,\, \delta
\]
die Indices $1,\, 2 \dcdot 7$ in irgend einer Reihenfolge bedeuten:
\[
0 = \kappa \lambda \mu \alpha \beta \gamma \delta,\
  \kappa = \lambda \mu \alpha \beta \gamma \delta,\
  \kappa \lambda = \mu \alpha \beta \gamma \delta,\
  \kappa \lambda \mu = \alpha \beta \gamma \delta.
\]

Es seien jetzt $u$, $u'$, $u''$ drei unabhängige Veränderliche, $v$, $v'$, $v''$ und $w$, $w'$, $w''$ zwei constante Werthsysteme derselben, und $k$, $l$, $m$ drei beliebige Indices. Alsdann erhalten wir, wenn wir in dem Ausdruck
\[
 \, \Theta \bigl(u+v,\, u'+v',\, u''+v'';\,
\tfrac{1}{2}\delta^{k\alpha},\, \tfrac{1}{2}\epsilon^{k\alpha}\bigr)
\, \Theta \bigl(u-v,\, u'-v',\, u''-v'';\,
\tfrac{1}{2}\delta^{l\alpha}, \tfrac{1}{2}\epsilon^{l\alpha}\bigr)
\]
$\alpha = 0,\, 1,\, 2 \dcdot 7$ setzen, $8$ Theta-Functionen zweiten Grades mit der Charakteristik $(\tfrac{1}{2}\delta^{kl}$, $\tfrac{1}{2}\epsilon^{kl})$. Eine ebensolche Function ist
\[
 \Theta \left(u+w,\, u'+w',\, u''+w'';
  \tfrac{1}{2}\delta^{km}, \tfrac{1}{2}\epsilon^{km}\right)
 \, \Theta \left(u-w,\, u'-w',\, u''-w'';
  \tfrac{1}{2}\delta^{lm}, \epsilon^{lm}\Sic{23}\right).
\]
Zwischen diesen $2^{\rho} + 1$ Ausdrücken muss, dem Satz~(\Go{\Here-th-I}{I.}) zufolge, eine lineare homogene Gleichung bestehen:
\begin{gather*}
 f\, \Theta \left(u + w \cdots;
   \tfrac{1}{2}\delta^{km}, \tfrac{1}{2}\epsilon^{km}\right)\
 \, \Theta \left(u - w \cdots;
   \tfrac{1}{2}\delta^{lm}, \tfrac{1}{2}\epsilon^{lm}\right)   \\
  = \sum_{\alpha=0}^7 \left[ f_{\alpha}
 \, \Theta \left(u + v \cdots;
\tfrac{1}{2}\delta^{k\alpha}, \tfrac{1}{2}{}^{k\alpha}\Sic{24}\right)\
 \, \Theta \left(u - v \cdots;
\tfrac{1}{2}\delta^{l\alpha}, \tfrac{1}{2}\epsilon^{l\alpha}\right) \right],
\end{gather*}
deren Coefficienten $f,\, f_0,\, f_1 \dcdot f_7$ von $u,\, u',\, u''$ unabhängig sind. Um diese zu bestimmen, verfahren wir so:

Es sei $\beta$ irgend einer der Indices $0,\, 1,\, 2 \dcdot 7$. Wir vermehren dann die Variabeln um dasjenige halbe Periodensystem, welches zu dem Index $l\beta$ gehört. Multipliciren wir dann noch die gefundene Gleichung mit dem Factor
\[
  e^{-2\eta (u_1 \dcdot) l\beta\Sic{25}},
\]
so ergiebt sich, vermöge Formel~\FR{13-23}{(23)}: \Pg{20}
\begin{align*}
&i^{l\beta;\, km+l\beta;\, lm}f\, \Theta (u+w\dcdot;\, \tfrac{1}{2}\delta^{klm\beta},\, \tfrac{1}{2}\epsilon^{klm\beta})
\, \Theta (u-w\dcdot;\, \tfrac{1}{2}\delta^{m\beta},\, \tfrac{1}{2}\epsilon^{m\beta})\\
=& \sum^{7}_{\alpha=0}[i^{l\beta;\, k\alpha+l\beta;\, l\alpha}f_{\alpha}
\, \Theta (u+v\dcdot;\, \tfrac{1}{2}\delta^{kl\alpha\beta},
\tfrac{1}{2}\epsilon^{kl\alpha\beta}) \, \Theta (u-v\dcdot;\, \tfrac{1}{2}\delta^{\alpha\beta};\, \tfrac{1}{2}\epsilon^{\alpha\beta})].
\end{align*}
Jetzt setzen wir $u=v$, $u' = v'$, $u'' = v''$; dann verwandelt sich die rechte Seite dieser Gleichung in:
\[
\sum^{7}_{\alpha=0}[i^{l\beta;\, k\alpha+l\beta;\, l\alpha}f_{\alpha}
\, \Theta (2v,\, 2v',\, 2v'';\, \tfrac{1}{2}\delta^{kl\alpha\beta},\, \tfrac{1}{2}\epsilon^{kl\alpha\beta})
\, \Theta (0,\, 0,\, 0;\, \tfrac{1}{2}\delta^{\alpha\beta},\,
\tfrac{1}{2}\epsilon^{\alpha\beta})].
\]
Es ist aber $\alpha\beta$ ein ungrader Index, wenn nicht $\alpha = \beta$ ist; daher:
\[
\Theta (0,\, 0,\, 0;\, \tfrac{1}{2}\delta^{\alpha\beta},\, \tfrac{1}{2}\epsilon^{\alpha\beta})=
\begin{cases}
0, \text{ wenn }\alpha\lessgtr\beta,\\
\, \Theta (0,\, 0,\, 0;\, 0,\, 0) \text{ wenn }\alpha = \beta.
\end{cases}
\]
Wir erhalten daher, wenn wir die Constante
\[
\, \Theta (0,\, 0,\, 0;\, 0,\, 0)\text{ mit }c_0
\]
bezeichnen:
\begin{align*}
i^{l\beta;\, km+l\beta;\, lm-l\beta;\, k\beta-l\beta;\, l\beta}&f\, \Theta (v+w\dcdot;\, \tfrac{1}{2}\delta^{klm\beta},\, \tfrac{1}{2}
\epsilon^{klm\beta})\, \Theta (v-w\dcdot;\, \tfrac{1}{2}\delta^{m\beta},\, \tfrac{1}{2}\epsilon^{m\beta})\\
= &f_{\beta}c_0\, \Theta (2v,\, 2v',\,  2v'';\, \tfrac{1}{2}\delta^{kl},\, \tfrac{1}{2}\epsilon^{kl}).
\end{align*}
Hierdurch sind die Coefficienten bestimmt, und es ergiebt sich die Gleichung:
\FA{20-26}\begin{multline*}
\tag{26}
c_0\, \Theta (2v\dcdot;\tfrac{1}{2}\delta^{kl},\tfrac{1}{2}\epsilon^{kl})
\, \Theta (u+w\dcdot;\tfrac{1}{2}\delta^{km},\tfrac{1}{2}\epsilon^{km})
\, \Theta (u-w\dcdot;\tfrac{1}{2}\delta^{lm},\tfrac{1}{2}\epsilon^{lm})
 \\
= \sum^{7}_{\alpha=0}[i^{[k\alpha,l\alpha,m\alpha]}
\, \Theta (v+w\dcdot;\tfrac{1}{2}\delta^{klm\alpha},\tfrac{1}{2}\epsilon^{klm\alpha})
\, \Theta (v-w\dcdot;\tfrac{1}{2}\delta^{m\alpha},\tfrac{1}{2}\epsilon^{m\alpha})\\
×
\, \Theta (u+v\dcdot;\tfrac{1}{2}\delta^{k\alpha},\tfrac{1}{2}\epsilon^{k\alpha})
\, \Theta (u-v\dcdot;\tfrac{1}{2}\delta^{l\alpha},\tfrac{1}{2}\epsilon^{l\alpha})],
\end{multline*}
wo
\[
[k,\, l,\, m] = l;\, km + l;\, lm - l;\, k-l;\, l
\]
ist. Es ist nun zufolge \FR{13-24}{(24)}:
\begin{align*}
l;\, km &= \sum\ [ - \epsilon^{l}\delta^{km} + \epsilon^{klm}(\delta^l + \delta^{km} - \delta^{klm})],\\
l;\, lm &= \sum\ [ - \epsilon^{l}\delta^{lm} + \epsilon^{m}(\delta^l + \delta^{lm} - \delta^{m})],\\
l;\, k  &= \sum\ [ - \epsilon^{l}\delta^{k} + \epsilon^{kl}(\delta^l + \delta^{k} - \delta^{kl})],\\
l;\, l  &= \sum\ [ - \epsilon^{l}\delta^{l}].
\end{align*}
Daraus ergiebt sich:
\FA{20-27}\begin{align*}
\tag{27}
[k,\, l,\, m] &= \sum[\epsilon^{l} ( - \delta^{km} - \delta^{lm} + \delta^{k} + \delta^{l}) +
\epsilon^{klm}( \delta^{l} +  \delta^{km} -  \delta^{klm})\\
& \qquad \qquad + \epsilon^{m}( \delta^{l} +  \delta^{lm} -  \delta^{m}) - \epsilon^{kl}( \delta^{l} +  \delta^{k} - \delta^{kl})].
\end{align*}
In diesem Ausdruck ist jedes $\epsilon$ mit einer graden Zahl multiplicirt. Da wir nun $[k,\, l,\, m]$ nur modulo $4$ zu betrachten haben, so können wir $\epsilon^{l},\, \epsilon^{klm},\, \epsilon^{m},\, \epsilon^{kl}$ ersetzen durch andere Werthe, die ihnen modulo $2$ congruent sind. \Pg{21}

Wir denken uns die drei Indices $k, l, m$ dargestellt durch Combinationen von einander verschiedener primitiver Indices:
\FA{21-28}\[
\tag{28}
 k = \kappa_1\kappa_2 \dcdot, \quad l = \lambda_1\lambda_2\dcdot, \quad m
 = \mu_1\mu_2\dcdot,
\]
und zwar wählen wir, da dies auf zweifache Weise geschehen kann, stets diejenige Darstellung, die aus einer graden Anzahl von Gliedern besteht. Es sei nun $n$ der Complex derjenigen primitiven Indices, die in allen drei Ausdrücken von $k$, $l$, $m$ gleichzeitig enthalten sind. Alsdann können wir setzen:
\[
k = nk',\, \quad l = nl',\, \quad m = nm';
\]
und es giebt jetzt keinen primitiven Index, der in $k'$, $l'$, $m'$ gleichzeitig enthalten wäre. Es sei ferner $p$ der Complex derjenigen Indices, die in $l'$ und $m'$ gleichzeitig enthalten sind; $q$ derer, die in $m'$ und $k'$, $r$ derjenigen, die in $k'$ und $l'$ gleichzeitig vorkommen. Dadurch dass wir diese absondern, zerfällt jeder der drei Ausdrücke \FR{21-28}{(28)} in vier Theile
\FA{21-29}\[
\tag{29}
k = nqrs, \quad l = nrpt, \quad m = npqu.
\]
$n$, $p$, $q$, $r$, $s$, $t$, $u$ sind dann sieben verschiedene Complexe, und so beschaffen, dass ein primitiver Index, der in einem derselben vorkommt, in keinem der übrigen enthalten ist. Wenn wir jetzt die Indices $k$, $l$, $m$ zusammensetzen, so erhalten wir:
\FA{21-30}\[
\tag{30}
lm = qrtu, \quad mk = rpus, \quad kl = pqst, \quad klm = nstu.
\]
Diese Indices sind hierdurch gleichfalls dargestellt als Combinationen von einander verschiedener primitiver Indices, und zwar müssen diese Darstellungen, da immer eine grade Anzahl von Gliedern fortgefallen ist, wiederum jede aus einer graden Anzahl von Gliedern bestehen. Wir führen jetzt folgende Definition ein:

Es sei $k$ ein beliebiger Index. Diesen \Example{59}stellen wir dar durch eine grade Anzahl von einander verschiedener primitiver Indices (was nur auf eine Weise möglich ist), und bezeichnen durch $\sigma^k$ die Summe:
\[
\sigma^k = \sigma^{\kappa_1}+\sigma^{\kappa_2}\Sic{26}+ \text{ etc.,}
\]
ausgedehnt über alle Indices $\kappa_1$, $\kappa_2$, etc., die in dem Ausdruck von $k$ enthalten sind. Da nun offenbar $\sigma^k\equiv\epsilon^k \bmod 2$, so können wir in dem Ausdruck \FR{20-27}{(27)} die Grössen $\epsilon$ durch diese $\sigma$ ersetzen. Indem wir dann diejenigen Glieder zusammenfassen, die mit derselben Grösse $\delta$ multiplicirt sind, erhalten wir:
\FA{21-31}\begin{gather*}
\tag{31}
[k, l, m] \equiv \sum [ -\delta^k(\sigma^{kl} - \sigma^l) - \delta^l (\sigma^{kl}
 - \sigma^l - \sigma^{klm} - \sigma^m) - \delta^m \sigma^m \\
 +\,  \delta^{lm} (\sigma^m - \sigma^l) + \delta^{km} (\sigma^{klm} - \sigma^l)
 + \delta^{kl} \sigma^{kl} -\delta^{klm} \sigma^{klm} ] \bmod 4.
\end{gather*}
Da nun die in $l$ enthaltenen primitiven Indices in vier Gruppen $n$, $r$, $p$, $t$ zerfallen, so zerfällt die über diese Indices ausgedehnte Summe in \Pg{22} vier Partialsummen, die diesen Gruppen entsprechen: \textit{N, R, P, T}. Es ist also
\begin{align*}
  \sigma^{kl} = P + Q + S + T,\\
  \sigma^l = N + R + P + T.
\end{align*}
Folglich
\[
  \sigma^{kl} - \sigma^l  = Q + S - N - R.
\]
Da aber
\[
  Q + S + N + R = \sigma^k
\]
ist, so folgt:
\[
  \sigma^{kl} - \sigma^l =  \sigma^k - 2(N + R).
\]
Nun ist aber
\[
  N + R  \equiv  \epsilon^n + \epsilon^r  \equiv  \epsilon^{nr} \bmod 2;
\]
mithin ergiebt sich:
\[
 \sigma^{kl}- \sigma^l  \equiv  \sigma^k + 2\epsilon^{nr} \bmod 4.
\]
Auf dieselbe Weise finden wir:
\begin{align*}
 \sigma^{kl} - \sigma^l - \sigma^{klm} - \sigma^m
               & \equiv \sigma^p + 2\epsilon^{rptu}\Sic{27} \bmod 4, \\
 \sigma^m - \sigma^l
               & \equiv  \sigma^{lm} + 2\epsilon^{rt} \bmod 4,\\
 \sigma^{klm} - \sigma^l
               & \equiv  \sigma^{km} + 2\epsilon^{rp} \bmod 4.
\end{align*}
Setzen wir diese vier Ausdrücke in die Gleichung~\FR{21-31}{(31)} ein, so zerfällt der Ausdruck auf der rechten Seite in zwei Theile:
\FA{22-32}\[
\tag{32}
    \left[ k, l, m \right]
 \equiv \left[ (k, l, m) \right] + 2(k, l, m) \bmod 4,
\]
von denen der erste
\[
 \left[ (k, l, m) \right] = \sum\left[
 -\delta^k \sigma^k - \delta^l \sigma^l - \delta^m \sigma^m
 + \delta^{lm} \sigma^{lm} + \delta^{mk} \sigma^{mk}
 + \delta^{kl} \sigma^{kl} - \delta^{klm} \sigma^{klm} \right]
\]
ist, während
\[
 (k, l, m) = \sum \left[
 \epsilon^{nr} \delta^{k} + \epsilon^{rptu} \delta^{l}
+\epsilon^{rt} \delta^{lm} + \epsilon^{rp} \delta^{km} \right].
\]
In dem ersten Ausdruck führen wir die Bezeichnung ein:
\FA{22-33}\[
\tag{33}
  \sum\left[ \delta^k \sigma^k\right] = (k).
\]
Dann ist
\FA{22-34}\[
\tag{34}
 \left[( k, l, m )\right] = -(k) - (l) - (m)
                           + (lm) + (mk) + (kl) -(klm).
\]

Den zweiten Ausdruck brauchen wir nur modulo $2$ zu betrachten. Wir können deshalb $\delta^{km}$ ersetzen durch $\delta^k + \delta^m$, $\delta^{lm}$ durch $\delta^l + \delta^m$. So erhalten wir:
\[
 (k, l, m)  \equiv  \sum\left[
   (\epsilon^{nr} + \epsilon^{rp})\delta^k
 + (\epsilon^{rptu} + \epsilon^{rt})\delta^l
 + (\epsilon^{rt} + \epsilon^{rp})\delta^m \right] \bmod 2.
\]
Nun ist
\[
\epsilon^{nr} + \epsilon^{rp} \equiv \epsilon^{np}, \quad
\epsilon^{rptu} +\epsilon^{rt} \equiv \epsilon^{pu}, \quad
\epsilon^{rt} + \epsilon^{rp} \equiv \epsilon^{pt} \bmod 2.
\]
Folglich:
\[
 (k, l, m)  \equiv  \sum\left[
   \epsilon^{np}\delta^k
 + \epsilon^{pu}\delta^l
 + \epsilon^{pt}\delta^m \right] \bmod 2.
\]
\Pg{23} Wir setzen jetzt
\[
np = K, \quad nq = L, \quad nr = M.
\]
Dann bedeutet $K$ den \Example{28}grössten gemeinsamen Theiler der Ausdrücke von $l$ und $m$, $L$ von $m$ und $k$, $M$ von $k$ und $l$. Es ist dann
\[
pu = Lm, \quad pt = lM;
\]
mithin
\[
(k,\, l,\, m) \equiv \sum [\epsilon^K \delta^k  + \epsilon^{Lm}\delta^l +
\epsilon^{Ml}\delta^m] \bmod 2.
\]

Wir führen auch hier eine abkürzende Bezeichnung ein, die in der Folge beibehalten werden wird. Es seien $a$, $b$ zwei beliebige Indices; dann setzen wir:
\FA{23-35}\[
\tag{35}
\sum[\epsilon^a \delta^b]\equiv a\mid b \bmod 2.
\]
Dieses Zeichen ist also nur modulo $2$ definirt. Danach ist:
\FA{23-36}\[
\tag{36}
(k,\,l,\,m)\equiv K\mid k + Lm \mid l + Ml \mid m \bmod 2.
\]
Wir haben somit gefunden:
\FA{23-37}\[
\tag{37}
i^{[k\alpha,\, l\alpha,\, m\alpha]}
= \frac{i^{-(k\alpha)}i^{-(l\alpha)}i^{-(m\alpha)}i^{-(klm\alpha)}}
{i^{-(kl)}i^{-(km)}i^{-(lm)}} (-1)^{(k\alpha,\, la,\, m\alpha)}\Sic{28}.
\]
Diesen Ausdruck führen wir in die Gleichung~\FR{20-26}{(26)} ein, setzen aber vorher folgende Definition fest: Es sei $a$ ein beliebiger Index; dann bezeichnen wir mit $\Theta (u,\, u',\, u'')_{a}$ die Function
\[
i^{-(a)} \, \Theta (u,\, u',\, u'',\, \tfrac{1}{2}\delta^{a},\, \tfrac{1}{2}\epsilon^{a}) = \Theta (u,\, u',\, u'')_{a}.
\]
Alsdann nimmt diese Gleichung folgende Form an:
\FA{23-39}\begin{gather*}
\tag{39}
c_0\, \Theta (2v\dcdot)_{kl}\, \Theta (u+w\dcdot)_{km} \, \Theta (u-w\dcdot)_{lm}\\
 =\sum_{\alpha=0}^7[(-1)^{(k\alpha,la,ma)}\Sic{29}\, \Theta (v+w\dcdot)_{klm\alpha}
\, \Theta (v-w\dcdot)_{m\alpha} \, \Theta (u+v\dcdot)_{k\alpha}\, \Theta (u-v\dcdot)_{l\alpha}].
\end{gather*}
Dies ist das Additionstheorem der Theta-Functionen in einer sehr allgemeinen Fassung. Um das Vorzeichen $(-1)^{(k\alpha,l\alpha,ma)}\Sic{30}$ für irgend eine besondere Wahl der Indices $k$, $l$, $m$ zu bestimmen, hat  man folgendermassen zu verfahren: Es sind $k\alpha$, $l\alpha$, $m\alpha$ auszudrücken durch die primitiven Indices, und zwar ist jedesmal diejenige der beiden Darstellungen zu wählen, die eine grade Anzahl von Gliedern enthält. Alsdann sind von diesen Darstellungen die grössten gemeinsamen Theiler $K$ von $l\alpha$, $m\alpha$, $L$ von $m\alpha$, $k\alpha$, $M$ von $k\alpha$, $l\alpha$ abzusondern; dann ist
\FA{23-40}\[
\tag{40}
(-1)^{(k\alpha, la, ma)}\Sic{31} =
(-1)^{K \mid k\alpha+Lm\alpha \mid l\alpha+Ml\alpha \mid m\alpha}.
\]

Aus der Definition des Zeichens $a\mid b$ (Gl. \FR{23-35}{(35)}) geht hervor:\\ Da
\[
\epsilon^{b} + \epsilon^{c}\equiv \epsilon^{bc} \bmod 2,
\]
so ist \Pg{24}
\FA{24-41}\[
\tag{41}
bc \mid a \equiv  b \mid a + c \mid a.
\]
Ferner, da
\[
\delta^b + \delta^c \equiv \delta^{bc} \bmod 2,
\]
so ist
\FA{24-42}\[
\tag{42}
a \mid bc \equiv a \mid b + a \mid c.
\]
Endlich ist $a \mid a \equiv 0$ oder $1$, je nachdem $a$ ein grader oder ungrader Index ist. Aus den Eigenschaften \FR{24-41}{(41)} und \FR{24-42}{(42)} folgt:
\begin{align*}
ab \mid ab           &\equiv           ab \mid a +           ab \mid b,\\
ab \mid a\phantom{b} &\equiv \phantom{b}a \mid a + \phantom{a}b \mid a,\\
ab \mid b\phantom{a} &\equiv \phantom{b}a \mid b\, + \phantom{a}b \mid b.
\end{align*}
Mithin:
\[
ab \mid ab + a \mid a + b \mid b \equiv a \mid b + b \mid a.
\]
Daraus ergiebt sich, dass
\[
a \mid b \equiv  b \mid a
\]
ist, wenn von den drei Indices $a, b, ab$ alle oder nur einer grade ist; dagegen
\[
a \mid b \equiv 1 + b \mid a,
\]
wenn unter den Indices $a, b, ab$ nur zwei oder gar kein grader vorhanden ist. Ferner lehren diese Congruenzen, dass sich schliesslich $(-1)^{(k\alpha, l\alpha, m\alpha)}$ in ein Product der Zeichen
\[
(-1)^{\kappa \mid \lambda}\]
auflösen lassen muss, wo $\kappa$ und $\lambda$ Indices der Reihe $1,\, 2 \dcdot 2\rho + 1$ sind. Diese genügen, da $\kappa$, $\lambda$, und $\kappa\lambda$ ungrade Indices sind, den Bedingungen:
\FA{24-43}\begin{align*}
\tag{43}
(-1)^{\kappa \mid \kappa} &= -1,\\
\FArow{24-44}\tag{44}
(-1)^{\kappa \mid \lambda} &= -(-1)^{\lambda \mid \kappa}\quad (\kappa \lessgtr \lambda).
\end{align*}
Wegen dieser Eigenschaft dienen diese Vorzeichen im Wesentlichen dazu, \Example{5}alternirende Functionen mehrerer Indices in \Example{60}symmetrische zu verwandeln.

\Sect{1-6}{§~6.}{}{§ 6 [Die Nullwerthe der graden und die Anfangsglieder der ungraden Functionen]}

Es sei $a$ irgend ein grader Index; dann bezeichnen wir mit $c_a$ den Werth, den die Function $\Theta (u,\, u',\, u'')_a$ annimmt, wenn die drei Variabeln gleich Null gesetzt werden. Es giebt also $36$ Constanten $c_a$; die eine (schon früher definirte) $c_0$ und die 35 $c_{\kappa\lambda\mu}$. Wir setzen
\FA{24-45}\[
\tag{45}
\frac{c_{\kappa\lambda\mu}}{c_0} = e_{\kappa\lambda\mu}.
\]

Es sei jetzt $a$ ein ungrader Index; dann fängt die \Example{45}Entwickelung der Function $\Theta (u,\, u'$, $u'')_a$ nach aufsteigenden \Example{20}Dimensionen der Variabeln an mit einer linearen Function:
\FA{24-46}\[
\tag{46}
u_a = A_a u + B_a u' + C_a u''.
\]
\Pg{25} Es giebt $28$ ungrade Indices, die $7$ primitiven $\kappa$, und die $21$ zusammengesetzten $\kappa\lambda$; daher haben wir auch $28$ solche lineare Functionen $u_\kappa$ und $u_{\kappa\lambda}$. Es sind jetzt die Relationen aufzustellen, welche zwischen diesen Constanten $e_{\kappa\lambda\mu}$; $A_\kappa$, $B_\kappa$, $C_\kappa$; $A_{\kappa\lambda}$, $B_{\kappa\lambda}$, $C_{\kappa\lambda}$ bestehen; hierbei wird sich eine Darstellung dieser Grössen durch eine Anzahl von einander unabhängiger Parameter ergeben.

Wir setzen in der Gleichung~\FR{23-39}{(39)} die sechs Constanten $v$, $v'$, $v''$, $w$, $w'$, $w'' = 0$; bezeichnen wir dann die Function $\Theta (u,\, u',\, u'')_m$ kurz durch $\Theta _m$, so erhalten wir:
\FA{25-47}\[
\tag{47}
c_0c_{kl}\, \Theta _{km}\, \Theta _{lm} =
\sum_{\alpha=0}^{7}[(-1)^{(k\alpha,l\alpha,m\alpha)}c_{klm\alpha}c_{m\alpha}\, \Theta _{k\alpha}\, \Theta _{l\alpha}].
\]
Setzen wir hier noch $u,\, u',\, u'' = 0$, so erhalten wir die Gleichung zwischen den Parametern:
\FA{25-48}\[
c_0c_{kl}c_{km}c_{lm} =
\sum_{\alpha=0}^{7}[(-1)^{(k\alpha,l\alpha,m\alpha)}c_{k\alpha}c_{l\alpha}c_{m\alpha}c_{klm\alpha}].
\tag{48}\]
Wir setzen jetzt in der ersten dieser Gleichungen:
\[
k = \lambda\mu, \quad l = 0, \quad m = \kappa\mu,
\]
wo $\kappa$, $\lambda$, $\mu$ drei verschiedene primitive Indices bedeuten. Alsdann ist $kl$ ein ungrader Index; die linke Seite der Gleichung~\FR{25-47}{(47)} verschwindet demnach, und wir erhalten:
\[
\sum_{\alpha=0}^{7}[(-1)^{(\lambda\mu\alpha,\alpha,\kappa\mu\alpha)}c_{\kappa\lambda\alpha}
c_{\kappa\mu\alpha}\, \Theta _{\lambda\mu\alpha}\, \Theta\Sic{32}] =0.
\]
Ausserdem verschwinden diejenigen Terme der Summe, welche sich auf die Indices $0,\, \kappa$, $\lambda,\, \mu$ beziehen. Die Summe ist also auszudehnen über die 4 Indices der Reihe $1,\, 2 \dcdot 7$, welche von $\kappa,\, \lambda,\, \mu$ verschieden. Diese seien: $\alpha,\, \beta,\, \gamma,\, \delta$. Um nun $K,\, L,\, M$ zu bestimmen, haben wir $\lambda\mu\alpha$ zu ersetzen durch $\kappa\beta\gamma\delta$, $\alpha$ durch $\kappa\lambda\mu\beta\gamma\delta$, $\kappa\mu\alpha$ durch $\lambda\beta\gamma\delta$. Der gemeinsame Theiler von $\kappa\lambda\mu\beta\gamma\delta$ und  $\lambda\beta\gamma\delta$ ist $\lambda\beta\gamma\delta$, der gemeinsame Theiler von $\lambda\beta\gamma\delta$ und $\kappa\beta\gamma\delta$ ist $\beta\gamma\delta$, von $\kappa\beta\gamma\delta$ und $\kappa\lambda\mu\beta\gamma\delta$, $\kappa\beta\gamma\delta$. Wir bekommen also:
\[
K = \lambda\beta\gamma\delta = \kappa\mu\alpha, \quad L = \beta\gamma\delta =
 \kappa\lambda\mu\alpha, \quad M = \kappa\beta\gamma\delta = \lambda\mu\alpha.
\]
Daher ist
\begin{align*}
(\lambda\mu\alpha, \alpha, \kappa\mu\alpha) &\equiv K \mid \lambda\mu\alpha +
 L\kappa\mu\alpha \mid \alpha + M\alpha \mid \kappa\mu\alpha\\
&\equiv \kappa\mu\alpha \mid \lambda\mu\alpha + \lambda \mid \alpha +
\lambda\mu \mid \kappa\mu\alpha.
\end{align*}

Nun ist
\[
\lambda\mu \mid \kappa\mu\alpha \equiv 1 + \kappa\mu\alpha \mid \lambda\mu,
\]
da von den drei Indices $\kappa\mu\alpha$, $\lambda\mu$, $\kappa\lambda\alpha$ einer ungrade ist; ferner:
\[
\kappa\mu\alpha \mid \lambda\mu + \kappa\mu\alpha \mid \lambda\mu\alpha
\equiv \kappa\mu\alpha \mid \alpha,
\]
\Pg{26} und
\[
\kappa\mu\alpha \mid\alpha + \lambda \mid \alpha \equiv \kappa\lambda \mu\alpha \mid\alpha.
\]
Daher ist
\[
 (\lambda\mu\alpha, \alpha, \kappa\mu\alpha)
    \equiv 1 + \kappa\lambda\mu\alpha \mid\alpha.
\]
Wir erhalten also:
\FA{26-49}\[
\tag{49}
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 c_{\kappa\lambda\alpha} c_{\kappa\mu\alpha}
 \, \Theta _{\lambda\mu\alpha} \, \Theta _{\alpha} \right] = 0.
\]
Wenn wir das Product $\Theta_{\lambda\mu\alpha} \Theta_{\alpha}$ nach aufsteigenden Dimensionen der Variabeln entwickeln, so ist das \Example{7}Anfangsglied: $c_{\lambda\mu\alpha} u_{\alpha}$; daher muss zwischen den vier linearen Functionen $u_{\alpha},\, u_{\beta},\, u_{\gamma},\, u_{\delta}$ die Gleichung bestehen:
\[
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 c_{\kappa\lambda\alpha} c_{\kappa\mu\alpha}
 c_{\lambda\mu\alpha} u_{\alpha} \right] = 0.
\]
Diese Gleichung multipliciren wir mit $\dfrac{e_{\kappa\lambda\mu}}{c_0^3}$; dann ergiebt sich:
\[
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 e_{\kappa\lambda\alpha} e_{\kappa\mu\alpha}
 e_{\lambda\mu\alpha} e_{\kappa\lambda\mu} u_{\alpha} \right] = 0.
\]
Nun ist $e_{\kappa\lambda\alpha} e_{\kappa\mu\alpha} e_{\lambda\mu\alpha} e_{\kappa\lambda\mu}$ ein in Bezug auf die Indices $\kappa$, $\lambda$, $\mu$, $\alpha$ symmetrischer Ausdruck, den wir deshalb durch $ E_{\beta \gamma \delta}$ bezeichnen können. Ferner ist $\kappa \lambda \mu \alpha = \beta \gamma \delta,\ \kappa \lambda \mu \beta  = \gamma \delta \alpha$ u.~s.~f.; es ist also
\begin{align*}
  &(-1)^{\beta\gamma\delta \mid\alpha} E_{\beta\gamma\delta} u_{\alpha}
 +(-1)^{\gamma\delta\alpha \mid\beta} E_{\gamma\delta\alpha} u_{\beta}
\\
 +&(-1)^{\delta\alpha\beta \mid\gamma} E_{\delta\alpha\beta} u_{\gamma}
 +(-1)^{\alpha\beta\gamma \mid\delta} E_{\alpha\beta\gamma} u_{\delta}  = 0.
\end{align*}
Diese Gleichung gilt für willkürliche Werthe von $u$, $u'$, $u''$. Wir bestimmen diese so, dass $u_{\gamma}$ und $u_{\delta}$ verschwindet; dann ist:
\[
u_{\alpha} : u_{\beta} =
\begin{vmatrix}
  A_{\alpha} & B_{\alpha} & C_{\alpha}  \\
  A_{\gamma} & B_{\gamma} & C_{\gamma}  \\
  A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
:
\begin{vmatrix}
  A_{\beta}  & B_{\beta}  & C_{\beta}   \\
  A_{\gamma} & B_{\gamma} & C_{\gamma}  \\
  A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}.
\]
Nun ist
\begin{align*}
 &(-1)^{\beta\gamma\delta \mid\alpha}
  = (-1)^{\beta \mid\alpha} (-1)^{\gamma\delta \mid\alpha}
  = \phantom{-} (-1)^{\beta \mid\alpha} (-1)^{\alpha \mid\gamma\delta},  \\
 &(-1)^{\gamma\delta\alpha \mid\beta}
  = (-1)^{\alpha \mid\beta} (-1)^{\gamma\delta \mid\beta}
 = -(-1)^{\beta \mid\alpha} (-1)^{\beta \mid\gamma\delta}.
\end{align*}
Folglich erhalten wir:
\[
 E_{\alpha\gamma\delta} : E_{\beta\gamma\delta}
 = (-1)^{\alpha \mid \gamma\delta}
\begin{vmatrix}
   A_{\alpha} & B_{\alpha} & C_{\alpha}   \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
 : (-1)^{\beta \mid \gamma\delta}
\begin{vmatrix}
   A_{\beta}  & B_{\beta}  & C_{\beta}    \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}.
\]

Wir setzen nun:
\FA{26-50}\[
\tag{50}
 (-1)^{\alpha \mid \gamma\delta + \gamma \mid \delta}
\begin{vmatrix}
   A_{\alpha} & B_{\alpha} & C_{\alpha}   \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
 = F_{\alpha \gamma \delta}.
\]
\Pg{27} Dieser Ausdruck ist symmetrisch in Bezug auf die drei Indices $\alpha$, $\gamma$, $\delta$; denn das der \Example{17}Determinante vorangesetzte Zeichen verwandelt seinen Werth in den entgegengesetzten, wenn zwei der Indices $\alpha$, $\gamma$, $\delta$ mit einander vertauscht werden. Es ergiebt sich dann:
\[
  \frac{E_{\alpha \gamma \delta}}{F_{\alpha \gamma \delta}} =
   \frac{E_{\beta \gamma \delta}}{F_{\beta \gamma \delta}}.
\]
Hieraus ist klar, dass dieser Quotient eine von jeder Vertauschung der Indices unabhängige Grösse $r$ ist. Mithin erhalten wir:
\FA{27-51}\[
\tag{51}
  e_{\alpha \beta \gamma}  e_{\beta \gamma \delta}  e_{\gamma \delta
  \alpha}  e_{\delta \alpha \beta} = r F_{\kappa \lambda \mu}.
\]

Hiermit ist ein System von $35$ Gleichungen gegeben, aus welchem sich die Grössen $e$ bestimmen lassen. Zu diesem Zweck führen wir eine Reihe von Bezeichnungen ein:
\FA{27-52}\[
\tag{52}
  \Pi (F_{\kappa \lambda \alpha}) = F_{\kappa \lambda}, \quad
  \Pi (F_{\kappa \alpha \beta}) = F_{\kappa}, \quad
  \Pi (F_{\alpha \beta \gamma}) = F.
\]
Das erste Product soll erstreckt sein über alle $5$ dreigliedrigen Indices, welche $\kappa$ und $\lambda$ enthalten, das zweite über alle $15$, welche $\kappa$ enthalten, das letzte über alle $35$ überhaupt. In derselben Weise definiren wir:
\FA{27-53}\[
\tag{53}
  \Pi (e_{\kappa \lambda \alpha}) = e_{\kappa \lambda}, \quad
  \Pi (e_{\kappa \alpha \beta}) = e_{\kappa}, \quad
  \Pi (e_{\alpha \beta \gamma}) = e.
\]

Setzt man in die Formeln~\FR{27-52}{(52)} die Werthe der Grössen $F_{\kappa \lambda \mu}$ nach \FR{27-51}{(51)} ein, so ergiebt sich:
\FA{27-54}\[
\tag{54}
 r^5 F_{\kappa \lambda} = \frac{e^2 e^2_{\kappa
 \lambda}}{e^2_\kappa e^2_\lambda}, \quad
 r^{15} F_{\kappa} = \frac{e^3}{e^3_\kappa}, \quad
 r^{35} F = e^4.
\]

Ferner ist, wie man leicht erkennt:
\FA{27-55}\[
\tag{55}
\frac{e  e_{\kappa \lambda}  e_{\kappa \mu}  e_{\lambda
    \mu}}{e_\kappa  e_\lambda  e_\mu  e_{\kappa \lambda
    \mu}} = e_{\alpha \beta \gamma}  e_{\beta \gamma \delta}
    e_{\gamma \delta \alpha}  e_{\delta \alpha \beta}.
\]
Folglich
\FA{27-56}\[
\tag{56}
   e_{\kappa \lambda \mu} = \frac{e  e_{\kappa \lambda}
    e_{\kappa \mu}  e_{\lambda \mu}}{r  e_\kappa
    e_\lambda  e_\mu  F_{\kappa \lambda \mu}}.
\]
Durch die Formeln~\FR{27-54}{(54)} ist $e$, $e_\kappa$, $e_{\kappa \lambda}$, durch \FR{27-56}{(56)} alsdann $e_{\kappa \lambda \mu}$  bestimmt.

\Sect{1-7}{§~7.}{}{§ 7 [Weitere Relationen unter den Moduln]}

Um weitere Relationen unter den \Example{44}Moduln zu erhalten, setzen wir in der Gleichung~\FR{25-48}{(48)}:
\[
  k = \kappa \lambda, \quad l = \mu \nu, \quad m =
  \kappa \mu \rho,
\]
wo $\kappa,\, \lambda,\, \mu,\, \nu,\, \rho$ fünf Zahlen der Reihe $1,\, 2 \dldot7$ bedeuten. Unter dieser Voraussetzung geht dieselbe über in folgende:
\[
c_0  c_{\kappa \lambda \mu \nu}  c_{\rho \lambda \mu}
c_{\rho \kappa \nu} = \sum_{\alpha = 0}^7 \left[
  (-1)^{(\kappa \lambda \alpha, \mu \nu \alpha, \kappa \mu
    \rho \alpha)} c_{\kappa \lambda \alpha}  c_{\mu \nu \alpha}
   c_{\rho \kappa \mu \alpha}  c_{\rho \lambda \nu \alpha}
\right].
\]
\Pg{28} Hier verschwinden alle Glieder, die sich auf $ \alpha = 0,\, \kappa,\, \lambda,\, \mu,\, \nu,\, \rho $ beziehen; es bleiben also nur die beiden Terme stehen, die sich auf die beiden übrigen primitiven Indices beziehen, welche wir mit $\alpha$ und $\beta$ bezeichnen wollen. Es ist dann
\[
(\kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha) = (\mu\nu\rho\beta,\
 \kappa\lambda\rho\beta,\, \kappa\mu\rho\alpha).
\]
Hier ergiebt sich:
\begin{align*}
K = \kappa\rho, \quad L\phantom{m} &= \mu\rho, \quad \, M\phantom{l} = \beta\rho,\\
 Lm &= \kappa\alpha, \quad Ml = \beta\rho\mu\nu\alpha = \kappa\lambda.
\end{align*}
Daher ist
\[
(\kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha)
= \kappa\rho \mid\kappa\lambda\alpha + \kappa\alpha \mid\mu\nu\alpha
+ \kappa\lambda \mid\kappa\mu\rho\alpha.
\]
Für $\kappa\rho \mid\kappa\lambda\alpha$ können wir setzen:
\[
1 + \kappa\lambda\alpha \mid \kappa\rho,
\]
für $\kappa\lambda \mid \kappa\mu\rho\alpha$:
\[
\kappa\lambda \mid \alpha\mu + \kappa\lambda \mid \kappa\rho,
\]
daher für $\kappa\rho \mid\kappa\lambda\alpha + \kappa\lambda \mid\kappa\mu\rho\alpha$:
\[
1 + \kappa\lambda \mid\alpha\mu + \alpha \mid \kappa\rho.
\]
Ferner ist
\[
\kappa\alpha \mid \mu\nu\alpha
\equiv \kappa\alpha \mid \alpha\mu + \kappa\alpha \mid \nu;
\]
folglich ist
\[
( \kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha ) \equiv 1
+ \alpha\lambda \mid\alpha\mu + \kappa\alpha \mid\nu + \alpha \mid\kappa\rho.
\]
Nun ist
\begin{align*}
1 + \alpha\lambda \mid\alpha\mu
&\equiv \alpha\lambda \mid\lambda\mu \equiv \lambda \mid\lambda\mu + \alpha \mid\lambda\mu,\\
\kappa\alpha \mid\nu &\equiv \kappa \mid\nu + \alpha \mid\nu.
\end{align*}
Folglich
\[
1 + \alpha\lambda \mid\alpha\mu + \kappa\alpha \mid\nu
  + \alpha \mid\kappa\rho \equiv \lambda \mid\lambda\mu
  + \kappa \mid\nu + \alpha \mid\kappa\lambda\mu\nu\rho. \]
Es ist aber
\[ \kappa\lambda\mu\nu\rho = \alpha\beta; \]
daher:
\begin{align*}
( \kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha )
&\equiv \lambda \mid\lambda\mu + \kappa \mid\nu + \alpha \mid\alpha\beta \\
    &\equiv \alpha \mid\beta + \kappa \mid\nu + \lambda \mid\mu.
\end{align*}
Das andere Zeichen $(\kappa\lambda\beta,\, \mu\nu\beta,\, \kappa\mu\rho\beta)$ ergiebt sich aus diesem durch Vertauschung von $\alpha$ und $\beta$. Da nun $(-1)^{\alpha \mid \beta} = -(-1)^{\beta \mid \alpha}$ ist, so folgt:
\[
c_0 c_{\rho\alpha\beta} c_{\rho\kappa\nu} c_{\rho\lambda\mu}
= (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(c_{\alpha\kappa\lambda} c_{\alpha\mu\nu} c_{\beta\kappa\mu} c_{\beta\lambda\nu}
- c_{\beta\kappa\lambda} c_{\beta\mu\nu} c_{\alpha\kappa\mu} c_{\alpha\lambda\nu}),
\]
daher:
\FA{28-57}\[
\tag{57}
e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}
= (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(e_{\alpha\kappa\lambda} e_{\alpha\mu\nu} e_{\beta\kappa\mu} e_{\beta\lambda\nu}
- e_{\beta\kappa\lambda} e_{\beta\mu\nu} e_{\alpha\kappa\mu} e_{\alpha\lambda\nu}).
\]

Es ist nun
\begin{align*}
rF_{\alpha\kappa\lambda} &= e_{\rho\beta\mu} e_{\rho\beta\nu} e_{\rho\mu\nu} e_{\beta\mu\nu}, \\
rF_{\alpha\mu\nu} &= e_{\rho\beta\kappa} e_{\rho\beta\lambda} e_{\rho\kappa\lambda} e_{\beta\kappa\lambda}, \\
rF_{\beta\kappa\mu} &= e_{\rho\alpha\lambda} e_{\rho\alpha\nu} e_{\rho\lambda\nu} e_{\alpha\lambda\nu}, \\
rF_{\beta\lambda\nu} &= e_{\rho\alpha\kappa} e_{\rho\alpha\mu} e_{\rho\kappa\mu} e_{\alpha\kappa\mu}.
\end{align*}
\Pg{29} In diesen vier Ausdrücken kommen alle Grössen vor, die in dem Product $e_{\rho}$ enthalten sind, mit Ausnahme von $e_{\rho\alpha\beta}$, $e_{\rho\kappa\nu}$, $e_{\rho\lambda\mu}$. Demnach ist
\begin{align*}
&r^4 F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu}
 =
e_{\rho}\ \frac{e_{\beta\kappa\lambda} e_{\beta\mu\nu} e_{\alpha\kappa\mu} e_{\alpha\lambda\nu}}
{e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}},\\
&r^4 F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu}
 =
e_{\rho}\ \frac{e_{\alpha\kappa\lambda} e_{\alpha\mu\nu} e_{\beta\kappa\mu} e_{\beta\lambda\nu}}
{e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}}.
\end{align*}
Vermöge dieser beiden Formeln geht die Gleichung~\FR{28-57}{(57)} über in folgende:
\FA{29-58}\[
\tag{58}
\frac{- e_{\rho}}{r^4} =
(F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu} -
F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu})
(-1)^{\alpha \mid \beta+\kappa \mid \nu+\lambda \mid \mu}.
\]
Setzen wir hier für $F_{\alpha\kappa\lambda},\, F_{\alpha\mu\nu}$ etc.\ die in der Gleichung~\FR{26-50}{(50)} angegebenen Werthe dieser Grössen, so verwandelt sich der Ausdruck auf der rechten Seite in eine ganze rationale Function der Werthsysteme $A_{\alpha},\, B_{\alpha},\, C_{\alpha};\ A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$. Fassen wir denselben auf als Function eines dieser Werthsysteme, so stellt er eine ganze homogene Function zweiten Grades dar, welche verschwindet, wenn $A_{\alpha},\, B_{\alpha},\, C_{\alpha}$ gleich einem der $5$ anderen Systeme: $A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$ gesetzt wird. Der Ausdruck muss daher dargestellt werden können in der Form:
\FA{29-59}\[
\tag{59}
\epsilon
\begin{vmatrix}
  A^2_{\alpha} &B^2_{\alpha} &C^2_{\alpha} &B_{\alpha}C_{\alpha}
   & C_{\alpha}A_{\alpha} &A_{\alpha}B_{\alpha}      \\
  A^2_{\beta} &B^2_{\beta} &C^2_{\beta} &B_{\beta}C_{\beta}
   & C_{\beta}A_{\beta} &A_{\beta}B_{\beta}          \\
  A^2_{\kappa} &B^2_{\kappa} &C^2_{\kappa} &B_{\kappa}C_{\kappa}
   & C_{\kappa}A_{\kappa} &A_{\kappa}B_{\kappa}      \\
  A^2_{\lambda} &B^2_{\lambda} &C^2_{\lambda} &B_{\lambda}C_{\lambda}
   & C_{\lambda}A_{\lambda} &A_{\lambda}B_{\lambda}  \\
  A^2_{\mu} &B^2_{\mu} &C^2_{\mu} &B_{\mu}C_{\mu}
   & C_{\mu}A_{\mu} &A_{\mu}B_{\mu}                  \\
  A^2_{\nu} &B^2_{\nu} &C^2_{\nu} &B_{\nu}C_{\nu}
   & C_{\nu}A_{\nu} &A_{\nu}B_{\nu}
\end{vmatrix},
\]
wo $\epsilon$ einen Factor bedeutet, der offenbar nicht nur von $A_{\alpha},\, B_{\alpha},\, C_{\alpha}$ sondern auch von $A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$ unabhängig ist. Die Vergleichung des \Example{18}Diagonalgliedes in dieser Determinante mit dem entsprechenden Gliede in dem ursprünglichen Ausdruck zeigt, dass
\FA{29-60}\[
\tag{60}
\epsilon = (-1)^
{\alpha \mid \beta\kappa\lambda\mu\nu+
\beta \mid \kappa\lambda\mu\nu+
\kappa \mid \lambda\mu\nu+
\lambda \mid \mu\nu+
\mu \mid \nu}
\]
ist. Dieses Vorzeichen verwandelt seinen Werth in den entgegengesetzten, wenn irgend zwei der Indices $\alpha,\, \beta,\, \kappa,\, \lambda,\, \mu,\, \nu$ mit einander vertauscht werden. Daraus folgt, dass der Ausdruck~\FR{29-59}{(60)}\Sic{33} eine symmetrische Function dieser $6$ Indices ist, die wir demnach durch $G_{\rho}$ bezeichnen können, wo $\rho$ den einzigen noch übrig bleibenden primitiven Index bedeutet. Wir erhalten also:
\FA{29-61}\[
\tag{61}
\begin{split}
(-1)^{\alpha \mid \beta+ \kappa \mid \nu+ \lambda \mid \mu}
(F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu} -
&F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu}) = G_{\rho},\\
\frac{- e_{\rho}}{r^4} = G_{\rho}.
\end{split}
\]

\Sect{1-8}{\Pg{30}§~8.}{}{§ 8 [Darstellung der Moduln durch unabhängige Grössen]}

Wir sind jetzt im Stande, die Constanten $A_\kappa,\, B_\kappa,\ C_\kappa$, und die Moduln $e_{\kappa \lambda \mu}$ durch eine Anzahl unabhängiger Grössen auszudrücken.  Wir wählen hierfür die Verhältnisse $\dfrac{B_\kappa}{A_\kappa}$, $\dfrac{C_\kappa}{A_\kappa}$. Es werde gesetzt:
\FA{30-62}\[
\tag{62}
\begin{split}
 A_\kappa = l_\kappa \, a_\kappa,  \quad
 B_\kappa &= l_\kappa \, b_\kappa, \quad
 C_\kappa = l_\kappa \, c_\kappa,  \quad \\
 v_\kappa = a_\kappa u &+ b_\kappa u'+ c_\kappa u'',
\end{split}
\]
sodass
\[
  u_\kappa = l_\kappa v_\kappa
\]
ist. Von diesen Grössen $a_\kappa,\, b_\kappa,\, c_\kappa$ kann stets eine willkürlich gewählt werden. Aber von den übrigen $14$ Grössen können ausserdem noch $8$ willkürlich angenommen werden, da nichts wesentliches geändert wird, wenn wir die Variabeln $u$, $u'$, $u''$ einer linearen Transformation unterwerfen. Haben wir also die Moduln dargestellt durch die $21$ Constanten $a_\kappa,\, b_\kappa,\ c_\kappa$, so werden wir die Anzahl dieser Parameter, sobald wir wollen, auf $6$ reduciren können. Indess gestalten sich die Resultate übersichtlicher ohne solche besondere Annahmen.

Wir denken uns in allen gefundenen Gleichungen die Werthe $l_\kappa\, a_\kappa$, $l_\kappa \, b_\kappa$, $l_\kappa \, c_\kappa$ für $A_\kappa,\, B_\kappa,\, C_\kappa$ eingesetzt. Die Functionen, welche wir erhalten, wenn wir in den Ausdrücken von $F_{\kappa \lambda \mu}$, $F_{\kappa \lambda}$, $F_{\kappa}$, $F$ und $G_\rho$ sämmtliche Grössen $A_\kappa,\ B_\kappa,\, C_\kappa$ ersetzen durch $a_\kappa,\, b_\kappa,\ c_\kappa$, bezeichnen wir durch $f_{\kappa \lambda \mu}$, $f_{\kappa \lambda}$, $f_{\kappa}$, $f$ und $g_\rho$. Ferner führen wir zur Abkürzung die beiden Bezeichnungen ein:
\FA{30-63}\[
\tag{63}
 l_1 l_2 \cdots l_7 = l \quad\text{und}\quad
 g_1 g_2 \cdots g_7 = g.
\]
Es ist dann:
\FA{30-64}\begin{gather*}
\tag{64}
 F_{\kappa \lambda \mu} =  l_\kappa l_\lambda l_\mu f_{\kappa
 \lambda \mu}, \\
\FArow{30-65}\tag{65}
  G_\rho = \frac{l^2}{l^2_\rho}  \, g_{\rho}.
\end{gather*}
Aus der ersten dieser Gleichungen folgt:
\FA{30-66}\[
\tag{66}
  F_{\kappa \lambda} = l l^4_\kappa l^4_\lambda f_{\kappa
  \lambda}, \quad
  F_{\kappa} = l^5 l^{10}_\kappa  f_{\kappa}, \quad
  F = l^{15} f.
\]
Dadurch gehen die Gleichungen~\FR{27-54}{(54)}, \FR{27-56}{(56)} und \FR{29-61}{(61)} über in folgende:
\FA{30-67}\begin{align*}
\tag{67}
  r^5 l l^4_\kappa l^4_\lambda f_{\kappa \lambda}
  &= \frac{e^2 e^2_{\kappa \lambda}}{e^2_\kappa e^2_\lambda}, \quad
  r^{15}  l^5 l^{10}_\kappa  f_{\kappa} = \frac{e^3}
  {e^3_\kappa}, \quad
  r^{35} l^{15} f  = e^4, \\
\FArow{30-68}\tag{68}
  e_{\kappa \lambda \mu}
  &= \frac{e e_{\kappa \lambda} e_{\kappa \mu} e_{\lambda \mu}}
  {r e_\kappa e_\lambda e_\mu
  l_\kappa l_\lambda l_\mu f_{\kappa \lambda \mu}}, \\
\FArow{30-69}\tag{69}
  \frac{-e_\rho}{r^4}
  &= \frac{l^2}{l^2_\rho} g_\rho.
\end{align*}
In der letzten Gleichung setzen wir $\rho = 1,\, 2 \dcdot 7$ und bilden das Product; dann ergiebt sich, da offenbar $e_1 e_2 \dcdot e_7 = e^3$ ist: \Pg{31}
\FA{31-70}\[
\tag{70}
-e^3 = r^{28}l^{12}g.
\]

Wir haben nun mit Hülfe dieser Gleichungen die Grössen $e, e_\kappa, e_{\kappa\lambda}, e_{\kappa\lambda\mu}, l, l_\kappa$ auszudrücken durch die Constanten $r, f_{\kappa\lambda\mu}$ und $g_\kappa$. Aus der letzten Formel in dem Gleichungssystem~\FR{30-67}{(67)} und aus \FR{31-70}{(70)} folgt zunächst:
\FA{31-71}\begin{align*}
\tag{71}      e &= - \frac{f^4}{g^5},  \\
\FArow{31-72}\tag{72} l^3r^7 &=   \frac{f^3}{g^4}.
\end{align*}
Ferner aus \FR{30-67}{(67)} und \FR{30-69}{(69)}:
\FA{31-73}\begin{align*}
\tag{73} e^2_\kappa &= \frac{f^3}{g^5}f_\kappa g^5_\kappa,\\
\FArow{31-74}\tag{74} l^4_\kappa &= \frac{rlg}{f_\kappa g^3_\kappa}.
\end{align*}
Endlich, ebenfalls aus \FR{30-67}{(67)}:
\FA{31-75}\[
\tag{75}
e^2_{\kappa\lambda}
 = \frac{f}{g^2}
   g^2_\kappa g^2_\lambda f_{\kappa\lambda}.
\]

Jetzt können wir den Modul $e_{\kappa\lambda\mu}$ selbst darstellen. Nach \FR{30-68}{(68)} ist:
\[
e^2_{\kappa\lambda\mu}
= \frac{e^2 e^2_{\kappa\lambda} e^2_{\kappa\mu} e^2_{\lambda\mu}}
{r^2 e^2_{\kappa} e^2_{\lambda} e^2_{\mu} l^2_{\kappa} l^2_{\lambda} l^2_{\mu} f^2_{\kappa\lambda\mu}}.
\]
Nun ist
\begin{gather*}
e^2 = \frac{f^8}{g^{10}}\text{ nach \FR{31-71}{(71)}},   \\
e^2_{\kappa\lambda} e^2_{\kappa\mu} e^2_{\lambda\mu}
= \frac{f^3}{g^6} g^4_{\kappa} g^4_{\lambda} g^4_{\mu} f_{\kappa\lambda} f_{\kappa\mu} f_{\lambda\mu}
\text{ nach \FR{31-75}{(75)}},   \\
r^2 e_{\kappa} e_{\lambda} e_{\mu} l^2_{\kappa} l^2_{\lambda} l^2_{\mu}
= -r^4 l^6\Sic{34} g_{\kappa} g_{\lambda} g_{\mu}
= - \frac{f^6}{g^8} g_{\kappa} g_{\lambda} g_{\mu}   \\
\text{(nach \FR{30-69}{(69)} und \FR{31-72}{(72)})}.
\end{gather*}

Daraus folg:\Sic{35}
\[
e^2_{\kappa\lambda\mu}
= -\frac{f^5}{g^8}
   \frac{g^3_{\kappa} g^3_{\lambda} g^3_{\mu}
         f_{\kappa\lambda}f_{\kappa\mu} f_{\lambda\mu}}
       {e_{\kappa} e_{\lambda} e_{\mu} f_{\kappa\lambda\mu}^2}.
\]
Erhebt man diese Gleichung noch einmal zum Quadrat, so folgt, da nach \FR{31-73}{(73)}
\[
e^2_{\kappa} e^2_{\lambda} e^2_{\mu}
= \frac{f^9}{g^{15}}\ f_{\kappa} f_{\lambda} f_{\mu}
 g^5_{\kappa} g^5_{\lambda} g^5_{\mu}
\]
ist:
\[
e^4_{\kappa\lambda\mu}
= \frac{f}{g}\ \frac{g_{\kappa} g_{\lambda} g_{\mu} f^2_{\kappa\lambda} f^2_{\kappa\mu} f^2_{\lambda\mu}}
{f_{\kappa} f_{\lambda} f_{\mu} f^4_{\kappa\lambda\mu}}.
\]
Nach \FR{27-55}{(55)} ist
\[
\frac{f f_{\kappa\lambda} f_{\kappa\mu} f_{\lambda\mu}}
{f_{\kappa} f_{\lambda} f_{\mu} f_{\kappa\lambda\mu}}
= f_{\alpha\beta\gamma} f_{\beta\gamma\delta} f_{\gamma\delta\alpha} f_{\delta\alpha\beta}.
\]
Ausserdem:
\[
g = g_{\kappa} g_{\lambda} g_{\mu}
 g_{\alpha} g_{\beta} g_{\gamma} g_{\delta};
\]
daher: \Pg{32}
\[
e^4_{\kappa\lambda\mu} = \frac{f_{\kappa\lambda} f_{\kappa\mu}
f_{\lambda\mu} f_{\alpha\beta\gamma} f_{\beta\gamma\delta}
f_{\gamma\delta\alpha} f_{\delta\alpha\beta}}
{g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
f^3_{\kappa\lambda\mu}},
\]
oder, wenn wir die Producte $f_{\kappa\lambda},\, f_{\kappa\mu},\, f_{\lambda\mu}$ auflösen:
\[
e^4_{\kappa\lambda\mu}
=\frac
{f_{\kappa\lambda\alpha}f_{\kappa\lambda\beta}f_{\kappa\lambda\gamma}
  f_{\kappa\lambda\delta}f_{\kappa\mu\alpha}f_{\kappa\mu\beta}
  f_{\kappa\mu\gamma}f_{\kappa\mu\delta}f_{\lambda\mu\alpha}
  f_{\lambda\mu\beta}f_{\lambda\mu\gamma}f_{\lambda\mu\delta}
  f_{\alpha\beta\gamma}f_{\beta\gamma\delta}f_{\gamma\delta\alpha}f_{\delta\alpha\beta}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\delta}}.
\]
Diese Formel können wir so darstellen:
\FA{32-76}\[
\tag{76}
 e^4_{\kappa\lambda\mu} = \frac{\Pi(f_m)} {\Pi(g_{\alpha})}.
\]

Das Product im Zähler ist zu erstrecken über alle diejenigen graden Indices $m$, für welche $m\kappa\lambda\mu$ ein ungrader Index ist; das Product $\Pi(g_{\alpha})$ dagegen über alle von $\kappa$, $\lambda$, $\mu$ verschiedenen primitiven Indices.

\Sect{1-9}{§~9.}{}{§ 9 [Die Anfangsglieder der Functionen Θκλ]}

Es bleibt noch übrig, die Anfangsglieder
\[
u_{\kappa\lambda} = A_{\kappa\lambda}u + B_{\kappa\lambda}u' + C_{\kappa\lambda}u''
\]
der $21$ Functionen $\Theta _{\kappa\lambda}$ zu bestimmen. Zu diesem Zweck setzen wir in der Gleichung~\FR{25-47}{(47)}:
\[
k= {\kappa\lambda}, \quad m=\kappa\mu\nu, \quad l=0,
\]
wo $\kappa,\, \lambda,\, \mu,\, \nu$ vier verschiedene primitive Indices bedeuten sollen. Es ist dann, da $c_{kl} = 0$ ist,
\[
\sum^7_{\alpha=0}[(-1)^{(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)}
c_{\kappa\mu\nu\alpha}c_{\lambda\mu\nu\alpha}\, \Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}]\Sic{36}.
\]
Hier fallen fort die Glieder: $\kappa$, $\lambda$, $\mu$, $\nu$, es bleiben übrig die vier: $0$, $\alpha$, $\beta$, $\gamma$. Es ist nun zunächst
\[
(\kappa\lambda,\, 0,\, \kappa\mu\nu) = (\kappa\lambda,\, 0,\, \alpha\beta\gamma\lambda).
\]
Hier ist offenbar $K = 0$, $L = \lambda$, $M=0$, daher
\[
(\kappa\lambda,\, 0,\, \kappa\mu\nu)\equiv 0 \bmod 2.
\]
Ist dagegen $\alpha$ von $0$, $\kappa$, $\lambda$, $\mu$, $\nu$ verschieden, so erhalten wir
\[
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)
=(\mu\nu\beta\gamma,\, \kappa\lambda\mu\nu\beta\gamma,\, \kappa\mu\nu\alpha).
\]
Hier ergiebt sich:
\begin{align*}
K=\kappa\mu\nu, &\quad L=\mu\nu, \quad \phantom{l}M=\mu\nu\beta\gamma, \\
            &Lm=\kappa\alpha, \quad Ml=\mu\nu\beta\gamma\alpha=\kappa\lambda.
\end{align*}
Es ist daher:
\[
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)
= \kappa\mu\nu\mid \kappa\lambda\alpha+\kappa\alpha\mid \alpha+\kappa\lambda\mid \kappa\mu\nu\alpha.
\]
Es ist aber
\begin{align*}
\kappa\mu\nu \mid \kappa\lambda\alpha
&\equiv \kappa\mu\nu \mid \kappa\lambda + \kappa\mu\nu\mid \alpha, \\
\kappa\lambda \mid \kappa\mu\nu\alpha
&\equiv \kappa\lambda \mid \kappa\mu\nu + \kappa\lambda\mid \alpha, \\
\kappa\mu\nu \mid \kappa\lambda
&+ \kappa\lambda \mid \kappa\mu\nu \equiv 1 \bmod 2,
\end{align*}
\Pg{33} weil von den drei Indices $\kappa\mu\nu$, $\kappa\lambda$, $\lambda\mu\nu$ nur einer ungrade ist. Mithin:
\begin{align*}
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha) &\equiv 1
 + \kappa\lambda \mid \alpha
 + \kappa\mu\nu \mid \alpha
 + \kappa\alpha \mid \alpha, \\
\intertext{dies ist}
&\equiv 1 + \beta\gamma \mid \alpha.
\end{align*}
Demnach ergiebt sich folgende Gleichung:
\FA{33-77}\[
\tag{77}
\begin{split}
&\quad c_{\kappa\mu\nu} c_{\lambda\mu\nu}
 \, \Theta \, \Theta _{\kappa\lambda}
= (-1)^{\beta\gamma\, \mid  \alpha}
 c_{\beta\gamma\kappa} c_{\beta\gamma\lambda}
 \, \Theta _{\kappa\lambda\alpha} \, \Theta _{\alpha}\\
&\quad + (-1)^{\gamma\alpha\, \mid   \beta}
 c_{\gamma\alpha\kappa} c_{\gamma\alpha\lambda}
 \, \Theta _{\kappa\lambda\beta} \, \Theta _{\beta}
 + (-1)^{\alpha\beta\, \mid  \gamma}
 c_{\alpha\beta\kappa} c_{\alpha\beta\lambda}
 \, \Theta _{\kappa\lambda\gamma} \, \Theta _{\gamma}.
\end{split}
\]
Wir verfahren mit dieser Gleichung ebenso, wie früher mit \FR{26-49}{(49)}. Das Anfangsglied der ungraden Function $\Theta \, \Theta _{\kappa\lambda}$ ist $c_0 u_{\kappa\lambda}$, das Anfangsglied von $\Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}$ ist $c_{\kappa\lambda\alpha} u_{\alpha}$ oder $c_{\kappa\lambda\alpha} l_{\alpha} v_{\alpha}$. Demnach ist
\FA{33-78}\[
\tag{78}
\begin{aligned}
\qquad\qquad\qquad u_{\kappa\lambda}
&= (-1)^{\beta\gamma\, \mid  \alpha}
 \frac{e_{\alpha\kappa\lambda} e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}l_{\alpha}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\alpha}\\
&+ (-1)^{\gamma\alpha\, \mid  \beta}
 \frac{e_{\beta\kappa\lambda} e_{\gamma\alpha\kappa} e_{\gamma\alpha\lambda}l_{\beta}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\beta}\\
&+ (-1)^{\alpha\beta\, \mid  \gamma}
 \frac{e_{\gamma\kappa\lambda} e_{\alpha\beta\kappa} e_{\alpha\beta\lambda}l_{\gamma}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\gamma}.\\
\end{aligned}
\]

Hierdurch ist $u_{\kappa\lambda}$ linear dargestellt durch $v_{\alpha}$, $v_{\beta}$, $v_{\gamma}$; wo $\alpha$, $\beta$, $\gamma$ drei beliebige von $\kappa$, $\lambda$ verschiedene Indices bedeuten. Wir suchen jetzt den Coefficienten
\[
H = e_{\alpha\kappa\lambda} l_{\alpha} \frac{e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}}
{e_{\mu\nu\kappa} e_{\mu\nu\lambda}},
\]
durch die unabhängigen Grössen $a$, $b$, $c$ auszudrücken. Nach Formel~\FR{27-51}{(51)} und \FR{30-64}{(64)} ist
\begin{align*}
e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}
 = \frac{r l_{\alpha} l_{\mu} l_{\nu} f_{\alpha\mu\nu}} {e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}},\\
e_{\mu\nu\kappa} e_{\mu\nu\lambda}
 = \frac{r l_{\alpha} l_{\beta} l_{\gamma} f_{\alpha\beta\gamma}} {e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}.
\end{align*}
Daraus folgt:
\[
H = \frac{l_{\alpha} l_{\mu} l_{\nu}}{l_{\beta} l_{\gamma}}
\ \frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}}
\ \frac{f_{\alpha\mu\nu}}{f_{\alpha\beta\gamma}}.
\]
Wenn wir nun aus der Gleichung~\FR{30-68}{(68)} die Werthe von $e_{\alpha\kappa\lambda}, e_{\mu\kappa\lambda} \text{ etc.}$ einsetzen, so wird
\[
\frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}}
= \frac{e}{r} \
\frac
  {e_{\beta} e_{\gamma} l_{\beta} l_{\gamma} e_{\alpha\kappa} e_{\mu\kappa}
    e_{\nu\kappa} e_{\alpha\lambda} e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda}
	f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
  {e_{\alpha} e_{\mu} e_{\nu} e_{\kappa} e_{\lambda} l_{\alpha} l_{\mu} l_{\nu}
    l_{\kappa} l_{\lambda} e_{\beta\kappa} e_{\gamma\kappa} e_{\beta\lambda}
	e_{\gamma\lambda} f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda}}.
\]
Es ist aber:
\begin{align*}
e_{\alpha\kappa} e_{\mu\kappa} e_{\nu\kappa} e_{\lambda\kappa} e_{\beta\kappa} e_{\gamma\kappa}
&= e^2_{\kappa},\\
e_{\alpha\lambda} e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda} e_{\beta\lambda} e_{\gamma\lambda}
&= e^2_{\lambda}.
\end{align*}
Folglich:
\[
\frac
 {e_{\alpha\kappa} e_{\mu\kappa} e_{\nu\kappa} e_{\alpha\lambda}
   e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda}}
 {e_{\beta\kappa} e_{\gamma\kappa} \quad e_{\beta\lambda} e_{\gamma\lambda}}
 = \frac
 {e^2_{\kappa} e^2_{\lambda}}
 {e_{\kappa\lambda} e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}}
\]
\Pg{34} und daher:
\[
\frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}} =
\frac{e}{r}\
\frac
 {e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda} l_{\beta}
   l_{\gamma} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
 {e_{\kappa\lambda} e_{\alpha} e_{\mu} e_{\nu} l_{\alpha} l_{\mu} l_{\nu} l_{\kappa} l_{\lambda}
   e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}
   f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda}}.
\]
Da ferner
\[
e_{\alpha} e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda} e_{\mu} e_{\nu} = e^3
\]
ist, so können wir setzen:
\[
\frac{e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda}}
{e_{\alpha} e_{\mu} e_{\nu}}
= \frac{e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda}}{e^3}.
\]
Somit ergiebt sich:
\[
H = \frac{1}{re^2}
\ \frac{e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda}
f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{l_{\kappa} l_{\lambda} e_{\kappa\lambda}
e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}
f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda} f_{\alpha\beta\gamma}}.
\]
Es ist nun zufolge \FR{31-73}{(73)}:
\[
e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda} =
\frac{f^{12}}{g^{20}}
\ f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda}
g^5_{\beta} g^5_{\gamma} g^5_{\kappa} g^5_{\lambda},
\]
zufolge \FR{31-75}{(75)}:
\[
e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda} =
\frac{f^4}{g^8}\ f_{\beta\kappa} f_{\gamma\kappa} f_{\beta\lambda} f_{\gamma\lambda}
g^4_{\beta} g^4_{\gamma} g^4_{\kappa} g^4_{\lambda}
\]
und nach \FR{31-71}{(71)}:
\[
e^2 = \frac{f^8}{g^{10}}.
\]
Danach ist:
\[
H = \frac{g_{\beta} g_{\gamma} g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
\ \frac{f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{f_{\beta\kappa} f_{\gamma\kappa} f_{\beta\lambda} f_{\gamma\lambda} f_{\alpha\kappa\lambda}
f_{\mu\kappa\lambda} f_{\nu\kappa\lambda} f_{\alpha\beta\gamma}}.
\]
Diese Formel wird vereinfacht durch eine identische Relation, welche zwischen den Grössen $f$ besteht, und die leicht zu verificiren ist:
\[
f_{\alpha\mu\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda}
= f f_{\beta\gamma} f_{\beta\kappa} f_{\beta\lambda} f_{\gamma\kappa}
f_{\gamma\lambda} f_{\kappa\lambda}.
\]
Aus dieser folgt:
\[
\frac{f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{f_{\beta\kappa} f_{\beta\lambda} f_{\gamma\kappa} f_{\gamma\lambda}}
 = \frac{f f_{\beta\gamma} f_{\kappa\lambda}}
{f_{\beta\gamma\kappa} f_{\beta\gamma\lambda}}.
\]
Dadurch wird:
\[
H =
\frac{g_{\beta} g_{\gamma} g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
\ \frac{f f_{\beta\gamma} f_{\kappa\lambda}}
{f_{\beta\gamma\alpha} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\kappa\lambda\alpha}
f_{\kappa\lambda\mu} f_{\kappa\lambda\nu}}.
\]

Lösen wir jetzt die Producte $f_{\beta\gamma}$ und $f_{\kappa\lambda}$ auf, so ergiebt sich:
\[
H =
\frac{f g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}\cdot
g_{\beta} g_{\gamma} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}
f_{\beta\gamma\mu} f_{\beta\gamma\nu}.
\]
Wir setzen jetzt:
\FA{34-79}\begin{gather*}
\tag{79}
\frac{f g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
 = l_{\kappa\lambda},   \\
\FArow{34-80}\tag{80}
u_{\kappa\lambda} =
l_{\kappa\lambda} v_{\kappa\lambda} =
l_{\kappa\lambda}
(a_{\kappa\lambda} u
 + b_{\kappa\lambda} u'
 + c_{\kappa\lambda} u'').
\end{gather*}
\Pg{35} Dann ist $v_{\kappa\lambda}$ bestimmt durch folgende Gleichung:
\FA{35-81}\[
\tag{81}
\begin{aligned}
v_{\kappa\lambda}
&= (-1)^{\beta\gamma \mid \alpha} g_{\beta} g_{\gamma}
f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} f_{\beta\gamma\mu} f_{\beta\gamma\nu} v_{\alpha}\\
&+ (-1)^{\gamma\alpha \mid \beta} g_{\gamma} g_{\alpha}
f_{\gamma\kappa\lambda} f_{\alpha\kappa\lambda} f_{\gamma\alpha\mu} f_{\gamma\alpha\nu} v_{\beta}\\
&+ (-1)^{\alpha\beta \mid \gamma} g_{\alpha} g_{\beta}
f_{\alpha\kappa\lambda} f_{\beta\kappa\lambda} f_{\alpha\beta\mu} f_{\alpha\beta\nu} v_{\gamma}.\\
\end{aligned}
\]

Die Coefficienten dieser $21$ linearen Functionen sind also ganze rationale Functionen der Coefficienten von $v_1,\, v_2,\dcdot v_7$. Der Factor $l_{\kappa\lambda}$ ist, ebenso wie $l_{\kappa}$ und $e_{\kappa\lambda\mu}$, die vierte Wurzel eines solchen Ausdrucks; nämlich
\FA{35-82}\[
\tag{82}
l^4_{\kappa\lambda} = \frac{r l f_{\kappa} f_{\lambda} g^3_{\kappa}
g^3_{\lambda}}{f g^2 f^2_{\kappa\lambda}}.
\]

\setcounter{footnote}{0}\PaperStart{3}{Zweiter Theil}
\PartTitle{Zweiter Theil.}{}
\Sect{2-1}{§~1.}{}{§ 1 [Die Functionen σ; Producte ungrader Theta-Functionen]}

Nachdem wir durch die Aufstellung der Relationen zwischen den Moduln der Theta-Functionen dazu gelangt sind, diese Moduln durch eine Anzahl unabhängiger Grössen
\[
r; \quad
a_1,\, b_1,\, c_1; \quad
a_2,\, b_2,\, c_2 \cdots a_7,\, b_7,\, c_7
\]
auszudrücken, werden wir jetzt die Beziehungen betrachten, welche zwischen den Theta-Functionen selbst und ihren \Example{19}Differentialquotienten bestehen. Es wird sich hier ein analoges Resultat ergeben. Der Quotient je zweier Theta-Functionen wird sich darstellen lassen als die Quadratwurzel aus einer rationalen Function einer Anzahl von Werthsystemen:
\[
x,\, y,\, z; \quad
x_1,\, y_1,\, z_1; \quad
x_2,\, y_2,\, z_2; \quad
x_3,\, y_3,\, z_3,
\]
deren jedes einer homogenen Gleichung $G(x,\, y,\, z) = 0$ vom \Example{56}Range 3 genügt, während die einzelnen Werthsysteme von einander unabhängig sind. Aus denjenigen Relationen, welche zwischen den Grössen $\Theta $ und ihren Differentialquotienten existiren, werden wir weiter den Schluss ziehen, dass sich die Argumente $u$, $u'$, $u''$ durch \Example{37}Integrale erster Gattung der Grössen $(x,\, y,\, z)$ etc.\ ausdrücken lassen.

Zunächst betrachten wir diejenigen quadratischen Relationen, welche zwischen den $28$ ungraden Theta-Functionen bestehen; hieraus wird sich die algebraische Grundlage für die ferneren Untersuchungen ergeben.

Alle diese Relationen entspringen aus der Gleichung:
\FA{35-1}\[
\tag{1}
c_0 c_{kl} \, \Theta _{km} \, \Theta _{lm} = \sum^{7}_{\alpha=0} \left[-1)^{(k\alpha,l\alpha,m\alpha)}\Sic{37}
c_{klm\alpha} c_{m\alpha} \, \Theta _{k\alpha} \, \Theta _{l\alpha}\right]
\]
durch besondere Wahl der Indices $k$, $l$, $m$. Die Natur dieser Beziehungen \Pg{36} wird klarer erkannt, wenn man statt der Grössen $\Theta _m$ andre, $\sigma_m$, einführt, deren jede sich von dem entsprechenden $\Theta $ nur um einen constanten Factor unterscheidet. Dieser Factor soll so gewählt sein, dass, wenn $\Theta _m$ und $\sigma_m$ grade Functionen sind, $\sigma_m$ den Werth~$1$ erhält, wenn die Argumente $u$, $u'$, $u''$ gleich Null gesetzt werden. Ist dagegen der Index $m$, und somit die Function $\sigma_m$ selbst ungrade, so soll der Factor in der Weise bestimmt werden, dass das Anfangsglied in der Entwicklung von $\sigma_m$ nicht $u_m = A_m u + B_m u' + C_m u''$, sondern $v_m = a_m u + b_m u' + c_m u''$ ist; was wegen der Gleichung $u_m = l_m v_m$ jedenfalls möglich ist. Danach ist:
\FA{36-2}\[
\tag{2}
\begin{aligned}
 \text{für grade Indices $m$: } \, \Theta _m &= c_m\sigma_m,\\
 \text{für ungrade: }           \, \Theta _m &= l_m\sigma_m.
\end{aligned}
\]

Es wird sich dann zeigen, dass die in den Relationen zwischen den Grössen $\sigma_m$ vorkommenden Coefficienten sich rational durch die Grössen $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ $(\kappa = 1,\, 2\cdots7)$ ausdrücken lassen, und zwar als Producte von den Determinanten-Ausdrücken:
\FA{36-3}\[
\tag{3}
f_{\kappa\lambda\mu} = (-1)^{\kappa \mid  \lambda\mu + \lambda \mid  \mu}
\begin{vmatrix}
 a_{\kappa}   &b_{\kappa}  &c_{\kappa}  \\
 a_{\lambda}  &b_{\lambda} &c_{\lambda} \\
 a_{\mu}      &b_{\mu}     &c_{\mu}
\end{vmatrix}
\]
\[
g_{\rho} = (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(f_{\alpha\kappa\lambda} f_{\alpha\mu\nu} f_{\beta\kappa\mu} f_{\beta\lambda\nu}
- f_{\beta\kappa\lambda} f_{\beta\mu\nu} f_{\alpha\kappa\mu} f_{\alpha\lambda\nu}).
\footnotemark\postdisplaypenalty10000
\]
\footnotetext{Das Vorzeichen dieser Gleichung erhält man leicht in folgender Weise. Fasst man die beiden Gruppen von je 4 Indices, mit denen die Grössen $f$ behaftet sind, auf, und greift irgend einen Index der ersten Gruppe heraus, z.~B.\ $\alpha\kappa\lambda$, so ist $\alpha$ mit $\kappa\lambda$ verbunden. In der zweiten Gruppe ist $\beta$ mit $\kappa\lambda$ verbunden; daher bilden wir $\alpha\mid\beta$. Es ist ferner in $\alpha\kappa\lambda$ $\kappa$ mit $\alpha\lambda$ verbunden; in der zweiten Gruppe $\nu$ mit $\alpha\lambda$; daher haben wir $\kappa\mid\nu$. Drittens ist $\lambda$ mit $\alpha\kappa$, in der zweiten Gruppe $\mu$ mit $\alpha\kappa$ verbunden; dadurch entsteht $\lambda\mid\mu$. So erhalten wir im Ganzen das Vorzeichen $(-1)^{\alpha\mid\beta + \kappa\mid\nu + \lambda\mid\mu}$. Wir würden denselben Werth, nur in verändertem Ausdruck, erhalten haben, wenn wir statt $\alpha\kappa\lambda$ irgend einen der drei übrigen Indices der ersten Gruppe herausgenommen hätten.} Diese Umformungen beruhen auf den Gleichungen~\FR{30-68}{(68)} bis \FR{34-79}{(79)} des ersten Theils, ausserdem auf den identischen Beziehungen zwischen den verschiedenen Producten $e$, $e_{\kappa}$, $e_{\kappa\lambda}$ und ihren Factoren $e_{\kappa\lambda\mu}$.

Wenn wir von den \Example{41}linearen Relationen zwischen den Quadraten der Theta-Functionen absehen, so haben alle quadratischen Gleichungen zwischen den ungraden $\Theta $ die Form:
\[
A\, \Theta _{a} \, \Theta _{b} +
A' \, \Theta _{a'} \, \Theta _{b'} +
A'' \, \Theta _{a''} \, \Theta _{b''} +
A''' \, \Theta _{a'''} \, \Theta _{b'''} = 0,
\]
wo $A$, $A'$, $A''$, $A'''$ constante Grössen bedeuten, und die Indices $a$, $b$, $a'$, $b'$ etc.\ den Bedingungen
\[
ab = a'b' = a''b'' = a'''b'''
\]
genügen. Es sei nämlich $m$ irgend ein von $0$ verschiedener Index. \Pg{37} Dieser muss sich im Ganzen auf $32$ Arten in zwei verschiedene Indices $a$, $b$ zerlegen lassen. Von diesen $32$ \Example{73}Zerlegungen wird die Hälfte so beschaffen sein, dass der eine Index grade, der andre ungrade ist. Bei den $16$ übrigen wird entweder $a$ und $b$ grade, oder $a$ und $b$ ungrade sein; und zwar wird die Anzahl der Zerlegungen der ersten Art $10$, die der zweiten Art $6$ betragen. Ist z.~B.\ $m = \kappa$, und $\alpha, \beta, \gamma, \delta, \epsilon, \zeta$ die 6 übrigen primitiven Indices, so erhalten wir eine Zerlegung von $m$ in zwei grade Indices $a$, $b$, wenn wir setzen: $a = \alpha\beta\gamma$, $b = \delta\epsilon\zeta$; in zwei ungrade, wenn wir $a = \alpha$, $b = \alpha\kappa$ setzen.

Zerlegen wir nun $m$ auf verschiedene Arten in ein Product zweier Indices, welche beide grade, oder beide ungrade sind: $m = ab$, $m = a'b'$ etc., so sind die Producte:
\[
\Theta _{a}\, \Theta _{b}, \quad
\Theta _{a'}\, \Theta _{b'}\quad \text{etc.}
\]
nach der Definition des \Go{\Here-s-1-3}{§~3} grade Theta-\Example{62}Functionen zweiter Ordnung mit der Charakteristik $(\mu^m, \nu^m)$. Die Anzahl der von einander \Example{43}linear unabhängigen Functionen dieser Art beträgt nach \Go{\Here-s-1-3}{§~3}: $\dfrac{2^\rho}{2}= 4$; daher muss zwischen je 5 derselben eine lineare homogene Gleichung bestehen. Wenn die Argumente gleich Null gesetzt werden, so verschwindet das Product $\Theta _{a} \, \Theta _{b}$, wenn $a$, $b$ ungrade Indices sind; dagegen erhält es einen von Null verschiedenen Werth, wenn $a$ und $b$ grade Indices sind. Daraus folgt, dass, wenn wir von den 5 Producten $\Theta _{a}\, \Theta _{b}$, $\Theta _{a'}\, \Theta _{b'}$ etc.\ in einem die Indices grade, in den übrigen ungrade annehmen, der Coefficient des einen Products gleich Null sein muss. Mit andern Worten: Wenn
\[
m = ab, \quad
m = a'b', \quad
m = a''b'' \quad \text{ etc}.
\]
die $6$ möglichen Zerlegungen des Index $m$ in Producte je zweier ungraden Indices sind, so sind je $4$ der $6$ Functionen
\[
\Theta _{a}\, \Theta _{b}, \quad
\Theta _{a'}\, \Theta _{b'},\quad
\Theta _{a''}\, \Theta _{b''}\quad \text{etc.}
\]
durch eine lineare homogene Gleichung mit constanten Coefficienten verbunden.

Der Index $m$ kann nun die drei verschiedenen Formen $\kappa$, $\kappa\lambda$, $\kappa\lambda\mu$ haben. Es seien $\alpha$, $\beta$, $\gamma$, $\delta$, $\kappa$, $\lambda$, $\mu$ die $7$ primitiven Indices in irgend welcher Reihenfolge; dann erkennen wir zunächst, indem wir $m = \kappa$ annehmen, dass durch drei Glieder der Gruppe
\[
\Theta _{\alpha} \, \Theta _{\alpha\kappa}, \quad
\Theta _{\beta}  \, \Theta _{\beta\kappa}, \quad
\Theta _{\gamma} \, \Theta _{\gamma\kappa}, \quad
\Theta _{\delta} \, \Theta _{\delta\kappa}, \quad
\Theta _{\lambda}\, \Theta _{\lambda\kappa}, \quad
\Theta _{\mu}    \, \Theta _{\mu\kappa}
\]
sich die drei übrigen linear und homogen ausdrücken lassen; wenn wir $m = \kappa\lambda$ setzen, dass dasselbe gilt für die Gruppe
\[
\Theta _{\alpha\kappa}\, \Theta _{\alpha\lambda}, \quad
\Theta _{\beta\kappa} \, \Theta _{\beta\lambda}, \quad
\Theta _{\gamma\kappa}\, \Theta _{\gamma\lambda}, \quad
\Theta _{\delta\kappa}\, \Theta _{\delta\lambda}, \quad
\Theta _{\mu\kappa}   \, \Theta _{\mu\lambda}, \quad
\Theta _{\kappa}      \, \Theta _{\lambda};
\]
\Pg{38} endlich, wenn wir $m = \kappa\lambda\mu = \alpha\beta\gamma\delta$ setzen, ergiebt sich dasselbe für die Producte
\[
\Theta _{\kappa}   \, \Theta _{\lambda\mu}, \quad
\Theta _{\lambda}     \, \Theta _{\mu\kappa}, \quad
\Theta _{\mu}         \, \Theta _{\kappa\lambda}, \quad
\Theta _{\alpha\delta}\, \Theta _{\beta\gamma}, \quad
\Theta _{\beta\delta} \, \Theta _{\gamma\alpha}, \quad
\Theta _{\gamma\delta}\, \Theta _{\alpha\beta}.
\]
Dieselben Eigenschaften übertragen sich natürlich auf die $\sigma$.

\Sect{2-2}{§~2.}{}{§ 2 [Drei Relationen zwischen den ungraden σ-Functionen]}

Alle diese Gleichungen zwischen den ungraden $\Theta $ oder $\sigma$ sind enthalten in der Fundamental-Gleichung~\FR{35-1}{(1)}. Wir heben aus ihnen drei hervor, durch welche die algebraischen Beziehungen, in denen die $28$ Functionen unter einander stehen, vollständig definirt sind.

I. \quad Wir setzen zunächst $k = 0,\, l = \kappa,\, m = \lambda\mu$. Dann erhalten wir, da $c_{kl} = 0$ ist:
\[
\sum_{\alpha = 0}^7
[ (-1)^{(\alpha, \kappa\alpha, \lambda\mu\alpha)}
  c_{\alpha\kappa\lambda\mu} c_{\alpha\lambda\mu}
  \, \Theta _{\alpha} \, \Theta _{\alpha\kappa}] = 0.
\]

Diejenigen Glieder dieser Summe, die sich auf die Indices $0, \, \kappa,\, \lambda,\, \mu$ beziehen, fallen fort, da in ihnen entweder $c_{\alpha\kappa\lambda\mu}$ oder $c_{\alpha\lambda\mu}$ gleich Null ist. Die Summe ist also nur zu erstrecken über die 4 primitiven Indices $\alpha$, $\beta$, $\gamma$, $\delta$. Es ist nun
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha) =
(\beta\gamma\delta\kappa\lambda\mu,\, \kappa\alpha,
\, \beta\gamma\delta\kappa);
\]
daher:
\[
K = \kappa, \quad
L = \beta\gamma\delta\kappa = \alpha\lambda\mu, \quad
M = \kappa;
\]
mithin:
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha) =
\kappa \mid \alpha + 0 \mid \kappa\alpha
+ \alpha \mid \lambda\mu\alpha;
\]
oder, da
\[
\alpha \mid \lambda\mu\alpha
\equiv \lambda\mu\alpha \mid \alpha \bmod 2
\]
ist:
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha)
\equiv \kappa\lambda\mu\alpha \mid \alpha
\equiv \beta\gamma\delta \mid \alpha.
\]
Wir erhalten demnach:
\[
\sum_{\alpha,\beta,\gamma,\delta}
\left[ -1)^{\alpha\kappa\lambda\mu \mid \alpha}\Sic{38}
c_{\alpha\kappa\lambda\mu} c_{\alpha\lambda\mu}
\, \Theta _{\alpha} \, \Theta _{\alpha\kappa} \right] = 0.
\]
$\alpha\kappa\lambda\mu$ können wir ersetzen durch $\beta\gamma\delta$. Unter dem Summenzeichen steht dann ein Ausdruck, der in Bezug auf die Indices $\beta,\, \gamma,\, \delta$ symmetrisch ist. Durch Vertauschung von $\alpha$, $\beta$, $\gamma$, $\delta$ unter einander erhält derselbe vier Werthe; die Summe dieser vier Werthe ist Null. Dies bezeichnen wir so:
\[
{\SumS{\alpha,\beta,\gamma,\delta}} \left\{
(-1)^{\beta\gamma\delta \mid \alpha}
c_{\beta\gamma\delta} c_{\alpha\lambda\mu}
\, \Theta _{\alpha} \, \Theta _{\alpha\kappa} \right\} = 0.
\]
Dividiren wir diese Gleichung durch $c_0^2$, und ersetzen jedes $\Theta _m$ durch $l_m\sigma_{m}$, so ergiebt sich:
\[
{\SumS{\alpha,\beta,\gamma,\delta}} \left\{
(-1)^{\beta\gamma\delta \mid \alpha}
e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
l_{\alpha}l_{\alpha\kappa} \sigma_{\alpha}\sigma_{\alpha\kappa}
\right\} = 0.
\]
\Pg{39} Nun ist, nach \FR{30-68}{(68)} und \FR{34-79}{(79)}:
\begin{align*}
 &e_{\alpha\lambda\mu} = \frac{e}{r}
 \ \frac{e_{\alpha\lambda} e_{\alpha\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\lambda} e_{\mu}}
 \ \frac{1}{l_{\alpha} l_{\lambda} l_{\mu} f_{\alpha\lambda\mu}},  \\
 &e_{\beta\gamma\delta} = \frac{e}{r}
 \ \frac{e_{\alpha\kappa} e_{\alpha\lambda} e_{\alpha\mu}
       e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\kappa} e_{\lambda} e_{\mu}}
 \ \frac{1}{l_{\beta} l_{\gamma} l_{\delta} f_{\beta\gamma\delta}},
\end{align*}
(da die Identität stattfindet:
\[
\left.
 \frac{e_{\alpha\kappa} e_{\alpha\lambda} e_{\alpha\mu}
       e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\kappa} e_{\lambda} e_{\mu}}
 = \frac{e_{\beta\gamma} e_{\beta\delta} e_{\gamma\delta}}
        {e_{\beta} e_{\gamma} e_{\delta}}
\right),
\]
\[
 l_{\alpha} l_{\alpha\kappa}
 = \frac{f}{rg^2} \ \frac{g_{\alpha}g_{\kappa}}{l_{\kappa}e_{\alpha\kappa}},
\]
folglich:
\[
e_{\beta\gamma\delta} e_{\alpha\lambda\mu} l_{\alpha} l_{\alpha\kappa}
 = \frac{e^2f}{r^3g^2l}
 \ \frac{e_{\alpha\lambda}^2 e_{\alpha\mu}^2 e_{\lambda\mu}^2
       e_{\kappa\lambda} e_{\kappa\mu}}
      {e_{\alpha}^2 e_{\lambda}^2 e_{\mu}^2 e_{\kappa}}
 \ \frac{g_{\alpha}g_{\kappa}}{f_{\alpha\lambda\mu}f_{\beta\gamma\delta}}.
\]
Ferner ist, nach \FR{31-73}{(73)} und \FR{31-75}{(75)}:
\begin{align*}
\frac{e_{\alpha\lambda}^2 e_{\alpha\mu}^2 e_{\lambda\mu}^2}
     {e_{\alpha}^2 e_{\lambda}^2 e_{\mu}^2}
 &= \frac{g^9}{f^6}
\ \frac{f_{\alpha\lambda} f_{\alpha\mu} f_{\lambda\mu}}
     {f_{\alpha} f_{\lambda} f_{\mu} g_{\alpha} g_{\lambda} g_{\mu}},\\
\intertext{und dieses ist, wie aus der Identität \FR{27-55}{(55)} hervorgeht:}
   &= \frac{g^9}{f^7}
 \ \frac{f_{\alpha\lambda\mu} f_{\beta\gamma\delta}
         f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
         f_{\beta\gamma\kappa}} {g_{\alpha} g_{\lambda} g_{\mu}}.
\end{align*}
Mithin ist:
\[
 e_{\alpha\lambda\mu} e_{\beta\gamma\delta} l_{\alpha} l_{\alpha\kappa}
 = \frac{e^2 g^7 g_{\kappa} e_{\kappa\lambda} e_{\kappa\mu}}
        {r^3 l f^6 e_{\kappa} g_{\lambda} g_{\mu}}
  f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}.
\]
Wenn wir diesen Werth des Coefficienten in die Gleichung einsetzen, den gemeinsamen Factor aller Glieder aber fortlassen, so erhalten wir:
\[
 \SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
 \sigma_{\alpha} \sigma_{\alpha\kappa} \right\} =  0.
\]

II. \quad Wir setzen ferner:
\[
 k = \kappa, \quad l = \lambda, \quad m = \lambda\mu\nu.
\]
Dann ergiebt die Hauptgleichung, da wiederum $c_{kl} = 0$ ist:
\[
 \sum_{\alpha=0}^7 \left[
 (-1)^{(\kappa\alpha, \lambda\alpha, \lambda\mu\nu\alpha)}
 c_{\alpha\kappa\mu\nu} c_{\alpha\lambda\mu\nu}
 \, \Theta _{\alpha\kappa} \, \Theta _{\alpha\lambda} \right] = 0.
\]
Hier fallen diejenigen Glieder fort, welche sich auf die Indices $\kappa$, $\lambda$, $\mu$, $\nu$ beziehen. Nennen wir die drei übrigen $\alpha$, $\beta$, $\gamma$, so ist demnach:
\[
 \sum_{\alpha, \beta, \gamma} \left[
 (-1)^{(\kappa\alpha, \lambda\alpha, \lambda\mu\nu\alpha)}
 c_{\alpha\kappa\mu\nu} c_{\alpha\lambda\mu\nu}
 \, \Theta _{\alpha\kappa} \, \Theta _{\alpha\lambda} \right]
 + (-1)^{(\kappa, \lambda, \lambda\mu\nu)}
      c_{\kappa\mu\nu} c_{\lambda\mu\nu}
 \, \Theta _{\kappa} \, \Theta _{\lambda} = 0.
\]
Es ist nun zunächst
\[
 (\kappa,\, \lambda,\, \lambda\mu\nu)
 = (\alpha\beta\gamma\lambda\mu\nu,\
    \alpha\beta\gamma\kappa\mu\nu,\, \alpha\beta\gamma\kappa);
\]
daher:
\[
 K = \alpha\beta\gamma\kappa = \lambda\mu\nu, \quad
 L = \alpha\beta\gamma = \kappa\lambda\mu\nu, \quad
 M = \alpha\beta\gamma\mu\nu = \kappa\lambda;
\]
\Pg{40} mithin:
\[
(\kappa,\, \lambda,\, \lambda\mu\nu)
=\lambda\mu\nu \mid \kappa + \kappa\mid\lambda +\kappa\mid \lambda \mu \nu,
\]
und dies ist $\equiv \lambda \mid \kappa \bmod 2$.

Bei der Bildung von $(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha )$ ist $K =\lambda \alpha$, $L=\alpha$, $M =\alpha $; mithin
\[
(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha)=\lambda \alpha \mid \kappa\alpha
+ \lambda \mu \nu \mid\lambda\alpha + \lambda  \mid\lambda \mu \nu \alpha.
\]
Durch Zerlegung finden wir
\begin{align*}
 \lambda\alpha\mid \kappa \alpha&\equiv\lambda\mid \kappa +\lambda\mid\alpha
   + \alpha\mid \kappa +\alpha\mid\alpha, \\
 \lambda \mu \nu \mid \lambda \alpha  &\equiv  \lambda \mu \nu \mid \lambda
   + \lambda \mu \nu \mid\alpha,\\
 \lambda \mid \lambda \mu \nu \alpha &\equiv\lambda \mid\lambda \mu \nu
   + \lambda \mid\alpha;
\end{align*}
mithin, da $ \lambda \mu \nu \mid \lambda +\lambda \mid\lambda \mu \nu \equiv 0 \bmod 2$ ist:
\[
(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha ) \equiv
\lambda \mid \kappa+ \alpha \mid\alpha + \alpha \mid \kappa+\lambda \mu \nu \mid\alpha.
\]

Dies ist congruent $1+\lambda \mid \kappa + \alpha \kappa\lambda \mu \nu \mid\alpha$; somit ergiebt sich:
\[
\sum_{\alpha,\beta,\gamma}\left[(-1)^{\alpha \kappa\lambda \mu \nu\mid\alpha}
c_{\alpha \kappa\mu \nu}c_{\alpha\lambda\mu\nu}
\, \Theta _{\alpha \kappa}\, \Theta _{\alpha \lambda} \right]
= c_{\kappa\mu \nu}c_{\lambda \mu \nu}\, \Theta _{\kappa}\, \Theta _{\lambda}.
\]
Diese Gleichung lässt sich, ähnlich wie die vorige, in folgender Form schreiben:
\[
 \SumS{\alpha,\beta,\gamma}\left\{(-1)^{\beta \gamma \mid\alpha}
 c_{\beta \gamma \lambda}c_{\beta \gamma \kappa}\, \Theta _{\alpha \kappa}
 \, \Theta _{\alpha \lambda} \right\}
 = c_{\kappa\mu \nu}c_{\lambda \mu \nu}\, \Theta _{\kappa}\, \Theta _{\lambda};
\]
oder, wenn wir die Grössen $\sigma$ einführen:
\[
 \SumS{\alpha,\beta,\gamma}\left\{(-1)^{\beta \gamma \mid\alpha}
 \frac
  {e_{\beta \gamma \lambda}e_{\beta \gamma \kappa}l_{\alpha \kappa}
    l_{\alpha \lambda}}
  {e_{\kappa\mu \nu}e_{\lambda \mu \nu}l_{\kappa}l_{\lambda}}
  \sigma_{\alpha \kappa} \sigma_{\alpha \lambda}\right\}
 =\sigma_{\kappa} \sigma_{\lambda}.
\]
Nun sind noch die Coefficienten in einfacherer Form darzustellen. Nach \FR{30-68}{(68)} ist:
\begin{align*}
e_{\beta \gamma \lambda} &= \frac{e}{r}
\ \frac{e_{\alpha \kappa}e_{\alpha \mu}e_{\alpha \nu}e_{\kappa\mu}
        e_{\kappa\nu}e_{\mu \nu}}
       {e_{\alpha}e_{\kappa}e_{\mu}e_{\nu}}
\ \frac{1}{l_{\beta}l_{\gamma}l_{\lambda}f_{\beta \gamma \lambda}},
\\
e_{\kappa\mu \nu} &= \frac{e}{r}
\ \frac{e_{\kappa\mu}e_{\kappa\nu}e_{\mu\nu}}
       {e_{\kappa}e_{\mu}e_{\nu}}
\ \frac{1} {l_{\kappa}l_{\mu}l_{\nu}f_{\kappa\mu \nu}};
\end{align*}
daher:
\begin{align*}
   \frac{e_{\beta \gamma \lambda}}{e_{\kappa\mu \nu}}
&= \frac{e_{\alpha \kappa}e_{\alpha \mu}e_{\alpha \nu}}{e_{\alpha}}
\  \frac{l_{\kappa}l_{\mu}l_{\nu}f_{\kappa\mu \nu}}
       {l_{\beta}l_{\gamma}l_{\lambda}f_{\beta \gamma \lambda}}.
\intertext{Ebenso ist:}
   \frac{e_{\beta \gamma \kappa}}{e_{\lambda \mu \nu}}
&= \frac{e_{\alpha \lambda}e_{\alpha \mu}e_{\alpha \nu}}{e_{\alpha}}
\  \frac{l_{\lambda}l_{\mu}l_{\nu}}{l_{\beta}l_{\gamma}l_{\kappa}}
\  \frac{f_{\lambda \mu \nu}}{f_{\beta \gamma \kappa}}.
\end{align*}
Endlich folgt aus \FR{34-79}{(79)}:
\[
\frac{l_{\alpha \kappa}l_{\alpha \lambda}}{l_{\kappa}l_{\lambda}}
= \frac{f^2} {r^2g^4}\
\frac{g^2_{\alpha} g_{\kappa} g_{\lambda}}{l^2_{\alpha}l^2_{\kappa}
l^2_{\lambda} e_{\alpha \kappa} e_{\alpha \lambda}}.
\]
Die Multiplication dieser drei Gleichungen ergiebt:
\[
\frac{e_{\beta\gamma \lambda} e_{\beta \gamma \kappa} l_{\alpha \kappa} l_{\alpha\lambda}}
{e_{\kappa \mu \nu} e_{\lambda \mu \nu} l_{\kappa} l_{\lambda}} =
\frac{f^2}{r^2g^4} \ \frac{e^2_{\alpha \mu} e^2_{\alpha \nu}} {e^2_{\alpha}}\
\frac{l^2_{\mu}l^2_{\nu}g^2_{\alpha}g_{\kappa}g_{\lambda}f_{\kappa\mu \nu}f_{\lambda \mu \nu}}
{l^2_{\alpha} l^2_{\beta} l^2_{\gamma} l^2_{\kappa} l^2_{\lambda} f_{\beta \gamma \kappa}  f_{\beta\gamma\lambda}}.
\]
\Pg{41} Nun ist
\begin{gather*}
\frac{l^2_{\mu} l^2_{\nu}}
{l^2_{\alpha} l^2_{\beta} l^2_{\gamma} l^2_{\kappa} l^2_{\lambda}} =
\frac{l^4_{\mu} l^4_{\nu}}{l^2}
=
\frac{r^2 g^2}{f_{\mu} f_{\nu} g^3_{\mu} g^3_{\nu}},   \\
\frac{e^2_{\alpha\mu} e^2_{\alpha\nu}}{e^2_{\alpha}}
=
\frac{g}{f}
\ \frac{g^2_{\mu} g^2_{\nu}}{g_{\alpha}}
\ \frac{f_{\alpha\mu} f_{\alpha\nu}}{f_{\alpha}};
\end{gather*}
dadurch geht der vorstehende Ausdruck über in:
\[
\frac{f}{g}
\ \frac{g_{\alpha} g_{\kappa} g_{\lambda}}{g_{\mu} g_{\nu}}
\ \frac{f_{\alpha\mu} f_{\alpha\nu} f_{\kappa\mu\nu} f_{\lambda\mu\nu}}
{f_{\alpha} f_{\mu} f_{\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda}}.
\]
Hier wenden wir wieder die Formel an:
\[
\frac{f f_{\alpha\mu} f_{\alpha\nu} f_{\mu\nu}}
{f_{\alpha} f_{\mu} f_{\nu}}
=
f_{\alpha\mu\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}.
\]
Dadurch wird
\[
\frac{e_{\beta\gamma\lambda} e_{\beta\gamma\kappa} l_{\alpha\kappa} l_{\alpha\lambda}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu} l_{\kappa} l_{\lambda}}
=
\frac{g_{\alpha} g_{\kappa} g_{\lambda}}
{g g_{\mu} g_{\nu}}\
\frac{f_{\kappa\mu\nu} f_{\lambda\mu\nu} f_{\alpha\mu\nu} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\mu\nu}},
\]
oder, da
\begin{gather*}
f_{\mu\nu} = f_{\kappa\mu\nu} f_{\lambda\mu\nu} f_{\alpha\mu\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}, \\
g = g_{\alpha} g_{\kappa} g_{\lambda} g_{\mu} g_{\nu} g_{\beta} g_{\gamma}
\end{gather*}
ist:
\[
\frac{e_{\beta\gamma\lambda} e_{\beta\gamma\kappa} l_{\alpha\kappa} l_{\alpha\lambda}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu} l_{\kappa} l_{\lambda}}
=
\frac{1}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu}}
\ \frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\beta\mu\nu} f_{\gamma\mu\nu}}.
\]
Nachdem auf diese Weise die Ausdrücke der Coefficienten transformirt sind, nimmt unsere Gleichung folgende Form an:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\ \frac{\sigma_{\alpha\kappa}\sigma_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu}}  \right\}
=
\sigma_{\kappa}\sigma_{\lambda}.
\]

III. \quad Eine dritte Relation zwischen den ungraden $\sigma$ erhalten wir, indem wir setzen:
\[
k = \delta, \quad l = \kappa\lambda\mu\delta, \quad
m = \kappa\delta.
\]
Dann ergiebt sich:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\sum^{7}_{\alpha = 0}
\left[ (-1)^{(\delta\alpha, \kappa\lambda\mu\delta\alpha, \kappa\delta\alpha)}
c_{\lambda\mu\delta\alpha}
c_{\kappa\delta\alpha}
\, \Theta _{\delta\alpha}
\, \Theta _{\kappa\lambda\mu\delta\alpha}
\right].
\]
Hier verschwinden die Coefficienten für die Werthe $0,\, \kappa,\, \lambda,\, \mu,\, \delta$ des Summations-Index $\alpha$. Diese Gleichung nimmt deshalb, wenn wir durch $\alpha,\, \beta,\, \gamma$ die drei von $\kappa,\, \lambda,\, \mu,\, \delta$ verschiedenen primitiven Indices bezeichnen, die Form an:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\delta\alpha, \kappa\lambda\mu\delta\alpha, \kappa\delta\alpha)}
c_{\lambda\mu\delta\alpha}
c_{\kappa\delta\alpha}
\, \Theta _{\delta\alpha}
\, \Theta _{\kappa\lambda\mu\delta\alpha}
\right\},
\]
oder, da $\kappa\,\lambda\,\mu\,\delta\,\alpha = \beta\,\gamma$ ist:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\delta\alpha,\beta\gamma,\kappa\delta\alpha)}
c_{\kappa\beta\gamma}
c_{\kappa\alpha\delta}
\, \Theta _{\beta\gamma}
\, \Theta _{\alpha\delta}
\right\}.
\]
\Pg{42} Nun ist
\[
(\delta\alpha,\, \beta\gamma,\, \kappa\delta\alpha) =
(\delta\alpha,\, \beta\gamma,\, \lambda\mu\beta\gamma).
\]
Bilden wir hier wieder die grössten gemeinsamen Theiler der Indices $k = \delta\alpha,\, l = \beta\gamma,\, m = \lambda\mu\beta\gamma$, so erhalten wir:
\[
K = \beta\gamma, \quad
L = 0, \quad
M = 0;
\]
es ist also
\[
(\delta\alpha,\, \beta\gamma,\, \kappa\delta\alpha) =
\beta\gamma \mid \delta\alpha + \kappa\delta\alpha \mid \beta\gamma
+ \beta\gamma \mid \kappa\delta\alpha,
\]
und dies ist $\equiv \beta\gamma \mid \delta\alpha \bmod 2$, da von den drei Indices $\kappa\delta\alpha$, $\beta\gamma$, $\kappa\delta\alpha\beta\gamma$ zwei ungrade sind, der dritte grade. Wir erhalten demnach:
\[
c_{0}c_{\kappa\lambda\mu}
\, \Theta _{\kappa}\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
c_{\kappa\beta\gamma}c_{\kappa\alpha\delta}
\, \Theta _{\beta\gamma}\, \Theta _{\alpha\delta}\right\},
\]
oder:
\[
e_{\kappa\lambda\mu} l_{\kappa} l_{\lambda\mu}
\sigma_{\kappa}\sigma_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
e_{\kappa\beta\gamma} e_{\kappa\alpha\delta}
l_{\beta\gamma} l_{\alpha\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\}.
\]
Nun haben wir den Coefficienten:
\[
Q = \frac{e_{\kappa\beta\gamma} e_{\kappa\alpha\delta} l_{\beta\gamma} l_{\alpha\delta}}
{e_{\kappa\lambda\mu} l_{\kappa} l_{\lambda\mu}}
\]
umzuformen. Wir bilden zunächst:
\[
q = \frac{e_{\kappa\beta\gamma} l_{\beta\gamma}}
{l_{\kappa}}.
\]
Es ist nach den Formeln~\FR{30-68}{(68)} und \FR{34-79}{(79)} des ersten Theils:
\[
e_{\kappa\beta\gamma} =
\frac{ee_{\kappa\beta} e_{\kappa\gamma} e_{\beta\gamma}}
{re_{\kappa} e_{\beta} e_{\gamma} l_{\kappa} l_{\beta} l_{\gamma} f_{\kappa\beta\gamma}}, \quad
l_{\beta\gamma} =
\frac{fg_{\beta}g_{\gamma}}
{rg^2l_{\beta} l_{\gamma} e_{\beta\gamma}};
\]
daher:
\[
q = \frac{f e e_{\kappa\beta} e_{\kappa\gamma} g_{\beta} g_{\gamma}}
{r^2 g^2 e_{\kappa} e_{\beta} e_{\gamma} l^2_{\kappa} l^2_{\beta} l^2_{\gamma} f_{\kappa\beta\gamma}}.
\]
Nun ist nach \FR{30-69}{(69)}
\[
e_{\kappa} l^2_{\kappa} =
 -r^4 l^2 g_{\kappa};
\]
Daher:
\[
e_{\kappa} e_{\beta} e_{\gamma} l^2_{\kappa} l^2_{\beta} l^2_{\gamma} =
- r^{12} l^6 g_{\kappa}g_{\beta}g_\gamma{},
\]
mithin:
\[
q = \frac{-f e e_{\kappa\beta} e_{\kappa\gamma}}
{r^{14} l^6 g^2 g_{\kappa} f_{\kappa\beta\gamma}}.
\]

Nach \FR{31-71}{(71)} und \FR{31-72}{(72)} ist aber:
\[
-e = \frac{f^4}{g^5}, \quad r^{14} l^6 = \frac{f^6}{g^8};
\]
folglich:
\[
q = \frac{g}{f}
\ \frac{e_{\kappa\beta} e_{\kappa\gamma}}
{g_{\kappa} f_{\kappa\beta\gamma}}.
\]
Da nun
\[
Q = \frac{e_{\kappa\beta\gamma} l_{\beta\gamma}}
{l_{\kappa}}\cdot
\frac{e_{\kappa\alpha\delta} l_{\alpha\delta}}
{l_{\kappa}}\cdot
\frac{l_{\kappa}}
{e_{\kappa\lambda\mu} l_{\lambda\mu}}
\]
\Pg{43} ist, so erhalten wir:
\[
Q = \frac{g}{f}\
\frac{e_{\kappa\beta}e_{\kappa\gamma}e_{\kappa\alpha}e_{\kappa\delta}}
{g_{\kappa}e_{\kappa\lambda}e_{\kappa\mu}}\cdot
\frac{f_{\kappa\lambda\mu}}
{f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}}.
\]
Es ist aber:
\[
e_{\kappa\beta}e_{\kappa\gamma}e_{\kappa\alpha}e_{\kappa\delta}e_{\kappa\lambda}e_{\kappa\mu} =
e^2_{\kappa} =
\frac{f^3}{g^5}f_{\kappa}g^5_{\kappa},
\]
\[
e^2_{\kappa\lambda}e^2_{\kappa\mu} =
\frac{f^2}{g^4}g^4_{\kappa}g^2_{\lambda}g^2_{\mu}f_{\kappa\lambda}f_{\kappa\mu};
\]
mithin ergiebt sich:
\[
Q = \frac{f_{\kappa}f_{\kappa\lambda\mu}}
{g^2_{\lambda}g^2_{\mu}f_{\kappa\lambda}f_{\kappa\mu}f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}}.
\]
Nun ist, wenn wir die Producte $f_{\kappa},\, f_{\kappa\lambda},\, f_{\kappa\mu}$ auflösen:
\[
\frac{f_{\kappa}f_{\kappa\lambda\mu}}
{f_{\kappa\lambda}f_{\kappa\mu}} =
f_{\kappa\alpha\beta}f_{\kappa\alpha\gamma}f_{\kappa\alpha\delta}f_{\kappa\beta\gamma}
f_{\kappa\beta\delta}f_{\kappa\gamma\delta};
\]
folglich erhalten wir:
\[
Q = \frac{f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}}
{g^2_{\lambda}g^2_{\mu}}.
\]

Durch diese Umformung der Coefficienten nimmt die aufgestellte Gleichung folgende Gestalt an:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\} =
g^2_{\lambda}g^2_{\mu}\sigma_{\kappa}\sigma_{\lambda\mu}.
\]
Dadurch ist jetzt folgendes System von Relationen gefunden:
\FA{43-4}\[
\tag{4}
\left\{
\begin{aligned}
&(\text{A})\quad\SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
\sigma_{\alpha}\sigma_{\alpha\kappa}\right\} = 0,\\
&(\text{B})\quad\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}}{f_{\beta\mu\nu}f_{\gamma\mu\nu}}\
\frac{\sigma_{\alpha\kappa}\sigma_{\alpha\lambda}}{g_{\beta}g_{\gamma}g^2_{\mu}g^2_{\nu}}\right\} =
\sigma_{\kappa}\sigma_{\lambda},\\
&(\text{C})\quad\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\} =
g^2_{\lambda}g^2_{\mu}\sigma_{\kappa}\sigma_{\lambda\mu}.\\
\end{aligned}
\right.
\]

\Sect{2-3}{§~3.}{}{§ 3 [Darstellung der Producte σκσλσκλ durch sechs Grössen L]}

Wir gehen aus von der ersten Gleichung dieses Systems. Das Product $\sigma_{\kappa}\sigma_{\lambda}\sigma_{\kappa\lambda}$ bezeichnen wir durch $\phi_{\kappa\lambda}$:
\[
\sigma_{\kappa}\sigma_{\lambda}\sigma_{\kappa\lambda} =
\phi_{\kappa\lambda}(\kappa\lessgtr\lambda).
\]

Die Gleichung~\FR{43-4}{(A)} zeigt dann, dass zwischen den vier Grössen $\phi_{\alpha\kappa}$, $\phi_{\beta\kappa}$, $\phi_{\gamma\kappa}$, $\phi_{\delta\kappa}$ eine lineare Gleichung
\[
\SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\right\} = 0\\
\]
besteht. Hieraus folgt, dass sich die $21$ Grössen $\phi_{\kappa\lambda}$ durch sechs unter ihnen linear darstellen lassen. Denn es lässt sich $\phi_{15},\, \phi_{16},\, \phi_{17}$ durch $\phi_{12},\, \phi_{13},\, \phi_{14}$; $\phi_{25},\, \phi_{26},\, \phi_{27}$ durch $\phi_{12},\, \phi_{23},\, \phi_{24}$; und $\phi_{35},\, \phi_{36},\, \phi_{37}$ durch $\phi_{13},\, \phi_{23},\, \phi_{34}$ darstellen; endlich $\phi_{56}$, $\phi_{57},\, \phi_{67}$ durch die \Pg{44} schon dargestellten ausdrücken; so dass schliesslich alle $\phi_{\kappa\lambda}$ lineare Functionen von $\phi_{12},\, \phi_{13},\, \phi_{14},\, \phi_{23},\, \phi_{24},\, \phi_{34}$ werden. Um aber die Symmetrie zu wahren, wollen wir die $21$ Grössen $\phi_{\kappa\lambda}$ durch sechs neue Grössen, die von den Indices unabhängig sind, ausdrücken.

Wenn wir eine quadratische Form aufstellen:
\[
\xi^2 L_{11} + 2\xi\eta L_{12} + 2\xi\zeta L_{13} + \eta^2L_{22} + 2\eta\zeta L_{23} + \zeta^2L_{33},
\]
und in dieser für $\xi$, $\eta$, $\zeta$ die gemeinsamen Werthsysteme der beiden Gleichungen $a_{\kappa}\xi + b_{\kappa}\eta + c_{\kappa}\zeta = 0$, $a_{\lambda}\xi + b_{\lambda}\eta + c_{\lambda}\zeta = 0$ einsetzen:
\[
  \xi = b_{\kappa}c_{\lambda} - c_{\kappa}b_{\lambda}, \quad
  \eta = c_{\kappa}a_{\lambda} - a_{\kappa}c_{\lambda}, \quad
  \zeta = a_{\kappa}b_{\lambda} - b_{\kappa}a_{\lambda},
\]
so lässt sich zeigen, dass zwischen den $21$ Ausdrücken $\Phi_{\kappa\lambda}$, welche wir so erhalten, dieselben Gleichungen bestehen, wie zwischen den Grössen $\phi_{\kappa\lambda}$. Zu diesem Zweck bilden wir die Summe
\[
S = \SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa} \Phi_{\alpha\kappa}\right\}
\]
und betrachten in dieser $a_{\delta}$, $b_{\delta}$, $c_{\delta}$ als veränderliche Grössen, die übrigen Parameter dagegen und die Grössen $L$ als Constanten. Setzen wir dann $a_{\delta} = a_{\alpha}$, $b_{\delta} = b_{\alpha}$, $c_{\delta} = c_{\alpha}$, so verschwindet der Factor
\[
f_{\delta\alpha\kappa} = (-1)^{\delta \mid \alpha\kappa\,+\,\alpha \mid \kappa}
\begin{vmatrix}
  a_{\delta}    &b_{\delta}    &c_{\delta}  \\
  a_{\alpha}    &b_{\alpha}    &c_{\alpha}  \\
  a_{\kappa} &b_{\kappa} &c_{\kappa}
\end{vmatrix}
\]
des zweiten und dritten Gliedes; die vorgelegte Summe reducirt sich daher auf folgende:
\[
S = (-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa} \Phi_{\alpha\kappa} +
(-1)^{\alpha\beta\gamma \mid \delta}
f_{\beta\gamma\kappa} f_{\gamma\alpha\kappa} f_{\alpha\beta\kappa} \Phi_{\delta\kappa}.
\]
Nun ist, unter der gemachten Voraussetzung:
\begin{gather*}
f_{\gamma\delta\kappa} = (-1)^{\alpha\delta \mid \gamma\kappa} f_{\gamma\alpha\kappa}, \quad
f_{\delta\beta\kappa} = (-1)^{\alpha\delta \mid \beta\kappa} f_{\alpha\beta\kappa}, \\
\Phi_{\alpha\kappa} = \Phi_{\delta\kappa};
\end{gather*}
es ist also
\[
S = ((-1)^{\beta\gamma\delta \mid \alpha +\alpha\delta \mid \gamma\kappa
+\alpha\delta \mid \beta\kappa} + (-1)^{\alpha\beta\gamma \mid \delta})
f_{\beta\gamma\kappa} f_{\gamma\alpha\kappa} f_{\alpha\beta\kappa} \Phi_{\delta\kappa}.
\]
Nun ist aber
\[
\beta\gamma\delta \mid \alpha +\alpha\delta \mid \gamma\kappa +\alpha\delta \mid \beta\kappa \equiv
1 + \alpha\beta\gamma \mid \delta \bmod 2;
\]
folglich ist $S = 0$. -- Ebenso lässt sich zeigen, dass $S$ verschwindet, wenn $(a_{\delta},\, b_{\delta},\, c_{\delta})$ $= (a_{\beta},\, b_{\beta},\, c_{\beta})$  oder $= (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$ gesetzt wird. Endlich ist offenbar, dass jedes Glied von $S$, und zwar von der zweiten Ordnung, verschwindet, wenn $(a_{\delta},\, b_{\delta},\, c_{\delta}) =(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ gesetzt wird. Nun ist aber $S$ eine homogene quadratische Function von $(a_{\delta},\, b_{\delta},\, c_{\delta})$; da diese an einer Stelle von der zweiten Ordnung, und ausserdem an drei andern unabhängigen Stellen verschwindet, so muss sie \Example{35}identisch gleich Null sein. Damit ist der ausgesprochene Satz bewiesen.

Daraus folgt nun, dass alle $21$ Grössen $\Phi_{\kappa\lambda}$ dieselben Functionen von $\Phi_{12}$, $\Phi_{13} \cdots\Phi_{34}$ sind, wie $\phi_{\kappa\lambda}$ von $\phi_{12}$, $\phi_{13} \cdots \phi_{34}$. Daraus geht \Pg{45} hervor, dass, wenn wir die sechs Grössen $L$ so bestimmen, dass die sechs linearen Gleichungen
\[
\phi_{12} = \Phi_{12};\
\phi_{13} = \Phi_{13} \cdots, \
\phi_{34} = \Phi_{34}
\]
erfüllt werden, allgemein $\phi_{\kappa\lambda} = \Phi_{\kappa\lambda}$ ist. Auf diese Weise sind also die $21$ Grössen $\phi_{\kappa\lambda} = \sigma_{\kappa} \sigma_{\lambda} \sigma_{\kappa\lambda}$ in folgender Form dargestellt:
\FA{45-5}\[
\tag{5}
 \left\{
 \begin{aligned}
 \phi_{\kappa\lambda} &= \xi^2 L_{11} + 2\xi\eta L_{12}
 + 2\xi\zeta L_{13} + \eta^2 L_{22} + 2\eta\zeta L_{23}
 + \zeta^2 L_{33}   \\
 \xi  &= b_{\kappa}c_{\lambda} - c_{\kappa}b_{\lambda}, \quad
 \eta  = c_{\kappa}a_{\lambda} - a_{\kappa}c_{\lambda}, \quad
 \zeta = a_{\kappa}b_{\lambda} - b_{\kappa}a_{\lambda}.
\end{aligned}
\right.
\]

\Sect{2-4}{§~4.}{}{§ 4 [Die Grössen φ, χ, ψ]}

Wir führen nun eine Anzahl neuer Bezeichnungen ein. Das Product aller sieben Grössen $\sigma_1,\, \sigma_2 \cdots \sigma_7$, bezeichnen wir durch $\widetilde{\omega}$; ferner das Product von $\sigma_{\kappa\lambda}$ in diejenigen fünf der Grössen $\sigma_1,\, \sigma_2 \cdots \sigma_7$, deren Indices von $\kappa$ und $\lambda$ verschieden sind, mit $\chi_{\kappa\lambda}$; endlich das Product von $\widetilde{\omega}$ in das Quadrat irgend einer der $28$ ungraden $\sigma$-Functionen $ \widetilde{\omega} \sigma_m^2$ mit $\psi_m$. Danach ist:
\FA{45-6}\[
\tag{6}
\left\{\begin{aligned}
\widetilde{\omega}
 &= \sigma_1 \sigma_2 \sigma_3 \sigma_4 \sigma_5 \sigma_6 \sigma_7 \\
\phi_{\kappa\lambda}
 &=  \sigma_{\kappa} \sigma_{\lambda} \sigma_{\kappa\lambda}   \\
\chi_{\kappa\lambda}
 &= \sigma_{\alpha} \sigma_{\beta} \sigma_{\gamma} \sigma_{\mu}
    \sigma_{\nu} \sigma_{\kappa\lambda}
  = \frac{\widetilde{\omega} \sigma_{\kappa\lambda}}
         {\sigma_{\kappa} \sigma_{\lambda}}       \\
\psi_m &= \widetilde{\omega} \sigma_m^2.
\end{aligned} \right.
\]
Es ist dann $\phi_{\kappa\lambda}$ ein Product dreier, $\chi_{\kappa\lambda}$ ein Product von sechs, $\psi_m$ von neun $\sigma$-Functionen, und es ist offenbar
\[
 \psi_{\kappa\lambda} = \phi_{\kappa\lambda} \chi_{\kappa\lambda}.
\]

Wenn wir diese Ausdrücke in die zweite und dritte der Gleichungen~\FR{43-4}{(3)}\Sic{39} einführen, so erhalten wir:
\FA{45-7}\[
\tag{7}
\left\{\begin{aligned}
&\text{(A)} \quad \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 f_{\kappa\gamma\alpha} f_{\kappa\beta\delta}
 f_{\kappa\alpha\beta} f_{\kappa\gamma\delta}
 \phi_{\beta\gamma} \phi_{\alpha\delta} \right\}
 = g_{\lambda}^2 g_{\mu}^2 \chi_{\lambda\mu}, \\
&\text{(B)} \quad \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha}
 \frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}
        \phi_{\alpha\kappa} \chi_{\alpha\lambda}}
      {g_{\beta} g_{\gamma} g_{\mu}^2 g_{\nu}^2
        f_{\beta\mu\nu} f_{\gamma\mu\nu}} \right\}
 = \psi_{\kappa}, \\
&\text{(C)} \quad \phi_{\kappa\lambda} \chi_{\kappa\lambda}
 = \psi_{\kappa\lambda}.
\end{aligned} \right.
\]

Die erste dieser Gleichungen wird aus der letzten Formel des Systems~\FR{36-3}{(3)}\Sic{40} gewonnen, indem man dieselbe mit $\sigma_{\alpha} \sigma_{\beta} \sigma_{\gamma} \sigma_{\delta}$ multiplicirt, die zweite, indem man \FR{43-4}{(B)} mit $\dfrac{\widetilde{\omega} \sigma_{\kappa}}{\sigma_{\lambda}}$ multiplicirt. Diese Formeln lassen sich nun in folgender Weise auffassen. Durch die Gleichung~\FR{45-5}{(5)} sind die Grössen $\phi$ dargestellt als homogene lineare Functionen der sechs Grössen $L$. Setzen wir diese Ausdrücke in \FR{45-7}{(A)} ein, so verwandelt sich $\chi_{\lambda\mu}$ in eine homogene quadratische Function derselben Grössen; die beiden letzten Gleichungen zeigen dann, dass $ \psi_{\kappa},\, \psi_{\kappa\lambda}$ kubische Functionen dieser Grössen sind. Wenn wir dies festhalten, so zeigen die Gleichungen~\FR{45-6}{(6)}, dass nicht nur das Quadrat jedes Quotienten zweier ungeraden $\sigma$-Functionen, sondern auch allgemein jedes Product beliebig \Pg{46} vieler solcher Quotienten $\dfrac{\sigma_{a}}{\sigma_{b}}$, $\dfrac{\sigma_{a'}}{\sigma_{b'}}$, $\dfrac{\sigma_{a''}}{\sigma_{b''}}$ etc., wenn nur der Gesammt-Index desselben $ab\,a'b'\,a''b''\cdots$ gleich dem Index $0$ ist, sich als eine rationale Function der Verhältnisse der Grössen $L$ darstellen lässt. Weiter aber zeigen diese Formeln, dass zwischen den sechs Grössen $L$ eine grosse Anzahl homogener Gleichungen, sämmtlich von der sechsten Ordnung, besteht. Denn aus der zweiten und dritten der Gleichungen~\FR{45-6}{(6)} folgt:
\[
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}} =
\frac{\sigma^2_{\beta}\sigma^2_{\lambda}}{\widetilde{\omega}};
\]
daher ist:
\begin{align*}
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}} \psi_{\kappa} &=
\sigma^2_{\beta}\sigma^2_{\kappa}\sigma^2_{\lambda} =
\frac{\phi_{\beta\kappa}}{\chi_{\beta\kappa}} \psi_{\lambda},\\
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}}
\ \frac{\phi_{\alpha\kappa}}{\chi_{\alpha\kappa}} &=
\frac{\sigma^2_{\beta} \sigma^2_{\lambda} \sigma^2_{\alpha} \sigma^2_{\kappa}}{\widetilde{\omega}^2} =
\frac{\phi_{\beta\kappa}}{\chi_{\beta\kappa}}
\ \frac{\phi_{\alpha\lambda}}{\chi_{\alpha\lambda}};\\
\frac{\phi_{\alpha\beta}}{\chi_{\alpha\beta}}\
\frac{\phi_{\gamma\delta}}{\chi_{\gamma\delta}}\
\frac{\phi_{\lambda\mu}}{\chi_{\lambda\mu}} &=
\frac{\sigma^2_{\alpha}\sigma^2_{\beta}\sigma^2_{\gamma} \sigma^2_{\delta} \sigma^2_{\lambda} \sigma^2_{\mu}}{\widetilde{\omega}^3} =
\frac{1}{\widetilde{\omega}\sigma^2_{\kappa}} =
\frac{1}{\psi_{\kappa}};
\end{align*}
daher ist, für beliebige Indices:
\FA{46-8}\[
\tag{8}
\left\{
\begin{aligned}
&\phi_{\beta\lambda} \chi_{\beta\kappa}\psi_{\kappa} =
\phi_{\beta\kappa} \chi_{\beta\lambda}\psi_{\lambda},\\
&\phi_{\alpha\kappa} \phi_{\beta\lambda}
 \chi_{\alpha\lambda} \chi_{\beta\kappa} =
\phi_{\alpha\lambda} \phi_{\beta\kappa} \chi_{\alpha\kappa} \chi_{\beta\lambda},\\
&\phi_{\alpha\beta} \phi_{\gamma\delta} \phi_{\lambda\mu}\psi_{\kappa} =
\chi_{\alpha\beta} \chi_{\gamma\delta} \chi_{\lambda\mu};
\end{aligned}
\right.
\]
und alles dieses sind, wenn wir für die Grössen $\phi$, $\chi$, $\psi$ ihre Ausdrücke durch die $L$ eingesetzt denken, homogene Gleichungen sechster Ordnung zwischen den Grössen~$L$. Freilich können nur zwei von diesen Gleichungen unabhängig von einander sein; die übrigen müssen sich als Folgerungen derselben ergeben.

\Sect{2-5}{§~5.}{}{§ 5 [Beschränkung der Argumente; die Functionen F, G, H]}

Wir brechen jetzt diese allgemeinere Betrachtung ab, um zu untersuchen, was aus den Ausdrücken $\phi$, $\chi$, $\psi$ wird, wenn wir durch eine gleich anzugebende willkürliche Relation unter den Grössen $L$ die Veränderlichkeit der Argumente beschränken.

I. \quad $\phi_{\kappa\lambda}$ ist nach der Gleichung~\FR{45-5}{(5)} durch eine quadratische Form dargestellt. Wir setzen die Determinante derselben gleich Null:
\FA{46-9}\[
\tag{9}
\begin{vmatrix}
  L_{11} & L_{12} & L_{13}  \\
  L_{21} & L_{22} & L_{23}  \\
  L_{31} & L_{32} & L_{33}
\end{vmatrix}
 = 0.
\]
Alsdann zerfällt die quadratische Form in ein Product zweier Linearfactoren:
\[
\phi_{\kappa\lambda} = (\xi x + \eta y + \zeta z)(\xi x' + \eta y' + \zeta z');
\]
\Pg{47} oder, wenn wir für $\xi$, $\eta$, $\zeta$ die Werthe dieser Grössen einsetzen:
\[
\phi_{\kappa\lambda} =
\begin{vmatrix}
  x           &y           &z          \\
  a_{\kappa}  &b_{\kappa}  &c_{\kappa} \\
  a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\begin{vmatrix}
  x'          &y'          &z'          \\
  a_{\kappa}  &b_{\kappa}  &c_{\kappa}  \\
  a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}.
\]

Wir multipliciren die einzelnen Factoren, um sie in Bezug auf $\kappa$, $\lambda$ symmetrisch zu machen, mit dem alternirenden Vorzeichen $(-1)^{\kappa \mid \lambda}$, und bezeichnen
\[
(-1)^{\kappa \mid \lambda}
\begin{vmatrix}
x           &y           &z          \\
a_{\kappa}  &b_{\kappa}  &c_{\kappa} \\
a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\text{ durch } F(x,\, y,\, z)_{\kappa\lambda}.
\]
Alsdann ist
\FA{47-10}\[
\tag{10}
\phi_{\kappa\lambda} =
F(x,\, y,\, z)_{\kappa\lambda}
F(x',\, y',\, z')_{\kappa\lambda}.
\]

Wir können uns $(x,\, y,\, z)$ als die \Example{30}homogenen Coordinaten eines veränderlichen Punktes in einer Ebene, $(a_{1},\, b_{1},\, c_{1})\cdots (a_{7}\ b_{7}\ c_{7})$ als die von $7$ festen Punkten vorstellen, und diese Punkte selbst durch die Zahlen $1,\, 2 \cdots7$ bezeichnen. $F(x,\, y,\, z)_{\kappa\lambda} = 0$ ist dann die Gleichung derjenigen \Example{26}Graden, welche durch die beiden Punkte $\kappa$, $\lambda$ hindurchgeht. Dadurch ist diese Function charakterisirt, wenn ausserdem noch der Werth von $F (x,\, y,\, z)_{\kappa\lambda}$ in einem dritten Punkte $\mu$ gegeben ist. $F_{\kappa\lambda}$ ist also bestimmt durch die Eigenschaften:
\FA{47-11}\[
\tag{11}
\left\{
\begin{aligned}
F_{\kappa\lambda} &= 0 \text{ in den Punkten }\kappa,\, \lambda,\\
&= (-1)^{\mu \mid \kappa\lambda}f_{\mu\kappa\lambda} \text{ im Punkte } \mu.
\end{aligned}
\right.
\]

II. \quad Setzt man in der ersten der Gleichungen~\FR{45-7}{(7)} für die Grössen $\phi$ die eben gefundenen Ausdrücke, wobei der Kürze wegen $F_{\beta\gamma}$ für $F (x,\, y,\, z)_{\beta\gamma}$, $F'_{\beta\gamma}$ für $F (x',\, y'$, $z')_{\beta\gamma}$ geschrieben werden soll, so erhält man:
\[
g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
F_{\beta\gamma}F_{\alpha\delta}F'_{\beta\gamma}F'_{\alpha\delta}\right\}.
\]
Hierdurch ist, wenn wir $(x',\, y',\, z')$ als constant auffassen, $\chi_{\lambda\mu}$ definirt als eine homogene quadratische Function von $(x,\, y,\, z)$, die offenbar an den vier Punkten $\alpha$, $\beta$, $\gamma$, $\delta$ verschwindet. Sie verschwindet aber auch im Punkte $\kappa$. Denn in diesem wird nach \FR{47-11}{(11)}:
\[
F_{\beta\gamma}F_{\alpha\delta} =
(-1)^{\kappa \mid \alpha\beta\gamma\delta} f_{\kappa\beta\gamma} f_{\kappa\alpha\delta};
\]
der Ausdruck auf der rechten Seite geht daher über in:
\[
(-1)^{\kappa \mid \alpha\beta\gamma\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
F'_{\beta\gamma}F_{\alpha}'{}^{\delta}\Sic{41}
\right\}.
\]
Wir betrachten nun den letzten Factor dieses Products. Vertauschen wir $(x',\, y',\, z')$ mit $(a_{\delta},\, b_{\delta},\, c\Sic{42})$, so geht
\[
F'_{\beta\gamma} \text{ in }
(-1)^{\beta\gamma \mid \delta} f_{\delta\beta\gamma}, \quad
F'_{\alpha\delta} \text{ in } - F'_{\alpha\delta}
\]
über; daher der Summenausdruck in: \Pg{48}
\[
 - \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} f_{\delta\beta\gamma}
 F_{\alpha\delta}'
\right\}.
\]
Von dieser Summe, die eine lineare Function von $x'$, $y'$, $z'$ darstellt, ist zu zeigen, dass sie identisch verschwindet. Dazu ist nur nöthig, zu zeigen, dass sie in den drei Punkten $\alpha$, $\beta$, $\gamma$ verschwindet. Dies aber geht unmittelbar aus \FR{47-11}{(11)} hervor. Denn setzen wir z.~B.\ $(x',\, y',\, z') = (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$, so wird
\[
F_{\alpha\delta}'
 = (-1)^{\gamma \mid \alpha\delta} f_{\delta\gamma\alpha}, \quad
F_{\beta\delta}'
 = (-1)^{\gamma \mid \beta\delta} f_{\beta\delta\gamma}, \quad
F_{\gamma\delta}' = 0;
\]
daher:
\begin{align*}
(-1)^{\beta\gamma \mid \alpha} f_{\delta\beta\gamma} F_{\alpha\delta}'
  &= (-1)^{\beta\mid \alpha+\gamma \mid \delta}
     f_{\delta\beta\gamma} f_{\delta\gamma}\Sic{43},   \\
(-1)^{\gamma\beta \mid \alpha}\Sic{44} f_{\delta\gamma\alpha} F_{\beta\delta}'
  &= (-1)^{\alpha \mid \beta+\gamma \mid \delta}
     f_{\delta\beta\gamma} f_{\delta\gamma\alpha},   \\
(-1)^{\alpha\beta \mid \gamma} f_{\delta\alpha\beta} F_{\gamma\delta}'
  &= 0.
\end{align*}
Somit muss diese Summe, und auch die ursprüngliche identisch Null sein. Es gelten also die beiden Relationen:
\FA{48-a}\[
\tag{a}
 \SumS{\alpha, \beta, \gamma} \left\{
  (-1)^{\beta\gamma \mid \alpha} f_{\beta\gamma\kappa} F_{\alpha\kappa}
  \right\} = 0,
\]
\FA{48-b}\[
\tag{b}
 \SumS{\alpha, \beta, \gamma} \left\{
  (-1)^{\beta\gamma \mid \alpha\delta} F_{\beta\gamma} F_{\alpha\delta}
  \right\} = 0.
\]

Aus der letzten Gleichung folgt nun, dass die quadratische Function, durch welche $\chi_{\lambda\mu}$ dargestellt ist, ausser an den Punkten $\alpha$, $\beta$, $\gamma$, $\delta$ auch noch im Punkte $\kappa$ verschwindet. Dadurch ist aber $\chi_{\lambda\mu}$ bis auf einen von $x$, $y$, $z$ unabhängigen Factor bestimmt; und da $\chi_{\lambda\mu}$ symmetrisch ist in Bezug auf beide Werthsysteme, so folgt, dass $\chi_{\lambda\mu}$, ebenso wie $\phi_{\lambda\mu}$, in zwei Factoren zerfällt, von denen der eine nur $x$, $y$, $z$, der andere nur $x'$, $y'$, $z'$ enthält. Diese Zerlegung nun lässt sich mit Hülfe der gefundenen Formel wirklich ausführen. Wir bezeichnen für den Augenblick die Producte
\[ \begin{split}
& F_{\beta\gamma} F_{\alpha\delta}, \quad
  F_{\gamma\alpha} F_{\beta\delta}, \quad
  F_{\alpha\beta} F_{\gamma\delta} \text{ durch } P_1,\, P_2,\, P_3, \\
& F_{\beta\gamma}' F_{\alpha\delta}'
  \text{ etc.\ durch } P_1',\, P_2',\, P_3', \\
& f_{\kappa\beta\gamma} f_{\kappa\alpha\delta}
  \text{ etc.\ durch } p_1,\, p_2,\, p_3,
  \end{split}
\]
und die Vorzeichen
\[
 (-1)^{\beta\gamma \mid \alpha\delta}, \quad
 (-1)^{\gamma\alpha \mid \beta\delta}, \quad
 (-1)^{\alpha\beta \mid \gamma\delta}
 \text{ durch } \epsilon_1,\, \epsilon_2,\, \epsilon_3.
\]
Es ist dann offenbar:
\begin{align*}
 g_{\lambda}^2 g_{\mu}^2 \chi_{\lambda\mu}
 &= \epsilon_1 p_2 p_3 P_1 P_1'
 + \epsilon_2 p_3 p_1 P_2 P_2'
 + \epsilon_3 p_1 p_2 P_3 P_3',   \\
 \epsilon_1 P_1 &+ \epsilon_2 P_2 + \epsilon_3 P_3 =0,   \\
 \epsilon_1 P_1' &+ \epsilon_2 P_2' + \epsilon_3 P_3' =0,   \\
 \epsilon_1 p_1 &+ \epsilon_2 p_2 + \epsilon_3 p_2\Sic{45} =0,   \\
 & \quad \epsilon_1 \epsilon_2 \epsilon_3 = -1.
  \end{align*}

Die vorletzte Gleichung wird aus \FR{48-b}{(6)}\Sic{46} dadurch erhalten, dass man \Pg{49} $(x,\, y,\, z) = (a_{\kappa},\, b_{\kappa}$, $c_{\kappa})$ setzt. Wir eliminiren nun die Grössen $P_3$, $P_3'$, $p_3$. Dadurch geht der Ausdruck von $g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu}$ über in folgenden:
\begin{align*}
g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu} &=
p_2^2P_1P_1' + p_1^2P_2P_2'- p_1p_2(P_1P_2' + P_2P_1')\\
&= (p_2P_1 - p_1P_2)(p_2P_1' - p_1P_2').
\end{align*}
Wir bezeichnen nun die Function zweiten Grades
\[
(-1)^{\alpha \mid \beta+\delta \mid \gamma}\frac{p_2P_1-p_1P_2}{g_{\lambda}g_{\mu}}
\text{ durch }G(x,\, y,\, z).
\]
Alsdann ist
\[
\chi_{\lambda\mu} = G(x,\, y,\, z) G(x',\, y',\, z').
\]
Diese Function zweiten Grades $G(x,\, y,\, z)$ hat, wie wir bewiesen haben, die Eigenschaft, an den fünf von $\lambda,\, \mu$ verschiedenen Punkten zu verschwinden. Im Punkte $\lambda$ selbst ist, wie aus \FR{47-11}{(4)}\Sic{47} hervorgeht:
\[
P_1 = (-1)^{\lambda \mid \alpha\beta\gamma\delta}f_{\lambda\beta\gamma}f_{\lambda\alpha\delta}, \quad
P_2 = (-1)^{\lambda \mid \alpha\beta\gamma\delta}f_{\lambda\gamma\alpha}f_{\lambda\beta\delta};
\]
daher erhalten wir:
\begin{gather*}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\lambda\beta\gamma}f_{\lambda\alpha\delta} -
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}f_{\lambda\gamma\alpha}f_{\lambda\beta\delta}\\
 = (-1)^{\lambda \mid \kappa\lambda\mu+\alpha \mid \beta+\delta \mid \gamma}
g_{\lambda}g_{\mu}G(a_{\lambda},\, b_{\lambda},\, c_{\lambda}).
\end{gather*}

Der Ausdruck auf der linken Seite ist aber, wie aus \FR{36-3}{(2)}\Sic{48} folgt,
\[
= (-1)^{\alpha \mid \beta+\delta \mid\gamma +\lambda \mid\, \kappa}g_{\mu};
\]
mithin ist:
\[
G(a_{\lambda}, b_{\lambda}, c_{\lambda}) = \frac{(-1)^{\lambda \mid\lambda\mu}}{g_{\lambda}}.
\]
Ebenso ist:
\[
G(a_{\mu}, b_{\mu}, c_{\mu}) = \frac{(-1)^{\mu \mid\lambda\mu}}{g_{\mu}}.
\]

Die Function $G (x,\, y,\, z)$ ist auf diese Weise charakterisirt durch sieben Bedingungen. Diese sind symmetrisch nach den beiden Indices $\lambda$, $\mu$ einerseits, und den davon verschiedenen $\alpha$, $\beta$, $\gamma$, $\delta$, $\kappa$ andrerseits. Daher können wir diese Function durch $G (x,\, y,\, z)_{\lambda\mu}$ bezeichnen. Demnach erhalten wir:
\FA{49-12}\[
\tag{12}
\chi_{\lambda\mu} = G(x,\, y,\, z)_{\lambda\mu} \, G(x',\, y',\, z')_{\lambda\mu},
\]
wo die Function $G_{\lambda\mu}$ definirt ist durch die Gleichung:
\FA{49-c}\[
\tag{c}
(-1)^{\alpha \mid \beta+\delta \mid \gamma}
(f_{\kappa\gamma\alpha}f_{\kappa\beta\gamma}\Sic{49}F_{\beta\gamma}F_{\alpha\delta} -
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}F_{\gamma\alpha}F_{\beta\delta}) =
g_{\lambda}g_{\mu}G_{\lambda\mu},
\]
und auch durch die Eigenschaften:
\FA{49-13}\[
\tag{13}
\left\{
\begin{aligned}
G_{\lambda\mu} &= 0 \text{ in den Punkten } \alpha,\, \beta,\, \gamma,\, \delta,\, \kappa,\\
&= \frac{(-1)^{\lambda \mid \lambda\mu}}{g_{\lambda}} \text{ im Punkte }\lambda.
\end{aligned}
\right.
\]

Zu den beiden Gleichungen~\FR{48-b}{(b)} und \FR{49-c}{(c)} wollen wir noch zwei verwandte hinzufügen. Es stellen nämlich die sechs Grössen
\[
G_{\lambda\mu}, \quad
G_{\mu\kappa}, \quad
G_{\kappa\lambda}, \quad
F_{\beta\gamma}F_{\alpha\delta}, \quad
F_{\gamma\alpha}F_{\beta\delta}, \quad
F_{\alpha\beta}F_{\gamma\delta}
\]
\Pg{50} sämmtlich Functionen zweiter Ordnung dar, die in den vier Punkten $\alpha$, $\beta$, $\gamma$, $\delta$ verschwinden. Zwischen je drei derselben muss daher eine lineare Gleichung stattfinden. Es muss daher auch $F_{\beta\gamma} F_{\alpha\delta}$ linear durch $G_{\kappa\mu}$, $G_{\lambda\mu}$ ausdrückbar sein, und endlich zwischen $G_{\lambda\mu}$, $G_{\kappa\mu}$, $G_{\kappa\lambda}$ eine lineare Gleichung bestehen. Um die Coefficienten der Gleichung
\[
F_{\beta\gamma} F_{\alpha\delta} =
AG_{\kappa\mu} + BG_{\kappa\lambda}
\]
zu bestimmen, setzen wir $(x,\, y,\, z) = (a_{\mu},\, b_{\mu},\, c_{\mu})$; dann wird
\[
F_{\beta\gamma} F_{\alpha\delta} =
(-1)^{\mu \mid \beta\gamma\alpha\delta} f_{\mu\beta\gamma} f_{\mu\alpha\delta}, \quad
G_{\kappa\mu} = \frac{(-1)^{\mu \mid \kappa\mu}}{g_{\mu}}, \quad
G_{\kappa\lambda} = 0;
\]
daher ist:
\[
A = (-1)^{\mu \mid \beta\gamma\alpha\delta\kappa\mu} g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta} =
(-1)^{\mu \mid \lambda} g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta}.
\]
Ebenso ist
\[
B = (-1)^{\lambda \mid \mu} g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta};
\]
wir erhalten daher:
\FA{50-d}\[
\tag{d}
F_{\beta\gamma} F_{\alpha\delta} =
(-1)^{\lambda \mid \mu}(g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta} G_{\kappa\lambda} -
g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta} G_{\kappa\mu}).
\]
Ebenso werden die Coefficienten der Gleichung
\[
AG_{\lambda\mu} + BG_{\mu\kappa} + CG_{\kappa\lambda} = 0
\]
bestimmt; für $(x,\, y,\, z) = (a_{\mu},\, b_{\mu},\, c_{\mu})$ geht dieselbe über in:
\[
(-1)^{\mu \mid \lambda\mu}\frac{A}{g_{\mu}} +(-1)^{\mu \mid \mu\kappa}\frac{B}{g_{\mu}} = 0;
\]
wir können deshalb setzen:
\[
A = (-1)^{\lambda\mu \mid \kappa}, \quad
B = (-1)^{\mu\kappa \mid \lambda}, \quad
C = (-1)^{\kappa\lambda \mid \mu};
\]
so dass die Formel die Gestalt annimmt:
\FA{50-e}\[
\tag{e}
(-1)^{\lambda\mu \mid \kappa} G_{\lambda\mu} +
(-1)^{\mu\kappa \mid \lambda} G_{\mu\kappa} +
(-1)^{\kappa\lambda \mid \mu} G_{\kappa\lambda} = 0.
\]

Durch die vier Identitäten $b$, $c$, $d$, $e$ ist die Form der Relationen zwischen den aufgestellten sechs Grössen vollständig festgestellt, ebenso wie durch die Gleichung~\FR{48-a}{(a)} die Form derjenigen Relationen, welche zwischen
\[
 F_{\alpha\kappa},\, F_{\beta\kappa},\, F_{\gamma\kappa},\,
 F_{\delta\kappa},\, F_{\lambda\kappa},\, F_{\mu\kappa}
\]
bestehen.

III. \quad Wir setzen jetzt die für die 56 Grössen $\phi_{\kappa\lambda}$, $\chi_{\kappa\lambda}$ gefundenen Werthe in den Ausdruck von $\psi_{\kappa}$ ein:
\[
\psi_{\kappa} = \SumS{\alpha,\beta,\gamma}
\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} F_{\alpha\kappa} G_{\alpha\lambda}
F'_{\alpha\kappa} G'_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\right\}.
\]

Fassen wir diesen Ausdruck auf als abhängig von $(x,\, y,\, z)$ allein, indem wir $x'$, $y'$, $z'$ als Constanten betrachten, so stellt er eine homogene Function dritter Ordnung dar. Fassen wir irgend eine der Grössen auf, aus denen die Summe zusammengesetzt ist, z.~B.\ $F_{\alpha\kappa} G_{\alpha\lambda}$, so \Pg{51} sehen wir, dass diese an den Punkten $\alpha$, $\beta$, $\gamma$, $\mu$, $\nu$ von der ersten, an der Stelle $\kappa$ aber von der zweiten Ordnung verschwindet. Denn an der Stelle $\kappa$ verschwindet $F_{\alpha\kappa}$ und $G_{\alpha\lambda}$, an der Stelle $\alpha$:  $F_{\alpha\kappa}$, und an den Stellen $\beta$, $\gamma$, $\mu$, $\nu$: $G_{\alpha\lambda}$. Diese Eigenschaften sind allen drei Gliedern der Summe gemeinsam, und übertragen sich also auf den ganzen Ausdruck. Ausserdem aber ist zu zeigen, dass der ganze Ausdruck auch an der Stelle $\lambda$ verschwindet. An dieser wird:
\[
F_{\alpha\kappa} = (-1)^{\lambda \mid \alpha\kappa} f_{\alpha\kappa\lambda}, \quad
G_{\alpha\lambda} = \frac{(-1)^{\lambda \mid \alpha\lambda}}{g_{\lambda}};
\]
daher:
\[
\psi_{\kappa} = \SumS{\alpha,\beta,\gamma}
\left\{
(-1)^{\beta\gamma \mid \alpha+\lambda \mid \kappa\lambda}
\frac{f_{\alpha\kappa\lambda} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} F'_{\alpha\kappa} G'_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g_{\lambda} g^2_{\mu} g^2_{\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\right\}.
\]

Das Verlangte wird also bewiesen sein, wenn wir zeigen, dass die Identität
\FA{51-f}\[
\tag{f}
\SumS{\alpha,\beta,\gamma}
\left\{
(-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda}
\right\}\Sic{50}
\]
stattfindet. Nun ist nach der Formel~\FR{49-c}{(e)}\Sic{51}:
\[
f_{\beta\mu\nu} f_{\gamma\kappa\nu} F_{\beta\kappa} F_{\gamma\mu} -
f_{\gamma\mu\nu} f_{\beta\kappa\nu} F_{\beta\mu} F_{\gamma\kappa} =
(-1)^{\beta \mid \gamma+\kappa \mid \mu} g_{\alpha} g_{\lambda} G_{\alpha\lambda}.
\]

Diese Gleichung multipliciren wir mit $f_{\alpha\mu\nu} F_{\alpha\kappa}$ und vertauschen dann die Indices $\alpha,\, \beta,\, \gamma$ \Example{16}cyklisch. Wir können hierbei $(-1)^{\beta \mid \gamma}$ durch $\epsilon(-1)^{\beta\gamma \mid \alpha}$ ersetzen; der Werth des Zeichens $\epsilon$ ist dann alternirend in Bezug auf $\alpha$, $\beta$, $\gamma$ und bleibt deshalb bei cyklischer Vertauschung dieser Indices ungeändert. Wir bekommen so drei Gleichungen; die erste derselben ist:
\begin{gather*}
f_{\alpha\mu\nu} F_{\alpha\kappa} f_{\beta\mu\nu} F_{\beta\kappa} f_{\gamma\kappa\nu} F_{\gamma\mu} -
f_{\gamma\mu\nu} F_{\gamma\kappa} f_{\alpha\mu\nu} F_{\alpha\kappa} f_{\beta\kappa\nu} F_{\beta\mu}\\
= (-1)^{\kappa \mid \mu}\epsilon g_{\lambda}(-1)^{\beta\gamma \mid \alpha}
g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda}.
\end{gather*}
Bilden wir die Summe dieser drei Gleichungen, so ergiebt sich offenbar auf der linken Seite Null, während auf der rechten derselbe Ausdruck erscheint, welcher in der Gleichung~\FR{51-f}{(f)} vorkommt, nur mit einer Constanten multiplicirt. Damit ist die Gleichung~\FR{51-f}{(f)} bewiesen.

Setzen wir nun in derselben $(x,\, y,\, z) = (a_{\lambda},\, b_{\lambda},\, c_{\lambda})$, so erhalten wir noch die Parameter-Gleichung:
\FA{51-fp}\[
\tag{f$'$}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\kappa\lambda} f_{\alpha\mu\nu}
\right\} = 0.
\]

Hieraus geht nicht nur hervor, dass $\psi_{\kappa}$, ebenso wie die früher behandelten Ausdrücke, in zwei Factoren zerfallen muss, sondern es lässt sich auch diese Zerlegung direct ausführen. Wir führen folgende Abkürzungen ein. Es mögen
\[
\frac{F_{\alpha\kappa} G_{\alpha\lambda}}{f_{\alpha\kappa\lambda}}, \quad
\frac{F_{\beta\kappa} G_{\beta\lambda}}{f_{\beta\kappa\lambda}}, \quad
\frac{F_{\gamma\kappa}
G_{\gamma\lambda}}{f_{\gamma\kappa\lambda}}
\]
\Pg{52} durch $M_{\alpha}$, $M_{\beta}$, $M_{\gamma}$; die entsprechenden Functionen von $(x',\, y',\, z')$ durch $M_{\alpha}'$, $M_{\beta}'$, $M_{\gamma}'$; die Grössen
\[
g_{\alpha}f_{\alpha\kappa\lambda}f_{\alpha\mu\nu}, \quad
g_{\beta}f_{\beta\kappa\lambda}f_{\beta\mu\nu}, \quad
g_{\gamma}f_{\gamma\kappa\lambda}f_{\gamma\mu\nu}
\]
durch $m_{\alpha}$, $m_{\beta}$, $m_{\gamma}$ bezeichnet werden; endlich die Vorzeichen
\[
(-1)^{\beta\gamma \mid \alpha}, \quad
(-1)^{\gamma\alpha \mid \beta}, \quad
(-1)^{\alpha\beta \mid \gamma} \text{ durch }\epsilon_{\alpha},\, \epsilon_{\beta},\, \epsilon_{\gamma}.
\]
Es ist dann:
\[
\psi_{\kappa} = \frac{f_{\alpha\kappa\lambda}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}
(\epsilon_{\alpha}m_{\alpha}M_{\alpha}M_{\alpha}'+\cdots+
\epsilon_{\gamma}m_{\gamma}M_{\gamma}M'_{\gamma})}
{f_{\alpha\mu\nu}f_{\beta\mu\nu}f_{\gamma\mu\nu}g_{\alpha}g_{\beta}g_{\gamma}g^2_{\mu}g^2_{\nu}},
\]
\[
\epsilon_{\alpha}\epsilon_{\beta}\epsilon_{\gamma} = -1,
\]
und, nach den Formeln~(\FR{51-f}{f}, \FR{51-fp}{f$'$}):
\begin{align*}
\epsilon_{\alpha}m_{\alpha}M_{\alpha} &+
\epsilon_{\beta}m_{\beta}M_{\beta} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha}M'_{\alpha} &+
\epsilon_{\beta}m_{\beta}M'_{\beta} +
\epsilon_{\gamma}m_{\gamma}M'_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha} &+
\epsilon_{\beta}m_{\beta} +
\epsilon_{\gamma}m_{\gamma} = 0.
\end{align*}
Die drei letzten Gleichungen benutzen wir dazu, um in dem Ausdruck
\[
\epsilon_{\alpha}m_{\alpha}M_{\alpha}M'_{\alpha} +
\epsilon_{\beta}m_{\beta}M_{\beta}M'_{\beta} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma}M'_{\gamma} = M
\]
die Grössen $m_{\gamma}$, $M_{\gamma}$, $M'_{\gamma}$ zu eliminiren. Hierbei ergiebt sich:
\[
\begin{split}
&\epsilon_{\gamma}m_{\gamma}M = (\epsilon_{\alpha}m_{\alpha}M_{\alpha} + \epsilon_{\beta}m_{\beta}M_{\beta})
(\epsilon_{\alpha}m_{\alpha}M'_{\alpha} + \epsilon_{\beta}m_{\beta}M'_{\beta})\\
&- (\epsilon_{\alpha}m_{\alpha} + \epsilon_{\beta}m_{\beta})
(\epsilon_{\alpha}m_{\alpha}M_{\alpha}M'_{\alpha} +
\epsilon_{\beta}m_{\beta}M_{\beta}M'_{\beta})\\
&= \epsilon_{\gamma}m_{\alpha}m_{\beta}
(M_{\alpha}M'_{\alpha} + M_{\beta}M'_{\beta} -
M_{\alpha}M'_{\beta}-M_{\beta}M'_{\alpha});
\end{split}
\]
daher:
\[
M = \frac{m_{\alpha}m_{\beta}}{m_{\gamma}}
(M_{\alpha} - M_{\beta})(M'_{\alpha} - M'_{\beta}).
\]
Setzen wir dies in den Ausdruck von $\psi_{\kappa}$ ein, indem wir den Constanten $m_{\alpha}$, $m_{\beta}$, $m_{\gamma}$ ihre Werthe beilegen, so erhalten wir:
\[
\psi_{\kappa} = \frac{f^2_{\gamma\kappa\lambda}f^2_{\beta\kappa\lambda}\Sic{52}(M_{\alpha} - M_{\beta})(M'_{\alpha} - M'_{\beta})}
{f^2_{\gamma\mu\nu}g^2_{\gamma}g^2_{\mu}g^2_{\nu}},
\]
oder, wenn wir setzen:
\[
(-1)^{\beta \mid \alpha}\frac{f_{\alpha\kappa\lambda}f_{\beta\kappa\lambda}(M_{\alpha} - M_{\beta})}
{g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}} =
H(x,\, y,\, z),
\]
\[
\psi_{\kappa} = H(x,\, y,\, z)H(x',\, y',\, z').
\]
Dieser neu definirte Ausdruck
\[
H(x,\, y,\, z) = (-1)^{\beta \mid \alpha}\frac{f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda}}
{g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}}
\]
ist nun eine kubische Function von $(x,\, y,\, z)$, die an allen sieben Stellen verschwindet, an der Stelle $\kappa$ aber von der zweiten Ordnung. Er ist symmetrisch in Bezug auf die drei Indices $\gamma$, $\mu$, $\nu$ einerseits und $\alpha$, $\beta$ andrerseits; es ist aber leicht zu sehen, dass sein Werth auch dann ungeändert bleibt, wenn man $\alpha$ oder $\beta$ mit $\gamma$, $\mu$ oder $\nu$ vertauscht. Denn vertauschen wir z.~B.\ $\alpha$ mit $\gamma$. Aus den Gleichungen \Pg{53}
\begin{align*}
\epsilon_{\alpha}m_{\alpha}M_{\alpha} &+
\epsilon_{\beta}m_{\beta}M_{\alpha}\Sic{53} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha} &+
\epsilon_{\beta}m_{\beta} +
\epsilon_{\gamma}m_{\gamma} =0
\end{align*}
folgt:
\[
\epsilon_{\alpha}m_{\alpha}(M_{\alpha} - M_{\beta}) +
\epsilon_{\gamma}m_{\gamma}(M_{\gamma} - M_{\beta}) = 0;
\]
daher:
\[
M_{\alpha} - M_{\beta} = \epsilon_{\beta}\frac{m_{\gamma}}{m_{\alpha}}(M_{\gamma} - M_{\beta}),
\]
oder:
\[
(-1)^{\beta \mid \alpha}(M_{\alpha} - M_{\beta}) =
(-1)^{\beta \mid \gamma}
\frac{m_{\gamma}}{m_{\alpha}}(M_{\gamma} - M_{\beta}).
\]
Hieraus ergiebt sich:
\[
H(x,\, y,\, z) = (-1)^{\beta \mid \gamma}\frac{f_{\gamma\kappa\lambda}f_{\beta\kappa\lambda}}
{g_{\alpha}g_{\mu}g_{\nu}f_{\alpha\mu\nu}}(M_{\gamma} - M_{\beta}).
\]

Es bleibt also der Werth von $H(x,\, y,\, z)$ ungeändert bei einer beliebigen Vertauschung der Indices $\alpha,\, \beta,\, \gamma,\, \mu,\, \nu$ unter einander. Es muss aber gezeigt werden, dass dasselbe stattfindet, auch wenn wir einen dieser Indices mit $\lambda$ vertauschen. Zu diesem Zweck multipliciren wir die Gleichung
\[
f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda} =
(-1)^{\beta \mid \alpha}g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}H
\]
mit $F_{\gamma\nu}$. Nach der Formel~\FR{50-d}{(d)} ist dann
\begin{align*}
F_{\alpha\kappa}F_{\gamma\nu} &= (-1)^{\lambda \mid \mu}
(g_{\lambda}f_{\lambda\alpha\kappa}f_{\lambda\gamma\nu}G_{\beta\lambda} -
g_{\mu}f_{\mu\alpha\kappa}f_{\mu\gamma\nu}G_{\beta\mu}),\\
F_{\beta\kappa}F_{\gamma\nu} &= (-1)^{\lambda \mid \mu}
(g_{\lambda}f_{\lambda\beta\kappa}f_{\lambda\gamma\nu}G_{\alpha\lambda} -
g_{\mu}f_{\mu\beta\kappa}f_{\mu\gamma\nu}G_{\alpha\mu}).
\end{align*}
Wenn wir dies einsetzen, so heben sich die mit $g_{\lambda}$ multiplicirten Glieder gegenseitig auf, und wir erhalten:
\[
f_{\beta\kappa\lambda}f_{\alpha\kappa\mu}G_{\alpha\lambda}G_{\beta\mu} -
f_{\alpha\kappa\lambda}f_{\beta\kappa\mu}G_{\beta\lambda}G_{\alpha\mu} =
(-1)^{\beta \mid \alpha+\mu \mid \lambda}g_{\gamma}g_{\nu}F_{\gamma\nu}H.
\]
Diese Darstellung von $H$ ist symmetrisch in Bezug auf $\lambda$ und $\mu$. Da wir demnach alle von $\kappa$ verschiedenen Indices in dem Ausdrucke der Function $H(x,\, y,\, z)$ vertauschen können, ohne ihren Werth zu ändern, so können wir diese Function dritter Ordnung bezeichnen durch $H(x,\, y,\, z)_{\kappa}$. Wir erhalten also:
\FA{53-14}\[
\tag{14}
\psi_{\kappa} = H(x,\, y,\, z)_{\kappa} \, H(x',\, y',\, z')_{\kappa},
\]
und wir können uns $H_{\kappa}$ definirt denken durch jede der beiden Gleichungen:
\FA{53-g}\[
\tag{g}
f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda} =
(-1)^{\beta \mid \alpha}g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}H_{\kappa},
\]
\FA{53-gp}\[
\tag{g$'$}
f_{\beta\kappa\lambda}f_{\alpha\kappa\mu}G_{\alpha\lambda}G_{\beta\mu} -
f_{\alpha\kappa\lambda}f_{\beta\kappa\mu}G_{\beta\lambda}G_{\alpha\mu} =
(-1)^{\beta \mid \alpha+\mu \mid \lambda}g_{\gamma}g_{\nu}F_{\gamma\nu}H_{\kappa}.
\]
Die Formeln~\FR{51-f}{(f)} und \FR{53-g}{(g)} gehören zu einer neuen Gruppe von Identitäten. Die Functionen
\[
F_{\alpha\kappa}G_{\alpha\lambda}, \quad
F_{\beta\kappa}G_{\beta\lambda}, \quad
F_{\gamma\kappa}G_{\gamma\lambda}, \quad
F_{\mu\kappa}G_{\mu\lambda}, \quad
F_{\nu\kappa}G_{\nu\lambda}, \quad H_{\kappa}
\]
sind sämmtlich von der dritten Ordnung, und verschwinden doppelt im Punkte $\kappa$, einfach in den Punkten $\alpha$, $\beta$, $\gamma$, $\mu$, $\nu$. Es müssen also \Pg{54} auch hier lineare Relationen zwischen je dreien dieser Grössen stattfinden. Die Form dieser Gleichungen wird durch \FR{51-f}{(f)} und \FR{53-g}{(g)} angegeben.

Wir setzen endlich
\FA{54-15}\[
\tag{15}
F(x,\, y,\, z)_{\kappa\lambda} G(x,\, y,\, z)_{\kappa\lambda}
 = H(x,\, y,\, z)_{\kappa\lambda};
\]
dann ist:
\[
\psi_{\kappa\lambda}
 = H(x,\, y,\, z)_{\kappa\lambda} H(x',\, y',\, z')_{\kappa\lambda},
\]
also allgemein, für alle $28$ ungraden Indices:
\FA{54-16}\[
\tag{16}
\psi_m = H(x,\, y,\, z)_m H(x',\, y',\, z')_m.
\]

Diese $28$ Functionen $H_m$ sind sämmtlich von der dritten Ordnung und haben die Eigenschaft gemeinsam, dass sie an den Punkten $ 1,\, 2 \cdots 7$ verschwinden. Während aber die $7$ Functionen $H_{\kappa}$ die besondere Eigenschaft haben, dass jede von ihnen an einem dieser Punkte von der zweiten Ordnung verschwindet, so ist es den $21$ übrigen eigenthümlich, dass jede in eine Function zweiter Ordnung und eine lineare zerfällt.

\Sect{2-6}{§~6.}{}{§ 6 [Die Gleichung L = 0]}

Die im vorigen \S\ hergeleiteten Gleichungen sind sämmtlich Identitäten, die in leicht erkennbarem Zusammenhange mit den $\sigma$-Relationen stehen. Nicht identische Relationen dagegen, also algebraische Beziehungen zwischen den Grössen $x$, $y$, $z$ und $x'$, $y'$, $z'$ erhalten wir, wenn wir die Ausdrücke $\phi_{\kappa\lambda} = F_{\kappa\lambda} F'_{\kappa\lambda}$, $\chi_{\kappa\lambda} = G_{\kappa\lambda} G_{\kappa\lambda}'$, $\psi_{\kappa} = H_{\kappa} H_{\kappa}'$ in die Gleichungen~\FR{46-8}{(8)} einführen:
\begin{align*}
      F_{\beta\lambda} G_{\beta\kappa} H_{\kappa}
\cdot F_{\beta\lambda}' G_{\beta\kappa}' H_{\kappa}'
&=    F_{\beta\kappa} G_{\beta\lambda} H_{\lambda}
\cdot F_{\beta\kappa}' G_{\beta\lambda}' H_{\lambda}',   \\
      F_{\alpha\kappa} F_{\beta\lambda} G_{\alpha\lambda}
	       G_{\beta\kappa}
\cdot F_{\alpha\kappa}' F_{\beta\lambda}' G_{\alpha\lambda}'
           G_{\beta\kappa}'
&=    F_{\alpha\lambda} F_{\beta\kappa} G_{\alpha\kappa}
           G_{\beta\lambda}
\cdot F_{\alpha\lambda}' F_{\beta\kappa}' G_{\alpha\kappa}'
           G_{\beta\lambda}',  \\
      F_{\alpha\beta} F_{\gamma\delta} F_{\lambda\mu} H_{\kappa}
\cdot F_{\alpha\beta}' F_{\gamma\delta}' F_{\lambda\mu}' H_{\kappa}'
&=    G_{\alpha\beta} G_{\gamma\delta} G_{\lambda\mu}
\cdot G_{\alpha\beta}' G_{\gamma\delta}' G_{\lambda\mu}'.
\end{align*}

Diese Gleichungen werden dadurch erfüllt, dass man einzeln:
\FA{54-17}\[
\tag{17}
\left\{ \begin{aligned}
F_{\beta\lambda} G_{\beta\kappa} H_{\kappa}
 &= F_{\beta\kappa} G_{\beta\lambda} H_{\lambda},   \\
F_{\alpha\kappa} F_{\beta\lambda} G_{\alpha\lambda} G_{\beta\kappa}
   &=
F_{\alpha\lambda} F_{\beta\kappa} G_{\alpha\kappa} G_{\beta\lambda}
,  \\
F_{\alpha\beta} F_{\gamma\delta} F_{\lambda\mu} H_{\kappa}
   &=
G_{\alpha\beta} G_{\gamma\delta} G_{\lambda\mu}
\end{aligned} \right.
\]
setzt, und dieselben Relationen zwischen den entsprechenden Functionen von $x'$, $y'$, $z'$ annimmt. Zuerst lässt sich leicht zeigen, dass durch das Gleichungssystem~\FR{54-17}{(17)} nur eine einzige Beziehung zwischen $x$, $y$, $z$ festgestellt wird. Vergleicht man nämlich die beiden Formeln~\FR{49-c}{(c)} und \FR{53-gp}{$(g')$} des vorigen Paragraphen mit einander, so erkennt man, dass zwischen den drei Functionen $F_{\alpha\beta} F_{\gamma\delta}$, $F_{\beta\gamma} F_{\alpha\delta}$, $G_{\lambda\mu}$ dieselbe Beziehung besteht, wie zwischen $G_{\alpha\beta} G_{\gamma\delta}$, $G_{\beta\gamma} G_{\alpha\delta}$, $F_{\lambda\mu} H_{\kappa}$:
\begin{align*}
&A F_{\alpha\beta} F_{\gamma\delta}
 + B F_{\beta\gamma} F_{\alpha\delta}
 + C G_{\lambda\mu} = 0,   \\
&A G_{\alpha\beta} G_{\gamma\delta}
 + B G_{\beta\gamma} G_{\alpha\delta}
 + C F_{\lambda\mu} H_{\kappa} = 0.
\end{align*}

Eliminirt man hier den Coefficienten $A$, so folgt: \Pg{55}
\begin{gather*}
B(F_{\alpha\beta}F_{\gamma\delta}G_{\beta\gamma}G_{\alpha\delta} -
F_{\beta\gamma}F_{\alpha\delta}G_{\alpha\beta}G_{\gamma\delta})\\
+ C(F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} -
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu}) = 0.
\end{gather*}

Dies ist eine Identität. Wir erkennen also, dass von den beiden Gleichungen
\begin{align*}
F_{\alpha\beta}F_{\gamma\delta}G_{\beta\gamma}G_{\alpha\delta} &=
F_{\beta\gamma}F_{\alpha\delta}G_{\alpha\beta}G_{\gamma\delta},\\
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} &=
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu}
\end{align*}
die eine nur eine identische Umformung der andern ist. Bezeichnen wir die dadurch festgestellte Beziehung zwischen $x$, $y$, $z$ durch
\FA{55-18}\[
\tag{18}
 L(x,\, y,\, z) = 0,
\]
so lehrt die erste Form, dass diese Beziehung unabhängig ist von der Vertauschung der Indices $\kappa$, $\lambda$, $\mu$ unter einander. Die zweite Form zeigt aber, dass man die Indices $\lambda$, $\mu$ mit $\alpha$, $\beta$ und auch mit $\gamma$, $\delta$ vertauschen kann. Daher ist die Gleichung $L = 0$ völlig unabhängig von der Vertauschung der Indices. Hiermit ist gezeigt, dass die zweite und dritte Formel des Systems \FR{54-17}{(17)}, auch wenn die Indices ganz beliebig angenommen werden, nur verschiedene Formen einer einzigen Gleichung $L = 0$ geben. Aus der dritten folgt aber unmittelbar die erste Formel. Denn da
\begin{align*}
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} &=
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu},\\
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\kappa} &=
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\kappa}H_{\mu}
\end{align*}
ist, so ist auch:
\[
F_{\lambda\mu}G_{\lambda\kappa}H_{\kappa} = F_{\lambda\kappa}G_{\lambda\mu}H_{\mu}.
\]

Man kann nun fragen: Ist dies die einzig mögliche Art, das Gleichungssystem \FR{46-8}{(8)} aufzulösen? Setzen wir
\[
F_{\beta\lambda}G_{\beta\kappa}H_{\kappa} = A, \quad
F_{\beta\kappa}G_{\beta\lambda}H_{\lambda} = B,
\]
und nehmen an, dass die Gleichung $L = 0$ nicht erfüllt ist, so ist
\[
A - B = L,
\]
wo $L$ eine von Null verschiedene Grösse bedeutet. Dieselbe Gleichung findet statt für die entsprechenden Functionen von $(x',\, y',\, z')$:
\[
A' - B' = L'.
\]

Multiplicirt man die erste mit $B'$, die zweite mit $A$, so erhält man:
\[
AA' - BB' = B'L + AL'.
\]
Die linke Seite ist, nach dem Gleichungssystem \FR{46-8}{(8)}, Null; daher:
\[
F'_{\beta\kappa}G'_{\beta\lambda}H'_{\lambda}L +
F_{\beta\lambda}G_{\beta\kappa}H_{\kappa}L' = 0.
\]
Aus dem vorhin geführten Beweise geht hervor, dass die Grössen $L$ und $L'$, wenn sie von Null verschieden sind, sich nur um einen constanten Factor ändern, wenn die Indices vertauscht werden. Ihr Quotient $\dfrac{L}{L'}$ ist also jedenfalls eine von den Indices unabhängige Grösse. Dann aber zeigt die letzte Gleichung, dass der Quotient \Pg{56}
\[
\frac{G'_{\beta\lambda}H'_{\lambda}}{F_{\beta\lambda}}
\]
vom Index $\lambda$,
\[
\frac{G_{\beta\kappa}H_{\kappa}}{F'_{\beta\kappa}}
\]
vom Index $\kappa$ unabhängig sein muss. Daraus folgt, dass wir setzen können:
\[
H'_{\beta}H'_{\lambda}G'_{\beta\lambda} = QF_{\beta\lambda}, \quad
H_{\beta}H_{\lambda}G_{\beta\lambda} = Q'F'_{\beta\lambda},
\]
wo $Q$ und $Q'$ ebenfalls von den Indices unabhängige Grössen bedeuten. Dadurch ergiebt sich
\[
QLH\Sic{54} + Q'L'H'_{\beta} = 0.
\]

Es unterscheidet sich also  $H'_{\beta}$ von $H_{\beta}$ nur um einen Factor, welcher von dem Index $\beta$ unabhängig ist. Dieselbe Beziehung, wie zwischen $H'_{\beta}$ und $H_{\beta}$, muss auch zwischen $H'_{\kappa\lambda}$ und $H_{\kappa\lambda}$ bestehen. Denn die $28$ Grössen $H_{m}$ sind sämmtlich Functionen dritter Ordnung, welche $7$ \Example{48}Nullpunkte gemeinsam haben; zwischen je $4$ derselben muss also eine lineare Gleichung bestehen. Es lässt sich demnach $H_{\kappa\lambda}$ linear durch $H_{\alpha},\,H_{\beta},\,H_{\gamma}$ ausdrücken, und $H'_{\kappa\lambda}$ ist dieselbe Function von $H'_{\alpha},\, H'\Sic{55},\, H'_{\gamma}$. Ist also $H'_{\alpha} = qH_{\alpha}(\alpha = 1,\, 2 \cdots 7)$, so folgt hieraus, dass auch $H'_{\kappa\lambda} = qH_{\kappa\lambda}$ ist. Nun haben wir die Gleichung: $\widetilde{\omega}\sigma^2_{m} = H_{m}H'_{m}$; es ist also $\widetilde{\omega}\sigma^2_{m} = qH^2_{m}$, mithin
\[
\sigma_{m} = \sqrt{\frac{q}{\widetilde{\omega}}}H_{m}.
\]
Dadurch erkennen wir, dass sich alle Grössen $\sigma_{m}$ linear und homogen durch drei Grössen $\xi$, $\eta$, $\zeta$ ausdrücken lassen müssen.

Eine solche Auflösung der Relationen zwischen den ungraden $\sigma$ ist nun zwar wirklich möglich. Denn wenn wir irgend eine dieser Relationen auffassen, und wir entwickeln in derselben die Grössen $\sigma$ nach den aufsteigenden Dimensionen der Argumente, so erkennt man unmittelbar, dass dieselben Gleichungen, welche zwischen den $\sigma$ bestehen, schon zwischen den Anfangsgliedern dieser Functionen bestehen müssen. Wir erhalten also eine Auflösung aller dieser Gleichungen, wenn wir setzen:
\[
\sigma_{m} = a_{m}\xi + b_{m}\eta + c_{m}\zeta,
\]
wo $\xi$, $\eta$, $\zeta$ willkürliche Grössen bedeuten. Die später zu entwickelnden Relationen zwischen den graden und ungraden $\sigma$-Functionen zeigen aber, dass, wenn wir diese Lösung aufrecht erhalten wollen, der Quotient je zweier graden $\sigma$ gleich Eins, der Quotient eines ungraden $\sigma$ durch ein grades gleich Null angenommen werden muss; so dass alle $28$ ungraden $\sigma$-Functionen im Verhältniss zu den graden als unendlich \Pg{57} klein angenommen werden müssten. Deshalb ist diese Lösung zu verwerfen, und die in den beiden Gleichungen $L(x,\, y,\, z) = 0$, $L(x',\, y',\, z') = 0$ enthaltene die allein brauchbare.

\Sect{2-7}{§~7.}{}{§ 7 [Die Curve sechster Ordnung mit sieben Doppelpunkten]}

Wir gehen nun dazu über, die in der Gleichung $L = 0$ ausgesprochene Beziehung zwischen $x$, $y$, $z$ genauer zu untersuchen. Zunächst lassen sich die Eigenschaften der Grössen $F$, $G$, $H$, welche in dem System \FR{54-17}{(17)} ausgesprochen sind, durch eine merkwürdige Formel darstellen. Aus der ersten Gleichung des Systems folgt nämlich
\[
\frac{H_{\beta}H_{\kappa}G_{\beta\kappa}}{F_{\beta\kappa}} =
\frac{H_{\beta}H_{\lambda}G_{\beta\lambda}}{F_{\beta\lambda}}.
\]
Bezeichnet man den gemeinsamen Werth beider Ausdrücke durch $R$, so ist leicht zu sehen, dass diese Grösse $R$ von den Indices völlig unabhängig sein muss. Wir bekommen also
\FA{57-19}\[
\tag{19}
H_{\kappa}H_{\lambda}G_{\kappa\lambda} = RF_{\kappa\lambda}.
\]
Multiplicirt man nun die drei Gleichungen
\begin{align*}
H_{\alpha}H_{\beta}G_{\alpha\beta}   &= RF_{\alpha\beta},\\
H_{\gamma}H_{\delta}G_{\gamma\delta} &= RF_{\gamma\delta},\\
H_{\lambda}H_{\mu}G_{\lambda\mu}     &= RF_{\lambda\mu}
\end{align*}
mit einander, und beachtet, dass nach der letzten Formel des Systems \FR{54-17}{(17)} $G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu} = F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa}$ ist, so ergiebt sich
\FA{57-20}\[
\tag{20}
H_{\alpha}H_{\beta}H_{\gamma}H_{\delta}H_{\kappa}H_{\lambda}H_{\mu} = R^3,
\]
es ist also $R$ gleich der dritten Wurzel aus dem Product aller $7$ Grössen $H_{\alpha}$. Umgekehrt ist jede der Formeln~\FR{54-17}{(17)} eine einfache Folge der beiden zuletzt aufgestellten.

Nehmen wir irgend eine Form der Gleichung $L = 0$, z.~B.\ die folgende:
\[
F_{\alpha\kappa}F_{\beta\lambda}G_{\alpha\lambda}G_{\beta\kappa} -
F_{\alpha\lambda}F_{\beta\kappa}G_{\alpha\kappa}G_{\beta\lambda} = 0,
\]
so ist unmittelbar ersichtlich, dass dieselbe eine Gleichung sechster Ordnung mit den $7$ \Example{21}Doppelpunkten $1,\, 2\cdots7$ ist. Denn jedes der beiden Producte, aus denen $L$ besteht, verschwindet an jedem dieser Punkte von der zweiten Ordnung. Im Punkte $\alpha$ verschwinden die Factoren $F_{\alpha\kappa}$ und $G_{\beta\kappa}$ des ersten Products, im Punkte $\beta$: $F_{\beta\lambda}$ und $G_{\alpha\lambda}$, im Punkte $\kappa$: $F_{\alpha\kappa}$ und $G_{\alpha\lambda}$, im Punkte $\lambda$: $F_{\beta\lambda}$ und $G_{\beta\kappa}$, endlich in den drei übrigen $\gamma,\, \mu,\, \nu$: $G_{\alpha\lambda}$ und $G_{\beta\kappa}$. Das entsprechende gilt von dem zweiten Product. Nach der bekannten Formel $\rho = \tfrac{1}{2}(m - 1) (m - 2) - d$, in der $\rho$ den Rang (nach Riemann's Bezeichnung das Geschlecht), $m$ die Ordnung, und $d$ die Anzahl der Doppelpunkte der Curve bedeutet, ist somit die Gleichung $L = 0$ vom Range $3$. \Pg{58}

Zu den Punkten $1,\, 2\cdots7$, welche dem durch die Gleichung $L = 0$ definirten \Example{4}algebraischen Gebilde angehören, und doppelt zu zählen, also als \Example{54}Punktepaare aufzufassen sind, kommen nun noch $21$ andre Punktepaare. Die angenommene Form der Gleichung zeigt nämlich, dass dieselbe befriedigt wird, wenn gleichzeitig
\[
F_{\alpha\kappa} = 0, \quad G_{\alpha\kappa} = 0
\]
gesetzt wird. Die erste Gleichung ist die einer Graden, welche durch die beiden Doppelpunkte $\alpha$, $\kappa$, die zweite die eines \Example{40}Kegelschnitts, welcher durch die fünf übrigen hindurchgeht. Das Punktepaar, welches beiden gemeinsam ist, bezeichnen wir durch den Index $\alpha\kappa$. Dadurch sind also $28$ bevorzugte Punktepaare des Gebildes, den $28$ ungraden Indices entsprechend, definirt.

Wenn nun auch durch die Bedingung, dass die Punkte $1,\, 2\cdots7$ Doppelpunkte der \Example{15}Curve sechster Ordnung $L = 0$ sein sollen, diese letztere noch nicht völlig bestimmt ist, so ist doch klar, dass, wenn wir noch die Bedingung hinzufügen, dass die weiteren $21$ Punktepaare auf der Curve liegen sollen, nur eine Curve existiren kann, welche diesen Bedingungen gehorcht. Es lässt sich nun die Gleichung $L = 0$ algebraisch weit einfacher definiren. Es sei nämlich
\[
F(\xi,\eta,\zeta) = A\xi^3 + B\xi^2\eta + C\xi^2\zeta + \cdots + K\zeta^3
\]
eine homogene Function dritter Ordnung der drei unabhängigen Veränderlichen $\xi$, $\eta$, $\zeta$, deren Coefficienten ebenfalls willkürliche Grössen sind. Stellt man die Bedingung, dass diese an den Stellen $1,\, 2\cdots7$ verschwindet, so erhält man $7$ homogene Gleichungen
\[
F(a_{\alpha}, b_{\alpha}, c_{\alpha}) = 0\quad (\alpha = 1,\, 2\cdots7)
\]
zwischen den Coefficienten der Form. Verlangt man nun, dass die Function noch an einer neuen Stelle: $\xi = x$, $\eta = y$, $\zeta = z$ verschwindet, und zwar von der zweiten Ordnung, so treten zu diesen $7$ Gleichungen noch drei neue hinzu:
\[
\frac{\partial}{\partial x}F(x,\, y,\, z) = 0, \quad
\frac{\partial}{\partial y}F(x,\, y,\, z) = 0, \quad
\frac{\partial}{\partial z}F(x,\, y,\, z) = 0,
\]
und es kann diesen $10$ Bedingungen nur dann Genüge geleistet werden, wenn eine algebraische Beziehung zwischen den Grössen $x$, $y$, $z$ und den Parametern festgestellt wird. Diese Beziehung besteht darin, dass die Determinante dieser $10$ Gleichungen gleich Null gesetzt wird.

Hierdurch ist eine algebraische Gleichung zwischen $x$, $y$, $z$ und den Parametern festgesetzt, die in Bezug auf $x$, $y$, $z$ von der sechsten, in Bezug auf jedes Werthsystem $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$ von der dritten Ordnung ist. Es ist offenbar, dass eine solche Determinante von der zweiten Ordnung verschwindet, wenn $(x,\, y,\, z) = (a_{\alpha},\, b_{\alpha},\, c_{\alpha})$ gesetzt wird. Diese $7$ Punkte sind also Doppelpunkte der Gleichung. Ferner aber, wenn wir Curven $F(\xi,\, \eta,\, \zeta) = 0$ kennen, die von der dritten Ordnung sind, durch die \Pg{59} Punkte $1,\, 2 \cdots 7$ hindurchgehen, und ausserdem einen oder mehrere Doppelpunkte haben, so wird, wenn wir für $x$, $y$, $z$ die Coordinaten eines dieser Doppelpunkte einsetzen, die aufgestellte Determinante verschwinden; diese Punkte werden also auf der Curve sechster Ordnung liegen. Eine solche Curve ist aber diejenige Curve dritter Ordnung, die in eine durch $\kappa$, $\lambda$ hindurchgehende Grade und einen durch die übrigen $5$ Punkte gelegten Kegelschnitt zerfällt, und die Doppelpunkte dieser Curve dritter Ordnung sind diejenigen, in welchen Kegelschnitt und Grade sich schneiden. Somit müssen auch die $21$ mit $\kappa\lambda$ bezeichneten Punktepaare auf dem Gebilde sechster Ordnung liegen, welches durch das Null-Setzen der Determinante definirt wird. Daraus folgt, dass diese Gleichung mit der Gleichung $L = 0$ übereinstimmen muss. Wir erhalten also das Resultat:

Die algebraische Beziehung zwischen $x$, $y$, $z$ ist dadurch charakterisirt, dass es möglich ist, eine homogene Function dritter Ordnung dreier unabhängiger Grössen $\xi$, $\eta$, $\zeta$ zu bilden, die an den $7$ Stellen $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$ von der ersten Ordnung, an der Stelle $x$, $y$, $z$ von der zweiten Ordnung verschwindet.

Uebrigens lässt sich dieser Satz auch rein formal, nämlich dadurch, dass man in einer der Darstellungen von $H_{\kappa}$, z.~B.\ der Formel \FR{53-g}{(g)} in \Go{\Here-s-2-5}{§~5}, das Werthsystem $(x,\, y,\, z)$ mit $(a_{\kappa},\, b_\kappa{},\, c_{\kappa})$ vertauscht, ableiten.

\Sect{2-8}{§~8.}{}{§ 8 [Lineare Relationen zwischen den 28 Functionen Hm]}

Die Gleichung $L = 0$ steht in naher Beziehung zu der allgemeinen Gleichung vierter Ordnung, die gewöhnlich als algebraische Grundlage dieser Theorie genommen wird. Bevor wir zu dieser übergehen, ist es vortheilhaft, noch eine neue Identität zu entwickeln. Wie schon erwähnt, sind alle $28$ Grössen $H_{m}$ Functionen dritter Ordnung, welche an den $7$ Punkten $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$ verschwinden. Daraus folgt, dass zwischen je vier derselben eine lineare homogene Gleichung mit constanten Coefficienten bestehen muss. Wir wollen diejenige Relation aufstellen, durch welche $H_{\kappa\lambda},\, H_{\alpha},\, H_{\beta},\, H_{\gamma}$ verbunden sind.

Die Grössen $H_{\alpha},\, H_{\beta},\, H_{\gamma}$ sind nach Formel~\FR{53-g}{(g)} definirt durch folgende Ausdrücke:
\begin{align*}
f_{\mu\alpha\lambda} F_{\kappa\alpha} G_{\kappa\lambda} -
f_{\kappa\alpha\lambda} F_{\mu\alpha} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\beta} g_{\gamma} g_{\nu} f_{\beta\gamma\nu} H_{\alpha},\\
f_{\mu\beta\lambda} F_{\kappa\beta} G_{\kappa\lambda} -
f_{\kappa\beta\lambda} F_{\mu\beta} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\gamma} g_{\alpha} g_{\nu} f_{\gamma\alpha\nu} H_{\beta},\\
f_{\mu\gamma\lambda} F_{\kappa\gamma} G_{\kappa\lambda} -
f_{\kappa\gamma\lambda} F_{\mu\gamma} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\alpha} g_{\beta} g_{\nu} f_{\alpha\beta\nu} H_{\gamma}.
\end{align*}
Wir multipliciren diese Gleichungen mit drei Constanten $A$, $B$, $C$ und bilden dann ihre Summe. Das Resultat hat dann die Form:
\[
F_1 G_{\kappa\lambda} - F_2 G_{\mu\lambda} = H,
\]
wo $F_1$ und $F_2$ lineare Functionen von $x$, $y$, $z$ bedeuten, von denen \Pg{60} erstere an der Stelle $\kappa$, letztere an der Stelle $\mu$ verschwindet, während $H$ eine lineare Function von $H_{\alpha},\, H_{\beta},\, H_{\gamma}$ ist. Man kann nun die drei Constanten so bestimmen, dass $F_2$ identisch Null ist; dann ist $F_1 G_{\kappa\lambda} = H$; und da die rechte Seite dieser Gleichung an allen $7$ Stellen verschwindet, $G_{\kappa\lambda}$ aber an den Stellen $\kappa$, $\lambda$ von Null verschiedene Werthe hat, so muss $F_1$ an den Stellen $\kappa$, $\lambda$ verschwinden. Daraus folgt aber, dass sich $F_1$ von $F_{\kappa\lambda}$ nur um einen constanten Factor $f_0$ unterscheiden kann. Wir erhalten also:
\[
F_1 = f_0F_{\kappa\lambda}; \quad\text{daher}\quad F_1G_{\kappa\lambda} = f_0H_{\kappa\lambda} = H.
\]

Die geforderte Bestimmung der Coefficienten $A$, $B$, $C$ ergiebt sich unmittelbar aus der Formel
\[
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}f_{\beta\gamma\mu}F_{\alpha\mu}
\right\} = 0,
\]
welche aus \FR{48-a}{(a)} durch Veränderung von $\kappa$ in $\mu$ hervorgeht. Danach muss
\[
\begin{split}
A = (-1)^{\beta\gamma \mid \alpha}&f_{\beta\gamma\mu}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}, \quad
B = (-1)^{\gamma\alpha \mid \beta}f_{\gamma\alpha\mu}f_{\kappa\gamma\lambda}f_{\kappa\alpha\lambda},\\
&C = (-1)^{\alpha\beta \mid \gamma}f_{\alpha\beta\mu}f_{\kappa\alpha\lambda}f_{\kappa\beta\lambda}
\end{split}
\]
sein. Daher ist:
\[
F_1 = f_0F_{\kappa\lambda} =
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\mu}f_{\mu\alpha\lambda}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}F_{\kappa\alpha}
\right\},
\]
\[
H = f_0H_{\kappa\lambda} = (-1)^{\mu \mid \kappa}g_{\nu}
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\gamma\mu}f_{\beta\gamma\nu}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}H_{\alpha}
\right\}.
\]
Hierdurch ist die gesuchte Darstellung gewonnen, sobald die Constante $f_0$ bestimmt ist. Setzen wir nun in der ersten dieser beiden Gleichungen $(x,\, y,\, z) = (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$, so verschwindet $F_{\kappa\gamma}$, während
\[
F_{\kappa\lambda}\text{ in }(-1)^{\gamma \mid \kappa\lambda}f_{\gamma\kappa\lambda}, \quad
F_{\kappa\alpha}\text{ in }(-1)^{\gamma \mid \kappa\alpha}f_{\gamma\alpha\kappa}
\]
übergeht, so dass sich ergiebt:
\[
(-1)^{\gamma \mid \kappa\lambda}f_{\gamma\kappa\lambda}f_0 =
\SumS{\alpha,\beta}
\left\{(-1)^{\beta\gamma \mid \alpha + \gamma \mid \kappa\alpha}
f_{\beta\gamma\mu}f_{\mu\alpha\lambda}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}f_{\gamma\alpha\kappa}
\right\}.
\]
Oder:
\begin{align*}
f_0 &= \SumS{\alpha,\beta}
\left\{
(-1)^{\beta \mid \alpha + \gamma \mid \lambda}
f_{\alpha\lambda\mu}f_{\alpha\gamma\kappa}f_{\beta\gamma\mu}f_{\beta\kappa\lambda}
\right\}\\
&= (-1)^{\beta \mid \alpha + \gamma \mid \lambda}
(f_{\alpha\lambda\mu}f_{\alpha\gamma\kappa}f_{\beta\gamma\mu}f_{\beta\kappa\lambda} -
f_{\beta\lambda\mu}f_{\beta\gamma\kappa}f_{\alpha\gamma\mu}f_{\alpha\kappa\lambda}).
\end{align*}

Nun ist aber der Ausdruck auf der rechten Seite, wenn wir noch das Vorzeichen $(-1)^{\mu \mid \kappa}$ hinzufügen, nichts andres, als $g_{\nu}$; daher ist
\[
f_0 = (-1)^{\mu \mid \kappa}g_{\nu},
\]
und somit:
\FA{60-21}\[
\tag{21}
H_{\kappa\lambda} = \SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}f_{\beta\gamma\mu}f_{\beta\gamma\nu}H_{\alpha}
\right\}.
\]
Vergleicht man dieses Resultat mit Formel~\FR{35-81}{(81)} des ersten Theils, so erkennt man, dass die Beziehung, welche zwischen $H_{\kappa\lambda},\, H_{\alpha},\, H_{\beta},\, H_{\gamma}$ besteht, genau dieselbe ist, wie die, durch welche $v_{\kappa\lambda},\, v_{\alpha},\, v_{\beta},\, v_{\gamma}$ verbunden \Pg{61} sind. Daraus muss der allgemeinere Schluss gezogen werden, dass überhaupt je vier der $28$ Grössen $H_m$ durch dieselbe Gleichung verbunden sind, wie die entsprechenden Grössen $v_m$. Diese sind nun lineare Functionen dreier unabhängiger Grössen $ u,\, u',\, u''$, von der Form: $v_m = a_mu + b_m u'+c_m u''$; umgekehrt können letztere linear aus irgend drei der Grössen $v_m$ gebildet werden. Wenn wir nun drei Functionen dritter Ordnung
\[H(x,\, y,\, z), \quad \overline{H}(x,\, y,\, z), \quad \overline{\overline{H}}(x,\, y,\, z),\]
definiren, welche aus drei der Functionen $H_m$ ebenso gebildet sind, wie $u,\, u',\, u''$ aus den entsprechenden Grössen $v_m$, so muss umgekehrt jede Function $H(x,\, y,\, z)_m$ sich durch diese drei in derselben Weise darstellen lassen, wie $v_m$ durch $u$, $u'$, $u''$. Demnach erhalten wir folgende Darstellung der $28$ Functionen $H_m$ durch drei von den Indices unabhängige Grössen:
\FA{61-22}\[
\tag{22}
    H_m = a_m H + b_m \overline{H} + c_m \overline{\overline{H}}.
\]

\Sect{2-9}{§~9.}{}{§ 9 [Die Gleichung vierter Ordnung M = 0 und die 28 Doppeltangenten]}

Durch jedes \Example{42}lineare Aggregat der Grössen $H,\, \overline{H},\, \overline{\overline{H}}$ ist eine homogene Function dritter Ordnung dargestellt, welche an den 7 Doppelpunkten des Gebildes verschwindet. Setzen wir ein solches Aggregat gleich Null, so schneidet die durch diese Bedingung definirte Curve dritter Ordnung die Curve sechster Ordnung $L = 0$ in $3\cdot 6=18$ Punkten. Daher verschwindet jedes derartige Aggregat (welches wir eine allgemeine $H$-Function nennen wollen) ausser in den $7$ Doppelpunkten noch in $18-2\cdot 7 = 4$ weiteren Punkten. Die letzteren fallen paarweise zusammen, wenn die $H$-Function eine der $28$ Grössen $H_m$ ist, und diese beiden Punkte, in denen $H_m$, ausser den allen gemeinsamen, noch zweifach verschwindet, sind identisch mit dem durch den Index $m$ bezeichneten Punktepaare. Denn nehmen wir zuerst $m = \kappa\lambda$, so ist $H_m = F_{\kappa\lambda}G_{\kappa\lambda}$. In dem Punktepaare $\kappa\lambda$   verschwindet sowohl $F_{\kappa\lambda}$ als $G_{\kappa\lambda}$, daher verschwindet das Product in demselben von der zweiten Ordnung. Setzen wir aber $ m = \kappa$, so folgt aus der Formel
\[ G_{\alpha \beta}G_{\gamma \delta}G_{\lambda \mu}=
F_{\alpha \beta}F_{\gamma\delta}F_{\lambda \mu}H_{\kappa}, \]
dass die Function $H_{\kappa}$ in dem Doppelpunkte $\kappa$ der Curve $L = 0$ von der dritten Ordnung verschwindet. Denn jeder der drei Factoren des auf der linken Seite stehenden Productes wird gleich Null, wenn $(x,\, y,\, z)$ = $(a_\kappa,\, b_\kappa,\, c\Sic{56})$ gesetzt wird, während die drei Grössen $F_{\alpha\beta}$, $F_{\gamma\delta}$, $F_{\lambda\mu}$ von Null verschiedene Werthe erhalten. Wir können also auch hier sagen, dass $H_\kappa$ ausser in den Punkten $1,\, 2 \cdots 7$ noch zweimal in dem Doppelpunkte $\kappa$ verschwindet.

Bilden wir also den Quotienten zweier allgemeinen $H$-Functionen, so erhalten wir eine rationale Function der durch die Gleichung $L = 0$ \Pg{62} verbundenen Grössen $(x,\, y,\, z)$, welche vom vierten (in speciellen Fällen vom dritten) Grade ist, da sie an vier Stellen verschwindet, und an eben so vielen unendlich wird. Daraus geht hervor, dass die Gleichung
\[
M\, (H,\, \overline{H},\, \overline{\overline{H}}) = 0,
\]
welche zwischen $H,\, \overline{H},\, \overline{\overline{H}}$ besteht, von der vierten Ordnung ist. Fassen wir diese Grössen als neue Veränderliche auf, und zwar als homogene Coordinaten einer Ebene, so ist $M = 0$ eine Curve vierter Ordnung, und $aH + b\overline{H} + c\overline{\overline{H}} = 0$ die Gleichung einer Graden, welche diese Curve in vier Punkten schneidet. Setzen wir für $a,\, b,\, c$ eins der 28 Systeme $a_{m},\, b_{m},\, c_{m}$, so fallen die vier Schnittpunkte paarweise zusammen; es sind also $H_{m} = 0$ die Gleichungen der $28$ \Example{22}Doppeltangenten dieser Curve, und wir sehen, dass den $28$ Punktepaaren $m$ in dieser Curve die $28$ Paare von \Example{10}Berührungspunkten der Doppeltangenten entsprechen.

Die Gleichung $M = 0$ lässt sich nun in mannichfachen Formen darstellen, bei denen diese Eigenschaft der $28$ Graden in Evidenz tritt, und die in naher Beziehung zu den $\Theta $- oder $\sigma$-Relationen stehen. In \Go{\Here-s-2-1}{§~1} wurde nämlich gezeigt, dass, wenn wir die sechs Zerlegungen $m = ab,\, m = a'b'$ etc.\ eines von $0$ verschiedenen Index $m$ in je zwei ungrade Indices vornehmen, zwischen je vier der sechs Producte
\[
\sigma_{a}\sigma_{b}, \quad \sigma_{a'}\sigma_{b'} \text{ etc.}
\]
eine lineare homogene Gleichung besteht. Nun ist nach Formel~\FR{54-16}{(16)} allgemein für jeden ungraden Index $n$:
\[
\widetilde{\omega} \sigma_{n}^2 = \psi_{n} = H_{n} H_{n}';
\]
es muss also eine lineare Gleichung bestehen zwischen je vier der sechs Ausdrücke:
\[
\sqrt{\smash[b]{H_a}}
\sqrt{\smash[b]{H_b}}
\sqrt{\smash[b]{H'_a}}
\sqrt{\smash[b]{H'_b}}, \quad
\sqrt{\smash[b]{H_{a'}}}
\sqrt{\smash[b]{H_{b'}}}
\sqrt{\smash[b]{H'_{a'}}}
\sqrt{\smash[b]{H'_{b'}}}
\text{ etc.}
\]
Hierin ist allgemein
\begin{align*}
&H_{n} = a_{n}H +
b_{n}\overline{H} +
c_{n}\overline{\overline{H}},\\
&H'_{n} = a_{n}H' +
b_{n}\overline{H'} +
c_{n}\overline{\overline{H'}}.
\end{align*}
Nun ist das Werthsystem $(H,\, \overline{H},\, \overline{\overline{H}})$ unabhängig von dem andern $(H',\, \overline{H'},\, \overline{\overline{H'}})$; wir können also dem letzteren einen willkürlichen Werth beilegen, der nur der Gleichung $M = 0$ genügen muss. Dieser Werth kann so gewählt werden, dass einer der vier Ausdrücke verschwindet. Daraus folgt, dass eine Relation bestehen muss zwischen je dreien der sechs Ausdrücke:
\[
\sqrt{\smash[b]{H_{a}}}
\sqrt{\smash[b]{H_{b}}}, \quad
\sqrt{\smash[b]{H_{a'}}}
\sqrt{\smash[b]{H_{b'}}} \text{ etc.}
\]
Daran knüpft sich noch eine andere Folgerung. Es seien $a,\, b,\, c,\, d$ vier von einander verschiedene ungrade Indices, deren Product $a\,b\,c\,d$ \Pg{63} gleich dem Index $0$ ist; dann ist das Product der vier Wurzelgrössen $\sqrt{\smash[b]{H_a}}$, $\sqrt{\smash[b]{H_b}}$, $\sqrt{\smash[b]{H_c}}$, $\sqrt{\smash[b]{H_d}}$ rational durch die drei Veränderlichen $H$, $\overline{H}$, $\overline{\overline{H}}$ ausdrückbar, und zwar in der Form einer homogenen Function zweiter Ordnung. Denn setzt man $ab = m$, so folgt aus der Voraussetzung $abcd = 0$, dass auch $cd = m$ ist. Es sei nun $m = ef$ eine dritte Zerlegung des Index $m$ in zwei ungrade Indices; dann ist nach dem eben bewiesenen Satze $\sqrt{\smash[b]{H_{e}}}\sqrt{\smash[b]{H_{f}}}$ linear darstellbar durch $\sqrt{\smash[b]{H_{a}}} \sqrt{\smash[b]{H_{b}}}$ und $\sqrt{\smash[b]{H_{c}}} \sqrt{\smash[b]{H_{d}}}$. Erhebt man in dieser Gleichung beide Seiten ins Quadrat, so ergiebt sich eine lineare Relation zwischen
\[
H_a H_b, \quad H_c H_d, \quad H_e H_f \ \text{ und }\
 \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}} \sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_d}}.
\]
Damit ist der eben ausgesprochene Satz bewiesen.

Hieraus folgt z.~B., dass das Product der Grössen $\sqrt{\smash[b]{H_{\kappa}}}$, $\sqrt{\smash[b]{H_{\lambda}}}$, $\sqrt{\smash[b]{H_{\kappa\mu}}}$, $\sqrt{\smash[b]{H_{\lambda\mu}}}$ gleich einer Function zweiter Ordnung von $H$, $\overline{H}$, $\overline{\overline{H}}$ ist; und da $H_{\lambda} H_{\lambda\mu}$ eine ebensolche Function ist, so erkennt man, dass der Quotient
\[
\frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\mu}}}}
{\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\lambda\mu}}}} =
\frac{F_{\kappa\mu}}{F_{\lambda\mu}}
\]
gleichfalls eine rationale Function dieser Grössen ist, die nur von den Verhältnissen derselben abhängt. In derselben Weise lässt sich $\dfrac{F_{\kappa\lambda}}{F_{\kappa\mu}}$ darstellen. Dadurch sind zwei in Bezug auf $x$, $y$, $z$ lineare Gleichungen gegeben, mit deren Hülfe sich die Verhältnisse dieser drei Grössen rational durch die Verhältnisse von $H$, $\overline{H}$, $\overline{\overline{H}}$ ausdrücken lassen. Es zeigt sich also, dass die ursprüngliche Gleichung $L = 0$ aus der neuen, $M = 0$, ebenfalls durch rationale Transformation hervorgeht.

Die verschiedenen linearen Gleichungen zwischen den Wurzel-Functionen
\[
\sqrt{\smash[b]{H_{a}}} \sqrt{\smash[b]{H_{b}}}, \quad
\sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}} \text{ etc.},
\]
deren jede als eine Form der Gleichung $M = 0$ angesehen werden kann, zerfallen in drei Gruppen, je nachdem der Index $m$ ein-, zwei- oder dreigliedrig ist. Für einen eingliedrigen Index, $m = \kappa$, hat man, den sechs Zerlegungen entsprechend, folgende Gruppe von sechs Grössen:
\[
\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\kappa}}}, \quad
\sqrt{\smash[b]{H_{\beta}}}  \sqrt{\smash[b]{H_{\beta\kappa}}}, \quad
\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\gamma\kappa}}}\Sic{57}, \quad
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\lambda\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}    \sqrt{\smash[b]{H_{\mu\kappa}}},
\]
für einen zweigliedrigen, $m = \kappa\lambda$:
\[
\sqrt{\smash[b]{H_{\alpha\kappa}}}\sqrt{\smash[b]{H_{\alpha\lambda}}}, \quad
\sqrt{\smash[b]{H_{\beta\kappa}}} \sqrt{\smash[b]{H_{\beta\lambda}}}, \quad
\sqrt{\smash[b]{H_{\gamma\kappa}}}\sqrt{\smash[b]{H_{\gamma\lambda}}}\Sic{58}, \quad
\sqrt{\smash[b]{H_{\mu\kappa}}}   \sqrt{\smash[b]{H_{\mu\lambda}}}, \quad
\sqrt{\smash[b]{H_{\kappa}}}      \sqrt{\smash[b]{H_{\lambda}}}
\]
und für $m = \kappa\lambda\mu = \alpha\beta\gamma\delta$:
\begin{gather*}
\sqrt{\smash[b]{H_{\kappa}}}      \sqrt{\smash[b]{H_{\lambda\mu}}}, \quad
\sqrt{\smash[b]{H_{\lambda}}}     \sqrt{\smash[b]{H_{\mu\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}         \sqrt{\smash[b]{H_{\kappa\lambda}}}, \quad
\sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}},\\
\sqrt{\smash[b]{H_{\gamma\alpha}}}\sqrt{\smash[b]{H_{\beta\delta}}}, \quad
\sqrt{\smash[b]{H_{\alpha\beta}}} \sqrt{\smash[b]{H_{\gamma\delta}}}.
\end{gather*}
\Pg{64} Zwischen je drei Gliedern irgend einer dieser Gruppen besteht eine lineare Relation. Es ist leicht, zu sehen, dass sich im Ganzen sieben solcher Gleichungen aufstellen lassen, deren Form verschieden ist; davon gehört eine der ersten, zwei der zweiten und vier der dritten Gruppe an. Diese lassen sich ohne jede Schwierigkeit aufstellen, da sie unmittelbare Folgerungen der in \Go{\Here-s-2-5}{§~5} entwickelten Identitäten sind, wenn man die beiden Formeln des~\Go{\Here-s-2-7}{§~7}:
\[
\begin{split}
 H_{\kappa} H_{\lambda} G_{\kappa\lambda} = R F_{\kappa\lambda}, \\
 H_1 H_2 H_3 \cdots H_7 = R^3
\end{split}
\]
hinzunimmt. Aus der ersten folgt nämlich, da $ F_{\kappa\lambda} G_{\kappa\lambda} = H_{\kappa\lambda}$ ist:
\[
 H_{\kappa} H_{\lambda} H_{\kappa\lambda} = R (F_{\kappa\lambda})^2.
\]

Wir haben nun die Quadratwurzeln aus den $28$ Grössen $H_m$ zu bilden. Die Vorzeichen der $7$ Grössen $\sqrt{\smash[b]{H_{\kappa}}}$ mögen willkürlich gewählt sein; $\sqrt{R}$ bestimmen wir dann so, dass die Gleichung
\FA{64-23}\[
\tag{23}
 \sqrt{\smash[b]{H_1}} \sqrt{\smash[b]{H_2}} \sqrt{\smash[b]{H_3}}
 \cdots \sqrt{\smash[b]{H_7}} = (\sqrt{R})^3
\]
gilt, und $\sqrt{\smash[b]{H_{\kappa\lambda}}}$ so, dass
\FA{64-24}\[
\tag{24}
 \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
 = \sqrt{R} F_{\kappa\lambda}
\]
ist. Dann folgt von selbst:
\FA{64-25}\[
\tag{25}
 G_{\kappa\lambda}
 = \frac{\sqrt{R}    \sqrt{\smash[b]{H_{\kappa\lambda}}}}
        {\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}}.
\]
Setzt man diese Ausdrücke für die Grössen $F$ und $G$ in die Gleichungen \FR{48-a}{$a$} bis \FR{53-g}{$g$} des \Go{\Here-s-2-5}{§~5} ein, so erhält man folgendes System:
\FA{64-A}\begin{gather*}
\tag{A}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} f_{\beta\gamma\kappa}
 \sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\kappa}}} \right\} = 0;   \\
\FArow{64-B}\tag{B}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}} \right\} = 0;  \\
\FArow{64-C}\tag{C}
\begin{aligned}
 f_{\kappa\gamma\alpha} &f_{\kappa\beta\delta}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}}
 - f_{\kappa\beta\gamma}  f_{\kappa\alpha\delta}
 \sqrt{\smash[b]{H_{\gamma\alpha}}} \sqrt{\smash[b]{H_{\beta\delta}}}   \\
&= (-1)^{\alpha \mid \beta + \delta \mid \gamma}
 g_{\lambda} g_{\mu} \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda\mu}}};
\end{aligned} \\
\FArow{64-D}\tag{D}
\begin{aligned}
g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta}
& \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
 - g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta}
\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}   \\
&= (-1)^{\lambda \mid \mu}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}};
\end{aligned} \\
\FArow{64-E}\tag{E}
 \SumS{\kappa, \lambda, \mu} \left\{
 (-1)^{\lambda\mu \mid \kappa}
 \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda\mu}}} \right\} = 0;   \\
\FArow{64-F}\tag{F}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu}
 \sqrt{\smash[b]{H_{\alpha\kappa}}} \sqrt{\smash[b]{H_{\alpha\lambda}}} \right\} = 0;\\
\FArow{64-G}\tag{G}
\begin{aligned}
& f_{\beta\kappa\lambda} \sqrt{\smash[b]{H_{\alpha\kappa}}}
  \sqrt{\smash[b]{H_{\alpha\lambda}}}
  -f_{\alpha\kappa\lambda} \sqrt{\smash[b]{H_{\beta\kappa}}}
  \sqrt{\smash[b]{H_{\beta\lambda}}}\\
& \quad = (-1)^{\beta \mid \alpha} g_{\gamma} g_{\mu} g_{\nu} f_{\gamma\mu\nu}
  \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}.
\end{aligned}
\end{gather*}
Von diesen Gleichungen giebt die erste die Form der Relationen der \Pg{65} ersten Gruppe, die vier folgenden \FR{64-B}{(B)}, \FR{64-C}{(C)}, \FR{64-D}{(D)}, \FR{64-E}{(E)} die der dritten, und die beiden letzten die der zweiten Gruppe.

Wir bemerken noch, dass die Formel~\FR{57-19}{(19)} auch dazu benutzt werden kann, aus den Identitäten des \Go{\Here-s-2-5}{§~5} andere abzuleiten, die zwischen Functionen der vierten oder fünften Ordnung bestehen. Von diesen ist eine bemerkenswerth, weil sie zu einer besonders einfachen Relation führt, die zwischen den Variabeln der beiden Gleichungen $L = 0$ und $M = 0$ besteht. Multiplicirt man nämlich die Gleichung
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}G_{\lambda\mu}\right\} = 0
\]
mit $H_{\kappa}H_{\lambda}H_{\mu}$, und ersetzt $H_{\lambda}H_{\mu}G_{\lambda\mu}$ durch $RF_{\lambda\mu}$, so ergiebt sich:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}H_{\kappa}F_{\lambda\mu}\right\} = 0.
\]

Der Ausdruck auf der linken Seite kann dargestellt werden als eine lineare Function von $x$, $y$, $z$, deren Coefficienten linear in $H$, $\overline{H}$, $\overline{\overline{H}}$ sind. Letztere Grössen wollen wir für den Augenblick als unabhängige Constanten ansehen. Setzen wir dann $x = a_{\kappa}$, $y = b_{\kappa}$, $z = c_{\kappa}$, so wird $F_{\mu\kappa}$ und $F_{\kappa\lambda} = 0$, während $(-1)^{\lambda\mu \mid \kappa}F_{\lambda\mu}$ gleich $f_{\kappa\lambda\mu}$ wird; daher geht die linke Seite der obigen Gleichung über in
\[
f_{\kappa\lambda\mu}H_{\kappa} =
f_{\kappa\lambda\mu}(a_{\kappa}H +
b_{\kappa}\overline{H} +
c_{\kappa}\overline{\overline{H}}).
\]
Es wird also für $x = a_{\kappa}$, $y = b_{\kappa}$, $z = c_{\kappa}$ der obige Ausdruck identisch mit folgendem:
\[
f_{\kappa\lambda\mu}(xH +
y\overline{H} +
z\overline{\overline{H}}).
\]
Dasselbe muss stattfinden für $x = a_{\lambda}$, $y = b_{\lambda}$, $z = c_{\lambda}$, und für $x = a_{\mu}$, $y = b_{\mu}$, $z = c_{\mu}$; mithin müssen beide Ausdrücke überhaupt für alle Werthe der Veränderlichen identisch sein. Daraus folgt:
\FA{65-26}\[
\tag{26}
xH + y\overline{H} + z\overline{\overline{H}} = 0.
\]

\Sect{2-10}{§~10.}{}{§ 10 [Eine Relation zwischen den Differentialen der Grössen H]}

Ehe wir die Theorie der beiden Gleichungen $L = 0$ und $M = 0$ verlassen, wollen wir noch eine lineare Beziehung zwischen den Differentialen der Grössen $H$ aufstellen, von der wir später Gebrauch machen werden.

Die Gleichung $M = 0$ wurde in expliciter rationaler Form nicht aufgestellt. Aus ihrer Existenz aber folgt, dass zwischen den Differentialen dreier Grössen $H_{\alpha}$, $H_{\beta}$, $H_{\gamma}$ eine lineare Relation besteht:
\[
A\,dH_{\alpha} + B\,dH_{\beta} + C\,dH_{\gamma} = 0,
\]
in welcher $A$, $B$, $C$ rationale Functionen der Grössen $H$ bedeuten, die offenbar der Bedingung
\[
AH_{\alpha} + BH_{\beta} + CH_{\gamma} = 0
\]
\Pg{66} genügen müssen. Man kann zu dieser Gleichung gelangen, indem man irgend eine der Formen, in denen die Gleichung $M = 0$ gegeben ist, differenzirt. Wir wählen die Form \FR{64-E}{(E)}. Das Resultat der Differentiation hat dann die Gestalt
\[
A + B = 0, \quad\text{oder}\quad A = -B,
\]
wo
\begin{align*}
A &= \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}}}{\sqrt{\smash[b]{H_{\kappa}}}}
\ dH_{\kappa}\right\},\\
B &= \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
\frac{\sqrt{\smash[b]{H_{\kappa}}}}{\sqrt{\smash[b]{H_{\lambda\mu}}}}
\ dH_{\lambda\mu}\right\}.
\end{align*}
Beide Ausdrücke formen wir um. Den ersten zunächst dadurch, dass wir nach Formel~\FR{64-24}{(24)}
\[
\sqrt{\smash[b]{H_{\lambda\mu}}} \text{ durch } \frac{\sqrt{R} F_{\lambda\mu}}
{\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}}}
\]
ersetzen; dadurch erhalten wir:
\[
A = \SumS{\kappa,\lambda,\mu}\left\{ (-1)^{\lambda\mu \mid \kappa} \frac{\sqrt{R} F_{\lambda\mu}\, dH_{\kappa}} {\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}} \right.\Sic{59},
\]
oder:
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}}\,A
= \sqrt{R}\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\lambda\mu}\, dH_{\kappa}\right\}.
\]
Wenn wir auf die rechte Seite dieser Gleichung dieselbe Operation anwenden, welche wir am Schluss des vorigen Paragraphen ausgeführt haben, so ergiebt sich:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\lambda\mu}\, dH_{\kappa}\right\} =
f_{\kappa\lambda\mu}(x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}}).
\]
Für diesen Differential-Ausdruck führen wir eine besondere Bezeichnung ein:
\FA{66-27}\[
\tag{27}
x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}} = \Delta.
\]
Danach ist
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}A
= f_{\kappa\lambda\mu}\sqrt{R}\, \Delta.
\]

In dem zweiten Ausdrucke multipliciren wir jedes Glied mit dem Product
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}
\sqrt{\smash[b]{H_{\kappa\mu}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
= P.
\]
Es ist alsdann
\begin{align*}
\frac{P\sqrt{\smash[b]{H_{\kappa}}}} {\sqrt{\smash[b]{H_{\lambda\mu}}}}
&= \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}\cdot
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\mu}}} \\
&= RF_{\kappa\lambda}F_{\kappa\mu};
\end{align*}
mithin ist
\[
PB = R \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\kappa\lambda}F_{\kappa\mu}\, dH_{\lambda\mu}
\right\}.
\]
\Pg{67} Mit Hülfe der Gleichung~\FR{60-21}{(21)} lässt sich jedes der Differentiale $d H_{\lambda\mu}$, $d H_{\mu\kappa}$, $d H_{\kappa\lambda}$, mithin auch die ganze rechte Seite der Gleichung, durch $d H_{\alpha}$, $d H^{\beta}\Sic{60}$, $d H_{\gamma}$ ausdrücken. Wir setzen:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}F_{\kappa\lambda}F_{\kappa\mu}\,dH_{\lambda\mu}\right\} =
\phi_1\,dH_{\alpha} + \phi_2\,dH_{\beta} + \phi_3\,dH_{\gamma},
\]
und beschränken uns darauf, $\phi_{1}$ zu bestimmen, da die beiden andern Grössen daraus durch Vertauschung des Index $\alpha$ mit $\beta$, bezüglich $\gamma$, abgeleitet werden können. Nach \FR{60-21}{(21)} ist
\[
dH_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}f_{\beta\gamma\kappa}f_{\beta\gamma\nu}\, dH_{\alpha}\right\};
\]
daher ist
\[
\phi_1 = (-1)^{\beta\gamma \mid \alpha}g_{\beta}g_{\gamma}f_{\beta\gamma\nu}
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}
f_{\beta\gamma\kappa}F_{\kappa\lambda}F_{\kappa\mu}\right\}.
\]

Wir betrachten nun die quadratische Function
\[
\phi(x,\, y,\, z) =
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}
f_{\beta\gamma\kappa}F_{\kappa\lambda}F_{\kappa\mu}\right\},
\]
bei deren Umformung wir von der zwischen $x$, $y$, $z$ bestehenden Beziehung $L = 0$ absehen. Setzen wir nun $F_{\lambda\mu} = 0$, so reducirt sich die Summe auf das erste Glied. Zugleich aber reducirt sich die zwischen $F_{\kappa\lambda}$, $F_{\beta\lambda}$, $F_{\mu\lambda}$ bestehende Gleichung auf folgende:
\[
(-1)^{\beta\mu \mid \kappa}f_{\beta\mu\lambda}F_{\kappa\lambda} +
(-1)^{\mu\kappa \mid \beta}f_{\mu\kappa\lambda}F_{\beta\lambda} = 0,
\]
oder
\[
f_{\beta\lambda\mu}F_{\kappa\lambda} =
(-1)^{\beta\kappa \mid \mu}f_{\kappa\lambda\mu}F_{\beta\lambda}.
\]
Wir erhalten also, immer unter der Voraussetzung, dass $F_{\lambda\mu} = 0$ ist:
\[
\phi(x,\, y,\, z) =
(-1)^{\kappa \mid \lambda+\beta \mid \mu}
f_{\kappa\lambda\mu}f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu}.
\]
Nun ist aber nach Formel~\FR{50-d}{(d)}:
\[
f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu} -
f_{\gamma\lambda\beta}f_{\gamma\kappa\mu}F_{\lambda\mu}F_{\beta\kappa} =
(-1)^{\kappa \mid \lambda+\mu \mid \beta}g_{\alpha}g_{\nu}G_{\alpha\nu};
\]
mithin, da $F_{\lambda\mu} = 0$ vorausgesetzt ist:
\begin{align*}
f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu} &=
(-1)^{\kappa \mid \lambda+\mu \mid \beta}
g_{\alpha}g_{\nu}G_{\alpha\nu},\\
\phi(x,\, y,\, z) &=
-g_{\alpha}g_{\nu}f_{\kappa\lambda\mu}G_{\alpha\nu}.
\end{align*}
Diese Relation ist hergeleitet worden unter der Voraussetzung $F_{\lambda\mu} = 0$. Es ist aber leicht einzusehen, dass sie identisch bestehen muss. Denn sowohl die rechte als auch die linke Seite ist symmetrisch in Bezug auf die drei Indices $\kappa$, $\lambda$, $\mu$. Es muss also
\[
\phi(x,\, y,\, z) +
g_{\alpha}g_{\nu}f_{\kappa\lambda\mu}G_{\alpha\nu}
\]
theilbar sein durch die drei linearen Functionen $F_{\lambda\mu}$, $F_{\mu\kappa}$ und $F_{\kappa\lambda}$. Da dieser Ausdruck aber nur von der zweiten Ordnung ist, so folgt, dass er identisch Null sein muss. Setzen wir den so gefundenen Werth von $\phi(x,\, y,\, z)$ ein, so folgt jetzt
\[
\phi_1 = - (-1)^{\beta\gamma \mid \alpha}
g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}f_{\kappa\lambda\mu}f_{\beta\gamma\nu}G_{\alpha\nu}.
\]

\Pg{68} Daraus ergeben sich $\phi_2$ und $\phi_3$ durch Vertauschung der Indices $\alpha$, $\beta$, $\gamma$. Nun war:
\[
PB = R(\phi_1\, dH_{\alpha} + \phi_2\, dH_{\beta} + \phi_3\, dH_{\gamma});
\]
mithin ergiebt sich:
\begin{align*}
- PB &= g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}f_{\kappa\lambda\mu}R
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}G_{\alpha\nu}\, dH_{\alpha}\right\},\\
PA &= f_{\kappa\lambda\mu} \sqrt{R} \sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}\, \Delta;
\end{align*}
und da $A = -B $ ist, so folgt:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}G_{\alpha\nu}\, dH_{\alpha}\right\} =
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}\sqrt{R}}\, \Delta.
\]

Wir ersetzen in dieser Formel noch
\[
G_{\alpha\nu}\text{ durch }\frac{RF_{\alpha\nu}}{H_{\alpha}H_{\nu}}, \quad
\text{ und }\frac{dH_{\alpha}}{H_{\alpha}}\text{ durch }d\log H_{\alpha};
\]
dadurch ergiebt sich schliesslich:
\FA{68-28}\[
\tag{28}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}F_{\alpha\nu}d\log H_{\alpha}\right\} =
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} H_{\nu}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}(\sqrt{R})^3}\, \Delta,
\]
wo das Differential $\Delta$ durch die Gleichung~\FR{66-27}{(27)} definirt ist. -- Aus dieser Formel lässt sich nun leicht eine Relation zwischen $d\log H_{\alpha}$, $d\log H_{\beta}$ und $d\log H_{\gamma}$ herleiten, z.~B.\ dadurch, dass man $\nu$ mit $\kappa$ vertauscht, und aus den beiden Gleichungen, die man so erhält, $\Delta$ eliminirt. Aber wir begnügen uns mit dieser einfacheren Formel, die für spätere Zwecke ausreicht.

\Sect{2-11}{§~11.}{}{§ 11 [Relationen zwischen graden und ungraden σ-Functionen]}

Durch die bisherige Untersuchung sind die Quotienten je zweier ungraden $\sigma$ definirt als \Example{57}algebraische Functionen zweier den Gleichungen dritten Ranges: $L = 0$ und $L' = 0$ genügenden Werthsysteme $x : y : z$ und $x' : y' : z'$. Nimmt man das letztere als constant an, betrachtet also den Qnotienten\Sic{61} $\dfrac{\sigma_m}{\sigma_n}$ als abhängig von $(x,\, y,\, z)$ allein, so ist
\[
\frac{\sigma_m}{\sigma_n} =
c\, \frac{\sqrt{\smash[b]{H_m}}}{\sqrt{\smash[b]{H_n}}},
\]
wo $c$ eine Constante bedeutet. Der Quotient $\dfrac{H_m}{H_n}$ wird an zwei Stellen Null, an zwei Stellen unendlich, beides von der zweiten Ordnung. Der Quotient $\dfrac{\sigma_m}{\sigma_n}$ hat daher, obgleich er keine rationale Function ist, doch an jeder Stelle des Gebildes den Charakter einer solchen, und wird an zwei Stellen Null von der ersten Ordnung, an zwei andern ebenso unendlich. Ferner ist das Quadrat eines Quotienten $\dfrac{\sigma_m}{\sigma_n}$ eine rationale \Pg{69} Function, und in gleicher Weise das Product mehrerer verschiedener $\dfrac{\sigma_a}{\sigma_b}$, $\dfrac{\sigma_c}{\sigma_d}$ etc., wenn nur zwischen den Indices $a$, $b$, $c$, $d$ etc.\ die Bedingung stattfindet, dass der aus allen zusammengesetzte gleich dem Index $0$ ist. Dieselben Eigenschaften zeigen diese Quotienten, wenn wir sie als abhängig von $(x',\, y',\, z')$ auffassen.

Es sind nun zunächst, wenn wir die Bedingung zwischen den Grössen $L$, durch welche die Veränderlichkeit der Argumente beschränkt wird, beibehalten, zwei Aufgaben zu lösen: erstens, den Quotienten zweier graden $\sigma$, und dann: den Quotienten eines graden und eines ungraden, als algebraische Functionen der beiden Grössensysteme $(x,\, y,\, z)$ und $(x',\, y',\, z')$ darzustellen, und deren Eigenschaften zu bestimmen. Wir haben also jetzt Relationen zwischen den graden und ungraden $\sigma$ aufzustellen. An solchen Beziehungen zwischen diesen $64$ Grössen ist ein sehr beträchtlicher Reichthum vorhanden; und wenn es nur darauf ankäme, überhaupt Ausdrücke für die gesuchten Grössen aufzustellen, so würde diese Aufgabe rasch gelöst sein. Aber diejenigen Darstellungen, welche man durch directe Elimination erhält, lassen nicht sämmtliche wesentlichen algebraischen Eigenschaften dieser Grössen unmittelbar erkennen, deshalb muss die Untersuchung einen etwas längeren Weg einschlagen.

Wenn man in der zwischen vier Producten ungrader Theta-Functionen
\[
\, \Theta _{\alpha\mu} \, \Theta _{\alpha\nu}, \quad
\, \Theta _{\beta\mu}  \, \Theta _{\beta\nu}, \quad
\, \Theta _{\gamma\mu} \, \Theta _{\gamma\nu}, \quad
\, \Theta _{\lambda\mu} \, \Theta _{\lambda\nu}
\]
bestehenden linearen Gleichung die Argumente vermehrt um dasjenige halbe Periodensystem, welches zum Index $\lambda\mu$ gehört, so verwandelt sich dieselbe in eine lineare Relation zwischen
\[
\, \Theta _{\alpha\lambda} \, \Theta _{\beta\gamma\kappa}, \quad
\, \Theta _{\beta\lambda}  \, \Theta _{\gamma\alpha\kappa}, \quad
\, \Theta _{\gamma\lambda} \, \Theta _{\alpha\beta\kappa}, \quad
\, \Theta _0               \, \Theta _{\mu\nu}.
\]
Man erhält diese Gleichung aus der Fundamental-Formel~\FR{35-1}{(1)}, indem man dort
\[
k = \lambda, \quad
l = \lambda\mu\nu, \quad
m = \kappa\mu
\]
setzt. Wir erhalten dann, da $kl$ ein ungrader Index ist:
\[
\sum^{7}_{\alpha = 0} \left[
(-1)^{(\lambda\alpha,\lambda\mu\nu\alpha,\kappa\mu\alpha)}
c_{\alpha\kappa\mu}c_{\alpha\kappa\nu}
\, \Theta _{\alpha\lambda}\, \Theta _{\alpha\lambda\mu\nu}
\right] = 0.
\]
Hier verschwinden diejenigen Glieder, die den Werthen der Summationsbuchstaben: $\alpha = 0$, $\kappa$, $\mu$, $\nu$ entsprechen; wenn wir also mit $\alpha$, $\beta$, $\gamma$ die von $\kappa$, $\lambda$, $\mu$, $\nu$ verschiedenen primitiven Indices bezeichnen, so sind dem Summationsbuchstaben die Werthe $\lambda$, $\alpha$, $\beta$, $\gamma$ beizulegen. Wir erhalten somit:
\begin{gather*}
(-1)^{(0,\mu\nu,\alpha\beta\gamma\nu)}c_{\kappa\lambda\mu}c_{\kappa\lambda\nu}\, \Theta _0\, \Theta _{\mu\nu}\\
+ \SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\lambda\alpha,\lambda\mu\nu\alpha,\lambda\nu\beta\gamma)}
c_{\alpha\kappa\mu}c_{\kappa\nu}\Sic{62}\,
\Theta _{\alpha\lambda}\, \Theta _{\beta\gamma\kappa}
\right\} = 0.
\end{gather*}
\Pg{70} Nun ist für $(0,\ \mu\nu,\ \alpha\beta\gamma\nu)$:
\[
K = \nu, \quad L = 0, \quad M = 0;
\]
daher:
\[
(0,\, \mu\nu,\, \alpha\beta\gamma\nu) = \alpha\beta\gamma\nu\mid\mu\nu + \mu\nu
\mid \alpha\beta\gamma\nu \equiv 1\bmod 2.
\]
Für das Zeichen $(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)$ dagegen ist:
\[
K = \lambda\nu, \quad L = \lambda, \quad M = \lambda\alpha;
\]
und da
\[
\lambda\mu\nu\alpha\mid\lambda\nu\beta\gamma+\lambda\nu\beta\gamma\mid\lambda\mu\nu\alpha \equiv 0\bmod 2
\]
ist, so erhalten wir:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
\lambda\nu \mid \lambda\alpha+\lambda\mid\lambda\mu\nu\alpha+\lambda\alpha\mid\lambda\nu\beta\gamma.
\]
Für $\lambda\nu\mid\lambda\alpha$ können wir setzen: $1 + \lambda\alpha\mid\lambda\nu$; daher für
\[
\lambda\nu\mid\lambda\alpha + \lambda\alpha\mid\lambda\nu\beta\gamma : 1 + \lambda\alpha\mid\beta\gamma,
\]
oder:
\[
1 + \lambda\mid\beta\gamma + \alpha\mid\beta\gamma.
\]
Wir erhalten daher:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
1 + \alpha\mid\beta\gamma + \lambda\mid\beta\gamma + \lambda\mid\lambda\mu\nu\alpha.
\]
Nun ist
\begin{align*}
\lambda\mid\beta\gamma + \lambda\mid\lambda\mu\nu\alpha
&\equiv \lambda\mid\lambda\mu\nu\alpha\beta\gamma
\equiv \lambda\mid\kappa,\\
\alpha\mid\beta\gamma
&\equiv \beta\gamma\mid\alpha;
\end{align*}
mithin:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
1 + \lambda\mid\kappa + \beta\gamma\mid\alpha\bmod 2.
\]
Wenn wir nun in die obige Gleichung die Grössen $\sigma$ einführen, so erhält dieselbe, nach dieser Bestimmung der Vorzeichen, folgende Form:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma\, \mid\, \alpha}
\frac{-e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}l_{\alpha\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}l_{\mu\nu}}\sigma_{\alpha\lambda}\sigma_{\beta\gamma\kappa}
\right\} = (-1)^{\lambda\mid\kappa}\sigma_0\sigma_{\mu\nu}.
\]
Wir haben jetzt den Coefficienten
\[
\frac{-e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}l_{\alpha\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}l_{\mu\nu}} = Q
\]
in eine Function der unabhängigen Parameter umzuformen. Zunächst ist nach Gleichung \FR{34-79}{(79)} des ersten Theils:
\[
\frac{l_{\alpha\lambda}}{l_{\mu\nu}} =
\frac{g_{\alpha}g_{\lambda}l_{\mu}l_{\nu}e_{\mu\nu}}{g_{\mu}g_{\nu}l_{\alpha}l_{\lambda}e_{\alpha\lambda}};
\]
setzen wir nun
\[
\frac{e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}e_{\mu\nu}e_{\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}e_{\alpha\lambda}} = E,
\]
so ist demnach:
\[
Q = \frac{-g_{\alpha}g_{\lambda}l_{\mu}l_{\nu}}
{g_{\mu}g_{\nu}l_{\alpha}l_{\lambda}e_{\lambda}}\, E,
\]
oder, da nach Formel~\FR{30-69}{(69)} \Pg{71}
\[
e_{\lambda}l^2_{\lambda} = - r^4l^2g_{\lambda}
\]
ist:
\[
Q = \frac{g_{\alpha}l_{\lambda}l_{\mu}l_{\nu}}{r^4l^2g_{\mu}g_{\nu}l_{\alpha}}\, E.
\]

Wenn wir in dem mit $E$ bezeichneten Quotienten die Producte $e_{\alpha\lambda}$, $e_{\mu\nu}$, $e_{\lambda}$ in ihre Factoren entwickeln, so heben sich alle Factoren des Nenners gegen solche, die im Zähler enthalten sind; es bleibt übrig ein Product von 16 Factoren, das sich in vier Theile zerlegen lässt:
\begin{align*}
&e_{\beta\gamma\kappa}e_{\beta\gamma\lambda}e_{\beta\kappa\lambda}e_{\gamma\kappa\lambda}, \quad
e_{\beta\lambda\mu}e_{\beta\lambda\nu}e_{\beta\mu\nu}e_{\lambda\mu\nu},\\
&e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\alpha\mu\nu}e_{\kappa\mu\nu}, \quad
e_{\gamma\lambda\mu}e_{\gamma\lambda\nu}e_{\gamma\mu\nu}e_{\lambda\mu\nu}.
\end{align*}

Diese vier Producte sind nach den Formeln~\FR{27-51}{(51)} und \FR{30-64}{(64)} bezüglich gleich:
\begin{align*}
&rl_{\alpha}l_{\mu}l_{\nu}f_{\alpha\mu\nu}, \quad
rl_{\gamma}l_{\alpha}l_{\kappa}f_{\gamma\alpha\kappa},\\
&rl_{\beta}l_{\gamma}l_{\lambda}f_{\beta\gamma\lambda}, \quad
rl_{\alpha}l_{\beta}l_{\kappa}f_{\alpha\beta\kappa}.
\end{align*}

Das Product aller ist also:
\begin{align*}
E &= r^4l^3_{\alpha}l^2_{\beta}l^2_{\gamma}l^2_{\kappa}l_{\lambda}l_{\mu}l_{\nu}
f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}f_{\alpha\beta\kappa}\\
&= \frac{r^4l^2l_{\alpha}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}
f_{\alpha\beta\kappa}}
{l_{\lambda}l_{\mu}l_{\nu}};
\end{align*}
mithin:
\[
Q = \frac{g_{\alpha}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}f_{\alpha\beta\kappa}}
{g_{\mu}g_{\nu}}.
\]

Jetzt können wir die Gleichung in ihrer entwickelten Form hinschreiben:
\FA{71-29}\[
\tag{29}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}f_{\alpha\mu\nu}
f_{\beta\gamma\lambda}\sigma_{\alpha\lambda}\sigma_{\beta\gamma\kappa}
\right\} =
(-1)^{\lambda \mid \kappa}g_{\mu}g_{\nu}\sigma_0\sigma_{\mu\nu}.
\]
Multipliciren wir dieselbe mit
\[
\frac{\sigma_{\alpha}\sigma_{\beta}\sigma_{\gamma}\sigma_{\kappa}\sigma_{\lambda}}{\sigma_0},
\]
und führen die neue Bezeichnung ein:
\[
\frac{\sigma_{\kappa}\sigma_{\lambda}\sigma_{\mu}\sigma_{\kappa\lambda\mu}}{\sigma_0} = \omega_{\kappa\lambda\mu},
\]
so erhalten wir zwischen den drei Grössen $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$ folgende lineare Gleichung:
\FA{71-30}\[
\tag{30}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}
\phi_{\alpha\lambda}\omega_{\beta\gamma}\Sic{63}\right\}
= (-1)^{\lambda \mid \kappa}g_{\mu}g_{\nu}\chi_{\mu\nu},
\]
in welcher für die Grössen $\phi$ und $\chi$ ihre Ausdrücke durch $(x,\, y,\, z)$, $(x',\, y',\, z')$, nämlich
\[
\phi_{\alpha\lambda} = F_{\alpha\lambda}F'_{\alpha\lambda}, \quad
\chi_{\mu\nu} = G_{\mu\nu}G'_{\mu\nu}
\]
einzusetzen sind.

\Sect{2-12}{\Pg{72}§~12.}{}{§ 12 [Die Grössen ωκλμ und die linearen Functionen Mβ,ακ]}

Wir wollen im Folgenden $x'$, $y'$, $z'$ als unveränderliche Grössen betrachten, so dass sich $\phi_{\alpha\lambda}$ von $F_{\alpha\lambda}$, $\chi_{\mu\nu}$ von $G_{\mu\nu}$ nur um constante Factoren unterscheiden. Aus der entwickelten Relation zwischen den Grössen $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$ lassen sich zwei neue Gleichungen zwischen denselben Grössen dadurch ableiten, dass wir $\lambda$ mit $\mu$ und $\nu$ vertauschen.

In allen drei Gleichungen sind die Coefficienten von $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$ lineare homogene Functionen von $x$, $y$, $z$, und zwar verschwindet bei allen dreien der Coefficient von $\omega_{\beta\gamma\kappa}$ im Punkte $\alpha$, der von $\omega_{\gamma\alpha\kappa}$ im Punkte $\beta$, der von $\omega_{\alpha\beta\kappa}$ im Punkte $\gamma$. Ferner steht in allen drei Gleichungen auf der rechten Seite eine homogene quadratische Function, die in den vier Punkten $\alpha$, $\beta$, $\gamma$, $\kappa$ verschwindet. Wenn wir diese drei Gleichungen mit willkürlichen Constanten $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$ multipliciren und addiren, so muss die resultirende Gleichung
\[
A\omega_{\beta\gamma\kappa} + B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} = D
\]
dieselben Eigenschaften haben. Wir können nun, da $A$ eine lineare Function von $x$, $y$, $z$ ist, die im Punkte $\alpha$ verschwindet und drei willkürliche Grössen $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$ enthält, diese letzteren so bestimmen, dass der Coefficient $A$ identisch Null ist. Dann reducirt sich die Gleichung auf folgende:
\[
B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} = D.
\]
$A$, $B$, $C$, $D$ sind durch folgende Ausdrücke gegegeben\Sic{64}:
\begin{align*}
&A = (-1)^{\beta\gamma \mid \alpha}g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}
F'_{\alpha\lambda}F_{\alpha\lambda}\right\},\\
&B = (-1)^{\gamma\alpha \mid \beta}g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\beta\mu\nu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F_{\beta\lambda}\right\},\\
&C = (-1)^{\alpha\beta \mid \gamma}g_{\gamma}f_{\gamma\alpha\kappa}f_{\gamma\beta\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\gamma\mu\nu}f_{\alpha\beta\lambda}
F'_{\gamma\lambda}F_{\gamma\lambda}\right\},\\
&D = \SumS{\lambda,\mu,\nu}\left\{(-1)^{\lambda \mid \kappa}
c_{\lambda}g_{\mu}g_{\nu}G'_{\mu\nu}G_{\mu\nu}\right\}.
\end{align*}
Hier sollen $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$ so bestimmt werden, dass $A$ identisch gleich Null wird. Nun besteht nach Formel~\FR{48-a}{(a)} zwischen $F_{\alpha\lambda}$, $F_{\alpha\mu}$, $F_{\alpha\nu}$ die Identität:
\[
\SumS{\lambda,\mu,\nu}\left\{(-1)^{\mu\nu \mid \lambda}f_{\alpha\mu\nu}F_{\alpha\lambda}\right\} = 0.
\]

Mit dieser muss die Gleichung $A = 0$ identisch sein; daraus folgt, dass wir
\begin{align*}
&c_{\lambda} = c(-1)^{\mu\nu \mid \lambda}
f_{\beta\gamma\mu}f_{\beta\gamma\nu}F_{\alpha\mu}F'_{\alpha\nu}\Sic{65},\\
&c_{\mu} = c(-1)^{\nu\lambda \mid \mu}
f_{\beta\gamma\nu}f_{\beta\gamma\lambda}F'_{\alpha\nu}F'_{\alpha\lambda},\\
&c_{\nu} = c(-1)^{\lambda\mu \mid \nu}
f_{\beta\gamma\lambda}f_{\beta\gamma\mu}F'_{\alpha\lambda}F'_{\alpha\mu}
\end{align*}
zu setzen haben. \Pg{73}

Dem Factor $c$ können wir einen beliebigen Werth beilegen. Im Uebrigen sind jetzt $B$, $C$, $D$ bestimmte Functionen von $x$, $y$, $z$, deren Ausdruck wir vereinfachen müssen. $B$ ist linear dargestellt durch $F_{\beta\lambda}$, $F_{\beta\mu}$, $F_{\beta\nu}$; wegen der Relation, die zwischen diesen Grössen besteht, muss sich $B$ auch in dieser Weise ausdrücken lassen:
\[
B = B_1F_{\beta\mu} + B_2F_{\beta\nu}.
\]
Um nun $B_1$ zu bestimmen, haben wir $(x,\, y,\, z)$ = $(a_{\nu},\, b_{\nu},\, c_{\nu})$ zu setzen; dann wird einerseits
\[
B = (-1)^{\nu \mid \beta\mu}f_{\beta\mu\nu}B_1,
\]
andrerseits, da
\[
F_{\beta\lambda}\text{ in }(-1)^{\nu \mid \beta\lambda}f_{\beta\lambda\nu}, \quad
F_{\beta\mu}\text{ in }(-1)^{\nu \mid \beta\mu}f_{\beta\mu\nu}, \quad
F_{\beta\nu}\text{ in }0
\]
übergeht:
\[
B = (-1)^{\gamma\alpha \mid \beta}g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\beta\lambda\nu}f_{\beta\mu\nu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}.
\]

Daher ist:
\[
(-1)^{\nu \mid \beta\mu}B_1 = (-1)^{\gamma\alpha \mid \beta}
g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}.
\]
Setzt man hier für $c_{\lambda}$ seinen Werth ein, so verwandelt sich
\[
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}
\]
in
\[
cf_{\beta\gamma\nu}F'_{\alpha\nu}\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda+\mu\nu \mid \lambda}
f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}F'_{\beta\lambda}F'_{\alpha\mu}\right\},
\]
oder, da
\[
\nu\mid\beta\lambda+\mu\nu\mid\lambda\equiv \mu\mid\lambda+\alpha\mid\beta+\alpha\nu\mid\beta\bmod 2
\]
ist, in
\[
c(-1)^{\alpha\nu \mid \beta}f_{\beta\gamma\nu}F'_{\alpha\nu}\SumS{\lambda,\mu}\left\{
(-1)^{\alpha \mid \beta+\mu \mid \lambda}f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F'_{\alpha\mu}\right\}.
\]
Der Formel~\FR{49-c}{(c)} zufolge ist aber:
\[
\SumS{\lambda,\mu}\left\{
(-1)^{\alpha \mid \beta+\mu \mid \lambda}
f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F'_{\alpha\mu}\right\} =
g_{\kappa}g_{\nu}G'_{\kappa\nu};
\]
daher folgt:
\[
(-1)^{\nu \mid \beta\mu}B_1 = (-1)^{\gamma\alpha \mid \beta}
g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}
c(-1)^{\alpha\nu \mid \beta}f_{\beta\gamma\nu}F'_{\alpha\nu}
g_{\kappa}g_{\nu}G'_{\kappa\nu},
\]
oder da
\[
\nu\mid\beta\mu+\gamma\alpha\mid\beta+\alpha\nu\mid\beta\equiv\nu\mid\mu+\gamma\mid\beta
\]
ist:
\[
B_1 = c(-1)^{\gamma \mid \beta+\nu \mid \mu}
g_{\beta}g_{\kappa}g_{\nu}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}.
\]
Den andern Coefficienten $B_2$ erhalten wir aus diesem durch Vertauschung von $\mu$ und $\nu$. Es ist also:
\[
B = c(-1)^{\gamma \mid \beta}g_{\beta}g_{\kappa}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\mu,\nu}\left\{(-1)^{\nu \mid \mu}
g_{\nu}f_{\beta\gamma\nu}f_{\beta\lambda\nu}F'_{\alpha\nu}
G'_{\kappa\nu}F_{\beta\mu}\right\}.
\]

\Pg{74} Der Ausdruck $C$ entsteht aus $B$ durch Vertauschung von $\beta$ mit $\gamma$. Es ist daher:
\[
C = c(-1)^{\beta \mid\gamma}g_{\gamma}g_{\kappa}f_{\beta \gamma \kappa}f_{\gamma \alpha \kappa}\SumS{\mu, \nu}
\left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}f_{\gamma\lambda\nu}
F'_{\alpha\nu}G'_{\kappa\nu}F_{\gamma\mu}\right\}.
\]

In ähnlicher Weise lässt sich $D$ umformen. Dieser Ausdruck ist zunächst linear durch $G_{\mu\nu}, G_{\nu\lambda}, G_{\lambda\mu}$ dargestellt; da aber zwischen diesen drei Grössen ebenfalls eine lineare Relation besteht, so muss $D$ auch auf diese Form gebracht werden können:
\[
D = D_1G_{\lambda\nu}+D_2G_{\lambda \mu}.
\]
Hier können wir $D_1$ wiederum dadurch bestimmen, dass wir $(x,\, y,\, z)= (a_{\nu}, b_{\nu}, c_{\nu})$ setzen; dadurch geht
\[
G_{\mu\nu}\text{ in }\frac{(-1)^{\nu \mid \mu\nu}}{g_{\nu}}, \quad
G_{\nu\lambda}\text{ in }\frac{(-1)^{\nu \mid \lambda\nu}}{g_{\nu}}, \quad
G_{\lambda \mu}\text{ in } 0
\]
über; demnach erhalten wir:
\[
\frac{(-1)^{\nu \mid \lambda\nu}}{g_{\nu}}D_1=\SumS{\lambda,\mu}
\left\{(-1)^{\lambda \mid\kappa+\nu \mid\mu \nu}c_{\lambda}g_{\mu}G'_{\mu \nu}\right\},
\]
oder, wenn wir für $c_{\lambda}$ seinen Werth einsetzen:
\[
\frac{(-1)^{\nu \mid\lambda \nu}}{g_{\nu}}D_1=cf_{\beta \gamma \nu}F'_{\alpha \nu}\SumS{\lambda
,\mu}\left\{(-1)^{\lambda \mid\kappa+\nu \mid\mu \nu +\mu \nu \mid\lambda}
g_{\mu}f_{\mu \beta \gamma}F'_{\mu \alpha}G'_{\mu \nu}\right\}.
\]
Nun ist
\[
\lambda \mid \kappa + \nu \mid \mu \nu + \mu \nu \mid\lambda \equiv 1 +\lambda \mu \mid \kappa\nu +\lambda
\kappa\mid \mu;
\]
daher ist:
\[
D_1=-(-1)^{\nu \mid\lambda \nu +\lambda \mu \mid\kappa\nu}cg_{\nu}f_{\beta \gamma \nu}F'_{\alpha \nu}
\SumS{\lambda,\mu}\left\{(-1)^{\lambda \kappa \mid \mu}
g_{\mu}f_{\mu \beta \gamma}F'_{\mu \alpha}G'_{\mu \nu}\right\}.
\]
Nach der Formel \FR{51-f}{(f)} ist aber:
\begin{gather*}
(-1)^{\lambda \kappa \mid \mu}g_{\mu}f_{\mu\beta\gamma}F'_{\mu\alpha}G'_{\mu\nu}+
(-1)^{\mu\kappa \mid \lambda}g_{\lambda}f_{\lambda  \beta \gamma}F'_{\lambda \alpha}G'_{\lambda \nu}\\
+(-1)^{\lambda\mu \mid \kappa}g_{\kappa}f_{\kappa\beta\gamma}F'_{\kappa\alpha}G'_{\kappa\nu}=0;\end{gather*}
daher ist
\[
D_1=(-1)^{\nu \mid\lambda \nu+ \lambda \mu \mid\nu}cg_{\nu}f_{\beta \gamma \nu}
F'_{\alpha \nu}g_{\kappa}f_{\kappa\beta \gamma}F'_{\kappa\alpha}G'_{\kappa\nu},
\]
oder, da
\begin{gather*}
\nu \mid \lambda \nu +\lambda \mu \mid\nu \equiv 1+\nu \mid\mu
\text{ ist:}       \\
D_1 = -(-1)^{\nu \mid\mu} c g_{\kappa} g_{\nu}
f_{\beta \gamma \kappa} f_{\beta \gamma \nu}
F'_{\alpha\kappa} F'_{\alpha \nu} G'_{\kappa\nu}.
\end{gather*}

Der andere Coefficient, $D_2$, ergiebt sich durch Vertauschung von $\mu $ und $\nu $. Es ist also:
\[
D = - cg_{\kappa}f_{\beta\gamma\kappa} F'_{\alpha\kappa}
\SumS{\mu,\nu} \left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}F'_{\alpha\nu}G'_{\kappa\nu}
G_{\lambda\nu}\right\}.
\]
Wir setzen nun
\[
c=(-1)^{\gamma \mid \beta}\frac{H'_{\kappa}}{g_{\kappa}f_{\beta\gamma\kappa}}.
\]
\Pg{75} Dann erhalten wir die drei Coefficienten unsrer Gleichung ausgedrückt durch folgende Formeln:
\begin{align*}
B &= g_{\beta}f_{\beta\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
f_{\beta\lambda\nu}F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\beta\mu}\right\},\\
{}- C &= g_{\gamma}f_{\gamma\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
f_{\gamma\lambda\nu}F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\gamma\mu}\right\},\\
D &= (-1)^{\beta \mid \gamma}F'_{\alpha\kappa}
\SumS{\mu,\nu}\left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}G_{\lambda\nu}\right\};
\end{align*}
oder, wenn wir für den Augenblick
\[
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa} = r_1, \quad
(-1)^{\mu \mid \nu}g_{\mu}f_{\beta\gamma\mu}
F'_{\alpha\mu}G'_{\kappa\mu}H'_{\kappa} = r_2
\]
setzen:
\begin{align*}
B &= g_{\beta}f_{\beta\alpha\kappa}(f_{\beta\lambda\nu}F_{\beta\mu}r_1+f_{\beta\lambda\mu}F_{\beta\nu}r_2),\\
{}-C &= g_{\gamma}f_{\gamma\alpha\kappa}(f_{\gamma\lambda\nu}F_{\gamma\mu}r_1+f_{\gamma\lambda\mu}F_{\gamma\nu}r_2),\\
D &= (-1)^{\beta \mid \gamma}F'_{\alpha\kappa}(G_{\lambda\nu}r_1+G_{\lambda\mu}r_2).
\end{align*}
Aus dieser Darstellung geht eine eigenthümliche Relation zwischen diesen drei Grössen hervor. Es ist nämlich, der Formel~\FR{50-d}{(d)} zufolge:
\[
g_{\beta}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}G_{\beta\mu}-
g_{\gamma}f_{\gamma\alpha\kappa}f_{\gamma\lambda\nu}G_{\gamma\mu} =
(-1)^{\beta \mid \gamma}F_{\alpha\kappa}F_{\lambda\nu}.
\]
Wenn man nun, was nach \FR{57-19}{(19)} erlaubt ist:
\begin{align*}
G_{\beta\mu}\text{ durch }\frac{RF_{\beta\mu}}{H_{\beta}H_{\mu}}, \quad
&G_{\gamma\mu}\text{ durch }\frac{RF_{\gamma\mu}}{H_{\gamma}H_{\mu}},\\
F_{\alpha\kappa}\text{ durch }\frac{H_{\alpha}H_{\kappa}G_{\alpha\kappa}}{R}, \quad
&F_{\lambda\nu}\text{ durch }\frac{H_{\lambda}H_{\nu}G_{\lambda\nu}}{R}
\end{align*}
ersetzt, und beachtet, dass das Product aller Grössen $H_{\alpha}$ gleich $R^3$ ist, so erhält man folgende neue Formel:
\[
g_{\beta}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}H_{\gamma}F_{\beta\mu} -
g_{\gamma}f_{\gamma\kappa}\Sic{66}
f_{\gamma\lambda\nu}H_{\beta}F_{\gamma\mu} =
(-1)^{\beta \mid \gamma}G_{\alpha\kappa}G_{\lambda\nu}.
\]
Hieraus folgt:
\[
BH_{\gamma} + CH_{\beta} = (-1)^{\beta\,\mid\gamma}G_{\alpha\kappa}
(G_{\lambda\nu}r_1 + G_{\lambda\mu}r_2);
\]
mithin ist:
\[
D = \frac{F'_{\alpha\kappa}}{G_{\alpha\kappa}}(BH_{\gamma} + CH_{\beta}).
\]
Dadurch erhalten wir die Gleichung
\[
B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} =
\frac{F'_{\alpha\kappa}}{G_{\alpha\kappa}}(BH_{\gamma} + CH_{\beta}),
\]
oder:
\[
B\left(\omega_{\gamma\alpha\kappa} - \frac{H_{\gamma}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right) =
- C\left(\omega_{\beta\alpha\kappa} - \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right).
\]
Für die beiden linearen Functionen $B$ und $-C$, von denen die letztere aus $B$ durch Vertauschung von $\beta$ mit $\gamma$ hervorgeht, wollen wir nun eine bleibende Bezeichnung einführen. Die ursprüngliche Darstellung von $B$ war symmetrisch in Bezug auf die Indices $\lambda$, $\mu$, $\nu$, \Pg{76} die neue in Bezug auf $\lambda$ und $\gamma$; daher wird $B$ durch die Vertauschung der vier Indices $\gamma$, $\lambda$, $\mu$, $\nu$ unter einander nicht geändert. Ausserdem aber wird dieser Ausdruck auch dadurch in seinem Werthe nicht geändert, wenn man $\alpha$ mit $\kappa$ vertauscht; dies zeigt die zweite Form, denn wegen der Gleichung $L' = 0$ ist
\[
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa} =
F'_{\kappa\nu}G'_{\alpha\nu}H'_{\alpha}.
\]
Wir können also den Ausdruck $B$ bezeichnen durch die beiden Indices $\beta$ und $\alpha\kappa$. Setzen wir
\[
B = M_{\beta,\alpha\kappa},
\]
so ist
\[
- C = M_{\gamma,\alpha\kappa};
\]
daher geht unsere Gleichung über in folgende:
\[
M_{\beta,\alpha\kappa}\left(\omega_{\gamma\alpha\kappa} - \frac{H_{\gamma}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right) =
M_{\gamma,\alpha\kappa}\left(\omega_{\beta\alpha}\Sic{67}
 - \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right).
\]
Hieraus folgt, dass der Quotient
\[
\frac{G_{\alpha\kappa}\omega_{\beta\alpha\kappa} - H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}M_{\beta,\alpha\kappa}}
\]
einen vom Index $\beta$ unabhängigen Werth haben muss. Diese vorläufig noch unbekannte Grösse bezeichnen wir durch $P_{\alpha\kappa}$. Dann erhalten wir:
\FA{76-31}\[
\tag{31}
\omega_{\beta\alpha\kappa}
- \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}
= P_{\alpha\kappa}M_{\beta,\alpha\kappa}.
\]
Hier bedeutet $M_{\beta,\alpha\kappa}$ eine lineare Function von $x$, $y$, $z$, die im Punkte $\beta$ verschwindet, und die durch folgenden Ausdruck gegeben ist:
\FA{76-32}\[
\tag{32}
M_{\beta,\alpha\kappa} = g_{\beta}f_{\beta\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}f_{\beta\lambda\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\beta\mu}\right\}.
\]

\Sect{2-13}{§~13.}{}{§ 13 [Bestimmung der Grössen Pακ; die Functionen Ωκ und J]}

Um nun die Grössen $P_{\alpha\kappa}$ zu bestimmen, vertauschen wir in der Gleichung~\FR{76-31}{(31)} $\alpha$ mit $\beta$. $\omega_{\beta\alpha\kappa}$ bleibt dann ungeändert; es ist also
\[
\frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}} + P_{\alpha\kappa}M_{\beta,\alpha\kappa} =
\frac{H_{\alpha}F'_{\beta\kappa}}{G_{\beta\kappa}} + P_{\beta\kappa}M_{\alpha,\beta\kappa};
\]
oder:
\[
\frac{H_{\alpha}F'_{\beta\kappa}}{G_{\beta\kappa}}
- \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}
= P_{\alpha\kappa}M_{\beta,\alpha\kappa} - P_{\beta\kappa}M_{\alpha,\beta\kappa}.
\]
Zunächst formen wir die linke Seite dieser Gleichung um. Diese ist gleich:
\[
\frac{H_{\alpha}H_{\kappa}G_{\alpha\kappa}F'_{\beta\kappa} -
H_{\beta}H_{\kappa}G_{\beta\kappa}F'_{\alpha\kappa}}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}},
\]
oder, da
\[
H_{\alpha}H_{\kappa}G_{\alpha\kappa} = RF_{\alpha\kappa}, \quad
H_{\beta}H_{\kappa}G_{\beta\kappa} = RF_{\beta\kappa}
\]
\Pg{77} ist, gleich:
\[
\frac{R(F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa})}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}}.
\]

Der Factor des Zählers
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa}
\]
ist offenbar eine lineare Function von $x$, $y$, $z$, die in den beiden Punkten $(x',\, y',\, z')$ und $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ verschwindet. Wenn wir also die Determinante
\FA{77-33}\[
\tag{33}
\begin{vmatrix}
 x          & y          & z           \\
 x'         & y'         & z'          \\
 a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix}
\]
mit $F_{\kappa}$ bezeichnen, so muss
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa} = cF_{\kappa}
\]
sein, wo $c$ eine Constante bedeutet. Um diese zu bestimmen, setzen wir $(x,\, y,\, z) = (a_{\beta},\, b_{\beta},$ $c_{\beta})$; dann geht
\[
F_{\alpha\kappa} \text{ in }
(-1)^{\beta \mid \alpha\kappa} f_{\alpha\beta\kappa}, \quad
F_{\kappa} \text{ in }
(-1)^{\kappa \mid \beta} F'_{\beta\kappa}, \quad
F_{\beta\kappa} \text{ in } 0
\]
über; dadurch finden wir
\[
c = (-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa}.
\]

Es ist also
\FA{77-34}\[
\tag{34}
F_{\alpha\kappa}F'_{\beta\kappa} -
F_{\beta\kappa}F'_{\alpha\kappa} =
(-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa}F_{\kappa}.
\]

Durch diese Umformung erhalten wir folgende Gleichung:
\[
P_{\alpha\kappa}M_{\beta,\alpha\kappa} -
P_{\beta\kappa} M_{\alpha,\beta\kappa} =
\frac{(-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa} F_{\kappa}R}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}}.
\]
Wenn man in dieser $\alpha$ und $\beta$ mit einem dritten Index $\gamma$ vertauscht, so muss man zu einem System dreier Gleichungen mit den Unbekannten $P_{\alpha\kappa}$, $P_{\beta\kappa}$, $P_{\gamma\kappa}$ gelangen. Vorher wollen wir die Gleichung noch dadurch reduciren, dass wir von dem Ausdrck\Sic{68} $M_{\beta,\alpha\kappa}$ den constanten Factor $g f_{\beta\alpha\kappa}\Sic{69}$ absondern:
\FA{77-35}\[
\tag{35}
M_{\beta,\alpha\kappa} = g_{\beta}f_{\beta\alpha\kappa}
\overline{M}_{\beta,\alpha\kappa}.
\]
Ferner setzen wir zur Abkürzung:
\[
\frac{F_{\kappa}R}{H_{\kappa}G_{\alpha\kappa} G_{\beta\kappa}G_{\gamma\kappa}} = Q, \quad
(-1)^{\alpha\beta \mid \gamma+\alpha \mid \beta} = \epsilon.
\]
Da $\epsilon$ ein alternirendes Zeichen ist, so ist gleichzeitig:
\[
(-1)^{\alpha \mid \beta} = (-1)^{\alpha\beta \mid \gamma}\epsilon, \quad
(-1)^{\beta \mid \gamma} = (-1)^{\beta\gamma \mid \alpha}\epsilon, \quad
(-1)^{\gamma \mid \alpha} = (-1)^{\gamma\alpha \mid \beta}\epsilon.
\]
Demnach können wir folgende drei Gleichungen aufstellen:
\FA{77-36}\[
\tag{36}
\left\{
\begin{aligned}
&g_{\gamma}P_{\beta\kappa}\overline{M}_{\gamma,\beta\kappa} -
g_{\beta}P_{\gamma\kappa}\overline{M}_{\beta,\gamma\kappa} =
(-1)^{\beta\gamma \mid \alpha}\epsilon G_{\alpha\kappa}Q,\\
&g_{\alpha}P_{\gamma\kappa}\overline{M}_{\alpha,\gamma\kappa} -
g_{\gamma}P_{\alpha\kappa}\overline{M}_{\gamma,\alpha\kappa} =
(-1)^{\gamma\alpha \mid \beta}\epsilon G_{\beta\kappa}Q,\\
&g_{\beta}P_{\alpha\kappa}\overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}P_{\beta\kappa}\overline{M}_{\alpha,\beta\kappa} =
(-1)^{\alpha\beta \mid \gamma}\epsilon G_{\gamma\kappa}Q.
\end{aligned}
\right.
\]
\Pg{78} Wenn wir diese der Reihe nach mit
\[
g_{\alpha} f_{\alpha\lambda\mu} F_{\alpha\nu}, \quad
 g_{\beta}f_{\beta\lambda\mu}F_{\beta\nu}, \quad
g_{\gamma}f_{\gamma\lambda\mu}F_{\gamma\nu}
\]
multipliciren und dann addiren, so ergiebt sich, der Formel~\FR{51-f}{(f)} des \Go{\Here-s-2-5}{§~5} zufolge, auf der rechten Seite Null; auf der linken ein Ausdruck von der Form:
\[
A P_{\alpha \kappa} +BP_{\beta \kappa} + CP_{\gamma \kappa}.
\]
Hier ist
\[
A=g_{\beta}g_{\gamma}(f_{\gamma \lambda \mu}F_{\gamma \nu}
\overline{M}_{\beta,\alpha \kappa}
- f_{\beta \lambda \mu}F_{\beta \nu}
\overline{M}_{\gamma,\alpha \kappa});
\]
die beiden andern Coefficienten entstehen aus diesem durch cyklische Vertauschung der Indices $\alpha,\, \beta,\, \gamma$. Nun ist, wenn wir zur Abkürzung wieder die beiden Grössen $r_1$ und $r_2$ des vorigen \S\ einführen:
\begin{align*}
\overline{M}_{\beta,\alpha \kappa}
&= f_{\beta \lambda \nu}F_{\beta \mu}r_{1}
+ f_{\beta \lambda \mu}F_{\beta \nu} r_{2},\\
\overline{M}_{\gamma,\alpha \kappa}
&= f_{\gamma \lambda \nu}F_{\gamma \mu}r_{1}
+ f_{\gamma \lambda \mu}F_{\gamma \nu} r_{2}.
\end{align*}
Daher erhalten wir:
\[
A= g_{\beta}g_{\gamma}r_{1}(f_{\lambda \gamma \mu}
f_{\lambda \beta \nu} F_{\beta \mu}F_{\gamma \nu} -
f_{\lambda \beta \mu} f_{\lambda \gamma \nu}F_{\gamma \mu}F_{\beta \nu}).
\]
Der in die Klammer eingeschlossene Ausdruck ist, nach Formel~\FR{49-c}{(c)}, gleich \\ $(-1)^{\beta \mid \gamma+\mu\mid \nu} g_{\alpha}g_{\kappa}G_{\alpha \kappa}$; ferner ist
\[
r_{1} = (-1)^{\nu \mid \mu}g_{\nu}f_{\beta \gamma \nu}F'_{\alpha \nu}
  G'_{\kappa \nu} H'_{\kappa};
\]
mithin ergiebt sich:
\[
A = -(-1)^{\beta \mid\gamma}
 g_{\alpha}  g_{\beta} g_{\gamma} g_{\kappa} g_{\nu}
G'_{\kappa\nu}H'_{\kappa}f_{\beta \gamma \nu}F'_{\alpha \nu}G_{\alpha \kappa}.
\]

Das Zeichen $(-1)^{\beta \mid\gamma}$ können wir wieder ersetzen durch $ (-1)^{\beta \gamma \mid\alpha}\epsilon$, und die Gleichung
\[
AP_{\alpha \kappa} + BP_{\beta \kappa} + CP_{\gamma \kappa} = 0
\]
dividiren durch den allen Coefficienten gemeinsamen Factor
\[
-\epsilon g_{\alpha}g_{\beta}g_{\gamma}g_{\kappa}g_{\nu}G'_{\kappa\nu}H'_{\kappa}.
\]
Dann erhalten wir:
\[
\SumS{\alpha,\beta,\gamma}\left\{ (-1)^{\beta \gamma \mid\alpha}
 f_{\beta \gamma \nu}F'_{\alpha \nu}G_{\alpha \kappa}P_{\alpha \kappa}\right\} = 0.
\]
Setzen wir nun für den Augenblick
\[
 P_{\alpha \kappa}G_{\alpha \kappa} = X, \quad
 P_{\beta \kappa} G_{\beta \kappa}  = Y, \quad
 P_{\gamma \kappa}G_{\gamma \kappa} = Z,
\]
so besteht zwischen diesen Grössen eine Gleichung
\[
c_1 X+ c_2 Y + c_3 Z =0,
\]
deren Coefficienten nach Formel~\FR{48-a}{(a)} der Bedingung genügen:
\[
c_1 + c_2 + c_3 = 0.
\]
Es ist also
\[
c_1 (X-Z)+ c_2(Y-Z)=0.
\]
Wenn wir hier den Index $\nu$ mit $\mu$ vertauschen, so erhalten wir eine zweite Relation: \Pg{79}
\[
c_1'(X-Z) + c_2'(Y-Z) = 0,
\]
und da die Determinante der Coefficienten $c_1 c_2'-c_2 c_1'$ offenbar von Null verschieden ist, so folgt:
\[
X = Y = Z.
\]

Es zeigt sich also, dass das Product $P_{\alpha \kappa}G_{\alpha \kappa}$ einen von den Indices $\alpha,\, \kappa $ unabhängigen Werth hat. Wir können demnach setzen:
\FA{79-37}\[
\tag{37}
P_{\kappa\lambda} = \frac{P}{G_{\kappa\lambda}}.
\]
Die Bestimmung der $21$ Grössen  $P_{\kappa\lambda}$  ist dadurch zurückgeführt auf die einer einzigen, von den Indices unabhängigen Grösse $P$. Diese wird nun sehr leicht dadurch bestimmt, dass wir in irgend einer der  Gleichungen~\FR{77-36}{(36)}, z.~B.\ der letzten, $P_{\alpha \kappa}$ und $P_{\beta \kappa}$ durch $\dfrac{P}{G_{\alpha \kappa}}$, $\dfrac{P}{G_{\beta \kappa}}$ ersetzen. So ergiebt sich
\[
g_{\beta} \frac{P}{G_{\alpha \kappa}}\overline{M}_{\beta,\alpha \kappa}
 -g_{\alpha}\frac{P}{G_{\beta \kappa}}\overline{M}_{\alpha,\beta \kappa}
=(-1)^{\alpha \mid\beta}\frac{F_{\kappa}R}{G_{\alpha \kappa}G_{\beta \kappa}H_{\kappa}},
\]
oder:
\FA{79-38}\[
\tag{38}
(-1)^{\alpha \mid\beta}(g_{\beta} G_{\beta \kappa}
\overline{M}_{\beta, \alpha \kappa} - g_{\alpha} G_{\alpha\kappa}
\overline{M}_{\alpha,\beta \kappa})
 = \frac{F_{\kappa}R}{P H_{\kappa}}.
\]

Die linke Seite dieses Ausdrucks können wir in der abgekürzten Form schreiben:
\[
\SumS{\alpha,\beta}\left\{ (-1)^{\beta \mid\alpha}g_{\alpha}
G_{\alpha \kappa} \overline{M}_{\alpha,\beta \kappa}\right\},
\]
und da $\overline{M}_{\alpha,\beta \kappa} $ nach \FR{76-32}{(32)} und \FR{77-35}{(35)} gegeben ist durch den Ausdruck:
\[
\overline{M}_{\alpha,\beta \kappa} = \SumS{\mu,\nu} \left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\alpha \gamma \nu}f_{\alpha \lambda \nu}
F'_{\beta \nu}G'_{\kappa\nu}H'_{\kappa}F_{\alpha \mu}\right\},
\]
so erhalten wir folgende Gleichung:
\FA{79-39}\[
\tag{39}
\SumS{\alpha,\beta}\ \SumS{\mu,\nu}
\left\{(-1)^{\beta  \mid\alpha +\nu \mid\mu}
g_{\alpha}g_{\nu}f_{\alpha \nu \gamma}f_{\alpha \nu \lambda}
F'_{\beta \nu}G'_{\kappa\nu}F_{\alpha \mu}G_{\kappa\alpha}\right\}=
\frac{F_{\kappa}R}{PH_{\kappa}H'_{\kappa}}.
\]
Hierdurch ist der Factor $P$ bestimmt.

Auf der linken Seite steht hier eine ganze Function von $x$, $y$, $z$ und $x',\, y',\, z'$, die, wie die Gleichung zeigt -- und wie auch leicht aus ihrer Zusammensetzung zu erkennen ist -- von dem Index $\kappa$ allein abhängt. Diese bezeichnen wir durch $\Omega_{\kappa}$. Es ist also die Function $\Omega_{\kappa}$ definirt durch folgende Gleichungen:
\FA{79-40}\[
\tag{40}
\left\{ \begin{aligned}
& H'_{\kappa} \Omega_{\kappa} = (-1)^{\alpha \mid \beta}
  (g_{\beta}G_{\beta \kappa}\overline{M}_{\beta,\alpha \kappa}
  -g_{\alpha}G_{\alpha\kappa}\overline{M}_{\alpha,\beta \kappa}), \\
& \Omega_{\kappa} = \SumS{\alpha,\beta}\ \SumS{\mu,\nu}
  \left\{ (-1)^{\beta \mid\alpha +\nu \mid\mu} g_{\alpha} g_{\nu}
  f_{\alpha \nu \gamma} f_{\alpha \nu \lambda} F'_{\beta \nu}
  G'_{\kappa\nu} F_{\alpha \mu} G_{\kappa\alpha}\right\},
\end{aligned} \right.
\]
von denen die zweite mit der ersten gleichbedeutend ist. Ferner führen wir nicht den Factor $P$ als neue Function ein, sondern den Quotienten \Pg{80} $\dfrac{R}{P}$, welchen wir mit $J$ bezeichnen. Diese Function ist dann, der Formel~\FR{79-39}{(39)} zufolge, definirt durch die Formel:
\FA{80-41}\[
\tag{41}
J=\frac{H_{\kappa}H'_{\kappa}\Omega_{\kappa}}{F_{\kappa}},
\]
und es beruhen darauf, dass der Werth dieses Quotienten unabhängig von dem Index $\kappa$ ist, wesentliche Eigenschaften der sieben kubischen Functionen $\Omega_{1},\, \Omega_{2} \cdots \Omega_{7}$. -- Endlich ist der gesuchte Factor $P_{\alpha \kappa}$ gegeben durch die Gleichung:
\FA{80-42}\[
\tag{42}
   P_{\alpha \kappa}= \frac{R}{JG_{\alpha \kappa}}.
\]

\Sect{2-14}{§~14.}{}{§ 14 [Der Quotient zweier grader σ-Functionen]}

Setzen wir diesen für $P_{\alpha \kappa}$ gefundenen Ausdruck in die Formel~\FR{76-31}{(31)} ein, so erhalten wir zunächst:
\[
\omega_{\alpha \beta \kappa}=\frac{JH_{\beta}F'_{\alpha
\kappa}+RM_{\beta,\alpha \kappa}}{JG_{\alpha \kappa}}.
\]
Hier multipliciren wir Zähler und Nenner mit $F_{\kappa}$, und ersetzen $JF_{\kappa}$ durch $H_{\kappa}H'_{\kappa}\Omega_{\kappa}$. Dann wird
\[
\omega_{\alpha \beta  \kappa}=
 \frac{H_{\beta} H_{\kappa} H'_{\kappa} \Omega_{\kappa} F'_{\alpha \kappa} +R F_{\kappa}
M_{\beta,\alpha \kappa}} {G_{\alpha \kappa}\Omega_{\kappa}H_{\kappa}H'_{\kappa}}.
\]
Ferner entwickeln wir den Zähler dieses Ausdrucks dadurch, dass wir für $H'_{\kappa}\Omega_{\kappa} $ den in der ersten von den Gleichungen \FR{79-40}{(40)} angegebenen Werth setzen, und $g_{\beta}f_{\beta \alpha \kappa}\overline{M}_{\beta,\alpha \kappa}$ für $M_{\beta,\alpha \kappa}$ einführen. Dann erhalten wir für die  Zähler\Sic{70} folgende Darstellung:
\begin{align*}
(-1)^{\alpha \mid\beta} H_{\beta}H_{\kappa}&F'_{\alpha \kappa}(g_{\beta}G_{\beta \kappa}
\overline{M}_{\beta,\alpha \kappa}  -g_{\alpha}G_{\alpha \kappa}
\overline{M}_{\alpha,\beta  \kappa})\\
&+ g_{\beta}f_{\beta \alpha
\kappa}RF_{\kappa}\overline{M}_{\beta,\alpha \kappa},
\end{align*}
oder:
\begin{align*}
(R f_{\beta \alpha \kappa}&F_{\kappa}+(-1)^{\alpha \mid\beta}H_{\beta}H_{\kappa}G_{\beta \kappa}
F'_{\alpha \kappa}) g_{\beta}\overline{M}_{\beta,\alpha \kappa} \\
&-(-1)^{\alpha \mid\beta}H_{\beta}H_{\kappa}G_{\alpha \kappa}F'_{\alpha \kappa}
g_{\alpha}\overline{M}_{\alpha,\beta \kappa}.
\end{align*}
Nun ist nach Formel~\FR{77-34}{(34)}:
\[
  f_{\beta \alpha \kappa} F_{\kappa}
  + (-1)^{\alpha \mid\beta} F_{\beta \kappa} F'_{\alpha \kappa}
  = (-1)^{\alpha \mid\beta} F_{\alpha \kappa} F'_{\beta \kappa}.
\]
Multipliciren wir diese mit $R$, und setzen
\[
  H_{\beta}H_{\kappa}G_{\beta \kappa} \text{ für } R F_{\beta \kappa}, \quad
  H_{\alpha}H_{\kappa}G_{\alpha \kappa} \text{ für } R F_{\alpha \kappa},
\]
so folgt:
\[
  Rf_{\alpha \beta \kappa} F_{\kappa}
  +(-1)^{\alpha \mid\beta} H_{\beta} H_{\kappa} G_{\beta \kappa} F'_{\alpha\kappa}
  =(-1)^{\alpha \mid\beta} H_{\alpha} H_{\kappa} G_{\alpha \kappa} F'_{\beta \kappa}.
\]
Dadurch geht der für den Zähler aufgestellte Ausdruck in folgenden über:
\[
  (-1)^{\alpha \mid\beta} H_{\kappa} G_{\alpha \kappa}
  (g_{\beta}H_{\alpha} F'_{\beta \kappa}\overline{M}_{\beta,\alpha \kappa}
  - g_{\alpha}H_{\beta} F'_{\alpha \kappa}\overline{M}_{\alpha,\beta \kappa}).
\]
\Pg{81} Dieser Ausdruck ist durch $H_{\kappa}$, $G_{\alpha\kappa}$ und -- da die Grössen $\overline{M}_{\beta,\alpha\kappa}$ und $\overline{M}_{\alpha,\beta\kappa}$ den Factor $H'_{\kappa}$ enthalten -- durch $H'_{\kappa}$ theilbar. Wir erhalten also $\omega_{\alpha\beta\kappa}$ dargestellt in dieser Form:
\FA{81-43}\[
\tag{43}
\omega_{\alpha\beta\kappa} = \frac{\Omega_{\kappa,\alpha\beta}}{\Omega_{\kappa}},
\]
wo $\Omega_{\kappa,\alpha\beta}$ eine biquadratische Function ist, die durch die beiden gleichbedeutenden Formeln definirt ist:
\FA{81-44}\[
\tag{44}
\left\{
\begin{aligned}
&H'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha\,\mid\beta}
(g_{\beta}H_{\alpha}F'_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}H_{\beta}F'_{\alpha\kappa} \overline{M}_{\alpha,\beta\kappa}),\\
&\Omega_{\kappa,\alpha\beta} = \SumS{\alpha,\beta} \SumS{\mu,\nu}
\left\{
(-1)^{\beta \mid \alpha+\nu \mid \mu}
g_{\alpha}g_{\nu}f_{\alpha\gamma\nu}f_{\alpha\lambda\nu}
F'_{\alpha\kappa}F'_{\beta\nu} G'_{\kappa\nu}H_{\beta}F_{\alpha\mu}
\right\},
\end{aligned}
\right.
\]
Die Definition des Nenners ist durch die entsprechenden Formeln~\FR{79-40}{(40)} gegeben.

Wir müssen jetzt, nach diesen formalen Entwicklungen, auf die Eigenschaften der zur Darstellung der Grössen $\omega_{\kappa\lambda\mu} = \dfrac{\sigma_{\kappa}\sigma_{\lambda}\sigma_{\mu} \sigma_{\kappa\lambda\mu}}{\sigma_0}$ verwandten Functionen $\Omega$ genauer eingehen.

$\Omega_{\kappa}$ ist eine symmetrische Function der beiden Werthsysteme $(x,\, y,\, z)$ und $(x',\, y',\, z')$. Dies geht so hervor. Wenn man in dem viergliedrigen Ausdruck~\FR{79-40}{(40)} die beiden Indices $\alpha$, $\beta$ mit $\mu$, $\nu$ vertauscht, so erhält man genau dasselbe, wie dann, wenn man die beiden veränderlichen Werthsysteme vertauscht. Nun ist aber $\Omega_{\kappa}$ von dem Index $\kappa$ allein abhängig, behält also seinen Werth, wenn die übrigen Indices beliebig untereinander vertauscht werden. Daraus geht hervor, dass $\Omega_{\kappa}$ auch dann seinen Werth nicht ändert, wenn $(x,\, y,\, z)$ mit $(x',\, y',\, z')$ vertauscht wird.

Nun ist $\omega_{\alpha\beta\kappa}$ selbst eine symmetrische Function der beiden Systeme von Variabeln. Denn da man in der Gleichung~\FR{71-30}{(30)} die Indices $\lambda$, $\mu$, $\nu$ vertauschen kann, so hat man ein System von drei Gleichungen, mit Hülfe dessen man $\omega_{\alpha\beta\kappa}$ rational durch die Grössen $L$, welche symmetrische Functionen sind, darstellen kann\footnote{Durch diese Elimination kommt man genau zu derselben Darstellungsform der Grössen $\omega$. Aber für die weiterhin wichtige Formel~\FR{80-41}{(41)} wüsste ich auf diesem Wege keinen Beweis anzugeben.}. Folglich muss auch $\Omega_{\kappa,\alpha\beta}$ eine symmetrische Function sein. -- Die Grösse $J$ dagegen muss alternirend sein, da $F_{\kappa}$ eine alternirende Function ist.

Betrachten wir nun diese Functionen als abhängig von $(x,\, y,\, z)$ allein, so ist offenbar $\Omega_{\kappa}$ dargestellt durch eine homogene kubische Form, die an allen Stellen $1,\, 2 \cdots 7$, mit Ausnahme der Stelle $\kappa$ verschwindet, $\Omega_{\kappa,\alpha\beta}$ dagegen durch eine biquadratische Form, die an allen sieben Stellen ohne Ausnahme verschwindet, und zwar an den Stellen $\alpha$, $\beta$ von der zweiten, an den übrigen von der ersten Ordnung. \Pg{82}

Die Curve $L = 0$ wird nun von der Curve $\Omega_{\kappa} = 0$, ausser in den sechs von $\kappa$ verschiedenen Doppelpunkten, noch in $18 - 2 \cdot 6 = 6$ andern Punkten geschnitten. Aus der Gleichung~\FR{80-41}{(41)} folgt:
\[
\frac{H_{\kappa}H'_{\kappa}\Omega_{\kappa}}
{F_{\kappa}} =
\frac{H_{\lambda}H'_{\lambda}\Omega_{\lambda}}{F_{\lambda}},
\]
oder:
\[
H_{\kappa}H'_{\kappa}\Omega_{\kappa}F_{\lambda} =
H_{\lambda}  H'_{\lambda}  \Omega_{\lambda}  F_{\kappa}.
\]
$F_{\kappa} = 0$ ist die Gleichung einer Graden, welche durch den Doppelpunkt $\kappa$ und den willkürlichen Punkt $x'$, $y'$, $z'$ gelegt ist. Diese schneidet die Curve sechster Ordnung noch in drei andern Punkten, die wir mit $\kappa_1$, $\kappa_2$, $\kappa_3$ bezeichnen wollen. Ist nun $F_{\kappa} = 0$, so muss auch die linke Seite dieser Gleichung verschwinden, und da offenbar weder die Linie $H_{\kappa} = 0$, noch $F_{\lambda} = 0$ durch die drei Punkte $\kappa_1$, $\kappa_2$, $\kappa_3$ hindurchgeht, so muss in denselben $\Omega_{\kappa} = 0$ werden.

Es muss aber $\Omega_{\kappa}$ noch in drei andern Punkten verschwinden. Der aufgestellten Gleichung zufolge muss alsdann mit $\Omega_{\kappa}$ zugleich einer der Factoren der rechten Seite $H_{\lambda}$, $\Omega_{\lambda}$, $F_{\kappa}$ verschwinden. Nun verschwindet die Function $H_{\lambda}$ nur in den Doppelpunkten, $F_{\kappa}$ nur im Doppelpunkte $\kappa$, dem Punkte $x'$, $y'$, $z'$ (in welchem $\Omega_{\kappa}$ offenbar einen von Null verschiedenen Werth hat) und den schon erwähnten drei Punkten $\kappa_1$, $\kappa_2$, $\kappa_3$. Folglich muss in den neuen drei Punkten $\Omega_{\lambda}$ verschwinden. Hieraus geht hervor, dass diese drei Punkte, die wir durch $(\mathrm{I})$, $(\mathrm{II})$, $(\mathrm{III})$ bezeichnen wollen, allen sieben Curven $\Omega_{\kappa} = 0$ gemeinschaftlich sind. Die wesentlichen Eigenschaften der Functionen $\Omega_{\kappa}$ sind also in folgendem geometrischen Satze ausgesprochen:

Nimmt man auf der Curve sechster Ordnung $L = 0$ einen Punkt willkürlich an, und legt durch diesen und einen Doppelpunkt $\kappa$ eine grade Linie $F_{\kappa} = 0$, so schneidet diese die Curve $L = 0$ in drei ferneren Punkten $\kappa_1$, $\kappa_2$, $\kappa_3$. Legt man nun durch diese drei Punkte und die von $\kappa$ verschiedenen Doppelpunkte eine Curve dritter Ordnung $\Omega_{\kappa} = 0$, so trifft diese die Curve $L = 0$ wiederum in drei ferneren Punkten. Diese sind unabhängig davon, welchen der sieben Doppelpunkte $\kappa$ man gewählt hat, also allen sieben Curven $\Omega_{\kappa} = 0$, die man construiren kann, nachdem der willkürliche Punkt fixirt ist, gemeinsam.

Die Nullpunkte der Function $\Omega_{\kappa}$ sind also folgende: Erstens die sechs von $\kappa$ verschiedenen Doppelpunkte; zweitens die Punkte $\kappa_1$, $\kappa_2$, $\kappa_3$, in denen $F_{\kappa}$ verschwindet; drittens die von dem Index $\kappa$ unabhängigen Punkte $(\mathrm{I})$, $(\mathrm{II})$, $(\mathrm{III})$. Es lässt sich nun zeigen, dass in den drei Punkten $\kappa_1$, $\kappa_2$, $\kappa_3$ nicht nur der Nenner, sondern auch der Zähler des für $\omega_{\kappa\alpha\beta}$ aufgestellten Ausdrucks verschwindet. In diesen Punkten ist nämlich
\[
\Omega_{\kappa} = 0, \quad F_{\kappa} = 0.
\]
\Pg{83} Die letztere Bedingung lässt sich, der Formel~\FR{77-34}{(34)} zufolge, so schreiben:
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa} = 0,
\]
oder:
\[
F'_{\alpha\kappa} = pF_{\alpha\kappa}, \quad F'_{\beta\kappa} = pF_{\beta\kappa}.
\]
Setzt man dies in die erste der Gleichungen~\FR{81-44}{(44)} ein, so erhält man:
\[
H'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha \mid \beta}
p(g_{\beta}H_{\alpha}F_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}H_{\beta}F_{\alpha\kappa} \overline{M}_{\alpha,\beta\kappa}),
\]
oder, wenn man diese Gleichung mit $R$ multiplicirt und $RF_{\beta\kappa}$ durch $H_{\beta}H_{\kappa}G_{\beta\kappa}$, $RF_{\alpha\kappa}$ durch $H_{\alpha}H_{\kappa}G_{\alpha\kappa}$ ersetzt:
\[
RH'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha \mid \beta}
pH_{\alpha}H_{\beta}H_{\kappa}(g_{\beta}G_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}G_{\alpha\kappa}\overline{M}_{\alpha,\beta\kappa}).
\]
Dies ist aber zufolge \FR{79-40}{(40)} gleich
\[
pH_{\alpha}H_{\beta}H_{\kappa}\Omega_{\kappa}\Sic{71}.
\]
Da nun $\Omega_{\kappa} = 0$ ist, so muss auch $\Omega_{\kappa,\alpha\beta} = 0$ sein. Die Function vierter Ordnung $\Omega_{\kappa,\alpha\beta}$ hat im Ganzen $4 \cdot 6 = 24$ Nullpunkte, und zwar verschwindet sie an fünf Doppelpunkten von der ersten, an den beiden übrigen von der zweiten Ordnung. Danach bleiben noch sechs Nullpunkte übrig; von diesen sind drei bekannt, nämlich $\kappa_1$, $\kappa_2$, $\kappa_3$; ausserdem müssen noch drei existiren.

Bilden wir jetzt den Quotienten der beiden Grössen
\begin{align*}
\omega_{\alpha\beta\kappa} &= \frac{\sigma_{\alpha}\sigma_{\beta}\sigma_{\kappa}
\sigma_{\alpha\beta\kappa}}{\sigma_0},\\
\phi_{\alpha\beta} &= \sigma_{\alpha}\sigma_{\beta}\sigma_{\alpha\beta},
\end{align*}
so erhalten wir:
\[
\frac{\sigma_{\kappa}\sigma_{\alpha\beta\kappa}}
{\sigma_{\alpha\beta}\sigma_0} =
\frac{\Omega_{\kappa,\alpha\beta}}{\Omega_{\kappa} F_{\alpha\beta}F'_{\alpha\beta}}.
\]

Dies ist der Quotient zweier homogenen Functionen vierter Ordnung von $x$, $y$, $z$, also eine rationale Function der Verhältnisse dieser Grössen. Der Nenner verschwindet hier in den Punkten $\alpha$, $\beta$, $\gamma$, $\lambda$, $\mu$, $\nu$, und zwar in den Punkten $\alpha$, $\beta$ von der zweiten Ordnung; ferner in dem Punktepaare $(\alpha\beta)$ und den sechs Punkten $\kappa_1$, $\kappa_2$, $\kappa_3$; $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$. Der Zähler dagegen verschwindet in den Doppelpunkten $\alpha$, $\beta$, $\gamma$, $\lambda$, $\mu$, $\nu$, $\kappa$, und zwar ebenfalls in den Punkten $\alpha$, $\beta$ von der zweiten Ordnung; ausserdem in den drei Punkten $\kappa_1$, $\kappa_2$, $\kappa_3$ und in drei ferneren Punkten. Der Quotient wird daher nur in fünf Punkten unendlich, und zwar nur von der ersten Ordnung; nämlich in den Punkten $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ und dem Punktepaare $\alpha\beta$; und er verschwindet in dem Doppelpunkte $\kappa$ und drei andern Punkten.

Nun hat der Quotient $\dfrac{\sigma_{\kappa}}{\sigma_{\alpha\beta}}$ für sich die Eigenschaft, dass er nur unendlich wird in dem Punktepaare $(\alpha\beta)$ und nur verschwindet in dem Doppelpunkte $\kappa$; wenn wir also die Formel durch diesen Quotienten dividiren, so erkennen wir, dass der Quotient $\dfrac{\sigma_{\kappa\alpha\beta}}{\sigma_0}$ folgende Eigenschaften hat: \Pg{84}

Erstens. Er ist eine irrationale Function der Verhältnisse von $x$, $y$, $z$, die sich aber an jeder Stelle verhält wie eine rationale, und nur an drei Stellen, nämlich den Punkten $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, von der ersten Ordnung unendlich wird, und an eben so vielen verschwindet.

Zweitens. Das Product dieses Quotienten mit
\[
\frac{\sigma_{\kappa}}                {\sigma_{\alpha\beta}} =
\frac{\sqrt{\smash[b]{H_{\kappa}}}}   {\sqrt{\smash[b]{H_{\alpha\beta}}}} \
\frac{\sqrt{\smash[b]{H'_{\kappa}}}}  {\sqrt{\smash[b]{H'_{\alpha\beta}}}}
\]
ist eine rationale Function.

Durch diese beiden Bedingungen ist der Quotient $\dfrac{\sigma_{\kappa\alpha\beta}}{\sigma_0}$ bis auf einen von $(x,\, y,\, z)$ unabhängigen Factor, oder, wenn wir hinzunehmen, dass der Ausdruck in Bezug auf beide Werthsysteme symmetrisch gebildet sein muss, bis auf einen constanten Factor bestimmt. Wir wollen, um die Art der Irrationalität der $\sigma$-Quotienten kurz bezeichnen zu können, einen besonderen Begriff einführen. Es sei $m$ irgend ein von $0$ verschiedener Index, und $m = ab$ irgend eine der sechs Zerlegungen desselben in zwei ungrade Indices. Wir nennen dann den Quotienten $\dfrac{\sqrt{\smash[b]{H_a}}}{\sqrt{\smash[b]{H_b}}}$ einen zum Index $m$ gehörigen \Example{39}irrationalen Factor, und bezeichnen einen solchen allgemein durch $\eta_m$. Ferner sagen wir: eine Function der Verhältnisse von $x$, $y$, $z$ sei mit dem irrationalen \Example{9}Factor $\eta_m$ behaftet, wenn sie sich darstellen lässt als das Product von $\eta_m$ in eine rationale Function. Bei dieser Fassung des Begriffs der behafteten Functionen ist es offenbar gleichgültig, welchen von den verschiedenen Quotienten $\dfrac{\sqrt{\smash[b]{H_a}}}{\sqrt{\smash[b]{H_b}}}$, bei denen $ab = m$ ist, man für $\eta_m$ nimmt, da nach \Go{\Here-s-2-9}{§~9} das Product und der Quotient zweier verschiedener dieser Grössen eine rationale Function ist. Ferner gilt für diese Functionen offenbar der Satz:

Das Product zweier Functionen, von denen die eine mit dem Factor $\eta_m$, die andere mit dem Factor $\eta_{n}$ behaftet ist, ist eine mit dem Factor $\eta_{mn}$ behaftete Function. Hierbei ist unter dem Factor $\eta_0$ $1$ zu verstehen, also unter einer mit dem Factor $\eta_0$ behafteten eine rationale Function.

Wir können jetzt sagen: Der Quotient $\dfrac{\sigma_{\kappa\lambda\mu}}{\sigma_0}$ ist eine mit dem Factor $\eta_{\kappa\lambda\mu}$ behaftete Function von $x$, $y$, $z$, die nur an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, und zwar von der ersten Ordnung verschwindet. Diese drei Stellen sind definirt als die gemeinsamen Nullpunkte der sieben Functionen $\Omega_{\kappa}$.

\Sect{2-15}{\Pg{85}§~15.}{}{§ 15 [Der Quotient einer ungraden und einer graden σ-Function]}

Es bleibt jetzt noch der Quotient einer graden und einer ungraden $\sigma$-Function zu bestimmen, und zwar genügt es nach dem Vorhergegangenen, einen einzigen dieser Quotienten, z.~B.\ $\dfrac{\sigma_1}{\sigma_0}$, zu kennen. Wir wissen, dass eine lineare Gleichung besteht zwischen den Producten:
\[
\sigma_{\alpha\lambda}\sigma_{\alpha\mu}, \quad
\sigma_{\beta\lambda}\sigma_{\beta\mu}, \quad
\sigma_{\gamma\lambda}\sigma_{\gamma\mu}, \quad
\sigma_{\kappa\lambda}\sigma_{\kappa\mu}.
\]
Vermehrt man in dieser Gleichung die Argumente um dasjenige halbe Periodensystem, welches zu dem Index $\kappa$ gehört, so erhält man eine lineare Gleichung zwischen
\[
\sigma_{\alpha\kappa\lambda}\sigma_{\alpha\kappa\mu}, \quad
\sigma_{\beta\kappa\lambda}\sigma_{\beta\kappa\mu}, \quad
\sigma_{\gamma\kappa\lambda}\sigma_{\gamma\kappa\mu}\text{ und }
\sigma_{\lambda}\sigma_{\mu}.
\]
Dividirt man diese durch $\sigma_0^2$, so ist $\dfrac{\sigma_{\alpha\kappa\lambda}}{\sigma_0}$ eine mit dem Factor $\eta_{\alpha\kappa\lambda}$, $\dfrac{\sigma_{\alpha\kappa\mu}}{\sigma_0}$ eine mit dem Factor $\eta_{\alpha\kappa\mu}$ behaftete Function; beide werden nur unendlich an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, und zwar von der ersten Ordnung. Das Product beider ist also eine mit dem Factor $\eta_{\lambda\mu}$ behaftete Function, welche nur an diesen drei Stellen, und zwar von der zweiten Ordnung unendlich wird. Dasselbe gilt von den beiden folgenden Gliedern. Nun wird durch die aufgestellte Gleichung $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$ dargestellt durch ein lineares Aggregat dieser drei Grössen; also erhalten wir $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$ dargestellt durch eine mit dem Factor $\eta_{\lambda\mu}$ behaftete Function $Q_{\lambda\mu}$, die nur an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, und zwar von der zweiten Ordnung unendlich wird.

Da die Function $Q_{\lambda\mu}$ mit dem Factor $\eta_{\lambda\mu}$ behaftet ist, so muss das Product
\[
\frac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu} =
\frac{\sqrt{\smash[b]{H_{\lambda}}}}{\sqrt{\smash[b]{H_{\mu}}}} \
\frac{\sqrt{\smash[b]{H'_{\lambda}}}}{\sqrt{\smash[b]{H'_{\mu}}}} Q_{\lambda\mu}
\]
eine rationale Function sein. Diese könnte, ausser den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, nur im Doppelpunkte $\mu$ unendlich werden. Da aber $Q_{\lambda\mu} = \dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$, $\dfrac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu}$ also gleich $\dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$ und mithin von dem Index $\mu$ unabhängig ist, so kann dieser Ausdruck im Punkte $\mu$ nicht unendlich werden. Daraus folgt, dass in diesem Doppelpunkte die Function $Q_{\lambda\mu}$ verschwinden muss. Ebenso folgt, dass im Doppelpunkte $\lambda$ der Werth von $Q_{\lambda\mu}$ gleich Null ist. -- Da nun die Function  $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2} = Q_{\lambda\mu}$ eine mit dem Factor $\eta_{\lambda\mu}$ behaftete Function ist, welche in den Doppelpunkten $\lambda$, $\mu$ verschwindet und nur an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ unendlich wird, so muss das Product $\dfrac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu} = \dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$ eine rationale Function sein, die an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ \Pg{86} von der zweiten Ordnung unendlich wird, und im Doppelpunkte $\lambda$ von der zweiten Ordnung verschwindet. Hierdurch ist dieser Quotient bis auf einen von $x$, $y$, $z$ unabhängigen Factor bestimmt; denn wenn zwei Ausdrücke existirten, welche diese Eigenschaften besitzen, so wäre ihr Quotient eine rationale Function von nicht höherem als dem zweiten Grade, und man weiss, dass eine solche Function nicht existiren kann.

Es ist nun leicht, eine Function zu bilden, welche diese Eigenschaften wirklich besitzt. Bilden wir nämlich zunächst den Quotienten
\[
 \frac{F_{\lambda} G_{\alpha\lambda}}{\Omega_{\lambda}},
\]
welcher im Zähler und Nenner von der dritten Dimension ist, so werden Zähler und Nenner gleichzeitig Null an den fünf von $\alpha$ und $\lambda$ verschiedenen Doppelpunkten, und an den Punkten $\lambda_1$, $\lambda_2$, $\lambda_3$, in welchen $F_{\lambda}$ und $\Omega_{\lambda}$ verschwinden. Der Quotient ist daher eine rationale Function fünften Grades, welche unendlich wird an den Stellen $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ und dem Doppelpunkte $\alpha$, und welche verschwindet im Punkte $x'$, $y'$, $z'$ und im Doppelpunkte $\lambda$ (wo $F_{\lambda} = 0$ ist), und ausserdem in dem Punktepaare $\alpha\lambda$ (wo $G_{\alpha\lambda} = 0$ ist). Multipliciren wir diese Function jetzt mit dem irrationalen Factor $\eta_{\lambda}= \dfrac{\sqrt{\smash[b]{H_{\alpha}}}} {\sqrt{\smash[b]{H_{\alpha\lambda}}}}$, so fallen von den Nullpunkten des Nenners der Doppelpunkt $\alpha$, von denen des Zählers das Punktepaar $\alpha\lambda$ fort, und wir erhalten eine mit dem Factor $\eta_{\lambda}$ behaftete Function
\[
 \frac{F_{\lambda} G_{\alpha\lambda} \sqrt{\smash[b]{H_{\alpha}}}}
      {\Omega_{\lambda} \sqrt{\smash[b]{H_{\alpha\lambda}}}},
\]
welche nur in den Punkten $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, und zwar von der ersten Ordnung, unendlich wird, und welche verschwindet in dem Doppelpunkte $\lambda$ und dem Punkte $x'$, $y'$, $z'$. Das Quadrat dieser Function muss nun bis auf einen von $x$, $y$, $z$ unabhängigen Factor mit $\dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$, sie selbst also mit $\dfrac{\sigma_{\lambda}}{\sigma_0}$ übereinstimmen. Wir erhalten demnach
\[
 \frac{\sigma_{\lambda}}{\sigma_0}
= c \, \frac{F_{\lambda} G_{\alpha\lambda} \sqrt{\smash[b]{H_{\alpha}}}}
         {\Omega_{\lambda} \sqrt{\smash[b]{H_{\alpha\lambda}}}},
\]
wo $c$ einen von $xyz$ unabhängigen Factor bedeutet. Offenbar muss der Ausdruck von $\dfrac{\sigma_\lambda}{\sigma_0}$ in Bezug auf $(x',\, y',\, z')$ in derselben Weise gebildet sein; wir können deshalb setzen:
\[
 \frac{\sigma_{\lambda}}{\sigma_0} =
 \frac{1}{k} \
 \frac{F_{\lambda}} {\Omega_{\lambda}} \
 \frac{G_{\alpha\lambda} G_{\alpha\lambda}' \sqrt{\smash[b]{H_{\alpha}}}
   \sqrt{\smash[b]{H'_{\alpha}}}}
   {\sqrt{\smash[b]{H_{\alpha\lambda}}}
   \sqrt{\smash[b]{H'_{\alpha\lambda}}}},
\]
\Pg{87} wo jetzt $k$ eine von $x$, $y$, $z$ und $x'$, $y'$, $z'$ unabhängige Constante bedeutet. Nun ist
\[
G_{\alpha\lambda}G'_{\alpha\lambda} = \chi_{\alpha\lambda}, \quad
\frac{\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H'_{\alpha}}}}
{\sqrt{\smash[b]{H_{\alpha\lambda}}} \sqrt{\smash[b]{H'_{\alpha\lambda}}}} =
\frac{\sigma_{\alpha}}     {\sigma_{\alpha\lambda}};
\]
mithin:
\[
\frac{\sigma_{\lambda}} {\sigma_0} =
\frac{1}{k}\
\frac{F_{\lambda}}     {\Omega_{\lambda}}\
\frac{\chi_{\alpha\lambda}\sigma_{\alpha}}     {\sigma_{\alpha\lambda}}.
\]
Ferner ist
\[
\chi_{\alpha\lambda} =
\frac{\widetilde{\omega}\sigma_{\alpha\lambda}}
{\sigma_{\alpha}\sigma_{\lambda}},
\quad \text{ daher }
\frac{\chi_{\alpha\lambda}\sigma_{\alpha}}
{\sigma_{\alpha\lambda}} =
\frac{\widetilde{\omega}}
{\sigma_{\lambda}};
\]
daher:
\[
\frac{\sigma_{\lambda}}{\sigma_0} =
\frac{1}{k}\ \frac{F_{\lambda}}{\Omega_{\lambda}}\
\frac{\widetilde{\omega}}{\sigma_{\lambda}},
\]
oder:
\[
\sigma_0 = \frac{k\sigma^2_{\lambda}}{\widetilde{\omega}}\
\frac{\Omega_{\lambda}}{F_{\lambda}}.
\]
Es ist aber:
\[
\widetilde{\omega}\sigma^2_{\lambda} = H_{\lambda}H'_{\lambda}, \quad
H_{\lambda}H'_{\lambda}\Omega_{\lambda} = JF_{\lambda};
\]
folglich:
\FA{87-45}\[
\tag{45}
\sigma_0 = \frac{kJ}{\widetilde{\omega}^2}.
\]

Aus dieser Formel geht hervor, dass die Constante $k$ auch von den Indices unabhängig ist.

Wir wollen der Gleichung, welche $\dfrac{\sigma_{\lambda}}{\sigma_0}$ bestimmt, noch eine andere Form geben. Aus \FR{64-25}{(25)} geht nämlich hervor, dass
\[
\frac{G_{\alpha\lambda}\sqrt{\smash[b]{H_{\alpha}}}} {\sqrt{\smash[b]{H_{\alpha\lambda}}}} =
\frac{\sqrt{R}}{\sqrt{\smash[b]{H_{\lambda}}}}, \quad
\frac{G'_{\alpha\lambda}\sqrt{\smash[b]{H'_{\alpha}}}}
{\sqrt{\smash[b]{H'_{\alpha\lambda}}}} =
\frac{\sqrt{R'}}{\sqrt{\smash[b]{H'_{\lambda}}}}
\]
ist. Mithin erhalten wir:
\FA{87-46}\[
\tag{46}
\frac{\sigma_{\lambda}}{\sigma_0} =
\frac{1}{k}\
\frac{F_{\lambda}}{\Omega_{\lambda}}\
\frac{\sqrt{R}\sqrt{R'}} {\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H'_{\lambda}}}}.
\]

\Sect{2-16}{§~16.}{}{§ 16 [Bestimmung der Constanten k²]}

Wir haben im Vorhergehenden gesehen, dass die blosse Kenntniss von der Existenz einer bestimmten Art von $\sigma$-Gleichungen genügt, um den Quotienten einer graden und einer ungraden $\sigma$-Function bis auf einen constanten Factor $k$ zu bestimmen. Soll aber der Werth dieses Factors angegeben werden, so muss diese, oder eine äquivalente Gleichung, wirklich aufgestellt, und mit ihr die nothwendigen Reductionen vorgenommen werden. Es ist von vornherein einzusehen, dass auf diese Weise nicht $k$ selbst, sondern nur das Quadrat dieser Grösse bestimmt werden kann, so dass das Vorzeichen von $k$ unbestimmt bleibt. \Pg{88} Diese Unbestimmtheit liegt in der Natur der Sache; denn da $F_{\lambda}$ eine alternirende, $\Omega_{\lambda}$ dagegen eine symmetrische Function der beiden Werthsysteme $(x,\, y,\, z)$ und $(x',\, y',\, z')$ ist, so zeigt die Formel~\FR{87-46}{(46)}, dass auch $\dfrac{\sigma_{\lambda}}{\sigma_0}$ eine alternirende Function dieser beiden Werthsysteme (und der zu ihnen gehörigen \Example{72}Wurzelgrössen) ist. Deshalb wird, je nachdem wir das eine oder das andere Werthsystem bevorzugen, auch das Vorzeichen von $k$ den einen oder den anderen Werth erhalten. Wir wollen die zur Bestimmung von $k^2$ nothwendige Rechnung nur in ihren Grundzügen angeben, da diese Untersuchung für das weiterhin Folgende ohne Einfluss ist.

Wir erhalten aus der Fundamental-Gleichung~\FR{35-1}{(1)}, dadurch, dass wir $k = \kappa\delta$, $l = \lambda\mu\delta$, $m = \mu\delta$ setzen, folgende Theta-Relation:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
c_{\beta\gamma\mu} c_{\alpha\delta\mu} \, \Theta _{\beta\gamma\kappa} \, \Theta _{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa}c_0 c_{\kappa\lambda\mu} \, \Theta _{\kappa\mu}\, \Theta _{\lambda}.
\]

Daraus folgt, wenn wir die Grössen $\sigma$ einführen und die Coefficienten umformen:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\beta\gamma\lambda} f_{\alpha\delta\lambda} \sigma_{\beta\gamma\kappa} \sigma_{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa} k_0^2 g_{\kappa} g_{\mu} \sigma_{\lambda} \sigma_{\kappa\mu},
\]
wo der Kürze wegen:
\FA{88-A}\[
\tag{A}
  k_0 \text{ für } \frac{lr^2}{c_0} \frac{g}{f}
\]
gesetzt ist. Hieraus folgt:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}\Sic{72}
f_{\beta\gamma\lambda}f_{\alpha\delta\lambda} \omega_{\beta\gamma\kappa}
\omega_{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa}k_0^2 g_{\kappa} g_{\mu} \frac{\sigma_{\kappa}^2}{\sigma_0^2} \chi_{\kappa\mu}.
\]
Wenn wir diese Formel mit $\Omega_{\kappa}^2$ multipliciren, so erhalten wir:
\FA{88-B}\begin{gather*}
\tag{B}
\SumS{\alpha,\beta,\gamma}\left\{
  (-1)^{\beta\gamma \mid \alpha\delta}
  f_{\beta\gamma\lambda} f_{\alpha\delta\lambda}
  \Omega_{\kappa,\beta\gamma}
  \Omega_{\kappa,\alpha\delta} \right\}  \\
= (-1)^{\mu \mid \kappa} \frac{k_0^2}{k^2} g_{\kappa} g_{\mu}
  \frac{RR' F_{\kappa}^2}{H_{\kappa} {H'_{\kappa}}} \chi_{\kappa\mu}.
\end{gather*}
Wir haben nun in dem Ausdruck auf der linken Seite, den wir mit $Q$ bezeichnen wollen, für die Grössen $\Omega$ ihre Werthe nach Formel~\FR{81-44}{(44)}:
\begin{align*}
&{H_{\kappa}}' \Omega_{\kappa,\beta\gamma} = (-1)^{\gamma \mid \beta}
(g_{\beta}H_{\gamma}F'_{\beta\kappa} \overline{M}_{\beta,\gamma\kappa} - g_{\gamma}H_{\beta}F'_{\gamma\kappa} \overline{M}_{\gamma,\beta\kappa}),\\
&{H_{\kappa}}' \Omega_{\kappa,\alpha\delta} = (-1)^{\delta \mid \alpha}
(g_{\alpha}H_{\delta} F'_{\alpha\kappa} \overline{M}_{\alpha,\delta\kappa} - g_{\delta}H_{\alpha}F'_{\delta\kappa} \overline{M}_{\delta,\alpha\kappa})
\end{align*}
einzusetzen. Da die Grössen $\overline{M}$ lineare Functionen von $x$, $y$, $z$ sind, so nimmt hierdurch die Summe folgende Form an:
\begin{gather*}
Q = Q_{\alpha\beta}H_{\alpha}H_{\beta} +
Q_{\alpha\gamma}H_{\alpha}H_{\gamma} +
Q_{\alpha\delta}H_{\alpha}H_{\delta} +
Q_{\beta\gamma}H_{\beta}H_{\gamma} \\
+ Q_{\beta\delta}H_{\beta}H_{\delta} +
Q_{\gamma\delta}H_{\gamma}H_{\delta},
\end{gather*}
oder kürzer:
\FA{88-C}\[
\tag{C}
Q = \SumS{\alpha,\beta,\gamma,\delta}\left\{
Q_{\alpha\beta}H_{\alpha}H_{\beta}\right\},
\]
\Pg{89} wo die Coefficienten $Q_{\alpha\beta}$ quadratische Functionen von $x$, $y$, $z$ sind, die zunächst durch folgende Gleichung definirt werden:
\begin{align*}
({H_{\kappa}}')^2 Q_{\alpha\beta} &=
 (-1)^{\beta\gamma \mid \alpha\delta+\gamma \mid \beta+\delta \mid \alpha}
 g_{\gamma} g_{\delta} f_{\beta\gamma\lambda} f_{\alpha\delta\lambda}
 F_{\gamma\kappa}' F_{\delta\kappa}'
 \overline{M}_{\gamma, \beta\kappa} \overline{M}_{\delta, \alpha\kappa}   \\
&+
 (-1)^{\alpha\gamma \mid \beta\delta+\gamma \mid \alpha+\delta \mid \beta}
 g_{\gamma} g_{\delta} f_{\alpha\gamma\lambda} f_{\beta\delta\lambda}
 F_{\gamma\kappa}' F_{\delta\kappa}'
 \overline{M}_{\gamma, \alpha\kappa} \overline{M}_{\delta, \beta\kappa}.
\end{align*}

Die lineare Function $\overline{M}_{\gamma, \beta\kappa}$ ist nach \Go{\Here-s-2-13}{§~13} durch folgende Formel definirt:
\[
 \overline{M}_{\gamma, \beta\kappa}
 = \SumS{\alpha, \delta} \left\{
 (-1)^{\delta \mid \alpha}
 g_{\delta} f_{\delta\gamma\lambda} f_{\delta\gamma\mu}
 F_{\delta\beta}' G_{\delta\kappa}' {H_{\kappa}}' F_{\alpha\gamma}
 \right\}.
\]
Wir führen nun zur Abkürzung, indem wir die Indices $\kappa$, $\lambda$, $\mu$ als fest, $\alpha$, $\beta$, $\gamma$, $\delta$ dagegen als unter einander vertauschbar annehmen, folgende Bezeichnungen ein:
\begin{align*}
\frac{g_{\beta} g_{\delta} F_{\alpha\gamma}}
     {f_{\alpha\gamma\lambda} f_{\alpha\gamma\mu}}
F_{\beta\delta}' G_{\beta\kappa}' G_{\delta\kappa}'
 = p_{\alpha\gamma},\\
f_{\alpha\beta\lambda} f_{\alpha\gamma\lambda} f_{\alpha\delta\lambda}
f_{\beta\gamma\lambda} f_{\beta\delta\lambda} f_{\gamma\delta\lambda}
 = c.
\end{align*}
Alsdann ist:
\[
\overline{M}_{\gamma, \beta\kappa}
 = (-1)^{\delta \mid \alpha} \,
\frac{f_{\alpha\gamma\lambda} f_{\alpha\gamma\mu}
       f_{\delta\gamma\lambda} f_{\delta\gamma\mu} H'\Sic{73}}
     {g_{\beta} G_{\beta\kappa}'}
(p_{\alpha\gamma} - p_{\delta\gamma});
\]
daher:
\begin{align*}
 Q_{\alpha\beta} = \frac{c g_{\gamma} g_{\delta}
               f_{\gamma\delta\lambda} f_{\gamma\delta\mu}^2
               F_{\gamma\kappa}' F_{\delta\kappa}'}
              {f_{\alpha\beta\lambda} g_{\alpha} g_{\beta}
               G_{\alpha\kappa}' G_{\beta\kappa}'}
& \left\{  (-1)^{\beta\gamma \mid \alpha\delta}
        f_{\gamma\alpha\mu} f_{\beta\delta\mu}
        (p_{\gamma\alpha} - p_{\gamma\delta})
        (p_{\beta\delta} - p_{\gamma\delta})\right.   \\
& \left. +\, (-1)^{\gamma\alpha \mid \beta\delta}
        f_{\beta\gamma\mu} f_{\alpha\delta\mu}
        (p_{\beta\gamma} - p_{\gamma\delta})
        (p_{\alpha\delta} - p_{\gamma\delta}) \right\}.
\end{align*}

Der Ausdruck in der Klammer lässt sich mit Hülfe der Parametergleichung
\[
 \SumS{\alpha, \beta, \gamma}
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu} \right\} = 0
\]
umformen in folgenden:
\begin{align*}
 (-1)^{\alpha\beta \mid \gamma\delta}
&\left[ -\SumS{\alpha, \beta, \gamma}
  \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           p_{\beta\gamma} p_{\alpha\delta}  \right\} \right.  \\
 &+  \left. p_{\gamma\delta} \SumS{\alpha, \beta, \gamma}
  \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           (p_{\beta\gamma} + p_{\alpha\delta})  \right\}  \right].
\end{align*}
Nun ist, wenn wir für die Grössen $p$ ihre Werthe wieder einführen,
\begin{align*}
c \SumS{\alpha, \beta, \gamma}
  & \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           p_{\beta\gamma} p_{\alpha\delta}  \right\}  \\
= g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
 G_{\alpha\kappa}' G_{\beta\kappa}'
 G_{\gamma\kappa}'& G_{\delta\kappa}'
\SumS{\alpha, \beta, \gamma}
\left\{  (-1)^{\beta\gamma \mid \alpha\delta}
  f_{\gamma\alpha\lambda} f_{\beta\delta\lambda}
  f_{\alpha\beta\lambda}  f_{\gamma\delta\lambda}
  F_{\beta\gamma} F_{\alpha\delta} F_{\beta\gamma}' F_{\alpha\delta}'
\right\}.
\end{align*}
Dies ist aber, der Formel~\FR{45-7}{(7, B)} des \Go{\Here-s-2-4}{§~4} zufolge:
\[
 = g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
  G_{\alpha\kappa}' G_{\beta\kappa}'
  G_{\gamma\kappa}' G_{\delta\kappa}'
  g_{\kappa}^2 g_{\mu}^2 \chi_{\kappa\mu}.
\]
Ferner ist: \Pg{90}
\begin{align*}
c\ \SumS{\alpha, \beta, \gamma}& \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu}
 (p_{\beta\gamma} + p_{\alpha\delta})   \right\}   \\
= c \SumS{\alpha, \beta, \gamma, \delta}&
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu} p_{\beta\gamma} \right\}   \\
= c \SumS{\alpha, \beta, \gamma, \delta}&
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 \frac{F_{\beta\gamma}}{f_{\beta\gamma\lambda}} g_{\alpha} g\Sic{74}
 G_{\alpha\kappa}' G_{\delta\kappa}'
 f_{\alpha\delta\mu} F_{\alpha\delta}'
 \right\}.
\end{align*}
Diese lineare Function von $x$, $y$, $z$, welche in Bezug auf die Indices $\alpha$, $\beta$, $\gamma$, $\delta$ symmetrisch ist, bezeichnen wir durch $F(x,\, y,\, z)$. Endlich ist, da wir
\[
 F_{\gamma\delta} \text{ durch }
 \frac{H_{\gamma} H_{\delta} G_{\gamma\delta}}{R}
\]
ersetzen können:
\[
 p_{\gamma\delta} =
 \frac{g_{\alpha} g_{\beta} H_{\gamma} H_{\delta} G_{\gamma\delta}}
      {f_{\gamma\delta\lambda} f_{\gamma\delta\mu} R}
 F_{\alpha\beta}' G_{\alpha\kappa}' G_{\beta\kappa}'.
\]
Dadurch erhalten wir $Q_{\alpha\beta}$ in folgender Form dargestellt:
\begin{align*}
Q_{\alpha\beta} &= - (-1)^{\alpha\beta \mid \gamma\delta}
 \frac{g_{\gamma}^2 g_{\delta}^2
       f_{\gamma\delta\lambda}   f_{\gamma\delta\mu}^2}
      {f_{\alpha\beta\lambda}}
 H_{\gamma\kappa}' H_{\delta\kappa}' g_{\kappa}^2 g_{\mu}^2
 \chi_{\kappa\mu}   \\
&\quad + (-1)^{\alpha\beta \mid \gamma\delta} g_{\gamma} g_{\delta}
 \frac{f_{\gamma\delta\mu}}{f_{\alpha\beta\lambda}}
 F_{\alpha\beta}' F_{\gamma\kappa}' F_{\delta\kappa}' G_{\gamma\delta}
 \frac{H_{\gamma} H_{\delta}}{R} F(x,\, y,\, z).
\end{align*}
Bilden wir jetzt die Summe $Q = \sum (Q_{\alpha\beta} H_{\alpha} H_{\beta})$, so ergiebt sich:
\[
 Q = - g_{\kappa}^2 g_{\mu}^2 \chi_{\kappa\mu} H(x,\, y,\, z)
  + \frac{H_{\alpha} H_{\beta} H_{\gamma} H_{\delta}}{R}
    F(x,\, y,\, z) G(x,\, y,\, z),
\]
wo:
\begin{align*}
F(x,\, y,\, z) = c \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\beta\gamma \mid \alpha\delta}
 \frac{F_{\beta\gamma}}{f_{\beta\gamma\lambda}}
 g_{\alpha} g_{\delta} G'_{\alpha\kappa} G'_{\delta\kappa}
 f_{\alpha\delta\mu} F'_{\alpha\delta}  \right\},   \\
G(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\alpha\beta \mid \gamma\delta}
 g_{\gamma} g_{\delta} F'_{\gamma\kappa} F'_{\delta\kappa}
 f_{\gamma\delta\mu} G_{\gamma\delta}
 \frac{F'_{\alpha\beta}}{f_{\alpha\beta\lambda}} \right\}, \\
H(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\alpha\beta \mid \gamma\delta}
\frac{g_{\gamma}^2 g_{\delta}^2
      f_{\gamma\delta\lambda} f_{\gamma\delta\mu}^2
      H'_{\gamma\kappa} H'_{\delta\kappa} H_{\alpha} H_{\beta}}
     {f_{\alpha\beta\lambda}} \right\}
\end{align*}
ist. Alle drei Ausdrücke sind sechsgliedrige Summen, und zwar aus einem Gliede symmetrisch gebildet durch Vertauschung der Indices $\alpha$, $\beta$, $\gamma$, $\delta$. Die beiden ersten lassen sich auf bekannte Functionen zurückführen, nämlich
\begin{align*}
F(x,\, y,\, z) \text{ auf }
 \frac{g_{\kappa} g_{\mu} G'_{\kappa\mu}}
      {H'_{\kappa}} \overline{M}_{\lambda,\, \kappa\mu},   \\
G(x,\, y,\, z) \text{ auf }
 \frac{g_{\kappa} g_{\mu} F_{\kappa\mu}}
      {c H'_{\mu}} \overline{M}_{\lambda,\, \kappa\mu}.
\end{align*}

Die Richtigkeit dieser Umformungen wird am einfachsten dadurch erkannt, dass man die Identität für eine genügende Anzahl specieller Werthsysteme nachweist. -- Dies angenommen, wird der Ausdruck von $Q$ folgender: \Pg{91}
\[
Q=-g_\kappa^2g_\mu^2 \chi_{\kappa\mu} H(x,\, y,\, z) +
 \frac{g^2_\kappa g^2_\mu F_{\kappa\mu} G'_{\kappa\mu}}{c H'_\kappa H'_\mu}\
 \frac{H_\alpha H_\beta H_\gamma H_\delta}{R}
 (\overline{M}_{\lambda,\kappa\mu})^2.
\]
Nun können wir
\[
F_{\kappa\mu} \text{ durch } \frac{H_\kappa H_\mu G_{\kappa\mu}}{R},
\]
\[
\frac{H_\kappa H_\mu H_\alpha H_\beta H_\gamma H_\delta}{R^2}
  \text{ durch } \frac{R}{H_\lambda},
\]
\[
G_{\kappa\mu} G'_{\kappa\mu} \text{ durch } \chi_{\kappa\mu}
\]
ersetzen. Dann ergiebt sich:
\[
Q=g^2_\kappa g^2_\mu \chi_{\kappa\mu} \left(
-H(x,\, y,\, z)+\frac{R(\overline{M}_{\lambda,\kappa\mu})^2}{cH_\lambda H'_\kappa H'_\mu}
 \right).
\]

Es ist jetzt das Quadrat der linearen Function
\[
\overline{M}_{\lambda,\kappa\mu} =
  \SumS{\alpha,\beta}
\left\{ (-1)^{\beta\mid \alpha} g_\beta f_{\beta\gamma\lambda}
 f_{\beta\delta\lambda}
 F'_{\beta\mu} G'_{\beta\kappa} H'_\kappa F_{\alpha\lambda} \right\}
\]
zu bilden. Haben wir irgend eine im Punkte $\lambda$ verschwindende lineare Function von $x,\, y,\, z$, welche auf die Form $aF_{\alpha\lambda} + bF_{\beta\lambda}$ gebracht ist, so lässt sich ihr Quadrat in der Form $AF^2_{\alpha\lambda} + B F^2_{\beta\lambda} + C F^2_{\gamma\lambda}$ darstellen. Da
\[
\SumS{\alpha,\beta,\gamma}
 \left\{ (-1)^{\beta\gamma\mid \alpha}f_{\beta\gamma\lambda} F_{\alpha\lambda}
 \right\} = 0
 \]
ist, so ist
\[f^2_{\alpha\beta\lambda} F^2_{\gamma\lambda} =
  f^2_{\beta\gamma\lambda} F^2_{\alpha\lambda} +
  f^2_{\gamma\alpha\lambda} F^2_{\beta\lambda}-
  2(-1)^{\alpha\beta\mid \gamma} f_{\beta\gamma\lambda} f_{\gamma\alpha\lambda}
  F_{\alpha\lambda} F_{\beta\lambda};
\]
daher muss
\[
2ab=-2(-1)^{\alpha\beta\mid \gamma}
  \frac{f_{\alpha\gamma\lambda}
  f_{\beta\gamma\lambda}}{f^2_{\alpha\beta\lambda}}\, C
  \]
sein. Demgemäss muss, wenn wir den Ausdruck $(\overline{M}_{\lambda,\kappa\mu})^2$ auf die Form $AF^2_{\alpha\lambda} + B F^2_{\beta\lambda} + C F^2_{\gamma\lambda}$ bringen, der Coefficient von $F^2_{\gamma\lambda}$
\[
C=(-1)^{\alpha\beta\mid \gamma}
g_\alpha g_\beta f^2_{\alpha\beta\lambda}
f_{\alpha\delta\lambda} f_{\beta\delta\lambda}
F'_{\alpha\mu} F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa}
(H'_{\kappa})^2
\]
sein. Demnach erhalten wir
\[
\frac{1}{c}\,(\overline{M}_{\lambda,\kappa\mu})^2 =
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\alpha\beta \mid \gamma}
\frac{g_\alpha g_\beta f_{\alpha\beta\lambda} F'_{\alpha\mu} F'_{\beta\mu}
G'_{\alpha\kappa} G'_{\beta\kappa} (H'_\kappa)^2(F_{\gamma\lambda})^2}
{f_{\gamma\alpha\lambda} f_{\gamma\beta\lambda} f_{\gamma\delta\lambda}}
\right\}.
\]
Nun ist $F^2_{\gamma\lambda}=\dfrac{H_\gamma H_\lambda H_{\gamma\lambda}}{R}$. Setzen wir dies ein, so erhalten wir den Quotienten
\[
\frac{R(\overline{M}_{\lambda,\kappa\mu})^2}
     {c H_\lambda H'_\kappa H'_\mu}
= H'(x,\, y,\, z)
\]
dargestellt in der Form einer Function zweiter Ordnung der Grössen $H$, $\overline{H}$, $\overline{\overline{H}}$:
\[
H'(x,\, y,\, z)
= \SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\alpha\beta \mid \gamma}
\frac{g_\alpha g_\beta f_{\alpha\beta\lambda} F'_{\alpha\mu}
      F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa} H'_\kappa}
     {f_{\gamma\alpha\lambda} f_{\gamma\beta\lambda}
      f_{\gamma\delta\lambda} H'_\mu}
H_\gamma H_{\gamma\lambda}  \right\}.
\]
\Pg{92} Um die Form dieser Function mit der von $H(x,\, y,\, z)$ in Uebereinstimmung zu bringen, drücken wir $H_{\gamma\lambda}$ als lineare Function von $H_{\delta}$, $H_{\alpha}$, $H_{\beta}$, $H_{\alpha\lambda}$ als Function von $H_{\delta}$, $H_{\beta}$, $H_{\gamma}$, $H_{\beta\lambda}$ durch $H_{\delta}$, $H_{\gamma}$, $H_{\alpha}$ aus. Dann nimmt $H'(x,\, y,\, z)$ diese Form an:
\[
H'(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta} (h_{\alpha\beta}H_{\alpha}H\Sic{75}),
\]
wo der sechsgliedrige Summen-Ausdruck auf der rechten Seite nothwendig in Bezug auf die Indices $\alpha$, $\beta$, $\gamma$, $\delta$ symmetrisch gebildet sein muss. Nun kann das Glied $h_{\gamma\delta}H_{\gamma}H_{\delta}$ nur aus $H_{\gamma}H_{\gamma\lambda}$ hervorgehen; und zwar muss der Coefficient $h_{\gamma\delta}$ gleich dem Producte des Coefficienten von $H_{\gamma}H_{\gamma\lambda}$ in $H'(x,\, y,\, z)$ mit dem Coefficienten $c_1$ in der linearen Function $H_{\gamma\lambda} = c_1 H_{\delta} + c_2 H_{\alpha} + c_3 H_{\beta}$ sein. Es ist aber nach \FR{60-21}{(21)} dieser Coefficient
\[
c_1 = (-1)^{\alpha\beta\mid \delta} g_{\alpha} g_{\beta} f_{\alpha\gamma\lambda}
f_{\beta\gamma\lambda} f_{\alpha\beta\kappa} f_{\alpha\beta\mu};
\]
daher ist
\[
h_{\gamma\delta} = (-1)^{\alpha\beta\mid \gamma\delta} \frac{g^2_{\alpha} g^2_{\beta}
f_{\alpha\beta\lambda} f_{\alpha\beta\kappa} f_{\alpha\beta\mu} F'_{\alpha\mu}
F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa} H'_{\kappa}}{f_{\gamma\delta\lambda} H'_{\mu}}.
\]
Mithin erhalten wir:
\begin{gather*}
Q = g^2_{\kappa} g^2_{\mu} \chi_{\kappa\mu} (H'(x,\, y,\, z) - H(x,\, y,\, z)), \\
H'(x,\, y,\, z) \\
= \SumS{\alpha,\beta,\gamma,\delta} \left\{(-1)^{\alpha\beta\mid \gamma\delta}
\frac{g^2_{\gamma} g^2_{\delta} f_{\gamma\delta\kappa} f_{\gamma\delta\lambda}
f_{\gamma\delta\mu} F'_{\gamma\mu} F'_{\delta\mu} G'_{\gamma\kappa} G_{\delta\kappa}\Sic{76}
H'_{\kappa} H_{\alpha} H_{\beta}}{f_{\alpha\beta\lambda} H'_{\mu}}\right\},\\
H(x,\, y,\, z) = \SumS{\alpha,\beta,\gamma,\delta} \left\{(-1)^{\alpha\beta\mid \gamma\delta}
\frac{g^2_{\gamma} g^2_{\delta} f_{\gamma\delta\lambda} f^2_{\gamma\delta\mu}
F'_{\gamma\kappa} F'_{\delta\kappa} G'_{\gamma\kappa} G'_{\delta\kappa} H_{\alpha}
H_{\beta}}{f_{\alpha\beta\lambda}} \right\}.
\end{gather*}
Wenn wir nun die Differenz bilden, so ist
\[
\frac{f_{\gamma\delta\kappa} F'_{\gamma\mu} F'_{\delta\mu} H'_{\kappa}}{H'_{\mu}}
- f_{\gamma\delta\mu} F'_{\gamma\kappa} F'_{\delta\kappa}
= \frac{H'_{\gamma} H'_{\kappa}}{R'} (f_{\gamma\delta\kappa} F'_{\delta\mu}
G'_{\gamma\mu} - f_{\gamma\delta\mu} F'_{\delta\kappa} G'_{\gamma\kappa}),
\]
da $R' F'_{\gamma\mu} = H'_{\gamma} H'_{\mu} G'_{\gamma\mu}$, $R' F'_{\gamma\kappa} = H'_{\gamma} H'_{\kappa} G'_{\gamma\kappa}$ ist. Nach Formel~\FR{53-g}{(9)}\Sic{77} des \Go{\Here-s-2-5}{§~5} ist aber
\[
\frac{H'_{\gamma} H'_{\kappa}}{R'} (f_{\gamma\delta\kappa} F'_{\delta\mu} G'_{\gamma\mu}
- f_{\gamma\delta\mu} F'_{\delta\kappa} G'_{\gamma\kappa})
= (-1)^{\kappa\mid \mu} g_{\alpha} g_{\beta} g_{\gamma}\Sic{78} f_{\alpha\beta\lambda}
\frac{H'_{\gamma} H'_{\delta} H'_{\kappa}}{R'}.
\]
Folglich erhalten wir:
\begin{gather*}
H'(x,\, y,\, z) - H(x,\, y,\, z) \\
= \frac{(-1)^{\kappa\mid \mu}}{R'} \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\alpha\beta\mid \gamma\delta} g_{\alpha} g_{\beta} g^2_{\gamma}
g^2_{\delta} g_{\lambda} f_{\gamma\delta\lambda} f_{\gamma\delta\mu} G'_{\gamma\kappa}
G'_{\delta\kappa} H'_{\gamma} H'_{\delta} H'_{\kappa} H_{\alpha} H_{\beta} \right\},
\end{gather*}
oder, wenn wir
\[
G'_{\gamma\kappa} G'_{\delta\kappa} \text{ durch }
\frac{R'^2 F'_{\gamma\kappa} F'_{\delta\kappa}}{H'_{\gamma}
H'_{\delta} H'^2_{\kappa}}
\]
ersetzen:
\begin{gather*}
H'(x,\, y,\, z) - H(x,\, y,\, z) \\
= (-1)^{\kappa\mid \mu} \frac{gR'}{g_{\kappa} g_{\mu} H'_{\kappa}}
\SumS{\alpha,\beta,\gamma,\delta} \left\{ (-1)^{\alpha\beta\mid \gamma\delta}
g_{\gamma} g_{\delta} f_{\gamma\delta\lambda} f_{\gamma\delta\mu} F'_{\gamma\kappa}
F'_{\delta\kappa} H_{\alpha} H_{\beta} \right\}.
\end{gather*}
\Pg{93} Den Summen-Ausdruck, welcher hier als Factor der rechten Seite der Gleichung auftritt, betrachten wir als abhängig von $x'$, $y'$, $z'$ und bezeichnen ihn durch $\phi(x',\, y'$, $z')$. Diese Grösse ist dann eine quadratische Function, die im Punkte $\kappa$ von der zweiten Ordnung verschwindet. Setzen wir $(x',\, y',\, z') = (a_{\alpha},\, b\Sic{79},\, c_{\alpha})$, so reducirt sich die Summe auf folgende:
\[
\phi(a_{\alpha}, b_{\alpha}, c_{\alpha})
 = H_{\alpha} \SumS{\beta, \gamma, \delta} \left\{
 (-1)^{\beta \mid \gamma\delta} g_{\gamma} g_{\delta}
 f_{\gamma\delta\lambda} f_{\gamma\delta\mu}
 f_{\gamma\kappa\alpha} f_{\delta\kappa\alpha} H_{\beta} \right\}.
\]
Dies ist aber, der Gleichung~\FR{60-21}{(21)} zufolge, nichts anderes als $H_{\alpha} H_{\alpha\kappa}$, und da
\[
 H_{\alpha} H_{\alpha\kappa}
 = \frac{R F_{\alpha\kappa}^2}{H_{\kappa}}
\]
ist, so ergiebt sich:
\[
 \phi(a_{\alpha}, b_{\alpha}, c_{\alpha})
 = \frac{R F_{\alpha\kappa}^2}{H_{\kappa}}.
\]
Nun ist
\[
(-1)^{\alpha \mid \kappa} F_{\alpha\kappa} =
\begin{vmatrix}
  x          & y          & z            \\
  a_{\alpha} & b_{\alpha} & c_{\alpha}   \\
  a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix}, \qquad     F_{\kappa} =
\begin{vmatrix}
  x          & y          & z           \\
  x'         & y'         & z'          \\
  a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix};
\]
es ist also $(-1)^{\alpha \mid \kappa} F_{\alpha\kappa}$ der Werth, den die Function $F_{\kappa}$ annimmt, wenn $(x',\, y',\, z') = (a_{\alpha},$ $b_{\alpha},\, c_{\alpha})$ gesetzt wird. Daraus folgt, dass im Punkte $\alpha$
\[
 \phi(x',\, y',\, z') = \frac{R F_{\kappa}^2}{H_{\kappa}}
\]
ist. Diese Gleichung muss nun identisch, für alle Werthe von $ (x',\, y',\, z')$ gelten. Denn da sie besteht für den Punkt $\alpha$, so muss sie, der Symmetrie wegen, auch für die Punkte $\beta$, $\gamma$, $\delta$ gelten; ferner wird sowohl $\phi(x',\, y',\, z')$, als auch $F_{\kappa}^2$ im Punkte $\kappa$ von der zweiten Ordnung Null; und da beide Seiten dieser Gleichung homogene quadratische Functionen von $x'$, $y'$, $z'$ sind, so muss sie eine Identität sein. Wir erhalten also:
\[
H'(x,\, y,\, z) - H(x,\, y,\, z)
 = (-1)^{\kappa \mid \mu}
 \frac{g R R' F_{\kappa}^2}
      {g_{\kappa} g_{\mu} H_{\kappa} H'_{\kappa}},
\]
und somit:
\[
Q = (-1)^{\kappa \mid \mu} g g_{\kappa} g_{\mu} \chi_{\kappa\mu}
    \frac{R R' F_{\kappa}^2}{H_{\kappa} H'_{\kappa}}.
\]
Hiermit ist die Reduction der linken Seite der Gleichung~\FR{88-B}{(B)} vollendet, und es ergiebt sich der Werth des Verhältnisses:
\[
 \frac{k_0^2}{k^2} = -g.
\]
Daraus folgt, nach \FR{88-A}{(A)}:
\FA{93-47}\[
\tag{47}
 k^2 = - \frac{l^2 r^4}{c_0^2}\, \frac{g}{f^2}.
\]

\Sect{2-17}{\Pg{94}§~17.}{}{§ 17 [Darstellung der Argumente durch Integrale erster Gattung]}

Es bleibt nun noch übrig, die Argumente $u$, $u'$, $u''$ selbst als Functionen der beiden Werthsysteme $(x$, $y$, $z)$ und $(x',\, y',\, z')$ darzustellen. Dadurch wird dann auch, mittelbar, die Beziehung festgestellt, in welche die Argumente zu einander durch die im \Go{\Here-s-2-5}{§~5} willkürlich angenommene Gleichung zwischen den Grössen $L$ gesetzt sind. Wir gehen von einer Differentialgleichung aus, die wir aus dem Additionstheorem ableiten.

Wir setzen in dem allgemeinen Additionstheorem (Gleichung~\FR{23-39}{(39)} des ersten Theils) die Grössen $v$ und $w$ einander gleich, und führen das Doppelte dieser Grössen ein, also
\[
v=w=\tfrac{1}{2}a, \quad v' = w' =
\tfrac{1}{2}a', \quad v'' =
w''= \tfrac{1}{2}a'';
\]
ferner ersetzen wir
\[
u \text{ durch }u + \tfrac{1}{2}a, \quad
u' \text{ durch }u' + \tfrac{1}{2}a', \quad
u'' \text{ durch }u'' + \tfrac{1}{2}a''.
\]
Dann geht diese Gleichung über in folgende:
\begin{align*}
&c_0\, \Theta (a\cdots)_{kl}\, \Theta (u+a\cdots)_{km}\, \Theta (u\cdots)_{lm}\\
= \sum^{7}_{\alpha=0}[&(-1)^{(k\alpha,l\alpha,m\alpha)}
c_{m\alpha}\, \Theta (a\cdots)_{klm\alpha}\, \Theta (u+a\cdots)_{k\alpha}\, \Theta (u\cdots)_{l\alpha}].
\end{align*}

Jetzt geben wir den Indices $k$, $l$, $m$ bestimmte Werthe, nämlich $k$ den Werth $0$, $l$ den Werth $\kappa$ und $m$ den Werth $\kappa\lambda\mu$. Dann folgt:
\begin{align*}
&c_0\, \Theta (a\cdots)_{\kappa}\, \Theta (u+a\cdots)_{\kappa\lambda\mu}\, \Theta (u\cdots)_{\lambda\mu}\\
= \sum^{7}_{\alpha=0}[&(-1)^{(\alpha,\kappa\alpha,\kappa\lambda\mu\alpha)}
c_{\alpha\kappa\lambda\mu}\, \Theta (a\cdots)_{\alpha\lambda\mu}\,
\, \Theta (u+a\cdots)_{\alpha}\, \Theta (u\cdots)_{\alpha\kappa}].
\end{align*}
In dieser Summe verschwinden diejenigen Glieder, die den Indices $\alpha= \kappa,\, \lambda,\, \mu$ entsprechen. Für $\alpha = 0$ wird
\[
(\alpha,\, \kappa\alpha,\, \kappa\lambda\mu\alpha) = (0,\, \kappa,\, \kappa\lambda\mu)\equiv 0\bmod 2.
\]
Verstehen wir dagegen unter $\alpha$, $\beta$, $\gamma$, $\delta$ die vier von $\kappa$, $\lambda$, $\mu$ verschiedenen primitiven Indices, so ist
\begin{align*}
(\alpha,\, &\kappa\alpha,\, \kappa\lambda\mu\alpha)
= (\kappa\lambda\mu\beta\gamma\delta,\, \kappa\alpha,\, \kappa\lambda\mu\alpha)\\
&\equiv \kappa\alpha\mid\alpha + \alpha\mid\kappa\alpha + \alpha\mid\kappa\lambda\mu\alpha;
\end{align*}
und dies ist $\equiv \alpha\mid\kappa\lambda\mu$, oder, was dasselbe ist, $\equiv \beta\gamma\delta\mid\alpha$. Demnach ergiebt sich:
\begin{gather*}
c_0\, \Theta (a\cdots)_{\kappa}\, \Theta (u+a\cdots)_{\kappa\lambda\mu}\, \Theta (u\cdots)_{\lambda\mu} -
c_{\kappa\lambda\mu}\, \Theta (a\cdots)_{\lambda\mu}\, \Theta (u+a\cdots)_0\, \Theta (u\cdots)_{\kappa}\\
= \SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}c_{\beta\gamma\delta}\, \Theta (a\cdots)_{\alpha\lambda\mu}\,
\, \Theta (u+a\cdots)_{\alpha}\, \Theta (u\cdots)_{\alpha\kappa}\right\}.
\end{gather*}
Wenn wir in diese Gleichung für die Grössen $a,\, a',\, a''$ die Differentiale der Argumente: $du,\, du',\, du''$ einsetzen, so erhalten wir folgende Differentialgleichung: \Pg{95}
\begin{align*}
 &c_0 \, \Theta _{\lambda\mu} \, \Theta _{\kappa\lambda\mu} du_{\kappa}
 - c_{\kappa\lambda\mu} \, \Theta _{\kappa} \, \Theta _0 du_{\lambda\mu}   \\
= &\SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 c_{\beta\gamma\delta} c_{\alpha\lambda\mu}
 \, \Theta _{\alpha\kappa} d\, \Theta _{\alpha} \right\}.
\end{align*}
In dieser Formel wollen wir die Theta-Functionen durch die entsprechenden $\sigma$, und ebenso die Anfangsglieder $u_{\lambda\mu}$ und $u_{\kappa}$ der Functionen $\Theta _{\lambda\mu}$ und $\Theta _{\kappa}$ ersetzen durch $l_{\lambda\mu} v_{\lambda\mu}$ und $l_{\kappa} v_{\kappa}$, wo $v_{\lambda\mu}$ und $v_{\kappa}$ die im ersten Theil eingeführten Anfangsglieder der entsprechenden $\sigma$-Functionen sind. Dadurch nimmt die aufgestellte Gleichung folgende Form an:
\[
 \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu} dv_{\kappa}
 - \sigma_{\kappa} \sigma_0 dv_{\lambda\mu}
= \SumS{\alpha, \beta, \gamma, \delta}     \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 \frac{e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
       l_{\alpha\kappa} l_{\alpha}}
      {e_{\kappa\lambda\mu} l_{\lambda\mu} l_{\kappa}}
 \sigma_{\alpha\kappa} d\sigma_{\alpha}           \right\}.
\]

Der Nenner des Ausdrucks
\[
 \frac{e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
       l_{\alpha\kappa} l_{\alpha}}
      {e_{\kappa\lambda\mu} l_{\lambda\mu} l_{\kappa}}
\]
ist, da nach Gleichung~\FR{30-68}{(68)} und \FR{34-79}{(79)} des ersten Theils
\begin{gather*}
 e_{\kappa\lambda\mu}
= \frac{e e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
       {r e_{\kappa} e_{\lambda} e_{\mu}
          l_{\kappa} l_{\lambda} l_{\mu} f_{\kappa\lambda\mu}},  \\
 l_{\lambda\mu}
= \frac{f g_{\lambda} g_{\mu}}
       {r g^2 l_{\lambda} l_{\mu} e_{\lambda\mu}}
\end{gather*}
ist, gleich:
\[
 \frac{e f g_{\lambda} g_{\mu} e_{\kappa\lambda} e_{\kappa\mu}}
      {r^2 g^2 e_{\kappa} e_{\lambda} l_{\lambda}^2
               e_{\mu} l_{\mu}^2 f_{\kappa\lambda\mu}},
\]
und dies ist, der Gleichung~\FR{30-69}{(69)} zufolge:
\[
 = \frac{e f e_{\kappa\lambda} e_{\kappa\mu}}
        {r^{10} l^4 g^2 e_{\kappa} f_{\kappa\lambda\mu}}.
\]

Der Zähler dagegen ist schon in \Go{\Here-s-2-2}{§~2} umgestaltet und hat dort folgende Form erhalten:
\[
 \frac{e^2 g^7 g_{\kappa} e_{\kappa\lambda} e_{\kappa\mu}}
      {r^3 l f^6 e_{\kappa} g_{\lambda} g_{\mu}}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
 f_{\beta\gamma\kappa}.
\]
Wenn wir also den Quotienten bilden, so erhalten wir folgendes:
\[
 \frac{e g^9 r^7 l^3 g_{\kappa}
       f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
       f_{\beta\gamma\kappa} f_{\kappa\lambda\mu}}
      {f^7 g_{\lambda} g_{\mu}}.
\]
Nun ist nach \FR{31-71}{(71)} und \FR{31-72}{(72)}:
\[
 e = - \frac{f^4}{g^5}, \qquad l^3 r^7 = \frac{f^3}{g^4};
\]
daher:
\[
 \frac{e g^9 r^7 l^3}{f^7} = -1.
\]
Demnach erhalten wir:
\[
 \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu} dv_{\kappa}
 - \sigma_{\kappa} \sigma_0 dv_{\lambda\mu}
= - \frac{g_{\kappa} f_{\kappa\lambda\mu}}{g_{\lambda} g_{\mu}}
 \SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
 \sigma_{\alpha\kappa} d\sigma_{\alpha}      \right\}.
\]
\Pg{96} Multipliciren wir diese Gleichung mit $\sigma_\kappa$, so wird
\begin{align*}
\sigma_\kappa \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu}
&= \frac{\sigma_0 \sigma_{\lambda\mu}}{\sigma_\lambda \sigma_\mu}\,
   \omega_{\kappa\lambda\mu}
 = \frac{\sigma_0}{\widetilde{\omega}}\chi_{\lambda\mu} \omega_{\kappa\lambda\mu}, \\
\sigma_\kappa^{2} \sigma_0
&= \frac{\sigma_0}{\widetilde{\omega}} \psi_\kappa, \\
\sigma_\kappa \sigma_{\alpha\kappa} d\sigma_\alpha
&= \phi_{\alpha\kappa} d \log \sigma_\alpha.
\end{align*}
Nun ist aber, da $\widetilde{\omega} \sigma_\alpha^{2} = \psi_\alpha$ ist,
\[
2\, d\log\sigma_\alpha + d \log\widetilde{\omega} = d\log\psi_\alpha;
\]
folglich
\[
\sigma_\kappa \sigma_{\alpha\kappa} d\sigma_\alpha =
\tfrac{1}{2}\psi_{\alpha\kappa}\Sic{80}\, d\log\psi_\alpha -
\tfrac{1}{2}\phi_{\alpha\kappa}\, d\log\widetilde{\omega}.
\]
Setzen wir dies in die Gleichung ein, so fällt der mit $ d \log\widetilde{\omega}$ multiplicirte Ausdruck fort, da nach \Go{\Here-s-2-2}{§~2}:
\[
S\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}
\right\}=0
\]
ist, und wir erhalten:
\FA{96-48}\begin{gather*}
\tag{48}
\frac{\sigma_0}{\widetilde{\omega}}
(\chi_{\lambda\mu}\omega_{\kappa\lambda\mu}\, d v_\kappa -
\psi_\kappa\, d v_{\lambda\mu} ) \\
 = -\frac{g_\kappa f_{\kappa\lambda\mu}}{2g_\lambda g_\mu}
\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\, d\log\psi_\alpha
\right\}.
\end{gather*}
Diese Formel wird zur Darstellung der Differentiale $dv_\kappa$ und $dv_{\lambda\mu}$ führen. Wir denken uns für die Grössen $\phi, \chi, \psi, \omega$ ihre Ausdrücke durch $(x,\, y,\, z)$ und $(x',\, y',\, z')$ eingesetzt. Unter dieser Voraussetzung transformiren wir zunächst die Summe
\[
S=\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\, d \log\psi_\alpha
\right\}.
\]
Da $\psi_\alpha = H_\alpha H'_\alpha$, mithin
\[
d\log\psi_\alpha = d\log H_\alpha + d \log H'_\alpha
\]
ist, so zerfällt die Summe $S$ in zwei Theile
\[
S=S_1+S_2,
\]
von denen
\[
 S_1=\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
F_{\alpha\kappa} F'_{\alpha\kappa}\, d \log H'_\alpha
\right\}
\]
ist, während $S_2$ aus $S_1$ durch Vertauschung von $(x,\, y,\, z)$ mit $(x',\, y',\, z')$ hervorgeht. Der Ausdruck $S_1$ ist nun in Bezug auf $x$, $y$, $z$ eine lineare Function, die im Punkte $\kappa$ verschwindet. Es ist ferner diese lineare Function symmetrisch in Bezug auf die vier Indices $\alpha$, $\beta$, $\gamma$, $\delta$. Untersuchen wir jetzt, welchen Werth $S_1$ in einem dieser Punkte, z.~B.\ in $\delta$, annimmt. Alsdann ist $F_{\delta\kappa} = 0$; $F_{\alpha\kappa}$ geht über in $(-1)^{\delta\mid \alpha\kappa} f_{\delta\alpha\kappa} $, daher
\[
 (-1)^{\beta\gamma\delta\mid \alpha} F_{\alpha\kappa} \text{ in }
   (-1)^{\delta\mid \kappa} (-1)^{\beta\gamma\mid \alpha}
   f_{\delta\alpha\kappa}.
\]
\Pg{97} Somit erkennen wir, dass der Werth von $S_1$ im Punkte $\delta$ durch folgenden Ausdruck gegeben ist:
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa} f_{\delta\beta\kappa} f_{\delta\gamma\kappa}
 \SumS{\alpha, \beta, \gamma} \left\{
   (-1)^{\beta\gamma \mid \alpha}
   f_{\beta\gamma\kappa} F'_{\alpha\kappa} \, d\log H'_{\alpha}
 \right\}.
\]
Nun lehrt aber die Formel~\FR{68-28}{(28)}, dass der hier auftretende Summenausdruck ersetzt werden kann durch folgendes Product:
\[
 \frac{\sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H_{\delta\mu}}}\Sic{81}
 \sqrt{\smash[b]{H'_{\lambda\mu}}}
 H'_{\kappa}} {g_{\alpha} g_{\beta} g_{\gamma} g_{\kappa}
 (\sqrt{R'})^3}\,  \Delta'.
\]

Vergleichen wir hiermit den Werth, welchen die -- im Punkte $\kappa$ gleichfalls verschwindende -- lineare Function $\overline{M}_{\kappa, \lambda\mu}$ im Punkte $\delta$ annimmt. Diese ist, nach \FR{76-32}{(32)}, durch folgenden Ausdruck gegeben:
\[
 \overline{M}_{\kappa, \lambda\mu}
 = \SumS{\gamma, \delta} \left\{
   (-1)^{\delta \mid \gamma} g_{\delta}
   f_{\kappa\delta\alpha} f_{\kappa\delta\beta}
   F_{\delta\lambda}' G_{\delta\mu}' {H_{\mu}}' F_{\gamma\kappa}
 \right\};
\]
sie nimmt also, wenn wir $(x,\, y,\, z) = (a_{\delta},\, b_{\delta},\, c_{\delta})$ setzen, wodurch $F_{\delta\kappa} = 0$ wird, den Werth an:
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa} f_{\delta\beta\kappa} f_{\delta\gamma\kappa}
 g_{\delta} F'_{\delta\lambda} G'_{\delta\mu} H'_{\mu}.
\]
Für $F_{\delta\lambda}' G'_{\delta\mu} {H'_{\mu}}$ können wir setzen: $\sqrt{\smash[b]{H'_{\lambda}}} \sqrt{\smash[b]{H'_{\mu}}} \sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H_{\delta\mu}}}\Sic{82}$. Die Werthe der beiden linearen Functionen $S_1$ und $\overline{M}_{\kappa, \lambda\mu}$ im Punkte $\delta$ sind demnach folgende:
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa}
 f_{\delta\beta\kappa}
 f_{\delta\gamma\kappa}
 \frac
 {\sqrt{\smash[b]{H'_{\delta\lambda}}}
 \sqrt{\smash[b]{H'_{\delta\mu}}}
 \sqrt{\smash[b]{H'_{\lambda\mu}}}
 {H'_{\kappa}}} {g_{\alpha} g_{\beta} g_{\gamma} g_{\kappa}
 (\sqrt{R'})^3} \Delta',
\]
und
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa}
 f_{\delta\beta\kappa}
 f_{\delta\gamma\kappa}
 g_{\delta}
 \sqrt{\smash[b]{H'_{\lambda}}}
 \sqrt{\smash[b]{H'_{\mu}}}
 \sqrt{\smash[b]{H'_{\delta\lambda}}}
 \sqrt{\smash[b]{H'_{\delta\mu}}}.
\]
Beide Ausdrücke unterscheiden sich von einander nur durch den Factor
\[
 \frac{H'_{\kappa} \sqrt{\smash[b]{H'_{\lambda\mu}}} \Delta'}
      {g_{\alpha} g_{\beta} g_{\gamma} g_{\delta} g_{\kappa}
       \sqrt{\smash[b]{H'_{\lambda}}} \sqrt{\smash[b]{H'_{\mu}}} (\sqrt{R'})^3},
\]
der auf die Form
\[
 \frac{g_{\lambda} g_{\mu} H'_{\kappa} G'_{\lambda\mu} \Delta'}
      {g R'^2}
\]
gebracht werden kann, und sich nicht ändert, wenn $\alpha$ mit $\beta$, $\gamma$ oder $\delta$ vertauscht wird. Mithin gilt für alle vier Punkte $\alpha$, $\beta$, $\gamma$, $\delta$ die Gleichung:
\[
 S_1 =
 \frac{g_{\lambda} g_{\mu} H'_{\kappa} G'_{\lambda\mu} \Delta'}
      {g {R'}^2}
 \overline{M}_{\kappa, \lambda\mu};
\]
und da dies eine lineare Gleichung in $(x,\, y,\, z)$ ist, so muss sie für alle Werthe dieser Grössen bestehen. Hiermit ist also bewiesen, dass sich die Function $S_1$ von $\overline{M}_{\kappa, \lambda\mu}$ nur um einen von $x$, $y$, $z$ unabhängigen Factor unterscheidet. \Pg{98}

Nun steht aber die Function $\overline{M}_{\kappa, \lambda\mu}$ (wie aus \FR{76-31}{(31)} und \FR{80-42}{(42)} hervorgeht), mit der Grösse $\omega_{\kappa\lambda\mu}$ in folgendem Zusammenhange:
\[
 \omega_{\kappa\lambda\mu}
 - \frac{
 H_{\kappa}
 F'_{\lambda\mu}}
 {G_{\lambda\mu}}
 =
 g_{\kappa}
 f_{\kappa\lambda\mu}
 \frac{R}
 {J G_{\lambda\mu}}
 \overline{M}_{\kappa, \lambda\mu};
\]
es ist also:
\[
 g_{\kappa} f_{\kappa\lambda\mu}
 \overline{M}_{\kappa, \lambda\mu}
 = \frac{J}{R} \left( G_{\lambda\mu} \omega_{\kappa\lambda\mu}
 - H_{\kappa} F'_{\lambda\mu} \right).
\]
Daraus folgt:
\[
 g_{\kappa} f_{\kappa\lambda\mu} S_1
 = \frac{g_{\lambda} g_{\mu} J \Delta'}
        {g R R'^2}
 \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
 {H'_{\kappa}} -  \psi_{\kappa}  H'_{\lambda\mu} \right).
\]
$S_2$ erhalten wir hieraus, indem wir $(x,\, y,\, z)$ mit $(x',\, y',\, z')$ vertauschen. Die alternirende Function $J$ verwandelt sich dabei in $-J$. Es ist also:
\[
 g_{\kappa} f_{\kappa\lambda\mu} S_2
 = \frac{- g_{\lambda} g_{\mu} J \Delta}
        {g R' R^2}
 \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
 H_{\kappa} - \psi_{\kappa} H_{\lambda\mu} \right).
 \]
Nun ist nach der Gleichung~\FR{96-48}{(48)}:
\[
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} dv_{\kappa}
 - \psi_{\kappa} dv_{\lambda\mu}
 = \frac{- g_{\kappa} f_{\kappa\lambda\mu} (S_1 + S_2)}
        {2 g_{\lambda} g_{\mu}}
 \frac{\widetilde{\omega}}{\sigma_0}.
\]
Wenn man hier für $S_1$ und $S_2$ die gefundenen Werthe einsetzt, so erhält man:
\[
\begin{split}
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} dv_{\kappa}
 - \psi_{\kappa} dv_{\lambda\mu}
=&-\frac{\tfrac{1}{2} J \widetilde{\omega} \Delta'}
        {g R R'^2 \sigma_0}
  \left(  \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
  {H'_{\kappa}} - \psi_{\kappa} H'_{\lambda\mu} \right)   \\
 &+\frac{\tfrac{1}{2} J \widetilde{\omega} \Delta}
        {g R' R^2 \sigma_0}
  \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} H_{\kappa}
        - \psi_{\kappa} H_{\lambda\mu}
  \right).
\end{split}
\]
Dieser Gleichung können wir folgende Form geben:
\[
\begin{split}
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
&\left(
 dv_{\kappa}
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_{\kappa}}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} {H'_{\kappa}}}
        {g R R'^2 \sigma_0}  \Delta'
 \right)   \\
= \psi_{\kappa}
& \left(
 dv_{\lambda\mu}
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_{\lambda\mu}}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} H'_{\lambda\mu}}
        {g R R'^2 \sigma_0}  \Delta'
 \right).
\end{split}
\]
Hier ist nun leicht zu sehen, dass die mit $ \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}$ und $\psi_{\kappa}$ multiplicirten Ausdrücke gleich Null sein müssen. Denn es ist allgemein
\begin{align*}
 dv_m &= a_m du + b_m du' + c_m du'',   \\
 H_m &= a_m H + b_m \overline{H}  + c_m \overline{\overline{H}}, \\
 H_m'&= a_m H'+ b_m \overline{H}' + c_m \overline{\overline{H}}'.
\end{align*}
Dadurch nimmt auch der Ausdruck
\[
 dv_m
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_m}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} H_m'}
        {g R R'^2 \sigma_0}  \Delta'
\]
die Form
\[
 a_m \vartheta + b_m \vartheta' + c_m \vartheta'' = \vartheta_m
\]
an, wo $\vartheta,\, \vartheta',\, \vartheta'\Sic{83}$ von dem Index $m$ unabhängige Grössen bedeuten. Führt man für den Augenblick diese Grössen $\vartheta_m$ ein, so ergiebt die aufgestellte Gleichung: \Pg{99}
\[
\chi_{\lambda\mu} \omega_{\kappa\lambda\mu} \vartheta_\kappa =
 \psi_\kappa \vartheta_{\lambda\mu}.
\]

Diese Formel kann nur dadurch bestehen, dass allgemein $\vartheta_\kappa$ und $\vartheta_{\lambda\mu}$ gleich Null ist. Am klarsten wird dies erkannt, wenn wir die am Anfange des vorigen Paragraphen aufgestellte Gleichung
\[
\SumS{\alpha,\beta,\gamma}
 \left\{
 (-1)^{\beta\gamma\mid \alpha\delta}
 f_{\beta\gamma\lambda}
 f_{\alpha\delta\lambda}
 \omega_{\beta\gamma\kappa}
 \omega_{\alpha\delta\kappa}
 \right\}=
 (-1)^{\mu\mid \kappa}
 g_\kappa
 g_\mu k^2_0
 \frac{\sigma^2_\kappa}
 {\sigma^2_0} \chi_{\kappa\mu}
\]
zu Hülfe nehmen. Angenommen nämlich, dass die Grössen $\vartheta_m$ von Null verschieden wären, so wäre
\[
\omega_{\kappa\lambda\mu} =
 \frac{\psi_\kappa}{\vartheta_\kappa} \cdot
 \frac{\vartheta_{\lambda\mu}}{\chi_{\lambda\mu}},
\]
also
\[
\omega_{\beta\gamma\kappa} =
 \frac{\psi_\beta}{\vartheta_\beta}
 \frac{\vartheta_{\gamma\kappa}}{\chi_{\gamma\kappa}}, \quad
\omega_{\alpha\delta\kappa} =
 \frac{\psi_\alpha}{\vartheta_\alpha}
 \frac{\vartheta_{\delta\kappa}}{\chi_{\delta\kappa}},
\]
mithin
\[
\omega_{\beta\gamma\kappa} \omega_{\alpha\delta\kappa} =
 \frac{\psi_\alpha \psi_\beta}{\vartheta_\alpha \vartheta_\beta}
 \frac{\vartheta_{\gamma\kappa} \vartheta_{\delta\kappa}}
      {\chi_{\gamma\kappa} \chi_{\delta\kappa}} =
 \omega_{\gamma\alpha\kappa} \omega_{\beta\delta\kappa}.
\]
Die drei Producte
\[
\omega_{\beta\gamma\kappa}  \omega_{\alpha\delta\kappa}, \quad
\omega_{\gamma\alpha\kappa} \omega_{\beta\delta\kappa}, \quad
\omega_{\alpha\beta\kappa} \omega_{\gamma\delta\kappa}
\]
wären demnach einander gleich; und da die Summe der Coefficienten des Ausdrucks auf der linken Seite gleich Null ist, so würde sich ergeben:
\[
\frac{\sigma^2_\kappa}{\sigma^2_0} \chi_{\kappa\mu} = 0,
\]
was unmöglich ist. Es zeigt sich also, dass wir allgemein $\vartheta_m = 0$ zu setzen haben. Hiermit ist die Darstellung der Differentiale gefunden, nämlich:
\[
dv_m = \frac{\tfrac{1}{2}J\widetilde{\omega} H_m}{gR'R^2\sigma_0}\Delta -
       \frac{\tfrac{1}{2}J\widetilde{\omega} H'_m}{gRR'^2\sigma_0}\Delta'.
\]
Diese Darstellung ist jetzt dadurch zu vereinfachen, dass für $\sigma_0$ derjenige Werth gesetzt wird, der sich in \Go{\Here-s-2-15}{§~15}, Gleichung~\FR{87-45}{(45)} ergab. Es war dort $\sigma_0=\dfrac{kJ}{\widetilde{\omega}^2}$. Nun folgt aus den Gleichungen:
\[
\chi_{\kappa\lambda} =
 \frac{\widetilde{\omega} \sigma_{\kappa\lambda}}
      {\sigma_\kappa \sigma_\lambda}, \quad
 \psi_\kappa = \widetilde{\omega} \sigma^2_\kappa, \quad
 \psi_\lambda = \widetilde{\omega} \sigma_\lambda^2,
\]
dass
\[
\psi_\kappa \psi_\lambda \chi_{\kappa\lambda} =
 \widetilde{\omega}^3 \phi_{\kappa\lambda}
\]
ist. Ersetzen wir diese Grössen durch ihre Ausdrücke in $x,\, y,\, z,\ x',\, y',\, z'$, so folgt:
\[
H_\kappa H_\lambda G_{\kappa\lambda} \cdot
 H'_\kappa H'_\lambda G'_{\kappa\lambda} =
 \widetilde{\omega}^3 F_{\kappa\lambda} F'_{\kappa\lambda};
\]
und da
\[
H_\kappa H_\lambda G_{\kappa\lambda} =
R F_{\kappa\lambda}, \quad
H'_\kappa H'_\lambda G'_{\kappa\lambda} = F'_{\kappa\lambda}\Sic{84}
\]
\Pg{100} ist, so erhalten wir:
\[
 \widetilde{\omega}^3 = R R'.
\]
Setzt man dies in den Ausdruck von $\sigma_0$ ein, so wird $\sigma_0 = \dfrac{k J \widetilde{\omega}}{R R'}$; daher:
\[
 dv_m = \frac{1}{2 g k}
   \left( H_m \frac{\Delta}{R} - H_m' \frac{\Delta'}{R'} \right).
\]
Nun ist
\begin{align*}
H_m &= a_m H + b_m \overline{H} + c_m \overline{\overline{H}},\\
v_m &= a_m u\ + b_m u'  \,         + c_m u'';
\end{align*}
daher erhalten wir die Differentiale der Argumente durch folgende Formeln ausgedrückt:
\begin{align*}
 du   &= \frac{1}{2 k g}
   \left( \frac{H \Delta}{R}
        - \frac{H' \Delta'}{R'} \right),\\
 du'  &= \frac{1}{2 k g}
   \left( \frac{\overline{H} \Delta}{R}
        - \frac{\overline{H'} \Delta'}{R'} \right),\\
 du'' &= \frac{1}{2 k g}
   \left( \frac{\overline{\overline{H}} \Delta}{R}
        - \frac{\overline{\overline{H'}} \Delta'}{R'} \right).
\end{align*}
Die Integrale
\[
 \int \frac{H \Delta}{2kg R}, \quad
 \int \frac{\overline{H} \Delta}{2kg R}, \quad
 \int \frac{\overline{\overline{H}} \Delta}{2kg R},
\]
ausgedehnt auf einem bestimmten \Example{38}Integrationswege von einer beliebigen, aber festen \Example{65}unteren Grenze $a,\, b,\, c$ bis zu dem veränderlichen Punkte $x$, $y$, $z$ bezeichnen wir durch
\[
 U(x,\, y,\, z), \quad U'(x,\, y,\, z), \quad U''(x,\, y,\, z).
\]
Es ist dann
\[
 u   = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU) + c, \quad
 u'  = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU') + c', \quad
 u'' = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'') + c'',
\]
wo $c$, $c'$, $c''$ die von $x$, $y$, $z$ und $x'$, $y'$, $z'$ unabhängigen Integrations-Constanten bedeuten; oder:
\begin{align*}
 u   &= U(x,\, y,\, z) - U(x',\, y',\, z') + c,   \\
 u'  &= U'(x,\, y,\, z) - U'(x',\, y',\, z') + c',   \\
 u'' &= U''(x,\, y,\, z) - U''(x',\, y',\, z') + c''.
\end{align*}
Es ist offenbar, dass die Constanten $c$, $c'$, $c''$ auf mehr als eine Art bestimmt werden können, da die Integrale, durch welche die Argumente dargestellt sind, mehrdeutige Functionen sind. Es frägt sich nun: Welche Werthe können diesen Constanten ertheilt werden? Unsere ganze Untersuchung ist begründet auf der Voraussetzung, dass die Determinante der sechs Grössen $L_{11}$, $L_{12}$ etc.\ gleich Null gesetzt werde. Diese Determinante ist eine Function, die gleichzeitig mit den Argumenten verschwindet. Es muss daher möglich sein, diese Gleichung so aufzulösen, dass die absoluten Beträge der Argumente beliebig kleine Grössen sind. \Pg{101}

Werden die Argumente geradezu gleich Null gesetzt, so verschwinden alle diejenigen $\sigma$-Quotienten, deren Zähler eine ungrade, und deren Nenner eine grade $\sigma$-Function ist. Nun findet aber ein gemeinsames Verschwinden aller dieser Quotienten nur statt in dem Punkte $(x,\, y,\, z) = (x',\, y',\, z')$; es müssen also $-c$, $-c'$, $-c''$ diejenigen Werthe sein, welche die Integrale
\[
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU, \qquad
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU', \qquad
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU''
\]
erhalten, wenn man die obere Grenze mit der unteren zusammenfallen lässt. Es sind also $c$, $c'$, $c''$ im Allgemeinen ein System von Integral-Perioden; speciell sind diese Grössen gleich Null zu setzen, wenn die Integrale so definirt werden, dass sie verschwinden, wenn die obere Grenze der unteren gleichgesetzt wird.

Andrerseits verschwindet die Determinante der Grössen $L$ auch dann, wenn für $u$, $u'$, $u''$ ein vollständiges \Example{51}Periodensystem $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ gesetzt wird. Nimmt man $u$, $u'$, $u''$ in der Nähe eines solchen Systems an, und definirt die Integrale wieder so, dass sie verschwinden, wenn $(x,\, y,\, z)$ mit $(x',\, y',\, z')$ zusammenfällt, so wird $c = 2\widetilde{\omega}$, $c' = 2\widetilde{\omega}'$, $c'' = 2\widetilde{\omega}''$. Diese verschiedenen Lösungen können nicht wesentlich verschieden sein, sondern müssen durch Aenderung der Integrationswege in einander übergehen. Daraus geht hervor, dass jedes Periodensystem $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ auch ein Periodensystem der drei Integrale $U$, $U'$, $U''$ sein muss, und umgekehrt. Wir können daher die Grössen $c$, $c'$, $c''$ allgemein gleich Null, also
\FA{101-49}\[
\tag{49}
\left\{
\begin{aligned}
 u   &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU),   \\[0.5em]
 u'  &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'),   \\[0.5em]
 u'' &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'')
\end{aligned}
\right.
\]
setzen; wird $x$, $y$, $z$ in der Nähe von $x'$, $y'$, $z'$ angenommen, so erhalten wir, je nach der Wahl des Integrationsweges, ein Werthsystem $u$, $u'$, $u''$, das der Umgebung des Nullpunktes, oder irgend eines Periodensystems $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ angehört.

Es ist
\FA{101-50}\[
\tag{50}
 U   = \int \frac{H \Delta}{2kg R}, \quad
 U'  = \int \frac{\overline{H} \Delta}{2kg R}, \quad
 U'' = \int \frac{\overline{\overline{H}} \Delta}{2kg R}.
\]

Der Formel~\FR{66-27}{(29)}\Sic{85} zufolge ist das Differential $\Delta$ durch folgenden Ausdruck gegeben: \Pg{102}
\[
 \Delta = x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}}.
\]
Da aber nach \FR{65-26}{(26)} die Identität besteht:
\[
 x H + y \overline{H} + z \overline{\overline{H}} = 0,
\]
so ist auch
\[
 \Delta = -(H dx + \overline{H} dy + \overline{\overline{H}} dz).
\]
Je nachdem man die Integrale als Functionen von $x$, $y$, $z$, oder von $H$, $\overline{H}$, $\overline{\overline{H}}$ auffassen will, hat man die eine oder die andere Darstellung zu wählen.

Diese drei Integrale: $\int dU$, $\int dU'$, $\int dU''$ haben die Eigenschaft, dass sie an keiner Stelle des Gebildes unendlich werden.

Wir fassen die drei Grössen $H$, $\overline{H}$, $\overline{\overline{H}}$, als Integrationsvariable auf, und betrachten das Integral
\[
 \int \frac{H_{\nu} \Delta}{R}.
\]
Dieses lässt sich mit Hülfe der Relation
\[
 \SumS{\alpha, \beta, \gamma}
 \left\{
   (-1)^{\beta\gamma \mid \alpha}
   f_{\beta\gamma\nu} F_{\alpha\nu} d\log H_{\alpha}
 \right\}
 = \frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
          \sqrt{\smash[b]{H_{\kappa\lambda}}}}
        {g_{\alpha} g_{\beta} g_{\gamma} g_{\nu} \sqrt{R}}
   \frac{H_{\nu} \Delta}{R},
\]
welche in \Go{\Here-s-2-10}{§~10} aufgestellt worden ist, in zwei Theile zerlegen. Da nämlich in dem Ausdruck auf der linken Seite die Summe der mit $d\log H_{\alpha}$, $d\log H_{\beta}$, $d\log H_{\gamma}$ multiplicirten Grössen gleich Null ist, so können wir diesem Ausdruck folgende Form geben:
\[
 c F_{\alpha\nu} (d\log H_{\alpha} - d\log H_{\gamma})
 + c' F_{\beta\nu} (d\log H_{\beta} - d\log H_{\gamma}).
\]
Nun ist
\begin{gather*}
 d\log H_{\alpha} - d\log H_{\gamma}
= 2\, d\log \frac{\sqrt{\smash[b]{H_{\alpha}}}}
               {\sqrt{\smash[b]{H_{\gamma}}}}
= 2 \frac{\sqrt{\smash[b]{H_{\gamma}}}}
         {\sqrt{\smash[b]{H_{\alpha}}}}
\ d \left(\frac{\sqrt{\smash[b]{H_{\alpha}}}}
              {\sqrt{\smash[b]{H_{\gamma}}}} \right), \\
 F_{\alpha\nu}
= \frac{\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\alpha\nu}}}}
       {\sqrt{R}};
\end{gather*}
dadurch nimmt die aufgestellte Gleichung folgende Gestalt an:
\begin{gather*}
 c_1\, \frac{\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\alpha\nu}}}}
          {\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
            \sqrt{\smash[b]{H_{\kappa\lambda}}}}\,
 d\left( \frac{\sqrt{\smash[b]{H_{\alpha}}}}{\sqrt{\smash[b]{H_{\gamma}}}} \right)
+
 c_2\, \frac{\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\beta\nu}}}}
          {\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
            \sqrt{\smash[b]{H_{\kappa\lambda}}}}\,
 d\left( \frac{\sqrt{\smash[b]{H_{\beta}}}} {\sqrt{\smash[b]{H_{\gamma}}}} \right)   \\
 = \frac{H_{\nu} \Delta}{R}.
\end{gather*}
Das Integral ${\displaystyle\int \frac{H_{\nu} \Delta}{R}}$ zerfällt dadurch in zwei Theile, deren jeder nur in den Berührungspunkten der Doppeltangenten $H_{\lambda\mu} = 0$, $H_{\mu\kappa} = 0$, $H_{\kappa\lambda} = 0$, $H_{\gamma} = 0$ unendlich wird. Wir können aber in dem Ausdruck dieses Integrals die sechs von $\nu$ verschiedenen Indices beliebig unter einander vertauschen. Vertauscht man $\kappa$, $\lambda$, $\mu$ mit $\alpha$, $\beta$, $\gamma$, so erhält man eine neue Form, aus der hervorgeht, dass das betrachtete Integral \Pg{103} in den angegebenen acht Punkten nicht unendlich wird. Mithin kann das Integral
\[
  \int\frac{H_\nu\Delta}{R}
\]
an keiner Stelle des durch die Gleichung $M=0$ definirten Gebildes unendlich werden, sondern muss an jeder den Charakter einer ganzen rationalen Function behalten.

Da dies für alle sieben primitiven Indices gilt, so überträgt sich diese Eigenschaft unmittelbar auf die Integrale
\[
  \int\frac{H\Delta}{2kgR}, \quad
  \int\frac{\overline{H}\Delta}{2kgR}, \quad
  \int\frac{\overline{\overline{H}}\Delta}{2kgR},
\]
die wir die \Example{46}Normal-Integrale erster Gattung nennen; und die Integrale müssen diese Eigenschaft auch besitzen, wenn wir sie nicht als Functionen von $H,\, \overline{H},\, \overline{\overline{H}}$, sondern von $x$, $y$, $z$ betrachten.

\Sect{2-18}{§~18.}{}{§ 18 [Die Nullpunkte der σ-Functionen]}

Wir haben bis jetzt nicht die $\sigma$-Functionen selbst, sondern nur die Quotienten derselben als abhängig von $x$, $y$, $z$ und $x'$, $y'$, $z'$ aufgefasst. Es lassen sich aber Differentialgleichungen aufstellen, welche die Grössen $\sigma_m$ selbst, und zwar zunächst durch ihre Logarithmen definiren. Die Reduction dieser Gleichungen auf diejenige einfachere Form, in der sie erscheinen bei der von den Integralen ausgehenden Theorie der Abel'schen Functionen, ist indess mit nicht geringen formalen Schwierigkeiten verbunden. Wir beschränken uns deshalb darauf, nur die wichtigsten Eigenschaften dieser \Example{63}Transcendenten anzugeben, welche ohne Rechnung erkannt werden können.

Wir wissen, dass jede der Functionen $\sigma(u,\, u',\, u'')_m$ entwickelt werden kann in eine stets convergirende \Example{52}Potenzreihe der Argumente $u$, $u'$, $u''$. Diese Argumente selbst sind durch Integrale erster Gattung dargestellt worden, welche an jeder Stelle des algebraischen Gebildes $(x,\, y,\, z)$ den Charakter ganzer rationaler Functionen haben. Daraus folgt, dass auch die Function $\sigma(u,\, u',\, u'')_m$, als abhängig von $x$, $y$, $z$ betrachtet, an keiner Stelle des algebraischen Gebildes unendlich werden kann, sondern überall den Charakter einer ganzen rationalen Function besitzen muss. Lässt man den veränderlichen Punkt $(x,\, y,\, z)$ eine geschlossene Linie durchlaufen, so ändern sich die Normal-Integrale erster Gattung allgemein um ein \Example{50}Periodensystem $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$; es geht also $\sigma(u,\, u',\, u'')_m$ über in:
\[
  \sigma(u+2\widetilde{\omega} \cdots)_m= e^{\eta(u,\, u',\, u'';\, p,\, q)}
  (-1)^{\sum(p\epsilon^m-q\delta^m)} \sigma(u\cdots)_m.
\]
Die Transcendente $\sigma_m$ ändert sich also auf einem Periodenwege um einen \Example{23}Exponentialfactor, dessen Exponent eine lineare Function von $u$, $u'$, $u''$, d.~h.\ ein Integral erster Gattung ist. \Pg{104}

Diese Exponentialfactoren werden an keiner Stelle Null oder unendlich. Daher hat die Frage: an welchen Punkten wird die Function $\sigma_m$ gleich Null? eine bestimmte Bedeutung. Denn wenn irgend ein Zweig der Function an einer Stelle des Gebildes verschwindet, so muss auch jedes durch \Example{6}analytische Fortsetzung daraus abgeleitete Element an derselben Stelle den bestimmten Werth Null haben.

Wir wissen, dass jeder Quotient $\dfrac{\sigma_m}{\sigma_0}$ an drei Punkten verschwindet, und an drei von dem Index $m$ unabhängigen Stellen unendlich wird. Nun kann der Quotient $\dfrac{\sigma_m}{\sigma_0}$, da $\sigma_m$ und $\sigma_0$ nie unendlich werden, nur dadurch verschwinden, dass der Zähler verschwindet, und nur dadurch unendlich gross werden, dass der Nenner verschwindet. Es sind also für jeden Index $m$ ($m = 0$ eingeschlossen) drei Punkte von vornherein bekannt, in denen $\sigma_m = 0$ wird. Es ist nun zu beweisen, dass $\sigma_m$ nur an diesen drei Stellen verschwindet.

Das logarithmische Differential von $\sigma_m$ lässt sich, wenn wir diese Function als abhängig von $x$, $y$, $z$ betrachten, in folgender Weise darstellen:
\[
d(\log\sigma_m) =
\frac{\partial\log\sigma_m}{\partial u}\, dU  +
\frac{\partial\log\sigma_m}{\partial u'}\, dU'  +
\frac{\partial\log\sigma_m}{\partial u''}\, dU''.
\]
Die Differentialquotienten sind hier so zu bilden, als ob $u$, $u'$, $u''$ unabhängige Grössen wären, dann aber die beschränkten Werthe derselben einzusetzen. Lässt sich nun beweisen, dass die drei Grössen
\[
\frac{\partial\log\sigma_m}{\partial u}, \quad
\frac{\partial\log\sigma_m}{\partial u'}, \quad
\frac{\partial\log\sigma_m}{\partial u''}
\]
nur in den drei bekannten, zum Index $m$ gehörigen Punkten unendlich werden, so folgt, da $dU,\, dU',\, dU''$ Differentiale nie unendlich werdender Functionen sind, dass auch $\log(\sigma_m)$ nur an den drei bekannten Stellen unendlich wird. Nun bilden wir in derselben Weise:
\[
d\left(\frac{\partial\log\sigma_m}{\partial u}\right) =
\frac{\partial^2\log\sigma_m}{\partial u^2}\, dU  +
\frac{\partial^2\log\sigma_m}{\partial u\partial u'}\, dU'  +
\frac{\partial^2\log\sigma_m}{\partial u\partial u''}\, dU''.
\]
Hier sind die drei mit $dU,\, dU',\, dU''$ multiplicirten Ausdrücke, wenn wir $u$, $u'$, $u''$ als unbeschränkt veränderliche Grössen auffassen, periodischen\Sic{86} Functionen der Argumente. Denn es ist $\log(\sigma_m)$ eine Function von $u$, $u'$, $u''$, die sich um eine additiv hinzutretende lineare Function $2\widetilde{\eta}u + 2\widetilde{\eta}'u' + 2\widetilde{\eta}'' u'' \,+ $ Const. ändert, wenn die Argumente um ein Periodensystem vermehrt werden; die ersten Ableitungen $\dfrac{\partial\log\sigma_m}{\partial u}$ etc.\ ändern sich daher nur um die Constanten $2\widetilde{\eta},\, 2\widetilde{\eta}',\, 2\widetilde{\eta}''$, die zweiten: $\dfrac{\partial^2\log\sigma_m}{\partial u^2}$ etc. bleiben ungeändert. Ferner haben diese zweiten Ableitungen die Eigenschaft, dass das Product einer jeden mit $\sigma^2_m$ eine \Pg{105} stets endlich bleibende Function ist; denn jedes dieser Producte lässt sich darstellen durch eine ganze Function von $\sigma_m$ und ihren Ableitungen. Nun haben alle Quadrate der $64$ Functionen $\sigma_m$ die Eigenschaft, dass sie sich um denselben Exponentialfactor vermehren, wenn die Argumente um ein Periodensystem vermehrt werden:
\[
\left\{\sigma ( u + 2\widetilde{\omega} \cdots )_{m}\right\}^2=
e^{2\eta (u \cdots;\, p,\, q)} \left\{ \sigma (u \cdots )_{m}\right\}^2.
\]
Es sind also diese $64$ Functionen $\sigma^2_m$, ebenso wie die Producte
\[
\sigma^2_m \frac{\partial^2 \log \sigma_m}{\partial u^2}, \quad
\sigma^2_m \frac{\partial^2 \log \sigma_m}{\partial u \partial u'}\text{ etc.,}
\]
der Definition des \Go{\Here-s-1-2}{§~2} im ersten Theil zufolge, Theta-Functionen zweiten Grades mit einer Charakteristik, deren Elemente $\mu,\, \nu$ sämmtlich Null sind. Da aber, wie dort gezeigt ist, nur $r^\rho$ linear unabhängige Theta-Functionen $r$ten Grades von einer bestimmten Charakteristik existiren, so muss zwischen $\sigma^2_m \dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ und acht Quadraten von Theta-Functionen eine lineare homogene Gleichung bestehen. Wir wählen die acht Quadrate:
\[
\sigma_0^2,\ \sigma_1^2,\ \sigma_2^2 \cdots \sigma_7^2.
\]
Zwischen diesen acht Grössen besteht keine lineare Gleichung von der Form:
\[
A \sigma_0^2 + A_1 \sigma_1^2 + \cdots + A_7 \sigma_7^2 = 0,
\]
so lange die Argumente als unbeschränkt gedacht werden. Denn angenommen, dass eine solche Gleichung existirte, so verschwinden, wenn wir die Argumente gleich Null setzen, alle Glieder mit Ausnahme des ersten; folglich muss $A = 0$ sein. Setzen wir ferner die Argumente gleich dem halben Periodensystem $\omega^1,\, \omega^{1}{}',\, \omega^{1}{}''$, so verschwinden alle Glieder mit Ausnahme des zweiten; folglich muss $A_1 = 0$ sein. Auf diese Weise sieht man, dass alle Coefficienten $A,\, A_1 \cdots A_7$ gleich Null sein müssen. -- Hieraus folgt nun, dass sich $\sigma^2_m \dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ zerlegen lassen muss in ein lineares Aggregat:
\[
\sum_{\alpha =0}^7 (A_{\alpha}\sigma_{\alpha}^2);
\]
dass also $\dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ sich in dieser Form darstellen lassen muss:
\[
\frac{\partial^2 \log \sigma_m}{\partial u^2} = \sum_{\alpha =0}^7
\left(A_{\alpha}\frac{\sigma_{\alpha}^2}{\sigma_m^2}\right).
\]
Dasselbe gilt von den fünf übrigen zweiten Ableitungen. Setzen wir nun für die $\sigma$-Quotienten ihre Ausdrücke durch $x$, $y$, $z$ und $x',\, y',\, z'$, so verwandelt sich jedes Glied $A_{\alpha} \dfrac{\sigma_{\alpha}^2}{\sigma_m^2}$ in eine rationale Function von \Pg{106} $x$, $y$, $z$, welche nur unendlich wird in den drei uns bekannten Punkten, die zum Index $m$ gehören. Daraus folgt, dass alle sechs zweiten Ableitungen, als Functionen von $x$, $y$, $z$ betrachtet, nur in denselben drei Punkten unendlich werden. Daraus aber ergiebt sich, dass auch die Integrale
\[
 \frac{\partial \log \sigma_m}{\partial u}, \quad
 \frac{\partial \log \sigma_m}{\partial u'}, \quad
 \frac{\partial \log \sigma_m}{\partial u''}, \quad
\]
und endlich $\log \sigma_m$ selbst nur in den drei zum Index $m$ gehörigen Punkten unendlich wird, dass also $\sigma_m$ nur in diesen drei Punkten verschwindet. Ferner ist klar, dass $\sigma_m$ in diesen drei Punkten auch nur von der ersten Ordnung unendlich klein werden kann; denn sonst müsste der Quotient $\dfrac{\sigma_m}{\sigma_n}$ auch von höherer als der ersten Ordnung unendlich klein werden.

\Sect{2-19}{§~19.}{}{§ 19 [Zusammenfassung; die Factoren η]}

Durch die im \Go{\Here-s-2-17}{§~17} geführte Untersuchung ist die eigentliche Bedeutung der im \Go{\Here-s-2-5}{§~3} festgesetzten\Sic{87} Beschränkung der Veränderlichen $u$, $u'$, $u''$ gezeigt worden. Wir sahen, dass wenn die Determinantengleichung zwischen den Grössen $L_{11}$, $L_{12}$ etc.\ besteht, die Argumente $u$, $u'$, $u''$ nicht mehr willkürlich sind, sondern durch die drei Normal-Integrale, jedes von einer bestimmten unteren Grenze $(x',\, y',\, z')$ bis zu einer bestimmten oberen $(x,\, y,\, z)$ ausgedehnt, dargestellt werden können. Die Ausdrücke der $\sigma$-Quotienten, welche wir gefunden haben, sind also diejenigen Werthe, welche die Functionen
\[
 \frac{\sigma(u,\, u',\, u'')_m}
      {\sigma(u,\, u',\, u'')_n}
\]
annehmen, wenn für die Argumente $u$, $u'$, $u''$ die drei Integrale
\[
 \int dU, \quad \int dU', \quad \int dU'',
\]
genommen zwischen diesen beiden Grenzen, eingesetzt werden. Die untere Grenze $(x',\, y',$ $z')$ wollen wir als fest annehmen; dann können wir die drei Integrale durch $U(x,\, y,\, z)$, $U'(x,\, y,\, z)$, $U''(x,\, y,\, z)$ oder kürzer durch $U$, $U'$, $U''$ bezeichnen. Wir können dann die Resultate der vorangehenden Untersuchungen so zusammenfassen:

Setzt man für die Argumente $u$, $u'$, $u''$ der $\sigma$-Functionen die Integrale $U$, $U'$, $U''$ ein, so verwandelt sich jede der $64$ $\sigma$-Functionen in eine transcendente Function von $x$, $y$, $z$, die an drei Stellen des Gebildes, und zwar von der ersten Ordnung, verschwindet. Diese drei Stellen sind, für die graden Functionen $\sigma_m$, algebraisch abhängig von der unteren Grenze der Integrale, und zwar sind sie für die Function $\sigma_0$ definirt als die gemeinsamen Nullpunkte der sieben Functionen $\Omega_{\kappa}$, für $\sigma_{\kappa\lambda\mu}$ als diejenigen Nullpunkte der Function $\Omega_{\kappa, \lambda\mu}$, die weder \Pg{107} Doppelpunkte sind, noch der Gleichung $F_{\kappa} = 0$ genügen. Für die ungraden Functionen $\sigma_m$ dagegen sind sie unmittelbar gegeben; es fällt nämlich für diese einer der drei Nullpunkte immer mit der unteren Grenze $(x',\, y',\, z')$ zusammen; die beiden andern werden gebildet durch das von $(x',\, y',\, z')$ unabhängige Punktepaar $m$, in welchem $H_m$ verschwindet.

Der Quotient zweier $\sigma$-Functionen
\[
\frac{\sigma (U,\, U',\, U'')_m}{\sigma (U,\, U',\, U'')_n}
\]
ist eine algebraische Function, die in der Form
\[
\eta_{mn}R(x,\, y,\, z)\]
darstellbar ist; wo $R(x,\, y,\, z)$ eine rationale Function bedeutet. Die Grössen $\eta$ sind Quadratwurzeln aus rationalen Functionen. Bei der Definition dieser Grössen ist eine gewisse Willkür gelassen; man kann jede von ihnen mit einer rationalen Function multipliciren, ohne dass die wesentlichen Sätze über dieselben geändert werden. Wir können deshalb, wenn wir wollen
\[
\eta_0 =1, \quad
\eta_{\kappa \lambda}=\eta_{\kappa} \eta_{\lambda}, \quad
\eta_{\kappa \lambda \mu}=\eta_{\kappa} \eta_{\lambda} \eta_{\mu}
\]
setzen; endlich ist auch das Product aller sieben Grössen $\eta_{\kappa}$ eine rationale Function. Wir können deshalb
\begin{align*}
&\eta_{\kappa} = \frac{\sqrt{\smash[b]{H_{k1}\Sic{88}}}}{\sqrt{\smash[b]{H_1}}}\quad (\kappa = 2,\, 3 \cdots 7),\\
&\eta_1= \eta_2 \eta_3 \eta_4 \eta_5 \eta_6 \eta_7
\end{align*}
setzen, wodurch nun alle Grössen $\eta$ bestimmt sind.

Ist $m$ ein ungrader Index, so sind von den Nullpunkten der Function $\sigma (U,\, U',\, U'')_m$ zwei von der unteren Grenze unabhängig. Aendert man daher die untere Grenze und bezeichnet mit $\overline{U}$, $\overline{U}'$, $\overline{U}''$ die Normal-Integrale, ausgedehnt von einer neuen willkürlichen Stelle $x''$, $y''$, $z''$ bis zu $x$, $y$, $z$, so ist offenbar, dass der Quotient
\[
\frac{\sigma (U,\, U',\, U'')_m}
{\sigma (\overline{U}, \overline{U}', \overline{U}'')_m}
\]
nur an der Stelle $x'$, $y'$, $z'$ verschwindet, und nur an der Stelle $x''$, $y''$, $z''$ unendlich wird, beides von der ersten Ordnung. Diese Function ändert sich überhaupt nur um einen constanten Factor, wenn wir den Index $m$ durch einen andern ungraden Index $n$ ersetzen. Dies geht aus der Gleichung $\dfrac{\sigma_m} {\sigma_n} = c\, \dfrac{\sqrt{\smash[b]{H_m}}} {\sqrt{\smash[b]{H_n}}}$ unmittelbar hervor.

\Sect{2-20}{§~20.}{}{§ 20 [Producte von σ-Quotienten als algebraische Functionen]}

Zur Darstellung der allgemeinen $\sigma$-Functionen führt jetzt folgender Satz.

Es seien \Pg{108}
\[
  U  = \Int{a,\, b,\, c}{x,\, y,\, z} dU, \quad
  U' = \Int{a,\, b,\, c}{x,\, y,\, z} dU', \quad
  U''= \Int{a,\, b,\, c}{x,\, y,\, z} dU''
\]
die drei Normal-Integrale erster Gattung, genommen von einer festen unteren Grenze $(a,\, b,$ $c)$ bis zum willkürlichen Punkte $(x,\, y,\, z)$; es seien ferner
\begin{gather*}
v_0,\, v_0',\,  v_0''; \quad
v_1,\, v_1',\,  v_1''\cdots v_{r-1},\,  v'_{r-1},\, v''_{r-1}, \\
w_0,\, w_0',\,  w_0''; \quad
w_1,\, w_1',\,  w_1''\cdots w_{r-1},\,  w'_{r-1},\, w''_{r-1}
\end{gather*}
$2 r$ Systeme von je drei Constanten, die den drei Bedingungen
\[
\sum_{\alpha =0}^{r-1}(v_{\alpha}-w_{\alpha}) =0, \quad
\sum_{\alpha =0}^{r-1}(v'_{\alpha}-w'_{\alpha}) =0, \quad
\sum_{\alpha =0}^{r-1}(v''_{\alpha}-w''_{\alpha}) =0
\]
genügen, im Uebrigen willkürlich sind; es seien endlich
\[
k_0,\,  k_1,\, k_2 \cdots k_{r-1}; \quad l_0,\,  l_1, \cdots l_{r-1}
\]
$2r$ beliebige Indices, und $m$ derjenige Index, der durch Zusammensetzung aller entsteht; dann ist das Product
\[
Q = \prod_{\alpha=0}^{r-1} \left\{
\frac{\sigma (U+v_{\alpha}\cdots)_{k\alpha}}
     {\sigma (U+w_{\alpha}\cdots)_{l\alpha}}
\right\}
\]
darstellbar durch eine algebraische Function von $x$, $y$, $z$, die durch Multiplication mit dem Factor $\eta_m$ in eine rationale übergeht.

Wir beweisen diesen Satz schrittweise durch das Additionstheorem; zunächst für den Fall, dass das Product aus einem einzigen Quotienten besteht; dann für den Fall $r = 2$; daraus folgt schliesslich das Allgemeine.

Wir setzen in dem Additionstheorem, das in der Gleichung~\FR{23-39}{(39)} des ersten Theils enthalten ist, den Index $m=0$. Dann erhalten wir:
\FA{108-51}\begin{gather*}
\tag{51}
c_0 \, \Theta (2v\cdots)_{kl}
\, \Theta (u+w \cdots)_{k}\, \Theta (u-w\cdots)_{l} \\
= \sum_{\alpha =0}^{7} \left[± \, \Theta (v+w\cdots)_{kl\alpha} \, \Theta (v-w\cdots)_{\alpha}
\, \Theta (u+v\cdots)_{k\alpha} \, \Theta (u-v\cdots)_{l\alpha} \right].
\end{gather*}
Hier machen wir ferner die Voraussetzung, dass die beiden Indices $k$, $l$ so beschaffen sind, dass der aus beiden zusammengesetzte $kl$ grade ist. Dann setzen wir $v$, $v'$, $v''$ gleich Null und drücken die Theta-Functionen aus durch die $\sigma$. Dann erhält das Theorem folgende Gestalt:
\[
\sigma(u+w\cdots)_{k}\, \sigma(u-w\cdots)_{l} =
 \sum_{\alpha =0}^{7} [A_{\alpha}\sigma(u \cdots)_{k\alpha}\,
 \sigma(u\cdots)_{l\alpha}],
\]
wo  $A_0,\, A_1\cdots A_7$ von $u$, $u'$, $u''$ unabhängige Factoren bedeuten. Nun setzen wir $u = U$, $u'=U'$, $u'' = U''$, und dividiren die Gleichung durch $\{\sigma(U \cdots)_{0}\}^2$. Alsdann wird jedes Glied des Ausdrucks auf \Pg{109} der rechten Seite eine mit dem Factor $\eta_{kl}$ behaftete Function; es ist also der Quotient
\[
  \frac{\sigma(U+w\cdots)_k\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
dargestellt in der Form:
\[
  \eta_{kl}R(x,\, y,\, z),
\]
wo $R(x,\, y,\, z)$ eine rationale Function bedeutet. Dies beruht auf der Annahme, dass der Index $kl$ grade ist, weil sonst $c_{kl}$ verschwindet und dadurch die Gleichung illusorisch wird.

Es seien nun $k,m$ zwei beliebige Indices. Jedenfalls lässt sich zu diesen ein dritter, $l$, bestimmen, von der Beschaffenheit, dass sowohl $kl$ als $ml$ grade ist. Ist $km$ grade, so brauchen wir nur $l=k$ zu setzen; dann ist $kl=0$, $ml=hm\Sic{89}$, also beide Indices, wie verlangt, grade. Ist aber $km$ ungrade, also entweder von der Form $\kappa$ oder $\kappa\lambda$, so setzen wir $l=\lambda\alpha\beta k$ ($\kappa$, $\lambda$, $\alpha$, $\beta$ sollen irgend vier verschiedene der sieben primitiven Indices bedeuten). Es ist dann im ersten Falle
\[
  kl=\lambda\alpha\beta, \quad ml=\kappa\lambda\alpha\beta;
\]
im zweiten:
\[
  kl=\lambda\alpha\beta, \quad ml=\kappa\alpha\beta;
\]
also in beiden Fällen $kl$ und $ml$ grade. -- Es ist nun bewiesen, dass sich
\[
  \frac{\sigma(U+w\cdots)_k\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
durch eine mit dem Factor $\eta_{kl}$,
\[
  \frac{\sigma(U+w\cdots)_m\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
durch eine mit dem Factor $\eta_{ml}$ behaftete algebraische Function von $x,\, y,\, z$ ausdrücken lässt. Der Quotient beider Grössen
\[
  \frac{\sigma(U+w\cdots)_k}{\sigma(U+w\cdots)_m}
\]
ist also eine Function von $x,\, y,\, z$, die durch Multiplication mit dem Factor $\eta_{km}$ in eine rationale übergeht; und zwar sind hier die Indices $k,\, m$ keinerlei Beschränkung unterworfen. Damit ist der ausgesprochene Satz für den Fall, dass sich das Product auf einen einzigen Factor reducirt, bewiesen.

Wir vermehren jetzt in der Gleichung~\FR{108-51}{(51)} die Veränderlichen $u$ um die Grössen $v$, und setzen $v+w=v_1,v-w=v_2$. Dann erhalten wir:
\begin{gather*}
  c_0\, \Theta (v_1+v_2\cdots)_{kl} \, \Theta (u+v_1\cdots)_k
  \, \Theta (u+v_2\cdots)_l\\
  =\sum_{\alpha=0}^7[±\, \Theta (v_1\cdots)_{kl\alpha}
  \, \Theta (v_2\cdots)_\alpha \, \Theta (u+v_1+v_2\cdots)_{k\alpha}
  \, \Theta (u\cdots)_{l\alpha}].
\end{gather*}
\Pg{110} Hier setzen wir wieder die Integrale $U$, $U'$, $U''$ für die Argumente $u$, $u'$, $u''$ ein, und ersetzen die $\Theta $ durch die mit Constanten behafteten $\sigma$. Dann erhalten wir eine Gleichung von folgender Form:
\[
  \sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l= \sum_{\alpha=0}^7
  [B_\alpha\sigma(U+v_1+v_2\cdots)_{k\alpha}\, \sigma(U\cdots)_{l\alpha}].
\]
Hier bedeuten $B_0,\, B_1\cdots B_7$ von $x,\, y,\, z$ unabhängige Factoren. Dividirt man diese Gleichung durch
\[
  \sigma(U+v_1+v_2\cdots)_0\, \sigma(U\cdots)_0,
\]
so wird, wie bereits bewiesen ist,
\[
  \frac{\sigma(U+v_1+v_2\cdots)_{k\alpha}}{\sigma(U+v_1+v_2\cdots)_0}
\]
eine mit dem Factor $\eta_{k\alpha}$,
\[
  \frac{\sigma(U\cdots)_{l\alpha}}{\sigma(U\cdots)_0}
\]
eine mit dem Factor $\eta_{l\alpha}$ behaftete, also das Product beider Quotienten eine mit dem Factor $\eta_{kl}$ behaftete algebraische Function von $x,\, y,\, z$. Dies gilt von jedem Gliede, also auch von der Summe; es ist daher
\[
  \frac{\sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l}{
  \sigma(U+v_1+v_2\cdots)_0\, \sigma(U\cdots)_0}= \eta_{kl}R(x,\, y,\, z).
\]
Wir bilden in derselben Weise den Quotienten:
\[
  \frac{\sigma(U+w_1\cdots)_m\, \sigma(U+w_2\cdots)_n}{
  \sigma(U+w_1+w_2\cdots)_0\, \sigma(U\cdots)_0}.
\]
Dieser muss sich darstellen lassen durch eine mit dem Factor $\eta_{mn}$ behaftete algebraische Function von $x,\, y,\, z$. Wenn wir nun zwischen den vier Systemen von je drei Constanten:
\[
  v_1,\, v_1',\, v_1''; \quad
  v_2,\, v_2',\, v_2''; \quad
  w_1,\, w_1',\, w_1''; \quad
  w_2,\, w_2',\, w_2''
\]
die drei Relationen annehmen:
\begin{align*}
  v_1+v_2&=w_1+w_2,\\
  v_1'+v_2'&=w_1'+w_2',\\
  v_1''+v_2''&=w_1''+w_2'',
\end{align*}
so werden die Nenner beider Quotienten einander gleich; wir erhalten daher:
\[
  \frac{\sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l}{
  \sigma(U+w_1\cdots)_m\, \sigma(U+w_2\cdots)_n}= \eta_{klmn}R(x,\, y,\, z).
\]
Damit ist der anfangs ausgesprochene Satz für $r=2$ bewiesen.

Um nun zum Beweise des allgemeinen Theorems zu gelangen, nehmen wir an, dasselbe sei bewiesen für den Fall, dass das Product aus $r-1$ Factoren besteht. Wir sondern vom Zähler von $Q$ einen, vom Nenner zwei Factoren ab: \Pg{111}
\[
  Q=\frac{\sigma(U+v_0\cdots)_{k_0}
    \prod\limits_{\alpha=1}^{r-1}
    \left\{ \sigma(U+v_\alpha\cdots)_{k\alpha} \right\}
	}{
    \sigma(U+w_0\cdots)_{l_0}\sigma(U+w_1\cdots)_{l_1}
    \prod\limits_{\alpha=2}^{r-1}
    \left\{ \sigma(U+w_\alpha\cdots)_{l\alpha} \right\}
	}.
\]
Demnach können wir, indem wir im Zähler und Nenner einen Factor
\[
  \sigma(U+w_0+w_1-v_0\cdots)_0
\]
hinzufügen, den Ausdruck $Q$ in die beiden Factoren zerlegen:
\begin{align*}
  Q_1&=\frac{\sigma(U+v_0\cdots)_{k_0}\, \sigma(U+w_0+w_1-v_0\cdots)_0}{
    \sigma(U+w_0\cdots)_{l_0}\, \sigma(U+w_1\cdots)_{l_1}},\\
  Q_2&=\frac{\sigma(U+v_1\cdots)_{k_1}}{\sigma(U+w_0+w_1-v_0\cdots)_0}
    \prod_{\alpha=2}^{r-1}
    \left\{\frac{\sigma(U+v_\alpha\cdots)_{k\alpha}}{ \sigma(U+w_\alpha\cdots)_{l\alpha}}\right.\Sic{90}.
\end{align*}
Setzen wir nun
\[
  k_0l_0l_1=m_1; \quad k_1k_2\cdots k_{r-1}l_2l_3\cdots l_{r-1}=m_2,
\]
so sind zunächst für den ersten Ausdruck $Q_1$ die drei Voraussetzungen des Satzes erfüllt; und da wir denselben für $r=2$ bewiesen haben, so ist $Q_1$ eine mit dem Factor $\eta_{m_1}$ behaftete algebraische Function von $x$, $y$, $z$. Aber auch für den zweiten Factor sind die Voraussetzungen erfüllt; denn da
\[
  \sum_{\alpha=0}^{r-1}(v_\alpha-w_\alpha)=0
\]
angenommen ist, so ist
\[
  v_1-w_0-w_1+v_0+\sum_{\alpha=2}^{r-1}(v_\alpha-w_\alpha)=0.
\]
Nehmen wir also an, dass der Satz für Producte von $r-1$ Factoren bewiesen sei, so folgt, dass $Q_2$ eine mit dem Factor $\eta_{m_2}$ behaftete algebraische Function ist. Nun ist $m_1m_2=m$; es ist also $\eta_{m_1}\eta_{m_2}$ eine mit $\eta_m$ behaftete Function von $(x,\, y,\, z)$. Daraus erkennt man, dass das Product $Q$ durch Multiplication mit dem Factor $\eta_m$ in eine rationale Function von $x$, $y$, $z$ übergeht. Wenn also der Satz gilt für Producte von $r-1$ Factoren, so ist er auch richtig für Producte von $r$ Factoren. Da er nun für $r=1$ und $r=2$ bewiesen ist, so gilt er allgemein.

\Sect{2-21}{§~21.}{}{§ 21 [Die Abel'schen Functionen]}

Wir gehen jetzt über zur Definition der Abel'schen Functionen dreier unabhängiger Veränderlichen $u$, $u'$, $u''$. Wenn wir in der Function
\[
  \sigma(u,\, u',\, u'')_k
\]
die Argumente um ein Periodensystem $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ vermehren, so ändert sich dieselbe um den Factor:
\[
  (-1)^{\sum(p\epsilon^k-q\delta^k)} e^{\eta(u,\, u',\, u'';pq)}.
\]
\Pg{112} Der Quotient
\[
 \frac{\sigma(u,\, u',\, u'')_k}{\sigma(u,\, u',\, u'')_l}
\]
ändert also nur sein Zeichen; und zwar ist
\[
 \frac{\sigma(u + 2\widetilde{\omega} \cdots)_k}
      {\sigma(u + 2\widetilde{\omega} \cdots)_l}
 = (-1)^{\sum \left[ p(\epsilon^k - \epsilon^l)
                    - q(\delta^k - \delta^l)  \right]}
   \frac{\sigma(u \cdots)_k}{\sigma (u \cdots)_l}.
\]
Bilden wir nun ein Product von beliebig vielen $\sigma$-Quotienten, und stellen für jeden Factor diese Gleichung auf:
\begin{gather*}
 \frac{\sigma(u + 2\widetilde{\omega} \cdots)_{k\alpha}}
      {\sigma(u + 2\widetilde{\omega} \cdots)_{l\alpha}}
 = (-1)^{\sum \left[ p(\epsilon^{k\alpha} - \epsilon^{l\alpha})
                    - q(\delta^{k\alpha} - \delta^{l\alpha})
               \right]}
   \frac{\sigma(u \cdots)_{k\alpha}}{\sigma(u \cdots)_{l\alpha}}   \\
 (\alpha = 0, \quad 1 \cdots r-1),
\end{gather*}
so fügen sich, wenn wir den aus sämmtlichen Indices $k_{\alpha}$, $l_{\alpha}$ zusammengesetzten Index mit $m$ bezeichnen, die $r$ Summen
\[
 \sum \left[ p(\epsilon^{k\alpha} - \epsilon^{l\alpha})
           - q(\delta^{k\alpha} - \delta^{l\alpha})      \right]
\]
zu einer einzigen zusammen:
\[
 \sum \left[ p\epsilon^m - q\delta^m \right];
\]
es ist also, wenn wir das Product
\[
 \prod_{\alpha=0}^{r-1} \left\{\frac{\sigma_{k\alpha}}
                                     {\sigma_{l\alpha}} \right\}
\]
mit $Q(u,\, u',\, u'')$ bezeichnen:
\[
 Q(u + 2\widetilde{\omega},\
   u' + 2\widetilde{\omega}',\
   u'' + 2\widetilde{\omega}'')
= (-1)^{\sum \left[ p\epsilon^m - q\delta^m \right]}
 Q(u,\, u',\, u'').
\]
Dieselben Gleichungen bestehen, wenn wir unter $Q(u,\, u',\, u'')$ die allgemeinere Function
\[
 \prod_{\alpha=0}^{r-1}
 \left\{ \frac{\sigma(u + v_{\alpha} \cdots)_{k\alpha}}
              {\sigma(u + w_{\alpha} \cdots)_{l\alpha}}
 \right\}
\]
verstehen, wenn nur zwischen den Constanten $v$ und $w$ die Gleichungen bestehen:
\begin{align*}
 \sum_{\alpha=0}^{r-1} (v_{\alpha}   &- w_{\alpha} ) = 0,   \\
 \sum_{\alpha=0}^{r-1} (v_{\alpha}'  &- w_{a}'\Sic{91} ) = 0,   \\
 \sum_{a=0}^{r-1}\Sic{92} (v_{\alpha}'' &- w_{\alpha}'' ) = 0.
\end{align*}
Dies ist eben so leicht zu beweisen.

Wir denken uns nun die $2r$ Indices $k_{\alpha}$, $l_{\alpha}$ so gewählt, dass durch Zusammensetzung aller der Index Null hervorgeht; dann sind die sechs Grössen $\epsilon^m$ und $\delta^m$ sämmtlich Null; daraus geht hervor, dass unter dieser Voraussetzung die Function $Q$ eine periodische ist. \Pg{113}

Jede so gebildete periodische Function und jede rational aus solchen Quotienten gebildete nennen wir eine Abel'sche Function der Argumente.

Aus dieser Definition folgt unmittelbar folgender Satz:

Ist $\phi (u,\, u',\, u'')$ eine beliebige Abel'sche Function und sind $w,\, w',\, w''$ drei willkürliche Contanten\Sic{93}, so ist $\phi (u+w,\, u'+w',\, u''+w'')$ ebenfalls eine Abel'sche Function.

Der im vorigen Paragraphen bewiesene Satz führt nun unmittelbar zu der algebraischen Darstellung der Abel'schen Functionen durch eine Anzahl von Grössensystemen $(x_0,\, y_0,\, z_0)$, $(x_1,\, y_1,\, z_1)$ etc., die der Gleichung $L = 0$ genügen. Aus diesem Satze geht nämlich Folgendes hervor:

Setzt man in dem Ausdrucke irgend einer Abel'schen Function $\phi (u,\, u',\, u'')$ für die Argumente die Integrale erster Gattung $\int dU$, $\int dU'$, $\int dU''$, ausgedehnt von einer als fest gedachten unteren Grenze $(a,\, b,\, c)$ bis zu einer willkürlichen oberen $(x,\, y,\, z)$, so verwandelt sich die Abel'sche Function in eine rationale Function von $(x,\, y,\, z)$.

Setzt man nun für jedes der Argumente nicht ein Integral, sondern eine Summe von Integralen, die alle aus derselben Differentialfunction entspringen:
\begin{align*}
 u   &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU \right), \displaybreak[1]  \\
 u'  &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU' \right), \displaybreak[1]  \\
 u'' &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU'' \right),
\end{align*}
so wird die Abel'sche Function eine rationale Function sämmtlicher oberen Grenzen $(x_{\alpha},$ $y_{\alpha},\, z_{\alpha})$. Denn sondern wir von den aufgestellten Summen diejenigen Integrale ab, deren obere Grenze der Punkt $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$ ist, so erhalten wir:
\begin{align*}
 u &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU \right) + w, \displaybreak[1] \\[1pt]
 u' &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU' \right) + w', \displaybreak[1] \\[1pt]
\Pg{114}
 u'' &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU'' \right) + w''.
\end{align*}

Nehmen wir nun $x_{\alpha}$, $y_{\alpha}$, $z_{\alpha}$ allein als veränderlich, die übrigen Werthsysteme als constant an, so sind auch $w$, $w'$, $w''$ drei constante Grössen und $\phi(\overline{u}+w$, $\overline{u}'+w'$, $\overline{u}''+w'')$ jedenfalls eine Abel'sche Function von $\overline{u},\, \overline{u}',\, \overline{u}''$. Setzt man hier für $\overline{u}$, $\overline{u}'$, $\overline{u}''$ die von $(a_{\alpha}, b_{\alpha}, c_{\alpha})$ bis $(x_{\alpha}, y_{\alpha}, z_{\alpha})$ ausgedehnten Integrale ein, so verwandelt sich, dem ausgesprochenen Satz zufolge $\phi(\overline{u} + w \cdots)$ in eine rationale Function von $(x_{\alpha}, y_{\alpha}, z_{\alpha})$. Es ist aber dann $\overline{u} + w = u$, $\overline{u}' + w' =u'$, $\overline{u}'' + w'' = u''$; folglich erkennen wir, dass durch die Substitution der Integralsummen für die Argumente die Abel'sche Function $\phi(u,\, u',\, u'')$ in eine rationale Function von $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$ übergeht.

Wir können nun die Formeln für die Darstellung der Argumente in folgender Weise schreiben:
\begin{align*}
 u &= \sum_{\alpha} \left\{ U(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                            U(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'} \right\},   \\
 u' &= \sum_{\alpha} \left\{ U'(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                           U'(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'} \right\},   \\
 u'' &= \sum_{\alpha} \left\{ U''(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                           U''(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'}  \right\},
\end{align*}
wenn wir unter $U(x,\, y,\, z)$, $U'(x,\, y,\, z)$, $U''(x,\, y,\, z)$ die drei Integrale verstehen:
\[
 \int \frac{H \Delta}{2kg R},\qquad
 \int \frac{\overline{H} \Delta}{2kg R},\qquad
 \int \frac{\overline{\overline{H}} \Delta}{2kg R}.
\]
Daraus geht hervor -- wenn wir auf die volle \Example{68}Vieldeutigkeit der Integrale Rücksicht nehmen -- dass die Argumente $u$, $u'$, $u''$ sich nur um ein Periodensystem ändern, wenn zwei der Werthsysteme $(x_{\alpha}, y_{\alpha}, z_{\alpha})$ mit einander vertauscht werden. Die Abel'schen Functionen bleiben mithin vollständig ungeändert, wenn die Werthsysteme $(x_{\alpha}, y_{\alpha}, z_{\alpha})$ beliebig unter einander vertauscht werden. Demnach ergiebt sich folgender Satz:

Setzt man für die Argumente $u$, $u'$, $u''$ irgend einer Abel'schen Function $\phi(u,\, u',\, u'')$ die Integral-Summen:
\[
 u = \sum \biggl\{ \quad
       \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
           {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU \right) \biggr\}
   = \sum \biggl\{ U(x_{\alpha}, y_{\alpha}, z_{\alpha})
                 - U(a_{\alpha}, b_{\alpha}, c_{\alpha})
          \biggr\}  \text{ etc.}
\]
ein, so verwandelt sich dieselbe in eine rationale und symmetrische Function sämmmtlicher\Sic{94} Werthsysteme $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$. Es sind also jetzt die Abel'schen Functionen nicht nur allgemein definirt, sondern es ist auch die Grundlage gegeben zu ihrer Darstellung durch symmetrische Functionen einer Anzahl der Gleichung $L = 0$ genügender Werthsysteme.

\Sect{2-22}{\Pg{115}§~22.}{}{§ 22 [Darstellung der allgemeinen σ-Functionen durch Wurzelfunctionen]}

Es ist klar, dass je nach der Anzahl der Integrale, die man zur Darstellung der Argumente verwendet, und nach der Wahl ihrer unteren Grenzen, die Darstellung der Abel'schen Functionen verschieden ausfallen muss. Die volle Veränderlichkeit ist gewahrt, wenn man die Argumente durch Summen von je drei Integralen ausdrückt mit beliebigen, aber fest gewählten unteren Grenzen. Nimmt man eine der unteren Grenzen, oder beide, noch als willkürlich veränderlich an, so würden sogar zwei Integrale ausreichen. Die Methode zur Darstellung der $\sigma$-Functionen, welche im Folgenden benutzt wird, ist anwendbar unter allen diesen besonderen Annahmen. Wir machen diejenige Annahme, welche zur Darstellung der $\sigma$-Quotienten in der Weber'schen Form führt, weil wir bei dieser Annahme keinerlei algebraischen Schwierigkeiten begegnen. Es seien
\begin{gather*}
(x_0,\, y_0,\, z_0), \quad (x_1,\, y_1,\, z_1), \quad
  (x_2,\, y_2,\, z_2), \quad (x_3,\, y_3,\, z_3);   \\
(a_0,\, b_0,\, c_0), \quad (a_1,\, b_1,\, c_1), \quad
  (a_2,\, b_2,\, c_2), \quad (a_3,\, b_3,\, c_3)
\end{gather*}
acht Werthsysteme, die der Gleichung $L = 0$ genügen; die vier oberen sehen wir als veränderlich, die übrigen als feste Punkte des Gebildes an. Wir setzen dann:
\FA{115-52}\[
\tag{52}
\left\{
\begin{aligned}
 u   =& \sum_{h=0}^3 \left\{ U(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U(a_h,\,  b_h,\,  c_h) \right\},   \\
 u'  =& \sum_{h=0}^3 \left\{ U'(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U'(a_h,\,  b_h,\,  c_h) \right\},   \\
 u'' =& \sum_{h=0}^3 \left\{ U''(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U''(a_h,\,  b_h,\,  c_h) \right\}.
\end{aligned}
\right.
\]
Es wäre erlaubt -- wovon wir indess keinen Gebrauch machen -- ohne die Veränderlichkeit der Argumente zu beschränken, eins der vier Werthsysteme $(x_h,\, y_h,\, z_h)$ als constant anzunehmen. Ueber die vier unteren Grenzen haben wir freie Verfügung. Wir beschränken dieselben durch die Bedingung, dass es eine homogene Function dritter Ordnung $\mathsf{H}$ geben soll, die an diesen vier Punkten verschwindet und ausserdem an den sämmtlichen Doppelpunkten. Diese Function muss die Form haben:
\FA{115-53}\[
\tag{53}
 \mathsf{H} = A H + B H'+ C H''\Sic{95};
\]
denken wir uns also die andere Gleichung $M = 0$ zu Grunde gelegt, so sind die unteren Grenzen der Integrale angenommen als die vier Schnittpunkte der Curve $M = 0$ mit einer gegebenen Graden $\mathsf{H} = 0$.

Wir setzen nun zur Abkürzung:
\[
 U(x_h,\, y_h,\, z_h) = U_h; \quad
 U(a_h,\, b_h,\, c_h) = V_h  \quad
 (h = 0,\, 1,\, 2,\, 3);
\]
\Pg{116} ebenso
\begin{gather*}
  U'(x_h,\, y_h,\, z_h) = U_h', \ \quad
  U'(a_h,\, b_h,\, c_h) = V_h',   \\
  U''(x_h,\, y_h,\, y_h\Sic{96}) = U_h'', \quad
  U''(a_h,\, b_h,\, c_h) = V_h''.
\end{gather*}

Als untere Grenze wird in allen Integralen derselbe feste Punkt angenommen. Dann ist:
\FA{116-54}\[
\tag{54}
 u = \sum_{h=0}^3 (U_h - V_h), \quad
 u' = \sum_h (U_h' - V_h'), \quad
 u'' = \sum_h (U_h'' - V_h'').
\]
Diese Ausdrücke denken wir uns in irgend eine der $64$ Functionen $\sigma(u,\, u',\, u'')_m$ eingesetzt. Nehmen wir die drei letzten Werthsysteme $(x_h,\, y_h,\, z_h)$ als constant an, so ist $\sigma(u,\, u',\, u'')_m$ eine Function von $(x_0,\, y_0,\, z_0)$ allein; und zwar kann diese Function so dargestellt werden:
\[
 \sigma(u,\, u',\, u'')_m = \sigma(U_0+w,\, U_0'+w',\, U_0''+w'')_m,
\]
wo
\[
 U_0 = U(x_0,\, y_0,\, z_0), \quad
 U_0' = U'(x_0,\, y_0,\, z_0), \quad
 U_0'' = U''(x_0,\, y_0,\, z_0)
\]
ist, und $w$, $w'$, $w''$ drei Constanten bedeuten, definirt durch die Gleichungen:
\begin{gather*}
 U_1 + U_2 + U_3 - (V_0 + V_1 + V_2 + V_3) = w,   \\
 U_1' + U_2' + U_3' - (V_0' + V_1' + V_2' + V_3') = w',   \\
 U_1'' + U_2'' + U_3'' - (V_0'' + V_1'' + V_2'' + V_3'') = w''.
\end{gather*}

Wir verstehen nun unter $n$ einen beliebigen der $28$ ungraden Indices, und bilden den Quotienten:
\FA{116-55}\[
\tag{55}
 Q = \frac{\sigma(U_0 + w \cdots)_m   \, \sigma(U_0 - U_1 \cdots)_n \,
            \sigma(U_0 - U_2 \cdots)_n \, \sigma(U_0 - U_3 \cdots)_n}
          {\sigma(U_0 - V_0 \cdots)_n \, \sigma(U_0 - V_1 \cdots)_n \,
            \sigma(U_0 - V_2 \cdots)_n \, \sigma(U_0 - V_3 \cdots)_n}.
\]
Dieser muss sich, da die Gleichungen
\[
 w - U_1 - U_2 - U_3 + V_0 + V_1 + V_2 + V_3 = 0 \text{, etc.}
\]
erfüllt sind, dem in \Go{\Here-s-2-20}{§~20} bewiesenen Satze zufolge darstellen lassen durch eine algebraische Function von $(x_0,\, y_0,\, z_0)$, die durch Multiplication mit dem Factor $\eta_{mn}^0$ in eine rationale übergeht. (Unter $\eta_{mn}^0$ verstehen wir dieselbe Function von $(x_0,\, y_0,\, z_0)$, die $\eta_{mn}$ von $(x,\, y,\, z)$ ist.)

Wir wollen $(x,\, y,\, z)$ anstatt des veränderlichen Werthsystems $(x_0,\, y_0,\, z_0)$, und entsprechend $U$, $U'$, $U''$ für $U_0$, $U_0'$, $U_0''$ schreiben. Untersuchen wir jetzt, an welchen Stellen der Quotient $Q$ verschwindet und unendlich wird. Bis auf den Factor $\sigma(U + w \cdots)_m$, der nirgends unendlich wird, sind alle Grössen, die in dem Ausdruck $Q$ vorkommen, specielle $\sigma$-Functionen von der früher betrachteten Art, die in dem Punktepaare $(n)$, und ausserdem jede nur noch an einer Stelle verschwinden; nämlich $\sigma(U - U_1 \cdots)_n$ im Punkte $(x_1,\, y_1,\, z_1)$, $\sigma(U - U_2 \cdots)_n$ im Punkte $(x_2,\, y_2,\, z_2)$, $\sigma(U - V_0 \cdots)_n$ im Punkte $(a_0,\, b_0,\, c_0)$ etc. Der Nenner von $Q$ verschwindet also in den vier von den Doppelpunkten \Pg{117} verschiedenen Nullpunkten der Function $\mathsf{H}$ von der ersten Ordnung, und in dem Punktepaare $(n)$ von der vierten Ordnung; der Zähler verschwindet in dem Punktepaare $(n)$ von der dritten Ordnung, und in den drei Punkten $(x_h,\, y_h,\, z_h)$ $(h=1,\, 2,\, 3)$ von der ersten Ordnung. Der Quotient ist eine algebraische Function, die überall den Charakter einer rationalen hat; die Anzahl ihrer Nullpunkte muss daher gleich der Anzahl der Stellen sein, in denen sie unendlich wird; daraus folgt, dass die Function $\sigma(u,\, u',\, u'')_m$, als abhängig von einem der Werthsysteme $(x_h,\, y_h,\, z_h)$ aufgefasst, an drei Punkten verschwindet.

Demnach ist der Quotient $Q$ als Function von $(x,\, y,\, z)$ definirt durch folgende Bedingungen:

Erstens.\quad Durch Multiplication mit dem Factor $\eta_{mn}$ geht $Q$ in eine rationale Function von $(x,\, y,\, z)$ über.

Zweitens.\quad $Q$ wird unendlich, und zwar von der ersten Ordnung, nur in sechs Punkten, nämlich den vier von den Doppelpunkten verschiedenen Punkten, in denen $\mathsf{H}=0$ ist, und dem Punktepaare $(n)$.

Drittens.\quad $Q$ verschwindet in den drei willkürlich gegebenen Stellen $(x_h,\, y_h,\, z_h)$ $(h=1,\,2,\,3)$.

Durch diese Bedingungen ist die Function $Q$ bestimmt bis auf einen von $(x,\, y,\, z)$ unabhängigen Factor. Dies wird so bewiesen:

Angenommen, dass die Function $Q$ durch die aufgestellten Bedingungen noch nicht bestimmt wäre, so müsste es, wie auch die Punkte $(x_h,\, y_h,\, z_h)$ gewählt sind, zwei Functionen $Q$ und $Q'$ von nicht constantem Verhältniss geben, die den Bedingungen genügen. Wir bestimmen zuerst eine solche Function $Q$. Diese verschwindet an sechs Stellen; also ausser den Stellen $(x_h,\, y_h,\, z_h)$ in drei ferneren $(x_h',\, y_h',\, z_h')$ $(h=1,\,2,\,3)$. Setzen wir nun in den gegebenen Bedingungen diese neuen drei Stellen an Stelle der Punkte $(x_h,\, y_h,\, z_h)$, so ist zunächst $Q$ eine Function der verlangten Art. Dann aber müsste eine zweite Function $Q'$ existiren, die ebenfalls den Bedingungen genügt, und deren Verhältniss zu $Q$ nicht constant ist. Der Quotient $\dfrac{Q'}{Q}$ wäre dann eine rationale Function, die nur an den drei willkürlich gewählten Stellen, und zwar von der ersten Ordnung, unendlich wird. Eine solche Function existirt aber nicht.

Die Aufgabe, die Function $Q$ darzustellen, wird nun dadurch gelöst, dass man vier specielle Functionen
\[
  P_m, \quad Q_m, \quad R_m, \quad S_m
\]
aufstellt, zwischen denen keine lineare Gleichung besteht, und die den ersten beiden Bedingungen Genüge leisten. Dies ist sehr leicht, wenn wir den von Herrn Weber in die Theorie eingeführten Begriff der \Example{71}Wurzelfunctionen anwenden. Wir sehen hierbei nicht $x,\, y,\, z$, sondern $H,\overline{H},\overline{\overline{H}}$ als ursprüngliche Veränderliche an. \Pg{118}

Es sei $r$ eine gegebene positive ganze Zahl. Dann können wir den Index $m$ auf verschiedene Arten in ein Product von $r$ ungraden Indices zerlegen:
\[
  m=abc\cdots e, \quad m=a'b'c'\cdots e' \text{ etc.}
\]
Diesen Zerlegungen entsprechend kann man die Producte:
\[
  P=\sqrt{\smash[b]{H_a}}\sqrt{\smash[b]{H_b}}\sqrt{\smash[b]{H_c}}\cdots \sqrt{\smash[b]{H_e}}, \quad
  P'=\sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}}\cdots \sqrt{\smash[b]{H_{e'}}}, \text{ etc.}
\]
bilden. Jedes dieser Producte und jedes lineare Aggregat derselben $cP+c'P'+$ etc.\ nennt Herr Weber eine Wurzelfunction $r$ter Ordnung mit dem Index $m$.

Für $r=1$ giebt es nur dann Wurzelfunctionen, wenn der Index $m$ ungrade ist, und zwar auch dann nur die Grösse $\sqrt{\smash[b]{H_m}}$ oder $c\, \sqrt{\smash[b]{H_m}}$ selbst. Für $r=2$ sind, wenn $m=0$ ist, die Wurzelfunctionen identisch mit den aus $H$, $\overline{H}$, $\overline{\overline{H}}$ linear gebildeten Ausdrücken; es giebt also für $m=0,\,r=2$ drei linear unabhängige Wurzelfunctionen. Ist dagegen $r=2$, und $m$ von $0$ verschieden, so wissen wir aus \Go{\Here-s-2-9}{§~9}, dass sich sechs Producte
\[
  \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}, \quad
  \sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}} \text{ etc.}
\]
bilden lassen, von der Beschaffenheit, dass $ab=a'b'$ etc.\ $=m$ ist, dass aber zwischen je dreien derselben eine lineare Gleichung besteht. Die Anzahl der linear unabhängigen Wurzelfunctionen zweiter Ordnung mit dem Index $m$ ist also gleich 3, wenn $m=0$ ist, $=2$, wenn $m$ von $0$ verschieden ist.

Ueber die Wurzelfunctionen gelten nun folgende allgemeine Sätze:

I. \quad Der Quotient zweier Wurzelfunctionen gleicher Ordnung, deren eine zum Index $m$, die andre zum Index $n$ gehört, ist eine mit dem Factor $\eta_{mn}$ behaftete algebraische Function; also eine rationale, wenn $m=n$ ist.

Dies ist unmittelbar einleuchtend, da der Quotient je zweier Glieder des Zählers und Nenners eine mit dem Factor $\eta_{mn}$ behaftete Function ist. Dividirt man ferner eine Wurzelfunction $r$ter Ordnung durch eins ihrer Glieder:
\[
  \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}\cdots \sqrt{\smash[b]{H_e}},
\]
so verschwindet der Nenner genau in $2r$ Punkten, nämlich den Berührungspunkten der $r$ Doppeltangenten $H_a=0, H_b=0\cdots H_e=0$; da der Quotient eine rationale Function ist, so muss auch der Zähler in eben so vielen Punkten verschwinden. Es gilt also der Satz:

II. \quad Jede Wurzelfunction $r$ter Ordnung verschwindet in $2r$ Punkten.

Daraus wiederum geht, für $r>2$, hervor:

III. \quad Die Anzahl der linear unabhängigen Wurzelfunctionen $r$ter Ordnung mit dem Index $m$ ist nicht grösser als $2r-2$. Oder: Zwischen je $2r-1$ Functionen dieser Art besteht eine lineare homogene Gleichung. \Pg{119}

Denn wenn wirklich $2r-2$ linear unabhängige Functionen dieser Art existiren, so lässt sich eine Wurzelfunction $r$ter Ordnung mit dem Index $m$ bestimmen, die an $2r-3$ willkürlich gewählten Punkten $p_1,\, p_2,\cdots p_{2r-3}$ verschwindet. Diese verschwindet ausserdem nur noch in drei Punkten $p_{2r-2}$, $p_{2r-1}$, $p_{2r}$. Wir nennen diese Function $W$ und bilden nun eine zweite Function $W'$ derselben Art, die an den $2r-3$ Stellen: $p_{2r}$, $p_{2r-1}$, $p_{2r-2}$, $p_{2r-3},\cdots p_{4}$ verschwindet. Angenommen nun, dass der obige Satz nicht richtig wäre, so würden wir $W'$ so bestimmen können, dass das Verhältniss $\dfrac{W'}{W}$ keine Constante ist; dieses Verhältniss ist aber jedenfalls eine rationale Function, nach dem ersten Satze; wir hätten also eine rationale Function, die nur an den drei willkürlichen Stellen $p_1$, $p_2$, $p_3$, und zwar von der ersten Ordnung, unendlich wird. Dies ist unmöglich.

Aus dem letzten Satze geht, für $r = 3$, hervor, dass es nicht mehr als vier linear unabhängige Wurzelfunctionen dritter Ordnung mit dem Index $m$ giebt. Diese können wir auf folgende Weise bilden.

Wir wählen irgend einen Index $p$ von der Beschaffenheit, dass $p m$ grade ist, und zerlegen $p$ in zwei ungrade Indices $k$, $l$. $k m$ und $l m$ sind dann von $0$ verschieden, denn wäre  z.~B.\ $km = 0$, so wäre $klm = l,$ was nicht möglich ist, da $klm$ als grade, $l$ als ungrade vorausgesetzt ist. Es giebt deshalb genau zwei linear unabhängige Wurzelfunctionen zweiter Ordnung mit dem Index $km$, und zwei mit dem Index $lm$. Wir bezeichnen von diesen vier Functionen (die im Uebrigen beliebig gewählt sein können) die beiden ersteren durch $A_{km}$, $B_{km}$, die letzteren durch $A_{lm}$, $B_{lm}$. Es sind dann
\FA{119-56}\[
\tag{56}
p_m = A_{km}\sqrt{\smash[b]{H_k}}, \quad
q_m = B_{km} \sqrt{\smash[b]{H_k}}, \quad
r_m = A_{lm}\sqrt{\smash[b]{H_l}}, \quad
s_m = B_{lm}\sqrt{\smash[b]{H_l}}
\]
vier Wurzelfunctionen dritter Ordnung, von denen wir behaupten, dass sie von einander linear unabhängig sind.

Denn angenommen, es bestehe zwischen ihnen eine lineare Gleichung, so würde also eine Gleichung existiren von der Form:
\[
W_{km}\sqrt{\smash[b]{H_k}} + W_{lm}\sqrt{\smash[b]{H_l}}=0,
\]
wo $W_{km}$ eine Wurzelfunction zweiter Ordnung mit dem Index $km$, $W_{lm}$ mit dem Index $lm$ bedeutet. Aus dieser Gleichung geht hervor, dass $W_{km}$ in den beiden Berührungspunkten der Tangente $H_l = 0$ verschwinden müsste. Zerlegen wir jetzt den Index $km$ in zwei ungrade Indices $a, b$ und bilden das Product
\[
W_{km}\sqrt{\smash[b]{H_a}}\sqrt{\smash[b]{H_b}},
\]
so lässt sich dieses, einem in \Go{\Here-s-2-9}{§~9} bewiesenen Satze zufolge (\Go{\Here-p-63}{S.~63}) darstellen durch eine homogene quadratische Function der Grössen $H$, $\overline{H}$, $\overline{\overline{H}}$. Es müsste also eine homogene quadratische Function $G$ dieser Grössen existiren, die in den sechs Berührungspunkten der \Pg{120} Tangenten $H_a$, $H_b$, $H_l$ verschwindet. Es sei $d$ ein neuer ungrader Index. Bilden wir dann den Quotienten:
\[
 \frac{G^2}{H_a H_b H_l H_d},
\]
so hätten wir in diesem eine rationale Function der Verhältnisse $H: \overline{H}: \overline{\overline{H}}$, die nur in Berührungspunkten der Tangente $H_d = 0$ unendlich wird, und zwar von der zweiten Ordnung. Functionen von derselben Beschaffenheit sind
\[
 \frac{H}{H_d}, \quad
 \frac{\overline{H}}{H_d}, \quad
 \frac{\overline{\overline{H}}}{H_d}.
\]
Zwischen diesen vier Grössen muss eine lineare homogene Relation stattfinden. Denn wir würden sonst ein Aggregat derselben bilden können, welches nur vom zweiten Grade ist. Es muss also
\[
\frac{G^2}{H_a H_b H_l H_d}
= A \frac{H}{H_d} + B \frac{\overline{H}}{H_d}
+ C \frac{\overline{\overline{H}}}{H_d},
\]
oder:
\[
G^2 = H_a H_b H_l( A H + B\overline{H} + C\overline{\overline{H}} )
\]
sein, wo $A$, $B$, $C$ constante Coefficienten bedeuten. Aus dieser Gleichung geht hervor, dass die Linie $A H + B\overline{H} + C\overline{\overline{H}} = 0$ ebenfalls eine Doppeltangente sein muss. Da es aber nur die $28$ Doppeltangenten giebt, so muss $A H + B\overline{H} + C\overline{\overline{H}} = H_c$ sein, wo $c$ einen der $28$ ungraden Indices bedeutet.

Wir erhalten demnach
\[
G = \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}
\sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}},
\]
oder, da $G = \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}} A_{km}$ ist,
\[
A_{km} = \sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}}.
\]
Nun ist
\[
\frac{A_{km}}{\sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}}}
\]
eine mit dem Factor $\eta_{klmc}$ behaftete Function. Ist diese constant, so muss $klmc = 0$, oder $klm = c$ sein. Dies aber widerspricht unsern Voraussetzungen; denn wir haben den Index $klm$ als grade angenommen, und der Index $c$ ist ungrade.

Dadurch ist bewiesen, dass zwischen den vier Grössen $p_m$, $q_m$, $r_m$, $s_m$, welche wir aufgestellt haben, keine lineare Gleichung besteht. Dividiren wir jetzt jede derselben durch das Product $\mathsf{H} \sqrt{\smash[b]{H_n}}$, welches eine Wurzelfunction dritter Ordnung mit dem Index $n$ ist, so ist jeder der Quotienten
\FA{120-56}\[
\tag{56}
 P_m = \frac{p_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 Q_m = \frac{q_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 R_m = \frac{r_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 S_m = \frac{s_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}
\]
\Pg{121} nach dem ersten Satze eine mit dem Factor $\eta_{mn}$ behaftete algebraische Function, die offenbar nur in den vier Schnittpunkten der Linie $\mathsf{H} = 0$ und den beiden Berührungspunkten der Tangente $H_n = 0$ unendlich wird, an allen sechs Punkten nur von der ersten Ordnung. Diese vier Functionen genügen also den ersten beiden Bedingungen, welche für die Function $Q$ aufgestellt worden sind. Dasselbe gilt von jedem linearen Aggregat derselben; und da zwischen $P_m$, $Q_m$, $R_m$, $S_m$ keine homogene lineare Gleichung besteht, so können die Coefficienten dieses Aggregats:
\[
AP_m + BQ_m + CR_m + DS_m
\]
so bestimmt werden, dass dasselbe in den Punkten $(x_h,\, y_h,\, z_h)\, (h=1,\, 2,\, 3)$ verschwindet. Damit ist aber die Function $Q$ bis auf einen von $(x,\, y,\, z)$ unabhängigen Factor bestimmt.

Wir bezeichnen durch
\[
p^{(h)}_m, \quad q^{(h)}_m, \quad r^{(h)}_m, \quad s^{(h)}_m
\]
die Werthe, welche die Wurzelfunctionen $p_m$, $q_m$, $r_m$, $s_m$ annehmen, wenn $(x_h,\, y_h,\, z_h)$ für $(x,\, y,\, z)$ gesetzt wird. Die Verhältnisse der Coefficienten $A$, $B$, $C$, $D$ sind dann bestimmt durch die drei Gleichungen:
\[
Ap^{(h)}_m + Bq^{(h)}_m + Cr^{(h)}_m + Ds^{(h)}_m = 0 \quad (h = 1,\, 2,\, 3).
\]
Die Function $Q$ nimmt also die Form an:
\[
Q = \frac{Q_0}{\mathsf{H}\sqrt{\smash[b]{H_n}}}
\begin{vmatrix}
 p_m       &q_m   &r_m   &s_m  \\
 p^{(1)}_m &\cdot &\cdot &\cdot\\
 p^{(2)}_m &\cdot &\cdot &\cdot\\
 p^{(3)}_m &\cdot &\cdot &\cdot
\end{vmatrix},
\]
wo $Q_0$ einen von $x$, $y$, $z$ unabhängigen Factor bedeutet. Wir führen jetzt wieder $(x_0$, $y_0$, $z_0)$ für $(x$, $y$, $z)$ ein, und bezeichnen die Determinante:
\FA{121-57}\[
\tag{57}
\begin{vmatrix}
p^0_m &q^0_m &r^0_m &s^0_m \\
p^1_m &q^1_m &r^1_m &s^1_m \\
p^2_m &q^2_m &r^2_m &s^2_m \\
p^3_m &q^3_m &r^3_m &s^3_m
\end{vmatrix}
\text{ mit } D_m.
\]
Diese Determinante ist eine alternirende Function der vier Werthsysteme. Aufgefasst als Function von $(x_0,\, y_0,\, z_0)$ verschwindet sie, da sie eine Wurzelfunction dritter Ordnung ist, an sechs Punkten. Von diesen sind drei bekannt, nämlich die Punkte $(x_h,\, y_h,\, z_h)\, (h = 1,\, 2,\, 3)$; die drei übrigen müssen die Nullpunkte der Function $\sigma(U_0 + w \cdots)_m$, oder $\sigma(u,\, u',$ $u'')_m$ sein. Nun kommen in dem Determinanten-Ausdruck $D_m$ die vier Punkte $(a_h,\, b_h,\, c_h)$ gar nicht vor; daraus ergiebt sich: \Pg{122}

Die drei Punkte, in denen die Function $\sigma(u,\, u',\, u'')_m$, als abhängig von $(x_0$, $y_0,\, z_0)$ aufgefasst, verschwindet, sind unabhängig von der Lage der die Curve $M = 0$ durchschneidenden Linie $\mathsf{H} = 0$.

Wir haben also jetzt zur Darstellung der allgemeinen $\sigma$-Function folgende Gleichung:
\[
 \frac{\sigma(u,\, u',\, u'')_m
        \prod\limits_{h=1}^3 \left\{ \sigma(U_0 - U_h \cdots)_n \right\}}
      {\prod\limits_{k=0}^3 \left\{ \sigma(U_0 - V_k \cdots)_n \right\}}
=  \frac{Q_0 D_m}{\mathsf{H}^0 \sqrt{\smash[b]{H_n^0}}}.
\]

Diese Gleichung multipliciren wir im Zähler mit
\[
 \sigma(U_1 - U_2 \cdots)_n \,
 \sigma(U_1 - U_3 \cdots)_n \,
 \sigma(U_2 - U_3 \cdots)_n,
\]
im Nenner mit
\[
 \prod_{k=0}^3 \left\{ \sigma(U_1 - V_k \cdots)_n \right\} \,
 \prod_{k=0}^3 \left\{ \sigma(U_2 - V_k \cdots)_n \right\} \,
 \prod_{k=0}^3 \left\{ \sigma(U_3 - V_k \cdots)_n \right\}.
\]
Alle diese Factoren sind von $(x_0,\, y_0,\, z_0)$ unabhängig; es ändert sich also auf der rechten Seite nur der Werth des von $(x_0,\, y_0,\, z_0)$ unabhängigen Factors $Q_0$. Endlich ersetzen wir $\mathsf{H}^0$ (oder $\mathsf{H}(x_0,\, y_0,\, z_0)$) durch das Product
\[
  \prod_{k=0}^3 \{ \mathsf{H}(x_k, y_k, z_k) \}
= \prod_{k=0}^3 \{ \mathsf{H}^{(k)} \},
\]
und $\sqrt{\smash[b]{H_n^0}}$ durch $\prod\limits_{k=0}^3 \left\{ \sqrt{\smash[b]{H_0^{(k)}}}\Sic{97} \right\}$. Dadurch tritt gleichfalls zu $Q$ nur ein von $(x_0,\, y_0,\, z_0)$ unabhängiger Factor hinzu. Auf diese Weise erhalten wir:
\[
 \sigma(u,\, u',\, u'')_m \,
 \frac{\prod\limits_{h>k} \left\{ \sigma(U_k - U_h \cdots)_n \right\}}
      {\prod\limits_{k=0}^3 \prod\limits_{h=0}^3
                    \left\{ \sigma(U_h - V_k \cdots)_n \right\}}
=
 \frac{Q_0 D_m\Sic{98}}
      {\prod\limits_{k=0}^3
           \left\{ \mathsf{H}^{(k)} \sqrt{\smash[b]{H_n^{(k)}}} \right\}},
\]
wo $\overline{Q}_0$, ebenso wie vorhin $Q_0$, einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor bedeutet, und $\mathsf{H}^{(k)}$, $\sqrt{\smash[b]{H_n^{(k)}}}$ dieselben Functionen von $(x_k,\, y_k,\, z_k)$ sind, wie $\mathsf{H}$ und $\sqrt{\smash[b]{H_n}}$ von $(x,\, y,\, z)$.

Nun ist leicht einzusehen, dass der Factor $\overline{Q}_0$ nicht nur von $(x_0,\, y_0,\, z_0)$, sondern auch von den drei übrigen veränderlichen Werthsystemen unabhängig ist. Denn es ist
\[
 \sigma(U_k - U_h \cdots)_n = -\sigma(U_h - U_k \cdots)_n
\]
eine alternirende Function der beiden Werthsysteme $(x_k,\, y_k,\, z_k)$ und $(x_h,\, y_h,\, z_h)$; also das Product
\[
 \prod_{h>k} \left\{ \sigma(U_k - U_h \cdots)_n \right\}
\]
\Pg{123} eine alternirende Function aller vier Werthsysteme. Dieselbe Eigenschaft hat die Determinante $D_m$. Die übrigen Factoren dagegen
\begin{align*}
  &\sigma(u,\, u',\, u'')_m,\\
  &\prod_{k=0}^3\prod_{h=0}^3\left\{\sigma(U_h-V_k\cdots)_n\right\},\\
  &\prod_{k=0}^3\left\{\mathsf{H}^{(k)}\sqrt{\smash[b]{H_n^{(k)}}}\right\}
\end{align*}
sind symmetrisch in Bezug auf die vier Werthsysteme. Es muss daher der Factor $\overline{Q}_0$ ungeändert bleiben, wenn wir die vier Werthsysteme $(x_h,\, y_h,\, z_h)$ beliebig unter einander vertauschen. Nun ist $\overline{Q}_0$ unabhängig von $(x_0,\, y_0,\, z_0)$; daher ist er auch unabhängig von den übrigen drei Werthsystemen, d.~h.\ eine von den Argumenten $u$, $u'$, $u''$ unabhängige Constante. Bis auf diesen constanten Factor ist demnach die Function $\sigma(u,\, u',\, u'')_m$ vollständig bestimmt, und gegeben durch den Ausdruck:
\FA{123-58}\[
\tag{58}
  \sigma(u,\, u',\, u'')_m  = \frac{\overline{Q}_0D_m}
{\prod\limits_{k=0}^3 \left\{\mathsf{H}^{(k)}\sqrt{\smash[b]{H_n^{(k)}}}\right\}}
  \frac{\prod\limits_{k=0}^3 \prod\limits_{h=0}^3
  \left\{\sigma(U_h-V_k\cdots)_n \right\}}
    {\prod\limits_{h>k} \left\{\sigma(U_k-U_h\cdots)_n \right\}}.
\]
Hiermit ist die allgemeine $\sigma$-Function ausgedrückt durch die früher definirten speciellen, in denen jedes Argument durch ein Integral dargestellt wird. Das Wesentliche dieser Darstellung ist, dass in derselben zunächst ein Factor voransteht, der eine algebraische -- und zwar alternirende -- Function der vier Werthsysteme ist, die nur an festen Stellen unendlich wird; dann der Zähler vier transcendente Functionen
\[
  \phi(x_h,\, y_h,\, z_h)=
  \prod_{k=0}^3 \left\{\sigma(U_h-V_k\cdots)_n \right\} \quad
  (h=0,\, 1,\, 2,\, 3)
\]
enthält, deren jede nur von einem Werthsystem abhängt; endlich der Nenner sechs transcendente Functionen enthält, deren jede nur von zwei Werthsystemen abhängt:
\[
  \phi(x_h,\, y_h,\, z_h;\, x_k,\, y_k,\, z_k)=\sigma(U_h-U_k\cdots)_n,
\]
und zwar so, dass sie ihr Zeichen ändert, wenn die beiden Werthsysteme vertauscht werden.

Bildet man jetzt den Quotienten zweier Functionen $\sigma(u,\, u',\, u'')_m$, so erhält man
\FA{123-59}\[
\tag{59}
  \frac{\sigma_m}{\sigma_n} = C\, \frac{D_m}{D_n},
\]
wo $C$ einen constanten Factor bedeutet. $D_m$ und $D_n$ sind alternirende Functionen der vier Werthsysteme, und, wenn wir sie als abhängig \Pg{124} von einem derselben auffassen, begrifflich fixirt als diejenigen Wurzelfunctionen dritter Ordnung mit den Indices $m$ und $n$, die an den drei übrigen Stellen verschwinden. Diese Functionen können daher in sehr verschiedener Form ausgedrückt werden, die sich aber alle nur durch constante Factoren unterscheiden. Wenn wir eine bestimmte Form der Darstellung gewählt haben, so kommt es darauf an, den Factor $C$ zu bestimmen. Wir werden zeigen, auf welche Weise dies geschehen kann, werden aber die Untersuchung nicht durchführen, weil dieselbe kaum von wesentlichem Nutzen sein würde. Denn obwohl die Grössen $D_m$ ihrem Wesen nach einfach definirt sind, so sind sie doch in ihrer Form zu unsymmetrisch und complicirt, als dass die Einführung dieser Ausdrücke für die $\sigma$-Quotienten in algebraische Probleme -- wie etwa das der Verification der $\sigma$-Relationen -- vortheilhaft sein könnte.

\Sect{2-23}{§~23.}{}{§ 23 [Umkehrung des Satzes von § 20; das Abel'sche Theorem]}

Einige der nun folgenden Sätze beruhen auf einer \Example{64}Umkehrung des in \Go{\Here-s-2-20}{§~20} bewiesenen Theorems. Es seien wieder $U$, $U'$, $U''$ die drei Normal-Integrale, ausgedehnt von einer festen unteren Grenze $(a,\, b,\, c)$ bis zum Punkte $(x,\, y,\, z)$, und wir bilden wieder ein Product von $\sigma$-Quotienten
\[
Q=\prod^{r-1}_{\alpha=0}\left\{
\frac{\sigma (U+v_{\alpha} \cdots)_{k_{\alpha}}}
     {\sigma (U+w_{\alpha} \cdots)_{l_{\alpha}}}  \right\}.
\]
Die $2r$ Systeme von je drei Constanten:
\[
v_{\alpha},\, v_{\alpha}',\, v_{\alpha}''; \quad
w_{\alpha},\, w_{\alpha}',\, w_{\alpha}'' \quad
(\alpha = 0,\,1 \cdots r-1)
\]
mögen vorläufig ganz unbestimmt bleiben; das Product aller Indices $k$, $l$ soll wieder mit $m$ bezeichnet werden. Wir nehmen nun an, dass dieser Quotient sich in der Form
\[
\Phi\, \eta_m R(x,\, y,\, z)
\]
darstellen lasse, wo $\eta_m R(x,\, y,\, z)$ eine mit dem Factor $\eta_m$ behaftete algebraische Function von $x$, $y$, $z$ bedeuten soll, $\Phi$ dagegen eine Function, die an keiner Stelle Null oder unendlich wird. Es lässt sich dann beweisen, dass die Summen
\[
 \sum (v_{\alpha} - w_{\alpha} ), \quad
 \sum (v_{\alpha}' - w_{\alpha}' ), \quad
 \sum (v_{\alpha}'' - w_{\alpha}'' )
\]
gleich einem vollständigen Periodensystem, und der Factor $\Phi$ eine Exponentialgrösse sein muss, deren Exponent ein Integral erster Gattung ist.

Um dies zu zeigen, multipliciren wir $Q$ mit noch einem neuen $\sigma$-Quotienten:
\[
\frac{\sigma (U+v \cdots )_0}{\sigma (U+w \cdots )_0},
\]
die Constanten $w$, $w'$, $w''$ nehmen wir beliebig an; $v$, $v'$, $v''$ dagegen bestimmen wir so, dass die Gleichungen \Pg{125}
\begin{align*}
  v  - w  +\sum_{\alpha=0}^{r-1}({v_\alpha}  -{w_\alpha}  )&=0,\\
  v' - w' +\sum_{\alpha=0}^{r-1}({v'_\alpha} -{w'_\alpha} )&=0,\\
  v''- w''+\sum_{\alpha=0}^{r-1}({v''_\alpha}-{w''_\alpha})&=0
\end{align*}
befriedigt werden. Das Product
\[
  Q\, \frac{\sigma(U+v\cdots)_0}{\sigma(U+w\cdots)_0}
\]
ist dann, dem bewiesenen Theorem zufolge, eine mit dem Factor $\eta_m$ behaftete algebraische Function von $(x,\, y,\, z)$. Da nun
\[
  Q = \Phi\, \eta_m R(x,\, y,\, z)
\]
ist, so folgt hieraus:
\[
  \Phi\, \frac{\sigma(U+v\cdots)_0}{\sigma(U+w\cdots)_0}=R'(x,\, y,\, z),
\]
wo $R'(x,\, y,\, z)$ eine rationale Function bedeutet. Setzen wir jetzt für $(x,\, y,\, z)$ das Werthsystem $(x_0,\, y_0,\, z_0)$, welches wir als veränderlich auffassen -- wodurch $U$ in $U_0$, $U'$ in $U_0'$, $U''$ in $U_0''$ übergeht, dagegen
\[
  U_1+U_2+U_3-V_0-V_1-V_2-V_3
\]
für $w$, und die entsprechenden Ausdrücke für $w'$, $w''$, und bezeichnen die Constanten $v-w$, $v'-w'$, $v''-w''$, welche durch die drei Gleichungen
\[
  v-w+\sum_{\alpha=0}^{r-1}(v_\alpha-w_\alpha)=0, \text{ etc.}
\]
bestimmt sind, durch $h$, $h'$, $h''$, so erhalten wir:
\[
  \Phi^0\, \frac{\sigma(u+h\cdots)_0}{\sigma(u\cdots)_0}=R'(x_0,\, y_0,\, z_0).
\]
Hier bedeutet $\Phi\Sic{99}$ eine Function von $(x_0,\, y_0,\, z_0)$, welche nie unendlich wird; die rationale Function $R'(x_0,\, y_0,\, z_0)$ könnte also nur dann unendlich werden, wenn $\sigma(u,\, u',\, u'')_0$ verschwindet. Die drei Punkte, in denen dies geschieht, sind algebraisch bestimmt, nämlich als die von $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ verschiedenen Nullpunkte $(x_1',\, y_1',\, z_1')$ $(x_2',\, y_2',\, z_2')$ $(x_3',\, y_3',\, z_3')$ der Function $D_0$. Die beiden Systeme von je drei Punkten $(x_h,\, y_h,\, z_h)$ und $(x_h',\, y_h',\, z_h')$ sind wechselseitig durch einander bestimmt; das eine System kann daher ebensogut als unabhängig aufgefasst werden. Demnach ist $R'(x_0,\, y_0,\, z_0)$ eine rationale Function, die nur an drei Punkten von willkürlicher Lage unendlich werden kann. Eine solche Function existirt nicht ausser der Constanten; daher muss \Pg{126}
\[
  R'(x_0,\, y_0,\, z_0)=c
\]
sein, wo $c$ eine Constante bedeutet. Daraus geht nun hervor, dass der Quotient
\[
  \frac{\sigma(u+h\cdots)_0}{\sigma(u \cdots)\Sic{100}},
\]
als abhängig von  $(x_0,\, y_0,\, z_0)$ aufgefasst, an keiner Stelle Null oder unendlich wird. Da dieser Quotient nun symmetrisch in Bezug auf die vier Werthsysteme $(x_h$, $y_h$, $z_h)$ ist, so folgt, dass dieser Quotient, auch als Function von $u$, $u'$, $u''$ aufgefasst, für alle endlichen Werthe dieser Argumente einen endlichen, von Null verschiedenen Werth hat.

Vermehrt man nun in dieser Function die Argumente um ein Periodensystem, so ändert sich dieselbe nur um einen constanten Factor. Aus beiden Eigenschaften zusammen folgt, dass dieser Quotient eine Exponentialgrösse sein muss, deren Exponent eine lineare Function von $u$, $u'$, $u''$ ist. Hieraus aber ergiebt sich, dass das Grössensystem $h$, $h'$, $h'' $ ein Periodensystem sein muss. Wir erhalten also:
\begin{gather*}
 h=2\widetilde{\omega}, \quad h'= 2 \widetilde{\omega}', \quad h''=2\widetilde{\omega}'';  \\
\frac{\sigma(u+h\cdots)_0}{\sigma(u\cdots)_0} = e^{\eta(u,\, u',\, u'';\, p\, q)};
\end{gather*}
daher
\begin{align*}
 \Phi_0\Sic{101} &=  c\, e^{-\eta(u,\, u',\, u'';\, p\, q)}, \\
 &= c' e^{-(2\widetilde{\eta}U_0+2\widetilde{\eta}'U'_0
           +2\widetilde{\eta}'' U''_0  )}.
\end{align*}
Damit ist die Umkehrung bewiesen. Man sieht hier zugleich, dass man durch Hinzufügung eines Periodensystems zu einem beliebigen der $2 r$ Grössensysteme $(v_{\alpha}$, $v_{\alpha}'$, $v_{\alpha}'')$, $(w_{\alpha}$, $w_{\alpha}'$, $w_{\alpha}'')$ bewirken kann, dass gradezu
\[
   \sum_{\alpha =0}^{r-1} (v-w_{\alpha}\Sic{102})=0, \quad
   \sum_{\alpha =0}^{r-1} (v_{\alpha}'-w_{\alpha}')=0, \quad
   \sum_{\alpha =0}^{r-1} (v_{\alpha}''-w_{\alpha}'')=0
\]
wird; der Factor $\Phi$ wird dann eine Constante.

Aus diesem Satze folgt zunächst das \Example{2}Abel'sche Theorem. Bezeichnen wir durch
\[
(x_{\alpha},\, y_{\alpha},\, z_{\alpha}) \ (\alpha =0,\, 1\cdots r-1)
\]
die Punkte, in denen eine rationale Function $r$ten Grades von $(x,\, y,\, z)$ verschwindet, und durch
\[
 (x'_{\alpha},\, y'_{\alpha},\, z'_{\alpha})\ (\alpha =0,\, 1\cdots r-1)
\]
diejenigen, in denen sie unendlich wird, und bildet man das Product:
\[
Q= \prod_{\alpha =0}^{r-1}\left\{\frac{\sigma
(U(x,\, y,\, z)-U(x_{\alpha},\, y_{\alpha},\, z_{\alpha})\cdots)_n} {\sigma
(U(x,\, y,\, z)-U(x'_{\alpha},\, y'_{\alpha},\, z'_{\alpha})\cdots)_n} \right\}
\]
(unter $\sigma_n$ verstehen wir irgend eine ungrade Function), so wird dieser Quotient genau an denselben Stellen und von derselben Ordnung Null \Pg{127} und unendlich, wie die gegebene rationale Function $R(x,\, y,\, z)$ selbst. Denn wir wissen, dass, wenn in der Function $\sigma(u,\, u',\, u'')_n$ für die Argumente $u$, $u'$, $u''$ die Differenzen
\begin{gather*}
 U(x,\, y,\, z)   - U(x',\, y',\, z'),\qquad
 U'(x,\, y,\, z)  - U'(x',\, y',\, z'),   \\
 U''(x,\, y,\, z) - U''(x',\, y',\, z')
\end{gather*}
eingesetzt werden, $\sigma_n$ in eine Function von $(x,\, y,\, z)$ übergeht, die nur im Punkte $(x',\, y',\, z')$ und dem festen Punktepaare $(n)$ verschwindet. -- Demnach ist
\[
 Q = \Phi\, R(x,\, y,\, z),
\]
wo $\Phi$ einen Factor bedeutet, der nirgends verschwindet, noch unendlich wird. Wenden wir nun den oben bewiesenen Satz an, so erhalten wir:
\FA{127-60}\[
\tag{60}
\left\{
 \begin{aligned}
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U(x_{\alpha}',\,  y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega},   \\
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U'( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U'(x_{\alpha}',\, y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega}',   \\
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U''( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U''(x_{\alpha}',\, y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega}'';
\end{aligned} \right.
\]
also den Abel'schen Satz über die Integrale erster Gattung. In diesem liegt der Grund, weswegen die Ausdrücke der $\sigma$-Quotienten, welche wir aufgestellt haben, unabhängig sind von der Lage der Linie $\mathsf{H} = 0$, von der doch die unteren Grenzen der Integrale abhängen, durch welche die Argumente ausgedrückt sind. Denn wenden wir den Abel'schen Satz auf die rationale Function
\[
  \frac{\mathsf{H}}{\mathsf{H}'}
= \frac{AH + B\overline{H} + C \overline{\overline{H}}}
       {A'H + B'\overline{H} + C'\overline{\overline{H}}}
\]
an, welche in den vier Punkten $(a_h,\, b_h,\, c_h) (h = 0,\, 1,\, 2,\, 3)$ gleich Null, in vier andern: $(a_h',\, b_h',\, c_h')$ unendlich gross wird, so erkennen wir, dass sich die Integral-Summen:
\begin{align*}
\sum_{h=0}^3 \left\{ U(a_h,\, b_h,\, c_h) \right\}&= \sum_{h=0}^3 (V_h),\\
\sum \left\{ U'(a_h,\, b_h,\, c_h) \right\}& = \sum ({V'_h}), \\
\sum \left\{ U''(a_h,\, b_h,\, c_h) \right\}& = \sum ({V''_h})
\end{align*}
entweder gar nicht, oder nur um ein Periodensystem ändern, wenn die vier von den Doppelpunkten verschiedenen Nullpunkte der Function $\mathsf{H}$ durch die einer andern linearen Function von $H$, $\overline{H}$, $\overline{\overline{H}}$ ersetzt werden. Daher können auch die Argumente auf diese Weise sich nur um Perioden ändern. \Pg{128}

Lassen wir speciell die linearen Ausdrücke $\mathsf{H}$, $\mathsf{H'}$ mit zweien der $28$ Functionen $H_n$, $H_m$ -- also zwei Doppeltangenten im Gebilde $M=0$ -- zusammenfallen, so fallen die Punkte $(a_h,\,  b_h,\,  c_h)$ paarweise zusammen, und ebenso die vier Punkte $({a'_h},\, {b'_h},\, {c'_h})$. Wir bekommen also dann:
\[
2\sum^1_{h=0}
\left\{U(a_h,\, b_h,\, c_h)-U({a'_h},\,  {b'_h},\,  {c'_h}) \right\} =
2\widetilde{\omega},
\]
oder:
\[
\sum^1_{h=0}
\left\{U(a_h,\, b_h,\, c_h) - U({a'_h},\,  {b'_h},\, {c'}\Sic{103}) \right\}
= \widetilde{\omega};
\]
und die entsprechenden Gleichungen gelten für die andern Normal-Integrale $U'$ und $U''$.

Denken wir uns für den Augenblick die Integrale als Functionen von $H$, $\overline{H}$, $\overline{\overline{H}},$ und bezeichnen durch $a_n$, ${a'_n}$, ${a''_n}$ die drei Normal-Integrale, ausgedehnt von einem festen Punkte bis zu einem Berührungspunkte der Doppeltangente $H_n = 0$; durch $b_n$, ${b'_n}$, ${b''_n}$ diejenige\Sic{104}, welche von demselben festen Punkte bis zum andern Berührungspunkte erstreckt sind; dann folgt hieraus, dass durch die Summen je zweier bestimmter Integrale
\begin{align*}
(a_n-a_m)    &+(b_n-b_m), \\
(a'_n-a'_m)  &+(b'_n-b'_m), \\
(a''_n-a''_m)&+(b''_n-b''_m),
\end{align*}
deren untere Grenzen die beiden Berührungspunkte der Tangente $H_m = 0$, und deren obere Grenzen die Berührungspunkte der Tangente $H_n=0$ sind, ein halbes Periodensystem dargestellt wird. Dieses halbe Periodensystem können wir auf folgende Weise näher bestimmen. Wir bilden den Quotienten:
\[
Q=\frac
{\sigma(U-a_m\cdots)_k\, \sigma(U-b_m\cdots)_k\, \sigma(U\cdots)_n}
{\sigma(U-a_n\cdots)_k\, \sigma(U-b_n\cdots)_k\, \sigma(U\cdots)_m};
\]
$k$ soll irgend einen ungraden Index bedeuten. Von diesem Quotienten ist leicht zu sehen, dass der Zähler an denselben Stellen verschwindet, wie der Nenner. Denn es wird der erste Factor nur Null in dem einen Berührungspunkt der Tangente $H_m=0$, nur unendlich in dem einen Berührungspunkt der Doppeltangente $H_n=0$; der zweite Factor wird Null in dem andern Berührungspunkt der Tangente $H_m=0$, unendlich in dem andern Berührungspunkt der Tangente $H_n=0$. In denselben Punkten, in welchen die beiden ersten Factoren verschwinden, wird der dritte unendlich; und umgekehrt verschwindet der dritte Factor in den beiden Unendlichkeitspunkten der beiden ersten. $Q$ ist also eine Function von $x$, $y$, $z$, die nirgends Null und nirgends unendlich wird. Wir können jetzt $\sigma(U\cdots)_n$ ersetzen durch das Product von $\sigma(U-\omega^{mn}\cdots)_m$ mit einem Exponentialfactor; dadurch erhält man \Pg{129}
\[
\frac{\sigma(U-a_m\cdots)_k\, \sigma(U-b_m\cdots)_k\, \sigma(U-\omega^{mn}\cdots)_m}
{\sigma(U-a_n\cdots)_k\, \sigma(U-b_n\cdots)_k\, \sigma(U\cdots)_m}
=\Phi,
\]
wo $\Phi$ eine Function bedeutet, die weder Null, noch unendlich wird. Nach dem Satze, welchen wir vorhin bewiesen haben, muss nun:
\FA{129-61}\[
\tag{61}
\left\{
\begin{aligned}
&a_n - a_m + b_n - b_m = \omega^{mn} + 2\widetilde{\omega},\\
&a'_n - a'_m + b'_n - b'_m = \omega^{mn}{}' + 2\widetilde{\omega}',\\
&a''_n - a''_m + b''_n - b''_m = \omega^{mn}{}'' + 2\widetilde{\omega}''
\end{aligned}
\right.
\]
sein. Dadurch ist jetzt der Index, der zu dem halben Periodensystem $\widetilde{\omega}$, $\widetilde{\omega}'$, $\widetilde{\omega}''$ gehört, bestimmt.

Will man jetzt in der Darstellung des Quotienten
\FA{129-59}\[
\tag{59}
\frac{\sigma(u,\, u',\, u'')_m}
     {\sigma(u,\, u',\, u'')_n} =
C \frac{D_m}{D_n}
\]
auch den constanten Factor $C$ bestimmen, so wähle man einen Index $r$ so, dass die zusammengesetzten $mr$ und $nr$ grade werden -- was, wie schon in \Go{\Here-s-2-20}{§~20} gezeigt worden ist, jedenfalls möglich ist -- und zerlege $r$ in zwei ungrade Indices $k$, $l$. Man kann dann die vier Functionen $p_m$, $q_m$, $r_m$, $s_m$, die zur Bildung von $D_m$ verwendet werden, so wählen, dass $p_m$ und $q_m$ den Factor $\sqrt{\smash[b]{H_k}}$, $r_m$ und $s_m$ den Factor $\sqrt{\smash[b]{H_l}}$ enthalten, dass also
\begin{align*}
p_m &= A_{km}\sqrt{\smash[b]{H_k}},&\quad q_m &= B_{km}\sqrt{\smash[b]{H_k}},\\
r_m &= A_{lm}\sqrt{\smash[b]{H_l}},&\quad s_m &= B_{lm}\sqrt{\smash[b]{H_l}}
\end{align*}
ist, wo $A_{km}$ und $B_{km}$ Wurzelfunctionen zweiter Ordnung mit dem Index $km$, $A_{lm}$ und $B_{lm}$ solche mit dem Index $lm$ sind. In der Wahl dieser vier Functionen hat man noch eine gewisse Freiheit, da jede lineare Function von $A_{km}$ und $B_{km}$ wieder eine Function derselben Art ist.

Ebenso können wir, da auch $nkl$ grade ist, setzen:
\begin{align*}
&p_n = A_{kn}\sqrt{\smash[b]{H_k}},&\quad &q_n = B_{kn}\sqrt{\smash[b]{H_k}},\\
&r_n = A_{ln}\sqrt{\smash[b]{H_l}},&\quad &s_n = B_{ln}\sqrt{\smash[b]{H_l}}.
\end{align*}
Die acht Grössen $A$, $B$ denken wir uns irgendwie bestimmt, so dass jetzt $\dfrac{D_m}{D_n}$ ein bestimmter Ausdruck wird. Nun setzen wir in der Formel~\FR{129-59}{(59)} für die oberen Grenzen der Integrale $U_0$, $U_1$, $U_2$, $U_3$ bestimmte Punkte des Gebildes $M = 0$; wir setzen nämlich fest, dass die Punkte $(x_0,\, y_0,\, z_0)$ und $(x_1,\, y_1,\, z_1)$ den beiden Berührungspunkten der Tangente $H_l = 0$, und $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ den beiden Berührungspunkten der Tangente $H_k = 0$ entsprechen sollen. Dann geht $U_0 + U_1$ in $a_l + b_l$, $U_2 + U_3$ in $a_k + b_k$ über. Ausserdem ist aber nach dem Abel'schen Satze: $V_0 + V_1 + V_2 + V_3 = 2a_l + 2b_l + 2\widetilde{\omega}$. Es st\Sic{105} daher \Pg{130}
\[
u = \sum^{3}_{h=0}\left\{U_h - V_h\right\} = a_k - a_l + b_k - b_l -2\widetilde{\omega}.
\]
Das Entsprechende gilt für die andern Argumente $u'$, $u''$. Wir erkennen daher, dass bei den Voraussetzungen, welche wir gemacht haben, die Argumente $u$, $u'$, $u''$ in ein halbes Periodensystem mit dem Index $kl$ übergehen:
\begin{align*}
u &= \omega^{kl} + 2\widetilde{\omega},\\
u' &= \omega^{kl}{}' + 2\widetilde{\omega}',\\
u'' &= \omega^{kl}{}'' + 2\widetilde{\omega}''.
\end{align*}

Der Quotient $\dfrac{\sigma_m}{\sigma_n}$ geht daher über in:
\[
±\frac{\sigma(\omega^{kl}\cdots)_m}{\sigma(\omega^{kl}\cdots)_n},
\]
eine Grösse, die leicht durch die Moduln ausgedrückt werden kann.

Auf der rechten Seite der Gleichung~\FR{129-59}{(59)} haben wir nun
\[
H_l^0 = 0, \quad H_l^1 = 0, \quad H_k^2 = 0, \quad H_k^3 = 0
\]
zu setzen. Dadurch werden die Grössen $r_m^0$, $s_m^0$, $r_m^1$, $s_m^1$, $p_m^2$, $q_m^2$, $p_m^3$, $q_m^3$ gleich Null; die Determinante $D_m$ geht demnach über in
\[
\overline{D}_m =
\begin{vmatrix}
 p^0_m & q^0_m & 0     & 0      \\
 p^1_m & q^1_m & 0     & 0      \\
 0     & 0     & r^2_m & s^2_m  \\
 0     & 0     & r^3_m & s^3_m
\end{vmatrix}
=(p^0_m q^1_m - q^0_m p^1_m)(r^2_m s^3_m - s^2_m r^3_m).
\]
In derselben Weise zerfällt die andere Determinante $D_n$; indem wir den gemeinsamen Factor beider
\[
\sqrt{\smash[b]{H_k^0}} \sqrt{\smash[b]{H_k^1}}
\sqrt{\smash[b]{H_l^2}} \sqrt{\smash[b]{H_l^3}}
\]
fortlassen, erhalten wir demnach:
\[
\frac{\overline{D}_m}{\overline{D}_n} =
\frac{A^0_{km}B^1_{km} - B^0_{km}A^1_{km}}
     {A^0_{kn}B^1_{kn} - B^0_{kn}A^1_{kn}}
\cdot
\frac{A^2_{lm}B^3_{lm} - B^2_{lm}A^3_{lm}}
     {A^2_{ln}B^3_{ln} - B^2_{ln}A^3_{ln}}.
\]
In dem ersten Factor genügen die vorkommenden Grössen $H^0$ und $H^1$ den Gleichungen $H_l^0 = 0$ und $H_l^1 = 0$, in dem zweiten die Grössen $H^2$ und $H^3$ den Gleichungen $H_k^2 = 0$ und $H_k^3 = 0$. Die Ausdrücke lassen sich reduciren durch Anwendung der in \Go{\Here-s-2-9}{§~9} aufgestellten Relationen unter den Wurzelgrössen. Auf diese Weise gelangt man schliesslich dazu, $\dfrac{\overline{D}_m}{\overline{D}_n}$ durch die Parameter allein darzustellen. Der Coefficient $C$ ist dann gegeben durch die Gleichung: \Pg{131}
\[
C = ±
\frac{\sigma(\omega^{kl}\cdots)_m}{\sigma(\omega^{kl}\cdots)_n} \,
\frac{\overline{D}_n}{\overline{D}_m}.
\]

Die Unbestimmtheit des Vorzeichens rührt nur daher, dass der Quotient $\dfrac{\sigma_m}{\sigma_n}$ sein Zeichen wechselt, wenn die Argumente um ein Periodensystem vermehrt werden. Bei der Darstellung eines Products
\[
\frac{\sigma_m}{\sigma_n}
\, \frac{\sigma'_m}{\sigma'_n}\Sic{106},
\]
in welchen\Sic{107} die Indices $m$, $n$, $m'$, $n'$ der Bedingung $mn = m'n'$ genügen, fällt diese Unbestimmtheit fort. Jede Abel'sche Function lässt sich daher auf diese Weise vollständig, auch mit Einschluss des Zeichens, bestimmen.

Genauer geht auf die Aufgabe der Constanten-Bestimmung Herr Weber in seiner Theorie der Abel'schen Functionen vom Geschlechte 3 ein, aus welcher diese Methode entlehnt ist.

\Sect{2-24}{§~24.}{}{§ 24 [Darstellung der σ-Functionen durch Determinanten in x, y, z]}

Wir erhielten die Function $\sigma_m$ dargestellt in dieser Form
\FA{131-62}\[
\tag{62}
\Psi\sigma_m = C_mD_m,
\]
wo $\Psi$ ein allen $64$ Functionen gemeinsamer Factor ist. Wir wissen ferner, dass die Ausdrücke der Quotienten $\dfrac{\sigma_m}{\sigma_n}$ unabhängig sind von der Lage der Linie $\mathsf{H} = 0$. Wir können deshalb -- indem wir $\Psi$ nothwendigen Falles noch mit einem constanten Factor multipliciren -- annehmen, dass auch $C_m$ von den Grössensystemen $(a_0,\, b_0,\, c_0)$ etc. unabhängig ist.

Das Product $\Psi\sigma_m$ ist demnach als Function von $(x_0,\, y_0,\, z_0)$ (oder der entsprechenden Grössen $(H_0$, $\overline{H}_0$, $\overline{\overline{H}}_0)$) zunächst definirt als eine Wurzelfunction dritter Ordnung mit dem Index $m$, welche an den drei übrigen Punkten $(x_h,\, y_h,\, z_h)$ verschwindet.

Diese Bedingung definirt die Function bis auf einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor. Dieser Factor wird näher bestimmt durch die weitere Forderung, dass $\Psi\sigma_m$ eine alternirende Function der vier Werthsysteme sein soll.

Ausdrücke von ganz anderer Form erhält man, wenn man die Wurzelfunctionen dritter Ordnung durch Functionen von $x$, $y$, $z$ ersetzt. Wir haben hier zunächst die Fälle zu unterscheiden, in denen $m$ ungrade ist, von denen wo $m$ grade ist; für diejenigen, in denen $m$ ungrade ist, sind wiederum die Fälle zu sondern, wo $m$ eingliedrig ist, $m = \kappa$, von denen wo $m$ zweigliedrig ist, $m = \kappa\lambda$; endlich sind für grade Indices die beiden Fälle $m = 0$ und $m = \kappa\lambda\mu$ zu unterscheiden. \Pg{132}

I. \quad Es sei $m = \kappa$.

Dann stellen wir folgende Wurzelfunctionen auf, durch welche wir $\Psi\sigma_\kappa$ ausdrücken können:
\[
\sqrt{\smash[b]{H_{\kappa}}} H, \quad
\sqrt{\smash[b]{H_{\kappa}}} \overline{H}, \quad
\sqrt{\smash[b]{H_{\kappa}}} \overline{\overline{H}}, \quad
\sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}.
\]
Dass diese linear unabhängig sind, erkennt man auf folgende Weise. Es ist
\[
\sqrt{\smash[b]{H_{\lambda}}}
\sqrt{\smash[b]{H_{\mu}}}
\sqrt{\smash[b]{H_{\lambda\mu}}} =
\sqrt{R}F_{\lambda\mu}, \quad
\sqrt{R}
\sqrt{\smash[b]{H_{\kappa\lambda}}} =
\sqrt{\smash[b]{H_{\kappa}}}
\sqrt{\smash[b]{H_{\lambda}}} G_{\kappa\lambda};
\]
daher:
\[
\sqrt{\smash[b]{H_{\kappa\lambda}}}
\sqrt{\smash[b]{H_{\mu}}}
\sqrt{\smash[b]{H_{\lambda\mu}}} =
\sqrt{\smash[b]{H_{\kappa}}} F_{\lambda\mu} G_{\kappa\lambda}.
\]
Wenn zwischen den vier aufgestellten Functionen eine lineare Gleichung bestände, so müsste demnach eine solche auch bestehen zwischen
\[
H, \quad
\overline{H}, \quad
\overline{\overline{H}}, \quad
F_{\lambda\mu}G_{\kappa\lambda}.
\]
Das ist aber unmöglich; denn $H$, $\overline{H}$, $\overline{\overline{H}}$ sind linear unabhängig, und die letzte Function hat im Punkte $\kappa$ einen von Null verschiedenen Werth, während die drei andern in diesem Punkte verschwinden.

Nach Absonderung des Factors $\sqrt{\smash[b]{H_{\kappa}}}$ geht also jede der aufgestellten vier Grössen über in eine homogene Function dritter Ordnung von $x$, $y$, $z$, die in allen sechs von $\kappa$ verschiedenen Punkten der Reihe $1,\, 2 \cdots 7$ verschwindet. Nun muss $\Psi\sigma_{\kappa}$, als Function von $(x_0,\, y_0,\, z_0)$ aufgefasst, ausserdem der Bedingung genügen, dass sie verschwindet an den drei Stellen $(x_h,\, y_h,\, z_h)$ $(h = 1,\, 2,\, 3)$; es ist demnach
\[
\Psi\sigma_{\kappa} = \sqrt{\smash[b]{H_{\kappa}^0}} P(x_0,\, y_0,\, z_0),
\]
wo $P(x_0,\, y_0,\, z_0)$ eine homogene Function dritter Ordnung von $(x_0,\, y_0,\, z_0)$ bedeutet, die an den drei Stellen $(x_h,\, y_h,\, z_h)$ und den sechs von $(a_{\kappa}, b_{\kappa}, c_{\kappa})$ verschiedenen Stellen $(a_{\alpha}, b_{\alpha}$, $c_{\alpha})$ verschwindet.

Hierdurch ist $P(x_0,\, y_0,\, z_0)$ ebenfalls bis auf einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor definirt. Wir können nun eine Function dritter Ordnung, die diesen neun Bedingungen genügt, in der Form einer Determinante aufstellen. Die erste \Example{32}Horizontalreihe derselben möge gebildet sein durch die Grössen:
\[
x_0^3, \quad x_0^2 \, y, \quad x_0^2 \, z\Sic{108}, \quad x_0 \,y_0^2\cdots z_0^3,
\]
die darauf folgenden dadurch, dass wir $x_0$, $y_0$, $z_0$ der Reihe nach ersetzen durch $x_1$, $y_1$, $z_1$; $x_2$, $y_2$, $z_2$; $x_3$, $y_3$, $z_3$ und die sechs von $(a_{\kappa}, b_{\kappa}, c_{\kappa})$ verschiedenen Werthsysteme $(a_{\alpha},\, b_{\alpha},$ $c_{\alpha})$; und zwar mögen diese in der Weise auf einander folgen, wie die Indices: $\alpha$, $\beta$, $\gamma$, $\delta$, $\lambda$, $\mu$. Diese Determinante ist eine alternirende Function aller zehn in ihr vorkommenden Grössensysteme. Um aus ihr einen in Bezug auf die von $\kappa$ verschiedenen primitiven Indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\lambda$, $\mu$ symmetrischen Ausdruck zu erhalten, multipliciren wir sie mit dem alternirenden Vorzeichen: \Pg{133}
\[
\epsilon = (-1)^{
\alpha \mid \beta\gamma\delta\lambda\mu +
\beta \mid \gamma\delta\lambda\mu +
\gamma \mid \delta\lambda\mu +
\delta \mid \lambda\mu +
\lambda \mid \mu}
\]
und bezeichnen das Product durch $P_{\kappa}$.

Wir erhalten jetzt:
\[
\Psi\sigma_{\kappa} = C\sqrt{\smash[b]{H_{\kappa}^0}} P_{\kappa},
\]
wo $C$ einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor bedeutet. Wir setzen nun:
\[
C = r_{\kappa}
\sqrt{\smash[b]{H_{\kappa}^1}}\,
\sqrt{\smash[b]{H_{\kappa}^2}}\,
\sqrt{\smash[b]{H_{\kappa}^3}}.
\]
Dann ist
\[
\Psi\sigma_{\kappa} = r_{\kappa}
\sqrt{\smash[b]{H_{\kappa}^0}}\,
\sqrt{\smash[b]{H_{\kappa}^1}}\,
\sqrt{\smash[b]{H_{\kappa}^2}}\,
\sqrt{\smash[b]{H_{\kappa}^3}}\,
P_{\kappa}.
\]
Hier muss der Factor $r_{\kappa}$ nicht allein von $(x_0,\, y_0,\, z_0)$, sondern auch, da $\Psi\sigma_{\kappa}$ eine alternirende Function der vier Werthsysteme sein soll, und $P_{\kappa}$ eine solche ist, von den übrigen Werthsystemen unabhängig, d.~h.\ eine durch die Parameter ausdrückbare Constante sein.

Die Verhältnisse dieser sieben Constanten $r_{\kappa}$ (auf die es allein ankommt, da wir nur die Quotienten der $\sigma$ bestimmen wollen), lassen sich durch folgende Methode angeben. Es ist klar, dass sich jede homogene Function dritter Ordnung von $(x_0,\, y_0,\, z_0)$, die an den drei Punkten $(x_h,\, y_h,\, z_h)$ $(h=1,\,2,\,3)$ verschwindet, durch ein lineares Aggregat der sieben Functionen $P_{\alpha}$ darstellen lassen muss:
\[
F(x_0,\, y_0,\, z_0) = \sum^{7}_{\alpha = 1}(A_{\alpha}P_{\alpha}).
\]

Um die Coefficienten zu bestimmen, setzen wir $(x_0,\, y_0,\, z_0) = (a_{\kappa}, b_{\kappa}, c_{\kappa})$. Dann verschwinden alle sieben Functionen $P_{\alpha}$ mit Ausnahme von $P_{\kappa}$; den Werth, den $P_{\kappa}$ im Punkte $\kappa$ annimmt, wollen wir durch $P^{\kappa}_{\kappa}$ bezeichnen. Es ist also
\[
F(a_{\kappa}, b_{\kappa}, c_{\kappa}) =
A_{\kappa}P^{\kappa}_{\kappa}.
\]
Nun ist $P_{\kappa} = \epsilon D$, wo $\epsilon$ das vorhin gegebene Vorzeichen, und $D$ eine Determinante bedeutet. Setzen wir in dieser Gleichung $(x_0,\, y_0,\, z_0) = (a_{\kappa},\, b_{\kappa},\, c_{\kappa})$, so erhalten wir
\[
P^{\kappa}_{\kappa} = \epsilon\overline{D},
\]
wo $\overline{D}$ eine alternirende Function sämmtlicher zehn Werthsysteme $(x_h,\, y_h,\, z_h)\, (h=1,\,2,\,3)$, $(a_{\alpha}, b_{\alpha}, c_{\alpha})\, (\alpha = 1,\, 2\cdots 7)$ bedeutet. Vertauschen wir in dieser Gleichung $\kappa$ mit $\alpha$, so ändert die Determinante $\overline{D}$ ihr Vorzeichen; wir erhalten also
\[
P^{\alpha}_{\alpha} = -\epsilon'D\Sic{109},
\]
wo
\[
\epsilon' =
(-1)^{\kappa \mid \beta\gamma\delta\lambda\mu +
\beta \mid \gamma\delta\lambda\mu +
\gamma \mid \delta\lambda\mu +
\delta \mid \lambda\mu +
\lambda \mid \mu}
\]
ist. Nun ist
\[
\epsilon\epsilon' =
(-1)^{\kappa\alpha \mid \beta\gamma\delta\lambda\mu} =
(-1)^{\kappa\alpha \mid \kappa\alpha} =
-1;
\]
\Pg{134} es ist also $-\epsilon' = \epsilon$, und daher:
\[
P^{\kappa}_{\kappa} = P^{\alpha}_{\alpha}.
\]
Hieraus sehen wir, dass der Werth des Ausdrucks $P^{\kappa}_{\kappa} = \epsilon D\Sic{110}$ von dem Index $\kappa$ unabhängig ist. Wir bezeichnen diese Grösse durch $P$. Wir erhalten demnach die Identität:
\[
PF(x_0,\, y_0,\, z_0) =
\sum^{7}_{\alpha = 1}
\left\{
F(a_{\alpha}, b_{\alpha}, c_{\alpha})P_{\alpha}
\right\}.
\]

Diesen Satz wenden wir an auf eine bestimmte, in den gegebenen Punkten verschwindende Function dritter Ordnung, nämlich auf das Determinanten-Product
\[
F(x_0,\, y_0,\, z_0) =
\begin{vmatrix}
 x_0        &y_0        &z_0         \\
 x_1        &y_1        &z_1         \\
 a_{\kappa} &b_{\kappa} &c_{\kappa}
\end{vmatrix}
\quad
\begin{vmatrix}
 x_0         &y_0         &z_0          \\
 x_2         &y_2         &z_2          \\
 a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\quad
\begin{vmatrix}
  x_0     &y_0     &z_0      \\
  x_3     &y_3     &z_3      \\
  a_{\mu} &b_{\mu} &c_{\mu}
\end{vmatrix}.
\]
Hier ist
\[
F(a_{\kappa}, b_{\kappa}, c_{\kappa}) = 0, \quad
F(a_{\lambda}, b_{\lambda}, c_{\lambda}) = 0, \quad
F(a_{\mu}, b_{\mu}, c_{\mu}) = 0;
\]
dagegen
\[
F(a_{\alpha}, b_{\alpha}, c_{\alpha}) =
(-1)^{\kappa\lambda\mu \mid \alpha}
F(x_1,\, y_1,\, z_1)_{\alpha\kappa}
F(x_2,\, y_2,\, z_2)_{\alpha\lambda}
F(x_3,\, y_3,\, z_3)_{\alpha\mu},
\]
wenn $\alpha$ von $\kappa$, $\lambda$, $\mu$ verschieden ist. Wir setzen der Kürze wegen:
\[
F(x_{h},\, y_{h},\, z_{h})_{\kappa\lambda} = F^{(h)}_{\kappa\lambda}.
\]
Dann besteht also die Identität:
\[
F(x_0,\, y_0,\, z_0)P =
\sum_{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\kappa\lambda\mu \mid \alpha}
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
P_{\alpha}\right\}.
\]

Wir denken uns nun die drei Werthsysteme $(x_{h},\, y_{h},\, z_{h})\, (h = 1,\,2,\,3)$ so beschränkt, dass die Gleichung
\[
P = 0
\]
erfüllt wird. Das Verschwinden des Ausdrucks $P$ -- oder, was dasselbe ist, der Determinante $\overline{D}$ -- sagt aus, dass es möglich ist, eine Function dritter Ordnung dreier Grössen $x$, $y$, $z$ zu bilden, die an den Stellen $(x_{h},\, y_{h},\, z_{h})$ $(h = 1,\, 2,\, 3)$ und den sieben Stellen $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})\, (\alpha = 1,\, 2\cdots 7)$ verschwindet. Es lassen sich nun alle Functionen dritter Ordnung, die an den Stellen $1,\, 2\cdots 7$ verschwinden, linear durch $H(x,\, y,\, z)$, $\overline{H}(x,\, y,\, z)$, $\overline{\overline{H}}(x,\, y,\, z)$ ausdrücken. Die aufgestellte Bedingung ist daher gleichbedeutend mit folgender: Es muss ein linearer Ausdruck
\[
\mathsf{H} = AH + B\overline{H} + C\overline{\overline{H}}
\]
existiren, der an den Punkten $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ verschwindet. Werden die drei Werthsysteme in dieser Weise beschränkt, so gilt die Gleichung: \Pg{135}
\[
\sum_{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\kappa\lambda\mu \mid \alpha}
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
P_{\alpha}\right\} = 0.
\]
Nun lassen wir in den Ausdrücken der Argumente
\[
u = \sum^{3}_{h=0}
\left\{ U(x_h,\, y_h,\, z_h) - U(a_h,\, b_h,\, c_h)\right\}, \text{ etc.}
\]
$(x_1,\, y_1,\, z_1)$ mit $(a_1,\, b_1,\, c_1)$, $(x_2,\, y_2,\, z_2)$ mit $(a_2,\, b_2,\, c_2)$, $(x_3,\, y_3,\, z_3)$ mit $(a_3,\, b_3,\, c_3)$ zusammenfallen. Dann ist die geforderte Bedingung erfüllt. Es geht aber hierdurch $\sigma(u,\, u',\, u'')_{\kappa}$ über in $\sigma(U(x_0,\, y_0,\, z_0) - U(a_0,\, b_0,\, c_0)\cdots)_{\kappa}$; daher wird
\[
p\sigma_{\kappa} =
\sqrt{\smash[b]{H(x_0,\, y_0,\, z_0)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_0,\, b_0,\, c_0)_{\kappa}}},
\]
wo $p$ einen von den Indices unabhängigen Factor bedeutet. Da gleichzeitig
\[
\Psi\sigma_{\kappa} = r_{\kappa}
\sqrt{\smash[b]{H(x_0,\, y_0,\, z_0)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_1,\, b_1,\, c_1)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_2,\, b_2,\, c_2)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_3,\, b_3,\, c_3)_{\kappa}}}\, P_{\kappa}
\]
ist, so ergiebt sich demnach:
\[
P_{\kappa} = \frac{\Psi}{r_{\kappa}p}\,
\frac{\sqrt{\smash[b]{H(a_0,\,b_0,\,c_0)_{\kappa}}}}
{
\sqrt{\smash[b]{H(a_1,\,b_1,\,c_1)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_2,\,b_2,\,c_2)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_3,\,b_3,\,c_3)_{\kappa}}}
}.
\]
Wir erhalten also die Relation:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
\sqrt{\smash[b]{H_{\alpha}^0}}
}
{
r_{\alpha}
\sqrt{\smash[b]{H_{\alpha}^1}}
\sqrt{\smash[b]{H_{\alpha}^2}}
\sqrt{\smash[b]{H_{\alpha}^3}}
}
\right\} = 0,
\]
welche allemal dann gilt, wenn die mit $0$, $1$, $2$, $3$ bezeichneten Punkte zusammenfallen mit den von den Doppelpunkten verschiedenen Nullpunkten einer Function $\mathsf{H} = AH + B\overline{H} + C\overline{\overline{H}}$. Wir ersetzen jetzt die lineare Function $F$ durch Wurzelgrössen:
\begin{align*}
&F^1_{\alpha\kappa} = \frac{\sqrt{\smash[b]{H^1_{\alpha}}}\,
\sqrt{\smash[b]{H^1_{\kappa}}}\, \sqrt{\smash[b]{H^1_{\alpha\kappa}}}}
{\sqrt{R^1}},\\
&F^2_{\alpha\lambda} = \frac{\sqrt{\smash[b]{H^2_{\alpha}}}\,
\sqrt{\smash[b]{H^2_{\lambda}}}\, \sqrt{\smash[b]{H^2_{\alpha\lambda}}}}
{\sqrt{R^2}},\\
&F^3_{\alpha\mu} = \frac{\sqrt{\smash[b]{H^3_{\alpha}}}\,
\sqrt{\smash[b]{H^3_{\mu}}}\, \sqrt{\smash[b]{H^3_{\alpha\mu}}}}
{\sqrt{R^3}}.
\end{align*}
Dann geht die gefundene Gleichung über in folgende:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^2_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^3_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]
Diese muss stets dann gelten, wenn die mit $0,\, 1,\, 2,\, 3$ bezeichneten Punkte der Curve $M = 0$ auf einer Graden liegen. Wir lassen nun die Grade, auf der diese Punkte liegen, mit einer Doppeltangente $H_d = 0$ zusammenfallen. Dann fallen auch die Punkte $0,\, 1,\, 2,\, 3$ paarweise zusammen; und zwar mögen die Punkte $0$ und $2$ mit dem \Pg{136} einen, $1$ und $3$ mit dem andern Berührungspunkt zusammenfallen. Dadurch ergiebt sich:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^1_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]
Diese Gleichung gilt stets, wenn unter $0$, $1$ die beiden Berührungspunkte einer Doppeltangente $H_d = 0$ verstanden werden. Wir setzen jetzt $d = \delta$. Dann ist
\[
H_{\delta}^0 = 0, \quad H_{\delta}^1 = 0;
\]
die Gleichung reducirt sich demnach auf folgende:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^1_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]

Nun ist aber allgemein (nach der ersten Formel des in \Go{\Here-s-2-9}{§~9} aufgestellten Systems):
\[
\begin{split}
  (-1)^{\beta\delta \mid \alpha} f_{\beta\delta\lambda}  \sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\lambda}}}
+ (-1)^{\delta\alpha \mid \beta}f_{\alpha\delta\lambda} \sqrt{\smash[b]{H_{\beta}}} \sqrt{\smash[b]{H_{\beta\lambda}}} \\
+ (-1)^{\alpha\beta \mid \delta}f_{\alpha\beta\lambda} \sqrt{\smash[b]{H_{\delta}}} \sqrt{\smash[b]{H_{\delta\lambda}}} = 0;
\end{split}
\]
folglich, da $H_{\delta}^0 = 0$,
\[
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}} :
\sqrt{\smash[b]{H^0_{\beta}}}\,
\sqrt{\smash[b]{H^0_{\beta\lambda}}} =
(-1)^{\delta \mid \alpha}f_{\alpha\delta\lambda} :
(-1)^{\delta \mid \beta}f_{\beta\delta\lambda}.
\]
Ebenso ist:
\[
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}} :
\sqrt{\smash[b]{H^0_{\gamma}}}\,
\sqrt{\smash[b]{H^0_{\gamma\lambda}}} =
(-1)^{\delta \mid \alpha}f_{\alpha\delta\lambda} :
(-1)^{\delta \mid \gamma}f_{\gamma\delta\lambda}.
\]
Daher können wir die zuletzt entwickelte Gleichung folgendermassen schreiben:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\kappa\lambda\mu\delta \mid \alpha}
\frac{f_{\alpha\delta\lambda}\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}}
{r_{\alpha}}
\right\} = 0,
\]
oder:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\alpha\delta\lambda}\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}}
{r_{\alpha}}
\right\} = 0;
\]
und diese muss gelten, wenn der Punkt $1$ irgend einen der beiden Berührungspunkte der Tangente $H_{\delta} = 0$ bedeutet. Wir wissen aber aus dem in \Go{\Here-s-2-9}{§~9} aufgestellten Gleichungssystem, dass zwischen den Grössen
\[
\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}, \quad
\sqrt{\smash[b]{H^1_{\beta\kappa}}}  \sqrt{\smash[b]{H^1_{\beta\mu}}}, \quad
\sqrt{\smash[b]{H^1_{\gamma\kappa}}} \sqrt{\smash[b]{H^1_{\gamma\mu}}},
\]
ganz unabhängig von der Lage des Punktes $1$, die Relation besteht:
\[
\sum\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha} f_{\alpha\delta\lambda}
\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}
\right\} = 0.
\]
Nun muss diese Relation mit der vorigen identisch sein. Denn sonst würden wir den Quotienten
\[
Q = \frac{\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\sqrt{\smash[b]{H^1_{\alpha\mu}}}}
         {\sqrt{\smash[b]{H^1_{\beta\kappa}}}\sqrt{\smash[b]{H^1_{\beta\mu}}}}
\]
\Pg{137} ausdrücken können durch die Coefficienten beider Gleichungen; wir würden also denselben Werth erhalten, gleichviel, ob wir die Coordinaten des einen oder des andern Berührungspunktes einsetzen. Nun ist aber
\[
 \frac{\sqrt{\smash[b]{H_{\alpha\kappa}^1}}}{\sqrt{\smash[b]{H_{\beta\kappa}^1}}}
= (-1)^{\delta \mid \alpha\beta}
  \frac{f_{\alpha\delta\kappa}}{f_{\beta\delta\kappa}}
  \frac{\sqrt{\smash[b]{H_{\beta}^1}}}{\sqrt{\smash[b]{H_{\alpha}^1}}}, \quad
 \frac{\sqrt{\smash[b]{H_{\alpha\mu}^1}}}{\sqrt{\smash[b]{H_{\beta\mu}^1}}}
= (-1)^{\delta \mid \alpha\beta}
  \frac{f_{\alpha\delta\mu}}{f_{\beta\delta\mu}}
  \frac{\sqrt{\smash[b]{H_{\beta}^1}}}{\sqrt{\smash[b]{H_{\alpha}^1}}};
\]
daher:
\[
 Q = \frac{f_{\alpha\delta\kappa} f_{\alpha\delta\mu}}
          {f_{\beta\delta\kappa} f_{\beta\delta\mu}}
     \frac{H_{\beta}^1}{H_{\alpha}^1}
\]
ist. Es würde also der Quotient $\dfrac{H_{\beta}}{H_{\alpha}}$ denselben Werth in dem einen, wie in dem andern Berührungspunkte haben. Dasselbe würde gelten von $\dfrac{H_{\gamma}}{H_{\alpha}}$. Dies aber würde heissen, dass die beiden Berührungspunkte zusammenfallen. Da dies unmöglich ist, so können die beiden Gleichungen nicht verschieden sein. Es müssen daher die Coefficienten übereinstimmen; d.~h.\ es muss allgemein
\[
 \frac{r_{\alpha}}{r_{\beta}} = \frac{g_{\beta}}{g_{\alpha}}
\]
sein. Wir können daher setzen:
\[
 r_{\kappa} = \frac{1}{g_{\kappa}}.
\]
Somit ergiebt sich jetzt, mit vollständiger Constanten-Bestimmung:
\FA{137-63}\[
\tag{63}
 \Psi \sigma_{\kappa}
= \prod_{k=0}^3 \left\{ \sqrt{\smash[b]{H_{\kappa}^k}} \right\}
  \frac{1}{g_{\kappa}} P_{\kappa}.
\]

II. \quad Es sei jetzt $m = \kappa\lambda$.

Für diesen Fall wird die Darstellung von $\Psi \sigma_m$ eine ähnliche; nur tritt hier anstatt $P_{\kappa}$ eine Function vierter Ordnung $Q_{\kappa\lambda}$ auf. Wir stellen das System der Wurzelfunctionen dritter Ordnung mit dem Index $\kappa\lambda$ auf:
\[
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ H, \quad
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ \overline{H}, \quad
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ \overline{\overline{H}}, \quad
 \sqrt{\smash[b]{H_{\kappa\mu}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}.
\]
Diese multipliciren wir mit $\dfrac{1}{\sqrt{R}} \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}$. Dann wird
\[
 \frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}}
      {\sqrt{R}}
 = F_{\kappa\lambda}; \quad
 \frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\mu}}}}
      {\sqrt{R}} H_{\lambda}
 = F_{\kappa\mu} H_{\lambda};
\]
durch die Multiplication entsteht also folgendes System:
\[
 F_{\kappa\lambda} H, \quad
 F_{\kappa\lambda} \overline{H}, \quad
 F_{\kappa\lambda} \overline{\overline{H}}, \quad
 F_{\kappa\mu} H_{\lambda}.
\]
Hieraus erkennt man zunächst, dass die aufgestellten vier Grössen wirklich linear unabhängig sind, also zur Dartellung\Sic{111} von $\Psi \sigma_{\kappa\lambda}$ verwandt werden können. Denn zwischen $H$, $\overline{H}$, $\overline{\overline{H}}$ besteht offenbar \Pg{138} keine lineare Gleichung; wäre aber $F_{\kappa\mu}H_{\lambda}$ durch die Grössen $F_{\kappa\lambda}H$ etc.\ ausdrückbar, so wäre $F_{\kappa\mu}H_{\lambda} =  F_{\kappa\lambda}\mathsf{H}$, wo $\mathsf{H}$ eine homogene Function dritter Ordnung bedeutet. Diese Gleichung müsste eine Identität sein, weil sie nur von der vierten Ordnung, die Gleichung zwischen $x$, $y$, $z$ aber von der sechsten Ordnung ist. Es müsste also $H_{\lambda}$ identisch durch $F_{\kappa\lambda}$ theilbar sein; was nicht der Fall ist.

Alle vier zuletzt aufgestellten Functionen: $F_{\kappa\lambda}H$ etc.\ sind nun von der vierten Ordnung und haben die Eigenschaft gemein, dass sie an allen Stellen $1,\, 2 \cdots 7$ verschwinden, an den Stellen $\kappa$, $\lambda$ aber von der zweiten Ordnung. Dies überträgt sich sofort auf das lineare Aggregat, durch welches $\Psi \sigma_{\kappa\lambda}$ dargestellt werden kann. Es muss
\[
 \Psi \sigma_{\kappa\lambda}
 = \frac{\sqrt{R^0}}{\sqrt{\smash[b]{H_{\kappa}^0}} \sqrt{\smash[b]{H_{\lambda}^0}}}\,
   Q(x_0,\, y_0,\, z_0)
\]
sein, wo $Q(x_0,\, y_0,\, z_0)$ eine homogene Function vierter Ordnung von $(x_0,\, y_0,\, z_0)$ bedeutet, die an den Stellen $1,\, 2 \cdots 7$ verschwindet, und zwar an den Stellen $\kappa$, $\lambda$ von der zweiten Ordnung. Ausserdem muss diese Function verschwinden, wenn $(x_0,\, y_0,\, z_0) = (x_h,\, y_h,\, z_h)$ $(h = 1,\, 2,\, 3)$ gesetzt wird. Diesen Bedingungen können wir folgende Form geben:
\begin{align*}
 Q(x_h,\, y_h,\, z_h)
&= 0 \quad (h = 1,\, 2,\, 3);   \\
 Q(a_{\alpha}, b_{\alpha}, c_{\alpha})
&= 0 \quad (\alpha \lessgtr \kappa, \lambda),
\end{align*}
endlich
\begin{gather*}
 \frac{\partial}{\partial x} Q(x,\, y,\, z) = 0, \quad
 \frac{\partial}{\partial y} Q(x,\, y,\, z) = 0, \quad
 \frac{\partial}{\partial z} Q(x,\, y,\, z) = 0  \\
\text{für } x = a_{\kappa},\, y = b_{\kappa},\, z = c_{\kappa}
\text{ und für }x = a_{\lambda},\, y = b_{\lambda},\, z = c_{\lambda}.
\end{gather*}
Dies sind $14$ lineare homogene Gleichungen zwischen den $15$ Coefficienten der Function $Q(x,\, y,\, z)$. Dieselbe ist daher durch diese Bedingungen bis auf einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor bestimmt.

Wir stellen diese Function wieder durch eine Determinante dar. Die erste Horizontalreihe sei:
\[
 x_0^4, \quad x_0^3 y_0, \quad x_0^3 z_0, \quad
 x_0^2 y_0^2, \quad x_0^2 y_0 z_0 \cdots z_0^4.
\]
Die darauf folgenden acht Reihen sollen dadurch entstehen, dass man in der ersten $(x_0,\, y_0,$ $z_0)$ ersetzt der Reihe nach durch
\begin{gather*}
 (x_1,\, y_1,\, z_1), \quad
 (x_2,\, y_2,\, z_2), \quad
 (x_3,\, y_3,\, z_3), \quad
 (a_{\alpha},\, b_{\alpha},\, c_{\alpha}), \quad
 (a_{\beta},\, b_{\beta},\, c_{\beta}),   \\
 (a_{\gamma},\, b_{\gamma},\, c_{\gamma}), \quad
 (a_{\delta},\, b_{\delta},\, c_{\delta}), \quad
 (a_{\mu},\, b_{\mu},\, c_{\mu});
\end{gather*}
die nächsten sechs dadurch, dass man die Glieder der ersten Reihe nach $x_0$, $y_0$, $z_0$ differenzirt, und dann $(x_0,\, y_0,\, z_0)$ erstens durch $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$, zweitens durch $(a_{\lambda},\, b_{\lambda},\, c_{\lambda})$ ersetzt. Die letzte Reihe ist demnach:
\[
 0, \quad 0, \quad a_{\lambda}^3, \quad 0, \quad
 a_{\lambda}^2 b_{\lambda} \cdots 4 c_{\lambda}^3.
\]
Diese Determinante ist eine alternirende Function der neun Werthsysteme:
\[
 (x_h,\, y_h,\, z_h)\  (h = 0,\, 1,\, 2,\, 3), \quad
 (a_{\alpha},\, b_{\alpha},\, c_{\alpha})\
 (\alpha \text{ von } \kappa,\, \lambda \text{ verschieden}),
\]
\Pg{139} und in Bezug auf jedes derselben von der vierten Ordnung; ferner ist sie eine alternirende Function der beiden Grössensysteme $(a_{\kappa},\,  b_{\kappa},\,  c_{\kappa})$ und $(a_{\lambda},\,  b_{\lambda},\,  c_{\lambda})$, und in Bezug auf jedes von der neunten Ordnung. Um aus ihr eine Grösse zu erhalten, welche in Bezug auf die Indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\mu$ einerseits und $\kappa$, $\lambda$ andrerseits symmetrisch ist, multipliciren wir sie mit dem Vorzeichen:
\[
\epsilon = (-1)^{\alpha \mid \beta\gamma\delta\mu +
\beta \mid \gamma\delta\mu +
\gamma \mid \delta\mu +
\delta \mid \mu +
\kappa \mid \lambda}.
\]
Das Product können wir dann bezeichnen durch $Q_{\kappa\lambda}$. -- Nun ist $Q_{\kappa\lambda}$ eine alternirende Function der vier Werthsysteme $(x_h,\,  y_h,\,  z_h)$; $\Psi\sigma_{\kappa\lambda}$ soll dieselbe Eigenschaft haben; daraus folgt, dass wir setzen müssen:
\FA{139-64}\[
\tag{64}
\Psi\sigma_{\kappa\lambda} = r_{\kappa\lambda}
\prod^{3}_{k=0}\left\{
\frac{\sqrt{R^{(k)}}}
{\sqrt{\smash[b]{H^{(k)}_{\kappa}}} \sqrt{\smash[b]{H^{(k)}_{\lambda}}}}
\right\}Q_{\kappa\lambda},
\]
wo der Factor $r_{\kappa\lambda}$ sowohl von $(x_0,\, y_0,\, z_0)$, als den übrigen Veränderlichen unabhängig, also eine durch die Parameter ausdrückbare Constante sein muss.

Aus der Form, in der wir die $28$ ungraden $\sigma$-Functionen dargestellt haben, geht die Existenz der zwischen ihnen bestehenden Relationen hervor. Ein Theil derselben geht sogar über in identische Determinanten-Relationen, gültig für unbeschränkte Werthe der Grössen $(x_h,\, y_h,\, z_h)$, und von ähnlicher Natur, wie die Relationen zwischen den Determinanten-Ausdrücken $F_{\kappa\lambda}$, $G_{\kappa\lambda}$, $H_{\kappa}$, zu denen wir durch die Betrachtung der Beziehungen zwischen den speciellen $\sigma$-Functionen gelangt sind.

Nehmen wir diejenige Relation unter den ungraden $\sigma$, von der wir am Anfang ausgegangen sind:
\[
\SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\sigma_{\alpha}\sigma_{\alpha\kappa}\right\} = 0,
\]
so verwandelt sich diese, durch Einsetzung der gefundenen Ausdrücke für die $\sigma$, in
\FA{139-65}\[
\tag{65}
\SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
\rho_{\alpha\kappa}f_{\gamma\delta\kappa} f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
P_{\alpha}Q_{\alpha\kappa}\right\} = 0,
\]
wo $\rho_{\alpha\kappa}$ für $r_{\alpha}r_{\kappa}r_{\alpha\kappa}$ gesetzt worden ist.

Wir behaupten nun zunächst, dass diese Gleichung eine Identität ist. Nehmen wir an, dass zwar $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ der Gleichung $L = 0$ genügen, $x_0$, $y_0$, $z_0$ aber unabhängige Grössen sind, und bezeichnen unter dieser Voraussetzung die linke Seite der Gleichung~\FR{139-65}{(65)} durch $M(x_0,\, y_0,\, z_0)$, so muss
\[
M(x_0,\, y_0,\, z_0) = F(x_0,\, y_0,\, z_0)\, L(x_0,\, y_0,\, z_0)
\]
sein, weil $M$ stets verschwindet, wenn das Werthsystem $(x_0,\, y_0,\, z_0)$ der Gleichung $L = 0$ genügend angenommen wird. $F(x_0,\, y_0,\, z_0)$ muss eine lineare Function sein, da $P_{\alpha}$ von der dritten, $Q_{\alpha\kappa}$ von der vierten, \Pg{140} $L$ aber von der sechsten Dimension ist. Nun verschwindet zwar $L(x_0,\, y_0,\, z_0)$ an den Stellen $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$; aber, da dies keine Doppelpunkte der Gleichung sind, nur von der ersten Ordnung, während $M(x_0,\, y_0,\, z_0)$ an diesen Stellen von der zweiten Ordnung verschwindet. Es müsste demnach die lineare Function $F(x_0,\, y_0,\, z_0)$ ebenfalls an den drei Stellen verschwinden. Dies ist nur dadurch möglich, dass $F$ -- und somit auch $M$ -- identisch verschwindet.

Hierauf gestützt, können wir jetzt dieselbe Folgerung machen, indem wir $(x_0$, $y_0,\, z_0)$ und $(x_1,\, y_1,\, z_1)$ als unabhängige Grössen ansehen; und indem man dies fortsetzt, erkennt man, dass die Gleichung~\FR{139-65}{(65)} gilt, wenn die Grössen $(x_h,\, y_h,\, z_h)$, ebenso wie die Parameter $(a_{\alpha}, b_{\alpha}, c_{\alpha})$, als unabhängige Grössen angesehen werden.

Ferner lässt sich leicht zeigen: Die Verhältnisse der Grössen $\rho_{\alpha\kappa}$, $\rho_{\beta\kappa}$, $\rho_{\gamma\kappa}$, $\rho_{\delta\kappa}$ enthalten die Parameter $a_{\lambda}$, $b_{\lambda}$, $c_{\lambda}$; $a_{\mu}$, $b_{\mu}$, $c_{\mu}$ nicht. Denn nehmen wir das Entgegengesetzte an, und vertauschen $(a_{\lambda}, b_{\lambda}, c_{\lambda})$ der Reihe nach mit $(x_0,\, y_0,\, z_0)$, $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)\Sic{112}$. Die Determinanten-Ausdrücke $P_{\alpha}$ und $Q_{\alpha\kappa}$ vertauschen dadurch nur ihr Zeichen. Dann bekämen wir vier, und mit der ursprünglichen, fünf homogene lineare Gleichungen zwischen den Producten $P_{\alpha}Q_{\alpha\kappa}$, $P_{\beta}Q_{\beta\kappa}$, $P_{\gamma}Q_{\gamma\kappa}$, $P_{\delta}Q_{\delta\kappa}$, die offenbar unabhängig von einander sein müssten. Dies ist unmöglich. Es kann daher der Quotient $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ nicht die Grössen $(a_{\lambda}, b_{\lambda}, c_{\lambda})$ enthalten. Dies gilt natürlich für alle vier Indices $\lambda$, die von $\alpha$, $\beta$ und $\kappa$ verschieden sind. Eine nähere Untersuchung der Gleichung zeigt nun, dass dieser Quotient auch von $(a_{\alpha}, b_{\alpha}, c_{\alpha})$, $(a_{\beta}, b_{\beta}, c_{\beta})$, $(a_{\kappa}, b_{\kappa}, c_{\kappa})$ nicht abhängen kann. Denn schreiben wir die Gleichung in dieser Form:
\begin{multline*}
(-1)^{\beta\gamma\delta \mid \alpha} \frac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa} f_{\beta\gamma\kappa}P_{\alpha}Q_{\alpha\kappa}\\
= - \frac{1}{\rho_{\beta\kappa}}
\SumS{\beta,\gamma,\delta}\left\{ (-1)^{\gamma\delta\alpha \mid \beta}
\rho_{\beta\kappa}f_{\delta\alpha\kappa} f_{\delta\gamma\kappa}f_{\alpha\gamma\kappa}
P_{\beta} Q_{\beta\kappa}\right\},
\end{multline*}
so ist in Bezug auf $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ auf der rechten Seite jedes Glied eine homogene ganze Function von der Dimension $9$. Es ist daher
\[
\frac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}
P_{\alpha} Q_{\alpha\kappa}
\]
eine ganze homogene Function neunter Dimension von $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$. Diese muss, da die Determinanten $P_{\alpha}$ und $Q_{\alpha\kappa}$ keine Theiler besitzen, die selbst ganze Functionen von $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ wären, durch $P_{\alpha}$ und $Q_{\alpha\kappa}$ theilbar sein; und zwar so, dass der Quotient wieder eine ganze Function ist. Nun ist $P_{\alpha}$ von $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ unabhängig, $Q_{\alpha\kappa}$ dagegen von der Dimension $9$. Daraus folgt, dass $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ eine ganze Function $0$ter \Pg{141} Dimension von $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ ist. Das heisst: $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ enthält $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ gar nicht; ebensowenig natürlich $a_{\beta}$, $b_{\beta}$, $c_{\beta}$.

Es könnte hiernach $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ höchstens von $(a_{\kappa}, b_{\kappa}, c_{\kappa})$ abhängen. Aber auch dies ist unmöglich; denn man kann $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ zerlegen in $\dfrac{\rho_{\alpha\kappa}}{\rho_{\alpha\beta}}$, und $\dfrac{\rho_{\beta\alpha}}{\rho_{\beta\kappa}}$. Von beiden Factoren ist durch das Vorhergehende gezeigt, dass sie von $a_{\kappa}$, $b_{\kappa}$, $c_{\kappa}$ unabhängig sind; folglich gilt dassselbe\Sic{113} von $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$. Nun enthält die Gleichung, durch welche dieser Quotient völlig bestimmt sein muss, ausser den Veränderlichen und den Parametern noch die alternirenden Vorzeichen. Aber auch diese fallen fort, sobald man anstatt der Grössen $P_{\alpha}$, $Q_{\alpha\kappa}$ etc.\ und der Grössen $f_{\gamma\delta\kappa}$, $f_{\delta\beta\kappa}$ etc.\ die reinen Determinanten-Ausdrücke einführt. Es muss daher $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ einen rein numerischen Werth haben. Hieraus folgt offenbar, dass $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}} =\dfrac{\rho_{\beta\kappa}}{\rho_{\alpha\kappa}}$ sein muss. Nun kann $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ nicht gleich $-1$ sein; denn dann würde man erhalten: $\rho_{\alpha\kappa} = - \rho_{\beta\kappa}$, $\rho_{\alpha\kappa} = - \rho_{\gamma\kappa}$, $\rho_{\beta\kappa} = - \rho_{\gamma\kappa}$, und dies würde einen Widerspruch einschliessen. Daher muss $\rho_{\alpha\kappa} = \rho_{\beta\kappa}$  sein; d.~h.\ es müssen alle $21$ Grössen $\rho_{\kappa\lambda}$ denselben Werth haben. Nun ist
\[
\rho_{\kappa\lambda} = r_{\kappa}r_{\lambda}r_{\kappa\lambda} = c; \quad
 r_{\kappa} = \frac{1}{g_{\kappa}};
\]
daher erhalten wir:
\FA{141-66}\begin{gather*}
r_{\kappa\lambda} = \frac{c}{g_{\kappa}g_{\lambda}},   \\
\tag{66}
\Psi\sigma_{\kappa\lambda} =
\frac{c\, Q_{\kappa\lambda}}{g_{\kappa}g_{\lambda}}
\prod^{3}_{k = 0}\left\{
\frac{\sqrt{R^{(k)}}}
{\sqrt{\smash[b]{H^{(k)}_{\kappa}}} \sqrt{\smash[b]{H^{(k)}_{\lambda}}}}
\right\},
\end{gather*}
wo jetzt $c$ für alle $21$ Functionen $\sigma_{\kappa\lambda}$ denselben Factor bedeutet. Zugleich erkennen wir, dass zwischen den Determinanten-Ausdrücken $P$ und $Q$ die folgende identische Relation besteht:
\[
\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta \mid \alpha}f_{\gamma\delta\kappa}
f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
P_{\alpha}Q_{\alpha\kappa}
\right\} = 0.
\]

III. \quad Es sei $m = \kappa\lambda\mu$.

Für die graden $\sigma$-Functionen lassen sich Ausdrücke von genau analoger Form nicht aufstellen. Es tritt hier ein ähnliches Verhalten ein, wie in der Theorie der Abel'schen Functionen von zwei Argumenten, \Pg{142} wo die Quotienten $\dfrac{\sigma_{\kappa\lambda}}{\sigma_0}$ ebenfalls in ganz anderer Form dargestellt werden, wie die Grössen $\dfrac{\sigma_{\kappa}}{\sigma_0}$ (unter $\sigma_m$ verstehen wir dort die Function $\Theta (u,\, u';$ $\mu^{m\epsilon},\, \nu^{m\epsilon})$, oder eine Function, die sich von dieser nur um einen willkürlich anzunehmenden constanten Factor unterscheidet).

Für $m = \kappa\lambda\mu$ stellen wir folgende Wurzelfunctionen auf:
\begin{gather*}
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}, \quad
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\lambda\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}    \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\mu\lambda}}},\\
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}.
\end{gather*}

Diese multipliciren wir sämmtlich mit dem Factor:
\[
\frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}}{R}.
\]

Da das Product dieses Factors mit $\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}$ gleich $F_{\kappa\lambda} F_{\kappa\mu}$ ist, so bekommen wir dadurch folgendes System:
\[
F_{\kappa\lambda}F_{\kappa\mu}, \quad
F_{\lambda\mu}F_{\lambda\kappa}, \quad
F_{\mu\kappa}F_{\mu\lambda}, \quad
\frac{H_{\kappa}H_{\lambda}H_{\mu}}{R},
\]
von dem leicht einzusehen ist, dass die einzelnen Grössen unter einander linear unabhängig sind. Denn zwischen den ersten drei Gliedern, welche quadratische Functionen von $x$, $y$, $z$ sind, die in den Punkten $\kappa$, $\lambda$, $\mu$ verschwinden, besteht offenbar keine Relation. Der letzten aber können wir, da
\[
H_{\kappa}H_{\lambda}G_{\kappa\lambda} = RF_{\kappa\lambda}
\]
ist, die Form geben:
\[
\frac{H_{\mu}F_{\kappa\lambda}}{G_{\kappa\lambda}}.
\]
Wäre diese durch die drei früheren ausdrückbar, so müsste eine Gleichung bestehen von der Form:
\[
H_{\mu}F_{\kappa\lambda} = G_{\kappa\lambda}\overline{G},
\]
wo $\overline{G}$ eine homogene quadratische Function bedeutet. Diese Gleichung müsste, da sie nur von der vierten Ordnung ist, eine Identität sein. Es müsste also $H_{\mu}$ durch $G_{\kappa\lambda}$ theilbar sein, was nicht der Fall ist. Die Function $\Psi\sigma_{\kappa\lambda\mu}$ muss deshalb darstellbar sein in dieser Form:
\[
\Psi\sigma_{\kappa\lambda\mu} =
\frac{R^0}
{\sqrt{\smash[b]{H^0_{\kappa}}} \sqrt{\smash[b]{H^0_{\lambda}}} \sqrt{\smash[b]{H^0_{\mu}}}}\,
\left\{ G(x_0,\, y_0,\, z_0)
 + C\, \frac{H^0_{\kappa} H^0_{\lambda} H^0_{\mu}}{R^0}
\right\},
\]
wo $G(x_0,\, y_0,\, z_0)$ eine quadratische Function bedeutet, die in den Punkten $\kappa$, $\lambda$, $\mu$ verschwindet. Dieser Ausdruck für $\Psi\sigma_{\kappa\lambda\mu}$ muss ferner so bestimmt \Pg{143} werden, dass er verschwindet, wenn $(x_0,\, y_0,\, z_0) = (x_h,\, y_h,\, z_h)\, (h = 1,\, 2,\, 3)$ gesetzt wird. Zu diesem Zweck bilden wir eine sechsgliedrige Determinante, deren erste Horizontalreihe durch die Grössen
\[
x_0^2, \quad
x_0 y_0, \quad
x_0 z_0, \quad
y_0^2, \quad
y_0 z_0, \quad
z_0^2
\]
gebildet wird. Die darauf folgenden sollen aus dieser dadurch entstehen, dass man $(x_0,\, y_0,$ $z_0)$ der Reihe nach durch
\[
(x_1,\, y_1,\, z_1), \quad
(x_2,\, y_2,\, z_2), \quad
(a_{\kappa},\, b_{\kappa},\, c_{\kappa}), \quad
(a_{\lambda},\, b_{\lambda},\, c_{\lambda}), \quad
(a_{\mu},\, b_{\mu},\, c_{\mu})
\]
ersetzt. Diese Determinante multipliciren wir, um sie in Bezug auf die Indices $\kappa$, $\lambda$, $\mu$ symmetrisch zu machen, mit dem Vorzeichen
\[
\epsilon = (-1)^{\kappa \mid \lambda\mu + \lambda\mid \mu}
\]
und bezeichnen das Product durch
\[
G(0,\, 1,\, 2)_{\kappa\lambda\mu}.
\]
Unter $G(0,\, 1,\, 3)_{\kappa\lambda\mu}$ soll dann diejenige Grösse verstanden werden, die aus $G(0,\, 1,\, 2)_{\kappa\lambda\mu}$ durch Vertauschung des Werthsystems $(x_2,\, y_2,\, z_2)$ mit $(x_3,\, y_3,\, z_3)$ entsteht, u.~s.~f. Es ist dann offenbar:
\begin{align*}
&G(0,\, 1,\, 2) = - G(1,\, 0,\, 2), \\
&G(0,\, 0,\, 2) = 0, \text{ etc.}
\end{align*}
Die Function $G(x_0,\, y_0,\, z_0)$ muss dann auf die Form gebracht werden können:
\[
G(x_0,\, y_0,\, z_0) =
a\, G(0,\, 2,\, 3)_{\kappa\lambda\mu} +
b\, G(0,\, 3,\, 1)_{\kappa\lambda\mu} +
c\, G(0,\, 1,\, 2)_{\kappa\lambda\mu},
\]
wo $a$, $b$, $c$ von $(x_0,\, y_0,\, z_0)$ unabhängige Coefficienten bedeuten. Diese Coefficienten müssen so bestimmt werden, dass der Ausdruck
\[
G(x_0,\, y_0,\, z_0) +
C\, \frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
\]
verschwindet, wenn $(x_0,\, y_0,\, z_0)$ gleich einem der drei andern Werthsysteme gesetzt wird. Wir erhalten also:
\[
G(x_1,\, y_1,\, z_1) +
C\, \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1} = 0.
\]
Andrerseits ist aber, da $G(0,\, 3,\, 1)_{\kappa\lambda\mu}$ und $G(0,\, 1,\, 2)_{\kappa\lambda\mu}$ verschwinden, wenn $(x_0$, $y_0,\, z_0) = (x_1,\, y_1,\, z_1)$ gesetzt wird:
\[
G(x_1,\, y_1,\, z_1) = a\, G(1,\, 2,\, 3)_{\kappa\lambda\mu}.
\]
Wir können also setzen:
\begin{align*}
 C &= G(1,\, 2,\, 3)_{\kappa\lambda\mu},\\
 a &= - \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1}.
\end{align*}
\Pg{144} In derselben Weise ergiebt sich:
\begin{align*}
 b &= - \frac{H^2_{\kappa}H^2_{\lambda}H^2_{\mu}}{R^2},\\
 c &= - \frac{H^3_{\kappa}H^3_{\lambda}H^3_{\mu}}{R^3}.
\end{align*}

Die Function, welche wir auf diese Weise erhalten, bezeichnen wir durch $R_{\kappa\lambda\mu}$:
\FA{144-67}\[
\tag{67}
\left\{
\begin{aligned}
R_{\kappa\lambda\mu} &= \frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
G(1,\, 2,\, 3)_{\kappa\lambda\mu} - \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1}
G(2,\, 3,\, 0)_{\kappa\lambda\mu}\\
&+ \frac{H^2_{\kappa}H^2_{\lambda}H^2_{\mu}}{R^2}
G(3,\, 0,\, 1)_{\kappa\lambda\mu} -
\frac{H^3_{\kappa}H^3_{\lambda}H^3_{\mu}}{R^3}
G(0,\, 1,\, 2)_{\kappa\lambda\mu}\\
&= \sum\left\{±\frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
G(1,\, 2,\, 3)_{\kappa\lambda\mu}\right\},
\end{aligned}
\right.
\]
in welcher Summe jedes Glied aus dem vorhergehenden durch cyklische Vertauschung der Werthsysteme $(x_0,\, y_0,\, z_0) \cdots (x_3,\, y_3,\, z_3)$ und durch Aenderung des Zeichens hervorgeht. Die Grösse $R$ bedeutet in dieser Formel die dritte Wurzel aus dem Product aller sieben Grössen $H_{\alpha}$:
\[
R = \sqrt[3]{H_1 H_2 H_3 H_4 H_5 H_6 H_7};
\]
sie kann indess auch rational dargestellt werden.

Da $R_{\kappa\lambda\mu}$ offenbar eine alternirende Function der vier Werthsysteme ist, so erhalten wir jetzt:
\FA{144-68}\[
\tag{68}
\Psi\sigma_{\kappa\lambda\mu} = c \prod^{3}_{k=6}\Sic{114}\left\{
\frac{R^{(k)}}{\sqrt{\smash[b]{H^{(k)}_{\kappa}}}
\sqrt{\smash[b]{H^{(k)}_{\lambda}}} \sqrt{\smash[b]{H^{(k)}_{\mu}}}}\right\}\,
R_{\kappa\lambda\mu},
\]
wo $c$ einen von allen Werthsystemen unabhängigen Factor bedeutet. Dieser kann indess möglicher Weise noch von dem Index $\kappa\lambda\mu$ abhängen.

IV. \quad $m = 0$.

Hier gehen wir aus von dem System:
\[
\sqrt{\smash[b]{H_{\kappa}}}\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}},\
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}, \
\sqrt{\smash[b]{H_{\mu}}}\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu\kappa}}}, \
\sqrt{\smash[b]{H_{\kappa\lambda}}}\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}},
\]
oder:
\[
\sqrt{R}F_{\kappa\lambda}, \quad
\sqrt{R}F_{\lambda\mu}, \quad
\sqrt{R}F_{\mu\kappa}, \quad
\sqrt{R}\frac{F_{\kappa\lambda}F_{\kappa\mu}G_{\lambda\mu}}
{H_{\kappa}}.
\]
Dass diese Grössen linear unabhängig sind, zeigt sich in derselben einfachen Weise, wie früher. Es muss sich also jede Wurzelfunction dritter Ordnung mit dem Index $0$ in dieser Form darstellen lassen:
\[
\sqrt{R}\frac{(Ax + By + Cz)H_{\kappa} + DF_{\kappa\lambda}F_{\kappa\mu}G_{\lambda\mu}}{H_{\kappa}}.
\]
\Pg{145} Der Zähler dieses Quotienten ist eine homogene Function vierter Ordnung, die an allen Doppelpunkten verschwindet, an der Stelle $\kappa$ aber von der zweiten Ordnung. Hier ist der Index $\kappa$ bevorzugt; wir können aber dieselbe Function in den drei Formen:
\[
 \sqrt{R}\, \frac{G_1}{H_{\kappa}}, \quad
 \sqrt{R}\, \frac{G_2}{H_{\lambda}}, \quad
 \sqrt{R}\, \frac{G_3}{H_{\mu}},
\]
also auch in der Form:
\[
 \sqrt{R}\, \frac{AG_1 + BG_2 + CG_3}
               {AH_{\kappa}+ BH_{\lambda}+ CH_{\mu}}
\]
darstellen, wo $A$, $B$, $C$ beliebige Coefficienten, und $G_1$, $G_2$, $G_3$ homogene Functionen vierter Ordnung bedeuten, die sämmtlich an den sieben Doppelpunkten verschwinden. Wir können also als Nenner eine willkürliche lineare Function der Grössen $H$, $\overline{H}$, $\overline{\overline{H}}$ einführen, z.~B.\ die, von der wir die unteren Grenzen der Integrale abhängig gemacht haben. Es ist dann klar, dass der Zähler ebenfalls in den vier Punkten $(a_h,\,  b_h,\,  c_h)\, (h = 0,\, 1,\, 2,\, 3)$ verschwinden muss. Denn es ist
\[
 (AG_1 + BG_2 + CG_3)H_{\kappa} = \mathsf{H} G_1;
\]
wird nun $(x,\, y,\, z) = (a_h,\, b_h,\, c_h)$ gesetzt, so wird $\mathsf{H} = 0$, während $H_{\kappa}$ (wenn wir nicht eine besondere Wahl der Punkte $(a_h,\, b_h,\, c_h)$ annehmen) von Null verschieden ist. Daraus folgt, dass wir jede Wurzelfunction dritter Ordnung mit dem Index $0$ in dieser Form darstellen können:
\[
 \sqrt{R}\, \frac{G}{\mathsf{H}},
\]
wo $G$ eine homogene Function vierter Ordnung bedeutet, die in den sieben Doppelpunkten und den vier Punkten $(a_h,\, b_h,\, c_h)$ $(h = 0,\, 1,\, 2,\, 3)$ verschwindet. Für die Function $\Psi\sigma_0$ tritt nun noch die Bedingung hinzu, dass sie an drei ferneren Stellen: $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ verschwinden muss. Durch diese $14$ völlig gleichartigen Bedingungen ist die Function bis auf einen von $(x_0,\, y_0,\, z_0)$ unabhängigen Factor definirt. Wir haben eine Function vierter Ordnung in Form einer Determinante zu bilden, deren $15$ Horizontalreihen aus der Reihe
\[
 x^4, \quad x^3 y, \quad x^3 z \cdots z^4
\]
dadurch hervorgehen, dass man für $x$, $y$, $z$ die Grössen
\begin{gather*}
 (x_h,\, y_h,\, z_h)\, (h = 0,\, 1,\, 2,\, 3), \quad
 (a_h,\, b_h,\, c_h)\, (h = 0,\, 1,\, 2,\, 3),   \\
 (a_{\alpha}, b_{\alpha}, c_{\alpha})\, (\alpha = 0,\, 1,\, \cdots 7\Sic{115})
\end{gather*}
setzt. Diese Determinante, die eine alternirende Function sämmtlicher $15$ Grössensysteme ist, denken wir uns noch mit einem alternirenden Vorzeichen behaftet; das Product ist dann unabhängig von den Indices und kann durch $S_0$ bezeichnet werden. Da $\Psi\sigma_0$ eine alternirende Function sein soll, so haben wir zu setzen: \Pg{146}
\FA{146-68}\[
\tag{68}
\Psi\sigma_0 = c \prod^{3}_{k=0}\left\{
\frac{\sqrt{R^{(k)}}}{\mathsf{H}^{(k)}}\right\}\, S_0,
\]
wo $c$ eine Constante bedeutet. Dies ist demnach der einzige Fall, in welchem wir die unteren Grenzen der Integrale in den Ausdruck von $\Psi\sigma_m$ aufgenommen haben; und auch hier ist es aus der Bildung des Ausdrucks unmittelbar klar, dass eine Aenderung der unteren Grenzen auf die Function $\sigma_0$ keinen Einfluss ausübt, wenn man nur die neuen unteren Grenzen so wählt, dass die entsprechenden Punkte der Curve $M = 0$ auf einer graden Linie liegen.

\setcounter{footnote}{0}\PaperStart{4}{Nachtrag. Ueber die hyperelliptischen Functionen dreier Variabeln}
\PartTitle{\Pg{147}Nachtrag.}{Ueber die hyperelliptischen Functionen dreier Variabeln.}
Den allgemeinen Entwicklungen liegt die Annahme zu Grunde, dass keine der graden $\Theta$-Functionen zugleich mit den Argumenten verschwindet, dass also alle $36$ Grössen $c_0$, $c_{\kappa\lambda\mu}$ von Null verschieden sind. Der Vollständigkeit wegen möge nun der Fall untersucht werden, in welchem eine dieser $36$ Constanten gleich Null ist.

Ist $c_{\kappa\lambda\mu} = 0$, so setzen wir $\kappa\lambda\mu = \epsilon$, und bezeichnen durch $1',\, 2',\, 3'\cdots 7'$ die Indices $\kappa$, $\lambda$, $\mu$, $\beta\gamma\delta$, $\gamma\delta\alpha$, $\delta\alpha\beta$, $\alpha\beta\gamma$ in irgend welcher Reihenfolge. Bedeutet dann $a$ irgend eine Combination der neuen primitiven Indices, und setzen wir $\Theta_{\epsilon a} = \overline{\, \Theta}_a$, so sind wieder durch $\overline{\, \Theta}_0$, $\overline{\, \Theta}_{\kappa'\lambda'\mu'}$ alle graden, durch $\overline{\, \Theta}_{\kappa'}$ und $\overline{\, \Theta}_{\kappa'\lambda'}$ alle ungraden Theta-Functionen bezeichnet, und es wird $\overline{\, \Theta}_0 = 0$, wenn die Argumente gleich Null gesetzt werden. Derjenige Fall, in welchem eine der $35$ Grössen $c_{\kappa\lambda\mu}$ den Werth Null hat, lässt sich daher durch eine Aenderung des Systems der primitiven Indices immer zurückführen auf den, wo $c_0 = 0$ ist.

Wir nehmen deshalb an, dass $c_0 = 0$, die übrigen $35$ Grössen $c_{\kappa\lambda\mu}$ dagegen von $0$ verschieden sind. Im Uebrigen bleiben offenbar die auf \Go{\Here-p-23}{S.~23} und \Go{\Here-p-25}{25} aufgestellten Relationen unter den Theta-Functionen bestehen; es ist also:
\FA{147-1}\begin{gather*}
\tag{1}
\begin{split}
\sum^{7}_{\alpha=0}\!\left[(-1)^{(k\alpha,l\alpha,m\alpha)}
 \Theta(v+w\cdots)_{klm\alpha}
 \Theta(v-w\cdots)_{m\alpha}
 \Theta(u+v\cdots)_{k\alpha}
 \Theta(u-v\cdots)_{l\alpha}\right]\\
 = 0,
\end{split}   \\
\FArow{147-2}\tag{2}
\sum^{7}_{\alpha=0}\left[(-1)^{(k\alpha,l\alpha,m\alpha)}
c_{klm\alpha}
c_{m\alpha}
\, \Theta_{k\alpha}
\, \Theta_{l\alpha}\right] = 0.
\end{gather*}

Die zuletzt aufgestellte Gleichung unterscheidet sich nur dann von der früheren, wenn der Index $kl$ grade ist, also entweder $= 0$, oder $= \kappa\lambda\mu$. Demnach erhalten wir die für diesen Fall charakteristischen Gleichungen, indem wir $l = k$, oder $l = k_{\kappa\lambda\mu}\Sic{116}$ setzen: \Pg{148}
\FA{148-3}\begin{gather*}
\tag{3}
\sum^{7}_{\alpha=0}\left[
(-1)^{m\alpha \mid k\alpha} c^2_{m\alpha} \, \Theta^2_{k\alpha}
\right] = 0, \\
\FArow{148-4}\tag{4}
\sum^{7}_{\alpha=0}\left[
(-1)^{(k\alpha,k\alpha\kappa\lambda\mu,m\alpha)}
c_{m\alpha\kappa\lambda\mu}
c_{m\alpha}
\, \Theta_{k\alpha}
\, \Theta_{k\alpha\kappa\lambda\mu}
\right] = 0.
\end{gather*}
Aus der letzten Gleichung folgt, dass die drei Producte
\[
\, \Theta_{\kappa}\, \Theta_{\lambda\mu}, \quad
\, \Theta_{\lambda}\, \Theta_{\mu\kappa}, \quad
\, \Theta_{\mu}\, \Theta_{\kappa\lambda}
\]
und allgemeiner:
\FA{148-5}\[
\tag{5}
\, \Theta_{k\kappa}\, \Theta_{k\lambda\mu}, \quad
\, \Theta_{k\lambda}\, \Theta_{k\mu\kappa}, \quad
\, \Theta_{k\mu}\, \Theta_{k\kappa\lambda}
\]
immer durch eine lineare homogene Gleichung verbunden sind; dasselbe gilt von den drei Producten
\FA{148-6}\[
\tag{6}
\, \Theta_{k\alpha\beta}\, \Theta_{k\gamma\delta}, \quad
\, \Theta_{k\beta\gamma}\, \Theta_{k\alpha\delta}, \quad
\, \Theta_{k\gamma\alpha}\, \Theta_{k\beta\delta}.
\]

Wir wollen nun die Anfangsglieder der ungraden Functionen $\Theta_{\kappa}$, $\Theta_{\lambda\mu}$ durch $u_{\kappa}$, $u_{\lambda\mu}$, das Anfangsglied der graden Function $\Theta_0$, welches eine homogene quadratische Function der Argumente ist, durch $w_0$ bezeichnen.

Aus \FR{148-6}{(6)} erhalten wir, indem wir dort $k = \delta$ setzen, eine homogene lineare Gleichung zwischen:
\[
\, \Theta_{\alpha}\, \Theta_{\beta\gamma\delta}, \quad
\, \Theta_{\beta}\, \Theta_{\gamma\alpha\delta}, \quad
\, \Theta_{\gamma}\, \Theta_{\alpha\beta\delta}.
\]
Dieselbe Gleichung muss bestehen zwischen den Anfangsgliedern dieser Functionen:
\[
c_{\beta\gamma\delta}u_{\alpha}, \quad
c_{\gamma\alpha\delta}u_{\beta}, \quad
c_{\alpha\beta\delta}u_{\gamma}.
\]
Daher besteht eine lineare Gleichung zwischen den drei homogenen linearen Functionen der Argumente: $u_{\alpha}$, $u_{\beta}$, $u_{\gamma}$. Dies können wir so aussprechen:

I. \quad Die sieben graden Linien $u_{\kappa} = 0$ $(\kappa = 1,\, 2\cdots 7)$ gehen sämmtlich durch einen Punkt. Diesen Punkt bezeichnen wir durch $(0)$.

Setzen wir ferner in dem System \FR{148-5}{$(5)$} $k = \delta\mu$, so erhalten wir eine Gleichung zwischen
\[
\, \Theta_{\kappa\delta\mu}\, \Theta_{\delta\lambda}, \quad
\, \Theta_{\lambda\delta\mu}\, \Theta_{\delta\kappa}, \quad
\, \Theta_{\kappa\delta\lambda\mu}\, \Theta_{\delta}.
\]
Hieraus ergiebt sich, wenn wir wieder auf die Anfangsglieder zurückgehen, eine lineare homogene Gleichung zwischen $u_{\delta\lambda}$, $u_{\delta\kappa}$, $u_{\delta}$. Daraus ist ersichtlich:

II. \quad Die sieben Graden $u_{\kappa} = 0$ und $u_{\alpha\kappa} = 0$ $(\alpha = 1,\, 2\cdots 7$, aber $\lessgtr\kappa)$ schneiden sich in einem Punkte. Diesen bezeichen\Sic{117} wir durch $(\kappa)$.

Endlich setzen wir im System \FR{148-5}{$(5)$} $k = \kappa\lambda$. Dann folgt eine homogene lineare Gleichung zwischen
\[
\, \Theta_{\lambda}\, \Theta_{\kappa\mu}, \quad
\, \Theta_{\kappa}\, \Theta_{\lambda\mu}, \quad
\, \Theta_{\kappa\lambda\mu}\, \Theta_0.
\]
Hieraus ergiebt sich, dass eine ebensolche Gleichung bestehen muss zwischen den drei quadratischen Functionen: \Pg{149}
\[
u_\kappa u_{\lambda\mu}, \quad u_\lambda u_{\kappa\mu}, \quad w_0.
\]
Dadurch erkennen wir, dass die beiden Graden $u_\kappa = 0$, $u_\lambda = 0$ sich auf dem Kegelschnitt $w_0 = 0$ schneiden, ebenso die Graden $u_\kappa = 0$ und $u_{\kappa \mu} = 0$. Wir sehen also:

III. \quad Die acht definirten Punkte $(0),\, (1),\, (2) \cdots (7)$ liegen auf dem Kegelschnitt $w_0 = 0$.

Durch diese drei Sätze ist die Lage der $28$ Graden $u_\kappa = 0$, $u_{\kappa \lambda} = 0$ zu einander und in Bezug auf den Kegelschnitt $w_0 = 0$ ausreichend charakterisirt; die Graden sind die \Example{66}Verbindungslinien von acht Punkten des Kegelschnitts, und zwar $u_\kappa = 0$ die Verbindungslinie der Punkte $(0)$ und $(\kappa)$, $u_{\kappa \lambda} = 0$ die der Punkte $(\kappa)$ und $(\lambda)$. Wir wählen nun ein besonderes Coordinatensystem. $v = 0$ sei die Tangente an den Kegelschnitt im Punkte $(0)$; $v'' = 0$ irgend eine andere Tangente, und $v' = 0$ die Verbindungslinie der beiden Berührungspunkte. Der Gleichung des Kegelschnitts können wir dann die Form geben:
\[
vv''-v'^2 = 0.
\]
Für die Punkte, die auf dem Kegelschnitte liegen, hat man dann:
\[
\frac{v'}{v}=p, \quad \frac{v''}{v}=p^2;
\]
und es entspricht jedem Punkte der Curve ein Werth von $p$, und umgekehrt; speziell dem Punkte (0) der Werth $p = \infty$. Die Werthe von $p$, welche den übrigen Punkten $(1),\, (2) \cdots (7)$ entsprechen, bezeichnen wir durch $a_1,\, a_2 \cdots a_7$. Die Verbindungslinie der Punkte (0) und $(\kappa)$ hat dann die Gleichung $a_\kappa v - v' = 0$, die der Punkte $(\kappa)$ und $(\lambda)$ die folgende: $a_\kappa a_\lambda v - (a_\kappa  + a_\lambda )v' + v'' = 0$; wir können daher setzen
\FA{149-7}\[
\tag{7}
 w_0 = l_0 (vv'' - v'^2 ), \quad
 u_\kappa = l_\kappa v_\kappa, \quad
 u_{\kappa \lambda} = l_{\kappa \lambda} v_{\kappa \lambda};
\]
wo
\FA{149-8}\[
\tag{8}
 v_\kappa = a_\kappa v - v'; \quad
 v_{\kappa \lambda} = a_\kappa a_\lambda v
 - (a_\kappa + a_\lambda) v' + v''
\]
ist, und $l_0$, $l_\kappa$, $l_{\kappa \lambda}$ noch genauer zu bestimmende Constanten bedeuten.

Wir können bewirken, dass zwei von den sieben Grössen $a_\kappa$ willkürlich vorgeschriebene Werthe erhalten. Wir können z.~B.\ erreichen, dass $a_1 = 0$ wird dadurch, dass wir die Linie $v'' = 0$ mit der Tangente im Punkte (1) zusammenfallen lassen. Dann können wir noch $v$, $v'$, $v''$ mit drei Constanten $a$, $b$, $c$ multipliciren, die aber der Bedingung $ac = b^2$ genügen müssen, damit die Gleichung des Kegelschnitts ungeändert bleibt. Dadurch können wir bewirken, dass $a_2 = 1$ wird; die übrigen Grössen $a_3,\, a_4 \cdots a_7$ sind dann die wesentlichen Constanten des Systems. Wir denken uns also zwei dieser Grössen willkürlich gewählt; damit ist das ganze Grössensystem $a_1,\, a_2 \cdots a_7$ völlig bestimmt. Es bleibt dann noch eine Aenderung übrig, die man \Pg{150} machen kann, ohne die Gleichungen der Graden und des Kegelschnitts zu ändern; man kann nämlich alle drei Grössen $v$, $v'$, $v''$ mit einem und demselben Factor $k$ multipliciren. Dadurch geht $v_\kappa$ und $v_{\kappa \lambda}$ in $v_{\kappa}' = kv_\kappa$, $v_{\kappa \lambda}' = kv_{\kappa \lambda}$; $w_0$ in $w_0'= k^2 w_0$ über; es treten also an die Stelle der Factoren $l_0$, $l_\kappa$, $l_{\kappa \lambda}$ folgende: $l_0' = l_0 k^2$, $l_\kappa' = l_\kappa k$, $l_{\kappa \lambda}' = l_{\kappa \lambda} k$. Ueber diesen Factor $k$ werden wir ebenfalls verfügen; jeder der Quotienten $\dfrac{l_\kappa}{l_0}$, $\dfrac{l_{\kappa \lambda}}{l_0}$, $\dfrac{c_{\kappa \lambda \mu}}{l_0}$ muss sich dann durch $a_1,\, a_2 \cdots a_7$ allein ausdrücken lassen.

Wir setzen in der Gleichung~\FR{148-4}{(4)} einmal $k = \kappa$, $m = \gamma \delta$, das andere Mal: $k = \gamma$, $m = \kappa \delta$. Dann erhalten wir die zwei Formeln:
\begin{align*}
&\sum_{\alpha = 0}^7 \left[ (-1)^{(\alpha \kappa, \alpha \lambda \mu,
  \alpha \gamma \delta )} c_{\alpha \gamma \delta \kappa \lambda \mu}
  c_{\alpha \gamma \delta} \, \Theta_{\alpha \kappa} \, \Theta_{\alpha \lambda \mu}\right] = 0,   \\
&\sum_{\alpha = 0}^7 \left[ (-1)^{(\alpha \gamma, \alpha \gamma \kappa \lambda \mu,
  \alpha \delta \kappa )} c_{\alpha \delta \lambda \mu} c_{\alpha \delta \kappa}
  \, \Theta_{\alpha \gamma} \, \Theta_{\alpha \gamma \kappa \lambda \mu}\right] = 0,
\end{align*}
die sich, mit Hinweglassung der verschwindenden Glieder und der gehörigen Vereinfachung der Vorzeichen, auf folgende reduciren:
\begin{gather*}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} \, \Theta_0 \, \Theta_{\kappa \lambda \mu}
+ (-1)^{\lambda \mid \mu} c_{\alpha \beta \lambda} c_{\gamma \delta \lambda}
\, \Theta_{\kappa \lambda} \, \Theta_{\mu} + (-1)^{\mu \mid \lambda} c_{\alpha \beta \mu}
c_{\gamma \delta \mu} \, \Theta_{\kappa \mu} \, \Theta_{\lambda} = 0,   \\
c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} \, \Theta_{\alpha \gamma}
\, \Theta_{\beta \delta} - c_{\beta \delta \kappa} c_{\alpha \gamma \kappa}
\, \Theta_{\beta \gamma} \, \Theta_{\alpha \delta} = (-1)^{\alpha \mid \beta + \gamma \mid \delta}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} \, \Theta_0 \, \Theta_{\kappa \lambda  \mu}.
\end{gather*}
Daraus ergiebt sich:
\begin{align*}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\kappa \lambda \mu} l_0 (v v'' - v'^2)
&+ (-1)^{\lambda \mid \mu} c_{\alpha \beta \lambda} c_{\gamma \delta \lambda}
l_{\kappa \lambda} l_\mu v_{\kappa \lambda} v_\mu   \\
&+ (-1)^{\mu \mid \lambda}
c_{\alpha \beta \mu} c_{\gamma \delta \mu} l_{\kappa \mu} l_\lambda v_{\kappa \mu} v_\lambda = 0;
\end{align*}
\begin{align*}
c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} l_{\alpha \gamma}
l_{\beta \delta} v_{\alpha \gamma} v_{\beta \delta}
&- c_{\beta \delta \kappa} c_{\alpha \gamma \kappa} l_{\beta \gamma}
l_{\alpha \delta} v_{\beta \gamma} v_{\alpha \delta} \\
&= (-1)^{\alpha \mid \beta + \gamma \mid \delta} c_{\alpha \beta \kappa}
c_{\gamma \delta \kappa} c_{\kappa \lambda \mu} l_0 (v v'' - v'^2 ).
\end{align*}

In der ersten Formel setzen wir $v_\lambda = 0$, also $v' = a_\lambda v$. Dann wird
\[
 v_\mu = (a_\mu - a_\lambda )v, \quad
 v_{\kappa \lambda} = v'' - a_{\lambda}^2 v, \quad
 vv''-v'^2 = v(v'' - a_\lambda^2 v).
\]
Daher erhalten wir:
\[
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\lambda \mu \kappa} l_0
= (-1)^{\lambda \mid \mu} (a_\lambda - a_\mu )c_{\alpha \beta \lambda}
c_{\gamma \delta \lambda} l_{\kappa \lambda} l_{\mu}.
\]
In der zweiten setzen wir $v_{\beta \gamma} = 0$, also $v'' = -a_\beta a_\gamma v + (a_\beta + a_\gamma )v'$. Dann wird
\begin{gather*}
v_{\alpha \gamma} = (a_\alpha - a_\beta )(a_\gamma v - v'), \quad
v_{\beta \delta} = (a_\delta - a_\gamma )(a_\beta v - v'),   \\
vv'' - v'^2 = - (a_\gamma v - v')(a_\beta v - v');
\end{gather*}
daher ist
\[
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\lambda \mu \kappa} l_0
= (-1)^{\alpha \mid \beta + \gamma \mid \delta} (a_{\alpha} - a_\beta ) (a_{\gamma}
- a_{\delta}) c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} l_{\alpha \gamma} l_{\beta \delta}.
\]
Wir führen nun folgende Bezeichnung ein:
\FA{150-9}\[
\tag{9}
(-1)^{\kappa \mid \lambda}(a_{\kappa} - a_{\lambda}) = a_{\kappa \lambda}.
\]
\Pg{151} Da $(-1)^{\kappa \mid \lambda}$ ein alternirendes Vorzeichen ist, so ist $a_{\lambda\kappa} = a_{\kappa\lambda}$. Die beiden Relationen, welche wir erhalten haben, sind dann:
\FA{151-10}\begin{align*}
\tag{10}
c_{\alpha\beta\kappa}c_{\gamma\delta\kappa} c_{\lambda\mu\kappa}l_0
&=
a_{\lambda\mu}c_{\alpha\beta\lambda}c_{\gamma\delta\lambda} l_{\kappa\lambda}l_{\mu},
\\
\FArow{151-11}\tag{11}
c_{\alpha\beta\kappa}c_{\gamma\delta\kappa} c_{\lambda\mu\kappa}l_0
&=
a_{\alpha\beta}a_{\gamma\delta}c_{\beta\gamma\kappa}
c_{\alpha\delta\kappa}l_{\alpha\gamma}l_{\beta\delta}.
\end{align*}
Vertauscht man in der ersten Formel $\kappa$ mit $\lambda$ und multiplicirt die neu entstehende Formel mit der ursprünglichen, so erhält man:
\FA{151-12}\[
\tag{12}
c^2_{\kappa\lambda\mu} l^2_0 =
a_{\kappa\mu}a_{\lambda\mu} l^2_{\kappa\lambda} l^2_{\mu}.
\]
Vertauscht man dagegen $\kappa$, $\lambda$, $\mu$ cyklisch und multiplicirt die drei so erhaltenen Formeln, so erhält man:
\FA{151-13}\[
\tag{13}
c^3_{\kappa\lambda\mu} l^3_0 =
a_{\kappa\lambda} a_{\kappa\mu} a_{\lambda\mu} l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}
l_{\kappa} l_{\lambda} l_{\mu}.
\]
Die Division beider Gleichungen liefert:
\[
c_{\kappa\lambda\mu}l_0 =
\frac{a_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu} l_{\kappa} l_{\lambda}}
{l_{\kappa\lambda}l_{\mu}}
=
\frac{a_{\kappa\lambda} l^2_{\kappa} l^2_{\lambda}}
{l^2_{\kappa\lambda}} \cdot
\frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
{l_{\kappa}l_{\lambda}l_{\mu}}.
\]
In dieser Form geschrieben, zeigt diese Gleichung, dass der Quotient
\[
\frac{a_{\kappa\lambda} l^2_{\kappa} l^2_{\lambda}}
{l^2_{\kappa\lambda} l^2_0} = r
\]
einen von den Indices $\kappa$, $\lambda$ unabhängigen Werth haben muss. Diesen Werth $r$ können wir, indem wir dadurch über den erwähnten willkürlichen Factor $k$ verfügen, gleich $1$ setzen; wir erhalten dann:
\FA{151-14}\begin{gather*}
\tag{14}
a_{\kappa\lambda} =
\frac{l^2_{\kappa\lambda} l^2_0}{l^2_{\kappa} l^2_{\lambda}};
\\
\FArow{151-15}\tag{15}
\frac{c_{\kappa\lambda\mu}}{l_0} =
\frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
{l_{\kappa} l_{\lambda} l_{\mu}}.
\end{gather*}
Diese Ausdrücke für die Grössen $a_{\kappa\lambda}$ und $c_{\kappa\lambda\mu}$ führen wir in die beiden Gleichungen~\FR{151-10}{(10)} und \FR{151-11}{(11)} ein. Dann verwandeln sich dieselben in Relationen zwischen den Grössen $l$ allein:
\FA{151-16}\begin{gather*}
\tag{16}
\frac{l_{\alpha\kappa}l_{\beta\kappa}l_{\gamma\kappa} l_{\delta\kappa} l_{\lambda\kappa}l_{\mu\kappa}}
{l^3_{\kappa}} =
\frac{l_{\alpha\lambda}l_{\beta\lambda}l_{\gamma\lambda} l_{\delta\lambda}l_{\kappa\lambda}l_{\mu\lambda}}
{l^3_{\lambda}},
\\
\FArow{151-17}\tag{17}
\frac{l_{\alpha\beta}l_{\alpha\gamma}l_{\alpha\delta}l_{\beta\gamma} l_{\beta\delta}l_{\gamma\delta}}
{l_{\kappa\lambda}l_{\kappa\mu}l_{\lambda\mu}} =
\frac{l^2_{\alpha}l^2_{\beta}l_{\gamma}\Sic{118}l^2_{\delta}}
{l_{\kappa}l_{\lambda}l_{\mu}l^2_0}.
\end{gather*}
Wir bezeichnen nun das Product aller sechs Grössen $l_{\alpha\kappa}$, die man erhält, wenn man für $\alpha$ die sechs von $\kappa$ verschiednen primitiven Indices setzt, durch $L_{\kappa}$; mit $L$ dagegen das Product aller $21$ Grössen $l_{\kappa\lambda}$. Aus dieser Definition folgt dann identisch:
\FA{151-18}\begin{gather*}
\tag{18}
L^2 = L_1 L_2 \cdots L_7,
\\
\FArow{151-19}\tag{19}
\frac{l_{\alpha\beta}l_{\alpha\gamma}l_{\alpha\delta}
l_{\beta\gamma} l_{\beta\delta}l_{\gamma\delta}}
{l_{\mu\lambda}l_{\mu\kappa}l_{\kappa\lambda}}=
\frac{L}{L_{\kappa}L_{\lambda}L_{\mu}}.
\end{gather*}
\Pg{152} Danach gehen die beiden Gleichungen~\FR{151-16}{(16)} und \FR{151-17}{(17)} in folgende über:
\FA{152-20}\[
\tag{20}
\frac{L_{\kappa}} {l^3_{\kappa}} =
\frac{L_{\lambda}} {l^3_{\lambda}}; \quad
\frac{L} {L_{\kappa}L_{\lambda}L_{\mu}} =
\frac{l^2_{\alpha}l^2_{\beta}l^2_{\gamma}l^2_{\delta}}
{l_{\kappa}l_{\lambda}l_{\mu}l^2_0}.
\]
Aus der ersten dieser Gleichungen folgt:
\FA{152-21}\[
\tag{21}
L_{\kappa} = ml_{\kappa}^3,
\]
wo $m$ eine von dem Index $\kappa$ unabhängige Grösse bedeutet; aus der zweiten dann:
\FA{152-22}\[
\tag{22}
L = \frac{m^3}{l_0^2} l_{\alpha}^2 l_{\beta}^2 l^2\Sic{119} l_0^2
l_{\kappa}^2\Sic{120} l_{\lambda}^2 l_{\mu}^2
= \frac{m^3 l^2}{l_0^2},
\]
wenn wir unter $l$ das Product der sieben Grössen $l_\alpha$ verstehen. Da nun $L^2$ gleich dem Product der sieben Grössen $L_{\kappa}$ ist, so folgt aus \FR{152-21}{(21)}, dass
\[
L^2 = m^7 l^3
\]
ist. Vergleichen wir dies mit \FR{152-22}{(22)}, so erhalten wir
\[
m = \frac{l} {l_0^4}.
\]
Es ist also:
\FA{152-23}\[
\tag{23}
L_{\kappa} = \frac{l l^3_{\kappa}} {l^4_0}, \quad
L = \frac{l^5}{l^{14}_0}.
\]
Es ist jetzt leicht, $\dfrac{l_{\kappa}}{l_0}$, $\dfrac{l_{\kappa\lambda}}{l_0}$, $\dfrac{c_{\kappa\lambda\mu}}{l_0}$ durch die $21$ Grössen $a_{\alpha\beta}$, d.~h. die Differenzen der sieben Parameter $a_1 \cdots a_7$ auszudrücken. Die letzte Gleichung $L_{\kappa} = \dfrac{ll^3_{\kappa}}{l^4_0}$ lässt sich so schreiben:
\[
\prod_{\alpha}(l_{\alpha\kappa}) =
\frac{ll^3_{\kappa}}{l^4_0}, \quad \text{oder: }
\prod_{\alpha}
\left(\frac{l_0l_{\alpha\kappa}}{l_{\alpha} l_{\kappa}}\right) =
\frac{l^2_0}{l^2_{\kappa}},
\]
wo das Product auszudehnen ist über alle von $\kappa$ verschiedenen Zahlen $\alpha$ der Reihe\,$1, 2 \cdots 7$. Da nun nach \FR{151-14}{(14)} $\dfrac{l^2_0l^2_{\kappa\lambda}}{l^2_{\kappa}l^2_{\lambda}} = a_{\kappa\lambda}$ ist, so erhalten wir:
\FA{152-24}\[
\tag{24}
\frac{l^4_{\kappa}}{l^4_0} =
\frac{1}{\prod\limits_\alpha (a_{\alpha\kappa})}.
\]
Aus der Gleichung~\FR{151-14}{(14)} geht nun weiter hervor:
\FA{152-25}\[
\tag{25}
\frac{l^4_{\kappa\lambda}}{l^4_0} =
\frac{a^2_{\kappa\lambda}}
{\prod\limits_\alpha (a_{\alpha\kappa})\,  \prod\limits_\alpha(a_{\alpha\lambda})},
\]
und aus \FR{151-15}{(15)}:
\FA{152-26}\[
\tag{26}
\frac{c^4_{\kappa\lambda\mu}}{l^4_0} =
\frac{a^2_{\kappa\lambda}a^2_{\kappa\mu}a^2_{\lambda\mu}}
{\prod (a_{\alpha\kappa})\, \prod (a_{\alpha\lambda})\,
 \prod (a_{\alpha\mu})}.
\]
\Pg{153} Nun ist
\begin{align*}
\prod_\alpha (a_{\alpha\kappa}) &= -
\prod_\alpha (a_{\alpha}-a_{\kappa})\\
&= - (a_{\alpha} - a_{\kappa})(a_{\beta} - a_{\kappa})
   (a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
   (a_{\lambda} - a_{\kappa})(a_{\mu} - a_{\kappa});
\end{align*}
es ist also:
\FA{153-27}\[
\tag{27}
\left\{
\begin{aligned}
\frac{l^4_{\kappa}}{l^2_0}\Sic{121}
&= \frac{-1}
{
(a_{\alpha}  - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma}  - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\lambda} - a_{\kappa})(a_{\mu}    - a_{\kappa})
}, \\
\frac{l^4_{\kappa\lambda}} {l^4_0}
&= \frac{-1}
{
(a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\mu}    - a_{\kappa})(a_{\alpha} - a_{\lambda})},\\
& \phantom{{}= (a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})}
\ (a_{\beta}  - a_{\lambda})  (a_{\gamma} - a_{\lambda})
(a_{\delta} - a_{\lambda})  (a_{\mu}    - a_{\lambda})\\
\frac{c^4_{\kappa\lambda\mu}}{l^4_0}
&= \frac{-1}
{
(a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\alpha} - a_{\lambda})  (a_{\beta}  - a_{\lambda})}.\\
& \phantom{{}={}}\,\ {
(a_{\gamma} - a_{\lambda})  (a_{\delta} - a_{\lambda})
(a_{\alpha} - a_{\mu})      (a_{\beta}  - a_{\mu})
(a_{\gamma} - a_{\mu})      (a_{\delta} - a_{\mu})
}
\end{aligned}
\right.
\]
Damit ist die Aufgabe, die in der Theorie vorkommenden Constanten durch unabhängige Grössen auszudrücken, gelöst.

Wir gehen nun dazu über, einige einfache Relationen unter den Theta-Functionen selbst aufzustellen, aus denen die Art ihres algebraischen Zusammenhangs klar erkannt werden kann. Die algebraische Darstellung der $\Theta$-Quotienten durch drei unabhängige Grössen $x_1$, $x_2$, $x_3$ ergiebt sich dann fast von selbst. Wir wollen aber zuvor von den Theta-Functionen ihre irrationalen constanten Factoren $l_0$, $l_{\kappa}$, $l_{\kappa\lambda}$, $c_{\kappa\lambda\mu}$ absondern, und
\FA{153-28}\[
\tag{28}
 \, \Theta_0 = l_0\sigma_0, \quad
 \, \Theta_{\kappa} = l_{\kappa}\sigma_{\kappa}, \quad
 \, \Theta_{\kappa\lambda} = l_{\kappa\lambda}\sigma_{\kappa\lambda}, \quad
 \, \Theta_{\kappa\lambda\mu} = c_{\kappa\lambda\mu}\sigma_{\kappa\lambda\mu}
\]
setzen, so dass jetzt das Anfangsglied in der Entwickelung von $\sigma_0$ gradezu $= vv'' - v'^2$, das von $\sigma_{\kappa} = v\Sic{122}$, das von $\sigma_{\kappa\lambda} = v_{\kappa\lambda}$, und das Anfangsglied von $\sigma_{\kappa\lambda\mu} = 1$ ist.

Ferner dividiren wir durch $\sigma_0$ alle $63$ übrigen Grössen $\sigma_m$, und bezeichnen den Quotienten durch $p_m$. Es ist also
\FA{153-29}\[
\tag{29}
p_{\kappa} = \frac{\sigma_{\kappa}}{\sigma_0}, \quad
p_{\kappa\lambda} = \frac{\sigma_{\kappa\lambda}}{\sigma_0}, \quad
p_{\kappa\lambda\mu} = \frac{\sigma_{\kappa\lambda\mu}}{\sigma_0}.
\]

I. \quad Wir leiten zunächst eine Relation her aus der Gleichung~\FR{148-3}{(3)}, indem wir dort $k = 0$, $m = \kappa\lambda\mu$ setzen. Für $\alpha = \kappa,\, \lambda,\, \mu$ verschwindet der Factor $c_{m\alpha}$; es ist also:
\[
c^2_{\kappa\lambda\mu} \Theta^2_0 + \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\alpha\kappa\lambda\mu \mid \alpha} c^2_{\alpha\kappa\lambda\mu} \Theta^2_{\alpha}
\right\} = 0,
\]
oder:
\[
c^2_{\kappa\lambda\mu} \Theta^2_0 + \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
c^2_{\beta\gamma\delta} \Theta^2_{\alpha}
\right\} = 0.
\]
Führen wir hier die Grössen $p$ ein, so erhalten wir: \Pg{154}
\[
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   (-1)^{\beta\gamma\delta \mid \alpha}
   \frac{-c_{\beta\gamma\delta}^2 l_{\alpha}^2}
        {c_{\kappa\lambda\mu}^2 l_0^2}
   p_{\alpha}^2
 \right\} = 1.
\]
Nun ist nach \FR{151-15}{(15)}
\[
 \frac{c_{\beta\gamma\delta}}{l_0}
 = \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
        {l_{\beta} l_{\gamma} l_{\delta}}, \quad
 \frac{c_{\kappa\lambda\mu}}{l_0}
 = \frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
        {l_{\kappa} l_{\lambda} l_{\mu}};
\]
daher:
\[
 \frac{c_{\beta\gamma\delta} l_{\alpha}}
      {c_{\kappa\lambda\mu} l_0}
=\frac{l_{\alpha} l_{\kappa} l_{\lambda} l_{\mu}}
      {l_{\beta} l_{\gamma} l_{\delta} l_0}
 \ \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
      {l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}.
\]
Wenden wir hier die Formel~\FR{151-17}{(17)} an, so folgt:
\[
 \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
      {l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
 =
 \frac{l_{\alpha}^2 l_{\beta}^2 l_{\gamma}^2 l_{\delta}^2}
      {l_{\kappa} l_{\lambda} l_{\mu} l_0^2}
 \ \frac{1}{l_{\alpha\beta} l_{\alpha\gamma} l_{\alpha\delta}},
\]
daher:
\[
 \frac{c_{\beta\gamma\delta} l_{\alpha}}
      {c_{\kappa\lambda\mu} l_0}
 =
 \frac{l_{\alpha}^3 l_{\beta} l_{\gamma} l_{\delta}} {l_0^3}
 \ \frac{1}{l_{\alpha\beta} l_{\alpha\gamma} l_{\alpha\delta}}.
\]
Erheben wir diese Formel in's Quadrat, so ist nach \FR{151-14}{(14)}:
\[
 \frac{l_0^6 l_{\alpha\beta}^2
        l_{\alpha\gamma}^2 l_{\alpha\delta}^2}
      {l_{\alpha}^6 l_{\beta}^2 l_{\gamma}^2 l_{\delta}^2}
 = a_{\alpha\beta} a_{\alpha\gamma} a_{\alpha\delta};
\]
es ist also:
\[
 \frac{c_{\beta\gamma\delta}^2 l_{\alpha}^2}
      {c_{\kappa\lambda\mu}^2 l_2^0\Sic{123}}
 =
 \frac{1}{a_{\alpha\beta} a_{\alpha\gamma} a_{\alpha\delta}}
 =
 \frac{(-1)^{\beta\gamma\delta \mid \alpha}}
      {(a_{\beta} - a_{\alpha})
        (a_{\gamma} - a_{\alpha})
        (a_{\delta} - a_{\alpha})};
\]
mithin erhalten wir:
\FA{154-A}\[
\tag{A}
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   \frac{p_{\alpha}^2}
        {(a_{\alpha} - a_{\beta})
          (a_{\alpha} - a_{\gamma})
          (a_{\alpha} - a_{\delta})}
 \right\} = 1.
\]
Zwischen je vier der sieben Grössen $p_{\alpha}^2$ besteht also eine nicht homogene lineare Gleichung.

II. \quad Wir gehen zurück auf die Gleichung~\FR{147-2}{(2)}. Aus dieser geht hervor, dass zwischen den vier Producten $\sigma_{\alpha}\sigma_{\alpha\kappa}$, $\sigma_{\beta} \sigma_{\beta\kappa}$, $\sigma_{\gamma}\sigma_{\gamma\kappa}$, $\sigma_{\delta}\sigma_{\delta\kappa}$ eine lineare homogene Gleichung
\[
   A\sigma_{\alpha}\sigma_{\alpha\kappa}
 + B\sigma_{\beta} \sigma_{\beta\kappa}
 + C\sigma_{\gamma}\sigma_{\gamma\kappa}
 + D\sigma_{\delta}\sigma_{\delta\kappa} = 0
\]
besteht; man erhält diese, indem man $k = \kappa$, $l = 0$, $m = \lambda\mu$ setzt. Wir wollen aber die Coefficienten in anderer Weise bestimmen. Offenbar muss dieselbe Gleichung zwischen den Anfangsgliedern bestehen:
\[
   A v_{\alpha} v_{\alpha\kappa}
 + B v_{\beta}  v_{\beta\kappa}
 + C v_{\gamma} v_{\gamma\kappa}
 + D v_{\delta} v_{\delta\kappa} = 0.
\]
Wir setzen nun $v = 1$, $v' = p$, $v'' = p^2$; dann geht
\[
 v_{\kappa} \text{ in } a_{\kappa} - p, \quad
 v_{\kappa\lambda} \text{ in } (a_{\kappa} - p) (a_{\lambda} - p)
\]
über. Es muss also, für willkürliche Werthe von $p$, die Gleichung bestehen: \Pg{155}
\[
A(a_{\alpha} - p)^2 + B(a_{\beta} - p)^2 + C(a_{\gamma} - p)^2 + D(a_{\delta} - p)^2 = 0.
\]
Daraus geht hervor: Zwischen je vier Functionen $p_{\alpha}p_{\alpha\kappa}$, $p_{\beta}p_{\beta\kappa}$, $p_{\gamma}p_{\gamma\kappa}$, $p_{\delta}p_{\delta\kappa}$ besteht eine Gleichung:
\FA{155-B}\[
\tag{B}
Ap_{\alpha}p_{\alpha\kappa} +
Bp_{\beta} p_{\beta\kappa} +
Cp_{\gamma}p_{\gamma\kappa} +
Dp_{\delta}p_{\delta\kappa} = 0,
\]
deren Coefficienten bestimmt sind durch die Formeln:
\begin{align*}
A\phantom{a_{\alpha}}      + B\phantom{a_{\beta}}
  + C\phantom{a_{\gamma}}  + D\phantom{a_{\delta}}  &= 0,\\
Aa_{\alpha}                + Ba_{\beta}
  + Ca_{\gamma}            + Da_{\delta}            &= 0,\\
Aa_\alpha^2                + Ba_\beta^2
  + Ca_\gamma^2            + Da_\delta^2            &= 0.
\end{align*}

III. \quad Wir wissen, dass eine Gleichung besteht von der Form:
\[
A\sigma_{\kappa}\sigma_{\lambda\mu} +
B\sigma_{\lambda}\sigma_{\kappa\mu} +
C\sigma_{\mu}\sigma_{\kappa\lambda} = 0.
\]
Die Coefficienten lassen sich auch hier bestimmen, indem man auf die Anfangsglieder zurückgeht:
\[
Av_{\kappa}v_{\lambda\mu} +
Bv_{\lambda}v_{\kappa\mu} +
Cv_{\mu}v_{\kappa\lambda} = 0.
\]
Da ein Coefficient von $v''$ in den Grössen $v_{\alpha}$ nicht vorkommt, in den Grössen $v_{\alpha\beta}$ dagegen gleich $1$ ist, so erhalten wir:
\[
Av_{\kappa} + Bv_{\lambda} + Cv_{\mu} =0,
\]
oder:
\[
A(a_{\kappa}v - v') +
B(a_{\lambda}v - v') +
C(a_{\mu}v - v') = 0.
\]
Hieraus folgt:
\[
A = a_{\lambda} - a_{\mu}, \quad
B = a_{\mu} - a_{\kappa}, \quad
C = a_{\kappa} - a_{\lambda};
\]
daher:
\FA{155-C}\[
\tag{C}
(a_{\lambda} - a_{\mu})p_{\kappa}p_{\lambda\mu} +
(a_{\mu} - a_{\kappa})p_{\lambda}p_{\mu\kappa} +
(a_{\kappa} - a_{\lambda})p_{\mu}p_{\kappa\lambda} = 0.
\]

IV. \quad Wir stellen jetzt noch zwei Gleichungen auf, welche Beziehungen der Functionen $p_{\kappa\lambda\mu}$ zu den übrigen angeben. Erstens muss eine lineare Relation bestehen zwischen $\sigma_0\sigma_{\kappa\lambda\mu}$, $\sigma_{\kappa\lambda}\sigma_{\mu}$, $\sigma_{\kappa\mu}\sigma_{\lambda}$; zweitens zwischen $\sigma_0\sigma_{\kappa\lambda\mu}$, $\sigma_{\alpha\gamma}\sigma_{\beta\delta}$ und $\sigma_{\beta\gamma}\sigma_{\alpha\delta}$. Beide Relationen sind schon aufgestellt, als es sich um die Darstellung der Moduln handelte, und die einfachsten Ausdrücke der Coefficienten sind durch die Formeln~\FR{151-10}{(10)} und \FR{151-11}{(11)} gegeben. Es ist demnach
\begin{gather*}
a_{\lambda\mu}\sigma_0\sigma_{\kappa\lambda\mu} +
(-1)^{\lambda \mid \mu}\sigma_{\kappa\lambda}\sigma_{\mu} +
(-1)^{\mu \mid \lambda}\sigma_{\kappa\mu}\sigma_{\lambda} = 0,\\
(-1)^{\alpha \mid \beta+\gamma \mid \delta}
a_{\alpha\beta} a_{\gamma\delta}
\sigma_0\sigma_{\kappa\lambda\mu} =
\sigma_{\alpha\gamma}\sigma_{\beta\delta} - \sigma_{\beta\gamma}\sigma_{\alpha\delta};
\end{gather*}
oder:
\begin{gather*}
p_{\kappa\lambda}p_{\mu} - p_{\kappa\mu}p_{\lambda} +
(a_{\lambda} - a_{\mu})p_{\kappa\lambda\mu} = 0,\\
p_{\alpha\gamma}p_{\beta\delta} - p_{\beta\gamma}p_{\alpha\delta} =
(a_{\alpha} - a_{\beta})(a_{\gamma} - a_{\delta}) p_{\kappa\lambda\mu}.
\end{gather*}
Wir erhalten also $p_{\kappa\lambda\mu}$ ausgedrückt in zwei verschiedenen Formen: \Pg{156}
\FA{156-D}\begin{align*}
\tag{D}
p_{\kappa\lambda\mu}
 = \frac{p_{\lambda} p_{\kappa\mu} - p_{\mu} p_{\kappa\lambda}}
        {a_{\lambda} - a_{\mu}},   \\
\FArow{156-E}\tag{E}
p_{\kappa\lambda\mu}
 = \frac{p_{\alpha\gamma} p_{\beta\delta}
         - p_{\beta\gamma} p_{\alpha\delta}}
        {(a_{\alpha} - a_{\beta}) (a_{\gamma} - a_{\delta})}.
\end{align*}

Aus den fünf aufgestellten Relationen lassen sich nun folgende Schlüsse ziehen.

Zunächst folgt aus \FR{154-A}{(A)}, dass sich die sieben Grössen $p_{\kappa}^2$ durch drei Grössen $f_1$, $f_2$, $f_3$ in folgender Weise ausdrücken lassen:
\[
 p_{\kappa}^2
 = a_{\kappa}^3 - f_1 a_{\kappa}^2 + f_2 a_{\kappa} - f_3,
\]
also, wenn man die ganze Function dritter Ordnung
\FA{156-30}\[
\tag{30}
 x^3 - f_1 x^2 + f_2 x - f_3 \text{ mit } \phi(x)
\]
bezeichnet:
\FA{156-31}\[
\tag{31}
 p_{\kappa}^2 = \phi(a_{\kappa}).
\]
Denn diese Function genügt offenbar identisch der Relation
\[
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   \frac{\phi(a_{\alpha})}
        {(a_{\alpha} - a_{\beta})
          (a_{\alpha} - a_{\gamma})
          (a_{\alpha} - a_{\delta})}
 \right\} = 1.
\]
Bestimmt man nun $f_1$, $f_2$, $f_3$ durch die drei linearen Gleichungen $\phi(a_1) = p_1^2$, $\phi(a_2) = p_2^2$, $\phi(a_3) = p_3^2$, so folgt aus dieser Gleichung im Verein mit \FR{154-A}{(A)}, dass allgemein $\phi(a_{\delta}) = p_{\delta}^2$  sein muss. Die Coefficienten $f_1$, $f_2$, $f_3$ der Function $\phi(a_{\kappa})$ sind demnach bestimmte Abel'sche Functionen der Argumente, und zwar lineare Functionen der Grössen $p_{\kappa}^2$.

Aus der Gleichung~\FR{155-B}{(B)}, die wir so schreiben können:
\[
   A p_{\alpha} p_{\kappa} p_{\alpha\kappa}
 + B p_{\beta} p_{\kappa} p_{\beta\kappa}
 + C p_{\gamma} p_{\kappa} p_{\gamma\kappa}
 + D p_{\delta} p_{\kappa} p_{\delta\kappa} = 0,
\]
folgt ferner, dass sich die $21$ Producte $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$ $(\kappa,\, \lambda = 1,\, 2 \cdots 7$, $\kappa \lessgtr \lambda)$ sich linear\Sic{124} und homogen durch sechs unter ihnen
\[
 p_1 p_2 p_{12}, \quad
 p_1 p_3 p_{13}, \quad
 p_1 p_4 p_{14}, \quad
 p_2 p_3 p_{23}, \quad
 p_2 p_4 p_{24}, \quad
 p_3 p_4 p_{34}
\]
ausdrücken lassen. Versteht man unter $\phi(x,\, y)$ eine ganze und symmetrische Function vom zweiten Grade in Bezug auf $x$ und $y$, so bestehen zwischen den $21$ Grössen $\phi(a_{\kappa}, a_{\lambda})$ genau dieselben Gleichungen, wie zwischen den Grössen $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$:
\[
   A \phi(a_{\alpha}, a_{\kappa})
 + B \phi(a_{\beta}, a_{\kappa})
 + C \phi(a_{\gamma}, a_{\kappa})
 + D \phi(a_{\delta}, a_{\kappa}) = 0,
\]
wo
\begin{gather*}
  A + B + C + D = 0; \quad
  Aa_{\alpha} + Ba_{\beta} + Ca_{\gamma} + Da_{\delta} = 0,   \\
  Aa_{\alpha}^2 + Ba_{\beta}^2 + Ca_{\gamma}^2
 + Da_{\delta}^2 = 0
\end{gather*}
ist. Wenn wir also die sechs Coefficienten dieser Function $\phi(x,\, y)$ so bestimmen, dass die sechs Gleichungen \Pg{157}
\[
 \phi(a_{\kappa}, a_{\lambda})
 = p_{\kappa} p_{\lambda} p_{\kappa\lambda} \quad
  (\kappa, \lambda = 1,\, 2,\, 3,\, 4)
\]
bestehen, so muss diese Gleichung allgemein gelten für alle 21 Combinationen der Indices $1,\, 2 \cdots 7$. Wir können also allgemein die 21 Producte $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$ durch sechs von den Indices abhängigen\Sic{125} Grössen in folgender Weise ausdrücken:
\FA{157-32}\[
\tag{32}
  p_{\kappa} p_{\lambda} p_{\kappa\lambda}
 = \phi(a_{\kappa}, a_{\lambda})
 \left( \begin{aligned}
           \kappa, \lambda &= 1,\, 2 \cdots 7   \\
           \kappa &\lessgtr \lambda
        \end{aligned}
 \right),
\]
wo $\phi(x,\, y)$ eine ganze und symmetrische Function von $x$ und $y$ bedeutet, die in Bezug auf beide Grössen vom zweiten Grade ist, und deren sechs Coefficienten Abel'sche Functionen sind.

Die dritte der entwickelten Relationen giebt nun einen Zusammenhang zwischen den Functionen $\phi(x)$ und $\phi(x,\, y)$. Wir erhalten, indem wir die Gleichung~\FR{155-C}{(C)} mit $p_{\kappa} p_{\lambda} p_{\mu}$ multipliciren, und $p_{\kappa}^2$ durch $\phi(a_{\kappa})$, $p_{\lambda} p_{\mu} p_{\lambda\mu}$ durch $\phi(a_{\lambda},\, a_{\mu})$ etc.\ ersetzen:
\begin{gather*}
   (a_{\lambda} - a_{\mu}) \phi(a_{\kappa})
     \phi(a_{\lambda}, a_{\mu})
 + (a_{\mu}- a_{\kappa}) \phi(a_{\lambda})
     \phi(a_{\mu}, a_{\kappa})   \\
 + (a_{\kappa}- a_{\lambda}) \phi(a_{\mu})
     \phi(a_{\kappa}, a_{\lambda})         = 0.
\end{gather*}
Ersetzen wir auf der linken Seite dieser Gleichung $a_{\kappa}$, $a_{\lambda}$, $a_{\mu}$ durch $x$, $y$, $z$, so erhalten wir eine ganze Function $\Phi(x,\, y,\, z)$, die in Bezug auf jede der Veränderlichen vom dritten Grade ist. Diese Function hat die Eigenschaft, zu verschwinden, wenn für $x$, $y$, $z$ drei Grössen der Reihe $a_1,\, a_2 \cdots a_7$ gesetzt werden. Daraus folgt, dass sie identisch verschwinden muss. Demnach ist identisch:
\[
 \phi(x,\, y)
 = \frac{(x-z)\phi(y)\phi(x,\, z) - (y-z)\phi(x)\phi(y,\, z)}
        {(x - y) \phi(z)}.
\]
Geben wir der Grösse $z$ einen constanten Werth $c$ und bezeichnen
\[
 \frac{(x-c) \phi(x,\, c)}{\phi(c)}
 \text{ mit } \overline{\psi}(x),
\]
so ist demnach
\[
 \phi(x,\, y)
=\frac{\overline{\psi}(x)\phi(y) - \overline{\psi}(y)\phi(x)}
      {x - y}.
\]
$\overline{\psi}(x)$ ist eine ganze Function dritten Grades von $x$. Diese können wir auf die Form bringen:
\[
 \overline{\psi}(x) = c'\phi(x) - \psi(x),
\]
wo $\psi(x)$ eine ganze Function zweiten Grades bedeutet. Dann ist:
\FA{157-33}\[
\tag{33}
 \phi(x,\, y)
= \frac{\phi(x) \psi(y) - \phi(y) \psi(x)}{x - y}.
\]
Auf diese Weise sind jetzt die Functionen $p_{\kappa}$ und $p_{\kappa\lambda}$ durch sechs Hülfsgrössen ausgedrückt, nämlich die Coefficienten $f_1$, $f_2$, $f_3$ der kubischen Function $\phi(x)$ und die der quadratischen Function $\psi(x)$: \Pg{158}
\FA{158-34}\[
\tag{34}
p^2_{\kappa} = \phi(a_{\kappa}); \quad
p_{\kappa}p_{\lambda}p_{\kappa\lambda} = \frac{\phi(a_{\kappa})\psi(a_{\lambda})-
\phi(a_{\lambda}) \psi(a_{\kappa})}
{a_{\kappa}-a_{\lambda}}.
\]
Dies sind bekannte Formeln aus der von Herrn Weierstrass aufgestellten allgemeinen Theorie der \Example{34}hyperelliptischen Functionen.

Es sollen jetzt anstatt dieser sechs Hülfsgrössen andere eingeführt werden; nämlich diejenigen Werthe $x_1$, $x_2$, $x_3$, wofür die kubische Function $\phi(x)$ verschwindet, und diejenigen Werthe $y_1$, $y_2$, $y_3$, welche die quadratische Function $\psi(x)$ annimmt, wenn $x_1$, $x_2$, $x_3$ für $x$ gesetzt wird. Es ist also $\phi(x_h) = 0$, $\psi(x_h) = y_h$ $(h = 1,\, 2,\, 3)$, daher:
\FA{158-35}\begin{align*}
\tag{35}
\phi(x) &= (x-x_1)(x-x_2)(x-x_3), \\
\FArow{158-36}\tag{36}
\psi(x) &=\sum^{3}_{h=1} \left\{ \frac{y_h\phi(x)}{(x-x_h)\phi'(x_h)} \right\}.
\end{align*}
Hieraus folgt:
\begin{align*}
\phi(x,x') &= \frac{\phi(x)\psi(x')-\phi(x')\psi(x)}
{x-x'},\\
&= \phi(x)\phi(x')\sum^{3}_{h=1}\left\{
\frac{y_h}{(x-x_h)(x'-x_h)\phi'(x_h)}\right\}.
\end{align*}
Daher erhalten wir:
\FA{158-37}\[
\tag{37}
\begin{aligned}
p^2_{\kappa} &= (a_{\kappa}-x_1)(a_{\kappa}-x_2)(a_{\kappa}-x_3),\\
p_{\kappa\lambda} &=
p_{\kappa}p_{\lambda}\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)(a_{\lambda}-x_h) \phi'(x_h)} \right\}.
\end{aligned}
\]

Von den beiden Gleichungen~\FR{156-D}{(D)} und \FR{156-E}{(E)} giebt die erste, wenn wir für die Grössen $p_{\kappa\lambda}$ und $p_{\kappa\mu}$ ihre Ausdrücke einsetzen, die Darstellung von $p_{\kappa\lambda\mu}$:
\[
p_{\kappa\lambda\mu} = \frac{p_{\kappa}p_{\lambda}p_{\mu}}{a_{\lambda}-a_{\mu}}
\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)\phi'(x_h)}
\left[
\frac{1}{a_{\mu}-x_h} - \frac{1}{a_{\lambda}-x}\Sic{126}
\right]
\right\},
\]
also:
\FA{158-38}\[
\tag{38}
p_{\kappa\lambda\mu} = p_{\kappa}p_{\lambda}p_{\mu}\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)(a_{\lambda}-x_h)(a_{\mu}-x_h)
\phi'(x_h)}
\right\}.
\]
Eine andere Darstellung liefert die letzte Gleichung. Setzt man nämlich in dieser für $p_{\alpha\gamma}$, $p_{\beta\delta}$, $p_{\beta\gamma}$, $p_{\alpha\delta}$ ihre Summen-Ausdrücke, so ergiebt sich:
\begin{multline*}
\frac{(a_{\alpha}-a_{\beta})(a_{\gamma}-a_{\delta})}
{p_{\alpha} p_{\beta}p_{\gamma}p_{\delta}} p_{\kappa\lambda\mu}
\\
=\sum^{3}_{h=1}\sum^{3}_{k=1}\left\{
\frac{y_h y_k}{(a_{\gamma}-x_h)(a_{\delta}-x_k)
\phi'(x_h) \phi'(x_k)}
\left[\frac{1}{(a_{\alpha}-x_h)(a_{\beta}-x_k)} \right. \right.
\\
\left. \left.  - \frac{1}{(a_{\beta}-x_h)(a_{\alpha}-x_k)}\right]\right\}.
\end{multline*}
\Pg{159} Führt man hier die Subtraction unter dem Summenzeichen aus und bezeichnet zur Abkürzung:
\[
 (a_{\alpha} - x)(a_{\beta} - x)(a_{\gamma} - x)(a_{\delta} - x)
 \text{ mit } P(x),
\]
so ergiebt sich, da
\[
   (a_{\beta} - x_h) (a_{\alpha} - x_k)
 - (a_{\alpha} - x_h) (a_{\beta} - x_k)
 = (a_{\alpha} - a_{\beta}) (x_k - x_h)
\]
ist:
\[
 \frac{a_{\gamma} - a_{\delta}}
      {p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
 p_{\kappa\lambda\mu}
=
 \sum_{h=1}^3 \sum_{k=1}^3
 \left\{
   \frac{(a_{\gamma} - x_k)(a_{\delta} - x_h)(x_k - x_h) y_h y_k}
        {P(x_h) P(x_k) \phi'(x_h) \phi'(x_k)}
 \right\}.
\]
Der Ausdruck auf der rechten Seite ist eine homogene quadratische Function von $y_1$, $y_2$, $y_3$. Die Coefficienten von $y_1^2$, $y_2^2$, $y_3^2$ sind offenbar Null; dagegen der Coefficient von $y_1 y_2$:
\[
 \frac{(a_{\gamma} - x_1)(a_{\delta} - x_2)(x_1 - x_2)}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}
+
 \frac{(a_{\gamma} - x_2)(a_{\delta} - x_1)(x_2 - x_1)}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}.
\]
Dies ist
\[
 = \frac{(a_{\gamma} - a_{\delta}) (x_1 - x_2)^2}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}
 = \frac{- (a_{\gamma} - a_{\delta})}
        {P(x_1) P(x_2) \phi'(x_3)}.
\]
Nun ist offenbar
\[
 P(x_1) P(x_2) P(x_3)
 = p_{\alpha}^2 p_{\beta}^2 p_{\gamma}^2 p_{\delta}^2;
\]
daher:
\[
 \frac{a_{\gamma} - a_{\delta}}
      {P(x_1) P(x_2) \phi'(x_3)}
=
 \frac{(a_{\gamma} - a_{\delta}) P(x_3)}
       {p_{\alpha}^2 p_{\beta}^2
        p_{\gamma}^2 p_{\delta}^2 \phi'(x_3)}.
\]
Die beiden andern Coefficienten ergeben sich hieraus durch Vertauschung der Indices. Demgemäss erhalten wir:
\[
 p_{\kappa\lambda\mu}
=
 \frac{- y_1 y_2 y_3}{p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
 \sum_{h=1}^3 \left\{ \frac{P(x_h)}{y_h \phi'(x_h)} \right\}.
\]
Wir bezeichnen jetzt durch $R(x)$ die ganze Function siebenten Grades, welche durch Multiplication der sieben Linearfactoren $a_{\alpha} - x$ hervorgeht:
\FA{159-39}\[
\tag{39}
 R(x) = (a_1 - x)(a_2 - x) \cdots (a_7 - x),
\]
und durch $p$ das Product der sieben Grössen $p_1,\, p_2 \cdots p_7$. Dann ist
\[
  P(x)
= \frac{R(x)}{(a_{\kappa} - x)(a_{\lambda} - x)(a_{\mu} - x)}, \quad
  \frac{1}{p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
= \frac{p_{\kappa} p_{\lambda} p_{\mu}}{p};
\]
folglich:
\[
  p_{\kappa\lambda\mu}
= - p_{\kappa} p_{\lambda} p_{\mu}
 \frac{y_1 y_2 y_3}{p}
 \sum_{h=1}^3 \left\{ \frac{R(x_h)}
                    {(a_{\kappa} - x_h)(a_{\lambda} - x_h)
                      (a_{\mu} - x_h) y_h \phi'(x_h)}
              \right\}.
\]
Vergleicht man diese Darstellung mit der zuerst gegebenen, so sieht man, dass beide genau übereinstimmen, bis darauf, dass an die Stelle von $y_h$: \Pg{160}
\[
 -\frac{y_1 y_2 y_3}{p} \, \frac{R(x_h)}{y_h} = {y_h}' \quad
 (h = 1,\, 2,\, 3)
\]
getreten ist. Dies ist offenbar nur dadurch möglich, dass die Grössen $y_h'$ den entsprechenden $y_h$ gleich sind; es muss also
\[
 - y_1 y_2 y_3 R(x_h) = p y_h^2 \quad (h = 1,\, 2,\, 3)
\]
sein. Hieraus folgt, wenn wir die drei Gleichungen multipliciren:
\[
 - y_1 y_2 y_3 R(x_1) R(x_2) R(x_3) = p^3,
\]
und da offenbar
\[
 R(x_1) R(x_2) R(x_3) = p^2 \text{ ist:}
\]
\FA{160-40}\[
\tag{40}  - y_1 y_2 y_3 = p;
\]
mithin:
\FA{160-41}\[
\tag{41}
 y_h^2 = R(x_h).
\]

Es bleiben noch die Argumente durch Integrale erster Gattung auszudrücken. Wir wollen $v$, $v'$, $v''$ als Argumente auffassen, was einer linearen Transformation gleichkommt. Wir setzen:
\[
 F = A \frac{\partial \log p_{\kappa}}{\partial v}
   + B \frac{\partial \log p_{\kappa}}{\partial v'}
   + C \frac{\partial \log p_{\kappa}}{\partial v''};
\]
$A$, $B$, $C$ sollen willkürliche Constanten bedeuten. Dieser Ausdruck $F$ hat die Eigenschaft, dass, wenn wir ihn mit $\sigma_0 \sigma_{\kappa}$ multipliciren, er übergeht in eine grade Theta-Function zweiten Grades mit dem Index $\kappa$, und zwar eine solche, welche verschwindet, wenn die Argumente gleich Null gesetzt werden. Functionen derselben Art sind die sechs Producte $\sigma_{\alpha} \sigma_{\alpha\kappa}$ $(\alpha = 1,\, 2 \cdots 7$, aber $\lessgtr \kappa)$. Die Anzahl der linear unabhängigen Theta-Functionen zweiten Grades mit dem Index $\kappa$, welche grade sind, ist vier; zwischen je fünf derselben muss also eine lineare Gleichung bestehen. Stellen wir daher das System auf
\[
 \sigma_{\alpha}  \sigma_{\alpha\kappa}, \quad
 \sigma_{\beta}   \sigma_{\beta\kappa}, \quad
 \sigma_{\gamma}  \sigma_{\gamma\kappa}, \quad
 \sigma_{\alpha\beta\gamma}  \sigma_{\delta\lambda\mu}, \quad
\]
so muss zwischen $F\sigma_0 \sigma_{\kappa}$ und diesen vier Producten eine lineare homogene Gleichung bestehen. In dieser muss der Coefficient des Gliedes $\sigma_{\alpha\beta\gamma}  \sigma_{\delta\lambda\mu}$ den Werth Null haben, weil dieses das einzige ist, welches nicht verschwindet, wenn die Argumente gleich Null gesetzt werden. Wir erhalten also:
\FA{160-43}\[
\tag{43}
 F \sigma_0 \sigma_{\kappa}
 = \sum_{\alpha,\beta,\gamma}
       (k_{\alpha} \sigma_{\alpha} \sigma_{\alpha\kappa} ).
\]
Die Coefficienten $k_{\alpha}$, $k_{\beta}$, $k_{\gamma}$ werden bestimmt durch die Anfangsglieder. Das der Function
\[
\begin{split}
  F \sigma_0 \sigma_{\kappa}
&= \sigma_0
   \left( A \frac{\partial \sigma_{\kappa}}{\partial v}
        + B \frac{\partial \sigma_{\kappa}}{\partial v'}
        + C \frac{\partial \sigma_{\kappa}}{\partial v''}
   \right)   \\
&- \sigma_{\kappa}
   \left( A \frac{\partial \sigma_0}{\partial v}
        + B \frac{\partial \sigma_0}{\partial v'}
        + C \frac{\partial \sigma_0}{\partial v'\Sic{127}}
   \right)
\end{split}
\]
\Pg{161} erhalten wir, wenn wir $a_{\kappa}v - v'$ für $\sigma_{\kappa}$, $vv'' - v'^2$ für $\sigma_0$ einsetzen. Dasselbe ist also:
\[
(vv'' - v'^2)
(Aa_{\kappa} - B) -
(a_{\kappa}v - v')
(Av'' - 2Bv' + Cv).
\]
Dieser Ausdruck muss
\[
= \sum_{\alpha,\beta,\gamma}(k_{\alpha}v_{\alpha}v_{\alpha\kappa})
\]
sein. Setzen wir nun $v = 1$, $v' = p$, $v'' = p^2$, so wird
\begin{gather*}
vv'' - v'^2 = 0; \quad
Av'' - 2Bv' + Cv = Ap^2 - 2Bp + C;
\\
v_{\alpha}v_{\alpha\kappa} =
(a_{\kappa}v - v')(a_{\alpha} - p)^2;
\end{gather*}
wir erhalten also zur Bestimmung der Coefficienten folgende Formel
\FA{161-44}\[
\tag{44}
- (Ap^2 - 2Bp + C) =
\sum_{\alpha,\beta,\gamma}\left(k_{\alpha}(a_{\alpha} - p)^2\right),
\]
welche identisch, für alle Werthe von $p$, gilt.

Aus \FR{160-43}{(43)} folgt:
\[
F = \sum_{\alpha,\beta,\gamma}\left(
\frac{k_{\alpha}p_{\alpha} p_{\alpha\kappa}}{p_{\kappa}}
\right).
\]
Für $p_{\alpha\kappa}$ setzen wir den gefundenen Summen-Ausdruck; ebenso für $p^2_{\alpha}$: $(a_{\alpha} - x_1)(a_{\alpha} - x_2)(a_{\alpha} - x_3)$. Dann ergiebt sich:
\[
F = \sum_{\alpha,\beta,\gamma}\left\{
k_{\alpha}(a_{\alpha} - x_1)(a_{\alpha} - x_2)(a_{\alpha} - x_3)
\sum^{3}_{h=1}
\frac{y_h}{(a_{\alpha} - x_h)(a_{\kappa} - x_h)\phi' x_h\Sic{128}}
\right\},
\]
oder:
\[
F = \sum^{3}_{h=1}
\left\{
 \frac{y_h}{(a_{\kappa} - x_h)\phi'(x_h)}
 \sum_{\alpha,\beta,\gamma}
 \left\{
  k_{\alpha} \left( a_{\alpha} - x_k \right)
  \left( a_{\alpha} - x_l \right)
 \right\}
\right\}.
\]
Nun folgt aus der Gleichung~\FR{161-44}{(44)}, wie man leicht sieht, die allgemeinere:
\[
\sum_{\alpha,\beta,\gamma}\left\{
k_{\alpha}(a_{\alpha} - p)(a_{\alpha} - q)\right\} =
- \left\{Apq - B(p + q) + C\right\};
\]
es ist daher:
\[
\sum \left\{k_{\alpha}(a_{\alpha} - x_k)(a_{\alpha} - x_l)\right\}
= -\left\{Ax_kx_l - B(x_k + x_l) + C\right\},
\]
mithin:
\[
F = - \sum^{3}_{h=1}\left\{
\frac{(Ax_kx_l - B(x_k + x_l) + C)y_h}
{(a_{\kappa} - x_h)\phi'(x_h)}\right\}.
\]
Wir setzen jetzt für $A$, $B$, $C$ die Differentiale $dv$, $dv'$, $dv''$. Dann geht $F$ in $d\log p_{\kappa}$ über, und da
\[
d \log p_{\kappa} = -
\sum^{3}_{h=1}\frac{dx_h}{2(a_{\kappa} - x_h)}
\]
\Pg{162} ist, so erhalten wir:
\[
 \sum_{h=1}^3 \left\{ \frac{dx_h}{2(a_{\kappa} - x_h)} \right\}
=
 \sum_{h=1}^3
     \left\{ \frac{\left(x_k x_l dv - (x_k+x_l)dv' + dv''\right)y_h}
                  {(a_{\kappa} - x_h) \phi'(x_h)}
     \right\}.
\]
Diese Gleichung muss gelten für $\kappa = 1,\, 2 \cdots 7$. Das ist nur dadurch möglich, dass in beiden Summen die einzelnen Glieder übereinstimmen:
\[
\frac{dx_h}{2y_h}
= \frac{x_k x_l dv - (x_k + x_l)dv' + dv''}
       {(x_h - x_k) (x_h - x_l)}.
\]
Löst man diese drei Gleichungen nach $dv$, $dv'$, $dv''$ auf, so ergiebt sich:
\begin{align*}
 dv   &= \sum_{h=1}^3 \left( \frac{dx_h}{2y_h} \right), \\
 dv'  &= \sum_{h=1}^3 \left( \frac{x_h  dx_h}{2y_h} \right), \\
 dv'' &= \sum_{h=1}^3 \left( \frac{x_h^2 dx_h}{2y_h} \right).
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{Berichtigungen}
\HEAD{Berichtigungen.}
\begin{multicols}{2}\raggedright
\ErrLine{14}{Z.~7 v.~o.\ lies $\alpha_{\frac{\rho+3}{2}}$ für $\alpha_{\frac{\rho+2}{2}}$.}
\ErrLine{21}{Z.~10 v.~u.\ lies $\epsilon^{\kappa_1} + \epsilon^{\kappa_2}$ für $\sigma^{\kappa_1} + \sigma^{\kappa_2}$.}
\ErrLine{25}{Z.~17 v.~u.\ lies $\Theta_\alpha$ für $\Theta$.}
\ErrLine{29}{Z.~7 v.~u.\ lies (59) für (60).}
\ErrLine{48}{Z.~9 v.~o.\ lies $f_{\delta\gamma\alpha}$ für $f_{\delta\gamma}$.}
\ErrLine{48}{Z.~1 v.~u.\ lies (b) für (6).}
\ErrLine{49}{Z.~11 v.~o.\ lies (11) für (4).}
\ErrLine{51}{Z.~13 v.~o.\ lies Formel (f) $= 0$.}
\ErrLine{56}{Z.~9 v.~o.\ lies $QLH_\beta$ für $QLH$.}
\ErrLine{56}{Z.~16 v.~o.\ lies $H_\beta'$ für $H'$.}
\ErrLine{61}{Z.~6 v.~u.\ lies $c_\kappa$ für $c$.}
\ErrLine{69}{Z.~1 v.~u.\ lies $c_{\alpha\kappa\nu}$ für $c_{\kappa\nu}$.}
\ErrLine{72}{Z.~4 v.~u.\ lies $F'_{\alpha\mu}$ für $F_{\alpha\mu}$.}
\ErrLine{75}{Z.~13 v.~u.\ lies $f_{\gamma\alpha\kappa}$ für $f_{\gamma\kappa}$.}
\ErrLine{76}{Z.~13 v.~o.\ lies $\omega_{\beta\alpha\kappa}$ für $\omega_{\beta\alpha}$.}
\ErrLine{77}{Z.~10 v.~u.\ lies $g_\beta$ für $g$.}
\ErrLine{83}{Z.~11 v.~o.\ lies $p H_\alpha H_\beta H_\kappa H_\kappa'\Omega_\kappa$ für $p H_\alpha H_\beta H_\kappa\Omega_\kappa$.}
\ErrLine{109}{Z.~12 v.~o.\ lies $km$ für $hm$.}
\ErrLine{122}{Z.~15 v.~u.\ lies $\bigl\{\sqrt{\smash[b]{H_n^{(k)}}}\bigr\}$ für $\bigl\{\sqrt{\smash[b]{H_0^{(k)}}}\bigr\}$.}
\ErrLine{125}{Z.~12 v.~u.\ lies $\Phi^0$ für $\Phi$.}
\ErrLine{126}{Z.~19 v.~o.\ lies $\Phi^0$ für $\Phi_0$.}
\ErrLine{145}{Z.~6 v.~u.\ lies $(\alpha = 1,\, 2 \dcdot 7)$.}
\ErrLine{153}{Z.~5 v.~o.\ lies $l_0^4$ für $l_0^2$.}
\ErrLine{154}{Z.~17 v.~u.\ lies $l_0^2$ für $l_2^0$.}
\end{multicols}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Title and introduction}
\TitleOfPrint{\Pg{I}Outline of a Theory}{of}{Abelian Functions}{of Three Variables}{by}{Dr.\ Friedrich Schottky,}{Privatdozent at the University of Breslau.}{Leipzig,\par Printed and published by B.\ G.\ Teubner.\par 1880.}

\HEAD{\Pg{1}Outline of a Theory of \so{Abel}ian Functions of Three Variables.}
This work is an attempt to arrive at a theory of \Example{1}Abelian functions of three variables by starting from the theorems that hold for the general \Example{61}theta functions of arbitrarily many variables and proceeding \Example{36}independently of the theory of algebraic integrals. Mr. \so{Weber} began to solve this problem in his memoir ``Theorie der Abel'schen Functionen vom Geschlecht~3, Berlin 1876'', and I could take as my starting point the \Example{3}addition theorem stated on p.~37 of that work. But let me be allowed to set out here once more the basic properties of the theta functions on which it rests, and to do so with the methods and the notation of Mr. \so{Weierstrass}, who prompted me to undertake this work. The contents of the first three sections are due to Mr. \so{Weierstrass}.

\setcounter{footnote}{0}\PaperStart{2}{First part}
\PartTitle{First part.}{}
\Sect{1-1}{§~1}{}{§ 1 [The theta function and its characteristic equation]}

The most general theta function of $\rho$ \Example{8}variables $(u_1,\, u_2\cdots u_{\rho})$ is defined by a series of the form:
\[
\sum_{(n_1,\, n_2\dcdot n_{\rho})}
[e^{\overline{G}(u_1\dcdot u_\rho;\, n_1\dcdot n_{\rho})}],
\]
where $\overline{G}(u_1\cdots u_{\rho};\, n_1\cdots n_\rho)$ denotes an \Example{25}integral function of the second degree in the $2\rho$ quantities $(u_1\cdots u_{\rho}$, $n_1\cdots n_{\rho})$, and all systems of integers are to be substituted for $(n_1\cdots n_{\rho})$. This function $\overline{G}$ can be put in the form\footnote{This transformation is impossible only if the determinant of the ${\rho}^2$ quantities $\frac{\partial^2\overline{G}} {\partial u_{\alpha} \partial n_{\beta}} (\alpha,\beta = 1,\, 2\cdots\rho)$ vanishes; we exclude this case.}:
\begin{align*}
& \overline{G}(u_1\cdots u_\rho;\, n_1 \cdots n_\rho)\\
= G(u_1\cdots u_\rho;\, n_1 + & \nu_1 \cdots n_\rho + \nu_\rho)
+ 2\pi i \sum^{\rho}_{\alpha=1}[\mu_{\alpha}(n_{\alpha} + \nu_{\alpha})] + C,
\end{align*}
\Pg{2} where $G(u_1\cdots u_\rho,\, n_1+\nu_1\cdots n_\rho+\nu_\rho)$ is a \Example{31}homogeneous function of the second degree in $u_1\cdots u_\rho$, $n_1+\nu_1 \cdots n_\rho+\nu_\rho$, and $\mu_1\cdots \mu_\rho$, $\nu_1\cdots \nu_\rho$, $C$ denote $2\rho+1$ constants. We regard the $\dfrac{2\rho(2\rho+1)}{2}$ coefficients of the homogeneous function $G$ as fixed quantities, but treat $\mu_1\cdots \mu_\rho$, $\nu_1\cdots \nu_\rho$ as variable \Example{49}parameters, and denote the sum
\FA{2-1}\[
\tag{1}
 \sum[e^{G(u_1\cdots;\, n_1+\nu_1\cdots)
  + 2\pi i\sum\mu_\alpha (n_\alpha + \nu_\alpha)}]
 \text{ by }
 \Theta (u_1\cdots u_\rho;\, \mu_1,\nu_1\cdots \mu_\rho,\nu_\rho),
\]
or, in abbreviated form, by
\[
\Theta (u_1\cdots u_\rho;\, \mu,\,\nu).
\]

This, then, is the most general $\Theta$-function, up to a constant factor that can still be included. The \Example{47}necessary and sufficient condition for the convergence of the series is that the real part of $G(0\cdots 0,\, \nu_1\cdots \nu_\rho)$ be negative for all real values of $\nu_1\cdots \nu_\rho$.

Two different theta functions can now be related to one another in the following way. Let
\[
w_1',\, w_2'\cdots w_\rho';\, \nu_1',\, \nu_2'\cdots \nu_\rho'
\]
be $2\rho$ new independent quantities. If we denote the linear expressions
\[
  \begin{aligned}
  &\frac{\partial}{\partial w_\alpha'}
   G(w_1'\cdots \nu_1'\cdots ) \text{ by }
   G(w_1'\cdots \nu_1'\cdots )_\alpha, \\
  &\frac{\partial}{\partial \nu_\alpha'}
   G(w_1'\cdots \nu_1'\cdots ) \text{ by }
   G(w_1'\cdots \nu_1'\cdots )_{\rho+\alpha},
  \end{aligned}
  \quad (\alpha=1,\, 2\cdots \rho)
\]
then $G(u_1+w_1'\cdots n_1+\nu_1+\nu_1'\cdots )$ can be expanded as follows:
\begin{multline*}
  G(u_1+w_1'\cdots n_1+\nu_1+\nu_1'\cdots ) = G(w_1'\cdots \nu_1'\cdots )   \\
  + \sum_{\alpha=1}^\rho \left[ u_\alpha G(w_1'\dcdot \nu_1'\dcdot )_\alpha \right.
  + \left. (n_\alpha + \nu_\alpha) G(w_1'\dcdot \nu_1'\dcdot )_{\rho + \alpha} \right]
  + G(u_1\dcdot n_1+\nu_1\dcdot);
\end{multline*}
or, since
\[
  G(w_1'\dcdot \nu_1'\dcdot )
  = \tfrac{1}{2}
    \sum_{\alpha=1}^\rho
     [ w'_\alpha G(w_1'\dcdot \nu_1'\dcdot )_\alpha
     + \nu_\alpha' G(w_1'\dcdot \nu_1'\dcdot )_{\rho + \alpha} ],
\]
we have:
\begin{multline*}
  G(u_1 + w_1'\dcdot n_1 + \nu_1 + \nu_1'\dcdot ) \\
 = \sum_{\alpha=1}^\rho
     \left[ \left( u_\alpha + \tfrac{1}{2}w_\alpha' \right)
            G(w_1'\dcdot \nu_1'\dcdot )_\alpha
          + (n_\alpha + \nu_\alpha + \tfrac{1}{2}\nu_\alpha')
            G(w_1'\dcdot \nu_1'\dcdot )_{\rho+\alpha}
     \right]   \\
   + G(u_1\dcdot n_1 + \nu_1\dcdot ).
\end{multline*}
It follows from this, if we \Example{67}interchange $\nu_\alpha'$ and $-\nu_\alpha'$ and then substitute $n_\alpha + \nu_\alpha'$ for $n_\alpha$, that: \Pg{3}
\begin{align*}
  &G(u_1 + w_1' \dcdot n_1 + \nu_1 \dcdot)
 = G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)   \\
 + \sum_{\alpha=1}^{\rho} [
   &(u_{\alpha} + \tfrac{1}{2}w_{\alpha}')
  G(w_1' \dcdot - \nu_1' \dcdot)_{\alpha}
 + (n_{\alpha} + \nu_{\alpha} + \tfrac{1}{2}\nu_{\alpha}')
  G(w_1' \dcdot - \nu_1' \dcdot)_{\rho+\alpha} ].
\end{align*}

We now set
\FA{3-2}\[
\tag{2}
 G(w_1' \dcdot - \nu_1' \dcdot)_{\rho+\alpha}
     = 2\pi i \mu_{\alpha}', \quad
 G(w_1' \dcdot - \nu_1' \dcdot)_{\alpha}
     = 2\overline{\eta}_{\alpha}',
\]
and substitute $2\overline{\omega}_{\alpha}'$ for $w_{\alpha}'$. We then obtain:
\begin{align*}
  G(u_1 + 2\overline{\omega}_1' \dcdot n_1 + \nu_1 \dcdot)
 &= G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)   \\
 &+ 2 \pi i \sum_{\alpha=1}^{\rho}
    \left[ \mu_{\alpha}'(n_{\alpha}+ \nu_{\alpha}
                                        + \nu_{\alpha}')\right]\\
 &+ \sum_{\alpha=1}^{\rho} \left[
    2\overline{\eta}_{\alpha}'
            ( u_{\alpha} + \overline{\omega}_{\alpha}' )
          - \pi i \mu_{\alpha}' \nu_{\alpha}' \right].
\end{align*}
Hence:
\begin{align*}
  G(u_1 + 2\overline{\omega}_1' \dcdot n_1 + \nu_1 \dcdot)
      &+ 2 \pi i \sum_{\alpha=1}^{\rho}
           \left[ \mu_{\alpha}(n_{\alpha}+ \nu_{\alpha}) \right]   \\
 = G(u_1 \dcdot n_1 + \nu_1 + \nu_1' \dcdot)
  &+ 2 \pi i \sum_{\alpha=1}^{\rho}
     \left[ (\mu_{\alpha} + \mu_{\alpha}')
            (n_{\alpha}+ \nu_{\alpha}+ \nu_{\alpha}' )\right] \\
  - 2 \pi i \sum_{\alpha=1}^{\rho} \mu_{\alpha} \nu_{\alpha}'
  &+ \sum_{\alpha=1}^{\rho} \left[
 2\overline{\eta}_{\alpha}' (u_{\alpha} + \overline{\omega}_{\alpha}')
              - \pi i \mu_{\alpha}' \nu_{\alpha}' \right].
\end{align*}
From this rearrangement of the exponent in the series representation of the function $\Theta (u_1 + 2\overline{\omega}_1' \dcdot; \mu, \nu)$ it follows that:
\FA{3-3}\begin{gather*}
\tag{3}
  e^{- \sum\limits_{\alpha=1}^{\rho} \left[ 2\overline{\eta}_{\alpha}'
    (u_{\alpha} + \overline{\omega}_{\alpha}')
                        - \pi i \mu_{\alpha}' \nu_{\alpha}' \right]\Sic{1}}
 \, \Theta (u_1 + 2 \overline{\omega}_1' \dcdot; \mu, \nu)   \\
   = e^{-2 \pi i \sum \mu_{\alpha} \nu_{\alpha}'}
 \, \Theta (u_1 \dcdot;\, \mu + {\mu}',\, \nu + \nu').
\end{gather*}
We now regard $\mu_1' \dcdot \mu_{\rho}'$, $\nu_1' \dcdot \nu_{\rho}'$ as independent quantities. It then follows from the system of equations \FR{3-2}{(2)} that the quantities $ 2\overline{\omega}_{\alpha}'$, $2\overline{\eta}_{\alpha}'$ are homogeneous linear functions of them:
\FA{3-4}\[
\tag{4}
\begin{aligned}
 2\overline{\omega}'_\alpha = \sum_{\beta=1}^{\rho}
  [ 2\mu_{\beta}' \omega_{\alpha \beta}
       &+ 2\nu_{\beta}' \omega_{\alpha \beta}' ], \quad
 2\overline{\eta}'_\alpha = \sum_{\beta=1}^{\rho}
  \left[ 2\mu_{\beta}' \eta_{\alpha \beta}
       + 2\nu_{\beta}' \eta_{\alpha \beta}' \right]   \\
  &(\alpha = 1,\, 2 \dcdot \rho).
\end{aligned}
\]
We denote the expression
\[
 \sum_{\alpha=1}^{\rho} \left[
    2\overline{\eta}_{\alpha}'
            ( u_{\alpha} + \overline{\omega}_{\alpha}' )
          - \pi i \mu_{\alpha}' \nu_{\alpha}' \right],
\]
which is a linear function of the $\rho$ variables $u$ but a quadratic function of the $2\rho$ quantities $\mu',\, \nu'$, by $\eta(u_1 \cdots u_{\rho};\, \mu',\, \nu')$; we then obtain: \Pg{4}
\FA{4-3p}\[
\tag{3$'$}
 e^{-\eta(u_1\dcdot;\, \mu',\, \nu')}
 \, \Theta (u_1+2{\overline{\omega}'_1}\dcdot;\, \mu,\, \nu)
= e^{-2\pi i\sum\mu_\alpha \nu'_\alpha}
  \, \Theta (u_1\dcdot;\, \mu + \mu',\,\nu + \nu').
\]

The $4\rho^2$ quantities $2\omega_{\alpha\beta}$, $2\omega'_{\alpha\beta}$, $2\eta_{\alpha\beta}$, $2\eta'_{\alpha\beta}$, defined here as the coefficients of a system of linear functions, are rational functions, with integer coefficients, of the $\dfrac{2\rho(2\rho+1)}{2}$ coefficients of $G$. There must therefore be $\dfrac{2\rho(2\rho-1)}{2}$ relations among them. We obtain these in the following way.

Let $\mu_1\dcdot \mu_\rho$, $\nu_1\cdots \nu_\rho$ and $\mu_1'\dcdot \mu_\rho'$, $\nu_1'\cdots \nu_\rho'$ be two systems of $2\rho$ independent quantities each, and let
\begin{align*}
2\overline{\omega}_\alpha
&= \sum_{\beta=1}^\rho [ 2\mu_\beta \omega_{\alpha\beta}
  + 2\nu_\beta \omega_{\alpha\beta}'],
& 2\overline{\eta}_\alpha &= \sum_{\beta=1}^\rho [ 2\mu_\beta \eta_{\alpha\beta}
  + 2\nu_\beta \eta_{\alpha\beta}'], \\
2\overline{\omega}_\alpha' &= \sum_{\beta=1}^\rho [ 2\mu_\beta'\omega_{\alpha\beta}
  + 2\nu_\beta'\omega_{\alpha\beta}'],
& 2\overline{\eta}_\alpha' &= \sum_{\beta=1}^\rho [ 2\mu_\beta'\eta_{\alpha\beta}
  + 2\nu_\beta'\eta_{\alpha\beta}'].
\end{align*}
Then, since the two systems of equations \FR{3-2}{(2)} and \FR{3-4}{(4)} hold simultaneously, it follows that:
\begin{align*}
G(2\overline{\omega}_1\dcdot  - \nu_1\dcdot )_{\rho+\alpha}
 &= 2\pi i\mu_\alpha, &
G(2\overline{\omega}_1\dcdot  - \nu_1\dcdot )_\alpha
 &= 2\overline{\eta}_\alpha,\\
G(2\overline{\omega}_1'\Sic{2}\dcdot  - \nu_1'\dcdot )_{\rho+\alpha}
 &= 2\pi i\mu_\alpha', &
G(2\overline{\omega}_1'\dcdot  - \nu_1'\dcdot )_\alpha
 &= 2\overline{\eta}_\alpha'.
\end{align*}
Now, by a well-known theorem on \Example{55}quadratic forms:
\[ \begin{split}
  \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha'
      G(2\overline{\omega}_1\dcdot -\nu_1\dcdot )_\alpha
    - \nu_\alpha'
      G(2\overline{\omega}_1\dcdot -\nu_1\dcdot )_{\rho+\alpha} ] \\
= \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha
      G(2\overline{\omega}_1'\dcdot - \nu_1'\dcdot )_\alpha
    - \nu_\alpha
      G(2\overline{\omega}_1'\dcdot - \nu_1'\dcdot )_{\rho+\alpha}].
\end{split} \]
Consequently:
\FA{4-5}\[
\tag{5}
 \sum_{\alpha=1}^\rho
    [ 2\overline{\omega}_\alpha' \cdot 2\overline{\eta}_\alpha
    - 2\overline{\omega}_\alpha \cdot 2\overline{\eta}_\alpha' ]
 = 2\pi i\sum_{\alpha=1}^\rho
    [ \mu_\alpha \nu_\alpha' - \mu_\alpha' \nu_\alpha].
\]
By specializing this equation, we obtain:
\FA{4-6}\begin{align*}
 \sum_{\alpha=1}^{\rho}
   [ 2\omega_{\alpha\beta} \cdot 2\eta_{\alpha\gamma}
   - 2\eta_{\alpha\beta} \cdot 2\omega_{\alpha\gamma} ] &= 0  \\
\tag{6}
  \sum_{\alpha=1}^\rho
    [ 2\omega_{\alpha\beta}' \cdot 2\eta_{\alpha\gamma}'
    - 2\eta_{\alpha\beta}' \cdot 2\omega_{\alpha\gamma}' ] &= 0  \\
  \sum_{\alpha=1}^\rho
    [ 2\omega_{\alpha\beta}' \cdot 2\eta_{\alpha\gamma}
    - 2\eta_{\alpha\beta}' \cdot 2\omega_{\alpha\gamma} ] &=
  \begin{cases}
  2\pi i & \text{when $\beta = \gamma$,} \\
  \phantom{00}0 & \text {when $\beta \lessgtr \gamma$.}
  \end{cases}
\end{align*}

Now let $(p_1\cdots p_\rho,\,q_1\cdots q_\rho)$ be an arbitrary system of $2\rho$ integers, and let \Pg{5}
\begin{gather*}
  2\widetilde{\omega}_\alpha= \sum_{\beta=1}^\rho
  [2p_\beta\omega_{\alpha\beta} + 2q_\beta\omega_{\alpha\beta}'\Sic{3}], \quad
  2\widetilde{\eta}_\alpha= \sum
  [2p_\beta\eta_{\alpha\beta} + 2q_\beta\eta_{\alpha\beta}'\Sic{4}]\\
  \hfill (\alpha=1,\,2\dcdot\rho).
\end{gather*}
Then from formula~\FR{4-3p}{(3$'$)} it follows that:
\[
  e^{-\eta(u_1\dcdot;\, p,\, q)}
  \, \Theta (u_1+2\widetilde{\omega}_1\dcdot;\, \mu,\, \nu)=
  e^{-2\pi i\sum(\mu_\alpha q_\alpha)}
  \, \Theta (u_1\dcdot;\, \mu+p,\, \nu+q).
\]
But for integers $p$, $q$, as follows immediately from the analytic representation of the theta function, we have:
\FA{5-7}\[
\tag{7}
  \, \Theta (u_1\dcdot;\, \mu+p,\, \nu+q)=
  e^{2\pi i\sum p_\alpha\nu_\alpha}
  \, \Theta (u_1\dcdot;\, \mu,\, \nu).
\]
We therefore obtain:
\FA{5-8}\[
\tag{8}
  e^{-\eta(u_1\dcdot;\, p,\, q)}
  \, \Theta (u_1+2\widetilde{\omega}_1\dcdot;\, \mu,\, \nu)=
  e^{2\pi i\sum(p_\alpha\nu_\alpha - q_\alpha\mu_\alpha)}
  \, \Theta (u_1\dcdot;\, \mu,\, \nu).
\]

This is \Example{11}the \Example{12}characteristic equation of the function $\Theta (u_1\dcdot u_\rho;\, \mu,\,\nu)$. If we know that a function $F(u_1\dcdot u_\rho)$ has the character of an integral rational function for all finite \Example{69}systems of values of the variables and satisfies equation~\FR{5-8}{(8)} for \Example{70}arbitrary integers $p$, $q$, then
\[
  F(u_1\dcdot u_\rho)=\text{Const.}\,
  \, \Theta (u_1\dcdot u_\rho;\, \mu,\,\nu).
\]
It is assumed here that the quantities $2\omega_{\alpha\beta}$, $2\omega_{\alpha\beta}'$, $2\eta_{\alpha\beta}$, $2\eta_{\alpha\beta}'$ satisfy equations~\FR{4-6}{(6)}. This is a well-known theorem.

\Sect{1-2}{§~2}{}{§ 2 [Theta functions of the rth order]}

Let us now form a product of $r$ theta functions:
\[
  \, \Theta (u_1\dcdot;\, \mu^{(1)},\, \nu^{(1)})
  \, \Theta (u_1\dcdot;\, \mu^{(2)},\, \nu^{(2)})\cdots
  \, \Theta (u_1\dcdot;\, \mu^{(r)},\, \nu^{(r)})= \Pi(u_1\dcdot u_\rho).
\]
It then follows from \FR{5-8}{(8)} that this expression satisfies the condition
\FA{5-9}\[
\tag{9}
  e^{-r\eta(u_1\dcdot u_\rho;\, p,\, q)}
  \Pi(u_1+2\widetilde{\omega}_1\dcdot)=
  e^{2\pi i\sum(p_\alpha\nu_\alpha-q_\alpha\mu_\alpha)}
  \Pi(u_1\dcdot u_\rho),
\]
where
\[
\nu_\alpha
= \nu_\alpha^{(1)} + \nu_\alpha^{(2)}+ \dcdot + \nu_\alpha^{(r)}, \quad
\mu_\alpha
= \mu_\alpha^{(1)} + \mu_\alpha^{(2)}+ \dcdot + \mu_\alpha^{(r)}.
\]
The same equation plainly holds for the product
\[
  \, \Theta (u_1+v_1^{(1)}\dcdot;\, \mu^{(1)},\, \nu^{(1)})\,
  \, \Theta (u_1+v_1^{(2)}\dcdot;\, \mu^{(2)},\, \nu^{(2)})\cdots\,
  \, \Theta (u_1+v_1^{(r)}\dcdot;\, \mu^{(r)},\, \nu^{(r)}),
\]
where $v_1^{(1)}\dcdot v_\rho^{(1)}\cdots v_1^{(r)}\dcdot v_\rho^{(r)}$ are $r\rho$ constants that need only satisfy the $\rho$ conditions:
\[
  v_\alpha^{(1)}+v_\alpha^{(2)}+\cdots+v_\alpha^{(r)}=0 \quad
  (\alpha=1,\, 2\dcdot\rho).
\]
Any function that has the character of an integral rational function for all finite values of $u_1\dcdot u_\rho$ and satisfies the condition stated in equation~\FR{5-9}{(9)}, we call \Pg{6} a $\Theta $-function of the $r$th order with characteristic $(\mu,\,\nu)$. The following \Example{24}fundamental theorem holds for these functions:

\AtKey{\Here-th-I}I. \quad \emph{All $\Theta $-functions of the $r$th order that have the same characteristic can be expressed linearly and homogeneously in terms of $r^\rho$ of them.}

Let $\Pi(u_1\dcdot u_\rho)$ be any such function satisfying equation \FR{5-9}{(9)}. From it we can form a whole system of expressions, each of which satisfies the same equation. For this purpose we denote a system of $2\rho$ arbitrary quantities by $\mu_1'\dcdot\mu_\rho',\, \nu_1'\dcdot\nu_\rho'$ and put:
\FA{6-10}\[
\tag{10}
\begin{aligned}
  2\overline{\omega}'_\alpha= \sum_{\beta=1}^\rho
  [2\mu'_\beta\omega_{\alpha\beta}+
  2\nu_\beta'\omega_{\alpha\beta}'], \quad 2\overline{\eta}_\alpha'=
  \sum_{\beta=1}^\rho [2\mu_\beta'\eta_{\alpha\beta}+
  2\nu_\beta'\eta_{\alpha\beta}'],\\
  e^{-r\eta(u_1\dcdot;\, \mu',\, \nu')} \Pi(u_1+2\overline{\omega}_1'\cdots)=
  \Pi(u_1\dcdot;\, \mu',\, \nu').\\
\end{aligned}
\]

When integers $p,\, q$ are substituted for $\mu',\, \nu'$, equation~\FR{5-9}{(9)} gives:
\FA{6-11}\[
\tag{11}
  \Pi(u_1\dcdot;\, p,\, q)= e^{2\pi i\sum(p_\alpha\nu_\alpha\Sic{5}
  - q_\alpha\mu_\alpha)} \Pi(u_1\cdots).
\]
If $\mu_1''\dcdot\mu_\rho'',\, \nu_1''\dcdot\nu_\rho''$ are now $2\rho$ new variables and $2\overline{\omega}_\alpha'',\, 2\overline{\eta}_\alpha''$ are the corresponding linear functions of them, then it follows from equation \FR{6-10}{(10)} that:
\begin{align*}
  \Pi(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')&=
  e^{-r\eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')}
    \Pi(u_1+2\overline{\omega}_1'+2\overline{\omega}_1''\cdots),\\
  \Pi(u_1+2\overline{\omega}_1'+2\overline{\omega}_1''\cdots)&=
  e^{r\eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')}
    \Pi(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'').
\end{align*}
Now
\begin{align*}
    \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')&=
  \sum[(2\overline{\eta}_\alpha'+2\overline{\eta}_\alpha'')
  (u_\alpha+\overline{\omega}_\alpha'+\overline{\omega}_\alpha'')\\
  & \qquad \qquad
  -\pi i(\mu_\alpha'+\mu_\alpha'')(\nu_\alpha'+\nu_\alpha'')],\\
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')&=
  \sum[2\overline{\eta}_\alpha'(u_\alpha+2\overline{\omega}_\alpha''+
  \overline{\omega}_\alpha')- \pi i\mu_\alpha'\nu_\alpha'],\\
  \eta(u_1\dcdot;\, \mu'',\, \nu'')&=
  \sum[2\overline{\eta}_\alpha''(u_\alpha+\overline{\omega}_\alpha'')- \pi
  i\mu_\alpha''\nu_\alpha''].
\end{align*}
It follows that:
\begin{gather*}
  \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')-
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')-
  \eta(u_1\dcdot;\, \mu'',\, \nu'')\\
  =\sum[2\overline{\eta}_\alpha''\overline{\omega}_\alpha'-
  2\overline{\eta}_\alpha'\overline{\omega}_\alpha''- \pi
  i(\mu_\alpha'\nu_\alpha''+\mu_\alpha''\nu_\alpha')].
\end{gather*}
But by formula~\FR{4-5}{(5)}:
\[
  \sum[2\overline{\eta}_\alpha''\overline{\omega}_\alpha'-
  2\overline{\eta}_\alpha'\overline{\omega}_\alpha'']= \pi
  i\sum[\mu_\alpha''\nu_\alpha'-\mu_\alpha'\nu_\alpha''].
\]
Consequently:
\begin{gather*}
  \eta(u_1\dcdot;\, \mu'+\mu'',\, \nu'+\nu'')-
  \eta(u_1+2\overline{\omega}_1''\dcdot;\, \mu',\, \nu')\\
  =\eta(u_1\dcdot;\, \mu'',\, \nu'')- 2\pi i\sum(\mu_\alpha'\nu_\alpha'').
\end{gather*}
\Pg{7} We thus obtain:
\FA{7-12}\[
\tag{12}
\begin{aligned}
 &\phantom{={}}\ e^{-r\eta(u_1 \dcdot;\, \mu'',\, \nu'')}
    \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, \mu',\, \nu')   \\
 &= e^{-2\pi ir\sum({\mu'_{\alpha}} {\nu''_{\alpha}})}
    \Pi(u_1 \dcdot;\, \mu'+\mu'',\, \nu'+\nu'').
\end{aligned}
\]

If we substitute integers $p$, $q$ for $\mu'$, $\nu'$ here, then by formula~\FR{6-11}{(11)}:
\[
  \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, p,\, q)
= e^{2\pi i\sum(p_{\alpha}\nu_{\alpha} - q_{\alpha}\mu_{\alpha}\Sic{6})}
  \Pi(u_1 + 2\overline{\omega}_1'' \cdots).
\]
But since
\[
  e^{-r\eta(u_1 \dcdot;\, \mu'',\, \nu'')}
  \Pi(u_1 + 2\overline{\omega}_1'' \cdots)
  = \Pi(u_1 \dcdot;\, \mu'',\, \nu''),
\]
it follows that:
\FA{7-13}\[
\tag{13}
 \Pi(u_1 \dcdot;\, \mu''+p,\, \nu''+q)
= e^{2\pi i\sum[ p_{\alpha}(\nu_{\alpha} + r\nu_{\alpha}'')
               - q_{\alpha}\mu_{\alpha} ]}
  \Pi(u_1 \dcdot;\, \mu'',\, \nu'').
\]
The characteristic equation for the function $\Pi(u_1 \dcdot;\, \mu',\, \nu')$ now follows from these two equations~\FR{7-12}{(12)} and \FR{7-13}{(13)} by substituting integers $p$, $q$ for $\mu''$, $\nu''$:
\FA{7-14}\[
\tag{14}
\begin{aligned}
&\phantom{=xyz} e^{-r\eta(u_1 \dcdot;\, p,\, q)}
  \Pi(u_1 + 2\widetilde{\omega}_1 \dcdot;\, \mu',\, \nu')   \\
&= e^{2\pi i\sum[ p_{\alpha} (\nu_{\alpha} + r{\nu'_{\alpha}})
               - q_{\alpha} (\mu_{\alpha} + r{\mu'_{\alpha}}) ]}
  \Pi(u_1 \dcdot;\, \mu',\, \nu').
\end{aligned}
\]
This formula also shows that if we take the quantities $\mu'$, $\nu'$ to be rational numbers with denominator $r$, the functions $\Pi(u_1 \dcdot;\, \mu',\, \nu')$ all satisfy equation~\FR{5-9}{(9)}. We now set all the quantities $\nu'$ equal to zero and put
\[
 {\mu'_{\alpha}} = \frac{\delta_{\alpha}}{r}, \quad
 (\alpha = 1,\,2 \dcdot \rho),
\]
where each of the numbers $\delta_1,\, \delta_2 \dcdot \delta_{\rho}$ is to have one of the values $0,\, 1,\, 2 \dcdot r-1$. Since there are $r^{\rho}$ such systems, we thus obtain $r^{\rho}$ different functions $\Pi(u_1 \dcdot; \dfrac{\delta}{r},\, 0)$. Furthermore, in equation~\FR{7-12}{(12)} we substitute integers for $\nu''_1 \dcdot \nu''_{\rho}$ and arbitrary rational numbers with denominator $r$ for $\mu''_1 \cdots \mu''_{\rho}$. We then obtain:
\begin{gather*}
  2\overline{\omega}_{\alpha}''
= \sum \left[ 2p_{\beta} \frac{\omega_{\alpha\beta}}{r}
            + 2q_{\beta} \omega_{\alpha\beta}' \right], \quad
  2\overline{\eta}_{\alpha}''
= \frac{1}{r}\sum \left[ 2p_{\beta} \eta_{\alpha\beta}
            + 2q_{\beta} r\eta_{\alpha\beta}' \right],   \\
  e^{-r\eta(u_1 \dcdot;\, \frac{p}{r},\,  q)}
  \Pi(u_1 + 2\overline{\omega}_1'' \dcdot;\, \frac{\delta}{r},\, 0)
= \Pi(u_1 \dcdot;\, \frac{\delta + p}{r},\, q).
\end{gather*}
If we now put
\[
  \frac{\delta_{\alpha} + p_{\alpha}}{r}
= \frac{\delta'_{\alpha}}{r} + P_{\alpha},\,
  (\alpha = 1,\, 2 \dcdot \rho),
\]
where ${\delta'_1} \dcdot {\delta'_{\rho}}$ are again numbers from the sequence $0,\, 1 \dcdot r-1$, and $P_1 \dcdot P_{\rho}$ are integers, then by formula~\FR{7-13}{(13)}: \Pg{8}
\[
  \Pi(u_1\dcdot;\, \frac{\delta+p}{r},\, q)
= e^{2\pi i\sum
     \left[ \frac{\delta_\alpha+p_\alpha - \delta_\alpha'}{r}
             \nu_\alpha - q_\alpha\mu_\alpha  \right]}
  \Pi(u_1\dcdot;\, \frac{\delta'}{r},\, 0).
\]
Consequently:
\FA{8-15}\[
\tag{15}
\begin{split}
&\quad e^{-r\eta(u_1\dcdot;\, \frac{p}{r},\, q)}
  e^{-2\pi i\sum\frac{\delta_\alpha\nu_\alpha}{r}}
  \Pi(u_1+2\overline{\omega}_1''\dcdot;\, \frac{\delta}{r},\, 0)\\
&= e^{2\pi i\sum
      \left( \frac{p_\alpha\nu_\alpha}{r}-q_\alpha\mu_\alpha \right)}
   e^{-2\pi i\sum\frac{\delta_\alpha'\nu_\alpha}{r}}
   \Pi(u_1\dcdot;\, \frac{\delta'}{r},\, 0).
\end{split}
\]
If we substitute all $r^\rho$ different systems of numbers for $\delta_1,\delta_2\dcdot\delta_\rho$ in this formula, then $\delta_1'\dcdot\delta_\rho'$ run through the same values. If, therefore, we put
\[
  \sum_{(\delta)}
  \left[ e^{-2\pi i\sum \frac{\delta_\alpha\nu_\alpha}{r}}
         \Pi(u_1\dcdot;\, \frac{\delta}{r},\, 0)\right]
= S(u_1\dcdot u_\rho),
\]
(the sum extends over all $r^\rho$ systems of the numbers $\delta$), then
\FA{8-16}\[
\tag{16}
  e^{-r\eta(u_1\dcdot;\, \frac{p}{r},\, q)}
  S(u_1+2\overline{\omega}_1''\cdots)
= e^{2\pi i\sum
     \left( \frac{p_\alpha\nu_\alpha}{r} - q_\alpha\mu_\alpha
     \right)}
  S(u_1\cdots).
\]
We now put
\[
  2\widetilde{\omega}_\alpha
= \sum[2p_\beta\frac{\omega_{\alpha\beta}}{r}
      + 2q_\beta\omega_{\alpha\beta}'\Sic{7}], \quad
  2\widetilde{\eta}_\alpha
= \sum[2p_\beta\eta_{\alpha\beta}
      + 2q_\beta r\eta_{\alpha\beta}'].
\]
Then
\begin{gather*}
  2\overline{\omega}_\alpha''= 2\widetilde{\omega}_\alpha, \quad
  2\overline{\eta}_\alpha''
= \frac{1}{r} \cdot 2\widetilde{\eta}_\alpha,\\
  r\eta(u_1\dcdot;\, \frac{p}{r},\, q)
= \sum[ 2\widetilde{\eta}_\alpha(u_\alpha+\widetilde{\omega}_\alpha)
      - \pi ip_\alpha q_\alpha ].
\end{gather*}
It follows that formula~\FR{8-16}{(16)} agrees exactly with the characteristic equation for the function $\Theta (u_1\dcdot;\, \mu,\, \nu)$ given in \FR{5-8}{(8)}, if in that equation we replace the quantities $\nu_\alpha$ by $\dfrac{\nu_\alpha}{r}$, $\omega_{\alpha\beta}$ by $\dfrac{\omega_{\alpha\beta}}{r}$, and $\eta_{\alpha\beta}'$ by $r\eta_{\alpha\beta}'$. But the relations~\FR{4-6}{(6)} still hold if we replace the quantities $\omega_{\alpha\beta}$, $\omega_{\alpha\beta}'$, $\eta_{\alpha\beta}$, $\eta_{\alpha\beta}'$ by $\dfrac{\omega_{\alpha\beta}}{r}$, $\omega_{\alpha\beta}'$, $\eta_{\alpha\beta}$, $r\eta_{\alpha\beta}'$, respectively. Thus, by the theorem cited at the end of \Go{\Here-s-1-1}{§~1}, $S(u_1\dcdot u_\rho)$ is completely determined by equation~\FR{8-16}{(16)} up to a constant factor, as follows:
\[
  S(u_1\dcdot u_\rho) = \text{Const. }
  \, \Theta ^r \left(u_1\dcdot u_\rho;\, \mu,\, \frac{\nu}{r} \right),
\]
where $\Theta ^r(u_1\dcdot u_\rho;\, \mu,\, \dfrac{\nu}{r})$ is the function obtained from $\Theta (u_1\dcdot u_\rho;\, \mu,\, \dfrac{\nu}{r})$ by the indicated replacement of the quantities $\omega$ and $\eta$. We thus obtain: \Pg{9}
\FA{9-17}\[
\tag{17}
\sum_{(\delta)}
  \left[
    e^{-2\pi i\sum\left(\frac{\delta_\alpha \nu_\alpha}{r}\right)}
    \Pi(u_1\dcdot; \frac{\delta}{r}, 0)
  \right]
  =
  \text{Const. }
  \, \Theta ^r \left(u_1\dcdot u_\rho;\, \mu, \frac{\nu}{r} \right).
\]

Equation~\FR{8-15}{(15)} remains unchanged if we increase $\nu_1\dcdot\nu_\rho$ by arbitrary integers. It follows that the equation
\FA{9-18}\[
\tag{18}
\sum_{(\delta)}
  \left[e^{-2\pi i \sum
  \left[\frac{\delta_\alpha(\nu_\alpha+n_\alpha)}{r}\right]}
  \Pi(u_1\dcdot;\, \frac{\delta}{r},\, 0)\right]
= (n_1\dcdot n_\rho)
  \, \Theta ^r \left(u_1\dcdot u_\rho; \mu, \frac{\nu+n}{r} \right)
\]
also holds. We now give each of the numbers $n$ the values $0,\, 1 \dcdot r-1$ and sum over the $r^\rho$ different systems. Then
\[
   \sum_{(n)}
   \left[
      e^{-2\pi i\sum\frac{\delta_\alpha n_\alpha}{r}}
   \right]
\]
$=0$ if any of the numbers $\delta_1 \dcdot \delta_\rho$ differs from $0$, but $=r^\rho$ if all these numbers are equal to $0$. It follows that:
\FA{9-19}\[
\tag{19}
   \Pi(u_1\dcdot u_\rho) =
   r^{-\rho} \sum_{(n)}
   \left[
      (n_1\dcdot n_\rho)\, \Theta ^r
      \left(
         u_1\dcdot u_\rho;\, \mu,\, \frac{\nu+n}{r}
      \right)
   \right].
\]
This proves the stated theorem. For $\Pi(u_1\dcdot u_\rho)$ has been expressed in terms of $r^\rho$ definite functions. Each of them is, as \FR{9-18}{(18)} shows, a theta function of the $r$th degree with characteristic $(\mu,\, \nu)$. There is no linear equation among these $r^\rho$ quantities. For equation~\FR{9-18}{(18)} can in turn be derived from formula~\FR{9-19}{(19)}; if, then, we take $\Pi(u_1\dcdot u_\rho)=0$ in \FR{9-19}{(19)}, it follows from \FR{9-18}{(18)} that all the coefficients $(n_1\dcdot n_\rho)$ must be equal to $0$.

\Sect{1-3}{§~3}{}{§ 3 [Even and odd theta functions of the rth order]}

We now assume that $\Pi(u_1\dcdot u_\rho)$ is an even or an \Example{27}odd function:
\FA{9-20}\[
\tag{20}
   \Pi(-u_1\dcdot -u_\rho)=
   \kappa\Pi(u_1\dcdot u_\rho); \quad
   \kappa=± 1.
\]
If in equation~\FR{5-9}{(9)} we give the quantities $u_1\dcdot u_\rho$; $p_1\dcdot p_\rho$; $q_1\dcdot q_\rho$ their opposite values, we obtain, since
\[
   \eta(-u_1\dcdot -u_\rho;\, -p,\, -q)=
   \eta(u_1\dcdot u_\rho;\, p,\, q)
\]
holds:
\[
   \kappa e^{-r\eta(u_1\dcdot u_\rho;\, p,\, q)}
   \Pi(u_1+2\widetilde{\omega}_1 \dcdot)=
   \kappa e^{2\pi i\sum(-p_\alpha \nu_\alpha+q_\alpha\mu_\alpha)}
   \Pi(u_1\dcdot u_\rho).
\]
It follows that if assumption~\FR{9-20}{(20)} is to be satisfied, the expression
\[
   2\sum(p_\alpha\nu_\alpha-q_\alpha\mu_\alpha)
\]
must itself be an integer for all integer values of the quantities $p$, $q$. Hence $\mu_1\dcdot\mu_\rho$, $\nu_1\dcdot\nu_\rho$ must be halves of \Pg{10} integers. Since equation~\FR{5-9}{(9)} is not changed when we add arbitrary integers to $\mu_1 \dcdot \mu_{\rho}$, $\nu_1 \dcdot \nu_{\rho}$, we may assume that each of the quantities $\mu_1 \dcdot \mu_{\rho}$, $\nu_1 \dcdot \nu_{\rho}$ has the value~$0$ or~$\tfrac{1}{2}$.

Now
\[
   \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum_{(n)}
   \left[ (n_1 \dcdot n_{\rho}) \, \Theta ^r
     \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+n}{r}\right)
   \right].
\]

Hence, when we give the variables $u_1 \dcdot u_{\rho}$ their opposite values, we obtain, since the analytic representation of this function shows that
\begin{gather*}
   \, \Theta (-u_1 \dcdot -u_{\rho}; -\mu, -\nu)
 = \, \Theta (u_1 \dcdot u_{\rho}; \mu, \nu),   \\
   \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum_{(n)}
   \left[ \kappa(n_1 \dcdot n_{\rho})
          \, \Theta ^r
          \left( u_1 \dcdot u_{\rho}; -\mu, \frac{-(\nu+n)}{r}
          \right)
   \right].
\end{gather*}

We can now put:
\[
  -\mu_{\alpha} = \mu_{\alpha} + p_{\alpha}, \quad
   \frac{-\nu_{\alpha} - n_{\alpha}}{r}
 = \frac{\nu_{\alpha} + n'_{\alpha}}{r} + q_{\alpha}, \quad
  (\alpha = 1,\, 2 \dcdot \rho),
\]
where $p_1 \dcdot p_{\rho}$, $q_1 \dcdot q_{\rho}$ denote integers, and $(n'_1 \dcdot n'_{\rho})$ is a definite system of numbers conjugate to $(n_1 \dcdot n_{\rho})$, each of its numbers having one of the values $0,\, 1,\, 2 \dcdot r-1$. Then, by formula~\FR{5-7}{(7)}:
\[
  \, \Theta ^r\left( u_1 \dcdot u_{\rho};\,
                 -\mu, \frac{-\nu - n}{r} \right)
=
  e^{2\pi i \sum p_{\alpha}\left(\frac{\nu_{\alpha} + n'_{\alpha}}{r}\right)}
  \, \Theta^r \left( u_1 \dcdot u_{\rho};\, \mu, \frac{\nu + n'}{r} \right)\Sic{10}.
\]
Hence we obtain:
\[
 \Pi(u_1 \dcdot u_{\rho})
 = r^{-\rho} \sum
   \left[ \kappa(n_1 \dcdot n_{\rho})
          e^{-4\pi i \sum \mu_{\alpha}
              \left(\frac{n_{\alpha}' + \nu_{\alpha}\Sic{11}}{r}\right)}
          \, \Theta^r \left( u_1 \dcdot u_{\rho}; \mu, \frac{\nu + n'}{r} \right)\Sic{12}
   \right].
\]
This formula must be identical with the original one; it follows that:
\FA{10-21}\[
\tag{21}
  ({n'_1} \dcdot {n'_{\rho}})
= \kappa(n_1 \dcdot n_{\rho})
  e^{-4\pi i \sum
      \frac{\mu_{\alpha}(n'_{\alpha} + \nu_{\alpha} )}{r}}.
\]
The systems $(n)$ and $(n')$ are connected by the $\rho$ \Example{14}congruences:
\[
 n_{\alpha} + n'_{\alpha} + 2\nu_{\alpha} \equiv 0 \bmod r.
\]
There are now two cases to distinguish. In the first, the system $(n')$ coincides with the system $(n)$. We denote these self-conjugate systems by $(a)$. For these,
\[
 2a_{\alpha} + 2\nu_{\alpha} \equiv 0 \bmod r.
\]
In the other case, $(n)$ does not coincide with $(n')$. We denote these systems, which occur in pairs, by $(b)$ and $(b')$; then: \Pg{11}
\FA{11-22}\[
\tag{22}
\begin{aligned}
   &r^{\rho} \Pi(u_1 \dcdot u_{\rho})
=\sum_{(a)}\left[ (a_1 \dcdot a_{\rho})
    \, \Theta ^r \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+a}{r}\right)
             \right]   \\
+\sum_{(b)} & \left[  (b_1 \dcdot b_{\rho}) \left\{
    \, \Theta ^r \left(u_1 \dcdot u_{\rho}; \mu, \frac{\nu+b}{r}\right)
+\kappa\, \Theta ^r\left(u_1 \dcdot u_{\rho};
    -\mu, \frac{-\nu-b}{r} \right) \right\} \right].
\end{aligned}
\]
If we denote the number of systems $(a)$ by $\alpha$, the number of terms in the second sum is $= \dfrac{r^{\rho} - \alpha}{2} $. As \FR{10-21}{(21)} shows, the coefficients $(a_1 \dcdot a_{\rho})$ are nonzero only if
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 = \kappa.
\]
We must now distinguish several cases:

I. \quad Suppose $r$ is even and all the quantities $ \mu_{\alpha}, \nu_{\alpha}$ are equal to zero. Then the systems $(a)$ are determined by the congruences
\[
  2 a_{\alpha} \equiv 0 \bmod r.
\]

Thus we can put $a_{\alpha} = 0$ and $a_{\alpha} = \frac{r}{2} $. The number $\alpha$ of systems $a$ is therefore $= 2^{\rho}$. But
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 = 1;
\]
so $(a_1 \dcdot a_{\rho}) = 0$ if $\kappa = -1 $. It follows that the number $m$ of functions in terms of which $ \Pi(u_1 \dcdot u_{\rho})$ is expressed is $= \dfrac{r^{\rho} - 2^{\rho}}{2}$ if $\Pi$ is an odd function, and $ = \dfrac{r^{\rho} + 2^{\rho}}{2}$ if $\Pi$ is an even function.

II. \quad Suppose $r$ is even and that $ \mu_{\alpha},\, \nu_{\alpha} = 0$ does not hold for all the quantities. \\ Then the congruences
\[
  2a_{\alpha} + 2\nu_{\alpha}  \equiv  0\bmod r
\]
have no solution; thus $\alpha = 0$, and hence $ m = \dfrac{r^{\rho}}{2}.$

III. \quad Suppose $r$ is odd.\\ Then the congruences
\[
  2a_{\alpha} + 2\nu_{\alpha}  \equiv  0\bmod r
\]
admit a single solution, namely:
\begin{align*}
 a_{\alpha} &= 0 \text{ when } \nu_{\alpha} = 0,   \\
 a_{\alpha} &= \frac{r-1}{2} \text{ when }\nu_{\alpha}= \tfrac{1}{2}.
 \end{align*}
In either case, therefore,
\[
  a_{\alpha} + \nu_{\alpha} = r \nu_{\alpha},
\]
and consequently
\[
  e^{4 \pi i \sum
\frac{\mu_{\alpha}\left( a_{\alpha} + \nu_{\alpha} \right)}{r}}
 =   (-1)^{\sum 4\mu_{\alpha} \nu_{\alpha}}.
\]
\Pg{12} Thus $m=\dfrac{r^\rho+1}{2}$ if $\kappa(-1)^{\sum4\mu_\alpha\nu_\alpha}=+1$, and $m=\dfrac{r^\rho-1}{2}$ if $\kappa(-1)^{\sum4\mu_\alpha\nu_\alpha}=-1$.

\Sect{1-4}{§~4}{}{§ 4 [The indices and the systems of primitive indices]}

We have seen that the only theta functions that can be even or odd are those whose characteristic is made up of rational numbers with denominator $2$. At the same time, the definition in \Go{\Here-s-1-2}{§~2} shows that the characteristic is unchanged if we increase each of the quantities that make it up by an integer. So we set
\[
  \mu_\alpha=\tfrac{1}{2} \delta_\alpha, \quad
  \nu_\alpha=\tfrac{1}{2} \epsilon_\alpha, \quad (\alpha=1,\, 2\dcdot\rho),
\]
and stipulate that each of these quantities $\delta$, $\epsilon$ is to have the value $0$ or $1$. We then have
\[
  \, \Theta (-u_1\dcdot-u_\rho,\, \tfrac{1}{2} \delta,\, \tfrac{1}{2}\epsilon)=
  \, \Theta (u_1\dcdot
  u_\rho;\, \tfrac{1}{2} \delta-\delta,\, \tfrac{1}{2}\epsilon-\epsilon).
\]
But by formula~\FR{5-7}{(7)} this
\[
  =(-1)^{\sum\epsilon_\alpha\delta_\alpha} \, \Theta (u_1\dcdot
  u_\rho;\, \tfrac{1}{2} \delta,\, \tfrac{1}{2} \epsilon).
\]
It follows that $\Theta (u_1\dcdot u_\rho;\, \tfrac{1}{2} \delta,\, \tfrac{1}{2} \epsilon)$ is an even or an odd function according as $\sum\epsilon_\alpha\delta_\alpha$ is an even or an odd number. We therefore distinguish even and odd characteristics. We denote each of these $4^\rho$ characteristics by an index; in particular, we use the index 0 for the one in which all the quantities $\delta,\, \epsilon$ are zero.

If one picks out an arbitrary sequence of indices $a,\, b\dcdot\, e$, there is a definite index $m$ such that
\begin{align*}
  \delta_\alpha^a+\delta_\alpha^b+\dcdot+\delta_\alpha^e&\equiv
  \delta_\alpha^m\bmod{2},\\
  \epsilon_\alpha^a+\epsilon_\alpha^b+\dcdot+\epsilon_\alpha^e&\equiv
  \epsilon_\alpha^m\bmod{2}.
\end{align*}
We then say that the index $m$ is obtained by \Example{74}composition of $a,\, b\dcdot\, e$, and indicate this by writing: $m=a b\dcdot\, e$. The order of composition is therefore immaterial. It is also clear that two equal indices \Example{58}cancel each other in the composition, and that composition with the index $0$ makes no change. Thus $ab=ba$, $abb=a$, $0a=a$.

To each index $a$ there corresponds a definite system of \Example{29}half-periods:
\[
  \omega_\alpha^a=\sum_\beta(\delta_\beta^a\omega_{\alpha\beta}+ \epsilon_\beta^a\omega'_{\alpha\beta}\Sic{13}), \quad
  \eta_\alpha^a=\sum_\beta(\delta_\beta^a\eta_{\alpha\beta} +\epsilon_\beta^a\eta'_{\alpha\beta}\Sic{14}).
\]
Let the function
\[
  \eta(u_1\dcdot u_\rho;\, \tfrac{1}{2}\delta^a,\, \tfrac{1}{2}\epsilon^a)
\]
be denoted by $\eta(u_1\dcdot u_\rho)_a$. It then follows from equation \FR{4-3p}{$(3')$}: \Pg{13}
\begin{gather*}
  e^{-\eta(u_1 \dcdot u_\rho)_b\Sic{15}}
  \, \Theta (u_1+\omega_1^b\dcdot;\, \tfrac{1}{2}\delta^a,\, \tfrac{1}{2}\epsilon^a)\\
  = e^{-\frac{\pi i}{2}\sum\epsilon_\alpha^b\delta_\alpha^a}
  \, \Theta (u_1\dcdot\Sic{16};\, \tfrac{1}{2}\delta^a+\tfrac{1}{2}\delta^b,\,
  \tfrac{1}{2}\epsilon^a+\tfrac{1}{2}\epsilon^b).
\end{gather*}
Now
\[
  \tfrac{1}{2}\delta_\alpha^a
 +\tfrac{1}{2}\delta_\alpha^b
 =\tfrac{1}{2}\delta_\alpha^{ab}+p_\alpha, \quad
  \tfrac{1}{2}\epsilon_\alpha^a
 +\tfrac{1}{2}\epsilon_\alpha^b
 =\tfrac{1}{2}\epsilon_\alpha^{ab}+q_\alpha,
\]
where $p_1\dcdot p_\rho,\, q_1\dcdot q_\rho$ denote integers; accordingly:
\[
  \, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^a+\tfrac{1}{2}\delta^b,
  \tfrac{1}{2}\epsilon^a+\tfrac{1}{2}\epsilon^b)=
  e^{\frac{\pi i}{2}\sum\epsilon_\alpha^{ab}
    (\delta_\alpha^a+\delta_\alpha^b-\delta_\alpha^{ab})}
  \, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^{ab},\tfrac{1}{2}\epsilon^{ab}).
\]
It follows that:
\FA{13-23}\[
\tag{23}
  e^{-\eta(u_1\dcdot u_\rho)_b}
  \, \Theta (u_1+\omega_1^b\dcdot;\tfrac{1}{2}\delta^a,\tfrac{1}{2}\epsilon^a)
  = i^{b;a}\, \Theta (u_1\dcdot;\tfrac{1}{2}\delta^{ab}, \tfrac{1}{2}\epsilon^{ab}),
\]
where $b;a$ denotes a definite number depending on the indices $a, b$, given by:
\FA{13-24}\[
\tag{24}
  b;a=\sum_\alpha \left[-\epsilon_\alpha^b\delta_\alpha^a+
  \epsilon_\alpha^{ab}
  (\delta_\alpha^a+\delta_\alpha^b-\delta_\alpha^{ab})\right].
\]

We can now easily see that there are many ways to choose $2\rho$ \Example{53}primitive indices whose \Example{13}combinations taken together can represent all $4^\rho$ indices except the index $0$. The simplest to begin with is the system that corresponds to the primitive periods. We denote by the index $a_\alpha$ the characteristic in which all the quantities $\epsilon_1,\epsilon_2\dcdot\epsilon_\rho$ are zero, as are all the quantities $\delta_1,\delta_2\dcdot\delta_\rho$ except $\delta_\alpha$; likewise, by $b_\alpha$ we denote the characteristic in which $\epsilon_\alpha=1$ and all the other quantities $\delta_1,\delta_2\dcdot\delta_\rho$, $\epsilon_1,\epsilon_2\dcdot\epsilon_\rho$ are zero. It is then clear that the combinations of these $2\rho$ indices cannot represent the index $0$, but can represent all the others, each in only one way. To simplify matters, besides these $2\rho$ primitive indices we introduce the composite indices
\[
  a_1b_1=c_1, \quad a_2b_2=c_2\cdots a_\rho b_\rho=c_\rho.
\]
Now let $m$ be an arbitrary index, represented at first by a combination of the primitive indices $a_1\dcdot a_\rho, b_1\dcdot b_\rho$. If $a_1$ and $b_1$ or $a_2$ and $b_2$, and so on, occur together in this expression, we replace these pairs by $c_1,\, c_2$, and so on. This gives us an expression consisting of at most $\rho$ terms, and the criterion for whether $m$ is an even or an odd index is obviously the following: $m$~is even if the number of quantities $c$ in the reduced expression for $m$ is even, and odd if that number is odd. For example, the index $a_1b_1b_2=c_1b_2$ is odd, whereas $a_1b_4c_2c_3$ is even. We now look for another notation in which the even and odd indices appear in separate groups. \Pg{14}

We first assume that $\rho$ is an odd number and define the following system of $2\rho + 1$ indices:
\FA{14-25}\[
\tag{25}
\begin{array}{lllll}
&\alpha_1 = a_1 \, c_2 \, c_3 \, \dotfill{} c_{\frac{\rho+1}{2}}
  &\beta_1 = b_1 \, c_2 \, c_3 \, \dotfill  c_{\frac{\rho+1}{2}}\\
&\alpha_2 = a_2 \, c_3 \, c_4 \, \dotfill c_{\frac{\rho+3}{2}}
  &\beta_2 = b_2 \, c_3 \, \dotfill c_{\frac{\rho+3}{2}} \\
&\dotfill&\dotfill                           \\
&\alpha_{\frac{\rho+1}{2}} = a_{\frac{\rho+1}{2}} \,
  c_{\frac{\rho+3}{2}} \, c_{\frac{\rho+5}{2}}\Sic{17} \, \dcdot  c_\rho
 &\beta_{\frac{\rho+1}{2}} = b_{\frac{\rho+1}{2}} \,
  c_{\frac{\rho+3}{2}} \, \dcdot c_\rho \\
 &\alpha_{\frac{\rho+3}{2}}\Sic{18} = a_{\frac{\rho+3}{2}} \,
 c_{\frac{\rho+5}{2}} \, \dotfill c_1
 &\beta_{\frac{\rho+3}{2}} = b_{\frac{\rho+3}{2}} \,
   c_{\frac{\rho+5}{2}} \, \dotfill c_1 \\
 &\dotfill&\dotfill \\
&\alpha_\rho = a_\rho \, c_1 \, c_2 \, \dotfill c_{\frac{\rho-1}{2}}
&\beta_\rho = b_\rho \, c_1 \, c_2 \, \dotfill c_{\frac{\rho-1}{2}}
\end{array}
\]
\[
  \gamma = c_1 \, c_2 \, c_3 \, \dcdot c_\rho.
\]
If we take $c_{\rho+\lambda}$ to mean the same as $c_\lambda$, then in general:
\[
\begin{aligned}
  \alpha_\lambda &= a_\lambda \, c_{\lambda+1} \, c_{\lambda+2} \,
  c_{\lambda+3} \dcdot c_{\lambda+\frac{\rho-1}{2}}  \\
  \beta_\lambda &= b_\lambda \, c_{\lambda+1} \, c_{\lambda+2} \,
  c_{\lambda+3} \dcdot c_{\lambda+\frac{\rho-1}{2}} \\
  \gamma &= c_1 \, c_2 \, c_3 \cdots \cdots \cdots \cdots c_{\rho-1} \, c_\rho.
\end{aligned}
\quad (\lambda = 1,\, 2 \dcdot \rho).
\]
These $2 \rho + 1$ indices are represented here in reduced form. We therefore see immediately that $\gamma$ is odd; $\alpha_{\lambda}$ and $\beta_{\lambda}$ are even or odd according as $\dfrac{\rho-1}{2}$ is even or odd, i.e., even if $\rho \equiv 1\bmod4$ and odd if $\rho \equiv 3\bmod 4$.

We now form the combinations of these quantities. If we first combine $\gamma$ and $\alpha_\lambda$, the quantities $c_{\lambda+1}$, $c_{\lambda+2}\dcdot$ $c_{\lambda+\frac{\rho-1}{2}}$ occurring in both indices cancel each other, and $c_\lambda$ combines with $a_\lambda$ to give $b_\lambda$. Thus the reduced index $\gamma \, \alpha_\lambda$ contains $\dfrac{\rho -1}{2}$ quantities $c$. The same holds for $\gamma \, \beta_\lambda$. Hence $\gamma \, \alpha_\lambda$ and $\gamma \, \beta_\lambda$ are also even if $\rho \equiv 1\bmod 4$, and odd if $\rho \equiv 3\bmod 4$.

We now combine two distinct quantities from $\alpha_1,\,\alpha_2 \dcdot \alpha_\rho$, $\beta_1,\, \beta_2\dcdot \beta_\rho$. First, $\alpha_\lambda \beta_\lambda = c_\lambda$ is plainly odd, and $\gamma \alpha_\lambda \beta_\lambda$ is even. Let us now put:
\begin{align*}
  \overline{\alpha}_\lambda & = \overline{a}_\lambda \,
  c_{\lambda+1} \, c_{\lambda+2} \, \dcdot \,
  c_{\lambda+\frac{\rho-1}{2}}, \\
  \overline{\alpha}_\mu & = \overline{a}_\mu \,
  c_{\mu+1} \,  c_{\mu+2} \, \dcdot \,
  c_{\mu+\frac{\rho-1}{2}}.
\end{align*}
We require $\lambda\lessgtr \mu$; $\overline{a}_\lambda$ is to stand for either $a_\lambda$ or $b_\lambda$, and $\overline{a}_\mu$ for either $a_\mu$ or $b_\mu$. Let
\[
  \lambda \equiv \mu + \nu\bmod\rho.
\]
\Pg{15} We may assume that $\nu$ is a number in the sequence $1,\, 2 \dcdot \dfrac{\rho -1}{2}$ (otherwise we interchange $\lambda$ and $\mu$). Then
\begin{align*}
  \overline{\alpha}_\mu & =  \overline{a}_\mu c_{\mu+1} \, c_{\mu+2}
 \dcdot  c_{\mu+\frac{\rho -1}{2}},\\
  \overline{\alpha}_{\mu+\nu} & =  \overline{a}_{\mu+\nu} \, c_{\mu+\nu+1}
 \dcdot  c_{\mu+\nu+\frac{\rho -1}{2}}.
\end{align*}
Since the number $\mu + \nu$ occurs in the sequence $\mu+1 \dcdot \mu + \dfrac{\rho -1}{2}$, we can decompose $\overline{\alpha}_\mu$ as
\[
\overline{\alpha}_\mu = \left( \overline{a}_\mu \, c_{\mu+1} \dcdot  c_{\mu+\nu-1\vphantom{\frac{1}{2}}} \right)
\left( c_{\mu+\nu} \, c_{\mu+\nu+1} \dcdot c_{\mu+\frac{\rho -1}{2}} \right),
\]
and $\overline{\alpha}_{\mu+\nu}$ as:
\[
\overline{\alpha}_{\mu+\nu} = \left( \overline{a}_{\mu+\nu} \,
c_{\mu+\nu+ 1} \dcdot  c_{\mu+\frac{\rho -1}{2}} \right) \cdot
                          \left( c_{\mu+\frac{\rho +1}{2}} \dcdot
c_{\mu+\nu+\frac{\rho -1}{2}} \right).
\]
Thus, since $\overline{a}_{\mu+\nu}$ combines with $c_{\mu+\nu}$ to give $\overline{b}_{\mu+\nu}$, we obtain:
\[
  \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu} =
 \overline{a}_\mu \, \overline{b}_{\mu+\nu} \,  c_{\mu+1} \dcdot
 c_{\mu+\nu-1} \, c_{\mu+\frac{\rho +1}{2}} \dcdot
 c_{\mu+\nu+\frac{\rho -1}{2}}.
\]
This index is in reduced form and contains $2 \nu-1$ quantities $c$. Thus $\overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$ is odd. Finally, if one forms $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$, these $2\nu-1$ quantities $c$ cancel, and $c_\mu, \, c_{\mu+\nu}$ combine with $\overline{a}_\mu \, \overline{b}_{\mu+\nu}$ to give $\overline{b}_\mu \, \overline{a}_{\mu+\nu}$. Thus the reduced expression for $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$ contains $\rho-(2 \nu-1)-2$ quantities $c$; hence $ \gamma \overline{\alpha}_\mu \, \overline{\alpha}_{\mu+\nu}$ is an even index.

If we now denote the indices $\alpha_1,\, \alpha_2\, \dcdot \, \alpha_\rho,\, \beta_1,\, \beta_2\, \dcdot \, \beta_\rho$ in any order by $m_1,\, m_2 \dcdot m_{2\rho}$, and denote $\gamma$ by $m$, then, as we have proved:
\begin{gather*}
m \text{ odd. } m_\kappa m_\lambda \text{ odd. } m m_\kappa m_\lambda \text{ even } \\
(\kappa < \lambda).
\end{gather*}
\begin{align*}
m_\kappa \text{ and } m m_\kappa \text{ even for } \rho &\equiv 1\bmod 4, \\
\text{ odd for } \rho &\equiv 3\bmod 4.
\end{align*}
As follows from \FR{14-25}{(25)}, $m_1,\, m_2 \dcdot m_{2\rho}$ is a complete system of primitive indices, and
\[
m =   m_1 m_2 \dcdot m_{2\rho}.
\]
In the first case, $\rho \equiv 1 \bmod 4$, we now denote
\[
  m,\, m_1,\, m_2 \dcdot m_{2\rho}
\]
in any order by the numbers:
\[
  1,\, 2,\, 3 \dcdot 2\rho+1
\]
and also put $m=\epsilon$. Then \Pg{16}
\begin{align*}
&\epsilon  \text{ odd}, \\
&\epsilon \kappa   \text{ even }  (\kappa = 1,\, 2 \dcdot 2\rho +1), \\
&\epsilon \kappa \lambda \text{ even }  (\kappa, \lambda = 1,\, 2 \dcdot 2\rho + 1; \,
    \kappa\lessgtr \lambda).
\end{align*}
In the second case, $\rho \equiv 3 \bmod 4$, we likewise denote the indices
\[ m,\, m_1,\, m_2 \dcdot m_{2\rho}\]
by the numbers
\[ 1,\, 2,\, 3 \dcdot 2\rho+1,\]
but put $\epsilon = 0$. Then
\begin{align*}
&\epsilon \text{ even}, \\
&\epsilon \kappa \text{ odd }(\kappa = 1,\, 2 \dcdot 2\rho +1),\\
&\epsilon \kappa\lambda    \text{ odd }(\kappa, \lambda = 1,\, 2 \dcdot 2\rho+1; \,
    \kappa\lessgtr \lambda).
\end{align*}

Suppose now that $\rho$ is even. We then put $\rho = \rho' + 1$ and form the quantities $m,\, m_1,\, m_2 \dcdot\, m_{2\rho'}$ from $a_1,\,a_2\dcdot a_{\rho'}$, $b_1,\,b_2\dcdot b_{\rho'}$. We now again have to distinguish the cases $\rho\equiv 2 \bmod 4$ and $\rho\equiv 0 \bmod 4$, or $\rho' \equiv 1 \bmod 4$ and $\rho' \equiv 3 \bmod 4$.

In the first case, $\rho \equiv 2 \bmod 4$, we denote by
\[ 1,\, 2,\, 3 \dcdot  2\rho + 1\]
the indices
\[ m_1,\, m_2\dcdot m_{2\rho'}; \quad ma_{\rho}, mb_{\rho}, mc_{\rho},\]
and also put
\[c_{\rho} =\epsilon.\]

Then $\epsilon$ is odd. $\epsilon \kappa$ is likewise odd for $\kappa=1,\, 2 \dcdot 2 \rho +1$. For since $m_{\kappa}$ is even and contains neither $a_{\rho}$, nor $b_{\rho}$, nor $c_{\rho}$, $c_{\rho}m_{\kappa}$ is odd; furthermore, since $m$ is odd and does not contain $a_{\rho},\, b_{\rho},\, c_{\rho}$, $c_{\rho}ma_{\rho}=mb_{\rho}$, $c_{\rho}mb_{\rho}=ma_{\rho}$, $c_{\rho}m c_{\rho}=m$ are also odd. Further, $\epsilon \kappa \lambda$ is always even. For since $m_{\kappa} m_{\lambda}$ is odd, $c_{\rho}m_{\kappa} m_{\lambda}$ is even; since $mm_{\kappa}$ is even, $c_{\rho} m a_{\rho} m_{\kappa}=b_{\rho}m m_{\kappa}$, $c_{\rho} m b_{\rho} m_{\kappa}=a_{\rho} m m_{\kappa}$, and $c_{\rho}mc_{\rho}m_{\kappa}=m m_{\kappa}$ are also even. Finally, $c_{\rho}ma_{\rho}mb_{\rho}=0$, $c_{\rho}ma_{\rho}mc_{\rho}=b_{\rho}$, $c_{\rho}mb_{\rho}mc_{\rho}=a_{\rho}$; thus these indices too are even. Accordingly, in this case:
\begin{align*}
&\epsilon \text{ odd}, \\
&\epsilon \kappa \text{ odd }(\kappa = 1,\, 2 \dcdot 2\rho +1),\\
&\epsilon \kappa\lambda    \text{ even }(\kappa, \lambda = 1,\, 2 \dcdot 2\rho+1; \,
    \kappa\lessgtr \lambda).
\end{align*}

There remains the case $\rho\equiv 0$ or $\rho'\equiv 3\bmod 4$. In this case we put $\epsilon=0$ and denote by $1,\, 2 \dcdot 2\rho+1 $ the indices:
\[
c_{\rho}m,\, c_{\rho}m_1,\, c_{\rho}m_2 \dcdot c_{\rho}m_{2\rho'}; \
    a_{\rho},\, b_{\rho}.
\]
These are all even, since $m,\, m_1 \dcdot m_{2\rho'}$ are odd. But the combinations of any two distinct ones are odd. For first, \Pg{17} $a_{\rho} b_{\rho} = c_{\rho}$ is plainly odd. If, secondly, we combine $a_{\rho}$ and $b_{\rho}$ with the others, we obtain
\[
b_{\rho} m,\, b_{\rho} m_1\text{ etc.};\qquad a_{\rho} m,\, a_{\rho} m_1 \text{ etc.}
\]
These are odd, since $m, m_1$ etc. are odd. If, thirdly, we combine the quantities $c_{\rho} m,\, c_{\rho} m_1\dcdot c_{\rho} m_{2\rho'}$ with one another, we obtain:
\[
mm_1,\, mm_2,\text{ etc.}\qquad m_1m_2,\, m_1m_3,\, m_2m_3\,\cdot\,\cdot.
\]
We have already seen that these are odd in discussing the case $\rho \equiv 3\bmod 4$. Thus we obtain:
\begin{align*}
&\epsilon \text{ even},\\
&\epsilon\kappa \text{ even }(\kappa = 1,\, 2\dcdot2\rho + 1),\\
&\epsilon\kappa\lambda \text{ odd }(\kappa,\, \lambda = 1,\, 2\dcdot2\rho + 1;\,
    \kappa\lessgtr\lambda).
\end{align*}
Now, if $n$ is an arbitrary index, we denote by $[n]$ a quantity that is $= 0$ or $1$ according as $n$ is an even or an odd index. This quantity is given by the sum:
\[
[n]\equiv \sum^{\rho}_{\alpha = 1}(\epsilon^n_{\alpha}\delta^n_{\alpha})\bmod 2.
\]
The question now is to find the value of [$\epsilon a$] when $a$ is an index expressed by a definite number $k$ of distinct indices from the sequence $1,\, 2\,\cdot \,\cdot\, 2\rho + 1$. For this we need a \Example{33}lemma.

Let $l,\, m,\, n$ be three arbitrary indices; then
\[
[lmn]\equiv\sum^{\rho}_{\alpha=1}
    \left[\epsilon^{lmn}_{\alpha}\delta^{lmn}_{\alpha}\right]\bmod 2,
\]
or, since
\begin{align*}
\epsilon^{lmn}_{\alpha}&\equiv\epsilon^l_{\alpha} + \epsilon^m_{\alpha}+\epsilon^n_{\alpha}\bmod 2,\\
\delta^{lmn}_{\alpha}&\equiv\delta^l_{\alpha} + \delta^m_{\alpha}+\delta^n_{\alpha}\bmod 2,\\
[lmn]&\equiv\sum^{\rho}_{\alpha=1}\left[\left(\epsilon^l_{\alpha}
 + \epsilon^m_{\alpha}\Sic{20} + \epsilon^n_{\alpha}\right)
\left(\delta^l_{\alpha} + \delta^m_{\alpha} + \delta^n_{\alpha}\right)\right].
\end{align*}
This sum can be written as follows:
\begin{align*}
&\sum^{\rho}_{\alpha=1}\left[
\left(\epsilon^m_{\alpha}+\epsilon^n_{\alpha}\right)
\left(\delta^m_{\alpha}+\delta^n_{\alpha}\right) +
\left(\epsilon^n_{\alpha}+\epsilon^l_{\alpha}\right)
\left(\delta^n_{\alpha}+\delta^l_{\alpha}\right) +
\left(\epsilon^l_{\alpha}+\epsilon^m_{\alpha}\right)
\left(\delta^l_{\alpha}+\delta^m_{\alpha}\right)\right] \\
 - &\sum^{\rho}_{\alpha=1}\left[
\epsilon^l_{\alpha}\delta^l_{\alpha}\Sic{21}
+ \epsilon^m_{\alpha}\delta^m_{\alpha} +
\epsilon^n_{\alpha}\delta^n_{\alpha}\right].
\end{align*}
Hence
\[
[lmn]\equiv[mn]+[nl]+[lm]+[l]+[m]+[n]\bmod 2.
\]

\Pg{18} Let $a$ now be an index obtained by a combination of $k$ distinct indices from the sequence $1,\, 2 \dcdot 2\rho + 1$. Let two of these indices occurring in $a$ be $\kappa$, $\lambda$; then $a = \kappa \lambda a'$, where $a'$ contains two fewer indices. Now, if in the last formula we put $l = \epsilon a',\, m = \kappa,\, n = \lambda$, we have:
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right] + \left[ \kappa \lambda \right]\Sic{22}
 + \left[ \epsilon a'  \right] + \left[ \kappa \right]
 + \left[ \lambda \right].
\]
But at the same time
\[
 \left[ \epsilon \kappa \lambda \right]  \equiv
  \left[ \epsilon \kappa \right] + \left[ \epsilon \lambda \right]
 + \left[ \kappa \lambda \right] + \left[ \epsilon \right]
 + \left[ \kappa \right] + \left[ \lambda \right].
\]
Hence
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right]
 + \left[ \epsilon a' \right]
 + \left[ \epsilon \kappa \lambda \right]
 + \left[ \epsilon \kappa \right]
 + \left[ \epsilon \lambda \right] + \left[ \epsilon \right].
\]
Now in all four cases $ \epsilon \kappa \lambda $ is even if $\epsilon$ is odd, and vice versa; furthermore, $\epsilon \kappa,\, \epsilon \lambda $ are either both even or both odd. Thus
\[
 \left[ \epsilon \kappa \lambda \right]
 + \left[ \epsilon \kappa \right]
 + \left[ \epsilon \lambda \right] + \left[ \epsilon \right]  \equiv  1 \bmod 2;
\]
and hence
\[
 \left[ \epsilon a' \kappa \lambda \right]  \equiv
 \left[ \epsilon a' \kappa \right]
 + \left[ \epsilon a' \lambda \right]
 + \left[ \epsilon a' \right] + 1.
\]
If we have proved that $\left[ \epsilon a' \right]$ has the same value for all combinations $a'$ of order $k-2$, and that the same holds for all combinations $a'\kappa$, $a'\lambda$ etc. of order $k-1$, it follows from this formula that $\left[ \epsilon a \right]$ also has the same value for all combinations $a$ of order $k$; and that value is opposite to the value of $\left[\epsilon a'\right]$. Thus, when $\kappa$, $\lambda$, $\mu$, $\nu$ etc. are any distinct indices from the sequence
\[
  1,\, 2,\, \dcdot 2\rho + 1,
\]
$\left[ \epsilon \kappa \lambda \mu \right]$ has the opposite value to $\left[ \epsilon \kappa \right]$, and $\left[ \epsilon \kappa \lambda \mu \nu \right]$ has the opposite value to $\left[ \epsilon \kappa \lambda \right]$ and the same value as $\left[ \epsilon \right]$, and so on. With the help of this result, consideration of the four different cases now shows that $\epsilon a$ is an even index if $a$ is obtained by a combination of $\rho$ or $\rho + 1$ distinct primitive indices. It follows immediately that $\epsilon a$ is an even index if the number $k$ of terms of which $a$ consists is $\equiv \rho$ or $\equiv \rho +1 \bmod 4$, but an odd index if $k \equiv \rho - 1$ or $ \equiv \rho + 2 \bmod 4$. Thus the following theorem is proved:

II. \quad \emph{It is possible to choose a system of primitive indices
\[
  1,\, 2,\, 3 \dcdot 2\rho + 1
\]
and a distinguished index $\epsilon$ in such a way that $\epsilon a$ is an even index if the number of primitive indices of which a is composed is $\equiv \rho$ or $\equiv \rho + 1 \bmod 4$, but an odd index if this number is $\equiv \rho + 2$ or $\equiv \rho - 1 \bmod 4$.}

As all four cases show, the combination of all the primitive indices gives the index $0$. So every index can be represented in two \Pg{19} ways in the form $\epsilon a$: $m = \epsilon a$, and $m = \epsilon a'$. Together, $a$ and $a'$ then contain all $2\rho +1$ indices; so one combination always contains fewer than $\rho + 1$ terms and the other always more than $\rho$, one containing an even number and the other an odd number.

\Sect{1-5}{§~5}{}{§ 5 [The addition theorem]}

For $\rho = 3$ we choose a system of primitive indices
\[
  1,\, 2,\, 3 \dldot 7
\]
in the manner indicated in the preceding section, taking $\epsilon = 0$ (we denote these indices by Greek letters to distinguish them from the general ones). All $64$ indices can then be represented by the $64$ combinations $0$, $\kappa$, $\kappa \lambda$, $\kappa \lambda \mu$: the $28$ combinations $\kappa$ and $\kappa \lambda$ represent the odd indices, and the $36$ combinations $0$ and $\kappa \lambda \mu$ represent the even indices. Each index can, however, also be expressed by a higher combination; namely, if
\[
 \kappa,\, \lambda,\, \mu,\, \alpha,\, \beta,\, \gamma,\, \delta
\]
denote the indices $1,\, 2 \dcdot 7$ in any order, then:
\[
0 = \kappa \lambda \mu \alpha \beta \gamma \delta,\
  \kappa = \lambda \mu \alpha \beta \gamma \delta,\
  \kappa \lambda = \mu \alpha \beta \gamma \delta,\
  \kappa \lambda \mu = \alpha \beta \gamma \delta.
\]

Now let $u$, $u'$, $u''$ be three independent variables, let $v$, $v'$, $v''$ and $w$, $w'$, $w''$ be two constant systems of values of these variables, and let $k$, $l$, $m$ be three arbitrary indices. Then, if in the expression
\[
 \, \Theta \bigl(u+v,\, u'+v',\, u''+v'';\,
\tfrac{1}{2}\delta^{k\alpha},\, \tfrac{1}{2}\epsilon^{k\alpha}\bigr)
\, \Theta \bigl(u-v,\, u'-v',\, u''-v'';\,
\tfrac{1}{2}\delta^{l\alpha}, \tfrac{1}{2}\epsilon^{l\alpha}\bigr)
\]
we put $\alpha = 0,\, 1,\, 2 \dcdot 7$, we obtain $8$ theta functions of the second degree with characteristic $(\tfrac{1}{2}\delta^{kl}$, $\tfrac{1}{2}\epsilon^{kl})$. Another such function is
\[
 \Theta \left(u+w,\, u'+w',\, u''+w'';
  \tfrac{1}{2}\delta^{km}, \tfrac{1}{2}\epsilon^{km}\right)
 \, \Theta \left(u-w,\, u'-w',\, u''-w'';
  \tfrac{1}{2}\delta^{lm}, \tfrac{1}{2}\epsilon^{lm}\Sic{23}\right).
\]
By theorem~(\Go{\Here-th-I}{I.}), a linear homogeneous equation must hold among these $2^{\rho} + 1$ expressions:
\begin{gather*}
 f\, \Theta \left(u + w \cdots;
   \tfrac{1}{2}\delta^{km}, \tfrac{1}{2}\epsilon^{km}\right)\
 \, \Theta \left(u - w \cdots;
   \tfrac{1}{2}\delta^{lm}, \tfrac{1}{2}\epsilon^{lm}\right)   \\
  = \sum_{\alpha=0}^7 \left[ f_{\alpha}
 \, \Theta \left(u + v \cdots;
\tfrac{1}{2}\delta^{k\alpha}, \tfrac{1}{2}\epsilon^{k\alpha}\Sic{24}\right)\
 \, \Theta \left(u - v \cdots;
\tfrac{1}{2}\delta^{l\alpha}, \tfrac{1}{2}\epsilon^{l\alpha}\right) \right],
\end{gather*}
whose coefficients $f,\, f_0,\, f_1 \dcdot f_7$ are independent of $u,\, u',\, u''$. To determine them, we proceed as follows:

Let $\beta$ be any one of the indices $0,\, 1,\, 2 \dcdot 7$. We then increase the variables by the system of half-periods belonging to the index $l\beta$. If we then also multiply the resulting equation by the factor
\[
  e^{-2\eta (u_1 \dcdot)_{l\beta}\Sic{25}},
\]
formula~\FR{13-23}{(23)} gives: \Pg{20}
\begin{align*}
&i^{l\beta;\, km+l\beta;\, lm}f\, \Theta (u+w\dcdot;\, \tfrac{1}{2}\delta^{klm\beta},\, \tfrac{1}{2}\epsilon^{klm\beta})
\, \Theta (u-w\dcdot;\, \tfrac{1}{2}\delta^{m\beta},\, \tfrac{1}{2}\epsilon^{m\beta})\\
=& \sum^{7}_{\alpha=0}[i^{l\beta;\, k\alpha+l\beta;\, l\alpha}f_{\alpha}
\, \Theta (u+v\dcdot;\, \tfrac{1}{2}\delta^{kl\alpha\beta},
\tfrac{1}{2}\epsilon^{kl\alpha\beta}) \, \Theta (u-v\dcdot;\, \tfrac{1}{2}\delta^{\alpha\beta};\, \tfrac{1}{2}\epsilon^{\alpha\beta})].
\end{align*}
We now put $u=v$, $u' = v'$, $u'' = v''$; the right-hand side of this equation then becomes:
\[
\sum^{7}_{\alpha=0}[i^{l\beta;\, k\alpha+l\beta;\, l\alpha}f_{\alpha}
\, \Theta (2v,\, 2v',\, 2v'';\, \tfrac{1}{2}\delta^{kl\alpha\beta},\, \tfrac{1}{2}\epsilon^{kl\alpha\beta})
\, \Theta (0,\, 0,\, 0;\, \tfrac{1}{2}\delta^{\alpha\beta},\,
\tfrac{1}{2}\epsilon^{\alpha\beta})].
\]
But $\alpha\beta$ is an odd index unless $\alpha = \beta$; hence:
\[
\Theta (0,\, 0,\, 0;\, \tfrac{1}{2}\delta^{\alpha\beta},\, \tfrac{1}{2}\epsilon^{\alpha\beta})=
\begin{cases}
0, \text{ when }\alpha\lessgtr\beta,\\
\, \Theta (0,\, 0,\, 0;\, 0,\, 0) \text{ when }\alpha = \beta.
\end{cases}
\]
Thus, if we denote the constant
\[
\, \Theta (0,\, 0,\, 0;\, 0,\, 0)\text{ by }c_0,
\]
we obtain:
\begin{align*}
i^{l\beta;\, km+l\beta;\, lm-l\beta;\, k\beta-l\beta;\, l\beta}&f\, \Theta (v+w\dcdot;\, \tfrac{1}{2}\delta^{klm\beta},\, \tfrac{1}{2}
\epsilon^{klm\beta})\, \Theta (v-w\dcdot;\, \tfrac{1}{2}\delta^{m\beta},\, \tfrac{1}{2}\epsilon^{m\beta})\\
= &f_{\beta}c_0\, \Theta (2v,\, 2v',\,  2v'';\, \tfrac{1}{2}\delta^{kl},\, \tfrac{1}{2}\epsilon^{kl}).
\end{align*}
This determines the coefficients, and we obtain the equation:
\FA{20-26}\begin{multline*}
\tag{26}
c_0\, \Theta (2v\dcdot;\tfrac{1}{2}\delta^{kl},\tfrac{1}{2}\epsilon^{kl})
\, \Theta (u+w\dcdot;\tfrac{1}{2}\delta^{km},\tfrac{1}{2}\epsilon^{km})
\, \Theta (u-w\dcdot;\tfrac{1}{2}\delta^{lm},\tfrac{1}{2}\epsilon^{lm})
 \\
= \sum^{7}_{\alpha=0}[i^{[k\alpha,l\alpha,m\alpha]}
\, \Theta (v+w\dcdot;\tfrac{1}{2}\delta^{klm\alpha},\tfrac{1}{2}\epsilon^{klm\alpha})
\, \Theta (v-w\dcdot;\tfrac{1}{2}\delta^{m\alpha},\tfrac{1}{2}\epsilon^{m\alpha})\\
×
\, \Theta (u+v\dcdot;\tfrac{1}{2}\delta^{k\alpha},\tfrac{1}{2}\epsilon^{k\alpha})
\, \Theta (u-v\dcdot;\tfrac{1}{2}\delta^{l\alpha},\tfrac{1}{2}\epsilon^{l\alpha})],
\end{multline*}
where
\[
[k,\, l,\, m] = l;\, km + l;\, lm - l;\, k-l;\, l.
\]
Now, by \FR{13-24}{(24)}:
\begin{align*}
l;\, km &= \sum\ [ - \epsilon^{l}\delta^{km} + \epsilon^{klm}(\delta^l + \delta^{km} - \delta^{klm})],\\
l;\, lm &= \sum\ [ - \epsilon^{l}\delta^{lm} + \epsilon^{m}(\delta^l + \delta^{lm} - \delta^{m})],\\
l;\, k  &= \sum\ [ - \epsilon^{l}\delta^{k} + \epsilon^{kl}(\delta^l + \delta^{k} - \delta^{kl})],\\
l;\, l  &= \sum\ [ - \epsilon^{l}\delta^{l}].
\end{align*}
It follows that:
\FA{20-27}\begin{align*}
\tag{27}
[k,\, l,\, m] &= \sum[\epsilon^{l} ( - \delta^{km} - \delta^{lm} + \delta^{k} + \delta^{l}) +
\epsilon^{klm}( \delta^{l} +  \delta^{km} -  \delta^{klm})\\
& \qquad \qquad + \epsilon^{m}( \delta^{l} +  \delta^{lm} -  \delta^{m}) - \epsilon^{kl}( \delta^{l} +  \delta^{k} - \delta^{kl})].
\end{align*}
In this expression every $\epsilon$ is multiplied by an even number. Since we need consider $[k,\, l,\, m]$ only modulo $4$, we can replace $\epsilon^{l},\, \epsilon^{klm},\, \epsilon^{m},\, \epsilon^{kl}$ by other values congruent to them modulo $2$. \Pg{21}

We think of the three indices $k, l, m$ as represented by combinations of distinct primitive indices:
\FA{21-28}\[
\tag{28}
 k = \kappa_1\kappa_2 \dcdot, \quad l = \lambda_1\lambda_2\dcdot, \quad m
 = \mu_1\mu_2\dcdot,
\]
and, since this can be done in two ways, we always choose the representation consisting of an even number of terms. Let $n$ be the collection of primitive indices contained in all three expressions for $k$, $l$, $m$ at once. We can then put:
\[
k = nk',\, \quad l = nl',\, \quad m = nm';
\]
and there is now no primitive index contained in $k'$, $l'$, $m'$ at once. Let $p$ further be the collection of indices contained in both $l'$ and $m'$, $q$ of those occurring in both $m'$ and $k'$, and $r$ of those occurring in both $k'$ and $l'$. On setting these apart, each of the three expressions \FR{21-28}{(28)} splits into four parts:
\FA{21-29}\[
\tag{29}
k = nqrs, \quad l = nrpt, \quad m = npqu.
\]
Then $n$, $p$, $q$, $r$, $s$, $t$, $u$ are seven distinct collections, such that a primitive index occurring in one of them is not contained in any of the others. If we now compose the indices $k$, $l$, $m$, we obtain:
\FA{21-30}\[
\tag{30}
lm = qrtu, \quad mk = rpus, \quad kl = pqst, \quad klm = nstu.
\]
These indices are thus likewise represented as combinations of distinct primitive indices. Since an even number of terms has dropped out each time, these representations must again each consist of an even number of terms. We now introduce the following definition:

Let $k$ be an arbitrary index. We represent it by an even number of distinct primitive indices (which can be done in only one way), and denote by $\sigma^k$ the sum:
\[
\sigma^k = \epsilon^{\kappa_1}+\epsilon^{\kappa_2}\Sic{26}+ \text{ etc.,}
\]
taken over all the indices $\kappa_1$, $\kappa_2$, etc. contained in the expression for $k$. Now, since obviously $\sigma^k\equiv\epsilon^k \bmod 2$, we can re\Example{59}place the quantities $\epsilon$ in expression \FR{20-27}{(27)} by these $\sigma$. On collecting the terms that are multiplied by the same quantity $\delta$, we then obtain:
\FA{21-31}\begin{gather*}
\tag{31}
[k, l, m] \equiv \sum [ -\delta^k(\sigma^{kl} - \sigma^l) - \delta^l (\sigma^{kl}
 - \sigma^l - \sigma^{klm} - \sigma^m) - \delta^m \sigma^m \\
 +\,  \delta^{lm} (\sigma^m - \sigma^l) + \delta^{km} (\sigma^{klm} - \sigma^l)
 + \delta^{kl} \sigma^{kl} -\delta^{klm} \sigma^{klm} ] \bmod 4.
\end{gather*}
Now, since the primitive indices contained in $l$ split into four groups $n$, $r$, $p$, $t$, the sum taken over these indices splits \Pg{22} into four partial sums corresponding to these groups: \textit{N, R, P, T}. Thus
\begin{align*}
  \sigma^{kl} = P + Q + S + T,\\
  \sigma^l = N + R + P + T.
\end{align*}
Consequently
\[
  \sigma^{kl} - \sigma^l  = Q + S - N - R.
\]
But since
\[
  Q + S + N + R = \sigma^k,
\]
it follows that:
\[
  \sigma^{kl} - \sigma^l =  \sigma^k - 2(N + R).
\]
Now
\[
  N + R  \equiv  \epsilon^n + \epsilon^r  \equiv  \epsilon^{nr} \bmod 2,
\]
and hence we obtain:
\[
 \sigma^{kl}- \sigma^l  \equiv  \sigma^k + 2\epsilon^{nr} \bmod 4.
\]
In the same way we find:
\begin{align*}
 \sigma^{kl} - \sigma^l - \sigma^{klm} - \sigma^m
               & \equiv \sigma^l + 2\epsilon^{rptu}\Sic{27} \bmod 4, \\
 \sigma^m - \sigma^l
               & \equiv  \sigma^{lm} + 2\epsilon^{rt} \bmod 4,\\
 \sigma^{klm} - \sigma^l
               & \equiv  \sigma^{km} + 2\epsilon^{rp} \bmod 4.
\end{align*}
If we substitute these four expressions into equation~\FR{21-31}{(31)}, the expression on the right splits into two parts:
\FA{22-32}\[
\tag{32}
    \left[ k, l, m \right]
 \equiv \left[ (k, l, m) \right] + 2(k, l, m) \bmod 4,
\]
of which the first is
\[
 \left[ (k, l, m) \right] = \sum\left[
 -\delta^k \sigma^k - \delta^l \sigma^l - \delta^m \sigma^m
 + \delta^{lm} \sigma^{lm} + \delta^{mk} \sigma^{mk}
 + \delta^{kl} \sigma^{kl} - \delta^{klm} \sigma^{klm} \right]
\]
while
\[
 (k, l, m) = \sum \left[
 \epsilon^{nr} \delta^{k} + \epsilon^{rptu} \delta^{l}
+\epsilon^{rt} \delta^{lm} + \epsilon^{rp} \delta^{km} \right].
\]
In the first expression we introduce the notation:
\FA{22-33}\[
\tag{33}
  \sum\left[ \delta^k \sigma^k\right] = (k).
\]
Then
\FA{22-34}\[
\tag{34}
 \left[( k, l, m )\right] = -(k) - (l) - (m)
                           + (lm) + (mk) + (kl) -(klm).
\]

We need consider the second expression only modulo $2$. We can therefore replace $\delta^{km}$ by $\delta^k + \delta^m$ and $\delta^{lm}$ by $\delta^l + \delta^m$. We thus obtain:
\[
 (k, l, m)  \equiv  \sum\left[
   (\epsilon^{nr} + \epsilon^{rp})\delta^k
 + (\epsilon^{rptu} + \epsilon^{rt})\delta^l
 + (\epsilon^{rt} + \epsilon^{rp})\delta^m \right] \bmod 2.
\]
Now
\[
\epsilon^{nr} + \epsilon^{rp} \equiv \epsilon^{np}, \quad
\epsilon^{rptu} +\epsilon^{rt} \equiv \epsilon^{pu}, \quad
\epsilon^{rt} + \epsilon^{rp} \equiv \epsilon^{pt} \bmod 2.
\]
Consequently:
\[
 (k, l, m)  \equiv  \sum\left[
   \epsilon^{np}\delta^k
 + \epsilon^{pu}\delta^l
 + \epsilon^{pt}\delta^m \right] \bmod 2.
\]
\Pg{23} We now put
\[
np = K, \quad nq = L, \quad nr = M.
\]
Then $K$ denotes the \Example{28}greatest common divisor of the expressions for $l$ and $m$, $L$ that for $m$ and $k$, and $M$ that for $k$ and $l$. Then
\[
pu = Lm, \quad pt = lM;
\]
hence
\[
(k,\, l,\, m) \equiv \sum [\epsilon^K \delta^k  + \epsilon^{Lm}\delta^l +
\epsilon^{Ml}\delta^m] \bmod 2.
\]

Here too we introduce an abbreviated notation, which will be retained in what follows. Let $a$, $b$ be two arbitrary indices; we then put:
\FA{23-35}\[
\tag{35}
\sum[\epsilon^a \delta^b]\equiv a\mid b \bmod 2.
\]
This symbol is therefore defined only modulo $2$. Accordingly:
\FA{23-36}\[
\tag{36}
(k,\,l,\,m)\equiv K\mid k + Lm \mid l + Ml \mid m \bmod 2.
\]
We have thus found:
\FA{23-37}\[
\tag{37}
i^{[k\alpha,\, l\alpha,\, m\alpha]}
= \frac{i^{-(k\alpha)}i^{-(l\alpha)}i^{-(m\alpha)}i^{-(klm\alpha)}}
{i^{-(kl)}i^{-(km)}i^{-(lm)}} (-1)^{(k\alpha,\, l\alpha,\, m\alpha)}\Sic{28}.
\]
We introduce this expression into equation~\FR{20-26}{(26)}, but first make the following definition: Let $a$ be an arbitrary index; we then denote by $\Theta (u,\, u',\, u'')_{a}$ the function
\[
i^{-(a)} \, \Theta (u,\, u',\, u'',\, \tfrac{1}{2}\delta^{a},\, \tfrac{1}{2}\epsilon^{a}) = \Theta (u,\, u',\, u'')_{a}.
\]
Then this equation takes the following form:
\FA{23-39}\begin{gather*}
\tag{39}
c_0\, \Theta (2v\dcdot)_{kl}\, \Theta (u+w\dcdot)_{km} \, \Theta (u-w\dcdot)_{lm}\\
 =\sum_{\alpha=0}^7[(-1)^{(k\alpha,l\alpha,m\alpha)}\Sic{29}\, \Theta (v+w\dcdot)_{klm\alpha}
\, \Theta (v-w\dcdot)_{m\alpha} \, \Theta (u+v\dcdot)_{k\alpha}\, \Theta (u-v\dcdot)_{l\alpha}].
\end{gather*}
This is the addition theorem for theta functions in a very general form. To determine the sign $(-1)^{(k\alpha,l\alpha,m\alpha)}\Sic{30}$ for any particular choice of the indices $k$, $l$, $m$, one proceeds as follows: One expresses $k\alpha$, $l\alpha$, $m\alpha$ in terms of the primitive indices, choosing in each case the one of the two representations that contains an even number of terms. One then picks out the greatest common divisors of these representations: $K$ of $l\alpha$ and $m\alpha$, $L$ of $m\alpha$ and $k\alpha$, and $M$ of $k\alpha$ and $l\alpha$; then
\FA{23-40}\[
\tag{40}
(-1)^{(k\alpha, l\alpha, m\alpha)}\Sic{31} =
(-1)^{K \mid k\alpha+Lm\alpha \mid l\alpha+Ml\alpha \mid m\alpha}.
\]

From the definition of the symbol $a\mid b$ (eq. \FR{23-35}{(35)}) it follows:\\ Since
\[
\epsilon^{b} + \epsilon^{c}\equiv \epsilon^{bc} \bmod 2,
\]
we have \Pg{24}
\FA{24-41}\[
\tag{41}
bc \mid a \equiv  b \mid a + c \mid a.
\]
Furthermore, since
\[
\delta^b + \delta^c \equiv \delta^{bc} \bmod 2,
\]
we have
\FA{24-42}\[
\tag{42}
a \mid bc \equiv a \mid b + a \mid c.
\]
Finally, $a \mid a \equiv 0$ or $1$ according as $a$ is an even or an odd index. From properties \FR{24-41}{(41)} and \FR{24-42}{(42)} it follows that:
\begin{align*}
ab \mid ab           &\equiv           ab \mid a +           ab \mid b,\\
ab \mid a\phantom{b} &\equiv \phantom{b}a \mid a + \phantom{a}b \mid a,\\
ab \mid b\phantom{a} &\equiv \phantom{b}a \mid b\, + \phantom{a}b \mid b.
\end{align*}
Hence:
\[
ab \mid ab + a \mid a + b \mid b \equiv a \mid b + b \mid a.
\]
It follows that
\[
a \mid b \equiv  b \mid a
\]
if all or only one of the three indices $a, b, ab$ are even, whereas
\[
a \mid b \equiv 1 + b \mid a,
\]
if only two or none of the indices $a, b, ab$ are even. These congruences also show that $(-1)^{(k\alpha, l\alpha, m\alpha)}$ must ultimately resolve into a product of the signs
\[
(-1)^{\kappa \mid \lambda},\]
where $\kappa$ and $\lambda$ are indices from the sequence $1,\, 2 \dcdot 2\rho + 1$. Since $\kappa$, $\lambda$, and $\kappa\lambda$ are odd indices, these satisfy the conditions:
\FA{24-43}\begin{align*}
\tag{43}
(-1)^{\kappa \mid \kappa} &= -1,\\
\FArow{24-44}\tag{44}
(-1)^{\kappa \mid \lambda} &= -(-1)^{\lambda \mid \kappa}\quad (\kappa \lessgtr \lambda).
\end{align*}
Because of this property, these signs serve essentially to turn \Example{5}alternating functions of several indices into \Example{60}symmetric ones.

\Sect{1-6}{§~6}{}{§ 6 [The zero values of the even functions and the initial terms of the odd ones]}

Let $a$ be any even index. We denote by $c_a$ the value taken by the function $\Theta (u,\, u',\, u'')_a$ when the three variables are set equal to zero. Thus there are $36$ constants $c_a$: the one already defined, $c_0$, and the 35 $c_{\kappa\lambda\mu}$. We put
\FA{24-45}\[
\tag{45}
\frac{c_{\kappa\lambda\mu}}{c_0} = e_{\kappa\lambda\mu}.
\]

Now let $a$ be an odd index. Then the \Example{45}expansion of the function $\Theta (u,\, u'$, $u'')_a$ in ascending \Example{20}dimensions of the variables begins with a linear function:
\FA{24-46}\[
\tag{46}
u_a = A_a u + B_a u' + C_a u''.
\]
\Pg{25} There are $28$ odd indices, the $7$ primitive indices $\kappa$ and the $21$ composite indices $\kappa\lambda$; hence we also have $28$ such linear functions $u_\kappa$ and $u_{\kappa\lambda}$. We must now establish the relations among these constants $e_{\kappa\lambda\mu}$; $A_\kappa$, $B_\kappa$, $C_\kappa$; $A_{\kappa\lambda}$, $B_{\kappa\lambda}$, $C_{\kappa\lambda}$. This will yield a representation of these quantities in terms of a number of parameters independent of one another.

In equation~\FR{23-39}{(39)} we set the six constants $v$, $v'$, $v''$, $w$, $w'$, $w'' = 0$; if we then denote the function $\Theta (u,\, u',\, u'')_m$ briefly by $\Theta _m$, we obtain:
\FA{25-47}\[
\tag{47}
c_0c_{kl}\, \Theta _{km}\, \Theta _{lm} =
\sum_{\alpha=0}^{7}[(-1)^{(k\alpha,l\alpha,m\alpha)}c_{klm\alpha}c_{m\alpha}\, \Theta _{k\alpha}\, \Theta _{l\alpha}].
\]
If we now also put $u,\, u',\, u'' = 0$, we obtain the equation between the parameters:
\FA{25-48}\[
c_0c_{kl}c_{km}c_{lm} =
\sum_{\alpha=0}^{7}[(-1)^{(k\alpha,l\alpha,m\alpha)}c_{k\alpha}c_{l\alpha}c_{m\alpha}c_{klm\alpha}].
\tag{48}\]
In the first of these equations we now put:
\[
k = \lambda\mu, \quad l = 0, \quad m = \kappa\mu,
\]
where $\kappa$, $\lambda$, $\mu$ denote three distinct primitive indices. Then $kl$ is an odd index; the left-hand side of equation~\FR{25-47}{(47)} therefore vanishes, and we obtain:
\[
\sum_{\alpha=0}^{7}[(-1)^{(\lambda\mu\alpha,\alpha,\kappa\mu\alpha)}c_{\kappa\lambda\alpha}
c_{\kappa\mu\alpha}\, \Theta _{\lambda\mu\alpha}\, \Theta _{\alpha}\Sic{32}] =0.
\]
The terms of the sum corresponding to the indices $0,\, \kappa$, $\lambda,\, \mu$ also vanish. Thus the sum is to be taken over the 4 indices in the sequence $1,\, 2 \dcdot 7$ that are distinct from $\kappa,\, \lambda,\, \mu$. Let these be $\alpha,\, \beta,\, \gamma,\, \delta$. To determine $K,\, L,\, M$, we must now replace $\lambda\mu\alpha$ by $\kappa\beta\gamma\delta$, $\alpha$ by $\kappa\lambda\mu\beta\gamma\delta$, and $\kappa\mu\alpha$ by $\lambda\beta\gamma\delta$. The common divisor of $\kappa\lambda\mu\beta\gamma\delta$ and $\lambda\beta\gamma\delta$ is $\lambda\beta\gamma\delta$, the common divisor of $\lambda\beta\gamma\delta$ and $\kappa\beta\gamma\delta$ is $\beta\gamma\delta$, and that of $\kappa\beta\gamma\delta$ and $\kappa\lambda\mu\beta\gamma\delta$ is $\kappa\beta\gamma\delta$. We thus obtain:
\[
K = \lambda\beta\gamma\delta = \kappa\mu\alpha, \quad L = \beta\gamma\delta =
 \kappa\lambda\mu\alpha, \quad M = \kappa\beta\gamma\delta = \lambda\mu\alpha.
\]
Hence
\begin{align*}
(\lambda\mu\alpha, \alpha, \kappa\mu\alpha) &\equiv K \mid \lambda\mu\alpha +
 L\kappa\mu\alpha \mid \alpha + M\alpha \mid \kappa\mu\alpha\\
&\equiv \kappa\mu\alpha \mid \lambda\mu\alpha + \lambda \mid \alpha +
\lambda\mu \mid \kappa\mu\alpha.
\end{align*}

Now
\[
\lambda\mu \mid \kappa\mu\alpha \equiv 1 + \kappa\mu\alpha \mid \lambda\mu,
\]
since one of the three indices $\kappa\mu\alpha$, $\lambda\mu$, $\kappa\lambda\alpha$ is odd; furthermore:
\[
\kappa\mu\alpha \mid \lambda\mu + \kappa\mu\alpha \mid \lambda\mu\alpha
\equiv \kappa\mu\alpha \mid \alpha,
\]
\Pg{26} and
\[
\kappa\mu\alpha \mid\alpha + \lambda \mid \alpha \equiv \kappa\lambda \mu\alpha \mid\alpha.
\]
Hence
\[
 (\lambda\mu\alpha, \alpha, \kappa\mu\alpha)
    \equiv 1 + \kappa\lambda\mu\alpha \mid\alpha.
\]
We thus obtain:
\FA{26-49}\[
\tag{49}
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 c_{\kappa\lambda\alpha} c_{\kappa\mu\alpha}
 \, \Theta _{\lambda\mu\alpha} \, \Theta _{\alpha} \right] = 0.
\]
If we expand the product $\Theta_{\lambda\mu\alpha} \Theta_{\alpha}$ in ascending dimensions of the variables, its \Example{7}initial term is $c_{\lambda\mu\alpha} u_{\alpha}$; hence the following equation must hold among the four linear functions $u_{\alpha},\, u_{\beta},\, u_{\gamma},\, u_{\delta}$:
\[
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 c_{\kappa\lambda\alpha} c_{\kappa\mu\alpha}
 c_{\lambda\mu\alpha} u_{\alpha} \right] = 0.
\]
We multiply this equation by $\dfrac{e_{\kappa\lambda\mu}}{c_0^3}$; we then obtain:
\[
 \sum_{\alpha, \beta, \gamma, \delta} \left[
 (-1)^{\kappa\lambda\mu\alpha \mid\alpha}
 e_{\kappa\lambda\alpha} e_{\kappa\mu\alpha}
 e_{\lambda\mu\alpha} e_{\kappa\lambda\mu} u_{\alpha} \right] = 0.
\]
Now $e_{\kappa\lambda\alpha} e_{\kappa\mu\alpha} e_{\lambda\mu\alpha} e_{\kappa\lambda\mu}$ is an expression symmetric in the indices $\kappa$, $\lambda$, $\mu$, $\alpha$, which we can therefore denote by $ E_{\beta \gamma \delta}$. Furthermore, $\kappa \lambda \mu \alpha = \beta \gamma \delta,\ \kappa \lambda \mu \beta = \gamma \delta \alpha$ etc.; thus
\begin{align*}
  &(-1)^{\beta\gamma\delta \mid\alpha} E_{\beta\gamma\delta} u_{\alpha}
 +(-1)^{\gamma\delta\alpha \mid\beta} E_{\gamma\delta\alpha} u_{\beta}
\\
 +&(-1)^{\delta\alpha\beta \mid\gamma} E_{\delta\alpha\beta} u_{\gamma}
 +(-1)^{\alpha\beta\gamma \mid\delta} E_{\alpha\beta\gamma} u_{\delta}  = 0.
\end{align*}
This equation holds for arbitrary values of $u$, $u'$, $u''$. We choose these so that $u_{\gamma}$ and $u_{\delta}$ vanish; then:
\[
u_{\alpha} : u_{\beta} =
\begin{vmatrix}
  A_{\alpha} & B_{\alpha} & C_{\alpha}  \\
  A_{\gamma} & B_{\gamma} & C_{\gamma}  \\
  A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
:
\begin{vmatrix}
  A_{\beta}  & B_{\beta}  & C_{\beta}   \\
  A_{\gamma} & B_{\gamma} & C_{\gamma}  \\
  A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}.
\]
Now
\begin{align*}
 &(-1)^{\beta\gamma\delta \mid\alpha}
  = (-1)^{\beta \mid\alpha} (-1)^{\gamma\delta \mid\alpha}
  = \phantom{-} (-1)^{\beta \mid\alpha} (-1)^{\alpha \mid\gamma\delta},  \\
 &(-1)^{\gamma\delta\alpha \mid\beta}
  = (-1)^{\alpha \mid\beta} (-1)^{\gamma\delta \mid\beta}
 = -(-1)^{\beta \mid\alpha} (-1)^{\beta \mid\gamma\delta}.
\end{align*}
Consequently we obtain:
\[
 E_{\alpha\gamma\delta} : E_{\beta\gamma\delta}
 = (-1)^{\alpha \mid \gamma\delta}
\begin{vmatrix}
   A_{\alpha} & B_{\alpha} & C_{\alpha}   \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
 : (-1)^{\beta \mid \gamma\delta}
\begin{vmatrix}
   A_{\beta}  & B_{\beta}  & C_{\beta}    \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}.
\]

We now put:
\FA{26-50}\[
\tag{50}
 (-1)^{\alpha \mid \gamma\delta + \gamma \mid \delta}
\begin{vmatrix}
   A_{\alpha} & B_{\alpha} & C_{\alpha}   \\
   A_{\gamma} & B_{\gamma} & C_{\gamma}   \\
   A_{\delta} & B_{\delta} & C_{\delta}
\end{vmatrix}
 = F_{\alpha \gamma \delta}.
\]
\Pg{27} This expression is symmetric in the three indices $\alpha$, $\gamma$, $\delta$; for the sign prefixed to the \Example{17}determinant changes to its opposite when any two of the indices $\alpha$, $\gamma$, $\delta$ are interchanged. It then follows that:
\[
  \frac{E_{\alpha \gamma \delta}}{F_{\alpha \gamma \delta}} =
   \frac{E_{\beta \gamma \delta}}{F_{\beta \gamma \delta}}.
\]
It is clear from this that the quotient is a quantity $r$ independent of any interchange of the indices. Hence we obtain:
\FA{27-51}\[
\tag{51}
  e_{\alpha \beta \gamma}  e_{\beta \gamma \delta}  e_{\gamma \delta
  \alpha}  e_{\delta \alpha \beta} = r F_{\kappa \lambda \mu}.
\]

This gives a system of $35$ equations from which the quantities $e$ can be determined. For this purpose we introduce a series of notations:
\FA{27-52}\[
\tag{52}
  \Pi (F_{\kappa \lambda \alpha}) = F_{\kappa \lambda}, \quad
  \Pi (F_{\kappa \alpha \beta}) = F_{\kappa}, \quad
  \Pi (F_{\alpha \beta \gamma}) = F.
\]
The first product is to be taken over all $5$ three-term indices containing $\kappa$ and $\lambda$, the second over all $15$ containing $\kappa$, and the last over all $35$ without exception. In the same way we define:
\FA{27-53}\[
\tag{53}
  \Pi (e_{\kappa \lambda \alpha}) = e_{\kappa \lambda}, \quad
  \Pi (e_{\kappa \alpha \beta}) = e_{\kappa}, \quad
  \Pi (e_{\alpha \beta \gamma}) = e.
\]

Substituting into formulas~\FR{27-52}{(52)} the values of the quantities $F_{\kappa \lambda \mu}$ given by \FR{27-51}{(51)}, we obtain:
\FA{27-54}\[
\tag{54}
 r^5 F_{\kappa \lambda} = \frac{e^2 e^2_{\kappa
 \lambda}}{e^2_\kappa e^2_\lambda}, \quad
 r^{15} F_{\kappa} = \frac{e^3}{e^3_\kappa}, \quad
 r^{35} F = e^4.
\]

Furthermore, as is easy to see:
\FA{27-55}\[
\tag{55}
\frac{e  e_{\kappa \lambda}  e_{\kappa \mu}  e_{\lambda
    \mu}}{e_\kappa  e_\lambda  e_\mu  e_{\kappa \lambda
    \mu}} = e_{\alpha \beta \gamma}  e_{\beta \gamma \delta}
    e_{\gamma \delta \alpha}  e_{\delta \alpha \beta}.
\]
Consequently
\FA{27-56}\[
\tag{56}
   e_{\kappa \lambda \mu} = \frac{e  e_{\kappa \lambda}
    e_{\kappa \mu}  e_{\lambda \mu}}{r  e_\kappa
    e_\lambda  e_\mu  F_{\kappa \lambda \mu}}.
\]
Formulas~\FR{27-54}{(54)} determine $e$, $e_\kappa$, $e_{\kappa \lambda}$, and \FR{27-56}{(56)} then determines $e_{\kappa \lambda \mu}$.

\Sect{1-7}{§~7}{}{§ 7 [Further relations among the moduli]}

To obtain further relations among the \Example{44}moduli, we put in equation~\FR{25-48}{(48)}:
\[
  k = \kappa \lambda, \quad l = \mu \nu, \quad m =
  \kappa \mu \rho,
\]
where $\kappa,\, \lambda,\, \mu,\, \nu,\, \rho$ denote five numbers from the sequence $1,\, 2 \dldot7$. Under this assumption the equation becomes:
\[
c_0  c_{\kappa \lambda \mu \nu}  c_{\rho \lambda \mu}
c_{\rho \kappa \nu} = \sum_{\alpha = 0}^7 \left[
  (-1)^{(\kappa \lambda \alpha, \mu \nu \alpha, \kappa \mu
    \rho \alpha)} c_{\kappa \lambda \alpha}  c_{\mu \nu \alpha}
   c_{\rho \kappa \mu \alpha}  c_{\rho \lambda \nu \alpha}
\right].
\]
\Pg{28} Here all the terms corresponding to $ \alpha = 0,\, \kappa,\, \lambda,\, \mu,\, \nu,\, \rho $ vanish; only the two terms corresponding to the two remaining primitive indices are left, which we denote by $\alpha$ and $\beta$. Then
\[
(\kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha) = (\mu\nu\rho\beta,\
 \kappa\lambda\rho\beta,\, \kappa\mu\rho\alpha).
\]
Here we obtain:
\begin{align*}
K = \kappa\rho, \quad L\phantom{m} &= \mu\rho, \quad \, M\phantom{l} = \beta\rho,\\
 Lm &= \kappa\alpha, \quad Ml = \beta\rho\mu\nu\alpha = \kappa\lambda.
\end{align*}
Hence
\[
(\kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha)
= \kappa\rho \mid\kappa\lambda\alpha + \kappa\alpha \mid\mu\nu\alpha
+ \kappa\lambda \mid\kappa\mu\rho\alpha.
\]
For $\kappa\rho \mid\kappa\lambda\alpha$ we can substitute:
\[
1 + \kappa\lambda\alpha \mid \kappa\rho,
\]
for $\kappa\lambda \mid \kappa\mu\rho\alpha$:
\[
\kappa\lambda \mid \alpha\mu + \kappa\lambda \mid \kappa\rho,
\]
and hence for $\kappa\rho \mid\kappa\lambda\alpha + \kappa\lambda \mid\kappa\mu\rho\alpha$:
\[
1 + \kappa\lambda \mid\alpha\mu + \alpha \mid \kappa\rho.
\]
Furthermore,
\[
\kappa\alpha \mid \mu\nu\alpha
\equiv \kappa\alpha \mid \alpha\mu + \kappa\alpha \mid \nu;
\]
consequently
\[
( \kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha ) \equiv 1
+ \alpha\lambda \mid\alpha\mu + \kappa\alpha \mid\nu + \alpha \mid\kappa\rho.
\]
Now
\begin{align*}
1 + \alpha\lambda \mid\alpha\mu
&\equiv \alpha\lambda \mid\lambda\mu \equiv \lambda \mid\lambda\mu + \alpha \mid\lambda\mu,\\
\kappa\alpha \mid\nu &\equiv \kappa \mid\nu + \alpha \mid\nu.
\end{align*}
Consequently
\[
1 + \alpha\lambda \mid\alpha\mu + \kappa\alpha \mid\nu
  + \alpha \mid\kappa\rho \equiv \lambda \mid\lambda\mu
  + \kappa \mid\nu + \alpha \mid\kappa\lambda\mu\nu\rho. \]
But
\[ \kappa\lambda\mu\nu\rho = \alpha\beta; \]
hence:
\begin{align*}
( \kappa\lambda\alpha,\, \mu\nu\alpha,\, \kappa\mu\rho\alpha )
&\equiv \lambda \mid\lambda\mu + \kappa \mid\nu + \alpha \mid\alpha\beta \\
    &\equiv \alpha \mid\beta + \kappa \mid\nu + \lambda \mid\mu.
\end{align*}
The other sign $(\kappa\lambda\beta,\, \mu\nu\beta,\, \kappa\mu\rho\beta)$ is obtained from this one by interchanging $\alpha$ and $\beta$. Now, since $(-1)^{\alpha \mid \beta} = -(-1)^{\beta \mid \alpha}$, it follows that:
\[
c_0 c_{\rho\alpha\beta} c_{\rho\kappa\nu} c_{\rho\lambda\mu}
= (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(c_{\alpha\kappa\lambda} c_{\alpha\mu\nu} c_{\beta\kappa\mu} c_{\beta\lambda\nu}
- c_{\beta\kappa\lambda} c_{\beta\mu\nu} c_{\alpha\kappa\mu} c_{\alpha\lambda\nu}),
\]
hence:
\FA{28-57}\[
\tag{57}
e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}
= (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(e_{\alpha\kappa\lambda} e_{\alpha\mu\nu} e_{\beta\kappa\mu} e_{\beta\lambda\nu}
- e_{\beta\kappa\lambda} e_{\beta\mu\nu} e_{\alpha\kappa\mu} e_{\alpha\lambda\nu}).
\]

Now
\begin{align*}
rF_{\alpha\kappa\lambda} &= e_{\rho\beta\mu} e_{\rho\beta\nu} e_{\rho\mu\nu} e_{\beta\mu\nu}, \\
rF_{\alpha\mu\nu} &= e_{\rho\beta\kappa} e_{\rho\beta\lambda} e_{\rho\kappa\lambda} e_{\beta\kappa\lambda}, \\
rF_{\beta\kappa\mu} &= e_{\rho\alpha\lambda} e_{\rho\alpha\nu} e_{\rho\lambda\nu} e_{\alpha\lambda\nu}, \\
rF_{\beta\lambda\nu} &= e_{\rho\alpha\kappa} e_{\rho\alpha\mu} e_{\rho\kappa\mu} e_{\alpha\kappa\mu}.
\end{align*}
\Pg{29} These four expressions contain all the quantities included in the product $e_{\rho}$, except for $e_{\rho\alpha\beta}$, $e_{\rho\kappa\nu}$, $e_{\rho\lambda\mu}$. Accordingly,
\begin{align*}
&r^4 F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu}
 =
e_{\rho}\ \frac{e_{\beta\kappa\lambda} e_{\beta\mu\nu} e_{\alpha\kappa\mu} e_{\alpha\lambda\nu}}
{e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}},\\
&r^4 F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu}
 =
e_{\rho}\ \frac{e_{\alpha\kappa\lambda} e_{\alpha\mu\nu} e_{\beta\kappa\mu} e_{\beta\lambda\nu}}
{e_{\rho\alpha\beta} e_{\rho\kappa\nu} e_{\rho\lambda\mu}}.
\end{align*}
By virtue of these two formulas, equation~\FR{28-57}{(57)} becomes:
\FA{29-58}\[
\tag{58}
\frac{- e_{\rho}}{r^4} =
(F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu} -
F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu})
(-1)^{\alpha \mid \beta+\kappa \mid \nu+\lambda \mid \mu}.
\]
If we substitute for $F_{\alpha\kappa\lambda},\, F_{\alpha\mu\nu}$ etc. the values of these quantities given in equation~\FR{26-50}{(50)}, the expression on the right becomes an integral rational function of the systems of values $A_{\alpha},\, B_{\alpha},\, C_{\alpha};\ A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$. Regarded as a function of one of these systems of values, it is a homogeneous integral function of the second degree, which vanishes when $A_{\alpha},\, B_{\alpha},\, C_{\alpha}$ is set equal to any one of the $5$ other systems: $A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$. The expression must therefore be representable in the form:
\FA{29-59}\[
\tag{59}
\epsilon
\begin{vmatrix}
  A^2_{\alpha} &B^2_{\alpha} &C^2_{\alpha} &B_{\alpha}C_{\alpha}
   & C_{\alpha}A_{\alpha} &A_{\alpha}B_{\alpha}      \\
  A^2_{\beta} &B^2_{\beta} &C^2_{\beta} &B_{\beta}C_{\beta}
   & C_{\beta}A_{\beta} &A_{\beta}B_{\beta}          \\
  A^2_{\kappa} &B^2_{\kappa} &C^2_{\kappa} &B_{\kappa}C_{\kappa}
   & C_{\kappa}A_{\kappa} &A_{\kappa}B_{\kappa}      \\
  A^2_{\lambda} &B^2_{\lambda} &C^2_{\lambda} &B_{\lambda}C_{\lambda}
   & C_{\lambda}A_{\lambda} &A_{\lambda}B_{\lambda}  \\
  A^2_{\mu} &B^2_{\mu} &C^2_{\mu} &B_{\mu}C_{\mu}
   & C_{\mu}A_{\mu} &A_{\mu}B_{\mu}                  \\
  A^2_{\nu} &B^2_{\nu} &C^2_{\nu} &B_{\nu}C_{\nu}
   & C_{\nu}A_{\nu} &A_{\nu}B_{\nu}
\end{vmatrix},
\]
where $\epsilon$ denotes a factor that is plainly independent not only of $A_{\alpha},\, B_{\alpha},\, C_{\alpha}$ but also of $A_{\beta},\, B_{\beta},\, C_{\beta}\dcdot A_{\nu},\, B_{\nu},\, C_{\nu}$. Comparing the \Example{18}diagonal term in this determinant with the corresponding term in the original expression shows that
\FA{29-60}\[
\tag{60}
\epsilon = (-1)^
{\alpha \mid \beta\kappa\lambda\mu\nu+
\beta \mid \kappa\lambda\mu\nu+
\kappa \mid \lambda\mu\nu+
\lambda \mid \mu\nu+
\mu \mid \nu}.
\]
This sign changes to its opposite when any two of the indices $\alpha,\, \beta,\, \kappa,\, \lambda,\, \mu,\, \nu$ are interchanged. It follows that expression~\FR{29-59}{(59)} is a symmetric function of these $6$ indices, which we can therefore denote by $G_{\rho}$, where $\rho$ denotes the single remaining primitive index. We thus obtain:
\FA{29-61}\[
\tag{61}
\begin{split}
(-1)^{\alpha \mid \beta+ \kappa \mid \nu+ \lambda \mid \mu}
(F_{\alpha\kappa\lambda} F_{\alpha\mu\nu} F_{\beta\kappa\mu} F_{\beta\lambda\nu} -
&F_{\beta\kappa\lambda} F_{\beta\mu\nu} F_{\alpha\kappa\mu} F_{\alpha\lambda\nu}) = G_{\rho},\\
\frac{- e_{\rho}}{r^4} = G_{\rho}.
\end{split}
\]

\Sect{1-8}{\Pg{30}§~8}{}{§ 8 [The moduli in terms of independent quantities]}

We are now in a position to express the constants $A_\kappa,\, B_\kappa,\ C_\kappa$ and the moduli $e_{\kappa \lambda \mu}$ in terms of a number of independent quantities. For these we choose the ratios $\dfrac{B_\kappa}{A_\kappa}$, $\dfrac{C_\kappa}{A_\kappa}$. Let us put:
\FA{30-62}\[
\tag{62}
\begin{split}
 A_\kappa = l_\kappa \, a_\kappa,  \quad
 B_\kappa &= l_\kappa \, b_\kappa, \quad
 C_\kappa = l_\kappa \, c_\kappa,  \quad \\
 v_\kappa = a_\kappa u &+ b_\kappa u'+ c_\kappa u'',
\end{split}
\]
so that
\[
  u_\kappa = l_\kappa v_\kappa.
\]
One of these quantities $a_\kappa,\, b_\kappa,\, c_\kappa$ can always be chosen arbitrarily. But we can also choose $8$ of the remaining $14$ quantities arbitrarily, since nothing essential is changed if we subject the variables $u$, $u'$, $u''$ to a linear transformation. Once we have expressed the moduli in terms of the $21$ constants $a_\kappa,\, b_\kappa,\, c_\kappa$, we can therefore reduce the number of these parameters to $6$ whenever we wish. The results, however, take a clearer form without such special assumptions.

We suppose the values $l_\kappa\, a_\kappa$, $l_\kappa \, b_\kappa$, $l_\kappa \, c_\kappa$ substituted for $A_\kappa,\, B_\kappa,\, C_\kappa$ in all the equations we have found. We denote by $f_{\kappa \lambda \mu}$, $f_{\kappa \lambda}$, $f_{\kappa}$, $f$ and $g_\rho$ the functions obtained when we replace all the quantities $A_\kappa,\ B_\kappa,\, C_\kappa$ in the expressions for $F_{\kappa \lambda \mu}$, $F_{\kappa \lambda}$, $F_{\kappa}$, $F$ and $G_\rho$ by $a_\kappa,\, b_\kappa,\, c_\kappa$. For brevity we also introduce the two notations:
\FA{30-63}\[
\tag{63}
 l_1 l_2 \cdots l_7 = l \quad\text{and}\quad
 g_1 g_2 \cdots g_7 = g.
\]
Then:
\FA{30-64}\begin{gather*}
\tag{64}
 F_{\kappa \lambda \mu} =  l_\kappa l_\lambda l_\mu f_{\kappa
 \lambda \mu}, \\
\FArow{30-65}\tag{65}
  G_\rho = \frac{l^2}{l^2_\rho}  \, g_{\rho}.
\end{gather*}
From the first of these equations it follows that:
\FA{30-66}\[
\tag{66}
  F_{\kappa \lambda} = l l^4_\kappa l^4_\lambda f_{\kappa
  \lambda}, \quad
  F_{\kappa} = l^5 l^{10}_\kappa  f_{\kappa}, \quad
  F = l^{15} f.
\]
Equations~\FR{27-54}{(54)}, \FR{27-56}{(56)} and \FR{29-61}{(61)} thus become:
\FA{30-67}\begin{align*}
\tag{67}
  r^5 l l^4_\kappa l^4_\lambda f_{\kappa \lambda}
  &= \frac{e^2 e^2_{\kappa \lambda}}{e^2_\kappa e^2_\lambda}, \quad
  r^{15}  l^5 l^{10}_\kappa  f_{\kappa} = \frac{e^3}
  {e^3_\kappa}, \quad
  r^{35} l^{15} f  = e^4, \\
\FArow{30-68}\tag{68}
  e_{\kappa \lambda \mu}
  &= \frac{e e_{\kappa \lambda} e_{\kappa \mu} e_{\lambda \mu}}
  {r e_\kappa e_\lambda e_\mu
  l_\kappa l_\lambda l_\mu f_{\kappa \lambda \mu}}, \\
\FArow{30-69}\tag{69}
  \frac{-e_\rho}{r^4}
  &= \frac{l^2}{l^2_\rho} g_\rho.
\end{align*}
In the last equation we put $\rho = 1,\, 2 \dcdot 7$ and form the product. Since obviously $e_1 e_2 \dcdot e_7 = e^3$, we then obtain: \Pg{31}
\FA{31-70}\[
\tag{70}
-e^3 = r^{28}l^{12}g.
\]

With the help of these equations we must now express the quantities $e, e_\kappa, e_{\kappa\lambda}, e_{\kappa\lambda\mu}, l, l_\kappa$ in terms of the constants $r, f_{\kappa\lambda\mu}$ and $g_\kappa$. From the last formula in the system of equations~\FR{30-67}{(67)} and from \FR{31-70}{(70)} it follows first that:
\FA{31-71}\begin{align*}
\tag{71}      e &= - \frac{f^4}{g^5},  \\
\FArow{31-72}\tag{72} l^3r^7 &=   \frac{f^3}{g^4}.
\end{align*}
Furthermore, from \FR{30-67}{(67)} and \FR{30-69}{(69)}:
\FA{31-73}\begin{align*}
\tag{73} e^2_\kappa &= \frac{f^3}{g^5}f_\kappa g^5_\kappa,\\
\FArow{31-74}\tag{74} l^4_\kappa &= \frac{rlg}{f_\kappa g^3_\kappa}.
\end{align*}
Finally, also from \FR{30-67}{(67)}:
\FA{31-75}\[
\tag{75}
e^2_{\kappa\lambda}
 = \frac{f}{g^2}
   g^2_\kappa g^2_\lambda f_{\kappa\lambda}.
\]

We can now express the modulus $e_{\kappa\lambda\mu}$ itself. By \FR{30-68}{(68)}:
\[
e^2_{\kappa\lambda\mu}
= \frac{e^2 e^2_{\kappa\lambda} e^2_{\kappa\mu} e^2_{\lambda\mu}}
{r^2 e^2_{\kappa} e^2_{\lambda} e^2_{\mu} l^2_{\kappa} l^2_{\lambda} l^2_{\mu} f^2_{\kappa\lambda\mu}}.
\]
Now
\begin{gather*}
e^2 = \frac{f^8}{g^{10}}\text{ by \FR{31-71}{(71)}},   \\
e^2_{\kappa\lambda} e^2_{\kappa\mu} e^2_{\lambda\mu}
= \frac{f^3}{g^6} g^4_{\kappa} g^4_{\lambda} g^4_{\mu} f_{\kappa\lambda} f_{\kappa\mu} f_{\lambda\mu}
\text{ by \FR{31-75}{(75)}},   \\
r^2 e_{\kappa} e_{\lambda} e_{\mu} l^2_{\kappa} l^2_{\lambda} l^2_{\mu}
= -r^{14} l^6\Sic{34} g_{\kappa} g_{\lambda} g_{\mu}
= - \frac{f^6}{g^8} g_{\kappa} g_{\lambda} g_{\mu}   \\
\text{(by \FR{30-69}{(69)} and \FR{31-72}{(72)})}.
\end{gather*}

It follows that:
\[
e^2_{\kappa\lambda\mu}
= -\frac{f^5}{g^8}
   \frac{g^3_{\kappa} g^3_{\lambda} g^3_{\mu}
         f_{\kappa\lambda}f_{\kappa\mu} f_{\lambda\mu}}
       {e_{\kappa} e_{\lambda} e_{\mu} f_{\kappa\lambda\mu}^2}.
\]
Squaring this equation once more, we find, since by \FR{31-73}{(73)}
\[
e^2_{\kappa} e^2_{\lambda} e^2_{\mu}
= \frac{f^9}{g^{15}}\ f_{\kappa} f_{\lambda} f_{\mu}
 g^5_{\kappa} g^5_{\lambda} g^5_{\mu},
\]
that:
\[
e^4_{\kappa\lambda\mu}
= \frac{f}{g}\ \frac{g_{\kappa} g_{\lambda} g_{\mu} f^2_{\kappa\lambda} f^2_{\kappa\mu} f^2_{\lambda\mu}}
{f_{\kappa} f_{\lambda} f_{\mu} f^4_{\kappa\lambda\mu}}.
\]
By \FR{27-55}{(55)},
\[
\frac{f f_{\kappa\lambda} f_{\kappa\mu} f_{\lambda\mu}}
{f_{\kappa} f_{\lambda} f_{\mu} f_{\kappa\lambda\mu}}
= f_{\alpha\beta\gamma} f_{\beta\gamma\delta} f_{\gamma\delta\alpha} f_{\delta\alpha\beta}.
\]
Moreover:
\[
g = g_{\kappa} g_{\lambda} g_{\mu}
 g_{\alpha} g_{\beta} g_{\gamma} g_{\delta};
\]
hence: \Pg{32}
\[
e^4_{\kappa\lambda\mu} = \frac{f_{\kappa\lambda} f_{\kappa\mu}
f_{\lambda\mu} f_{\alpha\beta\gamma} f_{\beta\gamma\delta}
f_{\gamma\delta\alpha} f_{\delta\alpha\beta}}
{g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
f^3_{\kappa\lambda\mu}},
\]
or, if we expand the products $f_{\kappa\lambda},\, f_{\kappa\mu},\, f_{\lambda\mu}$:
\[
e^4_{\kappa\lambda\mu}
=\frac
{f_{\kappa\lambda\alpha}f_{\kappa\lambda\beta}f_{\kappa\lambda\gamma}
  f_{\kappa\lambda\delta}f_{\kappa\mu\alpha}f_{\kappa\mu\beta}
  f_{\kappa\mu\gamma}f_{\kappa\mu\delta}f_{\lambda\mu\alpha}
  f_{\lambda\mu\beta}f_{\lambda\mu\gamma}f_{\lambda\mu\delta}
  f_{\alpha\beta\gamma}f_{\beta\gamma\delta}f_{\gamma\delta\alpha}f_{\delta\alpha\beta}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\delta}}.
\]
We can write this formula as follows:
\FA{32-76}\[
\tag{76}
 e^4_{\kappa\lambda\mu} = \frac{\Pi(f_m)} {\Pi(g_{\alpha})}.
\]

The product in the numerator is to be taken over all even indices $m$ for which $m\kappa\lambda\mu$ is an odd index, whereas the product $\Pi(g_{\alpha})$ is to be taken over all primitive indices distinct from $\kappa$, $\lambda$, $\mu$.

\Sect{1-9}{§~9}{}{§ 9 [The initial terms of the functions Θκλ]}

It remains to determine the initial terms
\[
u_{\kappa\lambda} = A_{\kappa\lambda}u + B_{\kappa\lambda}u' + C_{\kappa\lambda}u''
\]
of the $21$ functions $\Theta _{\kappa\lambda}$. For this purpose we put in equation~\FR{25-47}{(47)}:
\[
k= {\kappa\lambda}, \quad m=\kappa\mu\nu, \quad l=0,
\]
where $\kappa,\, \lambda,\, \mu,\, \nu$ are to denote four distinct primitive indices. Then, since $c_{kl} = 0$, we have:
\[
\sum^7_{\alpha=0}[(-1)^{(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)}
c_{\kappa\mu\nu\alpha}c_{\lambda\mu\nu\alpha}\, \Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}] = 0\Sic{36}.
\]
Here the terms $\kappa$, $\lambda$, $\mu$, $\nu$ drop out; the four remaining are $0$, $\alpha$, $\beta$, $\gamma$. Now, first,
\[
(\kappa\lambda,\, 0,\, \kappa\mu\nu) = (\kappa\lambda,\, 0,\, \alpha\beta\gamma\lambda).
\]
Here we plainly have $K = 0$, $L = \lambda$, $M=0$, and hence
\[
(\kappa\lambda,\, 0,\, \kappa\mu\nu)\equiv 0 \bmod 2.
\]
If instead $\alpha$ is distinct from $0$, $\kappa$, $\lambda$, $\mu$, $\nu$, we obtain
\[
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)
=(\mu\nu\beta\gamma,\, \kappa\lambda\mu\nu\beta\gamma,\, \kappa\mu\nu\alpha).
\]
Here we obtain:
\begin{align*}
K=\kappa\mu\nu, &\quad L=\mu\nu, \quad \phantom{l}M=\mu\nu\beta\gamma, \\
            &Lm=\kappa\alpha, \quad Ml=\mu\nu\beta\gamma\alpha=\kappa\lambda.
\end{align*}
Hence:
\[
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha)
= \kappa\mu\nu\mid \kappa\lambda\alpha+\kappa\alpha\mid \alpha+\kappa\lambda\mid \kappa\mu\nu\alpha.
\]
But
\begin{align*}
\kappa\mu\nu \mid \kappa\lambda\alpha
&\equiv \kappa\mu\nu \mid \kappa\lambda + \kappa\mu\nu\mid \alpha, \\
\kappa\lambda \mid \kappa\mu\nu\alpha
&\equiv \kappa\lambda \mid \kappa\mu\nu + \kappa\lambda\mid \alpha, \\
\kappa\mu\nu \mid \kappa\lambda
&+ \kappa\lambda \mid \kappa\mu\nu \equiv 1 \bmod 2,
\end{align*}
\Pg{33} since only one of the three indices $\kappa\mu\nu$, $\kappa\lambda$, $\lambda\mu\nu$ is odd. Hence:
\begin{align*}
(\kappa\lambda\alpha,\, \alpha,\, \kappa\mu\nu\alpha) &\equiv 1
 + \kappa\lambda \mid \alpha
 + \kappa\mu\nu \mid \alpha
 + \kappa\alpha \mid \alpha, \\
\intertext{this is}
&\equiv 1 + \beta\gamma \mid \alpha.
\end{align*}
Accordingly, we obtain the following equation:
\FA{33-77}\[
\tag{77}
\begin{split}
&\quad c_{\kappa\mu\nu} c_{\lambda\mu\nu}
 \, \Theta \, \Theta _{\kappa\lambda}
= (-1)^{\beta\gamma\, \mid  \alpha}
 c_{\beta\gamma\kappa} c_{\beta\gamma\lambda}
 \, \Theta _{\kappa\lambda\alpha} \, \Theta _{\alpha}\\
&\quad + (-1)^{\gamma\alpha\, \mid   \beta}
 c_{\gamma\alpha\kappa} c_{\gamma\alpha\lambda}
 \, \Theta _{\kappa\lambda\beta} \, \Theta _{\beta}
 + (-1)^{\alpha\beta\, \mid  \gamma}
 c_{\alpha\beta\kappa} c_{\alpha\beta\lambda}
 \, \Theta _{\kappa\lambda\gamma} \, \Theta _{\gamma}.
\end{split}
\]
We treat this equation in the same way as we treated \FR{26-49}{(49)} before. The initial term of the odd function $\Theta \, \Theta _{\kappa\lambda}$ is $c_0 u_{\kappa\lambda}$, and the initial term of $\Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}$ is $c_{\kappa\lambda\alpha} u_{\alpha}$ or $c_{\kappa\lambda\alpha} l_{\alpha} v_{\alpha}$. Accordingly:
\FA{33-78}\[
\tag{78}
\begin{aligned}
\qquad\qquad\qquad u_{\kappa\lambda}
&= (-1)^{\beta\gamma\, \mid  \alpha}
 \frac{e_{\alpha\kappa\lambda} e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}l_{\alpha}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\alpha}\\
&+ (-1)^{\gamma\alpha\, \mid  \beta}
 \frac{e_{\beta\kappa\lambda} e_{\gamma\alpha\kappa} e_{\gamma\alpha\lambda}l_{\beta}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\beta}\\
&+ (-1)^{\alpha\beta\, \mid  \gamma}
 \frac{e_{\gamma\kappa\lambda} e_{\alpha\beta\kappa} e_{\alpha\beta\lambda}l_{\gamma}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu}}\ v_{\gamma}.\\
\end{aligned}
\]

This expresses $u_{\kappa\lambda}$ linearly in terms of $v_{\alpha}$, $v_{\beta}$, $v_{\gamma}$, where $\alpha$, $\beta$, $\gamma$ denote any three indices distinct from $\kappa$, $\lambda$. We now seek to express the coefficient
\[
H = e_{\alpha\kappa\lambda} l_{\alpha} \frac{e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}}
{e_{\mu\nu\kappa} e_{\mu\nu\lambda}},
\]
in terms of the independent quantities $a$, $b$, $c$. By formula~\FR{27-51}{(51)} and \FR{30-64}{(64)}:
\begin{align*}
e_{\beta\gamma\kappa} e_{\beta\gamma\lambda}
 = \frac{r l_{\alpha} l_{\mu} l_{\nu} f_{\alpha\mu\nu}} {e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}},\\
e_{\mu\nu\kappa} e_{\mu\nu\lambda}
 = \frac{r l_{\alpha} l_{\beta} l_{\gamma} f_{\alpha\beta\gamma}} {e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}.
\end{align*}
It follows that:
\[
H = \frac{l_{\alpha} l_{\mu} l_{\nu}}{l_{\beta} l_{\gamma}}
\ \frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}}
\ \frac{f_{\alpha\mu\nu}}{f_{\alpha\beta\gamma}}.
\]
If we now substitute the values of $e_{\alpha\kappa\lambda}, e_{\mu\kappa\lambda} \text{ etc.}$ from equation~\FR{30-68}{(68)}, we obtain
\[
\frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}}
= \frac{e}{r} \
\frac
  {e_{\beta} e_{\gamma} l_{\beta} l_{\gamma} e_{\alpha\kappa} e_{\mu\kappa}
    e_{\nu\kappa} e_{\alpha\lambda} e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda}
	f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
  {e_{\alpha} e_{\mu} e_{\nu} e_{\kappa} e_{\lambda} l_{\alpha} l_{\mu} l_{\nu}
    l_{\kappa} l_{\lambda} e_{\beta\kappa} e_{\gamma\kappa} e_{\beta\lambda}
	e_{\gamma\lambda} f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda}}.
\]
But:
\begin{align*}
e_{\alpha\kappa} e_{\mu\kappa} e_{\nu\kappa} e_{\lambda\kappa} e_{\beta\kappa} e_{\gamma\kappa}
&= e^2_{\kappa},\\
e_{\alpha\lambda} e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda} e_{\beta\lambda} e_{\gamma\lambda}
&= e^2_{\lambda}.
\end{align*}
Consequently:
\[
\frac
 {e_{\alpha\kappa} e_{\mu\kappa} e_{\nu\kappa} e_{\alpha\lambda}
   e_{\mu\lambda} e_{\nu\lambda} e_{\kappa\lambda}}
 {e_{\beta\kappa} e_{\gamma\kappa} \quad e_{\beta\lambda} e_{\gamma\lambda}}
 = \frac
 {e^2_{\kappa} e^2_{\lambda}}
 {e_{\kappa\lambda} e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}},
\]
\Pg{34} and hence:
\[
\frac{e_{\alpha\kappa\lambda} e_{\mu\kappa\lambda} e_{\nu\kappa\lambda}}
{e_{\beta\kappa\lambda} e_{\gamma\kappa\lambda}} =
\frac{e}{r}\
\frac
 {e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda} l_{\beta}
   l_{\gamma} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
 {e_{\kappa\lambda} e_{\alpha} e_{\mu} e_{\nu} l_{\alpha} l_{\mu} l_{\nu} l_{\kappa} l_{\lambda}
   e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}
   f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda}}.
\]
Since, furthermore,
\[
e_{\alpha} e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda} e_{\mu} e_{\nu} = e^3,
\]
we can put:
\[
\frac{e_{\beta} e_{\gamma} e_{\kappa} e_{\lambda}}
{e_{\alpha} e_{\mu} e_{\nu}}
= \frac{e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda}}{e^3}.
\]
We thus obtain:
\[
H = \frac{1}{re^2}
\ \frac{e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda}
f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{l_{\kappa} l_{\lambda} e_{\kappa\lambda}
e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda}
f_{\alpha\kappa\lambda} f_{\mu\kappa\lambda} f_{\nu\kappa\lambda} f_{\alpha\beta\gamma}}.
\]
Now, by \FR{31-73}{(73)},
\[
e^2_{\beta} e^2_{\gamma} e^2_{\kappa} e^2_{\lambda} =
\frac{f^{12}}{g^{20}}
\ f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda}
g^5_{\beta} g^5_{\gamma} g^5_{\kappa} g^5_{\lambda};
\]
by \FR{31-75}{(75)},
\[
e^2_{\beta\kappa} e^2_{\gamma\kappa} e^2_{\beta\lambda} e^2_{\gamma\lambda} =
\frac{f^4}{g^8}\ f_{\beta\kappa} f_{\gamma\kappa} f_{\beta\lambda} f_{\gamma\lambda}
g^4_{\beta} g^4_{\gamma} g^4_{\kappa} g^4_{\lambda};
\]
and by \FR{31-71}{(71)},
\[
e^2 = \frac{f^8}{g^{10}}.
\]
Accordingly:
\[
H = \frac{g_{\beta} g_{\gamma} g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
\ \frac{f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{f_{\beta\kappa} f_{\gamma\kappa} f_{\beta\lambda} f_{\gamma\lambda} f_{\alpha\kappa\lambda}
f_{\mu\kappa\lambda} f_{\nu\kappa\lambda} f_{\alpha\beta\gamma}}.
\]
This formula is simplified by an identity among the quantities $f$, which is easy to verify:
\[
f_{\alpha\mu\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda}
= f f_{\beta\gamma} f_{\beta\kappa} f_{\beta\lambda} f_{\gamma\kappa}
f_{\gamma\lambda} f_{\kappa\lambda}.
\]
It follows from this that:
\[
\frac{f_{\beta} f_{\gamma} f_{\kappa} f_{\lambda} f_{\beta\kappa\lambda}
f_{\gamma\kappa\lambda} f_{\alpha\mu\nu}}
{f_{\beta\kappa} f_{\beta\lambda} f_{\gamma\kappa} f_{\gamma\lambda}}
 = \frac{f f_{\beta\gamma} f_{\kappa\lambda}}
{f_{\beta\gamma\kappa} f_{\beta\gamma\lambda}}.
\]
This gives:
\[
H =
\frac{g_{\beta} g_{\gamma} g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
\ \frac{f f_{\beta\gamma} f_{\kappa\lambda}}
{f_{\beta\gamma\alpha} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\kappa\lambda\alpha}
f_{\kappa\lambda\mu} f_{\kappa\lambda\nu}}.
\]

If we now expand the products $f_{\beta\gamma}$ and $f_{\kappa\lambda}$, we obtain:
\[
H =
\frac{f g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}\cdot
g_{\beta} g_{\gamma} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}
f_{\beta\gamma\mu} f_{\beta\gamma\nu}.
\]
We now put:
\FA{34-79}\begin{gather*}
\tag{79}
\frac{f g_{\kappa} g_{\lambda}}
{r g^2 l_{\kappa} l_{\lambda} e_{\kappa\lambda}}
 = l_{\kappa\lambda},   \\
\FArow{34-80}\tag{80}
u_{\kappa\lambda} =
l_{\kappa\lambda} v_{\kappa\lambda} =
l_{\kappa\lambda}
(a_{\kappa\lambda} u
 + b_{\kappa\lambda} u'
 + c_{\kappa\lambda} u'').
\end{gather*}
\Pg{35} Then $v_{\kappa\lambda}$ is determined by the following equation:
\FA{35-81}\[
\tag{81}
\begin{aligned}
v_{\kappa\lambda}
&= (-1)^{\beta\gamma \mid \alpha} g_{\beta} g_{\gamma}
f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} f_{\beta\gamma\mu} f_{\beta\gamma\nu} v_{\alpha}\\
&+ (-1)^{\gamma\alpha \mid \beta} g_{\gamma} g_{\alpha}
f_{\gamma\kappa\lambda} f_{\alpha\kappa\lambda} f_{\gamma\alpha\mu} f_{\gamma\alpha\nu} v_{\beta}\\
&+ (-1)^{\alpha\beta \mid \gamma} g_{\alpha} g_{\beta}
f_{\alpha\kappa\lambda} f_{\beta\kappa\lambda} f_{\alpha\beta\mu} f_{\alpha\beta\nu} v_{\gamma}.\\
\end{aligned}
\]

The coefficients of these $21$ linear functions are thus integral rational functions of the coefficients of $v_1,\, v_2,\dcdot v_7$. The factor $l_{\kappa\lambda}$, like $l_{\kappa}$ and $e_{\kappa\lambda\mu}$, is the fourth root of such an expression; namely:
\FA{35-82}\[
\tag{82}
l^4_{\kappa\lambda} = \frac{r l f_{\kappa} f_{\lambda} g^3_{\kappa}
g^3_{\lambda}}{f g^2 f^2_{\kappa\lambda}}.
\]

\setcounter{footnote}{0}\PaperStart{3}{Second part}
\PartTitle{Second part.}{}
\Sect{2-1}{§~1}{}{§ 1 [The functions σ; products of odd theta functions]}

Now that we have set up the relations among the moduli of the theta functions and so come to express these moduli in terms of a number of independent quantities
\[
r; \quad
a_1,\, b_1,\, c_1; \quad
a_2,\, b_2,\, c_2 \cdots a_7,\, b_7,\, c_7,
\]
we will consider the relations between the theta functions themselves and their \Example{19}derivatives. We will find an analogous result here. We will be able to represent the quotient of any two theta functions as the square root of a rational function of a number of systems of values:
\[
x,\, y,\, z; \quad
x_1,\, y_1,\, z_1; \quad
x_2,\, y_2,\, z_2; \quad
x_3,\, y_3,\, z_3,
\]
each of which satisfies a homogeneous equation $G(x,\, y,\, z) = 0$ of \Example{56}rank 3, while the individual systems of values are independent of one another. From the relations between the quantities $\Theta $ and their derivatives we will further conclude that the arguments $u$, $u'$, $u''$ can be expressed by \Example{37}integrals of the first kind involving the quantities $(x,\, y,\, z)$, etc.

We first consider the quadratic relations that hold among the $28$ odd theta functions; these will provide the algebraic basis for the subsequent investigations.

All these relations follow from the equation:
\FA{35-1}\[
\tag{1}
c_0 c_{kl} \, \Theta _{km} \, \Theta _{lm} = \sum^{7}_{\alpha=0} \left[(-1)^{(k\alpha,l\alpha,m\alpha)}\Sic{37}
c_{klm\alpha} c_{m\alpha} \, \Theta _{k\alpha} \, \Theta _{l\alpha}\right]
\]
by a particular choice of the indices $k$, $l$, $m$. The nature of these relations \Pg{36} becomes clearer if, instead of the quantities $\Theta _m$, we introduce others, $\sigma_m$, each of which differs from the corresponding $\Theta $ only by a constant factor. This factor is to be chosen so that, if $\Theta _m$ and $\sigma_m$ are even functions, $\sigma_m$ takes the value~$1$ when the arguments $u$, $u'$, $u''$ are set equal to zero. If, on the other hand, the index $m$ and thus the function $\sigma_m$ itself are odd, the factor is to be determined so that the initial term in the expansion of $\sigma_m$ is not $u_m = A_m u + B_m u' + C_m u''$, but $v_m = a_m u + b_m u' + c_m u''$. This is always possible by virtue of the equation $u_m = l_m v_m$. Accordingly:
\FA{36-2}\[
\tag{2}
\begin{aligned}
 \text{for even indices $m$: } \, \Theta _m &= c_m\sigma_m,\\
 \text{for odd ones: }           \, \Theta _m &= l_m\sigma_m.
\end{aligned}
\]

It will then be seen that the coefficients occurring in the relations among the quantities $\sigma_m$ can be expressed rationally in terms of the quantities $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ $(\kappa = 1,\, 2\cdots7)$, specifically as products of the determinant expressions:
\FA{36-3}\[
\tag{3}
f_{\kappa\lambda\mu} = (-1)^{\kappa \mid  \lambda\mu + \lambda \mid  \mu}
\begin{vmatrix}
 a_{\kappa}   &b_{\kappa}  &c_{\kappa}  \\
 a_{\lambda}  &b_{\lambda} &c_{\lambda} \\
 a_{\mu}      &b_{\mu}     &c_{\mu}
\end{vmatrix}
\]
\[
g_{\rho} = (-1)^{\alpha \mid \beta + \kappa \mid \nu + \lambda \mid \mu}
(f_{\alpha\kappa\lambda} f_{\alpha\mu\nu} f_{\beta\kappa\mu} f_{\beta\lambda\nu}
- f_{\beta\kappa\lambda} f_{\beta\mu\nu} f_{\alpha\kappa\mu} f_{\alpha\lambda\nu}).
\footnotemark\postdisplaypenalty10000
\]
\footnotetext{The sign in this equation is easily obtained in the following way. Consider the two groups of 4 indices each with which the quantities $f$ are affected, and pick out any index from the first group, for example $\alpha\kappa\lambda$. Here $\alpha$ is joined to $\kappa\lambda$. In the second group, $\beta$ is joined to $\kappa\lambda$; hence we form $\alpha\mid\beta$. Furthermore, in $\alpha\kappa\lambda$, $\kappa$ is joined to $\alpha\lambda$, and in the second group $\nu$ is joined to $\alpha\lambda$; hence we have $\kappa\mid\nu$. Thirdly, $\lambda$ is joined to $\alpha\kappa$, and in the second group $\mu$ is joined to $\alpha\kappa$; this gives $\lambda\mid\mu$. Altogether we obtain the sign $(-1)^{\alpha\mid\beta + \kappa\mid\nu + \lambda\mid\mu}$. We would have obtained the same value, only in a different form, had we picked any of the three remaining indices in the first group instead of $\alpha\kappa\lambda$.} These transformations are based on equations~\FR{30-68}{(68)} through \FR{34-79}{(79)} of the first part, and also on the identities relating the various products $e$, $e_{\kappa}$, $e_{\kappa\lambda}$ to their factors $e_{\kappa\lambda\mu}$.

Apart from the \Example{41}linear relations among the squares of the theta functions, all quadratic equations among the odd $\Theta $ have the form:
\[
A\, \Theta _{a} \, \Theta _{b} +
A' \, \Theta _{a'} \, \Theta _{b'} +
A'' \, \Theta _{a''} \, \Theta _{b''} +
A''' \, \Theta _{a'''} \, \Theta _{b'''} = 0,
\]
where $A$, $A'$, $A''$, $A'''$ denote constants, and the indices $a$, $b$, $a'$, $b'$ etc. satisfy the conditions
\[
ab = a'b' = a''b'' = a'''b'''.
\]
For let $m$ be any index distinct from $0$. \Pg{37} It must be possible to decompose it into two distinct indices $a$, $b$ in $32$ ways in all. In half these $32$ \Example{73}decompositions one index will be even and the other odd. In the $16$ remaining decompositions, either $a$ and $b$ will both be even, or $a$ and $b$ will both be odd. There will be $10$ decompositions of the first kind and $6$ of the second. If, for example, $m = \kappa$, and $\alpha, \beta, \gamma, \delta, \epsilon, \zeta$ are the 6 remaining primitive indices, we obtain a decomposition of $m$ into two even indices $a$, $b$ by putting $a = \alpha\beta\gamma$, $b = \delta\epsilon\zeta$, and into two odd ones by putting $a = \alpha$, $b = \alpha\kappa$.

If we now decompose $m$ in different ways into a product of two indices that are either both even or both odd, $m = ab$, $m = a'b'$ etc., then the products:
\[
\Theta _{a}\, \Theta _{b}, \quad
\Theta _{a'}\, \Theta _{b'}\quad \text{etc.}
\]
are, by the definition in \Go{\Here-s-1-3}{§~3}, even theta \Example{62}functions of the second order with characteristic $(\mu^m, \nu^m)$. According to \Go{\Here-s-1-3}{§~3}, the number of \Example{43}linearly independent functions of this kind is $\dfrac{2^\rho}{2}= 4$; hence a linear homogeneous equation must hold among any 5 of them. When the arguments are set equal to zero, the product $\Theta _{a} \, \Theta _{b}$ vanishes if $a$, $b$ are odd indices, but takes a nonzero value if $a$ and $b$ are even indices. It follows that if, among the 5 products $\Theta _{a}\, \Theta _{b}$, $\Theta _{a'}\, \Theta _{b'}$ etc., we take the indices to be even in one product and odd in the others, then the coefficient of that one product must be zero. In other words, if
\[
m = ab, \quad
m = a'b', \quad
m = a''b'' \quad \text{ etc.}
\]
are the $6$ possible decompositions of the index $m$ into products of two odd indices each, then any $4$ of the $6$ functions
\[
\Theta _{a}\, \Theta _{b}, \quad
\Theta _{a'}\, \Theta _{b'},\quad
\Theta _{a''}\, \Theta _{b''}\quad \text{etc.}
\]
are related by a linear homogeneous equation with constant coefficients.

The index $m$ can now have the three distinct forms $\kappa$, $\kappa\lambda$, $\kappa\lambda\mu$. Let $\alpha$, $\beta$, $\gamma$, $\delta$, $\kappa$, $\lambda$, $\mu$ be the $7$ primitive indices in any order. Then, by first taking $m = \kappa$, we see that three terms of the group
\[
\Theta _{\alpha} \, \Theta _{\alpha\kappa}, \quad
\Theta _{\beta}  \, \Theta _{\beta\kappa}, \quad
\Theta _{\gamma} \, \Theta _{\gamma\kappa}, \quad
\Theta _{\delta} \, \Theta _{\delta\kappa}, \quad
\Theta _{\lambda}\, \Theta _{\lambda\kappa}, \quad
\Theta _{\mu}    \, \Theta _{\mu\kappa}
\]
can be used to express the other three linearly and homogeneously; by putting $m = \kappa\lambda$ we see that the same holds for the group
\[
\Theta _{\alpha\kappa}\, \Theta _{\alpha\lambda}, \quad
\Theta _{\beta\kappa} \, \Theta _{\beta\lambda}, \quad
\Theta _{\gamma\kappa}\, \Theta _{\gamma\lambda}, \quad
\Theta _{\delta\kappa}\, \Theta _{\delta\lambda}, \quad
\Theta _{\mu\kappa}   \, \Theta _{\mu\lambda}, \quad
\Theta _{\kappa}      \, \Theta _{\lambda};
\]
\Pg{38} finally, by putting $m = \kappa\lambda\mu = \alpha\beta\gamma\delta$, we find that the same holds for the products
\[
\Theta _{\kappa}   \, \Theta _{\lambda\mu}, \quad
\Theta _{\lambda}     \, \Theta _{\mu\kappa}, \quad
\Theta _{\mu}         \, \Theta _{\kappa\lambda}, \quad
\Theta _{\alpha\delta}\, \Theta _{\beta\gamma}, \quad
\Theta _{\beta\delta} \, \Theta _{\gamma\alpha}, \quad
\Theta _{\gamma\delta}\, \Theta _{\alpha\beta}.
\]
The same properties naturally carry over to the $\sigma$.

\Sect{2-2}{§~2}{}{§ 2 [Three relations among the odd σ-functions]}

All these equations among the odd $\Theta $ or $\sigma$ are contained in the fundamental equation~\FR{35-1}{(1)}. We single out three of them, which completely define the algebraic relations among the $28$ functions.

I. \quad We first put $k = 0,\, l = \kappa,\, m = \lambda\mu$. Then, since $c_{kl} = 0$, we obtain:
\[
\sum_{\alpha = 0}^7
[ (-1)^{(\alpha, \kappa\alpha, \lambda\mu\alpha)}
  c_{\alpha\kappa\lambda\mu} c_{\alpha\lambda\mu}
  \, \Theta _{\alpha} \, \Theta _{\alpha\kappa}] = 0.
\]

The terms of this sum corresponding to the indices $0, \, \kappa,\, \lambda,\, \mu$ drop out, since in them either $c_{\alpha\kappa\lambda\mu}$ or $c_{\alpha\lambda\mu}$ is equal to zero. The sum is therefore to be taken only over the 4 primitive indices $\alpha$, $\beta$, $\gamma$, $\delta$. Now
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha) =
(\beta\gamma\delta\kappa\lambda\mu,\, \kappa\alpha,
\, \beta\gamma\delta\kappa);
\]
hence:
\[
K = \kappa, \quad
L = \beta\gamma\delta\kappa = \alpha\lambda\mu, \quad
M = \kappa;
\]
and accordingly:
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha) =
\kappa \mid \alpha + 0 \mid \kappa\alpha
+ \alpha \mid \lambda\mu\alpha;
\]
or, since
\[
\alpha \mid \lambda\mu\alpha
\equiv \lambda\mu\alpha \mid \alpha \bmod 2,
\]
\[
(\alpha,\, \kappa\alpha,\, \lambda\mu\alpha)
\equiv \kappa\lambda\mu\alpha \mid \alpha
\equiv \beta\gamma\delta \mid \alpha.
\]
Accordingly, we obtain:
\[
\sum_{\alpha,\beta,\gamma,\delta}
\left[ (-1)^{\alpha\kappa\lambda\mu \mid \alpha}\Sic{38}
c_{\alpha\kappa\lambda\mu} c_{\alpha\lambda\mu}
\, \Theta _{\alpha} \, \Theta _{\alpha\kappa} \right] = 0.
\]
We can replace $\alpha\kappa\lambda\mu$ by $\beta\gamma\delta$. The expression under the summation sign is then symmetric in the indices $\beta,\, \gamma,\, \delta$. By interchanging $\alpha$, $\beta$, $\gamma$, $\delta$ with one another, one obtains four values for this expression; the sum of these four values is zero. We denote this as follows:
\[
{\SumS{\alpha,\beta,\gamma,\delta}} \left\{
(-1)^{\beta\gamma\delta \mid \alpha}
c_{\beta\gamma\delta} c_{\alpha\lambda\mu}
\, \Theta _{\alpha} \, \Theta _{\alpha\kappa} \right\} = 0.
\]
If we divide this equation by $c_0^2$ and replace each $\Theta _m$ by $l_m\sigma_{m}$, we obtain:
\[
{\SumS{\alpha,\beta,\gamma,\delta}} \left\{
(-1)^{\beta\gamma\delta \mid \alpha}
e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
l_{\alpha}l_{\alpha\kappa} \sigma_{\alpha}\sigma_{\alpha\kappa}
\right\} = 0.
\]
\Pg{39} Now, by \FR{30-68}{(68)} and \FR{34-79}{(79)},
\begin{align*}
 &e_{\alpha\lambda\mu} = \frac{e}{r}
 \ \frac{e_{\alpha\lambda} e_{\alpha\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\lambda} e_{\mu}}
 \ \frac{1}{l_{\alpha} l_{\lambda} l_{\mu} f_{\alpha\lambda\mu}},  \\
 &e_{\beta\gamma\delta} = \frac{e}{r}
 \ \frac{e_{\alpha\kappa} e_{\alpha\lambda} e_{\alpha\mu}
       e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\kappa} e_{\lambda} e_{\mu}}
 \ \frac{1}{l_{\beta} l_{\gamma} l_{\delta} f_{\beta\gamma\delta}},
\end{align*}
(since the following identity holds:
\[
\left.
 \frac{e_{\alpha\kappa} e_{\alpha\lambda} e_{\alpha\mu}
       e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
      {e_{\alpha} e_{\kappa} e_{\lambda} e_{\mu}}
 = \frac{e_{\beta\gamma} e_{\beta\delta} e_{\gamma\delta}}
        {e_{\beta} e_{\gamma} e_{\delta}}
\right),
\]
\[
 l_{\alpha} l_{\alpha\kappa}
 = \frac{f}{rg^2} \ \frac{g_{\alpha}g_{\kappa}}{l_{\kappa}e_{\alpha\kappa}},
\]
consequently:
\[
e_{\beta\gamma\delta} e_{\alpha\lambda\mu} l_{\alpha} l_{\alpha\kappa}
 = \frac{e^2f}{r^3g^2l}
 \ \frac{e_{\alpha\lambda}^2 e_{\alpha\mu}^2 e_{\lambda\mu}^2
       e_{\kappa\lambda} e_{\kappa\mu}}
      {e_{\alpha}^2 e_{\lambda}^2 e_{\mu}^2 e_{\kappa}}
 \ \frac{g_{\alpha}g_{\kappa}}{f_{\alpha\lambda\mu}f_{\beta\gamma\delta}}.
\]
Furthermore, by \FR{31-73}{(73)} and \FR{31-75}{(75)}:
\begin{align*}
\frac{e_{\alpha\lambda}^2 e_{\alpha\mu}^2 e_{\lambda\mu}^2}
     {e_{\alpha}^2 e_{\lambda}^2 e_{\mu}^2}
 &= \frac{g^9}{f^6}
\ \frac{f_{\alpha\lambda} f_{\alpha\mu} f_{\lambda\mu}}
     {f_{\alpha} f_{\lambda} f_{\mu} g_{\alpha} g_{\lambda} g_{\mu}},\\
\intertext{and this is, as follows from identity \FR{27-55}{(55)}:}
   &= \frac{g^9}{f^7}
 \ \frac{f_{\alpha\lambda\mu} f_{\beta\gamma\delta}
         f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
         f_{\beta\gamma\kappa}} {g_{\alpha} g_{\lambda} g_{\mu}}.
\end{align*}
Hence:
\[
 e_{\alpha\lambda\mu} e_{\beta\gamma\delta} l_{\alpha} l_{\alpha\kappa}
 = \frac{e^2 g^7 g_{\kappa} e_{\kappa\lambda} e_{\kappa\mu}}
        {r^3 l f^6 e_{\kappa} g_{\lambda} g_{\mu}}
  f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}.
\]
If we substitute this value of the coefficient into the equation but omit the common factor of all the terms, we obtain:
\[
 \SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
 \sigma_{\alpha} \sigma_{\alpha\kappa} \right\} =  0.
\]

II. \quad We further put:
\[
 k = \kappa, \quad l = \lambda, \quad m = \lambda\mu\nu.
\]
Then, since again $c_{kl} = 0$, the principal equation gives:
\[
 \sum_{\alpha=0}^7 \left[
 (-1)^{(\kappa\alpha, \lambda\alpha, \lambda\mu\nu\alpha)}
 c_{\alpha\kappa\mu\nu} c_{\alpha\lambda\mu\nu}
 \, \Theta _{\alpha\kappa} \, \Theta _{\alpha\lambda} \right] = 0.
\]
Here the terms corresponding to the indices $\kappa$, $\lambda$, $\mu$, $\nu$ drop out. If we call the three remaining ones $\alpha$, $\beta$, $\gamma$, then:
\[
 \sum_{\alpha, \beta, \gamma} \left[
 (-1)^{(\kappa\alpha, \lambda\alpha, \lambda\mu\nu\alpha)}
 c_{\alpha\kappa\mu\nu} c_{\alpha\lambda\mu\nu}
 \, \Theta _{\alpha\kappa} \, \Theta _{\alpha\lambda} \right]
 + (-1)^{(\kappa, \lambda, \lambda\mu\nu)}
      c_{\kappa\mu\nu} c_{\lambda\mu\nu}
 \, \Theta _{\kappa} \, \Theta _{\lambda} = 0.
\]
Now, first,
\[
 (\kappa,\, \lambda,\, \lambda\mu\nu)
 = (\alpha\beta\gamma\lambda\mu\nu,\
    \alpha\beta\gamma\kappa\mu\nu,\, \alpha\beta\gamma\kappa);
\]
hence:
\[
 K = \alpha\beta\gamma\kappa = \lambda\mu\nu, \quad
 L = \alpha\beta\gamma = \kappa\lambda\mu\nu, \quad
 M = \alpha\beta\gamma\mu\nu = \kappa\lambda;
\]
\Pg{40} and accordingly:
\[
(\kappa,\, \lambda,\, \lambda\mu\nu)
=\lambda\mu\nu \mid \kappa + \kappa\mid\lambda +\kappa\mid \lambda \mu \nu,
\]
and this is $\equiv \lambda \mid \kappa \bmod 2$.

In forming $(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha )$ we have $K =\lambda \alpha$, $L=\alpha$, $M =\alpha $; hence
\[
(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha)=\lambda \alpha \mid \kappa\alpha
+ \lambda \mu \nu \mid\lambda\alpha + \lambda  \mid\lambda \mu \nu \alpha.
\]
By decomposing the indices, we find
\begin{align*}
 \lambda\alpha\mid \kappa \alpha&\equiv\lambda\mid \kappa +\lambda\mid\alpha
   + \alpha\mid \kappa +\alpha\mid\alpha, \\
 \lambda \mu \nu \mid \lambda \alpha  &\equiv  \lambda \mu \nu \mid \lambda
   + \lambda \mu \nu \mid\alpha,\\
 \lambda \mid \lambda \mu \nu \alpha &\equiv\lambda \mid\lambda \mu \nu
   + \lambda \mid\alpha;
\end{align*}
hence, since $ \lambda \mu \nu \mid \lambda +\lambda \mid\lambda \mu \nu \equiv 0 \bmod 2$:
\[
(\kappa\alpha,\, \lambda \alpha,\, \lambda \mu \nu \alpha ) \equiv
\lambda \mid \kappa+ \alpha \mid\alpha + \alpha \mid \kappa+\lambda \mu \nu \mid\alpha.
\]

This is congruent to $1+\lambda \mid \kappa + \alpha \kappa\lambda \mu \nu \mid\alpha$; we thus obtain:
\[
\sum_{\alpha,\beta,\gamma}\left[(-1)^{\alpha \kappa\lambda \mu \nu\mid\alpha}
c_{\alpha \kappa\mu \nu}c_{\alpha\lambda\mu\nu}
\, \Theta _{\alpha \kappa}\, \Theta _{\alpha \lambda} \right]
= c_{\kappa\mu \nu}c_{\lambda \mu \nu}\, \Theta _{\kappa}\, \Theta _{\lambda}.
\]
This equation, like the preceding one, can be written in the following form:
\[
 \SumS{\alpha,\beta,\gamma}\left\{(-1)^{\beta \gamma \mid\alpha}
 c_{\beta \gamma \lambda}c_{\beta \gamma \kappa}\, \Theta _{\alpha \kappa}
 \, \Theta _{\alpha \lambda} \right\}
 = c_{\kappa\mu \nu}c_{\lambda \mu \nu}\, \Theta _{\kappa}\, \Theta _{\lambda};
\]
or, if we introduce the quantities $\sigma$:
\[
 \SumS{\alpha,\beta,\gamma}\left\{(-1)^{\beta \gamma \mid\alpha}
 \frac
  {e_{\beta \gamma \lambda}e_{\beta \gamma \kappa}l_{\alpha \kappa}
    l_{\alpha \lambda}}
  {e_{\kappa\mu \nu}e_{\lambda \mu \nu}l_{\kappa}l_{\lambda}}
  \sigma_{\alpha \kappa} \sigma_{\alpha \lambda}\right\}
 =\sigma_{\kappa} \sigma_{\lambda}.
\]
It remains to express the coefficients in a simpler form. By \FR{30-68}{(68)}:
\begin{align*}
e_{\beta \gamma \lambda} &= \frac{e}{r}
\ \frac{e_{\alpha \kappa}e_{\alpha \mu}e_{\alpha \nu}e_{\kappa\mu}
        e_{\kappa\nu}e_{\mu \nu}}
       {e_{\alpha}e_{\kappa}e_{\mu}e_{\nu}}
\ \frac{1}{l_{\beta}l_{\gamma}l_{\lambda}f_{\beta \gamma \lambda}},
\\
e_{\kappa\mu \nu} &= \frac{e}{r}
\ \frac{e_{\kappa\mu}e_{\kappa\nu}e_{\mu\nu}}
       {e_{\kappa}e_{\mu}e_{\nu}}
\ \frac{1} {l_{\kappa}l_{\mu}l_{\nu}f_{\kappa\mu \nu}};
\end{align*}
hence:
\begin{align*}
   \frac{e_{\beta \gamma \lambda}}{e_{\kappa\mu \nu}}
&= \frac{e_{\alpha \kappa}e_{\alpha \mu}e_{\alpha \nu}}{e_{\alpha}}
\  \frac{l_{\kappa}l_{\mu}l_{\nu}f_{\kappa\mu \nu}}
       {l_{\beta}l_{\gamma}l_{\lambda}f_{\beta \gamma \lambda}}.
\intertext{Similarly:}
   \frac{e_{\beta \gamma \kappa}}{e_{\lambda \mu \nu}}
&= \frac{e_{\alpha \lambda}e_{\alpha \mu}e_{\alpha \nu}}{e_{\alpha}}
\  \frac{l_{\lambda}l_{\mu}l_{\nu}}{l_{\beta}l_{\gamma}l_{\kappa}}
\  \frac{f_{\lambda \mu \nu}}{f_{\beta \gamma \kappa}}.
\end{align*}
Finally, it follows from \FR{34-79}{(79)} that:
\[
\frac{l_{\alpha \kappa}l_{\alpha \lambda}}{l_{\kappa}l_{\lambda}}
= \frac{f^2} {r^2g^4}\
\frac{g^2_{\alpha} g_{\kappa} g_{\lambda}}{l^2_{\alpha}l^2_{\kappa}
l^2_{\lambda} e_{\alpha \kappa} e_{\alpha \lambda}}.
\]
Multiplying these three equations gives:
\[
\frac{e_{\beta\gamma \lambda} e_{\beta \gamma \kappa} l_{\alpha \kappa} l_{\alpha\lambda}}
{e_{\kappa \mu \nu} e_{\lambda \mu \nu} l_{\kappa} l_{\lambda}} =
\frac{f^2}{r^2g^4} \ \frac{e^2_{\alpha \mu} e^2_{\alpha \nu}} {e^2_{\alpha}}\
\frac{l^2_{\mu}l^2_{\nu}g^2_{\alpha}g_{\kappa}g_{\lambda}f_{\kappa\mu \nu}f_{\lambda \mu \nu}}
{l^2_{\alpha} l^2_{\beta} l^2_{\gamma} l^2_{\kappa} l^2_{\lambda} f_{\beta \gamma \kappa}  f_{\beta\gamma\lambda}}.
\]
\Pg{41} Now
\begin{gather*}
\frac{l^2_{\mu} l^2_{\nu}}
{l^2_{\alpha} l^2_{\beta} l^2_{\gamma} l^2_{\kappa} l^2_{\lambda}} =
\frac{l^4_{\mu} l^4_{\nu}}{l^2}
=
\frac{r^2 g^2}{f_{\mu} f_{\nu} g^3_{\mu} g^3_{\nu}},   \\
\frac{e^2_{\alpha\mu} e^2_{\alpha\nu}}{e^2_{\alpha}}
=
\frac{g}{f}
\ \frac{g^2_{\mu} g^2_{\nu}}{g_{\alpha}}
\ \frac{f_{\alpha\mu} f_{\alpha\nu}}{f_{\alpha}};
\end{gather*}
so the preceding expression becomes:
\[
\frac{f}{g}
\ \frac{g_{\alpha} g_{\kappa} g_{\lambda}}{g_{\mu} g_{\nu}}
\ \frac{f_{\alpha\mu} f_{\alpha\nu} f_{\kappa\mu\nu} f_{\lambda\mu\nu}}
{f_{\alpha} f_{\mu} f_{\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda}}.
\]
Here we again apply the formula:
\[
\frac{f f_{\alpha\mu} f_{\alpha\nu} f_{\mu\nu}}
{f_{\alpha} f_{\mu} f_{\nu}}
=
f_{\alpha\mu\nu} f_{\beta\gamma\kappa} f_{\beta\gamma\lambda} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}.
\]
This gives
\[
\frac{e_{\beta\gamma\lambda} e_{\beta\gamma\kappa} l_{\alpha\kappa} l_{\alpha\lambda}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu} l_{\kappa} l_{\lambda}}
=
\frac{g_{\alpha} g_{\kappa} g_{\lambda}}
{g g_{\mu} g_{\nu}}\
\frac{f_{\kappa\mu\nu} f_{\lambda\mu\nu} f_{\alpha\mu\nu} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\mu\nu}},
\]
or, since
\begin{gather*}
f_{\mu\nu} = f_{\kappa\mu\nu} f_{\lambda\mu\nu} f_{\alpha\mu\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}, \\
g = g_{\alpha} g_{\kappa} g_{\lambda} g_{\mu} g_{\nu} g_{\beta} g_{\gamma},
\end{gather*}
we have:
\[
\frac{e_{\beta\gamma\lambda} e_{\beta\gamma\kappa} l_{\alpha\kappa} l_{\alpha\lambda}}
{e_{\kappa\mu\nu} e_{\lambda\mu\nu} l_{\kappa} l_{\lambda}}
=
\frac{1}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu}}
\ \frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\beta\mu\nu} f_{\gamma\mu\nu}}.
\]
After the expressions for the coefficients have been transformed in this way, our equation takes the following form:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}}
{f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\ \frac{\sigma_{\alpha\kappa}\sigma_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu}}  \right\}
=
\sigma_{\kappa}\sigma_{\lambda}.
\]

III. \quad We obtain a third relation among the odd $\sigma$ by putting:
\[
k = \delta, \quad l = \kappa\lambda\mu\delta, \quad
m = \kappa\delta.
\]
We then obtain:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\sum^{7}_{\alpha = 0}
\left[ (-1)^{(\delta\alpha, \kappa\lambda\mu\delta\alpha, \kappa\delta\alpha)}
c_{\lambda\mu\delta\alpha}
c_{\kappa\delta\alpha}
\, \Theta _{\delta\alpha}
\, \Theta _{\kappa\lambda\mu\delta\alpha}
\right].
\]
Here the coefficients vanish for the values $0,\, \kappa,\, \lambda,\, \mu,\, \delta$ of the summation index $\alpha$. Thus, if we denote the three primitive indices distinct from $\kappa,\, \lambda,\, \mu,\, \delta$ by $\alpha,\, \beta,\, \gamma$, this equation takes the form:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\delta\alpha, \kappa\lambda\mu\delta\alpha, \kappa\delta\alpha)}
c_{\lambda\mu\delta\alpha}
c_{\kappa\delta\alpha}
\, \Theta _{\delta\alpha}
\, \Theta _{\kappa\lambda\mu\delta\alpha}
\right\},
\]
or, since $\kappa\,\lambda\,\mu\,\delta\,\alpha = \beta\,\gamma$:
\[
c_{0}
c_{\kappa\lambda\mu}
\, \Theta _{\kappa}
\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\delta\alpha,\beta\gamma,\kappa\delta\alpha)}
c_{\kappa\beta\gamma}
c_{\kappa\alpha\delta}
\, \Theta _{\beta\gamma}
\, \Theta _{\alpha\delta}
\right\}.
\]
\Pg{42} Now
\[
(\delta\alpha,\, \beta\gamma,\, \kappa\delta\alpha) =
(\delta\alpha,\, \beta\gamma,\, \lambda\mu\beta\gamma).
\]
If we again form the greatest common divisors of the indices $k = \delta\alpha,\, l = \beta\gamma,\, m = \lambda\mu\beta\gamma$ here, we obtain:
\[
K = \beta\gamma, \quad
L = 0, \quad
M = 0;
\]
so that
\[
(\delta\alpha,\, \beta\gamma,\, \kappa\delta\alpha) =
\beta\gamma \mid \delta\alpha + \kappa\delta\alpha \mid \beta\gamma
+ \beta\gamma \mid \kappa\delta\alpha,
\]
and this is $\equiv \beta\gamma \mid \delta\alpha \bmod 2$, since of the three indices $\kappa\delta\alpha$, $\beta\gamma$, $\kappa\delta\alpha\beta\gamma$, two are odd and the third even. Accordingly, we obtain:
\[
c_{0}c_{\kappa\lambda\mu}
\, \Theta _{\kappa}\, \Theta _{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
c_{\kappa\beta\gamma}c_{\kappa\alpha\delta}
\, \Theta _{\beta\gamma}\, \Theta _{\alpha\delta}\right\},
\]
or:
\[
e_{\kappa\lambda\mu} l_{\kappa} l_{\lambda\mu}
\sigma_{\kappa}\sigma_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
e_{\kappa\beta\gamma} e_{\kappa\alpha\delta}
l_{\beta\gamma} l_{\alpha\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\}.
\]
We must now transform the coefficient:
\[
Q = \frac{e_{\kappa\beta\gamma} e_{\kappa\alpha\delta} l_{\beta\gamma} l_{\alpha\delta}}
{e_{\kappa\lambda\mu} l_{\kappa} l_{\lambda\mu}}.
\]
We first form:
\[
q = \frac{e_{\kappa\beta\gamma} l_{\beta\gamma}}
{l_{\kappa}}.
\]
By formulas~\FR{30-68}{(68)} and \FR{34-79}{(79)} of the first part:
\[
e_{\kappa\beta\gamma} =
\frac{ee_{\kappa\beta} e_{\kappa\gamma} e_{\beta\gamma}}
{re_{\kappa} e_{\beta} e_{\gamma} l_{\kappa} l_{\beta} l_{\gamma} f_{\kappa\beta\gamma}}, \quad
l_{\beta\gamma} =
\frac{fg_{\beta}g_{\gamma}}
{rg^2l_{\beta} l_{\gamma} e_{\beta\gamma}};
\]
hence:
\[
q = \frac{f e e_{\kappa\beta} e_{\kappa\gamma} g_{\beta} g_{\gamma}}
{r^2 g^2 e_{\kappa} e_{\beta} e_{\gamma} l^2_{\kappa} l^2_{\beta} l^2_{\gamma} f_{\kappa\beta\gamma}}.
\]
Now, by \FR{30-69}{(69)},
\[
e_{\kappa} l^2_{\kappa} =
 -r^4 l^2 g_{\kappa}.
\]
Therefore:
\[
e_{\kappa} e_{\beta} e_{\gamma} l^2_{\kappa} l^2_{\beta} l^2_{\gamma} =
- r^{12} l^6 g_{\kappa}g_{\beta}g_\gamma{},
\]
hence:
\[
q = \frac{-f e e_{\kappa\beta} e_{\kappa\gamma}}
{r^{14} l^6 g^2 g_{\kappa} f_{\kappa\beta\gamma}}.
\]

But by \FR{31-71}{(71)} and \FR{31-72}{(72)}:
\[
-e = \frac{f^4}{g^5}, \quad r^{14} l^6 = \frac{f^6}{g^8};
\]
consequently:
\[
q = \frac{g}{f}
\ \frac{e_{\kappa\beta} e_{\kappa\gamma}}
{g_{\kappa} f_{\kappa\beta\gamma}}.
\]
Now, since
\[
Q = \frac{e_{\kappa\beta\gamma} l_{\beta\gamma}}
{l_{\kappa}}\cdot
\frac{e_{\kappa\alpha\delta} l_{\alpha\delta}}
{l_{\kappa}}\cdot
\frac{l_{\kappa}}
{e_{\kappa\lambda\mu} l_{\lambda\mu}},
\]
\Pg{43} we obtain:
\[
Q = \frac{g}{f}\
\frac{e_{\kappa\beta}e_{\kappa\gamma}e_{\kappa\alpha}e_{\kappa\delta}}
{g_{\kappa}e_{\kappa\lambda}e_{\kappa\mu}}\cdot
\frac{f_{\kappa\lambda\mu}}
{f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}}.
\]
But:
\[
e_{\kappa\beta}e_{\kappa\gamma}e_{\kappa\alpha}e_{\kappa\delta}e_{\kappa\lambda}e_{\kappa\mu} =
e^2_{\kappa} =
\frac{f^3}{g^5}f_{\kappa}g^5_{\kappa},
\]
\[
e^2_{\kappa\lambda}e^2_{\kappa\mu} =
\frac{f^2}{g^4}g^4_{\kappa}g^2_{\lambda}g^2_{\mu}f_{\kappa\lambda}f_{\kappa\mu};
\]
hence we obtain:
\[
Q = \frac{f_{\kappa}f_{\kappa\lambda\mu}}
{g^2_{\lambda}g^2_{\mu}f_{\kappa\lambda}f_{\kappa\mu}f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}}.
\]
Now, if we expand the products $f_{\kappa},\, f_{\kappa\lambda},\, f_{\kappa\mu}$, we have:
\[
\frac{f_{\kappa}f_{\kappa\lambda\mu}}
{f_{\kappa\lambda}f_{\kappa\mu}} =
f_{\kappa\alpha\beta}f_{\kappa\alpha\gamma}f_{\kappa\alpha\delta}f_{\kappa\beta\gamma}
f_{\kappa\beta\delta}f_{\kappa\gamma\delta};
\]
consequently we obtain:
\[
Q = \frac{f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}}
{g^2_{\lambda}g^2_{\mu}}.
\]

With this transformation of the coefficients, the equation we established takes the following form:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\} =
g^2_{\lambda}g^2_{\mu}\sigma_{\kappa}\sigma_{\lambda\mu}.
\]
We have now obtained the following system of relations:
\FA{43-4}\[
\tag{4}
\left\{
\begin{aligned}
&(\text{A})\quad\SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
\sigma_{\alpha}\sigma_{\alpha\kappa}\right\} = 0,\\
&(\text{B})\quad\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}}{f_{\beta\mu\nu}f_{\gamma\mu\nu}}\
\frac{\sigma_{\alpha\kappa}\sigma_{\alpha\lambda}}{g_{\beta}g_{\gamma}g^2_{\mu}g^2_{\nu}}\right\} =
\sigma_{\kappa}\sigma_{\lambda},\\
&(\text{C})\quad\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
\sigma_{\beta\gamma}\sigma_{\alpha\delta}\right\} =
g^2_{\lambda}g^2_{\mu}\sigma_{\kappa}\sigma_{\lambda\mu}.\\
\end{aligned}
\right.
\]

\Sect{2-3}{§~3}{}{§ 3 [The products σκσλσκλ in terms of six quantities L]}

We start from the first equation of this system. We denote the product $\sigma_{\kappa}\sigma_{\lambda}\sigma_{\kappa\lambda}$ by $\phi_{\kappa\lambda}$:
\[
\sigma_{\kappa}\sigma_{\lambda}\sigma_{\kappa\lambda} =
\phi_{\kappa\lambda}(\kappa\lessgtr\lambda).
\]

Equation~\FR{43-4}{(A)} then shows that the four quantities $\phi_{\alpha\kappa}$, $\phi_{\beta\kappa}$, $\phi_{\gamma\kappa}$, $\phi_{\delta\kappa}$ satisfy a linear equation
\[
\SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\right\} = 0\\.
\]
It follows that the $21$ quantities $\phi_{\kappa\lambda}$ can be expressed linearly in terms of six of them. For $\phi_{15},\, \phi_{16},\, \phi_{17}$ can be expressed in terms of $\phi_{12},\, \phi_{13},\, \phi_{14}$; $\phi_{25},\, \phi_{26},\, \phi_{27}$ in terms of $\phi_{12},\, \phi_{23},\, \phi_{24}$; and $\phi_{35},\, \phi_{36},\, \phi_{37}$ in terms of $\phi_{13},\, \phi_{23},\, \phi_{34}$; finally, $\phi_{56}$, $\phi_{57}$, $\phi_{67}$ can be expressed in terms of those \Pg{44} already expressed. Thus in the end all the $\phi_{\kappa\lambda}$ become linear functions of $\phi_{12},\, \phi_{13},\, \phi_{14},\, \phi_{23},\, \phi_{24},\, \phi_{34}$. To preserve the symmetry, however, we shall express the $21$ quantities $\phi_{\kappa\lambda}$ in terms of six new quantities that are independent of the indices.

If we form a quadratic form:
\[
\xi^2 L_{11} + 2\xi\eta L_{12} + 2\xi\zeta L_{13} + \eta^2L_{22} + 2\eta\zeta L_{23} + \zeta^2L_{33},
\]
and substitute in it, for $\xi$, $\eta$, $\zeta$, the common systems of values of the two equations $a_{\kappa}\xi + b_{\kappa}\eta + c_{\kappa}\zeta = 0$, $a_{\lambda}\xi + b_{\lambda}\eta + c_{\lambda}\zeta = 0$:
\[
  \xi = b_{\kappa}c_{\lambda} - c_{\kappa}b_{\lambda}, \quad
  \eta = c_{\kappa}a_{\lambda} - a_{\kappa}c_{\lambda}, \quad
  \zeta = a_{\kappa}b_{\lambda} - b_{\kappa}a_{\lambda},
\]
then it can be shown that the same equations hold among the $21$ expressions $\Phi_{\kappa\lambda}$ thus obtained as among the quantities $\phi_{\kappa\lambda}$. For this purpose we form the sum
\[
S = \SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa} \Phi_{\alpha\kappa}\right\}
\]
and regard $a_{\delta}$, $b_{\delta}$, $c_{\delta}$ in it as variables, but the other parameters and the quantities $L$ as constants. If we then put $a_{\delta} = a_{\alpha}$, $b_{\delta} = b_{\alpha}$, $c_{\delta} = c_{\alpha}$, the factor
\[
f_{\delta\alpha\kappa} = (-1)^{\delta \mid \alpha\kappa\,+\,\alpha \mid \kappa}
\begin{vmatrix}
  a_{\delta}    &b_{\delta}    &c_{\delta}  \\
  a_{\alpha}    &b_{\alpha}    &c_{\alpha}  \\
  a_{\kappa} &b_{\kappa} &c_{\kappa}
\end{vmatrix}
\]
of the second and third terms vanishes. The given sum therefore reduces to the following:
\[
S = (-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa} \Phi_{\alpha\kappa} +
(-1)^{\alpha\beta\gamma \mid \delta}
f_{\beta\gamma\kappa} f_{\gamma\alpha\kappa} f_{\alpha\beta\kappa} \Phi_{\delta\kappa}.
\]
Now, under the assumption made:
\begin{gather*}
f_{\gamma\delta\kappa} = (-1)^{\alpha\delta \mid \gamma\kappa} f_{\gamma\alpha\kappa}, \quad
f_{\delta\beta\kappa} = (-1)^{\alpha\delta \mid \beta\kappa} f_{\alpha\beta\kappa}, \\
\Phi_{\alpha\kappa} = \Phi_{\delta\kappa};
\end{gather*}
thus
\[
S = ((-1)^{\beta\gamma\delta \mid \alpha +\alpha\delta \mid \gamma\kappa
+\alpha\delta \mid \beta\kappa} + (-1)^{\alpha\beta\gamma \mid \delta})
f_{\beta\gamma\kappa} f_{\gamma\alpha\kappa} f_{\alpha\beta\kappa} \Phi_{\delta\kappa}.
\]
But
\[
\beta\gamma\delta \mid \alpha +\alpha\delta \mid \gamma\kappa +\alpha\delta \mid \beta\kappa \equiv
1 + \alpha\beta\gamma \mid \delta \bmod 2;
\]
consequently $S = 0$. -- It can likewise be shown that $S$ vanishes if we put $(a_{\delta},\, b_{\delta},\, c_{\delta})$ $= (a_{\beta},\, b_{\beta},\, c_{\beta})$ or $= (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$. Finally, it is plain that every term of $S$ vanishes, and does so to the second order, when $(a_{\delta},\, b_{\delta},\, c_{\delta}) =(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ is put. But $S$ is a homogeneous quadratic function of $(a_{\delta},\, b_{\delta},\, c_{\delta})$; since it vanishes to the second order at one place and also vanishes at three other independent places, it must be \Example{35}identically zero. This proves the stated theorem.

It follows that all $21$ quantities $\Phi_{\kappa\lambda}$ are the same functions of $\Phi_{12}$, $\Phi_{13} \cdots\Phi_{34}$ as $\phi_{\kappa\lambda}$ are of $\phi_{12}$, $\phi_{13} \cdots \phi_{34}$. It follows \Pg{45} that if we determine the six quantities $L$ so that the six linear equations
\[
\phi_{12} = \Phi_{12};\
\phi_{13} = \Phi_{13} \cdots, \
\phi_{34} = \Phi_{34}
\]
are satisfied, then $\phi_{\kappa\lambda} = \Phi_{\kappa\lambda}$ in general. The $21$ quantities $\phi_{\kappa\lambda} = \sigma_{\kappa} \sigma_{\lambda} \sigma_{\kappa\lambda}$ are thus represented in the following form:
\FA{45-5}\[
\tag{5}
 \left\{
 \begin{aligned}
 \phi_{\kappa\lambda} &= \xi^2 L_{11} + 2\xi\eta L_{12}
 + 2\xi\zeta L_{13} + \eta^2 L_{22} + 2\eta\zeta L_{23}
 + \zeta^2 L_{33}   \\
 \xi  &= b_{\kappa}c_{\lambda} - c_{\kappa}b_{\lambda}, \quad
 \eta  = c_{\kappa}a_{\lambda} - a_{\kappa}c_{\lambda}, \quad
 \zeta = a_{\kappa}b_{\lambda} - b_{\kappa}a_{\lambda}.
\end{aligned}
\right.
\]

\Sect{2-4}{§~4}{}{§ 4 [The quantities φ, χ, ψ]}

We now introduce several new notations. We denote the product of all seven quantities $\sigma_1,\, \sigma_2 \cdots \sigma_7$ by $\widetilde{\omega}$; the product of $\sigma_{\kappa\lambda}$ and those five of the quantities $\sigma_1,\, \sigma_2 \cdots \sigma_7$ whose indices differ from $\kappa$ and $\lambda$ by $\chi_{\kappa\lambda}$; and finally the product of $\widetilde{\omega}$ and the square of any one of the $28$ odd $\sigma$-functions, $ \widetilde{\omega} \sigma_m^2$, by $\psi_m$. Thus:
\FA{45-6}\[
\tag{6}
\left\{\begin{aligned}
\widetilde{\omega}
 &= \sigma_1 \sigma_2 \sigma_3 \sigma_4 \sigma_5 \sigma_6 \sigma_7 \\
\phi_{\kappa\lambda}
 &=  \sigma_{\kappa} \sigma_{\lambda} \sigma_{\kappa\lambda}   \\
\chi_{\kappa\lambda}
 &= \sigma_{\alpha} \sigma_{\beta} \sigma_{\gamma} \sigma_{\mu}
    \sigma_{\nu} \sigma_{\kappa\lambda}
  = \frac{\widetilde{\omega} \sigma_{\kappa\lambda}}
         {\sigma_{\kappa} \sigma_{\lambda}}       \\
\psi_m &= \widetilde{\omega} \sigma_m^2.
\end{aligned} \right.
\]
Then $\phi_{\kappa\lambda}$ is a product of three $\sigma$-functions, $\chi_{\kappa\lambda}$ a product of six, and $\psi_m$ a product of nine, and obviously
\[
 \psi_{\kappa\lambda} = \phi_{\kappa\lambda} \chi_{\kappa\lambda}.
\]

If we substitute these expressions into the second and third of equations~\FR{43-4}{(4)}, we obtain:
\FA{45-7}\[
\tag{7}
\left\{\begin{aligned}
&\text{(A)} \quad \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 f_{\kappa\gamma\alpha} f_{\kappa\beta\delta}
 f_{\kappa\alpha\beta} f_{\kappa\gamma\delta}
 \phi_{\beta\gamma} \phi_{\alpha\delta} \right\}
 = g_{\lambda}^2 g_{\mu}^2 \chi_{\lambda\mu}, \\
&\text{(B)} \quad \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha}
 \frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda}
        \phi_{\alpha\kappa} \chi_{\alpha\lambda}}
      {g_{\beta} g_{\gamma} g_{\mu}^2 g_{\nu}^2
        f_{\beta\mu\nu} f_{\gamma\mu\nu}} \right\}
 = \psi_{\kappa}, \\
&\text{(C)} \quad \phi_{\kappa\lambda} \chi_{\kappa\lambda}
 = \psi_{\kappa\lambda}.
\end{aligned} \right.
\]

We get the first of these equations by multiplying the last formula of system~\FR{36-3}{(3)} by $\sigma_{\alpha} \sigma_{\beta} \sigma_{\gamma} \sigma_{\delta}$, and the second by multiplying \FR{43-4}{(B)} by $\dfrac{\widetilde{\omega} \sigma_{\kappa}}{\sigma_{\lambda}}$. We can now look at these formulas as follows. Equation~\FR{45-5}{(5)} expresses the quantities $\phi$ as homogeneous linear functions of the six quantities $L$. If we substitute these expressions into \FR{45-7}{(A)}, $\chi_{\lambda\mu}$ becomes a homogeneous quadratic function of the same quantities; the last two equations then show that $ \psi_{\kappa},\, \psi_{\kappa\lambda}$ are cubic functions of these quantities. With this in mind, we see from equations~\FR{45-6}{(6)} that not only the square of any quotient of two odd $\sigma$-functions but also, more generally, any product of an arbitrary \Pg{46} number of such quotients $\dfrac{\sigma_{a}}{\sigma_{b}}$, $\dfrac{\sigma_{a'}}{\sigma_{b'}}$, $\dfrac{\sigma_{a''}}{\sigma_{b''}}$, etc., can be represented as a rational function of the ratios of the quantities $L$, provided only that the product's total index $ab\,a'b'\,a''b''\cdots$ is equal to the index $0$. But these formulas also show that there are a great many homogeneous equations among the six quantities $L$, all of the sixth order. For the second and third of equations~\FR{45-6}{(6)} give
\[
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}} =
\frac{\sigma^2_{\beta}\sigma^2_{\lambda}}{\widetilde{\omega}}.
\]
Hence we have
\begin{align*}
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}} \psi_{\kappa} &=
\sigma^2_{\beta}\sigma^2_{\kappa}\sigma^2_{\lambda} =
\frac{\phi_{\beta\kappa}}{\chi_{\beta\kappa}} \psi_{\lambda},\\
\frac{\phi_{\beta\lambda}}{\chi_{\beta\lambda}}
\ \frac{\phi_{\alpha\kappa}}{\chi_{\alpha\kappa}} &=
\frac{\sigma^2_{\beta} \sigma^2_{\lambda} \sigma^2_{\alpha} \sigma^2_{\kappa}}{\widetilde{\omega}^2} =
\frac{\phi_{\beta\kappa}}{\chi_{\beta\kappa}}
\ \frac{\phi_{\alpha\lambda}}{\chi_{\alpha\lambda}};\\
\frac{\phi_{\alpha\beta}}{\chi_{\alpha\beta}}\
\frac{\phi_{\gamma\delta}}{\chi_{\gamma\delta}}\
\frac{\phi_{\lambda\mu}}{\chi_{\lambda\mu}} &=
\frac{\sigma^2_{\alpha}\sigma^2_{\beta}\sigma^2_{\gamma} \sigma^2_{\delta} \sigma^2_{\lambda} \sigma^2_{\mu}}{\widetilde{\omega}^3} =
\frac{1}{\widetilde{\omega}\sigma^2_{\kappa}} =
\frac{1}{\psi_{\kappa}}.
\end{align*}
Therefore, for arbitrary indices,
\FA{46-8}\[
\tag{8}
\left\{
\begin{aligned}
&\phi_{\beta\lambda} \chi_{\beta\kappa}\psi_{\kappa} =
\phi_{\beta\kappa} \chi_{\beta\lambda}\psi_{\lambda},\\
&\phi_{\alpha\kappa} \phi_{\beta\lambda}
 \chi_{\alpha\lambda} \chi_{\beta\kappa} =
\phi_{\alpha\lambda} \phi_{\beta\kappa} \chi_{\alpha\kappa} \chi_{\beta\lambda},\\
&\phi_{\alpha\beta} \phi_{\gamma\delta} \phi_{\lambda\mu}\psi_{\kappa} =
\chi_{\alpha\beta} \chi_{\gamma\delta} \chi_{\lambda\mu};
\end{aligned}
\right..
\]
All these, when we substitute for the quantities $\phi$, $\chi$, $\psi$ their expressions in terms of the $L$, are homogeneous equations of the sixth order among the quantities~$L$. Of course, only two of these equations can be independent of one another; the rest must follow from them.

\Sect{2-5}{§~5}{}{§ 5 [Restriction of the arguments; the functions F, G, H]}

We now break off this more general discussion to see what becomes of the expressions $\phi$, $\chi$, $\psi$ if we restrict the variability of the arguments by imposing an arbitrary relation, to be specified in a moment, among the quantities $L$.

I. \quad By equation~\FR{45-5}{(5)}, $\phi_{\kappa\lambda}$ is represented by a quadratic form. We set its determinant equal to zero:
\FA{46-9}\[
\tag{9}
\begin{vmatrix}
  L_{11} & L_{12} & L_{13}  \\
  L_{21} & L_{22} & L_{23}  \\
  L_{31} & L_{32} & L_{33}
\end{vmatrix}
 = 0.
\]
The quadratic form then splits into a product of two linear factors:
\[
\phi_{\kappa\lambda} = (\xi x + \eta y + \zeta z)(\xi x' + \eta y' + \zeta z');
\]
\Pg{47} or, if we substitute the values of $\xi$, $\eta$, $\zeta$:
\[
\phi_{\kappa\lambda} =
\begin{vmatrix}
  x           &y           &z          \\
  a_{\kappa}  &b_{\kappa}  &c_{\kappa} \\
  a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\begin{vmatrix}
  x'          &y'          &z'          \\
  a_{\kappa}  &b_{\kappa}  &c_{\kappa}  \\
  a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}.
\]

To make the individual factors symmetric with respect to $\kappa$, $\lambda$, we multiply them by the alternating sign $(-1)^{\kappa \mid \lambda}$ and write
\[
(-1)^{\kappa \mid \lambda}
\begin{vmatrix}
x           &y           &z          \\
a_{\kappa}  &b_{\kappa}  &c_{\kappa} \\
a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\text{ as } F(x,\, y,\, z)_{\kappa\lambda}.
\]
Then
\FA{47-10}\[
\tag{10}
\phi_{\kappa\lambda} =
F(x,\, y,\, z)_{\kappa\lambda}
F(x',\, y',\, z')_{\kappa\lambda}.
\]

We may regard $(x,\, y,\, z)$ as the \Example{30}homogeneous coordinates of a variable point in a plane, and $(a_{1},\, b_{1},\, c_{1})\cdots (a_{7}\ b_{7}\ c_{7})$ as those of $7$ fixed points, and denote the points themselves by the numbers $1,\, 2 \cdots7$. Then $F(x,\, y,\, z)_{\kappa\lambda} = 0$ is the equation of the \Example{26}straight line passing through the two points $\kappa$, $\lambda$. This characterizes the function if the value of $F (x,\, y,\, z)_{\kappa\lambda}$ at a third point $\mu$ is also given. Thus $F_{\kappa\lambda}$ is determined by the properties:
\FA{47-11}\[
\tag{11}
\left\{
\begin{aligned}
F_{\kappa\lambda} &= 0 \text{ at the points }\kappa,\, \lambda,\\
&= (-1)^{\mu \mid \kappa\lambda}f_{\mu\kappa\lambda} \text{ at the point } \mu.
\end{aligned}
\right.
\]

II. \quad If in the first of equations~\FR{45-7}{(7)} we substitute for the quantities $\phi$ the expressions just found, writing for brevity $F_{\beta\gamma}$ for $F (x,\, y,\, z)_{\beta\gamma}$ and $F'_{\beta\gamma}$ for $F (x',\, y'$, $z')_{\beta\gamma}$, we obtain:
\[
g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
F_{\beta\gamma}F_{\alpha\delta}F'_{\beta\gamma}F'_{\alpha\delta}\right\}.
\]
If we regard $(x',\, y',\, z')$ as constant, this defines $\chi_{\lambda\mu}$ as a homogeneous quadratic function of $(x,\, y,\, z)$ which obviously vanishes at the four points $\alpha$, $\beta$, $\gamma$, $\delta$. But it also vanishes at the point $\kappa$. For at that point, by \FR{47-11}{(11)}, we have:
\[
F_{\beta\gamma}F_{\alpha\delta} =
(-1)^{\kappa \mid \alpha\beta\gamma\delta} f_{\kappa\beta\gamma} f_{\kappa\alpha\delta}.
\]
The expression on the right therefore becomes:
\[
(-1)^{\kappa \mid \alpha\beta\gamma\delta}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\kappa\alpha\beta}f_{\kappa\gamma\delta}
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
F'_{\beta\gamma}F'_{\alpha\delta}\Sic{41}
\right\}.
\]
We now consider the last factor of this product. If we interchange $(x',\, y',\, z')$ and $(a_{\delta},\, b_{\delta},\, c_{\delta}\Sic{42})$, the factors change as follows:
\[
F'_{\beta\gamma} \text{ into }
(-1)^{\beta\gamma \mid \delta} f_{\delta\beta\gamma}, \quad
F'_{\alpha\delta} \text{ into } - F'_{\alpha\delta}
\]
and the sum therefore becomes: \Pg{48}
\[
 - \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} f_{\delta\beta\gamma}
 F_{\alpha\delta}'
\right\}.
\]
We must show that this sum, which is a linear function of $x'$, $y'$, $z'$, vanishes identically. For this it suffices to show that it vanishes at the three points $\alpha$, $\beta$, $\gamma$. But this follows immediately from \FR{47-11}{(11)}. For if, for example, we set $(x',\, y',\, z') = (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$, we obtain:
\[
F_{\alpha\delta}'
 = (-1)^{\gamma \mid \alpha\delta} f_{\delta\gamma\alpha}, \quad
F_{\beta\delta}'
 = (-1)^{\gamma \mid \beta\delta} f_{\beta\delta\gamma}, \quad
F_{\gamma\delta}' = 0.
\]
Hence:
\begin{align*}
(-1)^{\beta\gamma \mid \alpha} f_{\delta\beta\gamma} F_{\alpha\delta}'
  &= (-1)^{\beta\mid \alpha+\gamma \mid \delta}
     f_{\delta\beta\gamma} f_{\delta\gamma\alpha}\Sic{43},   \\
(-1)^{\gamma\alpha \mid \beta}\Sic{44} f_{\delta\gamma\alpha} F_{\beta\delta}'
  &= (-1)^{\alpha \mid \beta+\gamma \mid \delta}
     f_{\delta\beta\gamma} f_{\delta\gamma\alpha},   \\
(-1)^{\alpha\beta \mid \gamma} f_{\delta\alpha\beta} F_{\gamma\delta}'
  &= 0.
\end{align*}
Thus this sum, and with it the original sum, must be identically zero. The following two relations therefore hold:
\FA{48-a}\[
\tag{a}
 \SumS{\alpha, \beta, \gamma} \left\{
  (-1)^{\beta\gamma \mid \alpha} f_{\beta\gamma\kappa} F_{\alpha\kappa}
  \right\} = 0,
\]
\FA{48-b}\[
\tag{b}
 \SumS{\alpha, \beta, \gamma} \left\{
  (-1)^{\beta\gamma \mid \alpha\delta} F_{\beta\gamma} F_{\alpha\delta}
  \right\} = 0.
\]

It now follows from the last equation that the quadratic function representing $\chi_{\lambda\mu}$ vanishes not only at the points $\alpha$, $\beta$, $\gamma$, $\delta$, but also at the point $\kappa$. This determines $\chi_{\lambda\mu}$ up to a factor independent of $x$, $y$, $z$; and since $\chi_{\lambda\mu}$ is symmetric with respect to the two systems of values, it follows that $\chi_{\lambda\mu}$, like $\phi_{\lambda\mu}$, splits into two factors, one containing only $x$, $y$, $z$, and the other only $x'$, $y'$, $z'$. This decomposition can actually be carried out with the help of the formula we have found. For the moment we denote the products
\[ \begin{split}
& F_{\beta\gamma} F_{\alpha\delta}, \quad
  F_{\gamma\alpha} F_{\beta\delta}, \quad
  F_{\alpha\beta} F_{\gamma\delta} \text{ by } P_1,\, P_2,\, P_3, \\
& F_{\beta\gamma}' F_{\alpha\delta}'
  \text{ etc., by } P_1',\, P_2',\, P_3', \\
& f_{\kappa\beta\gamma} f_{\kappa\alpha\delta}
  \text{ etc., by } p_1,\, p_2,\, p_3,
  \end{split}
\]
and the signs
\[
 (-1)^{\beta\gamma \mid \alpha\delta}, \quad
 (-1)^{\gamma\alpha \mid \beta\delta}, \quad
 (-1)^{\alpha\beta \mid \gamma\delta}
 \text{ by } \epsilon_1,\, \epsilon_2,\, \epsilon_3.
\]
Then obviously:
\begin{align*}
 g_{\lambda}^2 g_{\mu}^2 \chi_{\lambda\mu}
 &= \epsilon_1 p_2 p_3 P_1 P_1'
 + \epsilon_2 p_3 p_1 P_2 P_2'
 + \epsilon_3 p_1 p_2 P_3 P_3',   \\
 \epsilon_1 P_1 &+ \epsilon_2 P_2 + \epsilon_3 P_3 =0,   \\
 \epsilon_1 P_1' &+ \epsilon_2 P_2' + \epsilon_3 P_3' =0,   \\
 \epsilon_1 p_1 &+ \epsilon_2 p_2 + \epsilon_3 p_3\Sic{45} =0,   \\
 & \quad \epsilon_1 \epsilon_2 \epsilon_3 = -1.
  \end{align*}

The next-to-last equation is obtained from \FR{48-b}{(b)} by \Pg{49} setting $(x,\, y,\, z) = (a_{\kappa},\, b_{\kappa}$, $c_{\kappa})$. We now eliminate the quantities $P_3$, $P_3'$, $p_3$. This brings the expression for $g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu}$ to the following form:
\begin{align*}
g^2_{\lambda}g^2_{\mu}\chi_{\lambda\mu} &=
p_2^2P_1P_1' + p_1^2P_2P_2'- p_1p_2(P_1P_2' + P_2P_1')\\
&= (p_2P_1 - p_1P_2)(p_2P_1' - p_1P_2').
\end{align*}
We now denote the function of the second degree
\[
(-1)^{\alpha \mid \beta+\delta \mid \gamma}\frac{p_2P_1-p_1P_2}{g_{\lambda}g_{\mu}}
\text{ by }G(x,\, y,\, z).
\]
Then
\[
\chi_{\lambda\mu} = G(x,\, y,\, z) G(x',\, y',\, z').
\]
The function of the second degree $G(x,\, y,\, z)$ has, as we have proved, the property of vanishing at the five points other than $\lambda,\, \mu$. At the point $\lambda$ itself, as follows from \FR{47-11}{(11)}, we have:
\[
P_1 = (-1)^{\lambda \mid \alpha\beta\gamma\delta}f_{\lambda\beta\gamma}f_{\lambda\alpha\delta}, \quad
P_2 = (-1)^{\lambda \mid \alpha\beta\gamma\delta}f_{\lambda\gamma\alpha}f_{\lambda\beta\delta}.
\]
Hence we obtain:
\begin{gather*}
f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}f_{\lambda\beta\gamma}f_{\lambda\alpha\delta} -
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}f_{\lambda\gamma\alpha}f_{\lambda\beta\delta}\\
 = (-1)^{\lambda \mid \kappa\lambda\mu+\alpha \mid \beta+\delta \mid \gamma}
g_{\lambda}g_{\mu}G(a_{\lambda},\, b_{\lambda},\, c_{\lambda}).
\end{gather*}

But by \FR{36-3}{(3)} the expression on the left is
\[
= (-1)^{\alpha \mid \beta+\delta \mid\gamma +\lambda \mid\, \kappa}g_{\mu};
\]
and consequently:
\[
G(a_{\lambda}, b_{\lambda}, c_{\lambda}) = \frac{(-1)^{\lambda \mid\lambda\mu}}{g_{\lambda}}.
\]
Similarly:
\[
G(a_{\mu}, b_{\mu}, c_{\mu}) = \frac{(-1)^{\mu \mid\lambda\mu}}{g_{\mu}}.
\]

The function $G (x,\, y,\, z)$ is thus characterized by seven conditions. These are symmetric with respect to the two indices $\lambda$, $\mu$ on the one hand and to the other indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\kappa$ on the other. We can therefore denote this function by $G (x,\, y,\, z)_{\lambda\mu}$. We thus obtain:
\FA{49-12}\[
\tag{12}
\chi_{\lambda\mu} = G(x,\, y,\, z)_{\lambda\mu} \, G(x',\, y',\, z')_{\lambda\mu},
\]
where the function $G_{\lambda\mu}$ is defined by the equation:
\FA{49-c}\[
\tag{c}
(-1)^{\alpha \mid \beta+\delta \mid \gamma}
(f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}\Sic{49}F_{\beta\gamma}F_{\alpha\delta} -
f_{\kappa\beta\gamma}f_{\kappa\alpha\delta}F_{\gamma\alpha}F_{\beta\delta}) =
g_{\lambda}g_{\mu}G_{\lambda\mu},
\]
and also by the properties:
\FA{49-13}\[
\tag{13}
\left\{
\begin{aligned}
G_{\lambda\mu} &= 0 \text{ at the points } \alpha,\, \beta,\, \gamma,\, \delta,\, \kappa,\\
&= \frac{(-1)^{\lambda \mid \lambda\mu}}{g_{\lambda}} \text{ at the point }\lambda.
\end{aligned}
\right.
\]

To equations~\FR{48-b}{(b)} and \FR{49-c}{(c)} we shall add two related equations. The six quantities
\[
G_{\lambda\mu}, \quad
G_{\mu\kappa}, \quad
G_{\kappa\lambda}, \quad
F_{\beta\gamma}F_{\alpha\delta}, \quad
F_{\gamma\alpha}F_{\beta\delta}, \quad
F_{\alpha\beta}F_{\gamma\delta}
\]
\Pg{50} are all functions of the second order that vanish at the four points $\alpha$, $\beta$, $\gamma$, $\delta$. There must therefore be a linear equation among any three of them. Hence $F_{\beta\gamma} F_{\alpha\delta}$ must also be expressible linearly in terms of $G_{\kappa\mu}$, $G_{\lambda\mu}$, and finally there must be a linear equation among $G_{\lambda\mu}$, $G_{\kappa\mu}$, $G_{\kappa\lambda}$. To determine the coefficients of the equation
\[
F_{\beta\gamma} F_{\alpha\delta} =
AG_{\kappa\mu} + BG_{\kappa\lambda}
\]
we set $(x,\, y,\, z) = (a_{\mu},\, b_{\mu},\, c_{\mu})$; then
\[
F_{\beta\gamma} F_{\alpha\delta} =
(-1)^{\mu \mid \beta\gamma\alpha\delta} f_{\mu\beta\gamma} f_{\mu\alpha\delta}, \quad
G_{\kappa\mu} = \frac{(-1)^{\mu \mid \kappa\mu}}{g_{\mu}}, \quad
G_{\kappa\lambda} = 0.
\]
Hence:
\[
A = (-1)^{\mu \mid \beta\gamma\alpha\delta\kappa\mu} g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta} =
(-1)^{\mu \mid \lambda} g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta}.
\]
Similarly,
\[
B = (-1)^{\lambda \mid \mu} g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta};
\]
so we obtain:
\FA{50-d}\[
\tag{d}
F_{\beta\gamma} F_{\alpha\delta} =
(-1)^{\lambda \mid \mu}(g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta} G_{\kappa\lambda} -
g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta} G_{\kappa\mu}).
\]
The coefficients of the equation
\[
AG_{\lambda\mu} + BG_{\mu\kappa} + CG_{\kappa\lambda} = 0
\]
are determined in the same way; for $(x,\, y,\, z) = (a_{\mu},\, b_{\mu},\, c_{\mu})$ it becomes:
\[
(-1)^{\mu \mid \lambda\mu}\frac{A}{g_{\mu}} +(-1)^{\mu \mid \mu\kappa}\frac{B}{g_{\mu}} = 0.
\]
We may therefore put:
\[
A = (-1)^{\lambda\mu \mid \kappa}, \quad
B = (-1)^{\mu\kappa \mid \lambda}, \quad
C = (-1)^{\kappa\lambda \mid \mu};
\]
so that the formula takes the form:
\FA{50-e}\[
\tag{e}
(-1)^{\lambda\mu \mid \kappa} G_{\lambda\mu} +
(-1)^{\mu\kappa \mid \lambda} G_{\mu\kappa} +
(-1)^{\kappa\lambda \mid \mu} G_{\kappa\lambda} = 0.
\]

The four identities $b$, $c$, $d$, $e$ completely determine the form of the relations among the six quantities we have set out, just as equation~\FR{48-a}{(a)} determines the form of the relations among
\[
 F_{\alpha\kappa},\, F_{\beta\kappa},\, F_{\gamma\kappa},\,
 F_{\delta\kappa},\, F_{\lambda\kappa},\, F_{\mu\kappa}.
\]

III. \quad We now substitute the values found for the 56 quantities $\phi_{\kappa\lambda}$, $\chi_{\kappa\lambda}$ into the expression for $\psi_{\kappa}$:
\[
\psi_{\kappa} = \SumS{\alpha,\beta,\gamma}
\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} F_{\alpha\kappa} G_{\alpha\lambda}
F'_{\alpha\kappa} G'_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g^2_{\mu} g^2_{\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\right\}.
\]

If we regard this expression as depending on $(x,\, y,\, z)$ alone, taking $x'$, $y'$, $z'$ as constants, it is a homogeneous function of the third order. If we consider any one of the quantities making up the sum, for example $F_{\alpha\kappa} G_{\alpha\lambda}$, we \Pg{51} see that it vanishes to the first order at the points $\alpha$, $\beta$, $\gamma$, $\mu$, $\nu$, but to the second order at the place $\kappa$. For at the place $\kappa$ both $F_{\alpha\kappa}$ and $G_{\alpha\lambda}$ vanish, at the place $\alpha$ it is $F_{\alpha\kappa}$ that vanishes, and at the places $\beta$, $\gamma$, $\mu$, $\nu$ it is $G_{\alpha\lambda}$. These properties are common to all three terms of the sum and thus carry over to the entire expression. In addition, however, we must show that the entire expression also vanishes at the place $\lambda$. At this place:
\[
F_{\alpha\kappa} = (-1)^{\lambda \mid \alpha\kappa} f_{\alpha\kappa\lambda}, \quad
G_{\alpha\lambda} = \frac{(-1)^{\lambda \mid \alpha\lambda}}{g_{\lambda}}.
\]
Hence:
\[
\psi_{\kappa} = \SumS{\alpha,\beta,\gamma}
\left\{
(-1)^{\beta\gamma \mid \alpha+\lambda \mid \kappa\lambda}
\frac{f_{\alpha\kappa\lambda} f_{\beta\kappa\lambda} f_{\gamma\kappa\lambda} F'_{\alpha\kappa} G'_{\alpha\lambda}}
{g_{\beta} g_{\gamma} g_{\lambda} g^2_{\mu} g^2_{\nu} f_{\beta\mu\nu} f_{\gamma\mu\nu}}
\right\}.
\]

What is required will therefore be proved if we show that the identity
\FA{51-f}\[
\tag{f}
\SumS{\alpha,\beta,\gamma}
\left\{ (-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda} \right\} = 0\Sic{50}
\]
holds. Now by formula~\FR{49-c}{(c)} we have:
\[
f_{\beta\mu\nu} f_{\gamma\kappa\nu} F_{\beta\kappa} F_{\gamma\mu} -
f_{\gamma\mu\nu} f_{\beta\kappa\nu} F_{\beta\mu} F_{\gamma\kappa} =
(-1)^{\beta \mid \gamma+\kappa \mid \mu} g_{\alpha} g_{\lambda} G_{\alpha\lambda}.
\]

We multiply this equation by $f_{\alpha\mu\nu} F_{\alpha\kappa}$ and then interchange the indices $\alpha,\, \beta,\, \gamma$ \Example{16}cyclically. In doing so we can replace $(-1)^{\beta \mid \gamma}$ by $\epsilon(-1)^{\beta\gamma \mid \alpha}$; the value of the symbol $\epsilon$ is then alternating in $\alpha$, $\beta$, $\gamma$ and so remains unchanged under cyclic interchange of these indices. This gives us three equations; the first is
\begin{gather*}
f_{\alpha\mu\nu} F_{\alpha\kappa} f_{\beta\mu\nu} F_{\beta\kappa} f_{\gamma\kappa\nu} F_{\gamma\mu} -
f_{\gamma\mu\nu} F_{\gamma\kappa} f_{\alpha\mu\nu} F_{\alpha\kappa} f_{\beta\kappa\nu} F_{\beta\mu}\\
= (-1)^{\kappa \mid \mu}\epsilon g_{\lambda}(-1)^{\beta\gamma \mid \alpha}
g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda}.
\end{gather*}
If we add these three equations, the left-hand side is obviously zero, while on the right-hand side we find the same expression as in equation~\FR{51-f}{(f)}, only multiplied by a constant. This proves equation~\FR{51-f}{(f)}.

If we now set $(x,\, y,\, z) = (a_{\lambda},\, b_{\lambda},\, c_{\lambda})$ in it, we also obtain the equation between the parameters:
\FA{51-fp}\[
\tag{f$'$}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\kappa\lambda} f_{\alpha\mu\nu}
\right\} = 0.
\]

This shows not only that $\psi_{\kappa}$, like the expressions we considered earlier, must split into two factors, but also that we can carry out this decomposition directly. We introduce the following abbreviations. Let
\[
\frac{F_{\alpha\kappa} G_{\alpha\lambda}}{f_{\alpha\kappa\lambda}}, \quad
\frac{F_{\beta\kappa} G_{\beta\lambda}}{f_{\beta\kappa\lambda}}, \quad
\frac{F_{\gamma\kappa}
G_{\gamma\lambda}}{f_{\gamma\kappa\lambda}}
\]
\Pg{52} be denoted by $M_{\alpha}$, $M_{\beta}$, $M_{\gamma}$, the corresponding functions of $(x',\, y',\, z')$ by $M_{\alpha}'$, $M_{\beta}'$, $M_{\gamma}'$, the quantities
\[
g_{\alpha}f_{\alpha\kappa\lambda}f_{\alpha\mu\nu}, \quad
g_{\beta}f_{\beta\kappa\lambda}f_{\beta\mu\nu}, \quad
g_{\gamma}f_{\gamma\kappa\lambda}f_{\gamma\mu\nu}
\]
by $m_{\alpha}$, $m_{\beta}$, $m_{\gamma}$, and finally the signs
\[
(-1)^{\beta\gamma \mid \alpha}, \quad
(-1)^{\gamma\alpha \mid \beta}, \quad
(-1)^{\alpha\beta \mid \gamma} \text{ by }\epsilon_{\alpha},\, \epsilon_{\beta},\, \epsilon_{\gamma}.
\]
Then:
\[
\psi_{\kappa} = \frac{f_{\alpha\kappa\lambda}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}
(\epsilon_{\alpha}m_{\alpha}M_{\alpha}M_{\alpha}'+\cdots+
\epsilon_{\gamma}m_{\gamma}M_{\gamma}M'_{\gamma})}
{f_{\alpha\mu\nu}f_{\beta\mu\nu}f_{\gamma\mu\nu}g_{\alpha}g_{\beta}g_{\gamma}g^2_{\mu}g^2_{\nu}},
\]
\[
\epsilon_{\alpha}\epsilon_{\beta}\epsilon_{\gamma} = -1,
\]
and, by formulas~(\FR{51-f}{f}, \FR{51-fp}{f$'$}):
\begin{align*}
\epsilon_{\alpha}m_{\alpha}M_{\alpha} &+
\epsilon_{\beta}m_{\beta}M_{\beta} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha}M'_{\alpha} &+
\epsilon_{\beta}m_{\beta}M'_{\beta} +
\epsilon_{\gamma}m_{\gamma}M'_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha} &+
\epsilon_{\beta}m_{\beta} +
\epsilon_{\gamma}m_{\gamma} = 0.
\end{align*}
We use the last three equations to eliminate the quantities $m_{\gamma}$, $M_{\gamma}$, $M'_{\gamma}$ from the expression
\[
\epsilon_{\alpha}m_{\alpha}M_{\alpha}M'_{\alpha} +
\epsilon_{\beta}m_{\beta}M_{\beta}M'_{\beta} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma}M'_{\gamma} = M.
\]
This gives:
\[
\begin{split}
&\epsilon_{\gamma}m_{\gamma}M = (\epsilon_{\alpha}m_{\alpha}M_{\alpha} + \epsilon_{\beta}m_{\beta}M_{\beta})
(\epsilon_{\alpha}m_{\alpha}M'_{\alpha} + \epsilon_{\beta}m_{\beta}M'_{\beta})\\
&- (\epsilon_{\alpha}m_{\alpha} + \epsilon_{\beta}m_{\beta})
(\epsilon_{\alpha}m_{\alpha}M_{\alpha}M'_{\alpha} +
\epsilon_{\beta}m_{\beta}M_{\beta}M'_{\beta})\\
&= \epsilon_{\gamma}m_{\alpha}m_{\beta}
(M_{\alpha}M'_{\alpha} + M_{\beta}M'_{\beta} -
M_{\alpha}M'_{\beta}-M_{\beta}M'_{\alpha}).
\end{split}
\]
Hence:
\[
M = \frac{m_{\alpha}m_{\beta}}{m_{\gamma}}
(M_{\alpha} - M_{\beta})(M'_{\alpha} - M'_{\beta}).
\]
Substituting this into the expression for $\psi_{\kappa}$ and giving the constants $m_{\alpha}$, $m_{\beta}$, $m_{\gamma}$ their values, we obtain:
\[
\psi_{\kappa} = \frac{f^2_{\alpha\kappa\lambda}f^2_{\beta\kappa\lambda}\Sic{52}(M_{\alpha} - M_{\beta})(M'_{\alpha} - M'_{\beta})}
{f^2_{\gamma\mu\nu}g^2_{\gamma}g^2_{\mu}g^2_{\nu}},
\]
or, on putting:
\[
(-1)^{\beta \mid \alpha}\frac{f_{\alpha\kappa\lambda}f_{\beta\kappa\lambda}(M_{\alpha} - M_{\beta})}
{g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}} =
H(x,\, y,\, z),
\]
\[
\psi_{\kappa} = H(x,\, y,\, z)H(x',\, y',\, z').
\]
This newly defined expression
\[
H(x,\, y,\, z) = (-1)^{\beta \mid \alpha}\frac{f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda}}
{g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}}
\]
is a cubic function of $(x,\, y,\, z)$, vanishing at all seven places, but to the second order at the place $\kappa$. It is symmetric with respect to the three indices $\gamma$, $\mu$, $\nu$ on the one hand and $\alpha$, $\beta$ on the other; but it is easy to see that its value also remains unchanged if we interchange $\alpha$ or $\beta$ with $\gamma$, $\mu$, or $\nu$. For example, let us interchange $\alpha$ and $\gamma$. From the equations \Pg{53}
\begin{align*}
\epsilon_{\alpha}m_{\alpha}M_{\alpha} &+
\epsilon_{\beta}m_{\beta}M_{\beta}\Sic{53} +
\epsilon_{\gamma}m_{\gamma}M_{\gamma} = 0,\\
\epsilon_{\alpha}m_{\alpha} &+
\epsilon_{\beta}m_{\beta} +
\epsilon_{\gamma}m_{\gamma} =0
\end{align*}
it follows:
\[
\epsilon_{\alpha}m_{\alpha}(M_{\alpha} - M_{\beta}) +
\epsilon_{\gamma}m_{\gamma}(M_{\gamma} - M_{\beta}) = 0.
\]
Hence:
\[
M_{\alpha} - M_{\beta} = \epsilon_{\beta}\frac{m_{\gamma}}{m_{\alpha}}(M_{\gamma} - M_{\beta}),
\]
or:
\[
(-1)^{\beta \mid \alpha}(M_{\alpha} - M_{\beta}) =
(-1)^{\beta \mid \gamma}
\frac{m_{\gamma}}{m_{\alpha}}(M_{\gamma} - M_{\beta}).
\]
This gives:
\[
H(x,\, y,\, z) = (-1)^{\beta \mid \gamma}\frac{f_{\gamma\kappa\lambda}f_{\beta\kappa\lambda}}
{g_{\alpha}g_{\mu}g_{\nu}f_{\alpha\mu\nu}}(M_{\gamma} - M_{\beta}).
\]

Thus the value of $H(x,\, y,\, z)$ remains unchanged under any interchange of the indices $\alpha,\, \beta,\, \gamma,\, \mu,\, \nu$ among themselves. But we must show that the same holds if we interchange one of these indices with $\lambda$. To this end we multiply the equation
\[
f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda} =
(-1)^{\beta \mid \alpha}g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}H
\]
by $F_{\gamma\nu}$. By formula~\FR{50-d}{(d)} we then have
\begin{align*}
F_{\alpha\kappa}F_{\gamma\nu} &= (-1)^{\lambda \mid \mu}
(g_{\lambda}f_{\lambda\alpha\kappa}f_{\lambda\gamma\nu}G_{\beta\lambda} -
g_{\mu}f_{\mu\alpha\kappa}f_{\mu\gamma\nu}G_{\beta\mu}),\\
F_{\beta\kappa}F_{\gamma\nu} &= (-1)^{\lambda \mid \mu}
(g_{\lambda}f_{\lambda\beta\kappa}f_{\lambda\gamma\nu}G_{\alpha\lambda} -
g_{\mu}f_{\mu\beta\kappa}f_{\mu\gamma\nu}G_{\alpha\mu}).
\end{align*}
If we substitute these expressions, the terms multiplied by $g_{\lambda}$ cancel each other, and we obtain:
\[
f_{\beta\kappa\lambda}f_{\alpha\kappa\mu}G_{\alpha\lambda}G_{\beta\mu} -
f_{\alpha\kappa\lambda}f_{\beta\kappa\mu}G_{\beta\lambda}G_{\alpha\mu} =
(-1)^{\beta \mid \alpha+\mu \mid \lambda}g_{\gamma}g_{\nu}F_{\gamma\nu}H.
\]
This representation of $H$ is symmetric with respect to $\lambda$ and $\mu$. Since we can therefore interchange all indices other than $\kappa$ in the expression for the function $H(x,\, y,\, z)$ without changing its value, we may denote this function of the third order by $H(x,\, y,\, z)_{\kappa}$. Thus we obtain:
\FA{53-14}\[
\tag{14}
\psi_{\kappa} = H(x,\, y,\, z)_{\kappa} \, H(x',\, y',\, z')_{\kappa},
\]
and we can regard $H_{\kappa}$ as defined by either of the two equations:
\FA{53-g}\[
\tag{g}
f_{\beta\kappa\lambda}F_{\alpha\kappa}G_{\alpha\lambda} -
f_{\alpha\kappa\lambda}F_{\beta\kappa}G_{\beta\lambda} =
(-1)^{\beta \mid \alpha}g_{\gamma}g_{\mu}g_{\nu}f_{\gamma\mu\nu}H_{\kappa},
\]
\FA{53-gp}\[
\tag{g$'$}
f_{\beta\kappa\lambda}f_{\alpha\kappa\mu}G_{\alpha\lambda}G_{\beta\mu} -
f_{\alpha\kappa\lambda}f_{\beta\kappa\mu}G_{\beta\lambda}G_{\alpha\mu} =
(-1)^{\beta \mid \alpha+\mu \mid \lambda}g_{\gamma}g_{\nu}F_{\gamma\nu}H_{\kappa}.
\]
Formulas~\FR{51-f}{(f)} and \FR{53-g}{(g)} belong to a new group of identities. The functions
\[
F_{\alpha\kappa}G_{\alpha\lambda}, \quad
F_{\beta\kappa}G_{\beta\lambda}, \quad
F_{\gamma\kappa}G_{\gamma\lambda}, \quad
F_{\mu\kappa}G_{\mu\lambda}, \quad
F_{\nu\kappa}G_{\nu\lambda}, \quad H_{\kappa}
\]
are all of the third order and vanish doubly at the point $\kappa$ and simply at the points $\alpha$, $\beta$, $\gamma$, $\mu$, $\nu$. Thus here too there must \Pg{54} be linear relations among any three of these quantities. The form of these equations is given by \FR{51-f}{(f)} and \FR{53-g}{(g)}.

Finally, we put
\FA{54-15}\[
\tag{15}
F(x,\, y,\, z)_{\kappa\lambda} G(x,\, y,\, z)_{\kappa\lambda}
 = H(x,\, y,\, z)_{\kappa\lambda};
\]
then:
\[
\psi_{\kappa\lambda}
 = H(x,\, y,\, z)_{\kappa\lambda} H(x',\, y',\, z')_{\kappa\lambda},
\]
and hence, in general, for all $28$ odd indices:
\FA{54-16}\[
\tag{16}
\psi_m = H(x,\, y,\, z)_m H(x',\, y',\, z')_m.
\]

These $28$ functions $H_m$ are all of the third order, and they all have the property of vanishing at the points $ 1,\, 2 \cdots 7$. But whereas the $7$ functions $H_{\kappa}$ have the special property that each vanishes to second order at one of these points, what distinguishes the other $21$ is that each splits into a function of the second order and a linear one.

\Sect{2-6}{§~6}{}{§ 6 [The equation L = 0]}

The equations derived in the preceding section are all identities, whose connection with the $\sigma$-relations is readily apparent. To obtain relations that are not identities, that is, algebraic relations between the quantities $x$, $y$, $z$ and $x'$, $y'$, $z'$, we substitute the expressions $\phi_{\kappa\lambda} = F_{\kappa\lambda} F'_{\kappa\lambda}$, $\chi_{\kappa\lambda} = G_{\kappa\lambda} G_{\kappa\lambda}'$, $\psi_{\kappa} = H_{\kappa} H_{\kappa}'$ into equations~\FR{46-8}{(8)}:
\begin{align*}
      F_{\beta\lambda} G_{\beta\kappa} H_{\kappa}
\cdot F_{\beta\lambda}' G_{\beta\kappa}' H_{\kappa}'
&=    F_{\beta\kappa} G_{\beta\lambda} H_{\lambda}
\cdot F_{\beta\kappa}' G_{\beta\lambda}' H_{\lambda}',   \\
      F_{\alpha\kappa} F_{\beta\lambda} G_{\alpha\lambda}
	       G_{\beta\kappa}
\cdot F_{\alpha\kappa}' F_{\beta\lambda}' G_{\alpha\lambda}'
           G_{\beta\kappa}'
&=    F_{\alpha\lambda} F_{\beta\kappa} G_{\alpha\kappa}
           G_{\beta\lambda}
\cdot F_{\alpha\lambda}' F_{\beta\kappa}' G_{\alpha\kappa}'
           G_{\beta\lambda}',  \\
      F_{\alpha\beta} F_{\gamma\delta} F_{\lambda\mu} H_{\kappa}
\cdot F_{\alpha\beta}' F_{\gamma\delta}' F_{\lambda\mu}' H_{\kappa}'
&=    G_{\alpha\beta} G_{\gamma\delta} G_{\lambda\mu}
\cdot G_{\alpha\beta}' G_{\gamma\delta}' G_{\lambda\mu}'.
\end{align*}

These equations are satisfied by imposing the individual equations
\FA{54-17}\[
\tag{17}
\left\{ \begin{aligned}
F_{\beta\lambda} G_{\beta\kappa} H_{\kappa}
 &= F_{\beta\kappa} G_{\beta\lambda} H_{\lambda},   \\
F_{\alpha\kappa} F_{\beta\lambda} G_{\alpha\lambda} G_{\beta\kappa}
   &=
F_{\alpha\lambda} F_{\beta\kappa} G_{\alpha\kappa} G_{\beta\lambda}
,  \\
F_{\alpha\beta} F_{\gamma\delta} F_{\lambda\mu} H_{\kappa}
   &=
G_{\alpha\beta} G_{\gamma\delta} G_{\lambda\mu}
\end{aligned} \right.
\]
and assuming the same relations among the corresponding functions of $x'$, $y'$, $z'$. First, it is easy to show that system~\FR{54-17}{(17)} imposes only a single relation among $x$, $y$, $z$. For if we compare formulas~\FR{49-c}{(c)} and \FR{53-gp}{$(g')$} of the preceding section, we see that the relation among the three functions $F_{\alpha\beta} F_{\gamma\delta}$, $F_{\beta\gamma} F_{\alpha\delta}$, $G_{\lambda\mu}$ is the same as that among $G_{\alpha\beta} G_{\gamma\delta}$, $G_{\beta\gamma} G_{\alpha\delta}$, $F_{\lambda\mu} H_{\kappa}$:
\begin{align*}
&A F_{\alpha\beta} F_{\gamma\delta}
 + B F_{\beta\gamma} F_{\alpha\delta}
 + C G_{\lambda\mu} = 0,   \\
&A G_{\alpha\beta} G_{\gamma\delta}
 + B G_{\beta\gamma} G_{\alpha\delta}
 + C F_{\lambda\mu} H_{\kappa} = 0.
\end{align*}

If we eliminate the coefficient $A$ here, it follows that: \Pg{55}
\begin{gather*}
B(F_{\alpha\beta}F_{\gamma\delta}G_{\beta\gamma}G_{\alpha\delta} -
F_{\beta\gamma}F_{\alpha\delta}G_{\alpha\beta}G_{\gamma\delta})\\
+ C(F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} -
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu}) = 0.
\end{gather*}

This is an identity. We thus see that of the two equations
\begin{align*}
F_{\alpha\beta}F_{\gamma\delta}G_{\beta\gamma}G_{\alpha\delta} &=
F_{\beta\gamma}F_{\alpha\delta}G_{\alpha\beta}G_{\gamma\delta},\\
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} &=
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu}
\end{align*}
one is merely an identical transformation of the other. If we denote the relation thereby established among $x$, $y$, $z$ by
\FA{55-18}\[
\tag{18}
 L(x,\, y,\, z) = 0,
\]
the first form shows that this relation is independent of any interchange of the indices $\kappa$, $\lambda$, $\mu$ among themselves. The second form, however, shows that we can interchange the indices $\lambda$, $\mu$ with $\alpha$, $\beta$ and also with $\gamma$, $\delta$. Thus the equation $L = 0$ is completely independent of the interchange of the indices. This shows that the second and third formulas of system \FR{54-17}{(17)}, even when the indices are chosen quite arbitrarily, give only different forms of the single equation $L = 0$. But the first formula follows immediately from the third. For since
\begin{align*}
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa} &=
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu},\\
G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\kappa} &=
F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\kappa}H_{\mu},
\end{align*}
we also have:
\[
F_{\lambda\mu}G_{\lambda\kappa}H_{\kappa} = F_{\lambda\kappa}G_{\lambda\mu}H_{\mu}.
\]

We may now ask: Is this the only possible way of solving system \FR{46-8}{(8)}? If we put
\[
F_{\beta\lambda}G_{\beta\kappa}H_{\kappa} = A, \quad
F_{\beta\kappa}G_{\beta\lambda}H_{\lambda} = B,
\]
and assume that equation $L = 0$ is not satisfied, then
\[
A - B = L,
\]
where $L$ denotes a nonzero quantity. The same equation holds for the corresponding functions of $(x',\, y',\, z')$:
\[
A' - B' = L'.
\]

Multiplying the first by $B'$ and the second by $A$, we obtain:
\[
AA' - BB' = B'L + AL'.
\]
The left side is zero by system \FR{46-8}{(8)}; hence:
\[
F'_{\beta\kappa}G'_{\beta\lambda}H'_{\lambda}L +
F_{\beta\lambda}G_{\beta\kappa}H_{\kappa}L' = 0.
\]
It follows from the proof just given that the quantities $L$ and $L'$, if nonzero, change only by a constant factor when the indices are interchanged. Their quotient $\dfrac{L}{L'}$ is therefore in any event independent of the indices. But then the last equation shows that the quotient \Pg{56}
\[
\frac{G'_{\beta\lambda}H'_{\lambda}}{F_{\beta\lambda}}
\]
must be independent of the index $\lambda$, and
\[
\frac{G_{\beta\kappa}H_{\kappa}}{F'_{\beta\kappa}}
\]
independent of the index $\kappa$. It follows that we can put:
\[
H'_{\beta}H'_{\lambda}G'_{\beta\lambda} = QF_{\beta\lambda}, \quad
H_{\beta}H_{\lambda}G_{\beta\lambda} = Q'F'_{\beta\lambda},
\]
where $Q$ and $Q'$ also denote quantities independent of the indices. This gives
\[
QLH_{\beta}\Sic{54} + Q'L'H'_{\beta} = 0.
\]

Thus $H'_{\beta}$ differs from $H_{\beta}$ only by a factor independent of the index $\beta$. The same relation that holds between $H'_{\beta}$ and $H_{\beta}$ must also hold between $H'_{\kappa\lambda}$ and $H_{\kappa\lambda}$. For the $28$ quantities $H_{m}$ are all functions of the third order with $7$ \Example{48}zeros in common; there must therefore be a linear equation among any $4$ of them. Thus $H_{\kappa\lambda}$ can be expressed linearly in terms of $H_{\alpha},\,H_{\beta},\,H_{\gamma}$, and $H'_{\kappa\lambda}$ is the same function of $H'_{\alpha},\, H'_{\beta}\Sic{55},\, H'_{\gamma}$. So if $H'_{\alpha} = qH_{\alpha}(\alpha = 1,\, 2 \cdots 7)$, it follows that $H'_{\kappa\lambda} = qH_{\kappa\lambda}$ as well. Now we have the equation $\widetilde{\omega}\sigma^2_{m} = H_{m}H'_{m}$; hence $\widetilde{\omega}\sigma^2_{m} = qH^2_{m}$, and therefore
\[
\sigma_{m} = \sqrt{\frac{q}{\widetilde{\omega}}}H_{m}.
\]
This shows that all the quantities $\sigma_{m}$ must be expressible linearly and homogeneously in terms of three quantities $\xi$, $\eta$, $\zeta$.

Now such a solution of the relations among the odd $\sigma$ is indeed possible. For if we take any one of these relations and expand the quantities $\sigma$ in it in ascending dimensions of the arguments, we see at once that the very equations that hold among the $\sigma$ must already hold among the initial terms of these functions. So we get a solution of all these equations if we set
\[
\sigma_{m} = a_{m}\xi + b_{m}\eta + c_{m}\zeta,
\]
where $\xi$, $\eta$, $\zeta$ stand for arbitrary quantities. But the relations we will derive later between the even and odd $\sigma$-functions show that, if we want to keep this solution, we must take the quotient of any two even $\sigma$ to be one and the quotient of an odd $\sigma$ by an even one to be zero; we would thus have to take all $28$ odd $\sigma$-functions to be infinitely \Pg{57} small in comparison with the even ones. So this solution must be rejected, and the one contained in the two equations $L(x,\, y,\, z) = 0$, $L(x',\, y',\, z') = 0$ is the only one of any use.

\Sect{2-7}{§~7}{}{§ 7 [The curve of the sixth order with seven double points]}

We now proceed to examine more closely the relation among $x$, $y$, $z$ expressed by the equation $L = 0$. To begin with, the properties of the quantities $F$, $G$, $H$ expressed in system \FR{54-17}{(17)} can be represented by a remarkable formula. For the first equation of the system gives
\[
\frac{H_{\beta}H_{\kappa}G_{\beta\kappa}}{F_{\beta\kappa}} =
\frac{H_{\beta}H_{\lambda}G_{\beta\lambda}}{F_{\beta\lambda}}.
\]
If we denote the common value of the two expressions by $R$, it is easy to see that this quantity $R$ must be entirely independent of the indices. We thus obtain
\FA{57-19}\[
\tag{19}
H_{\kappa}H_{\lambda}G_{\kappa\lambda} = RF_{\kappa\lambda}.
\]
If we now multiply the three equations
\begin{align*}
H_{\alpha}H_{\beta}G_{\alpha\beta}   &= RF_{\alpha\beta},\\
H_{\gamma}H_{\delta}G_{\gamma\delta} &= RF_{\gamma\delta},\\
H_{\lambda}H_{\mu}G_{\lambda\mu}     &= RF_{\lambda\mu}
\end{align*}
together and note that by the last formula of system \FR{54-17}{(17)} we have $G_{\alpha\beta}G_{\gamma\delta}G_{\lambda\mu} = F_{\alpha\beta}F_{\gamma\delta}F_{\lambda\mu}H_{\kappa}$, we obtain
\FA{57-20}\[
\tag{20}
H_{\alpha}H_{\beta}H_{\gamma}H_{\delta}H_{\kappa}H_{\lambda}H_{\mu} = R^3.
\]
Thus $R$ is equal to the cube root of the product of all $7$ quantities $H_{\alpha}$. Conversely, each of formulas~\FR{54-17}{(17)} is a simple consequence of the last two formulas.

If we take any form of the equation $L = 0$, for example the following:
\[
F_{\alpha\kappa}F_{\beta\lambda}G_{\alpha\lambda}G_{\beta\kappa} -
F_{\alpha\lambda}F_{\beta\kappa}G_{\alpha\kappa}G_{\beta\lambda} = 0,
\]
it is immediately apparent that this is an equation of the sixth order with the $7$ \Example{21}double points $1,\, 2\cdots7$. For each of the two products making up $L$ vanishes to the second order at each of these points. At the point $\alpha$ the factors $F_{\alpha\kappa}$ and $G_{\beta\kappa}$ of the first product vanish; at the point $\beta$, $F_{\beta\lambda}$ and $G_{\alpha\lambda}$; at the point $\kappa$, $F_{\alpha\kappa}$ and $G_{\alpha\lambda}$; at the point $\lambda$, $F_{\beta\lambda}$ and $G_{\beta\kappa}$; and finally at the remaining three, $\gamma,\, \mu,\, \nu$, $G_{\alpha\lambda}$ and $G_{\beta\kappa}$. The corresponding statement holds for the second product. By the familiar formula $\rho = \tfrac{1}{2}(m - 1) (m - 2) - d$, in which $\rho$ denotes the rank (the genus in Riemann's terminology), $m$ the order, and $d$ the number of double points of the curve, the equation $L = 0$ is therefore of rank $3$. \Pg{58}

To the points $1,\, 2\cdots7$, which belong to the \Example{4}algebraic configuration defined by the equation $L = 0$ and must be counted twice and so treated as \Example{54}pairs of points, we now add $21$ other pairs of points. For the form we have assumed for the equation shows that it is satisfied when we set
\[
F_{\alpha\kappa} = 0, \quad G_{\alpha\kappa} = 0
\]
simultaneously. The first equation is that of a straight line through the two double points $\alpha$, $\kappa$, and the second that of a \Example{40}conic through the other five. We denote the pair of points common to both by the index $\alpha\kappa$. So we have defined $28$ distinguished pairs of points of the configuration, corresponding to the $28$ odd indices.

Although the condition that the points $1,\, 2\cdots7$ are to be double points of the \Example{15}curve of the sixth order $L = 0$ does not yet determine the curve completely, it is clear that if we add the condition that the further $21$ pairs of points are to lie on the curve, only one curve can satisfy these conditions. The equation $L = 0$ can now be defined much more simply by algebraic means. Let
\[
F(\xi,\eta,\zeta) = A\xi^3 + B\xi^2\eta + C\xi^2\zeta + \cdots + K\zeta^3
\]
be a homogeneous function of the third order of the three independent variables $\xi$, $\eta$, $\zeta$, whose coefficients are likewise arbitrary quantities. Imposing the condition that it vanish at the places $1,\, 2\cdots7$ gives $7$ homogeneous equations
\[
F(a_{\alpha}, b_{\alpha}, c_{\alpha}) = 0\quad (\alpha = 1,\, 2\cdots7)
\]
among the coefficients of the form. If we now require the function to vanish also at a new place, $\xi = x$, $\eta = y$, $\zeta = z$, and to do so to the second order, three new equations are added to these $7$:
\[
\frac{\partial}{\partial x}F(x,\, y,\, z) = 0, \quad
\frac{\partial}{\partial y}F(x,\, y,\, z) = 0, \quad
\frac{\partial}{\partial z}F(x,\, y,\, z) = 0,
\]
and these $10$ conditions can be met only if an algebraic relation is imposed among the quantities $x$, $y$, $z$ and the parameters. This relation is obtained by setting the determinant of the $10$ equations equal to zero.

This fixes an algebraic equation among $x$, $y$, $z$ and the parameters, of the sixth order in $x$, $y$, $z$ and of the third order in each system of values $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$. It is obvious that such a determinant vanishes to second order when we set $(x,\, y,\, z) = (a_{\alpha},\, b_{\alpha},\, c_{\alpha})$. So these $7$ points are double points of the equation. Furthermore, if we know curves $F(\xi,\, \eta,\, \zeta) = 0$ of the third order that pass through the \Pg{59} points $1,\, 2 \cdots 7$ and have one or more double points besides, then the determinant we have set up will vanish if we substitute the coordinates of one of these double points for $x$, $y$, $z$; so these points will lie on the curve of the sixth order. Now one such curve is the curve of the third order that splits into a straight line through $\kappa$, $\lambda$ and a conic drawn through the other $5$ points, and the double points of this curve of the third order are the points at which the conic and the straight line intersect. So the $21$ pairs of points denoted by $\kappa\lambda$ must also lie on the configuration of the sixth order defined by setting the determinant equal to zero. It follows that this equation must agree with the equation $L = 0$. This gives us the following result:

The algebraic relation among $x$, $y$, $z$ is characterized by the possibility of forming a homogeneous function of the third order in three independent quantities $\xi$, $\eta$, $\zeta$ that vanishes to the first order at the $7$ places $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$ and to the second order at the place $x$, $y$, $z$.

Incidentally, this theorem can also be derived purely formally, by interchanging the system of values $(x,\, y,\, z)$ with $(a_{\kappa},\, b_\kappa{},\, c_{\kappa})$ in one of the representations of $H_{\kappa}$, for example in formula \FR{53-g}{(g)} in \Go{\Here-s-2-5}{§~5}.

\Sect{2-8}{§~8}{}{§ 8 [Linear relations among the 28 functions Hm]}

The equation $L = 0$ is closely related to the general equation of the fourth order, which is usually taken as the algebraic basis of this theory. Before we go on to it, it will pay to derive one more new identity. As already mentioned, all $28$ quantities $H_{m}$ are functions of the third order that vanish at the $7$ points $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})$. It follows that any four of them must satisfy a homogeneous linear equation with constant coefficients. Let us set up the relation that connects $H_{\kappa\lambda},\, H_{\alpha},\, H_{\beta},\, H_{\gamma}$.

By formula~\FR{53-g}{(g)}, the quantities $H_{\alpha},\, H_{\beta},\, H_{\gamma}$ are defined by the following expressions:
\begin{align*}
f_{\mu\alpha\lambda} F_{\kappa\alpha} G_{\kappa\lambda} -
f_{\kappa\alpha\lambda} F_{\mu\alpha} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\beta} g_{\gamma} g_{\nu} f_{\beta\gamma\nu} H_{\alpha},\\
f_{\mu\beta\lambda} F_{\kappa\beta} G_{\kappa\lambda} -
f_{\kappa\beta\lambda} F_{\mu\beta} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\gamma} g_{\alpha} g_{\nu} f_{\gamma\alpha\nu} H_{\beta},\\
f_{\mu\gamma\lambda} F_{\kappa\gamma} G_{\kappa\lambda} -
f_{\kappa\gamma\lambda} F_{\mu\gamma} G_{\mu\lambda} &=
(-1)^{\mu \mid \kappa} g_{\alpha} g_{\beta} g_{\nu} f_{\alpha\beta\nu} H_{\gamma}.
\end{align*}
We multiply these equations by three constants $A$, $B$, $C$ and then add them. The result has the form:
\[
F_1 G_{\kappa\lambda} - F_2 G_{\mu\lambda} = H,
\]
where $F_1$ and $F_2$ denote linear functions of $x$, $y$, $z$, of which \Pg{60} the former vanishes at the place $\kappa$ and the latter at the place $\mu$, while $H$ is a linear function of $H_{\alpha},\, H_{\beta},\, H_{\gamma}$. The three constants can now be chosen so that $F_2$ is identically zero; then $F_1 G_{\kappa\lambda} = H$; and since the right side of this equation vanishes at all $7$ places, but $G_{\kappa\lambda}$ has nonzero values at the places $\kappa$, $\lambda$, $F_1$ must vanish at the places $\kappa$, $\lambda$. It follows that $F_1$ can differ from $F_{\kappa\lambda}$ only by a constant factor $f_0$. We thus obtain:
\[
F_1 = f_0F_{\kappa\lambda}; \quad\text{hence}\quad F_1G_{\kappa\lambda} = f_0H_{\kappa\lambda} = H.
\]

The required values of the coefficients $A$, $B$, $C$ follow immediately from the formula
\[
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}f_{\beta\gamma\mu}F_{\alpha\mu}
\right\} = 0,
\]
which is obtained from \FR{48-a}{(a)} by changing $\kappa$ to $\mu$. Accordingly we must have
\[
\begin{split}
A = (-1)^{\beta\gamma \mid \alpha}&f_{\beta\gamma\mu}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}, \quad
B = (-1)^{\gamma\alpha \mid \beta}f_{\gamma\alpha\mu}f_{\kappa\gamma\lambda}f_{\kappa\alpha\lambda},\\
&C = (-1)^{\alpha\beta \mid \gamma}f_{\alpha\beta\mu}f_{\kappa\alpha\lambda}f_{\kappa\beta\lambda}.
\end{split}
\]
Hence:
\[
F_1 = f_0F_{\kappa\lambda} =
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\mu}f_{\mu\alpha\lambda}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}F_{\kappa\alpha}
\right\},
\]
\[
H = f_0H_{\kappa\lambda} = (-1)^{\mu \mid \kappa}g_{\nu}
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\gamma\mu}f_{\beta\gamma\nu}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}H_{\alpha}
\right\}.
\]
This gives the representation sought as soon as the constant $f_0$ is determined. If we now set $(x,\, y,\, z) = (a_{\gamma},\, b_{\gamma},\, c_{\gamma})$ in the first of these two equations, $F_{\kappa\gamma}$ vanishes, while the other quantities change as follows:
\[
F_{\kappa\lambda}\text{ into }(-1)^{\gamma \mid \kappa\lambda}f_{\gamma\kappa\lambda}, \quad
F_{\kappa\alpha}\text{ into }(-1)^{\gamma \mid \kappa\alpha}f_{\gamma\alpha\kappa},
\]
so that we obtain:
\[
(-1)^{\gamma \mid \kappa\lambda}f_{\gamma\kappa\lambda}f_0 =
\SumS{\alpha,\beta}
\left\{(-1)^{\beta\gamma \mid \alpha + \gamma \mid \kappa\alpha}
f_{\beta\gamma\mu}f_{\mu\alpha\lambda}f_{\kappa\beta\lambda}f_{\kappa\gamma\lambda}f_{\gamma\alpha\kappa}
\right\}.
\]
Or:
\begin{align*}
f_0 &= \SumS{\alpha,\beta}
\left\{
(-1)^{\beta \mid \alpha + \gamma \mid \lambda}
f_{\alpha\lambda\mu}f_{\alpha\gamma\kappa}f_{\beta\gamma\mu}f_{\beta\kappa\lambda}
\right\}\\
&= (-1)^{\beta \mid \alpha + \gamma \mid \lambda}
(f_{\alpha\lambda\mu}f_{\alpha\gamma\kappa}f_{\beta\gamma\mu}f_{\beta\kappa\lambda} -
f_{\beta\lambda\mu}f_{\beta\gamma\kappa}f_{\alpha\gamma\mu}f_{\alpha\kappa\lambda}).
\end{align*}

But the expression on the right, if we also include the sign $(-1)^{\mu \mid \kappa}$, is none other than $g_{\nu}$; hence
\[
f_0 = (-1)^{\mu \mid \kappa}g_{\nu},
\]
and thus:
\FA{60-21}\[
\tag{21}
H_{\kappa\lambda} = \SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\kappa\lambda}f_{\gamma\kappa\lambda}f_{\beta\gamma\mu}f_{\beta\gamma\nu}H_{\alpha}
\right\}.
\]
Comparing this result with formula~\FR{35-81}{(81)} of the first part, we see that the relation among $H_{\kappa\lambda},\, H_{\alpha},\, H_{\beta},\, H_{\gamma}$ is exactly the same as the one by which $v_{\kappa\lambda},\, v_{\alpha},\, v_{\beta},\, v_{\gamma}$ are \Pg{61} connected. From this we must draw the more general conclusion that any four of the $28$ quantities $H_m$ are connected by the same equation as the corresponding quantities $v_m$. These are linear functions of three independent quantities $ u,\, u',\, u''$, of the form $v_m = a_mu + b_m u'+c_m u''$; conversely, the latter can be formed linearly from any three of the quantities $v_m$. If we now define three functions of the third order
\[H(x,\, y,\, z), \quad \overline{H}(x,\, y,\, z), \quad \overline{\overline{H}}(x,\, y,\, z),\]
formed from three of the functions $H_m$ in the same way as $u,\, u',\, u''$ are formed from the corresponding quantities $v_m$, then conversely each function $H(x,\, y,\, z)_m$ must be expressible in terms of these three in the same way as $v_m$ is expressed in terms of $u$, $u'$, $u''$. We thus obtain the following representation of the $28$ functions $H_m$ in terms of three quantities independent of the indices:
\FA{61-22}\[
\tag{22}
    H_m = a_m H + b_m \overline{H} + c_m \overline{\overline{H}}.
\]

\Sect{2-9}{§~9}{}{§ 9 [The equation of the fourth order M = 0 and the 28 double tangents]}

Every \Example{42}linear aggregate of the quantities $H,\, \overline{H},\, \overline{\overline{H}}$ represents a homogeneous function of the third order vanishing at the 7 double points of the configuration. If we set such an aggregate equal to zero, the curve of the third order defined by this condition intersects the curve of the sixth order $L = 0$ in $3\cdot 6=18$ points. Hence every such aggregate (which we shall call a general $H$-function) vanishes at $18-2\cdot 7 = 4$ further points besides the $7$ double points. The additional points coincide in pairs if the $H$-function is one of the $28$ quantities $H_m$, and the two points at which $H_m$ vanishes doubly, apart from the points common to them all, are precisely the pair of points denoted by the index $m$. For if we first take $m = \kappa\lambda$, then $H_m = F_{\kappa\lambda}G_{\kappa\lambda}$. At the pair of points $\kappa\lambda$ both $F_{\kappa\lambda}$ and $G_{\kappa\lambda}$ vanish, so their product vanishes there to the second order. But if we set $ m = \kappa$, it follows from the formula
\[ G_{\alpha \beta}G_{\gamma \delta}G_{\lambda \mu}=
F_{\alpha \beta}F_{\gamma\delta}F_{\lambda \mu}H_{\kappa}, \]
that the function $H_{\kappa}$ vanishes to the third order at the double point $\kappa$ of the curve $L = 0$. For each of the three factors of the product on the left becomes zero when we set $(x,\, y,\, z)$ = $(a_\kappa,\, b_\kappa,\, c_\kappa\Sic{56})$, while the three quantities $F_{\alpha\beta}$, $F_{\gamma\delta}$, $F_{\lambda\mu}$ take nonzero values. Thus here too we can say that besides vanishing at the points $1,\, 2 \cdots 7$, $H_\kappa$ vanishes twice more at the double point $\kappa$.

So if we form the quotient of two general $H$-functions, we get a rational function of the quantities $(x,\, y,\, z)$ related by the equation $L = 0$; \Pg{62} it is of the fourth degree (in special cases of the third), since it vanishes at four places and becomes infinite at just as many. It follows that the equation
\[
M\, (H,\, \overline{H},\, \overline{\overline{H}}) = 0,
\]
relating $H,\, \overline{H},\, \overline{\overline{H}}$ is of the fourth order. If we take these quantities as new variables, specifically as homogeneous coordinates of a plane, then $M = 0$ is a curve of the fourth order, and $aH + b\overline{H} + c\overline{\overline{H}} = 0$ is the equation of a straight line that meets this curve at four points. If we substitute for $a,\, b,\, c$ one of the 28 systems $a_{m},\, b_{m},\, c_{m}$, the four points of intersection coincide in pairs; so $H_{m} = 0$ are the equations of the $28$ \Example{22}double tangents to this curve, and we see that the $28$ pairs of points $m$ have as their counterparts on this curve the $28$ pairs of \Example{10}points of contact of the double tangents.

The equation $M = 0$ can be written in various forms that bring out this property of the $28$ straight lines and are closely related to the $\Theta $- or $\sigma$-relations. For in \Go{\Here-s-2-1}{§~1} it was shown that, if we make the six decompositions $m = ab,\, m = a'b'$ etc.\ of a nonzero index $m$ into two odd indices each, there is a homogeneous linear equation among any four of the six products
\[
\sigma_{a}\sigma_{b}, \quad \sigma_{a'}\sigma_{b'} \text{ etc.}
\]
Now, by formula~\FR{54-16}{(16)}, in general for every odd index $n$:
\[
\widetilde{\omega} \sigma_{n}^2 = \psi_{n} = H_{n} H_{n}'.
\]
There must therefore be a linear equation among any four of the six expressions:
\[
\sqrt{\smash[b]{H_a}}
\sqrt{\smash[b]{H_b}}
\sqrt{\smash[b]{H'_a}}
\sqrt{\smash[b]{H'_b}}, \quad
\sqrt{\smash[b]{H_{a'}}}
\sqrt{\smash[b]{H_{b'}}}
\sqrt{\smash[b]{H'_{a'}}}
\sqrt{\smash[b]{H'_{b'}}}
\text{ etc.}
\]
Here, in general,
\begin{align*}
&H_{n} = a_{n}H +
b_{n}\overline{H} +
c_{n}\overline{\overline{H}},\\
&H'_{n} = a_{n}H' +
b_{n}\overline{H'} +
c_{n}\overline{\overline{H'}}.
\end{align*}
Now the system of values $(H,\, \overline{H},\, \overline{\overline{H}})$ is independent of the other system $(H',\, \overline{H'},\, \overline{\overline{H'}})$; we can therefore assign the latter an arbitrary value that need only satisfy the equation $M = 0$. This value can be chosen so that one of the four expressions vanishes. It follows that there must be a relation among any three of the six expressions:
\[
\sqrt{\smash[b]{H_{a}}}
\sqrt{\smash[b]{H_{b}}}, \quad
\sqrt{\smash[b]{H_{a'}}}
\sqrt{\smash[b]{H_{b'}}} \text{ etc.}
\]
Another consequence follows. Let $a,\, b,\, c,\, d$ be four distinct odd indices whose product $a\,b\,c\,d$ \Pg{63} is equal to the index $0$; then the product of the four roots $\sqrt{\smash[b]{H_a}}$, $\sqrt{\smash[b]{H_b}}$, $\sqrt{\smash[b]{H_c}}$, $\sqrt{\smash[b]{H_d}}$ is expressible rationally in terms of the three variables $H$, $\overline{H}$, $\overline{\overline{H}}$, in the form of a homogeneous function of the second order. For if we put $ab = m$, the assumption $abcd = 0$ implies that $cd = m$ as well. Now let $m = ef$ be a third decomposition of the index $m$ into two odd indices. By the theorem just proved, $\sqrt{\smash[b]{H_{e}}}\sqrt{\smash[b]{H_{f}}}$ can be expressed linearly in terms of $\sqrt{\smash[b]{H_{a}}} \sqrt{\smash[b]{H_{b}}}$ and $\sqrt{\smash[b]{H_{c}}} \sqrt{\smash[b]{H_{d}}}$. Squaring both sides of this equation gives a linear relation among
\[
H_a H_b, \quad H_c H_d, \quad H_e H_f \ \text{ and }\
 \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}} \sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_d}}.
\]
This proves the theorem just stated.

It follows, for example, that the product of the quantities $\sqrt{\smash[b]{H_{\kappa}}}$, $\sqrt{\smash[b]{H_{\lambda}}}$, $\sqrt{\smash[b]{H_{\kappa\mu}}}$, $\sqrt{\smash[b]{H_{\lambda\mu}}}$ is equal to a function of the second order in $H$, $\overline{H}$, $\overline{\overline{H}}$; and since $H_{\lambda} H_{\lambda\mu}$ is another such function, we see that the quotient
\[
\frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\mu}}}}
{\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\lambda\mu}}}} =
\frac{F_{\kappa\mu}}{F_{\lambda\mu}}
\]
is likewise a rational function of these quantities, depending only on their ratios. In the same way $\dfrac{F_{\kappa\lambda}}{F_{\kappa\mu}}$ can be represented. This gives two equations linear in $x$, $y$, $z$, by means of which the ratios of these three quantities can be expressed rationally in terms of the ratios of $H$, $\overline{H}$, $\overline{\overline{H}}$. Thus the original equation $L = 0$ can also be obtained from the new equation, $M = 0$, by a rational transformation.

The various linear equations among the root functions
\[
\sqrt{\smash[b]{H_{a}}} \sqrt{\smash[b]{H_{b}}}, \quad
\sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}} \text{ etc.},
\]
each of which can be regarded as a form of the equation $M = 0$, fall into three groups according as the index $m$ has one, two, or three members. For a one-member index, $m = \kappa$, we have the following group of six quantities, corresponding to the six decompositions:
\[
\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\kappa}}}, \quad
\sqrt{\smash[b]{H_{\beta}}}  \sqrt{\smash[b]{H_{\beta\kappa}}}, \quad
\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\gamma\kappa}}}, \quad \sqrt{\smash[b]{H_{\delta}}} \sqrt{\smash[b]{H_{\delta\kappa}}}\Sic{57}, \quad
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\lambda\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}    \sqrt{\smash[b]{H_{\mu\kappa}}},
\]
for a two-member index, $m = \kappa\lambda$:
\[
\sqrt{\smash[b]{H_{\alpha\kappa}}}\sqrt{\smash[b]{H_{\alpha\lambda}}}, \quad
\sqrt{\smash[b]{H_{\beta\kappa}}} \sqrt{\smash[b]{H_{\beta\lambda}}}, \quad
\sqrt{\smash[b]{H_{\gamma\kappa}}}\sqrt{\smash[b]{H_{\gamma\lambda}}}, \quad \sqrt{\smash[b]{H_{\delta\kappa}}}\sqrt{\smash[b]{H_{\delta\lambda}}}\Sic{58}, \quad
\sqrt{\smash[b]{H_{\mu\kappa}}}   \sqrt{\smash[b]{H_{\mu\lambda}}}, \quad
\sqrt{\smash[b]{H_{\kappa}}}      \sqrt{\smash[b]{H_{\lambda}}}
\]
and for $m = \kappa\lambda\mu = \alpha\beta\gamma\delta$:
\begin{gather*}
\sqrt{\smash[b]{H_{\kappa}}}      \sqrt{\smash[b]{H_{\lambda\mu}}}, \quad
\sqrt{\smash[b]{H_{\lambda}}}     \sqrt{\smash[b]{H_{\mu\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}         \sqrt{\smash[b]{H_{\kappa\lambda}}}, \quad
\sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}},\\
\sqrt{\smash[b]{H_{\gamma\alpha}}}\sqrt{\smash[b]{H_{\beta\delta}}}, \quad
\sqrt{\smash[b]{H_{\alpha\beta}}} \sqrt{\smash[b]{H_{\gamma\delta}}}.
\end{gather*}
\Pg{64} There is a linear relation among any three terms of any one of these groups. It is easy to see that we can set up seven such equations in all, each of a different form; one belongs to the first group, two to the second, and four to the third. We can set them up without any difficulty, since they follow directly from the identities derived in \Go{\Here-s-2-5}{§~5} once we add the two formulas from~\Go{\Here-s-2-7}{§~7}:
\[
\begin{split}
 H_{\kappa} H_{\lambda} G_{\kappa\lambda} = R F_{\kappa\lambda}, \\
 H_1 H_2 H_3 \cdots H_7 = R^3.
\end{split}
\]
For since $ F_{\kappa\lambda} G_{\kappa\lambda} = H_{\kappa\lambda}$, the first gives
\[
 H_{\kappa} H_{\lambda} H_{\kappa\lambda} = R (F_{\kappa\lambda})^2.
\]

We must now form the square roots of the $28$ quantities $H_m$. Let the signs of the $7$ quantities $\sqrt{\smash[b]{H_{\kappa}}}$ be chosen arbitrarily; we then determine $\sqrt{R}$ so that the equation
\FA{64-23}\[
\tag{23}
 \sqrt{\smash[b]{H_1}} \sqrt{\smash[b]{H_2}} \sqrt{\smash[b]{H_3}}
 \cdots \sqrt{\smash[b]{H_7}} = (\sqrt{R})^3
\]
holds, and $\sqrt{\smash[b]{H_{\kappa\lambda}}}$ so that
\FA{64-24}\[
\tag{24}
 \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
 = \sqrt{R} F_{\kappa\lambda}
\]
holds. It then follows at once that:
\FA{64-25}\[
\tag{25}
 G_{\kappa\lambda}
 = \frac{\sqrt{R}    \sqrt{\smash[b]{H_{\kappa\lambda}}}}
        {\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}}.
\]
Substituting these expressions for the quantities $F$ and $G$ into equations \FR{48-a}{$a$} through \FR{53-g}{$g$} of \Go{\Here-s-2-5}{§~5}, we obtain the following system:
\FA{64-A}\begin{gather*}
\tag{A}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} f_{\beta\gamma\kappa}
 \sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\kappa}}} \right\} = 0;   \\
\FArow{64-B}\tag{B}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}} \right\} = 0;  \\
\FArow{64-C}\tag{C}
\begin{aligned}
 f_{\kappa\gamma\alpha} &f_{\kappa\beta\delta}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}}
 - f_{\kappa\beta\gamma}  f_{\kappa\alpha\delta}
 \sqrt{\smash[b]{H_{\gamma\alpha}}} \sqrt{\smash[b]{H_{\beta\delta}}}   \\
&= (-1)^{\alpha \mid \beta + \delta \mid \gamma}
 g_{\lambda} g_{\mu} \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda\mu}}};
\end{aligned} \\
\FArow{64-D}\tag{D}
\begin{aligned}
g_{\lambda} f_{\lambda\beta\gamma} f_{\lambda\alpha\delta}
& \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
 - g_{\mu} f_{\mu\beta\gamma} f_{\mu\alpha\delta}
\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}   \\
&= (-1)^{\lambda \mid \mu}
 \sqrt{\smash[b]{H_{\beta\gamma}}} \sqrt{\smash[b]{H_{\alpha\delta}}};
\end{aligned} \\
\FArow{64-E}\tag{E}
 \SumS{\kappa, \lambda, \mu} \left\{
 (-1)^{\lambda\mu \mid \kappa}
 \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda\mu}}} \right\} = 0;   \\
\FArow{64-F}\tag{F}
 \SumS{\alpha, \beta, \gamma} \left\{
 (-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu}
 \sqrt{\smash[b]{H_{\alpha\kappa}}} \sqrt{\smash[b]{H_{\alpha\lambda}}} \right\} = 0;\\
\FArow{64-G}\tag{G}
\begin{aligned}
& f_{\beta\kappa\lambda} \sqrt{\smash[b]{H_{\alpha\kappa}}}
  \sqrt{\smash[b]{H_{\alpha\lambda}}}
  -f_{\alpha\kappa\lambda} \sqrt{\smash[b]{H_{\beta\kappa}}}
  \sqrt{\smash[b]{H_{\beta\lambda}}}\\
& \quad = (-1)^{\beta \mid \alpha} g_{\gamma} g_{\mu} g_{\nu} f_{\gamma\mu\nu}
  \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}.
\end{aligned}
\end{gather*}
Of these equations, the first gives the form of the relations of the \Pg{65} first group, the next four \FR{64-B}{(B)}, \FR{64-C}{(C)}, \FR{64-D}{(D)}, \FR{64-E}{(E)} that of the third group, and the last two that of the second group.

We note further that formula~\FR{57-19}{(19)} can also be used to derive from the identities of \Go{\Here-s-2-5}{§~5} other identities among functions of the fourth or fifth order. One of these is noteworthy because it leads to a particularly simple relation between the variables of the two equations $L = 0$ and $M = 0$. For if we multiply the equation
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}G_{\lambda\mu}\right\} = 0
\]
by $H_{\kappa}H_{\lambda}H_{\mu}$ and replace $H_{\lambda}H_{\mu}G_{\lambda\mu}$ by $RF_{\lambda\mu}$, we obtain:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}H_{\kappa}F_{\lambda\mu}\right\} = 0.
\]

The expression on the left can be written as a linear function of $x$, $y$, $z$ whose coefficients are linear in $H$, $\overline{H}$, $\overline{\overline{H}}$. For the moment we regard the latter quantities as independent constants. If we then set $x = a_{\kappa}$, $y = b_{\kappa}$, $z = c_{\kappa}$, both $F_{\mu\kappa}$ and $F_{\kappa\lambda} = 0$, while $(-1)^{\lambda\mu \mid \kappa}F_{\lambda\mu}$ becomes equal to $f_{\kappa\lambda\mu}$; hence the left side of the above equation becomes
\[
f_{\kappa\lambda\mu}H_{\kappa} =
f_{\kappa\lambda\mu}(a_{\kappa}H +
b_{\kappa}\overline{H} +
c_{\kappa}\overline{\overline{H}}).
\]
Thus for $x = a_{\kappa}$, $y = b_{\kappa}$, $z = c_{\kappa}$, the above expression is identical with the following:
\[
f_{\kappa\lambda\mu}(xH +
y\overline{H} +
z\overline{\overline{H}}).
\]
The same must hold for $x = a_{\lambda}$, $y = b_{\lambda}$, $z = c_{\lambda}$, and for $x = a_{\mu}$, $y = b_{\mu}$, $z = c_{\mu}$; hence the two expressions must be identical for all values of the variables. It follows that:
\FA{65-26}\[
\tag{26}
xH + y\overline{H} + z\overline{\overline{H}} = 0.
\]

\Sect{2-10}{§~10}{}{§ 10 [A relation between the differentials of the quantities H]}

Before we leave the theory of the two equations $L = 0$ and $M = 0$, let us set up one more linear relation among the differentials of the quantities $H$, for use later.

The equation $M = 0$ was not given in explicit rational form. But from its existence it follows that there is a linear relation among the differentials of three quantities $H_{\alpha}$, $H_{\beta}$, $H_{\gamma}$:
\[
A\,dH_{\alpha} + B\,dH_{\beta} + C\,dH_{\gamma} = 0,
\]
in which $A$, $B$, $C$ denote rational functions of the quantities $H$ which obviously must satisfy the condition
\[
AH_{\alpha} + BH_{\beta} + CH_{\gamma} = 0.
\]
\Pg{66} This equation can be obtained by differentiating any of the forms in which the equation $M = 0$ is given. We choose form \FR{64-E}{(E)}. The result of differentiation then has the form
\[
A + B = 0, \quad\text{or}\quad A = -B,
\]
where
\begin{align*}
A &= \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}}}{\sqrt{\smash[b]{H_{\kappa}}}}
\ dH_{\kappa}\right\},\\
B &= \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
\frac{\sqrt{\smash[b]{H_{\kappa}}}}{\sqrt{\smash[b]{H_{\lambda\mu}}}}
\ dH_{\lambda\mu}\right\}.
\end{align*}
We transform both expressions. We begin with the first by using formula~\FR{64-24}{(24)} to replace
\[
\sqrt{\smash[b]{H_{\lambda\mu}}} \text{ by } \frac{\sqrt{R} F_{\lambda\mu}}
{\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}}};
\]
this gives:
\[
A = \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
\frac{\sqrt{R} F_{\lambda\mu}\, dH_{\kappa}}
{\sqrt{\smash[b]{H_{\kappa}}}
\sqrt{\smash[b]{H_{\lambda}}}
\sqrt{\smash[b]{H_{\mu}}}}
\right\}\Sic{59},
\]
or:
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}}\,A
= \sqrt{R}\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\lambda\mu}\, dH_{\kappa}\right\}.
\]
Applying to the right side of this equation the same operation that we carried out at the end of the preceding section gives:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\lambda\mu}\, dH_{\kappa}\right\} =
f_{\kappa\lambda\mu}(x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}}).
\]
We introduce a special notation for this differential expression:
\FA{66-27}\[
\tag{27}
x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}} = \Delta.
\]
Accordingly,
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}A
= f_{\kappa\lambda\mu}\sqrt{R}\, \Delta.
\]

In the second expression we multiply each term by the product
\[
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}
\sqrt{\smash[b]{H_{\kappa\mu}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}
= P.
\]
Then
\begin{align*}
\frac{P\sqrt{\smash[b]{H_{\kappa}}}} {\sqrt{\smash[b]{H_{\lambda\mu}}}}
&= \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}\cdot
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\mu}}} \\
&= RF_{\kappa\lambda}F_{\kappa\mu}.
\end{align*}
Hence
\[
PB = R \SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}
F_{\kappa\lambda}F_{\kappa\mu}\, dH_{\lambda\mu}
\right\}.
\]
\Pg{67} With the aid of equation~\FR{60-21}{(21)}, each of the differentials $d H_{\lambda\mu}$, $d H_{\mu\kappa}$, $d H_{\kappa\lambda}$, and hence the whole right side of the equation, can be expressed in terms of $d H_{\alpha}$, $d H_{\beta}\Sic{60}$, $d H_{\gamma}$. We put:
\[
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}F_{\kappa\lambda}F_{\kappa\mu}\,dH_{\lambda\mu}\right\} =
\phi_1\,dH_{\alpha} + \phi_2\,dH_{\beta} + \phi_3\,dH_{\gamma},
\]
and confine ourselves to determining $\phi_{1}$, since the other two quantities can be obtained from it by interchanging the index $\alpha$ with $\beta$ and $\gamma$, respectively. By \FR{60-21}{(21)},
\[
dH_{\lambda\mu} =
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\beta}g_{\gamma}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}f_{\beta\gamma\kappa}f_{\beta\gamma\nu}\, dH_{\alpha}\right\};
\]
and hence
\[
\phi_1 = (-1)^{\beta\gamma \mid \alpha}g_{\beta}g_{\gamma}f_{\beta\gamma\nu}
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}
f_{\beta\gamma\kappa}F_{\kappa\lambda}F_{\kappa\mu}\right\}.
\]

We now consider the quadratic function
\[
\phi(x,\, y,\, z) =
\SumS{\kappa,\lambda,\mu}\left\{
(-1)^{\lambda\mu \mid \kappa}f_{\beta\lambda\mu}f_{\gamma\lambda\mu}
f_{\beta\gamma\kappa}F_{\kappa\lambda}F_{\kappa\mu}\right\},
\]
disregarding, in transforming it, the relation $L = 0$ among $x$, $y$, $z$. If we now set $F_{\lambda\mu} = 0$, the sum reduces to its first term. At the same time, the equation among $F_{\kappa\lambda}$, $F_{\beta\lambda}$, $F_{\mu\lambda}$ reduces to the following:
\[
(-1)^{\beta\mu \mid \kappa}f_{\beta\mu\lambda}F_{\kappa\lambda} +
(-1)^{\mu\kappa \mid \beta}f_{\mu\kappa\lambda}F_{\beta\lambda} = 0,
\]
or
\[
f_{\beta\lambda\mu}F_{\kappa\lambda} =
(-1)^{\beta\kappa \mid \mu}f_{\kappa\lambda\mu}F_{\beta\lambda}.
\]
Thus, still assuming that $F_{\lambda\mu} = 0$, we obtain:
\[
\phi(x,\, y,\, z) =
(-1)^{\kappa \mid \lambda+\beta \mid \mu}
f_{\kappa\lambda\mu}f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu}.
\]
But by formula~\FR{50-d}{(d)},
\[
f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu} -
f_{\gamma\lambda\beta}f_{\gamma\kappa\mu}F_{\lambda\mu}F_{\beta\kappa} =
(-1)^{\kappa \mid \lambda+\mu \mid \beta}g_{\alpha}g_{\nu}G_{\alpha\nu};
\]
and hence, since $F_{\lambda\mu} = 0$ is assumed:
\begin{align*}
f_{\gamma\lambda\mu}f_{\gamma\beta\kappa}F_{\lambda\beta}F_{\kappa\mu} &=
(-1)^{\kappa \mid \lambda+\mu \mid \beta}
g_{\alpha}g_{\nu}G_{\alpha\nu},\\
\phi(x,\, y,\, z) &=
-g_{\alpha}g_{\nu}f_{\kappa\lambda\mu}G_{\alpha\nu}.
\end{align*}
This relation was derived on the assumption that $F_{\lambda\mu} = 0$. But it is easy to see that it must hold identically. For both the right and the left side are symmetric with respect to the three indices $\kappa$, $\lambda$, $\mu$. Hence
\[
\phi(x,\, y,\, z) +
g_{\alpha}g_{\nu}f_{\kappa\lambda\mu}G_{\alpha\nu}
\]
must be divisible by the three linear functions $F_{\lambda\mu}$, $F_{\mu\kappa}$, and $F_{\kappa\lambda}$. But since this expression is only of the second order, it must be identically zero. Substituting the value of $\phi(x,\, y,\, z)$ thus found, we now obtain
\[
\phi_1 = - (-1)^{\beta\gamma \mid \alpha}
g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}f_{\kappa\lambda\mu}f_{\beta\gamma\nu}G_{\alpha\nu}.
\]

\Pg{68} From this we obtain $\phi_2$ and $\phi_3$ by interchanging the indices $\alpha$, $\beta$, $\gamma$. Now we had:
\[
PB = R(\phi_1\, dH_{\alpha} + \phi_2\, dH_{\beta} + \phi_3\, dH_{\gamma}).
\]
Hence:
\begin{align*}
- PB &= g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}f_{\kappa\lambda\mu}R
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}G_{\alpha\nu}\, dH_{\alpha}\right\},\\
PA &= f_{\kappa\lambda\mu} \sqrt{R} \sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}\, \Delta;
\end{align*}
and since $A = -B $ it follows that:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}G_{\alpha\nu}\, dH_{\alpha}\right\} =
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}\sqrt{R}}\, \Delta.
\]

In this formula we also replace
\[
G_{\alpha\nu}\text{ by }\frac{RF_{\alpha\nu}}{H_{\alpha}H_{\nu}}, \quad
\text{ and }\frac{dH_{\alpha}}{H_{\alpha}}\text{ by }d\log H_{\alpha};
\]
this finally gives:
\FA{68-28}\[
\tag{28}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
f_{\beta\gamma\nu}F_{\alpha\nu}d\log H_{\alpha}\right\} =
\frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} H_{\nu}}
{g_{\alpha}g_{\beta}g_{\gamma}g_{\nu}(\sqrt{R})^3}\, \Delta,
\]
where the differential $\Delta$ is defined by equation~\FR{66-27}{(27)}. -- From this formula it is now easy to derive a relation among $d\log H_{\alpha}$, $d\log H_{\beta}$, and $d\log H_{\gamma}$, for example by interchanging $\nu$ and $\kappa$ and eliminating $\Delta$ from the two equations thus obtained. But we shall content ourselves with this simpler formula, which suffices for later purposes.

\Sect{2-11}{§~11}{}{§ 11 [Relations between even and odd σ-functions]}

Our investigation so far has defined the quotients of any two odd $\sigma$ as \Example{57}algebraic functions of two systems of values $x : y : z$ and $x' : y' : z'$, which satisfy the equations of rank three $L = 0$ and $L' = 0$. If we take the latter system as constant and so regard the quotient $\dfrac{\sigma_m}{\sigma_n}$ as depending on $(x,\, y,\, z)$ alone, then
\[
\frac{\sigma_m}{\sigma_n} =
c\, \frac{\sqrt{\smash[b]{H_m}}}{\sqrt{\smash[b]{H_n}}},
\]
where $c$ denotes a constant. The quotient $\dfrac{H_m}{H_n}$ vanishes at two places and becomes infinite at two places, in both cases to second order. So the quotient $\dfrac{\sigma_m}{\sigma_n}$, although it is not a rational function, still has the character of one at every place of the configuration, and vanishes to first order at two places and likewise becomes infinite to first order at two others. Further, the square of a quotient $\dfrac{\sigma_m}{\sigma_n}$ is a rational \Pg{69} function, and so is the product of several distinct quotients $\dfrac{\sigma_a}{\sigma_b}$, $\dfrac{\sigma_c}{\sigma_d}$, etc., provided only that the indices $a$, $b$, $c$, $d$, etc., satisfy the condition that the index composed of them all is equal to the index $0$. These quotients exhibit the same properties if we regard them as depending on $(x',\, y',\, z')$.

For now, if we keep the condition among the quantities $L$ that restricts the variability of the arguments, we have two problems to solve: the first concerns the quotient of two even $\sigma$, and the second the quotient of an even and an odd one. We must represent these quotients as algebraic functions of the two systems of quantities $(x,\, y,\, z)$ and $(x',\, y',\, z')$ and determine their properties. So we must now set up relations between the even and odd $\sigma$. There is a very considerable wealth of such relations among these $64$ quantities; and if all that mattered were to set up some expressions for the quantities we are looking for, the problem would quickly be solved. But the representations that direct elimination gives do not let you see at once all the essential algebraic properties of these quantities, and so the investigation has to take a somewhat longer road.

If, in the linear equation among four products of odd theta functions
\[
\, \Theta _{\alpha\mu} \, \Theta _{\alpha\nu}, \quad
\, \Theta _{\beta\mu}  \, \Theta _{\beta\nu}, \quad
\, \Theta _{\gamma\mu} \, \Theta _{\gamma\nu}, \quad
\, \Theta _{\lambda\mu} \, \Theta _{\lambda\nu},
\]
we increase the arguments by the system of half-periods belonging to the index $\lambda\mu$, it becomes a linear relation among
\[
\, \Theta _{\alpha\lambda} \, \Theta _{\beta\gamma\kappa}, \quad
\, \Theta _{\beta\lambda}  \, \Theta _{\gamma\alpha\kappa}, \quad
\, \Theta _{\gamma\lambda} \, \Theta _{\alpha\beta\kappa}, \quad
\, \Theta _0               \, \Theta _{\mu\nu}.
\]
This equation is obtained from the fundamental formula~\FR{35-1}{(1)} by putting
\[
k = \lambda, \quad
l = \lambda\mu\nu, \quad
m = \kappa\mu.
\]
Then, since $kl$ is an odd index, we obtain:
\[
\sum^{7}_{\alpha = 0} \left[
(-1)^{(\lambda\alpha,\lambda\mu\nu\alpha,\kappa\mu\alpha)}
c_{\alpha\kappa\mu}c_{\alpha\kappa\nu}
\, \Theta _{\alpha\lambda}\, \Theta _{\alpha\lambda\mu\nu}
\right] = 0.
\]
Here the terms corresponding to the values $\alpha = 0$, $\kappa$, $\mu$, $\nu$ of the summation index vanish. If we therefore denote the primitive indices other than $\kappa$, $\lambda$, $\mu$, $\nu$ by $\alpha$, $\beta$, $\gamma$, then the values $\lambda$, $\alpha$, $\beta$, $\gamma$ must be assigned to the summation index. Thus we obtain:
\begin{gather*}
(-1)^{(0,\mu\nu,\alpha\beta\gamma\nu)}c_{\kappa\lambda\mu}c_{\kappa\lambda\nu}\, \Theta _0\, \Theta _{\mu\nu}\\
+ \SumS{\alpha,\beta,\gamma}\left\{
(-1)^{(\lambda\alpha,\lambda\mu\nu\alpha,\lambda\nu\beta\gamma)}
c_{\alpha\kappa\mu}c_{\alpha\kappa\nu}\Sic{62}\,
\Theta _{\alpha\lambda}\, \Theta _{\beta\gamma\kappa}
\right\} = 0.
\end{gather*}
\Pg{70} Now for $(0,\ \mu\nu,\ \alpha\beta\gamma\nu)$ we have:
\[
K = \nu, \quad L = 0, \quad M = 0.
\]
Hence:
\[
(0,\, \mu\nu,\, \alpha\beta\gamma\nu) = \alpha\beta\gamma\nu\mid\mu\nu + \mu\nu
\mid \alpha\beta\gamma\nu \equiv 1\bmod 2.
\]
For the symbol $(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)$, on the other hand, we have:
\[
K = \lambda\nu, \quad L = \lambda, \quad M = \lambda\alpha;
\]
and since
\[
\lambda\mu\nu\alpha\mid\lambda\nu\beta\gamma+\lambda\nu\beta\gamma\mid\lambda\mu\nu\alpha \equiv 0\bmod 2,
\]
we obtain:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
\lambda\nu \mid \lambda\alpha+\lambda\mid\lambda\mu\nu\alpha+\lambda\alpha\mid\lambda\nu\beta\gamma.
\]
For $\lambda\nu\mid\lambda\alpha$ we can substitute $1 + \lambda\alpha\mid\lambda\nu$; hence for
\[
\lambda\nu\mid\lambda\alpha + \lambda\alpha\mid\lambda\nu\beta\gamma : 1 + \lambda\alpha\mid\beta\gamma,
\]
or:
\[
1 + \lambda\mid\beta\gamma + \alpha\mid\beta\gamma.
\]
We therefore obtain:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
1 + \alpha\mid\beta\gamma + \lambda\mid\beta\gamma + \lambda\mid\lambda\mu\nu\alpha.
\]
Now
\begin{align*}
\lambda\mid\beta\gamma + \lambda\mid\lambda\mu\nu\alpha
&\equiv \lambda\mid\lambda\mu\nu\alpha\beta\gamma
\equiv \lambda\mid\kappa,\\
\alpha\mid\beta\gamma
&\equiv \beta\gamma\mid\alpha.
\end{align*}
Hence:
\[
(\lambda\alpha,\, \lambda\mu\nu\alpha,\, \lambda\nu\beta\gamma)\equiv
1 + \lambda\mid\kappa + \beta\gamma\mid\alpha\bmod 2.
\]
If we now introduce the quantities $\sigma$ into the above equation, it takes the following form with the signs thus determined:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma\, \mid\, \alpha}
\frac{-e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}l_{\alpha\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}l_{\mu\nu}}\sigma_{\alpha\lambda}\sigma_{\beta\gamma\kappa}
\right\} = (-1)^{\lambda\mid\kappa}\sigma_0\sigma_{\mu\nu}.
\]
We must now express the coefficient
\[
\frac{-e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}l_{\alpha\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}l_{\mu\nu}} = Q
\]
as a function of the independent parameters. First, by equation \FR{34-79}{(79)} of the first part:
\[
\frac{l_{\alpha\lambda}}{l_{\mu\nu}} =
\frac{g_{\alpha}g_{\lambda}l_{\mu}l_{\nu}e_{\mu\nu}}{g_{\mu}g_{\nu}l_{\alpha}l_{\lambda}e_{\alpha\lambda}}.
\]
If we now put
\[
\frac{e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\beta\gamma\kappa}e_{\mu\nu}e_{\lambda}}
{e_{\kappa\lambda\mu}e_{\kappa\lambda\nu}e_{\alpha\lambda}} = E,
\]
we accordingly have:
\[
Q = \frac{-g_{\alpha}g_{\lambda}l_{\mu}l_{\nu}}
{g_{\mu}g_{\nu}l_{\alpha}l_{\lambda}e_{\lambda}}\, E,
\]
or, since by formula~\FR{30-69}{(69)} \Pg{71}
\[
e_{\lambda}l^2_{\lambda} = - r^4l^2g_{\lambda},
\]
we have:
\[
Q = \frac{g_{\alpha}l_{\lambda}l_{\mu}l_{\nu}}{r^4l^2g_{\mu}g_{\nu}l_{\alpha}}\, E.
\]

If we expand the products $e_{\alpha\lambda}$, $e_{\mu\nu}$, $e_{\lambda}$ in the quotient denoted by $E$ into their factors, all the factors of the denominator cancel against factors in the numerator. What remains is a product of 16 factors that can be split into four parts:
\begin{align*}
&e_{\beta\gamma\kappa}e_{\beta\gamma\lambda}e_{\beta\kappa\lambda}e_{\gamma\kappa\lambda}, \quad
e_{\beta\lambda\mu}e_{\beta\lambda\nu}e_{\beta\mu\nu}e_{\lambda\mu\nu},\\
&e_{\alpha\kappa\mu}e_{\alpha\kappa\nu}e_{\alpha\mu\nu}e_{\kappa\mu\nu}, \quad
e_{\gamma\lambda\mu}e_{\gamma\lambda\nu}e_{\gamma\mu\nu}e_{\lambda\mu\nu}.
\end{align*}

By formulas~\FR{27-51}{(51)} and \FR{30-64}{(64)}, these four products are respectively equal to:
\begin{align*}
&rl_{\alpha}l_{\mu}l_{\nu}f_{\alpha\mu\nu}, \quad
rl_{\gamma}l_{\alpha}l_{\kappa}f_{\gamma\alpha\kappa},\\
&rl_{\beta}l_{\gamma}l_{\lambda}f_{\beta\gamma\lambda}, \quad
rl_{\alpha}l_{\beta}l_{\kappa}f_{\alpha\beta\kappa}.
\end{align*}

Their product is therefore:
\begin{align*}
E &= r^4l^3_{\alpha}l^2_{\beta}l^2_{\gamma}l^2_{\kappa}l_{\lambda}l_{\mu}l_{\nu}
f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}f_{\alpha\beta\kappa}\\
&= \frac{r^4l^2l_{\alpha}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}
f_{\alpha\beta\kappa}}
{l_{\lambda}l_{\mu}l_{\nu}}.
\end{align*}
Consequently:
\[
Q = \frac{g_{\alpha}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}f_{\gamma\alpha\kappa}f_{\alpha\beta\kappa}}
{g_{\mu}g_{\nu}}.
\]

We can now write the equation in its expanded form:
\FA{71-29}\[
\tag{29}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}f_{\alpha\mu\nu}
f_{\beta\gamma\lambda}\sigma_{\alpha\lambda}\sigma_{\beta\gamma\kappa}
\right\} =
(-1)^{\lambda \mid \kappa}g_{\mu}g_{\nu}\sigma_0\sigma_{\mu\nu}.
\]
If we multiply it by
\[
\frac{\sigma_{\alpha}\sigma_{\beta}\sigma_{\gamma}\sigma_{\kappa}\sigma_{\lambda}}{\sigma_0},
\]
and introduce the new notation:
\[
\frac{\sigma_{\kappa}\sigma_{\lambda}\sigma_{\mu}\sigma_{\kappa\lambda\mu}}{\sigma_0} = \omega_{\kappa\lambda\mu},
\]
we obtain the following linear equation among the three quantities $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$:
\FA{71-30}\[
\tag{30}
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}
\phi_{\alpha\lambda}\omega_{\beta\gamma\kappa}\Sic{63}\right\}
= (-1)^{\lambda \mid \kappa}g_{\mu}g_{\nu}\chi_{\mu\nu},
\]
in which the quantities $\phi$ and $\chi$ are to be replaced by their expressions in terms of $(x,\, y,\, z)$, $(x',\, y',\, z')$, namely
\[
\phi_{\alpha\lambda} = F_{\alpha\lambda}F'_{\alpha\lambda}, \quad
\chi_{\mu\nu} = G_{\mu\nu}G'_{\mu\nu}.
\]

\Sect{2-12}{\Pg{72}§~12}{}{§ 12 [The quantities ωκλμ and the linear functions Mβ,ακ]}

In what follows we shall regard $x'$, $y'$, $z'$ as fixed quantities, so that $\phi_{\alpha\lambda}$ differs from $F_{\alpha\lambda}$, and $\chi_{\mu\nu}$ from $G_{\mu\nu}$, only by constant factors. From the relation we have derived among the quantities $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$, we can obtain two new equations among the same quantities by interchanging $\lambda$ with $\mu$ and $\nu$.

In all three equations, the coefficients of $\omega_{\beta\gamma\kappa}$, $\omega_{\gamma\alpha\kappa}$, $\omega_{\alpha\beta\kappa}$ are homogeneous linear functions of $x$, $y$, $z$. In each case the coefficient of $\omega_{\beta\gamma\kappa}$ vanishes at the point $\alpha$, that of $\omega_{\gamma\alpha\kappa}$ at the point $\beta$, and that of $\omega_{\alpha\beta\kappa}$ at the point $\gamma$. Further, on the right side of all three equations there is a homogeneous quadratic function vanishing at the four points $\alpha$, $\beta$, $\gamma$, $\kappa$. If we multiply these three equations by arbitrary constants $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$ and add them, the resulting equation
\[
A\omega_{\beta\gamma\kappa} + B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} = D
\]
must have the same properties. Now, since $A$ is a linear function of $x$, $y$, $z$ that vanishes at the point $\alpha$ and contains three arbitrary quantities $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$, we can choose the latter so that the coefficient $A$ is identically zero. The equation then reduces to the following:
\[
B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} = D.
\]
$A$, $B$, $C$, $D$ are given by the following expressions:
\begin{align*}
&A = (-1)^{\beta\gamma \mid \alpha}g_{\alpha}f_{\alpha\beta\kappa}f_{\alpha\gamma\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\alpha\mu\nu}f_{\beta\gamma\lambda}
F'_{\alpha\lambda}F_{\alpha\lambda}\right\},\\
&B = (-1)^{\gamma\alpha \mid \beta}g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\beta\mu\nu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F_{\beta\lambda}\right\},\\
&C = (-1)^{\alpha\beta \mid \gamma}g_{\gamma}f_{\gamma\alpha\kappa}f_{\gamma\beta\kappa}
\SumS{\lambda,\mu,\nu}\left\{
c_{\lambda}f_{\gamma\mu\nu}f_{\alpha\beta\lambda}
F'_{\gamma\lambda}F_{\gamma\lambda}\right\},\\
&D = \SumS{\lambda,\mu,\nu}\left\{(-1)^{\lambda \mid \kappa}
c_{\lambda}g_{\mu}g_{\nu}G'_{\mu\nu}G_{\mu\nu}\right\}.
\end{align*}
Here $c_{\lambda}$, $c_{\mu}$, $c_{\nu}$ are to be chosen so that $A$ is identically zero. Now by formula~\FR{48-a}{(a)} the identity among $F_{\alpha\lambda}$, $F_{\alpha\mu}$, $F_{\alpha\nu}$ is:
\[
\SumS{\lambda,\mu,\nu}\left\{(-1)^{\mu\nu \mid \lambda}f_{\alpha\mu\nu}F_{\alpha\lambda}\right\} = 0.
\]

The equation $A = 0$ must be identical with this; it follows that we must put
\begin{align*}
&c_{\lambda} = c(-1)^{\mu\nu \mid \lambda}
f_{\beta\gamma\mu}f_{\beta\gamma\nu}F'_{\alpha\mu}F'_{\alpha\nu}\Sic{65},\\
&c_{\mu} = c(-1)^{\nu\lambda \mid \mu}
f_{\beta\gamma\nu}f_{\beta\gamma\lambda}F'_{\alpha\nu}F'_{\alpha\lambda},\\
&c_{\nu} = c(-1)^{\lambda\mu \mid \nu}
f_{\beta\gamma\lambda}f_{\beta\gamma\mu}F'_{\alpha\lambda}F'_{\alpha\mu}.
\end{align*}
\Pg{73}

We can assign the factor $c$ any value. Apart from this, $B$, $C$, $D$ are now definite functions of $x$, $y$, $z$ whose expressions we must simplify. $B$ is expressed linearly in terms of $F_{\beta\lambda}$, $F_{\beta\mu}$, $F_{\beta\nu}$; because of the relation among these quantities, $B$ must also be expressible in this way:
\[
B = B_1F_{\beta\mu} + B_2F_{\beta\nu}.
\]
To determine $B_1$, we must set $(x,\, y,\, z)$ = $(a_{\nu},\, b_{\nu},\, c_{\nu})$; then on the one hand
\[
B = (-1)^{\nu \mid \beta\mu}f_{\beta\mu\nu}B_1,
\]
and on the other hand, under the substitutions
\[
F_{\beta\lambda}\text{ into }(-1)^{\nu \mid \beta\lambda}f_{\beta\lambda\nu}, \quad
F_{\beta\mu}\text{ into }(-1)^{\nu \mid \beta\mu}f_{\beta\mu\nu}, \quad
F_{\beta\nu}\text{ into }0,
\]
we have:
\[
B = (-1)^{\gamma\alpha \mid \beta}g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\beta\lambda\nu}f_{\beta\mu\nu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}.
\]

Hence:
\[
(-1)^{\nu \mid \beta\mu}B_1 = (-1)^{\gamma\alpha \mid \beta}
g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}.
\]
Substituting the value of $c_{\lambda}$ here changes
\[
\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda}c_{\lambda}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}\right\}
\]
into
\[
cf_{\beta\gamma\nu}F'_{\alpha\nu}\SumS{\lambda,\mu}\left\{
(-1)^{\nu \mid \beta\lambda+\mu\nu \mid \lambda}
f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}F'_{\beta\lambda}F'_{\alpha\mu}\right\},
\]
or, since
\[
\nu\mid\beta\lambda+\mu\nu\mid\lambda\equiv \mu\mid\lambda+\alpha\mid\beta+\alpha\nu\mid\beta\bmod 2,
\]
into
\[
c(-1)^{\alpha\nu \mid \beta}f_{\beta\gamma\nu}F'_{\alpha\nu}\SumS{\lambda,\mu}\left\{
(-1)^{\alpha \mid \beta+\mu \mid \lambda}f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F'_{\alpha\mu}\right\}.
\]
But by formula~\FR{49-c}{(c)} we have:
\[
\SumS{\lambda,\mu}\left\{
(-1)^{\alpha \mid \beta+\mu \mid \lambda}
f_{\gamma\beta\mu}f_{\gamma\alpha\lambda}
F'_{\beta\lambda}F'_{\alpha\mu}\right\} =
g_{\kappa}g_{\nu}G'_{\kappa\nu}.
\]
Hence:
\[
(-1)^{\nu \mid \beta\mu}B_1 = (-1)^{\gamma\alpha \mid \beta}
g_{\beta}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}
c(-1)^{\alpha\nu \mid \beta}f_{\beta\gamma\nu}F'_{\alpha\nu}
g_{\kappa}g_{\nu}G'_{\kappa\nu},
\]
or, since
\[
\nu\mid\beta\mu+\gamma\alpha\mid\beta+\alpha\nu\mid\beta\equiv\nu\mid\mu+\gamma\mid\beta:
\]
\[
B_1 = c(-1)^{\gamma \mid \beta+\nu \mid \mu}
g_{\beta}g_{\kappa}g_{\nu}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}.
\]
We obtain the other coefficient $B_2$ from this by interchanging $\mu$ and $\nu$. Thus:
\[
B = c(-1)^{\gamma \mid \beta}g_{\beta}g_{\kappa}f_{\beta\gamma\kappa}f_{\beta\alpha\kappa}
\SumS{\mu,\nu}\left\{(-1)^{\nu \mid \mu}
g_{\nu}f_{\beta\gamma\nu}f_{\beta\lambda\nu}F'_{\alpha\nu}
G'_{\kappa\nu}F_{\beta\mu}\right\}.
\]

\Pg{74} The expression $C$ is obtained from $B$ by interchanging $\beta$ and $\gamma$. Hence:
\[
C = c(-1)^{\beta \mid\gamma}g_{\gamma}g_{\kappa}f_{\beta \gamma \kappa}f_{\gamma \alpha \kappa}\SumS{\mu, \nu}
\left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}f_{\gamma\lambda\nu}
F'_{\alpha\nu}G'_{\kappa\nu}F_{\gamma\mu}\right\}.
\]

In a similar way we can transform $D$. This expression is initially given linearly in terms of $G_{\mu\nu}, G_{\nu\lambda}, G_{\lambda\mu}$; but since there is also a linear relation among these three quantities, it must be possible to bring $D$ to the form:
\[
D = D_1G_{\lambda\nu}+D_2G_{\lambda \mu}.
\]
Here again we can determine $D_1$ by setting $(x,\, y,\, z)= (a_{\nu}, b_{\nu}, c_{\nu})$, which gives the substitutions
\[
G_{\mu\nu}\text{ into }\frac{(-1)^{\nu \mid \mu\nu}}{g_{\nu}}, \quad
G_{\nu\lambda}\text{ into }\frac{(-1)^{\nu \mid \lambda\nu}}{g_{\nu}}, \quad
G_{\lambda \mu}\text{ into } 0;
\]
accordingly we obtain:
\[
\frac{(-1)^{\nu \mid \lambda\nu}}{g_{\nu}}D_1=\SumS{\lambda,\mu}
\left\{(-1)^{\lambda \mid\kappa+\nu \mid\mu \nu}c_{\lambda}g_{\mu}G'_{\mu \nu}\right\},
\]
or, substituting the value of $c_{\lambda}$:
\[
\frac{(-1)^{\nu \mid\lambda \nu}}{g_{\nu}}D_1=cf_{\beta \gamma \nu}F'_{\alpha \nu}\SumS{\lambda
,\mu}\left\{(-1)^{\lambda \mid\kappa+\nu \mid\mu \nu +\mu \nu \mid\lambda}
g_{\mu}f_{\mu \beta \gamma}F'_{\mu \alpha}G'_{\mu \nu}\right\}.
\]
Now
\[
\lambda \mid \kappa + \nu \mid \mu \nu + \mu \nu \mid\lambda \equiv 1 +\lambda \mu \mid \kappa\nu +\lambda
\kappa\mid \mu.
\]
Hence:
\[
D_1=-(-1)^{\nu \mid\lambda \nu +\lambda \mu \mid\kappa\nu}cg_{\nu}f_{\beta \gamma \nu}F'_{\alpha \nu}
\SumS{\lambda,\mu}\left\{(-1)^{\lambda \kappa \mid \mu}
g_{\mu}f_{\mu \beta \gamma}F'_{\mu \alpha}G'_{\mu \nu}\right\}.
\]
But by formula \FR{51-f}{(f)}:
\begin{gather*}
(-1)^{\lambda \kappa \mid \mu}g_{\mu}f_{\mu\beta\gamma}F'_{\mu\alpha}G'_{\mu\nu}+
(-1)^{\mu\kappa \mid \lambda}g_{\lambda}f_{\lambda  \beta \gamma}F'_{\lambda \alpha}G'_{\lambda \nu}\\
+(-1)^{\lambda\mu \mid \kappa}g_{\kappa}f_{\kappa\beta\gamma}F'_{\kappa\alpha}G'_{\kappa\nu}=0.\end{gather*}
Hence
\[
D_1=(-1)^{\nu \mid\lambda \nu+ \lambda \mu \mid\nu}cg_{\nu}f_{\beta \gamma \nu}
F'_{\alpha \nu}g_{\kappa}f_{\kappa\beta \gamma}F'_{\kappa\alpha}G'_{\kappa\nu},
\]
or, since
\begin{gather*}
\nu \mid \lambda \nu +\lambda \mu \mid\nu \equiv 1+\nu \mid\mu
\text{ holds:}       \\
D_1 = -(-1)^{\nu \mid\mu} c g_{\kappa} g_{\nu}
f_{\beta \gamma \kappa} f_{\beta \gamma \nu}
F'_{\alpha\kappa} F'_{\alpha \nu} G'_{\kappa\nu}.
\end{gather*}

The other coefficient, $D_2$, is obtained by interchanging $\mu $ and $\nu $. Thus:
\[
D = - cg_{\kappa}f_{\beta\gamma\kappa} F'_{\alpha\kappa}
\SumS{\mu,\nu} \left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}F'_{\alpha\nu}G'_{\kappa\nu}
G_{\lambda\nu}\right\}.
\]
We now put
\[
c=(-1)^{\gamma \mid \beta}\frac{H'_{\kappa}}{g_{\kappa}f_{\beta\gamma\kappa}}.
\]
\Pg{75} We then obtain the three coefficients of our equation expressed by the following formulas:
\begin{align*}
B &= g_{\beta}f_{\beta\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
f_{\beta\lambda\nu}F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\beta\mu}\right\},\\
{}- C &= g_{\gamma}f_{\gamma\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
f_{\gamma\lambda\nu}F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\gamma\mu}\right\},\\
D &= (-1)^{\beta \mid \gamma}F'_{\alpha\kappa}
\SumS{\mu,\nu}\left\{(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}G_{\lambda\nu}\right\};
\end{align*}
or, putting for the moment
\[
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa} = r_1, \quad
(-1)^{\mu \mid \nu}g_{\mu}f_{\beta\gamma\mu}
F'_{\alpha\mu}G'_{\kappa\mu}H'_{\kappa} = r_2:
\]
\begin{align*}
B &= g_{\beta}f_{\beta\alpha\kappa}(f_{\beta\lambda\nu}F_{\beta\mu}r_1+f_{\beta\lambda\mu}F_{\beta\nu}r_2),\\
{}-C &= g_{\gamma}f_{\gamma\alpha\kappa}(f_{\gamma\lambda\nu}F_{\gamma\mu}r_1+f_{\gamma\lambda\mu}F_{\gamma\nu}r_2),\\
D &= (-1)^{\beta \mid \gamma}F'_{\alpha\kappa}(G_{\lambda\nu}r_1+G_{\lambda\mu}r_2).
\end{align*}
From this representation a particular relation among these three quantities emerges. For by formula~\FR{50-d}{(d)}:
\[
g_{\beta}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}G_{\beta\mu}-
g_{\gamma}f_{\gamma\alpha\kappa}f_{\gamma\lambda\nu}G_{\gamma\mu} =
(-1)^{\beta \mid \gamma}F_{\alpha\kappa}F_{\lambda\nu}.
\]
If we now make the following replacements, as \FR{57-19}{(19)} allows:
\begin{align*}
G_{\beta\mu}\text{ by }\frac{RF_{\beta\mu}}{H_{\beta}H_{\mu}}, \quad
&G_{\gamma\mu}\text{ by }\frac{RF_{\gamma\mu}}{H_{\gamma}H_{\mu}},\\
F_{\alpha\kappa}\text{ by }\frac{H_{\alpha}H_{\kappa}G_{\alpha\kappa}}{R}, \quad
&F_{\lambda\nu}\text{ by }\frac{H_{\lambda}H_{\nu}G_{\lambda\nu}}{R}
\end{align*}
and note that the product of all the quantities $H_{\alpha}$ is equal to $R^3$, we obtain the following new formula:
\[
g_{\beta}f_{\beta\alpha\kappa}f_{\beta\lambda\nu}H_{\gamma}F_{\beta\mu} -
g_{\gamma}f_{\gamma\alpha\kappa}\Sic{66}
f_{\gamma\lambda\nu}H_{\beta}F_{\gamma\mu} =
(-1)^{\beta \mid \gamma}G_{\alpha\kappa}G_{\lambda\nu}.
\]
This gives:
\[
BH_{\gamma} + CH_{\beta} = (-1)^{\beta\,\mid\gamma}G_{\alpha\kappa}
(G_{\lambda\nu}r_1 + G_{\lambda\mu}r_2).
\]
Hence:
\[
D = \frac{F'_{\alpha\kappa}}{G_{\alpha\kappa}}(BH_{\gamma} + CH_{\beta}).
\]
This yields the equation
\[
B\omega_{\gamma\alpha\kappa} + C\omega_{\alpha\beta\kappa} =
\frac{F'_{\alpha\kappa}}{G_{\alpha\kappa}}(BH_{\gamma} + CH_{\beta}),
\]
or:
\[
B\left(\omega_{\gamma\alpha\kappa} - \frac{H_{\gamma}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right) =
- C\left(\omega_{\beta\alpha\kappa} - \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right).
\]
We now introduce a permanent notation for the two linear functions $B$ and $-C$, the latter obtained from $B$ by interchanging $\beta$ and $\gamma$. The original representation of $B$ was symmetric with respect to the indices $\lambda$, $\mu$, $\nu$, \Pg{76} and the new one is symmetric with respect to $\lambda$ and $\gamma$; hence $B$ is unchanged by interchanging the four indices $\gamma$, $\lambda$, $\mu$, $\nu$ among themselves. The value of this expression is also unchanged if we interchange $\alpha$ and $\kappa$. This is shown by the second form, for because of the equation $L' = 0$ we have
\[
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa} =
F'_{\kappa\nu}G'_{\alpha\nu}H'_{\alpha}.
\]
We can therefore denote the expression $B$ by the two indices $\beta$ and $\alpha\kappa$. If we put
\[
B = M_{\beta,\alpha\kappa},
\]
then
\[
- C = M_{\gamma,\alpha\kappa};
\]
and our equation becomes:
\[
M_{\beta,\alpha\kappa}\left(\omega_{\gamma\alpha\kappa} - \frac{H_{\gamma}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right) =
M_{\gamma,\alpha\kappa}\left(\omega_{\beta\alpha\kappa}\Sic{67}
 - \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}\right).
\]
It follows that the quotient
\[
\frac{G_{\alpha\kappa}\omega_{\beta\alpha\kappa} - H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}M_{\beta,\alpha\kappa}}
\]
must have a value independent of the index $\beta$. We denote this quantity, as yet unknown, by $P_{\alpha\kappa}$. We then obtain:
\FA{76-31}\[
\tag{31}
\omega_{\beta\alpha\kappa}
- \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}
= P_{\alpha\kappa}M_{\beta,\alpha\kappa}.
\]
Here $M_{\beta,\alpha\kappa}$ denotes a linear function of $x$, $y$, $z$ that vanishes at the point $\beta$ and is given by the following expression:
\FA{76-32}\[
\tag{32}
M_{\beta,\alpha\kappa} = g_{\beta}f_{\beta\alpha\kappa}\SumS{\mu,\nu}\left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\beta\gamma\nu}f_{\beta\lambda\nu}
F'_{\alpha\nu}G'_{\kappa\nu}H'_{\kappa}F_{\beta\mu}\right\}.
\]

\Sect{2-13}{§~13}{}{§ 13 [Determination of the quantities Pακ; the functions Ωκ and J]}

To determine the quantities $P_{\alpha\kappa}$, we interchange $\alpha$ and $\beta$ in equation~\FR{76-31}{(31)}. Then $\omega_{\beta\alpha\kappa}$ remains unchanged, so
\[
\frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}} + P_{\alpha\kappa}M_{\beta,\alpha\kappa} =
\frac{H_{\alpha}F'_{\beta\kappa}}{G_{\beta\kappa}} + P_{\beta\kappa}M_{\alpha,\beta\kappa};
\]
or:
\[
\frac{H_{\alpha}F'_{\beta\kappa}}{G_{\beta\kappa}}
- \frac{H_{\beta}F'_{\alpha\kappa}}{G_{\alpha\kappa}}
= P_{\alpha\kappa}M_{\beta,\alpha\kappa} - P_{\beta\kappa}M_{\alpha,\beta\kappa}.
\]
First we transform the left side of this equation. It is equal to:
\[
\frac{H_{\alpha}H_{\kappa}G_{\alpha\kappa}F'_{\beta\kappa} -
H_{\beta}H_{\kappa}G_{\beta\kappa}F'_{\alpha\kappa}}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}},
\]
or, since
\[
H_{\alpha}H_{\kappa}G_{\alpha\kappa} = RF_{\alpha\kappa}, \quad
H_{\beta}H_{\kappa}G_{\beta\kappa} = RF_{\beta\kappa},
\]
\Pg{77} to:
\[
\frac{R(F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa})}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}}.
\]

The factor of the numerator
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa}
\]
is obviously a linear function of $x$, $y$, $z$ that vanishes at the two points $(x',\, y',\, z')$ and $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$. If we therefore denote the determinant
\FA{77-33}\[
\tag{33}
\begin{vmatrix}
 x          & y          & z           \\
 x'         & y'         & z'          \\
 a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix}
\]
by $F_{\kappa}$, we must have
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa} = cF_{\kappa}
\]
where $c$ denotes a constant. To determine it, we set $(x,\, y,\, z) = (a_{\beta},\, b_{\beta},$ $c_{\beta})$; the quantities then change as follows:
\[
F_{\alpha\kappa} \text{ into }
(-1)^{\beta \mid \alpha\kappa} f_{\alpha\beta\kappa}, \quad
F_{\kappa} \text{ into }
(-1)^{\kappa \mid \beta} F'_{\beta\kappa}, \quad
F_{\beta\kappa} \text{ into } 0,
\]
and we thus find
\[
c = (-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa}.
\]

Thus
\FA{77-34}\[
\tag{34}
F_{\alpha\kappa}F'_{\beta\kappa} -
F_{\beta\kappa}F'_{\alpha\kappa} =
(-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa}F_{\kappa}.
\]

This transformation gives the following equation:
\[
P_{\alpha\kappa}M_{\beta,\alpha\kappa} -
P_{\beta\kappa} M_{\alpha,\beta\kappa} =
\frac{(-1)^{\alpha \mid \beta}f_{\alpha\beta\kappa} F_{\kappa}R}
{H_{\kappa}G_{\alpha\kappa}G_{\beta\kappa}}.
\]
If in this equation we interchange $\alpha$ and $\beta$ with a third index $\gamma$, we must arrive at a system of three equations with the unknowns $P_{\alpha\kappa}$, $P_{\beta\kappa}$, $P_{\gamma\kappa}$. First, however, we shall reduce the equation further by separating the constant factor $g_{\beta}f_{\beta\alpha\kappa}\Sic{69}$ from the expression $M_{\beta,\alpha\kappa}$:
\FA{77-35}\[
\tag{35}
M_{\beta,\alpha\kappa} = g_{\beta}f_{\beta\alpha\kappa}
\overline{M}_{\beta,\alpha\kappa}.
\]
For brevity we also put:
\[
\frac{F_{\kappa}R}{H_{\kappa}G_{\alpha\kappa} G_{\beta\kappa}G_{\gamma\kappa}} = Q, \quad
(-1)^{\alpha\beta \mid \gamma+\alpha \mid \beta} = \epsilon.
\]
Since $\epsilon$ is an alternating sign, we have at the same time:
\[
(-1)^{\alpha \mid \beta} = (-1)^{\alpha\beta \mid \gamma}\epsilon, \quad
(-1)^{\beta \mid \gamma} = (-1)^{\beta\gamma \mid \alpha}\epsilon, \quad
(-1)^{\gamma \mid \alpha} = (-1)^{\gamma\alpha \mid \beta}\epsilon.
\]
Accordingly, we can set up the following three equations:
\FA{77-36}\[
\tag{36}
\left\{
\begin{aligned}
&g_{\gamma}P_{\beta\kappa}\overline{M}_{\gamma,\beta\kappa} -
g_{\beta}P_{\gamma\kappa}\overline{M}_{\beta,\gamma\kappa} =
(-1)^{\beta\gamma \mid \alpha}\epsilon G_{\alpha\kappa}Q,\\
&g_{\alpha}P_{\gamma\kappa}\overline{M}_{\alpha,\gamma\kappa} -
g_{\gamma}P_{\alpha\kappa}\overline{M}_{\gamma,\alpha\kappa} =
(-1)^{\gamma\alpha \mid \beta}\epsilon G_{\beta\kappa}Q,\\
&g_{\beta}P_{\alpha\kappa}\overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}P_{\beta\kappa}\overline{M}_{\alpha,\beta\kappa} =
(-1)^{\alpha\beta \mid \gamma}\epsilon G_{\gamma\kappa}Q.
\end{aligned}
\right.
\]
\Pg{78} If we multiply these in order by
\[
g_{\alpha} f_{\alpha\lambda\mu} F_{\alpha\nu}, \quad
 g_{\beta}f_{\beta\lambda\mu}F_{\beta\nu}, \quad
g_{\gamma}f_{\gamma\lambda\mu}F_{\gamma\nu}
\]
and then add them, we obtain, by formula~\FR{51-f}{(f)} of \Go{\Here-s-2-5}{§~5}, zero on the right and an expression of the following form on the left:
\[
A P_{\alpha \kappa} +BP_{\beta \kappa} + CP_{\gamma \kappa}.
\]
Here
\[
A=g_{\beta}g_{\gamma}(f_{\gamma \lambda \mu}F_{\gamma \nu}
\overline{M}_{\beta,\alpha \kappa}
- f_{\beta \lambda \mu}F_{\beta \nu}
\overline{M}_{\gamma,\alpha \kappa});
\]
and the other two coefficients are obtained from this one by cyclic permutation of the indices $\alpha,\, \beta,\, \gamma$. Now, if for brevity we reintroduce the two quantities $r_1$ and $r_2$ of the preceding section, we have:
\begin{align*}
\overline{M}_{\beta,\alpha \kappa}
&= f_{\beta \lambda \nu}F_{\beta \mu}r_{1}
+ f_{\beta \lambda \mu}F_{\beta \nu} r_{2},\\
\overline{M}_{\gamma,\alpha \kappa}
&= f_{\gamma \lambda \nu}F_{\gamma \mu}r_{1}
+ f_{\gamma \lambda \mu}F_{\gamma \nu} r_{2}.
\end{align*}
Hence we obtain:
\[
A= g_{\beta}g_{\gamma}r_{1}(f_{\lambda \gamma \mu}
f_{\lambda \beta \nu} F_{\beta \mu}F_{\gamma \nu} -
f_{\lambda \beta \mu} f_{\lambda \gamma \nu}F_{\gamma \mu}F_{\beta \nu}).
\]
The expression in parentheses is, by formula~\FR{49-c}{(c)}, equal to $(-1)^{\beta \mid \gamma+\mu\mid \nu} g_{\alpha}g_{\kappa}G_{\alpha \kappa}$; further,
\[
r_{1} = (-1)^{\nu \mid \mu}g_{\nu}f_{\beta \gamma \nu}F'_{\alpha \nu}
  G'_{\kappa \nu} H'_{\kappa};
\]
and hence:
\[
A = -(-1)^{\beta \mid\gamma}
 g_{\alpha}  g_{\beta} g_{\gamma} g_{\kappa} g_{\nu}
G'_{\kappa\nu}H'_{\kappa}f_{\beta \gamma \nu}F'_{\alpha \nu}G_{\alpha \kappa}.
\]

We can again replace the sign $(-1)^{\beta \mid\gamma}$ by $ (-1)^{\beta \gamma \mid\alpha}\epsilon$ and divide the equation
\[
AP_{\alpha \kappa} + BP_{\beta \kappa} + CP_{\gamma \kappa} = 0
\]
by the factor common to all the coefficients
\[
-\epsilon g_{\alpha}g_{\beta}g_{\gamma}g_{\kappa}g_{\nu}G'_{\kappa\nu}H'_{\kappa}.
\]
We then obtain:
\[
\SumS{\alpha,\beta,\gamma}\left\{ (-1)^{\beta \gamma \mid\alpha}
 f_{\beta \gamma \nu}F'_{\alpha \nu}G_{\alpha \kappa}P_{\alpha \kappa}\right\} = 0.
\]
If we now put, for the moment,
\[
 P_{\alpha \kappa}G_{\alpha \kappa} = X, \quad
 P_{\beta \kappa} G_{\beta \kappa}  = Y, \quad
 P_{\gamma \kappa}G_{\gamma \kappa} = Z,
\]
there is an equation among these quantities
\[
c_1 X+ c_2 Y + c_3 Z =0,
\]
whose coefficients, by formula~\FR{48-a}{(a)}, satisfy the condition:
\[
c_1 + c_2 + c_3 = 0.
\]
Thus
\[
c_1 (X-Z)+ c_2(Y-Z)=0.
\]
If we interchange the index $\nu$ with $\mu$ here, we obtain a second relation: \Pg{79}
\[
c_1'(X-Z) + c_2'(Y-Z) = 0,
\]
and since the determinant of the coefficients $c_1 c_2'-c_2 c_1'$ is obviously nonzero, it follows that:
\[
X = Y = Z.
\]

Thus the product $P_{\alpha \kappa}G_{\alpha \kappa}$ has a value independent of the indices $\alpha,\, \kappa $. We may accordingly put:
\FA{79-37}\[
\tag{37}
P_{\kappa\lambda} = \frac{P}{G_{\kappa\lambda}}.
\]
The determination of the $21$ quantities $P_{\kappa\lambda}$ is thus reduced to that of a single quantity $P$ independent of the indices. It is now very easily determined by replacing $P_{\alpha \kappa}$ and $P_{\beta \kappa}$ by $\dfrac{P}{G_{\alpha \kappa}}$, $\dfrac{P}{G_{\beta \kappa}}$ in any one of equations~\FR{77-36}{(36)}, for example the last. This gives
\[
g_{\beta} \frac{P}{G_{\alpha \kappa}}\overline{M}_{\beta,\alpha \kappa}
 -g_{\alpha}\frac{P}{G_{\beta \kappa}}\overline{M}_{\alpha,\beta \kappa}
=(-1)^{\alpha \mid\beta}\frac{F_{\kappa}R}{G_{\alpha \kappa}G_{\beta \kappa}H_{\kappa}},
\]
or:
\FA{79-38}\[
\tag{38}
(-1)^{\alpha \mid\beta}(g_{\beta} G_{\beta \kappa}
\overline{M}_{\beta, \alpha \kappa} - g_{\alpha} G_{\alpha\kappa}
\overline{M}_{\alpha,\beta \kappa})
 = \frac{F_{\kappa}R}{P H_{\kappa}}.
\]

We can write the left side of this expression in the abbreviated form:
\[
\SumS{\alpha,\beta}\left\{ (-1)^{\beta \mid\alpha}g_{\alpha}
G_{\alpha \kappa} \overline{M}_{\alpha,\beta \kappa}\right\},
\]
and since $\overline{M}_{\alpha,\beta \kappa} $ is given by \FR{76-32}{(32)} and \FR{77-35}{(35)} in the form:
\[
\overline{M}_{\alpha,\beta \kappa} = \SumS{\mu,\nu} \left\{
(-1)^{\nu \mid \mu}g_{\nu}f_{\alpha \gamma \nu}f_{\alpha \lambda \nu}
F'_{\beta \nu}G'_{\kappa\nu}H'_{\kappa}F_{\alpha \mu}\right\},
\]
we obtain the following equation:
\FA{79-39}\[
\tag{39}
\SumS{\alpha,\beta}\ \SumS{\mu,\nu}
\left\{(-1)^{\beta  \mid\alpha +\nu \mid\mu}
g_{\alpha}g_{\nu}f_{\alpha \nu \gamma}f_{\alpha \nu \lambda}
F'_{\beta \nu}G'_{\kappa\nu}F_{\alpha \mu}G_{\kappa\alpha}\right\}=
\frac{F_{\kappa}R}{PH_{\kappa}H'_{\kappa}}.
\]
This determines the factor $P$.

On the left side we have here an integral function of $x$, $y$, $z$ and $x',\, y',\, z'$ which, as the equation shows -- and as is also readily apparent from the way it is formed -- depends on the index $\kappa$ alone. We denote it by $\Omega_{\kappa}$. The function $\Omega_{\kappa}$ is thus defined by the following equations:
\FA{79-40}\[
\tag{40}
\left\{ \begin{aligned}
& H'_{\kappa} \Omega_{\kappa} = (-1)^{\alpha \mid \beta}
  (g_{\beta}G_{\beta \kappa}\overline{M}_{\beta,\alpha \kappa}
  -g_{\alpha}G_{\alpha\kappa}\overline{M}_{\alpha,\beta \kappa}), \\
& \Omega_{\kappa} = \SumS{\alpha,\beta}\ \SumS{\mu,\nu}
  \left\{ (-1)^{\beta \mid\alpha +\nu \mid\mu} g_{\alpha} g_{\nu}
  f_{\alpha \nu \gamma} f_{\alpha \nu \lambda} F'_{\beta \nu}
  G'_{\kappa\nu} F_{\alpha \mu} G_{\kappa\alpha}\right\},
\end{aligned} \right.
\]
of which the second is equivalent to the first. Further, we introduce as a new function not the factor $P$ but the quotient \Pg{80} $\dfrac{R}{P}$, which we denote by $J$. By formula~\FR{79-39}{(39)}, this function is then defined by:
\FA{80-41}\[
\tag{41}
J=\frac{H_{\kappa}H'_{\kappa}\Omega_{\kappa}}{F_{\kappa}},
\]
and essential properties of the seven cubic functions $\Omega_{1},\, \Omega_{2} \cdots \Omega_{7}$ rest on the fact that the value of this quotient is independent of the index $\kappa$. -- Finally, the factor $P_{\alpha \kappa}$ we sought is given by the equation:
\FA{80-42}\[
\tag{42}
   P_{\alpha \kappa}= \frac{R}{JG_{\alpha \kappa}}.
\]

\Sect{2-14}{§~14}{}{§ 14 [The quotient of two even σ-functions]}

Substituting the expression found for $P_{\alpha \kappa}$ into formula~\FR{76-31}{(31)}, we first obtain:
\[
\omega_{\alpha \beta \kappa}=\frac{JH_{\beta}F'_{\alpha
\kappa}+RM_{\beta,\alpha \kappa}}{JG_{\alpha \kappa}}.
\]
Here we multiply the numerator and denominator by $F_{\kappa}$ and replace $JF_{\kappa}$ by $H_{\kappa}H'_{\kappa}\Omega_{\kappa}$. Then
\[
\omega_{\alpha \beta  \kappa}=
 \frac{H_{\beta} H_{\kappa} H'_{\kappa} \Omega_{\kappa} F'_{\alpha \kappa} +R F_{\kappa}
M_{\beta,\alpha \kappa}} {G_{\alpha \kappa}\Omega_{\kappa}H_{\kappa}H'_{\kappa}}.
\]
Next we expand the numerator of this expression by substituting for $H'_{\kappa}\Omega_{\kappa} $ the value given in the first of equations \FR{79-40}{(40)}, and introducing $g_{\beta}f_{\beta \alpha \kappa}\overline{M}_{\beta,\alpha \kappa}$ in place of $M_{\beta,\alpha \kappa}$. We then obtain the following representation of the numerator:
\begin{align*}
(-1)^{\alpha \mid\beta} H_{\beta}H_{\kappa}&F'_{\alpha \kappa}(g_{\beta}G_{\beta \kappa}
\overline{M}_{\beta,\alpha \kappa}  -g_{\alpha}G_{\alpha \kappa}
\overline{M}_{\alpha,\beta  \kappa})\\
&+ g_{\beta}f_{\beta \alpha
\kappa}RF_{\kappa}\overline{M}_{\beta,\alpha \kappa},
\end{align*}
or:
\begin{align*}
(R f_{\beta \alpha \kappa}&F_{\kappa}+(-1)^{\alpha \mid\beta}H_{\beta}H_{\kappa}G_{\beta \kappa}
F'_{\alpha \kappa}) g_{\beta}\overline{M}_{\beta,\alpha \kappa} \\
&-(-1)^{\alpha \mid\beta}H_{\beta}H_{\kappa}G_{\alpha \kappa}F'_{\alpha \kappa}
g_{\alpha}\overline{M}_{\alpha,\beta \kappa}.
\end{align*}
Now by formula~\FR{77-34}{(34)},
\[
  f_{\beta \alpha \kappa} F_{\kappa}
  + (-1)^{\alpha \mid\beta} F_{\beta \kappa} F'_{\alpha \kappa}
  = (-1)^{\alpha \mid\beta} F_{\alpha \kappa} F'_{\beta \kappa}.
\]
Multiplying this by $R$ and substituting
\[
  H_{\beta}H_{\kappa}G_{\beta \kappa} \text{ for } R F_{\beta \kappa}, \quad
  H_{\alpha}H_{\kappa}G_{\alpha \kappa} \text{ for } R F_{\alpha \kappa},
\]
we obtain:
\[
  Rf_{\alpha \beta \kappa} F_{\kappa}
  +(-1)^{\alpha \mid\beta} H_{\beta} H_{\kappa} G_{\beta \kappa} F'_{\alpha\kappa}
  =(-1)^{\alpha \mid\beta} H_{\alpha} H_{\kappa} G_{\alpha \kappa} F'_{\beta \kappa}.
\]
This brings the expression for the numerator to the following form:
\[
  (-1)^{\alpha \mid\beta} H_{\kappa} G_{\alpha \kappa}
  (g_{\beta}H_{\alpha} F'_{\beta \kappa}\overline{M}_{\beta,\alpha \kappa}
  - g_{\alpha}H_{\beta} F'_{\alpha \kappa}\overline{M}_{\alpha,\beta \kappa}).
\]
\Pg{81} This expression is divisible by $H_{\kappa}$, by $G_{\alpha\kappa}$, and, since the quantities $\overline{M}_{\beta,\alpha\kappa}$ and $\overline{M}_{\alpha,\beta\kappa}$ contain the factor $H'_{\kappa}$, by $H'_{\kappa}$. We thus obtain $\omega_{\alpha\beta\kappa}$ in the form:
\FA{81-43}\[
\tag{43}
\omega_{\alpha\beta\kappa} = \frac{\Omega_{\kappa,\alpha\beta}}{\Omega_{\kappa}},
\]
where $\Omega_{\kappa,\alpha\beta}$ is a biquadratic function defined by the two equivalent formulas:
\FA{81-44}\[
\tag{44}
\left\{
\begin{aligned}
&H'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha\,\mid\beta}
(g_{\beta}H_{\alpha}F'_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}H_{\beta}F'_{\alpha\kappa} \overline{M}_{\alpha,\beta\kappa}),\\
&\Omega_{\kappa,\alpha\beta} = \SumS{\alpha,\beta} \SumS{\mu,\nu}
\left\{
(-1)^{\beta \mid \alpha+\nu \mid \mu}
g_{\alpha}g_{\nu}f_{\alpha\gamma\nu}f_{\alpha\lambda\nu}
F'_{\alpha\kappa}F'_{\beta\nu} G'_{\kappa\nu}H_{\beta}F_{\alpha\mu}
\right\},
\end{aligned}
\right.
\]
The denominator is defined by the corresponding formulas~\FR{79-40}{(40)}.

After these formal developments we must now examine more closely the properties of the functions $\Omega$ used to represent the quantities $\omega_{\kappa\lambda\mu} = \dfrac{\sigma_{\kappa}\sigma_{\lambda}\sigma_{\mu} \sigma_{\kappa\lambda\mu}}{\sigma_0}$.

$\Omega_{\kappa}$ is a symmetric function of the two systems of values $(x,\, y,\, z)$ and $(x',\, y',\, z')$. This can be seen as follows. If, in the four-term expression~\FR{79-40}{(40)}, we interchange the two indices $\alpha$, $\beta$ with $\mu$, $\nu$, we obtain exactly the same result as if we interchanged the two variable systems of values. But $\Omega_{\kappa}$ depends on the index $\kappa$ alone, so it retains its value under arbitrary interchanges of the other indices among themselves. It follows that $\Omega_{\kappa}$ does not change its value when $(x,\, y,\, z)$ is interchanged with $(x',\, y',\, z')$ either.

Now $\omega_{\alpha\beta\kappa}$ is itself a symmetric function of the two systems of variables. For in equation~\FR{71-30}{(30)} we can interchange the indices $\lambda$, $\mu$, $\nu$, giving us a system of three equations with which we can express $\omega_{\alpha\beta\kappa}$ rationally in terms of the quantities $L$, which are symmetric functions\footnote{This elimination gives exactly the same form of representation for the quantities $\omega$. But I would not know how to use this route to prove formula~\FR{80-41}{(41)}, which will be important later.}. Consequently $\Omega_{\kappa,\alpha\beta}$ must also be a symmetric function. -- The quantity $J$, on the other hand, must be alternating, since $F_{\kappa}$ is an alternating function.

If we now regard these functions as depending on $(x,\, y,\, z)$ alone, then obviously $\Omega_{\kappa}$ is represented by a homogeneous cubic form that vanishes at all the places $1,\, 2 \cdots 7$ except the place $\kappa$, whereas $\Omega_{\kappa,\alpha\beta}$ is represented by a biquadratic form that vanishes at all seven places without exception: to second order at the places $\alpha$, $\beta$ and to first order at the others. \Pg{82}

The curve $\Omega_{\kappa} = 0$ now intersects the curve $L = 0$, apart from the six double points other than $\kappa$, at $18 - 2 \cdot 6 = 6$ further points. From equation~\FR{80-41}{(41)} it follows that:
\[
\frac{H_{\kappa}H'_{\kappa}\Omega_{\kappa}}
{F_{\kappa}} =
\frac{H_{\lambda}H'_{\lambda}\Omega_{\lambda}}{F_{\lambda}},
\]
or:
\[
H_{\kappa}H'_{\kappa}\Omega_{\kappa}F_{\lambda} =
H_{\lambda}  H'_{\lambda}  \Omega_{\lambda}  F_{\kappa}.
\]
$F_{\kappa} = 0$ is the equation of a straight line drawn through the double point $\kappa$ and the arbitrary point $x'$, $y'$, $z'$. It intersects the curve of the sixth order at three other points, which we shall denote by $\kappa_1$, $\kappa_2$, $\kappa_3$. Now if $F_{\kappa} = 0$, the left side of this equation must also vanish, and since obviously neither the line $H_{\kappa} = 0$ nor $F_{\lambda} = 0$ passes through the three points $\kappa_1$, $\kappa_2$, $\kappa_3$, $\Omega_{\kappa}$ must become zero there.

But $\Omega_{\kappa}$ must vanish at three other points as well. According to the equation we have established, one of the factors $H_{\lambda}$, $\Omega_{\lambda}$, $F_{\kappa}$ on the right must then vanish along with $\Omega_{\kappa}$. Now the function $H_{\lambda}$ vanishes only at the double points, and $F_{\kappa}$ only at the double point $\kappa$, at the point $x'$, $y'$, $z'$ (where $\Omega_{\kappa}$ obviously has a nonzero value), and at the three points $\kappa_1$, $\kappa_2$, $\kappa_3$ already mentioned. Consequently $\Omega_{\lambda}$ must vanish at the three new points. It follows that these three points, which we shall denote by $(\mathrm{I})$, $(\mathrm{II})$, $(\mathrm{III})$, are common to all seven curves $\Omega_{\kappa} = 0$. Thus the essential properties of the functions $\Omega_{\kappa}$ are expressed in the following geometric theorem:

If we choose an arbitrary point on the curve of the sixth order $L = 0$ and draw a straight line $F_{\kappa} = 0$ through it and a double point $\kappa$, this line meets the curve $L = 0$ at three further points $\kappa_1$, $\kappa_2$, $\kappa_3$. If we now draw a curve of the third order $\Omega_{\kappa} = 0$ through these three points and the double points other than $\kappa$, it in turn meets the curve $L = 0$ at three further points. These points do not depend on which of the seven double points we chose as $\kappa$, so they are common to all seven curves $\Omega_{\kappa} = 0$ that we can construct once the arbitrary point has been fixed.

The zeros of the function $\Omega_{\kappa}$ are thus as follows: first, the six double points other than $\kappa$; second, the points $\kappa_1$, $\kappa_2$, $\kappa_3$ at which $F_{\kappa}$ vanishes; third, the points $(\mathrm{I})$, $(\mathrm{II})$, $(\mathrm{III})$ independent of the index $\kappa$. It can now be shown that at the three points $\kappa_1$, $\kappa_2$, $\kappa_3$ not only the denominator but also the numerator of the expression obtained for $\omega_{\kappa\alpha\beta}$ vanishes. For at these points
\[
\Omega_{\kappa} = 0, \quad F_{\kappa} = 0.
\]
\Pg{83} By formula~\FR{77-34}{(34)}, the latter condition can be written:
\[
F_{\alpha\kappa}F'_{\beta\kappa} - F_{\beta\kappa}F'_{\alpha\kappa} = 0,
\]
or:
\[
F'_{\alpha\kappa} = pF_{\alpha\kappa}, \quad F'_{\beta\kappa} = pF_{\beta\kappa}.
\]
Substituting this into the first of equations~\FR{81-44}{(44)}, we obtain:
\[
H'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha \mid \beta}
p(g_{\beta}H_{\alpha}F_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}H_{\beta}F_{\alpha\kappa} \overline{M}_{\alpha,\beta\kappa}),
\]
or, multiplying this equation by $R$ and replacing $RF_{\beta\kappa}$ by $H_{\beta}H_{\kappa}G_{\beta\kappa}$ and $RF_{\alpha\kappa}$ by $H_{\alpha}H_{\kappa}G_{\alpha\kappa}$:
\[
RH'_{\kappa}\Omega_{\kappa,\alpha\beta} = (-1)^{\alpha \mid \beta}
pH_{\alpha}H_{\beta}H_{\kappa}(g_{\beta}G_{\beta\kappa} \overline{M}_{\beta,\alpha\kappa} -
g_{\alpha}G_{\alpha\kappa}\overline{M}_{\alpha,\beta\kappa}).
\]
But by \FR{79-40}{(40)} this is equal to
\[
pH_{\alpha}H_{\beta}H_{\kappa}H'_{\kappa}\Omega_{\kappa}\Sic{71}.
\]
Now since $\Omega_{\kappa} = 0$, we must also have $\Omega_{\kappa,\alpha\beta} = 0$. The function of the fourth order $\Omega_{\kappa,\alpha\beta}$ has $4 \cdot 6 = 24$ zeros in all, and it vanishes at five double points to the first order and at the other two to the second order. This leaves six zeros; three of them are known, namely $\kappa_1$, $\kappa_2$, $\kappa_3$, and there must be three more.

If we now form the quotient of the two quantities
\begin{align*}
\omega_{\alpha\beta\kappa} &= \frac{\sigma_{\alpha}\sigma_{\beta}\sigma_{\kappa}
\sigma_{\alpha\beta\kappa}}{\sigma_0},\\
\phi_{\alpha\beta} &= \sigma_{\alpha}\sigma_{\beta}\sigma_{\alpha\beta},
\end{align*}
we obtain:
\[
\frac{\sigma_{\kappa}\sigma_{\alpha\beta\kappa}}
{\sigma_{\alpha\beta}\sigma_0} =
\frac{\Omega_{\kappa,\alpha\beta}}{\Omega_{\kappa} F_{\alpha\beta}F'_{\alpha\beta}}.
\]

This is the quotient of two homogeneous functions of the fourth order in $x$, $y$, $z$, hence a rational function of the ratios of these quantities. The denominator here vanishes at the points $\alpha$, $\beta$, $\gamma$, $\lambda$, $\mu$, $\nu$, and to the second order at the points $\alpha$, $\beta$; it also vanishes at the pair of points $(\alpha\beta)$ and at the six points $\kappa_1$, $\kappa_2$, $\kappa_3$; $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$. The numerator, by contrast, vanishes at the double points $\alpha$, $\beta$, $\gamma$, $\lambda$, $\mu$, $\nu$, $\kappa$, likewise to the second order at the points $\alpha$, $\beta$; in addition it vanishes at the three points $\kappa_1$, $\kappa_2$, $\kappa_3$ and at three further points. Hence the quotient becomes infinite at only five points, and only to the first order: at the points $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ and the pair of points $\alpha\beta$. It vanishes at the double point $\kappa$ and at three other points.

Now the quotient $\dfrac{\sigma_{\kappa}}{\sigma_{\alpha\beta}}$ on its own has the property that it becomes infinite only at the pair of points $(\alpha\beta)$ and vanishes only at the double point $\kappa$; so if we divide the formula by this quotient, we see that the quotient $\dfrac{\sigma_{\kappa\alpha\beta}}{\sigma_0}$ has the following properties: \Pg{84}

First. It is an irrational function of the ratios of $x$, $y$, $z$, but it behaves at every place like a rational function. It becomes infinite to the first order at only three places, namely the points $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, and vanishes at just as many.

Second. The product of this quotient and
\[
\frac{\sigma_{\kappa}}                {\sigma_{\alpha\beta}} =
\frac{\sqrt{\smash[b]{H_{\kappa}}}}   {\sqrt{\smash[b]{H_{\alpha\beta}}}} \
\frac{\sqrt{\smash[b]{H'_{\kappa}}}}  {\sqrt{\smash[b]{H'_{\alpha\beta}}}}
\]
is a rational function.

These two conditions determine the quotient $\dfrac{\sigma_{\kappa\alpha\beta}}{\sigma_0}$ up to a factor independent of $(x,\, y,\, z)$, or, if we add the requirement that the expression be symmetric in the two systems of values, up to a constant factor. To have a short way of specifying the kind of irrationality of the $\sigma$-quotients, we will introduce a special notion. Let $m$ be any index other than $0$, and let $m = ab$ be any one of its six decompositions into two odd indices. We then call the quotient $\dfrac{\sqrt{\smash[b]{H_a}}}{\sqrt{\smash[b]{H_b}}}$ an \Example{39}irrational factor belonging to the index $m$ and denote such a factor in general by $\eta_m$. We also say that a function of the ratios of $x$, $y$, $z$ is \Example{9}affected with the irrational factor $\eta_m$ if it can be represented as the product of $\eta_m$ and a rational function. With this definition of affected functions, it is obviously immaterial which of the various quotients $\dfrac{\sqrt{\smash[b]{H_a}}}{\sqrt{\smash[b]{H_b}}}$ with $ab = m$ we take for $\eta_m$, since by \Go{\Here-s-2-9}{§~9} the product and the quotient of any two distinct such quantities are rational functions. Further, the following theorem obviously holds for these functions:

The product of two functions, one affected with the factor $\eta_m$ and the other with the factor $\eta_{n}$, is a function affected with the factor $\eta_{mn}$. Here by the factor $\eta_0$ we mean $1$, so by a function affected with the factor $\eta_0$ we mean a rational function.

We can now say: The quotient $\dfrac{\sigma_{\kappa\lambda\mu}}{\sigma_0}$ is a function of $x$, $y$, $z$ affected with the factor $\eta_{\kappa\lambda\mu}$, which vanishes only at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, and there to the first order. These three places are defined as the common zeros of the seven functions $\Omega_{\kappa}$.

\Sect{2-15}{\Pg{85}§~15}{}{§ 15 [The quotient of an odd and an even σ-function]}

It remains now to determine the quotient of an even and an odd $\sigma$-function, and from what we have already seen it is enough to know a single one of these quotients, for example $\dfrac{\sigma_1}{\sigma_0}$. We know that there is a linear equation among the products
\[
\sigma_{\alpha\lambda}\sigma_{\alpha\mu}, \quad
\sigma_{\beta\lambda}\sigma_{\beta\mu}, \quad
\sigma_{\gamma\lambda}\sigma_{\gamma\mu}, \quad
\sigma_{\kappa\lambda}\sigma_{\kappa\mu}.
\]
If we add to the arguments in this equation the system of half-periods belonging to the index $\kappa$, we get a linear equation among
\[
\sigma_{\alpha\kappa\lambda}\sigma_{\alpha\kappa\mu}, \quad
\sigma_{\beta\kappa\lambda}\sigma_{\beta\kappa\mu}, \quad
\sigma_{\gamma\kappa\lambda}\sigma_{\gamma\kappa\mu}\text{ and }
\sigma_{\lambda}\sigma_{\mu}.
\]
If we divide this equation by $\sigma_0^2$, then $\dfrac{\sigma_{\alpha\kappa\lambda}}{\sigma_0}$ is a function affected with the factor $\eta_{\alpha\kappa\lambda}$, and $\dfrac{\sigma_{\alpha\kappa\mu}}{\sigma_0}$ a function affected with the factor $\eta_{\alpha\kappa\mu}$; both become infinite only at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, and there to first order. Their product is therefore a function affected with the factor $\eta_{\lambda\mu}$ and becomes infinite only at these three places, and there to second order. The same holds for the next two terms. Now the equation we have set up represents $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$ as a linear aggregate of these three quantities; so we have represented $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$ by a function $Q_{\lambda\mu}$ that is affected with the factor $\eta_{\lambda\mu}$ and becomes infinite only at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, and there to second order.

Since the function $Q_{\lambda\mu}$ is affected with the factor $\eta_{\lambda\mu}$, the product
\[
\frac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu} =
\frac{\sqrt{\smash[b]{H_{\lambda}}}}{\sqrt{\smash[b]{H_{\mu}}}} \
\frac{\sqrt{\smash[b]{H'_{\lambda}}}}{\sqrt{\smash[b]{H'_{\mu}}}} Q_{\lambda\mu}
\]
must be a rational function. Apart from the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, it could become infinite only at the double point $\mu$. But since $Q_{\lambda\mu} = \dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2}$, and $\dfrac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu}$ is therefore equal to $\dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$ and hence independent of the index $\mu$, this expression cannot become infinite at the point $\mu$. It follows that the function $Q_{\lambda\mu}$ must vanish at this double point. Similarly, the value of $Q_{\lambda\mu}$ at the double point $\lambda$ must be zero. -- Now since the function $\dfrac{\sigma_{\lambda}\sigma_{\mu}}{\sigma_0^2} = Q_{\lambda\mu}$ is affected with the factor $\eta_{\lambda\mu}$, vanishes at the double points $\lambda$, $\mu$, and becomes infinite only at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, the product $\dfrac{\sigma_{\lambda}}{\sigma_{\mu}}Q_{\lambda\mu} = \dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$ must be a rational function that becomes infinite at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ \Pg{86} to the second order and vanishes at the double point $\lambda$ to the second order. This determines the quotient up to a factor independent of $x$, $y$, $z$; for if two expressions with these properties existed, their quotient would be a rational function of no higher than the second degree, and it is known that no such function can exist.

It is now easy to form a function that actually has these properties. First form the quotient
\[
 \frac{F_{\lambda} G_{\alpha\lambda}}{\Omega_{\lambda}},
\]
whose numerator and denominator are of the third dimension. Both numerator and denominator then become zero at the five double points other than $\alpha$ and $\lambda$, and at the points $\lambda_1$, $\lambda_2$, $\lambda_3$ where $F_{\lambda}$ and $\Omega_{\lambda}$ vanish. The quotient is therefore a rational function of the fifth degree which becomes infinite at the places $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$ and at the double point $\alpha$, and vanishes at the point $x'$, $y'$, $z'$ and at the double point $\lambda$ (where $F_{\lambda} = 0$), and also at the pair of points $\alpha\lambda$ (where $G_{\alpha\lambda} = 0$). If we now multiply this function by the irrational factor $\eta_{\lambda}= \dfrac{\sqrt{\smash[b]{H_{\alpha}}}} {\sqrt{\smash[b]{H_{\alpha\lambda}}}}$, the double point $\alpha$ drops out of the zeros of the denominator, and the pair of points $\alpha\lambda$ out of those of the numerator. We thus obtain a function affected with the factor $\eta_{\lambda}$,
\[
 \frac{F_{\lambda} G_{\alpha\lambda} \sqrt{\smash[b]{H_{\alpha}}}}
      {\Omega_{\lambda} \sqrt{\smash[b]{H_{\alpha\lambda}}}},
\]
which becomes infinite only at the points $\mathrm{I}$, $\mathrm{II}$, $\mathrm{III}$, and to the first order, and vanishes at the double point $\lambda$ and at the point $x'$, $y'$, $z'$. The square of this function must now agree with $\dfrac{\sigma_{\lambda}^2}{\sigma_0^2}$ up to a factor independent of $x$, $y$, $z$, and the function itself must therefore agree with $\dfrac{\sigma_{\lambda}}{\sigma_0}$ up to such a factor. Thus we obtain
\[
 \frac{\sigma_{\lambda}}{\sigma_0}
= c \, \frac{F_{\lambda} G_{\alpha\lambda} \sqrt{\smash[b]{H_{\alpha}}}}
         {\Omega_{\lambda} \sqrt{\smash[b]{H_{\alpha\lambda}}}},
\]
where $c$ denotes a factor independent of $xyz$. Obviously the expression for $\dfrac{\sigma_\lambda}{\sigma_0}$ must be formed in the same way with respect to $(x',\, y',\, z')$; we can therefore put:
\[
 \frac{\sigma_{\lambda}}{\sigma_0} =
 \frac{1}{k} \
 \frac{F_{\lambda}} {\Omega_{\lambda}} \
 \frac{G_{\alpha\lambda} G_{\alpha\lambda}' \sqrt{\smash[b]{H_{\alpha}}}
   \sqrt{\smash[b]{H'_{\alpha}}}}
   {\sqrt{\smash[b]{H_{\alpha\lambda}}}
   \sqrt{\smash[b]{H'_{\alpha\lambda}}}},
\]
\Pg{87} where $k$ now denotes a constant independent of $x$, $y$, $z$ and $x'$, $y'$, $z'$. Now
\[
G_{\alpha\lambda}G'_{\alpha\lambda} = \chi_{\alpha\lambda}, \quad
\frac{\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H'_{\alpha}}}}
{\sqrt{\smash[b]{H_{\alpha\lambda}}} \sqrt{\smash[b]{H'_{\alpha\lambda}}}} =
\frac{\sigma_{\alpha}}     {\sigma_{\alpha\lambda}}.
\]
Consequently:
\[
\frac{\sigma_{\lambda}} {\sigma_0} =
\frac{1}{k}\
\frac{F_{\lambda}}     {\Omega_{\lambda}}\
\frac{\chi_{\alpha\lambda}\sigma_{\alpha}}     {\sigma_{\alpha\lambda}}.
\]
Further,
\[
\chi_{\alpha\lambda} =
\frac{\widetilde{\omega}\sigma_{\alpha\lambda}}
{\sigma_{\alpha}\sigma_{\lambda}},
\quad \text{ hence }
\frac{\chi_{\alpha\lambda}\sigma_{\alpha}}
{\sigma_{\alpha\lambda}} =
\frac{\widetilde{\omega}}
{\sigma_{\lambda}}.
\]
Hence:
\[
\frac{\sigma_{\lambda}}{\sigma_0} =
\frac{1}{k}\ \frac{F_{\lambda}}{\Omega_{\lambda}}\
\frac{\widetilde{\omega}}{\sigma_{\lambda}},
\]
or:
\[
\sigma_0 = \frac{k\sigma^2_{\lambda}}{\widetilde{\omega}}\
\frac{\Omega_{\lambda}}{F_{\lambda}}.
\]
But we have:
\[
\widetilde{\omega}\sigma^2_{\lambda} = H_{\lambda}H'_{\lambda}, \quad
H_{\lambda}H'_{\lambda}\Omega_{\lambda} = JF_{\lambda}.
\]
Consequently:
\FA{87-45}\[
\tag{45}
\sigma_0 = \frac{kJ}{\widetilde{\omega}^2}.
\]

This formula shows that the constant $k$ is also independent of the indices.

We shall give the equation determining $\dfrac{\sigma_{\lambda}}{\sigma_0}$ another form. For it follows from \FR{64-25}{(25)} that
\[
\frac{G_{\alpha\lambda}\sqrt{\smash[b]{H_{\alpha}}}} {\sqrt{\smash[b]{H_{\alpha\lambda}}}} =
\frac{\sqrt{R}}{\sqrt{\smash[b]{H_{\lambda}}}}, \quad
\frac{G'_{\alpha\lambda}\sqrt{\smash[b]{H'_{\alpha}}}}
{\sqrt{\smash[b]{H'_{\alpha\lambda}}}} =
\frac{\sqrt{R'}}{\sqrt{\smash[b]{H'_{\lambda}}}}.
\]
Thus we obtain:
\FA{87-46}\[
\tag{46}
\frac{\sigma_{\lambda}}{\sigma_0} =
\frac{1}{k}\
\frac{F_{\lambda}}{\Omega_{\lambda}}\
\frac{\sqrt{R}\sqrt{R'}} {\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H'_{\lambda}}}}.
\]

\Sect{2-16}{§~16}{}{§ 16 [Determination of the constant k²]}

We have seen above that merely knowing that $\sigma$-equations of a certain kind exist is enough to determine the quotient of an even and an odd $\sigma$-function up to a constant factor $k$. But if we are to give the value of this factor, we must actually set up this equation, or an equivalent one, and carry out the necessary reductions with it. We can see from the outset that in this way we can determine not $k$ itself but only the square of this quantity, so that the sign of $k$ remains undetermined. \Pg{88} This indeterminacy lies in the nature of the thing; for since $F_{\lambda}$ is alternating and $\Omega_{\lambda}$ symmetric as functions of the two systems of values $(x,\, y,\, z)$ and $(x',\, y',\, z')$, formula~\FR{87-46}{(46)} shows that $\dfrac{\sigma_{\lambda}}{\sigma_0}$ too is an alternating function of these two systems of values (and of their associated \Example{72}radicals). So the sign of $k$ in turn will take one value or the other, depending on which of the two systems of values we give preference to. We will only outline the calculation needed to determine $k^2$, since this investigation has no bearing on what follows.

By putting $k = \kappa\delta$, $l = \lambda\mu\delta$, $m = \mu\delta$ in the fundamental equation~\FR{35-1}{(1)}, we obtain the following theta relation:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
c_{\beta\gamma\mu} c_{\alpha\delta\mu} \, \Theta _{\beta\gamma\kappa} \, \Theta _{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa}c_0 c_{\kappa\lambda\mu} \, \Theta _{\kappa\mu}\, \Theta _{\lambda}.
\]

On introducing the quantities $\sigma$ and transforming the coefficients, we obtain:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}
f_{\beta\gamma\lambda} f_{\alpha\delta\lambda} \sigma_{\beta\gamma\kappa} \sigma_{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa} k_0^2 g_{\kappa} g_{\mu} \sigma_{\lambda} \sigma_{\kappa\mu},
\]
where for brevity we have put
\FA{88-A}\[
\tag{A}
  k_0 \text{ for } \frac{lr^2}{c_0} \frac{g}{f}.
\]
From this it follows:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha\delta}\Sic{72}
f_{\beta\gamma\lambda}f_{\alpha\delta\lambda} \omega_{\beta\gamma\kappa}
\omega_{\alpha\delta\kappa}\right\} =
(-1)^{\mu \mid \kappa}k_0^2 g_{\kappa} g_{\mu} \frac{\sigma_{\kappa}^2}{\sigma_0^2} \chi_{\kappa\mu}.
\]
If we multiply this formula by $\Omega_{\kappa}^2$, we obtain:
\FA{88-B}\begin{gather*}
\tag{B}
\SumS{\alpha,\beta,\gamma}\left\{
  (-1)^{\beta\gamma \mid \alpha\delta}
  f_{\beta\gamma\lambda} f_{\alpha\delta\lambda}
  \Omega_{\kappa,\beta\gamma}
  \Omega_{\kappa,\alpha\delta} \right\}  \\
= (-1)^{\mu \mid \kappa} \frac{k_0^2}{k^2} g_{\kappa} g_{\mu}
  \frac{RR' F_{\kappa}^2}{H_{\kappa} {H'_{\kappa}}} \chi_{\kappa\mu}.
\end{gather*}
Now in the expression on the left, which we shall denote by $Q$, we must substitute the values of the quantities $\Omega$ given by formula~\FR{81-44}{(44)}:
\begin{align*}
&{H_{\kappa}}' \Omega_{\kappa,\beta\gamma} = (-1)^{\gamma \mid \beta}
(g_{\beta}H_{\gamma}F'_{\beta\kappa} \overline{M}_{\beta,\gamma\kappa} - g_{\gamma}H_{\beta}F'_{\gamma\kappa} \overline{M}_{\gamma,\beta\kappa}),\\
&{H_{\kappa}}' \Omega_{\kappa,\alpha\delta} = (-1)^{\delta \mid \alpha}
(g_{\alpha}H_{\delta} F'_{\alpha\kappa} \overline{M}_{\alpha,\delta\kappa} - g_{\delta}H_{\alpha}F'_{\delta\kappa} \overline{M}_{\delta,\alpha\kappa}).
\end{align*}
Since the quantities $\overline{M}$ are linear functions of $x$, $y$, $z$, the sum thereby takes the following form:
\begin{gather*}
Q = Q_{\alpha\beta}H_{\alpha}H_{\beta} +
Q_{\alpha\gamma}H_{\alpha}H_{\gamma} +
Q_{\alpha\delta}H_{\alpha}H_{\delta} +
Q_{\beta\gamma}H_{\beta}H_{\gamma} \\
+ Q_{\beta\delta}H_{\beta}H_{\delta} +
Q_{\gamma\delta}H_{\gamma}H_{\delta},
\end{gather*}
or, more briefly:
\FA{88-C}\[
\tag{C}
Q = \SumS{\alpha,\beta,\gamma,\delta}\left\{
Q_{\alpha\beta}H_{\alpha}H_{\beta}\right\},
\]
\Pg{89} where the coefficients $Q_{\alpha\beta}$ are quadratic functions of $x$, $y$, $z$, defined to begin with by the following equation:
\begin{align*}
({H_{\kappa}}')^2 Q_{\alpha\beta} &=
 (-1)^{\beta\gamma \mid \alpha\delta+\gamma \mid \beta+\delta \mid \alpha}
 g_{\gamma} g_{\delta} f_{\beta\gamma\lambda} f_{\alpha\delta\lambda}
 F_{\gamma\kappa}' F_{\delta\kappa}'
 \overline{M}_{\gamma, \beta\kappa} \overline{M}_{\delta, \alpha\kappa}   \\
&+
 (-1)^{\alpha\gamma \mid \beta\delta+\gamma \mid \alpha+\delta \mid \beta}
 g_{\gamma} g_{\delta} f_{\alpha\gamma\lambda} f_{\beta\delta\lambda}
 F_{\gamma\kappa}' F_{\delta\kappa}'
 \overline{M}_{\gamma, \alpha\kappa} \overline{M}_{\delta, \beta\kappa}.
\end{align*}

By \Go{\Here-s-2-13}{§~13}, the linear function $\overline{M}_{\gamma, \beta\kappa}$ is defined by the following formula:
\[
 \overline{M}_{\gamma, \beta\kappa}
 = \SumS{\alpha, \delta} \left\{
 (-1)^{\delta \mid \alpha}
 g_{\delta} f_{\delta\gamma\lambda} f_{\delta\gamma\mu}
 F_{\delta\beta}' G_{\delta\kappa}' {H_{\kappa}}' F_{\alpha\gamma}
 \right\}.
\]
For brevity, we now introduce the following notation, taking the indices $\kappa$, $\lambda$, $\mu$ to be fixed and $\alpha$, $\beta$, $\gamma$, $\delta$ to be interchangeable:
\begin{align*}
\frac{g_{\beta} g_{\delta} F_{\alpha\gamma}}
     {f_{\alpha\gamma\lambda} f_{\alpha\gamma\mu}}
F_{\beta\delta}' G_{\beta\kappa}' G_{\delta\kappa}'
 = p_{\alpha\gamma},\\
f_{\alpha\beta\lambda} f_{\alpha\gamma\lambda} f_{\alpha\delta\lambda}
f_{\beta\gamma\lambda} f_{\beta\delta\lambda} f_{\gamma\delta\lambda}
 = c.
\end{align*}
Then:
\[
\overline{M}_{\gamma, \beta\kappa}
 = (-1)^{\delta \mid \alpha} \,
\frac{f_{\alpha\gamma\lambda} f_{\alpha\gamma\mu}
       f_{\delta\gamma\lambda} f_{\delta\gamma\mu} H'_{\kappa}\Sic{73}}
     {g_{\beta} G_{\beta\kappa}'}
(p_{\alpha\gamma} - p_{\delta\gamma});
\]
hence:
\begin{align*}
 Q_{\alpha\beta} = \frac{c g_{\gamma} g_{\delta}
               f_{\gamma\delta\lambda} f_{\gamma\delta\mu}^2
               F_{\gamma\kappa}' F_{\delta\kappa}'}
              {f_{\alpha\beta\lambda} g_{\alpha} g_{\beta}
               G_{\alpha\kappa}' G_{\beta\kappa}'}
& \left\{  (-1)^{\beta\gamma \mid \alpha\delta}
        f_{\gamma\alpha\mu} f_{\beta\delta\mu}
        (p_{\gamma\alpha} - p_{\gamma\delta})
        (p_{\beta\delta} - p_{\gamma\delta})\right.   \\
& \left. +\, (-1)^{\gamma\alpha \mid \beta\delta}
        f_{\beta\gamma\mu} f_{\alpha\delta\mu}
        (p_{\beta\gamma} - p_{\gamma\delta})
        (p_{\alpha\delta} - p_{\gamma\delta}) \right\}.
\end{align*}

The expression in braces can be transformed, with the aid of the parameter equation
\[
 \SumS{\alpha, \beta, \gamma}
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu} \right\} = 0,
\]
into the following form:
\begin{align*}
 (-1)^{\alpha\beta \mid \gamma\delta}
&\left[ -\SumS{\alpha, \beta, \gamma}
  \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           p_{\beta\gamma} p_{\alpha\delta}  \right\} \right.  \\
 &+  \left. p_{\gamma\delta} \SumS{\alpha, \beta, \gamma}
  \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           (p_{\beta\gamma} + p_{\alpha\delta})  \right\}  \right].
\end{align*}
Now, if we reinsert the values of the quantities $p$, we have:
\begin{align*}
c \SumS{\alpha, \beta, \gamma}
  & \left\{ (-1)^{\beta\gamma \mid \alpha\delta}
           f_{\beta\gamma\mu} f_{\alpha\delta\mu}
           p_{\beta\gamma} p_{\alpha\delta}  \right\}  \\
= g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
 G_{\alpha\kappa}' G_{\beta\kappa}'
 G_{\gamma\kappa}'& G_{\delta\kappa}'
\SumS{\alpha, \beta, \gamma}
\left\{  (-1)^{\beta\gamma \mid \alpha\delta}
  f_{\gamma\alpha\lambda} f_{\beta\delta\lambda}
  f_{\alpha\beta\lambda}  f_{\gamma\delta\lambda}
  F_{\beta\gamma} F_{\alpha\delta} F_{\beta\gamma}' F_{\alpha\delta}'
\right\}.
\end{align*}
By formula~\FR{45-7}{(7, B)} of \Go{\Here-s-2-4}{§~4}, however, this is:
\[
 = g_{\alpha} g_{\beta} g_{\gamma} g_{\delta}
  G_{\alpha\kappa}' G_{\beta\kappa}'
  G_{\gamma\kappa}' G_{\delta\kappa}'
  g_{\kappa}^2 g_{\mu}^2 \chi_{\kappa\mu}.
\]
Further, we have: \Pg{90}
\begin{align*}
c\ \SumS{\alpha, \beta, \gamma}& \left\{
 (-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu}
 (p_{\beta\gamma} + p_{\alpha\delta})   \right\}   \\
= c \SumS{\alpha, \beta, \gamma, \delta}&
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 f_{\beta\gamma\mu} f_{\alpha\delta\mu} p_{\beta\gamma} \right\}   \\
= c \SumS{\alpha, \beta, \gamma, \delta}&
 \left\{(-1)^{\beta\gamma \mid \alpha\delta}
 \frac{F_{\beta\gamma}}{f_{\beta\gamma\lambda}} g_{\alpha} g_{\delta}\Sic{74}
 G_{\alpha\kappa}' G_{\delta\kappa}'
 f_{\alpha\delta\mu} F_{\alpha\delta}'
 \right\}.
\end{align*}
We denote this linear function of $x$, $y$, $z$, which is symmetric with respect to the indices $\alpha$, $\beta$, $\gamma$, $\delta$, by $F(x,\, y,\, z)$. Finally, since we can replace
\[
 F_{\gamma\delta} \text{ by }
 \frac{H_{\gamma} H_{\delta} G_{\gamma\delta}}{R},
\]
we have:
\[
 p_{\gamma\delta} =
 \frac{g_{\alpha} g_{\beta} H_{\gamma} H_{\delta} G_{\gamma\delta}}
      {f_{\gamma\delta\lambda} f_{\gamma\delta\mu} R}
 F_{\alpha\beta}' G_{\alpha\kappa}' G_{\beta\kappa}'.
\]
This gives $Q_{\alpha\beta}$ in the following form:
\begin{align*}
Q_{\alpha\beta} &= - (-1)^{\alpha\beta \mid \gamma\delta}
 \frac{g_{\gamma}^2 g_{\delta}^2
       f_{\gamma\delta\lambda}   f_{\gamma\delta\mu}^2}
      {f_{\alpha\beta\lambda}}
 H_{\gamma\kappa}' H_{\delta\kappa}' g_{\kappa}^2 g_{\mu}^2
 \chi_{\kappa\mu}   \\
&\quad + (-1)^{\alpha\beta \mid \gamma\delta} g_{\gamma} g_{\delta}
 \frac{f_{\gamma\delta\mu}}{f_{\alpha\beta\lambda}}
 F_{\alpha\beta}' F_{\gamma\kappa}' F_{\delta\kappa}' G_{\gamma\delta}
 \frac{H_{\gamma} H_{\delta}}{R} F(x,\, y,\, z).
\end{align*}
If we now form the sum $Q = \sum (Q_{\alpha\beta} H_{\alpha} H_{\beta})$, we obtain:
\[
 Q = - g_{\kappa}^2 g_{\mu}^2 \chi_{\kappa\mu} H(x,\, y,\, z)
  + \frac{H_{\alpha} H_{\beta} H_{\gamma} H_{\delta}}{R}
    F(x,\, y,\, z) G(x,\, y,\, z),
\]
where
\begin{align*}
F(x,\, y,\, z) = c \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\beta\gamma \mid \alpha\delta}
 \frac{F_{\beta\gamma}}{f_{\beta\gamma\lambda}}
 g_{\alpha} g_{\delta} G'_{\alpha\kappa} G'_{\delta\kappa}
 f_{\alpha\delta\mu} F'_{\alpha\delta}  \right\},   \\
G(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\alpha\beta \mid \gamma\delta}
 g_{\gamma} g_{\delta} F'_{\gamma\kappa} F'_{\delta\kappa}
 f_{\gamma\delta\mu} G_{\gamma\delta}
 \frac{F'_{\alpha\beta}}{f_{\alpha\beta\lambda}} \right\}, \\
H(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta}
&\left\{(-1)^{\alpha\beta \mid \gamma\delta}
\frac{g_{\gamma}^2 g_{\delta}^2
      f_{\gamma\delta\lambda} f_{\gamma\delta\mu}^2
      H'_{\gamma\kappa} H'_{\delta\kappa} H_{\alpha} H_{\beta}}
     {f_{\alpha\beta\lambda}} \right\}.
\end{align*}
All three expressions are sums of six terms, each formed symmetrically from one term by interchanging the indices $\alpha$, $\beta$, $\gamma$, $\delta$. The first two can be reduced to known functions, namely
\begin{align*}
F(x,\, y,\, z) \text{ to }
 \frac{g_{\kappa} g_{\mu} G'_{\kappa\mu}}
      {H'_{\kappa}} \overline{M}_{\lambda,\, \kappa\mu},   \\
G(x,\, y,\, z) \text{ to }
 \frac{g_{\kappa} g_{\mu} F_{\kappa\mu}}
      {c H'_{\mu}} \overline{M}_{\lambda,\, \kappa\mu}.
\end{align*}

The simplest way to see that these transformations are correct is to verify the identity for a sufficient number of special systems of values. On this assumption the expression for $Q$ becomes: \Pg{91}
\[
Q=-g_\kappa^2g_\mu^2 \chi_{\kappa\mu} H(x,\, y,\, z) +
 \frac{g^2_\kappa g^2_\mu F_{\kappa\mu} G'_{\kappa\mu}}{c H'_\kappa H'_\mu}\
 \frac{H_\alpha H_\beta H_\gamma H_\delta}{R}
 (\overline{M}_{\lambda,\kappa\mu})^2.
\]
We can now replace
\[
F_{\kappa\mu} \text{ by } \frac{H_\kappa H_\mu G_{\kappa\mu}}{R},
\]
\[
\frac{H_\kappa H_\mu H_\alpha H_\beta H_\gamma H_\delta}{R^2}
  \text{ by } \frac{R}{H_\lambda},
\]
\[
G_{\kappa\mu} G'_{\kappa\mu} \text{ by } \chi_{\kappa\mu}.
\]
This gives:
\[
Q=g^2_\kappa g^2_\mu \chi_{\kappa\mu} \left(
-H(x,\, y,\, z)+\frac{R(\overline{M}_{\lambda,\kappa\mu})^2}{cH_\lambda H'_\kappa H'_\mu}
 \right).
\]

We must now form the square of the linear function
\[
\overline{M}_{\lambda,\kappa\mu} =
  \SumS{\alpha,\beta}
\left\{ (-1)^{\beta\mid \alpha} g_\beta f_{\beta\gamma\lambda}
 f_{\beta\delta\lambda}
 F'_{\beta\mu} G'_{\beta\kappa} H'_\kappa F_{\alpha\lambda} \right\}.
\]
If we have any linear function of $x,\, y,\, z$ that vanishes at the point $\lambda$ and has been put in the form $aF_{\alpha\lambda} + bF_{\beta\lambda}$, its square can be expressed in the form $AF^2_{\alpha\lambda} + B F^2_{\beta\lambda} + C F^2_{\gamma\lambda}$. Since
\[
\SumS{\alpha,\beta,\gamma}
 \left\{ (-1)^{\beta\gamma\mid \alpha}f_{\beta\gamma\lambda} F_{\alpha\lambda}
 \right\} = 0,
 \]
we have
\[f^2_{\alpha\beta\lambda} F^2_{\gamma\lambda} =
  f^2_{\beta\gamma\lambda} F^2_{\alpha\lambda} +
  f^2_{\gamma\alpha\lambda} F^2_{\beta\lambda}-
  2(-1)^{\alpha\beta\mid \gamma} f_{\beta\gamma\lambda} f_{\gamma\alpha\lambda}
  F_{\alpha\lambda} F_{\beta\lambda};
\]
hence we must have
\[
2ab=-2(-1)^{\alpha\beta\mid \gamma}
  \frac{f_{\alpha\gamma\lambda}
  f_{\beta\gamma\lambda}}{f^2_{\alpha\beta\lambda}}\, C.
  \]
Accordingly, if we put the expression $(\overline{M}_{\lambda,\kappa\mu})^2$ in the form $AF^2_{\alpha\lambda} + B F^2_{\beta\lambda} + C F^2_{\gamma\lambda}$, the coefficient of $F^2_{\gamma\lambda}$ must be
\[
C=(-1)^{\alpha\beta\mid \gamma}
g_\alpha g_\beta f^2_{\alpha\beta\lambda}
f_{\alpha\delta\lambda} f_{\beta\delta\lambda}
F'_{\alpha\mu} F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa}
(H'_{\kappa})^2.
\]
We therefore obtain
\[
\frac{1}{c}\,(\overline{M}_{\lambda,\kappa\mu})^2 =
\SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\alpha\beta \mid \gamma}
\frac{g_\alpha g_\beta f_{\alpha\beta\lambda} F'_{\alpha\mu} F'_{\beta\mu}
G'_{\alpha\kappa} G'_{\beta\kappa} (H'_\kappa)^2(F_{\gamma\lambda})^2}
{f_{\gamma\alpha\lambda} f_{\gamma\beta\lambda} f_{\gamma\delta\lambda}}
\right\}.
\]
Now $F^2_{\gamma\lambda}=\dfrac{H_\gamma H_\lambda H_{\gamma\lambda}}{R}$. On substituting this, we obtain the quotient
\[
\frac{R(\overline{M}_{\lambda,\kappa\mu})^2}
     {c H_\lambda H'_\kappa H'_\mu}
= H'(x,\, y,\, z)
\]
expressed as a function of the second order in the quantities $H$, $\overline{H}$, $\overline{\overline{H}}$:
\[
H'(x,\, y,\, z)
= \SumS{\alpha,\beta,\gamma}
\left\{(-1)^{\alpha\beta \mid \gamma}
\frac{g_\alpha g_\beta f_{\alpha\beta\lambda} F'_{\alpha\mu}
      F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa} H'_\kappa}
     {f_{\gamma\alpha\lambda} f_{\gamma\beta\lambda}
      f_{\gamma\delta\lambda} H'_\mu}
H_\gamma H_{\gamma\lambda}  \right\}.
\]
\Pg{92} To bring the form of this function into agreement with that of $H(x,\, y,\, z)$, we express $H_{\gamma\lambda}$ as a linear function of $H_{\delta}$, $H_{\alpha}$, $H_{\beta}$, $H_{\alpha\lambda}$ as a function of $H_{\delta}$, $H_{\beta}$, $H_{\gamma}$, and $H_{\beta\lambda}$ in terms of $H_{\delta}$, $H_{\gamma}$, $H_{\alpha}$. Then $H'(x,\, y,\, z)$ takes the form:
\[
H'(x,\, y,\, z) = \SumS{\alpha, \beta, \gamma, \delta} (h_{\alpha\beta}H_{\alpha}H_{\beta}\Sic{75}),
\]
where the six-term sum on the right must necessarily be formed symmetrically with respect to the indices $\alpha$, $\beta$, $\gamma$, $\delta$. Now the term $h_{\gamma\delta}H_{\gamma}H_{\delta}$ can arise only from $H_{\gamma}H_{\gamma\lambda}$. Thus the coefficient $h_{\gamma\delta}$ must equal the product of the coefficient of $H_{\gamma}H_{\gamma\lambda}$ in $H'(x,\, y,\, z)$ and the coefficient $c_1$ in the linear function $H_{\gamma\lambda} = c_1 H_{\delta} + c_2 H_{\alpha} + c_3 H_{\beta}$. By \FR{60-21}{(21)}, however, this coefficient is
\[
c_1 = (-1)^{\alpha\beta\mid \delta} g_{\alpha} g_{\beta} f_{\alpha\gamma\lambda}
f_{\beta\gamma\lambda} f_{\alpha\beta\kappa} f_{\alpha\beta\mu};
\]
hence
\[
h_{\gamma\delta} = (-1)^{\alpha\beta\mid \gamma\delta} \frac{g^2_{\alpha} g^2_{\beta}
f_{\alpha\beta\lambda} f_{\alpha\beta\kappa} f_{\alpha\beta\mu} F'_{\alpha\mu}
F'_{\beta\mu} G'_{\alpha\kappa} G'_{\beta\kappa} H'_{\kappa}}{f_{\gamma\delta\lambda} H'_{\mu}}.
\]
We therefore obtain:
\begin{gather*}
Q = g^2_{\kappa} g^2_{\mu} \chi_{\kappa\mu} (H'(x,\, y,\, z) - H(x,\, y,\, z)), \\
H'(x,\, y,\, z) \\
= \SumS{\alpha,\beta,\gamma,\delta} \left\{(-1)^{\alpha\beta\mid \gamma\delta}
\frac{g^2_{\gamma} g^2_{\delta} f_{\gamma\delta\kappa} f_{\gamma\delta\lambda}
f_{\gamma\delta\mu} F'_{\gamma\mu} F'_{\delta\mu} G'_{\gamma\kappa} G'_{\delta\kappa}\Sic{76}
H'_{\kappa} H_{\alpha} H_{\beta}}{f_{\alpha\beta\lambda} H'_{\mu}}\right\},\\
H(x,\, y,\, z) = \SumS{\alpha,\beta,\gamma,\delta} \left\{(-1)^{\alpha\beta\mid \gamma\delta}
\frac{g^2_{\gamma} g^2_{\delta} f_{\gamma\delta\lambda} f^2_{\gamma\delta\mu}
F'_{\gamma\kappa} F'_{\delta\kappa} G'_{\gamma\kappa} G'_{\delta\kappa} H_{\alpha}
H_{\beta}}{f_{\alpha\beta\lambda}} \right\}.
\end{gather*}
When we now form the difference, we have
\[
\frac{f_{\gamma\delta\kappa} F'_{\gamma\mu} F'_{\delta\mu} H'_{\kappa}}{H'_{\mu}}
- f_{\gamma\delta\mu} F'_{\gamma\kappa} F'_{\delta\kappa}
= \frac{H'_{\gamma} H'_{\kappa}}{R'} (f_{\gamma\delta\kappa} F'_{\delta\mu}
G'_{\gamma\mu} - f_{\gamma\delta\mu} F'_{\delta\kappa} G'_{\gamma\kappa}),
\]
since $R' F'_{\gamma\mu} = H'_{\gamma} H'_{\mu} G'_{\gamma\mu}$ and $R' F'_{\gamma\kappa} = H'_{\gamma} H'_{\kappa} G'_{\gamma\kappa}$. But by formula~\FR{53-g}{(g)} of \Go{\Here-s-2-5}{§~5} we have
\[
\frac{H'_{\gamma} H'_{\kappa}}{R'} (f_{\gamma\delta\kappa} F'_{\delta\mu} G'_{\gamma\mu}
- f_{\gamma\delta\mu} F'_{\delta\kappa} G'_{\gamma\kappa})
= (-1)^{\kappa\mid \mu} g_{\alpha} g_{\beta} g_{\lambda}\Sic{78} f_{\alpha\beta\lambda}
\frac{H'_{\gamma} H'_{\delta} H'_{\kappa}}{R'}.
\]
Consequently we obtain:
\begin{gather*}
H'(x,\, y,\, z) - H(x,\, y,\, z) \\
= \frac{(-1)^{\kappa\mid \mu}}{R'} \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\alpha\beta\mid \gamma\delta} g_{\alpha} g_{\beta} g^2_{\gamma}
g^2_{\delta} g_{\lambda} f_{\gamma\delta\lambda} f_{\gamma\delta\mu} G'_{\gamma\kappa}
G'_{\delta\kappa} H'_{\gamma} H'_{\delta} H'_{\kappa} H_{\alpha} H_{\beta} \right\},
\end{gather*}
or, if we replace
\[
G'_{\gamma\kappa} G'_{\delta\kappa} \text{ by }
\frac{R'^2 F'_{\gamma\kappa} F'_{\delta\kappa}}{H'_{\gamma}
H'_{\delta} H'^2_{\kappa}},
\]
we obtain:
\begin{gather*}
H'(x,\, y,\, z) - H(x,\, y,\, z) \\
= (-1)^{\kappa\mid \mu} \frac{gR'}{g_{\kappa} g_{\mu} H'_{\kappa}}
\SumS{\alpha,\beta,\gamma,\delta} \left\{ (-1)^{\alpha\beta\mid \gamma\delta}
g_{\gamma} g_{\delta} f_{\gamma\delta\lambda} f_{\gamma\delta\mu} F'_{\gamma\kappa}
F'_{\delta\kappa} H_{\alpha} H_{\beta} \right\}.
\end{gather*}
\Pg{93} We regard the sum appearing here as a factor on the right-hand side of the equation as a function of $x'$, $y'$, $z'$ and denote it by $\phi(x',\, y',\, z')$. This quantity is then a quadratic function that vanishes to second order at the point $\kappa$. If we put $(x',\, y',\, z') = (a_{\alpha},\, b_{\alpha}\Sic{79},\, c_{\alpha})$, the sum reduces to the following:
\[
\phi(a_{\alpha}, b_{\alpha}, c_{\alpha})
 = H_{\alpha} \SumS{\beta, \gamma, \delta} \left\{
 (-1)^{\beta \mid \gamma\delta} g_{\gamma} g_{\delta}
 f_{\gamma\delta\lambda} f_{\gamma\delta\mu}
 f_{\gamma\kappa\alpha} f_{\delta\kappa\alpha} H_{\beta} \right\}.
\]
By equation~\FR{60-21}{(21)}, however, this is nothing other than $H_{\alpha} H_{\alpha\kappa}$, and since
\[
 H_{\alpha} H_{\alpha\kappa}
 = \frac{R F_{\alpha\kappa}^2}{H_{\kappa}},
\]
we obtain:
\[
 \phi(a_{\alpha}, b_{\alpha}, c_{\alpha})
 = \frac{R F_{\alpha\kappa}^2}{H_{\kappa}}.
\]
Now
\[
(-1)^{\alpha \mid \kappa} F_{\alpha\kappa} =
\begin{vmatrix}
  x          & y          & z            \\
  a_{\alpha} & b_{\alpha} & c_{\alpha}   \\
  a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix}, \qquad     F_{\kappa} =
\begin{vmatrix}
  x          & y          & z           \\
  x'         & y'         & z'          \\
  a_{\kappa} & b_{\kappa} & c_{\kappa}
\end{vmatrix};
\]
so $(-1)^{\alpha \mid \kappa} F_{\alpha\kappa}$ is the value that the function $F_{\kappa}$ takes when we put $(x',\, y',\, z') = (a_{\alpha},$ $b_{\alpha},\, c_{\alpha})$. It follows that at the point $\alpha$ we have
\[
 \phi(x',\, y',\, z') = \frac{R F_{\kappa}^2}{H_{\kappa}}.
\]
This equation must now hold identically for all values of $ (x',\, y',\, z')$. For since it holds at the point $\alpha$, by symmetry it must also hold at the points $\beta$, $\gamma$, $\delta$. Moreover, both $\phi(x',\, y',\, z')$ and $F_{\kappa}^2$ vanish to second order at the point $\kappa$; and since both sides of this equation are homogeneous quadratic functions of $x'$, $y'$, $z'$, it must be an identity. We therefore obtain:
\[
H'(x,\, y,\, z) - H(x,\, y,\, z)
 = (-1)^{\kappa \mid \mu}
 \frac{g R R' F_{\kappa}^2}
      {g_{\kappa} g_{\mu} H_{\kappa} H'_{\kappa}},
\]
and thus:
\[
Q = (-1)^{\kappa \mid \mu} g g_{\kappa} g_{\mu} \chi_{\kappa\mu}
    \frac{R R' F_{\kappa}^2}{H_{\kappa} H'_{\kappa}}.
\]
This completes the reduction of the left-hand side of equation~\FR{88-B}{(B)} and yields the value of the ratio:
\[
 \frac{k_0^2}{k^2} = -g.
\]
From this it follows, by \FR{88-A}{(A)}, that
\FA{93-47}\[
\tag{47}
 k^2 = - \frac{l^2 r^4}{c_0^2}\, \frac{g}{f^2}.
\]

\Sect{2-17}{\Pg{94}§~17}{}{§ 17 [The arguments as integrals of the first kind]}

It now remains to express the arguments $u$, $u'$, $u''$ themselves as functions of the two systems of values $(x$, $y$, $z)$ and $(x',\, y',\, z')$. This will also indirectly establish the relation imposed on the arguments by the equation between the quantities $L$ arbitrarily assumed in \Go{\Here-s-2-5}{§~5}. We start from a differential equation that we derive from the addition theorem.

In the general addition theorem (equation~\FR{23-39}{(39)} of the first part), we set the quantities $v$ and $w$ equal and introduce twice their common value, thus:
\[
v=w=\tfrac{1}{2}a, \quad v' = w' =
\tfrac{1}{2}a', \quad v'' =
w''= \tfrac{1}{2}a'';
\]
we further replace
\[
u \text{ by }u + \tfrac{1}{2}a, \quad
u' \text{ by }u' + \tfrac{1}{2}a', \quad
u'' \text{ by }u'' + \tfrac{1}{2}a''.
\]
The equation then becomes:
\begin{align*}
&c_0\, \Theta (a\cdots)_{kl}\, \Theta (u+a\cdots)_{km}\, \Theta (u\cdots)_{lm}\\
= \sum^{7}_{\alpha=0}[&(-1)^{(k\alpha,l\alpha,m\alpha)}
c_{m\alpha}\, \Theta (a\cdots)_{klm\alpha}\, \Theta (u+a\cdots)_{k\alpha}\, \Theta (u\cdots)_{l\alpha}].
\end{align*}

We now assign particular values to the indices $k$, $l$, $m$, namely the value $0$ to $k$, the value $\kappa$ to $l$, and the value $\kappa\lambda\mu$ to $m$. Then we have:
\begin{align*}
&c_0\, \Theta (a\cdots)_{\kappa}\, \Theta (u+a\cdots)_{\kappa\lambda\mu}\, \Theta (u\cdots)_{\lambda\mu}\\
= \sum^{7}_{\alpha=0}[&(-1)^{(\alpha,\kappa\alpha,\kappa\lambda\mu\alpha)}
c_{\alpha\kappa\lambda\mu}\, \Theta (a\cdots)_{\alpha\lambda\mu}\,
\, \Theta (u+a\cdots)_{\alpha}\, \Theta (u\cdots)_{\alpha\kappa}].
\end{align*}
The terms in this sum corresponding to the indices $\alpha= \kappa,\, \lambda,\, \mu$ vanish. For $\alpha = 0$ we have
\[
(\alpha,\, \kappa\alpha,\, \kappa\lambda\mu\alpha) = (0,\, \kappa,\, \kappa\lambda\mu)\equiv 0\bmod 2.
\]
If, on the other hand, we let $\alpha$, $\beta$, $\gamma$, $\delta$ denote the four primitive indices other than $\kappa$, $\lambda$, $\mu$, then
\begin{align*}
(\alpha,\, &\kappa\alpha,\, \kappa\lambda\mu\alpha)
= (\kappa\lambda\mu\beta\gamma\delta,\, \kappa\alpha,\, \kappa\lambda\mu\alpha)\\
&\equiv \kappa\alpha\mid\alpha + \alpha\mid\kappa\alpha + \alpha\mid\kappa\lambda\mu\alpha;
\end{align*}
and this is $\equiv \alpha\mid\kappa\lambda\mu$, or equivalently, $\equiv \beta\gamma\delta\mid\alpha$. We thus obtain:
\begin{gather*}
c_0\, \Theta (a\cdots)_{\kappa}\, \Theta (u+a\cdots)_{\kappa\lambda\mu}\, \Theta (u\cdots)_{\lambda\mu} -
c_{\kappa\lambda\mu}\, \Theta (a\cdots)_{\lambda\mu}\, \Theta (u+a\cdots)_0\, \Theta (u\cdots)_{\kappa}\\
= \SumS{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\beta\gamma\delta \mid \alpha}c_{\beta\gamma\delta}\, \Theta (a\cdots)_{\alpha\lambda\mu}\,
\, \Theta (u+a\cdots)_{\alpha}\, \Theta (u\cdots)_{\alpha\kappa}\right\}.
\end{gather*}
If in this equation we substitute the differentials of the arguments, $du,\, du',\, du''$, for the quantities $a,\, a',\, a''$, we obtain the following differential equation: \Pg{95}
\begin{align*}
 &c_0 \, \Theta _{\lambda\mu} \, \Theta _{\kappa\lambda\mu} du_{\kappa}
 - c_{\kappa\lambda\mu} \, \Theta _{\kappa} \, \Theta _0 du_{\lambda\mu}   \\
= &\SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 c_{\beta\gamma\delta} c_{\alpha\lambda\mu}
 \, \Theta _{\alpha\kappa} d\, \Theta _{\alpha} \right\}.
\end{align*}
In this formula we shall replace the theta functions by the corresponding $\sigma$, and likewise replace the initial terms $u_{\lambda\mu}$ and $u_{\kappa}$ of the functions $\Theta _{\lambda\mu}$ and $\Theta _{\kappa}$ by $l_{\lambda\mu} v_{\lambda\mu}$ and $l_{\kappa} v_{\kappa}$, where $v_{\lambda\mu}$ and $v_{\kappa}$ are the initial terms, introduced in the first part, of the corresponding $\sigma$-functions. This puts the equation in the following form:
\[
 \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu} dv_{\kappa}
 - \sigma_{\kappa} \sigma_0 dv_{\lambda\mu}
= \SumS{\alpha, \beta, \gamma, \delta}     \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 \frac{e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
       l_{\alpha\kappa} l_{\alpha}}
      {e_{\kappa\lambda\mu} l_{\lambda\mu} l_{\kappa}}
 \sigma_{\alpha\kappa} d\sigma_{\alpha}           \right\}.
\]

The denominator of the expression
\[
 \frac{e_{\beta\gamma\delta} e_{\alpha\lambda\mu}
       l_{\alpha\kappa} l_{\alpha}}
      {e_{\kappa\lambda\mu} l_{\lambda\mu} l_{\kappa}}
\]
is, since by equations~\FR{30-68}{(68)} and \FR{34-79}{(79)} of the first part
\begin{gather*}
 e_{\kappa\lambda\mu}
= \frac{e e_{\kappa\lambda} e_{\kappa\mu} e_{\lambda\mu}}
       {r e_{\kappa} e_{\lambda} e_{\mu}
          l_{\kappa} l_{\lambda} l_{\mu} f_{\kappa\lambda\mu}},  \\
 l_{\lambda\mu}
= \frac{f g_{\lambda} g_{\mu}}
       {r g^2 l_{\lambda} l_{\mu} e_{\lambda\mu}},
\end{gather*}
equal to
\[
 \frac{e f g_{\lambda} g_{\mu} e_{\kappa\lambda} e_{\kappa\mu}}
      {r^2 g^2 e_{\kappa} e_{\lambda} l_{\lambda}^2
               e_{\mu} l_{\mu}^2 f_{\kappa\lambda\mu}},
\]
and by equation~\FR{30-69}{(69)} this is:
\[
 = \frac{e f e_{\kappa\lambda} e_{\kappa\mu}}
        {r^{10} l^4 g^2 e_{\kappa} f_{\kappa\lambda\mu}}.
\]

The numerator, on the other hand, has already been transformed in \Go{\Here-s-2-2}{§~2}, where it took the following form:
\[
 \frac{e^2 g^7 g_{\kappa} e_{\kappa\lambda} e_{\kappa\mu}}
      {r^3 l f^6 e_{\kappa} g_{\lambda} g_{\mu}}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
 f_{\beta\gamma\kappa}.
\]
Thus, on forming the quotient, we obtain:
\[
 \frac{e g^9 r^7 l^3 g_{\kappa}
       f_{\gamma\delta\kappa} f_{\delta\beta\kappa}
       f_{\beta\gamma\kappa} f_{\kappa\lambda\mu}}
      {f^7 g_{\lambda} g_{\mu}}.
\]
Now by \FR{31-71}{(71)} and \FR{31-72}{(72)}:
\[
 e = - \frac{f^4}{g^5}, \qquad l^3 r^7 = \frac{f^3}{g^4};
\]
hence:
\[
 \frac{e g^9 r^7 l^3}{f^7} = -1.
\]
We therefore obtain:
\[
 \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu} dv_{\kappa}
 - \sigma_{\kappa} \sigma_0 dv_{\lambda\mu}
= - \frac{g_{\kappa} f_{\kappa\lambda\mu}}{g_{\lambda} g_{\mu}}
 \SumS{\alpha, \beta, \gamma, \delta} \left\{
 (-1)^{\beta\gamma\delta \mid \alpha}
 f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
 \sigma_{\alpha\kappa} d\sigma_{\alpha}      \right\}.
\]
\Pg{96} On multiplying this equation by $\sigma_\kappa$, we have
\begin{align*}
\sigma_\kappa \sigma_{\lambda\mu} \sigma_{\kappa\lambda\mu}
&= \frac{\sigma_0 \sigma_{\lambda\mu}}{\sigma_\lambda \sigma_\mu}\,
   \omega_{\kappa\lambda\mu}
 = \frac{\sigma_0}{\widetilde{\omega}}\chi_{\lambda\mu} \omega_{\kappa\lambda\mu}, \\
\sigma_\kappa^{2} \sigma_0
&= \frac{\sigma_0}{\widetilde{\omega}} \psi_\kappa, \\
\sigma_\kappa \sigma_{\alpha\kappa} d\sigma_\alpha
&= \phi_{\alpha\kappa} d \log \sigma_\alpha.
\end{align*}
Now since $\widetilde{\omega} \sigma_\alpha^{2} = \psi_\alpha$, we have
\[
2\, d\log\sigma_\alpha + d \log\widetilde{\omega} = d\log\psi_\alpha;
\]
consequently
\[
\sigma_\kappa \sigma_{\alpha\kappa} d\sigma_\alpha =
\tfrac{1}{2}\phi_{\alpha\kappa}\Sic{80}\, d\log\psi_\alpha -
\tfrac{1}{2}\phi_{\alpha\kappa}\, d\log\widetilde{\omega}.
\]
On substituting this into the equation, we find that the expression multiplied by $ d \log\widetilde{\omega}$ drops out, since by \Go{\Here-s-2-2}{§~2}
\[
S\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}
\right\}=0,
\]
and we obtain:
\FA{96-48}\begin{gather*}
\tag{48}
\frac{\sigma_0}{\widetilde{\omega}}
(\chi_{\lambda\mu}\omega_{\kappa\lambda\mu}\, d v_\kappa -
\psi_\kappa\, d v_{\lambda\mu} ) \\
 = -\frac{g_\kappa f_{\kappa\lambda\mu}}{2g_\lambda g_\mu}
\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\, d\log\psi_\alpha
\right\}.
\end{gather*}
This formula will lead to expressions for the differentials $dv_\kappa$ and $dv_{\lambda\mu}$. We suppose that the quantities $\phi, \chi, \psi, \omega$ have been replaced by their expressions in terms of $(x,\, y,\, z)$ and $(x',\, y',\, z')$. On this assumption we first transform the sum
\[
S=\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\phi_{\alpha\kappa}\, d \log\psi_\alpha
\right\}.
\]
Since $\psi_\alpha = H_\alpha H'_\alpha$ and hence
\[
d\log\psi_\alpha = d\log H_\alpha + d \log H'_\alpha,
\]
the sum $S$ splits into two parts
\[
S=S_1+S_2,
\]
of which one is
\[
 S_1=\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta\mid \alpha}
f_{\gamma\delta\kappa} f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
F_{\alpha\kappa} F'_{\alpha\kappa}\, d \log H'_\alpha
\right\},
\]
while $S_2$ is obtained from $S_1$ by interchanging $(x,\, y,\, z)$ and $(x',\, y',\, z')$. Now with respect to $x$, $y$, $z$ the expression $S_1$ is a linear function that vanishes at the point $\kappa$. This linear function is also symmetric with respect to the four indices $\alpha$, $\beta$, $\gamma$, $\delta$. Let us now examine the value that $S_1$ takes at one of these points, for example at $\delta$. Then $F_{\delta\kappa} = 0$; $F_{\alpha\kappa}$ becomes $(-1)^{\delta\mid \alpha\kappa} f_{\delta\alpha\kappa} $, and hence
\[
 (-1)^{\beta\gamma\delta\mid \alpha} F_{\alpha\kappa} \text{ becomes }
   (-1)^{\delta\mid \kappa} (-1)^{\beta\gamma\mid \alpha}
   f_{\delta\alpha\kappa}.
\]
\Pg{97} Thus we see that the value of $S_1$ at the point $\delta$ is given by the following expression:
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa} f_{\delta\beta\kappa} f_{\delta\gamma\kappa}
 \SumS{\alpha, \beta, \gamma} \left\{
   (-1)^{\beta\gamma \mid \alpha}
   f_{\beta\gamma\kappa} F'_{\alpha\kappa} \, d\log H'_{\alpha}
 \right\}.
\]
But formula~\FR{68-28}{(28)} shows that the sum appearing here can be replaced by the following product:
\[
 \frac{\sqrt{\smash[b]{H'_{\delta\lambda}}}
 \sqrt{\smash[b]{H'_{\delta\mu}}}\Sic{81}
 \sqrt{\smash[b]{H'_{\lambda\mu}}}
 H'_{\kappa}} {g_{\alpha} g_{\beta} g_{\gamma} g_{\kappa}
 (\sqrt{R'})^3}\,  \Delta'.
\]

Let us compare this with the value that the linear function $\overline{M}_{\kappa, \lambda\mu}$, which likewise vanishes at the point $\kappa$, takes at the point $\delta$. By \FR{76-32}{(32)}, this function is given by the expression
\[
 \overline{M}_{\kappa, \lambda\mu}
 = \SumS{\gamma, \delta} \left\{
   (-1)^{\delta \mid \gamma} g_{\delta}
   f_{\kappa\delta\alpha} f_{\kappa\delta\beta}
   F_{\delta\lambda}' G_{\delta\mu}' {H_{\mu}}' F_{\gamma\kappa}
 \right\};
\]
thus, if we put $(x,\, y,\, z) = (a_{\delta},\, b_{\delta},\, c_{\delta})$, so that $F_{\delta\kappa} = 0$, it takes the value
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa} f_{\delta\beta\kappa} f_{\delta\gamma\kappa}
 g_{\delta} F'_{\delta\lambda} G'_{\delta\mu} H'_{\mu}.
\]
For $F_{\delta\lambda}' G'_{\delta\mu} {H'_{\mu}}$ we can substitute $\sqrt{\smash[b]{H'_{\lambda}}} \sqrt{\smash[b]{H'_{\mu}}} \sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H'_{\delta\mu}}}\Sic{82}$. The values of the two linear functions $S_1$ and $\overline{M}_{\kappa, \lambda\mu}$ at the point $\delta$ are therefore the following:
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa}
 f_{\delta\beta\kappa}
 f_{\delta\gamma\kappa}
 \frac
 {\sqrt{\smash[b]{H'_{\delta\lambda}}}
 \sqrt{\smash[b]{H'_{\delta\mu}}}
 \sqrt{\smash[b]{H'_{\lambda\mu}}}
 {H'_{\kappa}}} {g_{\alpha} g_{\beta} g_{\gamma} g_{\kappa}
 (\sqrt{R'})^3} \Delta',
\]
and
\[
 (-1)^{\delta \mid \kappa}
 f_{\delta\alpha\kappa}
 f_{\delta\beta\kappa}
 f_{\delta\gamma\kappa}
 g_{\delta}
 \sqrt{\smash[b]{H'_{\lambda}}}
 \sqrt{\smash[b]{H'_{\mu}}}
 \sqrt{\smash[b]{H'_{\delta\lambda}}}
 \sqrt{\smash[b]{H'_{\delta\mu}}}.
\]
The two expressions differ from one another only by the factor
\[
 \frac{H'_{\kappa} \sqrt{\smash[b]{H'_{\lambda\mu}}} \Delta'}
      {g_{\alpha} g_{\beta} g_{\gamma} g_{\delta} g_{\kappa}
       \sqrt{\smash[b]{H'_{\lambda}}} \sqrt{\smash[b]{H'_{\mu}}} (\sqrt{R'})^3},
\]
which can be put in the form
\[
 \frac{g_{\lambda} g_{\mu} H'_{\kappa} G'_{\lambda\mu} \Delta'}
      {g R'^2}
\]
and does not change when $\alpha$ is interchanged with $\beta$, $\gamma$, or $\delta$. Thus for all four points $\alpha$, $\beta$, $\gamma$, $\delta$ the following equation holds:
\[
 S_1 =
 \frac{g_{\lambda} g_{\mu} H'_{\kappa} G'_{\lambda\mu} \Delta'}
      {g {R'}^2}
 \overline{M}_{\kappa, \lambda\mu};
\]
and since this is a linear equation in $(x,\, y,\, z)$, it must hold for all values of these quantities. This proves that the function $S_1$ differs from $\overline{M}_{\kappa, \lambda\mu}$ only by a factor independent of $x$, $y$, $z$. \Pg{98}

Now, as follows from \FR{76-31}{(31)} and \FR{80-42}{(42)}, the function $\overline{M}_{\kappa, \lambda\mu}$ is related to the quantity $\omega_{\kappa\lambda\mu}$ by
\[
 \omega_{\kappa\lambda\mu}
 - \frac{
 H_{\kappa}
 F'_{\lambda\mu}}
 {G_{\lambda\mu}}
 =
 g_{\kappa}
 f_{\kappa\lambda\mu}
 \frac{R}
 {J G_{\lambda\mu}}
 \overline{M}_{\kappa, \lambda\mu};
\]
that is,
\[
 g_{\kappa} f_{\kappa\lambda\mu}
 \overline{M}_{\kappa, \lambda\mu}
 = \frac{J}{R} \left( G_{\lambda\mu} \omega_{\kappa\lambda\mu}
 - H_{\kappa} F'_{\lambda\mu} \right).
\]
It follows that
\[
 g_{\kappa} f_{\kappa\lambda\mu} S_1
 = \frac{g_{\lambda} g_{\mu} J \Delta'}
        {g R R'^2}
 \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
 {H'_{\kappa}} -  \psi_{\kappa}  H'_{\lambda\mu} \right).
\]
We obtain $S_2$ from this by interchanging $(x,\, y,\, z)$ and $(x',\, y',\, z')$. In doing so, the alternating function $J$ becomes $-J$. Thus we have:
\[
 g_{\kappa} f_{\kappa\lambda\mu} S_2
 = \frac{- g_{\lambda} g_{\mu} J \Delta}
        {g R' R^2}
 \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
 H_{\kappa} - \psi_{\kappa} H_{\lambda\mu} \right).
 \]
Now by equation~\FR{96-48}{(48)} we have:
\[
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} dv_{\kappa}
 - \psi_{\kappa} dv_{\lambda\mu}
 = \frac{- g_{\kappa} f_{\kappa\lambda\mu} (S_1 + S_2)}
        {2 g_{\lambda} g_{\mu}}
 \frac{\widetilde{\omega}}{\sigma_0}.
\]
If we substitute the values found for $S_1$ and $S_2$, we obtain:
\[
\begin{split}
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} dv_{\kappa}
 - \psi_{\kappa} dv_{\lambda\mu}
=&-\frac{\tfrac{1}{2} J \widetilde{\omega} \Delta'}
        {g R R'^2 \sigma_0}
  \left(  \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
  {H'_{\kappa}} - \psi_{\kappa} H'_{\lambda\mu} \right)   \\
 &+\frac{\tfrac{1}{2} J \widetilde{\omega} \Delta}
        {g R' R^2 \sigma_0}
  \left( \chi_{\lambda\mu} \omega_{\kappa\lambda\mu} H_{\kappa}
        - \psi_{\kappa} H_{\lambda\mu}
  \right).
\end{split}
\]
We can give this equation the following form:
\[
\begin{split}
 \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}
&\left(
 dv_{\kappa}
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_{\kappa}}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} {H'_{\kappa}}}
        {g R R'^2 \sigma_0}  \Delta'
 \right)   \\
= \psi_{\kappa}
& \left(
 dv_{\lambda\mu}
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_{\lambda\mu}}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} H'_{\lambda\mu}}
        {g R R'^2 \sigma_0}  \Delta'
 \right).
\end{split}
\]
It is now easy to see that the expressions multiplied by $ \chi_{\lambda\mu} \omega_{\kappa\lambda\mu}$ and $\psi_{\kappa}$ must be equal to zero. For in general
\begin{align*}
 dv_m &= a_m du + b_m du' + c_m du'',   \\
 H_m &= a_m H + b_m \overline{H}  + c_m \overline{\overline{H}}, \\
 H_m'&= a_m H'+ b_m \overline{H}' + c_m \overline{\overline{H}}'.
\end{align*}
As a result, the expression
\[
 dv_m
 - \frac{\tfrac{1}{2} J \widetilde{\omega} H_m}
        {g R' R^2 \sigma_0}  \Delta
 + \frac{\tfrac{1}{2} J \widetilde{\omega} H_m'}
        {g R R'^2 \sigma_0}  \Delta'
\]
takes the form
\[
 a_m \vartheta + b_m \vartheta' + c_m \vartheta'' = \vartheta_m,
\]
where $\vartheta,\, \vartheta',\, \vartheta''\Sic{83}$ denote quantities independent of the index $m$. If we introduce these quantities $\vartheta_m$ for the moment, the equation we have set up yields: \Pg{99}
\[
\chi_{\lambda\mu} \omega_{\kappa\lambda\mu} \vartheta_\kappa =
 \psi_\kappa \vartheta_{\lambda\mu}.
\]

This formula can hold only if $\vartheta_\kappa$ and $\vartheta_{\lambda\mu}$ are in general equal to zero. This is most readily seen by using the equation established at the beginning of the preceding section
\[
\SumS{\alpha,\beta,\gamma}
 \left\{
 (-1)^{\beta\gamma\mid \alpha\delta}
 f_{\beta\gamma\lambda}
 f_{\alpha\delta\lambda}
 \omega_{\beta\gamma\kappa}
 \omega_{\alpha\delta\kappa}
 \right\}=
 (-1)^{\mu\mid \kappa}
 g_\kappa
 g_\mu k^2_0
 \frac{\sigma^2_\kappa}
 {\sigma^2_0} \chi_{\kappa\mu}.
\]
For if the quantities $\vartheta_m$ were nonzero, we would have
\[
\omega_{\kappa\lambda\mu} =
 \frac{\psi_\kappa}{\vartheta_\kappa} \cdot
 \frac{\vartheta_{\lambda\mu}}{\chi_{\lambda\mu}},
\]
thus
\[
\omega_{\beta\gamma\kappa} =
 \frac{\psi_\beta}{\vartheta_\beta}
 \frac{\vartheta_{\gamma\kappa}}{\chi_{\gamma\kappa}}, \quad
\omega_{\alpha\delta\kappa} =
 \frac{\psi_\alpha}{\vartheta_\alpha}
 \frac{\vartheta_{\delta\kappa}}{\chi_{\delta\kappa}},
\]
and hence
\[
\omega_{\beta\gamma\kappa} \omega_{\alpha\delta\kappa} =
 \frac{\psi_\alpha \psi_\beta}{\vartheta_\alpha \vartheta_\beta}
 \frac{\vartheta_{\gamma\kappa} \vartheta_{\delta\kappa}}
      {\chi_{\gamma\kappa} \chi_{\delta\kappa}} =
 \omega_{\gamma\alpha\kappa} \omega_{\beta\delta\kappa}.
\]
The three products
\[
\omega_{\beta\gamma\kappa}  \omega_{\alpha\delta\kappa}, \quad
\omega_{\gamma\alpha\kappa} \omega_{\beta\delta\kappa}, \quad
\omega_{\alpha\beta\kappa} \omega_{\gamma\delta\kappa}
\]
would therefore be equal to one another; and since the sum of the coefficients of the expression on the left-hand side is zero, it would follow that
\[
\frac{\sigma^2_\kappa}{\sigma^2_0} \chi_{\kappa\mu} = 0,
\]
which is impossible. We thus see that in general we must put $\vartheta_m = 0$. This gives the required expressions for the differentials, namely:
\[
dv_m = \frac{\tfrac{1}{2}J\widetilde{\omega} H_m}{gR'R^2\sigma_0}\Delta -
       \frac{\tfrac{1}{2}J\widetilde{\omega} H'_m}{gRR'^2\sigma_0}\Delta'.
\]
This representation can now be simplified by substituting for $\sigma_0$ the value obtained in \Go{\Here-s-2-15}{§~15}, equation~\FR{87-45}{(45)}. There we had $\sigma_0=\dfrac{kJ}{\widetilde{\omega}^2}$. Now from the equations
\[
\chi_{\kappa\lambda} =
 \frac{\widetilde{\omega} \sigma_{\kappa\lambda}}
      {\sigma_\kappa \sigma_\lambda}, \quad
 \psi_\kappa = \widetilde{\omega} \sigma^2_\kappa, \quad
 \psi_\lambda = \widetilde{\omega} \sigma_\lambda^2,
\]
it follows that
\[
\psi_\kappa \psi_\lambda \chi_{\kappa\lambda} =
 \widetilde{\omega}^3 \phi_{\kappa\lambda}.
\]
If we replace these quantities by their expressions in $x,\, y,\, z,\ x',\, y',\, z'$, we obtain:
\[
H_\kappa H_\lambda G_{\kappa\lambda} \cdot
 H'_\kappa H'_\lambda G'_{\kappa\lambda} =
 \widetilde{\omega}^3 F_{\kappa\lambda} F'_{\kappa\lambda};
\]
and since
\[
H_\kappa H_\lambda G_{\kappa\lambda} =
R F_{\kappa\lambda}, \quad
H'_\kappa H'_\lambda G'_{\kappa\lambda} = R'
F'_{\kappa\lambda}\Sic{84},
\]
\Pg{100} we obtain:
\[
 \widetilde{\omega}^3 = R R'.
\]
Substituting this into the expression for $\sigma_0$ gives $\sigma_0 = \dfrac{k J \widetilde{\omega}}{R R'}$; hence:
\[
 dv_m = \frac{1}{2 g k}
   \left( H_m \frac{\Delta}{R} - H_m' \frac{\Delta'}{R'} \right).
\]
Now
\begin{align*}
H_m &= a_m H + b_m \overline{H} + c_m \overline{\overline{H}},\\
v_m &= a_m u\ + b_m u'  \,         + c_m u'';
\end{align*}
hence the differentials of the arguments are given by the following formulas:
\begin{align*}
 du   &= \frac{1}{2 k g}
   \left( \frac{H \Delta}{R}
        - \frac{H' \Delta'}{R'} \right),\\
 du'  &= \frac{1}{2 k g}
   \left( \frac{\overline{H} \Delta}{R}
        - \frac{\overline{H'} \Delta'}{R'} \right),\\
 du'' &= \frac{1}{2 k g}
   \left( \frac{\overline{\overline{H}} \Delta}{R}
        - \frac{\overline{\overline{H'}} \Delta'}{R'} \right).
\end{align*}
We denote the integrals
\[
 \int \frac{H \Delta}{2kg R}, \quad
 \int \frac{\overline{H} \Delta}{2kg R}, \quad
 \int \frac{\overline{\overline{H}} \Delta}{2kg R},
\]
taken along a specified \Example{38}path of integration from an arbitrary but fixed \Example{65}lower limit $a,\, b,\, c$ to the variable point $x$, $y$, $z$, by
\[
 U(x,\, y,\, z), \quad U'(x,\, y,\, z), \quad U''(x,\, y,\, z).
\]
Then
\[
 u   = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU) + c, \quad
 u'  = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU') + c', \quad
 u'' = \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'') + c'',
\]
where $c$, $c'$, $c''$ denote the constants of integration, independent of $x$, $y$, $z$ and $x'$, $y'$, $z'$; or:
\begin{align*}
 u   &= U(x,\, y,\, z) - U(x',\, y',\, z') + c,   \\
 u'  &= U'(x,\, y,\, z) - U'(x',\, y',\, z') + c',   \\
 u'' &= U''(x,\, y,\, z) - U''(x',\, y',\, z') + c''.
\end{align*}
It is evident that the constants $c$, $c'$, $c''$ can be determined in more than one way, since the integrals by which the arguments are expressed are multivalued functions. The question now arises: What values can be assigned to these constants? Our entire investigation is based on the assumption that the determinant of the six quantities $L_{11}$, $L_{12}$ etc.\ is set equal to zero. This determinant is a function that vanishes when the arguments vanish. It must therefore be possible to solve this equation in such a way that the absolute values of the arguments are arbitrarily small quantities. \Pg{101}

If we set the arguments equal to zero outright, all the $\sigma$-quotients whose numerator is an odd and whose denominator is an even $\sigma$-function vanish. But the only point where all these quotients vanish together is $(x,\, y,\, z) = (x',\, y',\, z')$; so $-c$, $-c'$, $-c''$ must be the values that the integrals
\[
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU, \qquad
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU', \qquad
 \Int{x',\, y',\, z'}{x,\, y,\, z} dU''
\]
take when we let the upper limit coincide with the lower. So $c$, $c'$, $c''$ are in general a system of periods of the integrals; in particular, we must set these quantities equal to zero if the integrals are defined to vanish when the upper limit is set equal to the lower.

On the other hand, the determinant of the quantities $L$ also vanishes when a complete \Example{51}system of periods $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ is substituted for $u$, $u'$, $u''$. If one takes $u$, $u'$, $u''$ close to such a system and again defines the integrals so that they vanish when $(x,\, y,\, z)$ coincides with $(x',\, y',\, z')$, then $c = 2\widetilde{\omega}$, $c' = 2\widetilde{\omega}'$, $c'' = 2\widetilde{\omega}''$. These different solutions cannot be essentially different but must pass into one another by a change in the paths of integration. It follows that every system of periods $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$ must also be a system of periods of the three integrals $U$, $U'$, $U''$, and conversely. We can therefore set the quantities $c$, $c'$, $c''$ equal to zero in general, and put
\FA{101-49}\[
\tag{49}
\left\{
\begin{aligned}
 u   &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU),   \\[0.5em]
 u'  &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'),   \\[0.5em]
 u'' &= \Int{x',\, y',\, z'}{x,\, y,\, z} (dU'');
\end{aligned}
\right.
\]
if $x$, $y$, $z$ are taken near $x'$, $y'$, $z'$, we obtain, according to the choice of the path of integration, a system of values $u$, $u'$, $u''$ in the neighborhood of the origin or of some system of periods $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$.

We have
\FA{101-50}\[
\tag{50}
 U   = \int \frac{H \Delta}{2kg R}, \quad
 U'  = \int \frac{\overline{H} \Delta}{2kg R}, \quad
 U'' = \int \frac{\overline{\overline{H}} \Delta}{2kg R}.
\]

By formula~\FR{66-27}{(27)}, the differential $\Delta$ is given by the following expression: \Pg{102}
\[
 \Delta = x\, dH + y\, d\overline{H} + z\, d\overline{\overline{H}}.
\]
But since by \FR{65-26}{(26)} we have the identity
\[
 x H + y \overline{H} + z \overline{\overline{H}} = 0,
\]
we also have
\[
 \Delta = -(H dx + \overline{H} dy + \overline{\overline{H}} dz).
\]
One chooses one or the other expression according as one wishes to regard the integrals as functions of $x$, $y$, $z$ or of $H$, $\overline{H}$, $\overline{\overline{H}}$.

These three integrals, $\int dU$, $\int dU'$, $\int dU''$, have the property that they do not become infinite at any place of the configuration.

We regard the three quantities $H$, $\overline{H}$, $\overline{\overline{H}}$ as variables of integration and consider the integral
\[
 \int \frac{H_{\nu} \Delta}{R}.
\]
It can be split into two parts with the aid of the relation
\[
 \SumS{\alpha, \beta, \gamma}
 \left\{
   (-1)^{\beta\gamma \mid \alpha}
   f_{\beta\gamma\nu} F_{\alpha\nu} d\log H_{\alpha}
 \right\}
 = \frac{\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
          \sqrt{\smash[b]{H_{\kappa\lambda}}}}
        {g_{\alpha} g_{\beta} g_{\gamma} g_{\nu} \sqrt{R}}
   \frac{H_{\nu} \Delta}{R},
\]
which was established in \Go{\Here-s-2-10}{§~10}. For the sum of the quantities multiplying $d\log H_{\alpha}$, $d\log H_{\beta}$, $d\log H_{\gamma}$ in the expression on the left is zero, and we can therefore give that expression the following form:
\[
 c F_{\alpha\nu} (d\log H_{\alpha} - d\log H_{\gamma})
 + c' F_{\beta\nu} (d\log H_{\beta} - d\log H_{\gamma}).
\]
Now
\begin{gather*}
 d\log H_{\alpha} - d\log H_{\gamma}
= 2\, d\log \frac{\sqrt{\smash[b]{H_{\alpha}}}}
               {\sqrt{\smash[b]{H_{\gamma}}}}
= 2 \frac{\sqrt{\smash[b]{H_{\gamma}}}}
         {\sqrt{\smash[b]{H_{\alpha}}}}
\ d \left(\frac{\sqrt{\smash[b]{H_{\alpha}}}}
              {\sqrt{\smash[b]{H_{\gamma}}}} \right), \\
 F_{\alpha\nu}
= \frac{\sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\alpha\nu}}}}
       {\sqrt{R}};
\end{gather*}
so the equation we have set up takes the following form:
\begin{gather*}
 c_1\, \frac{\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\alpha\nu}}}}
          {\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
            \sqrt{\smash[b]{H_{\kappa\lambda}}}}\,
 d\left( \frac{\sqrt{\smash[b]{H_{\alpha}}}}{\sqrt{\smash[b]{H_{\gamma}}}} \right)
+
 c_2\, \frac{\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\nu}}} \sqrt{\smash[b]{H_{\beta\nu}}}}
          {\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}}
            \sqrt{\smash[b]{H_{\kappa\lambda}}}}\,
 d\left( \frac{\sqrt{\smash[b]{H_{\beta}}}} {\sqrt{\smash[b]{H_{\gamma}}}} \right)   \\
 = \frac{H_{\nu} \Delta}{R}.
\end{gather*}
The integral ${\displaystyle\int \frac{H_{\nu} \Delta}{R}}$ thereby splits into two parts, each of which becomes infinite only at the points of contact of the double tangents $H_{\lambda\mu} = 0$, $H_{\mu\kappa} = 0$, $H_{\kappa\lambda} = 0$, $H_{\gamma} = 0$. But in the expression for this integral we can interchange at will the six indices other than $\nu$. If we interchange $\kappa$, $\lambda$, $\mu$ with $\alpha$, $\beta$, $\gamma$, we obtain a new form, which shows that the integral under consideration \Pg{103} does not become infinite at the eight points specified. Thus the integral
\[
  \int\frac{H_\nu\Delta}{R}
\]
cannot become infinite at any place of the configuration defined by the equation $M=0$, but must retain at every place the character of an integral rational function.

Since this holds for all seven primitive indices, this property carries over directly to the integrals
\[
  \int\frac{H\Delta}{2kgR}, \quad
  \int\frac{\overline{H}\Delta}{2kgR}, \quad
  \int\frac{\overline{\overline{H}}\Delta}{2kgR},
\]
which we call the \Example{46}normal integrals of the first kind; and the integrals must also have this property if we regard them not as functions of $H,\, \overline{H},\, \overline{\overline{H}}$, but as functions of $x$, $y$, $z$.

\Sect{2-18}{§~18}{}{§ 18 [The zeros of the σ-functions]}

So far we have regarded only the quotients of the $\sigma$-functions, and not the functions themselves, as depending on $x$, $y$, $z$ and $x'$, $y'$, $z'$. But we can set up differential equations that define the quantities $\sigma_m$ themselves, to begin with through their logarithms. Reducing these equations to the simpler form they take in the theory of Abelian functions that starts from the integrals, however, involves no small formal difficulties. So we will confine ourselves to stating only the most important properties of these \Example{63}transcendental functions that we can recognize without calculation.

We know that each of the functions $\sigma(u,\, u',\, u'')_m$ can be expanded in an everywhere convergent \Example{52}power series in the arguments $u$, $u'$, $u''$. These arguments themselves have been expressed by integrals of the first kind, which have the character of integral rational functions at every place of the algebraic configuration $(x,\, y,\, z)$. It follows that the function $\sigma(u,\, u',\, u'')_m$, regarded as depending on $x$, $y$, $z$, likewise cannot become infinite at any place of the algebraic configuration, but must everywhere have the character of an integral rational function. If the variable point $(x,\, y,\, z)$ is made to traverse a closed path, the normal integrals of the first kind in general change by a system of periods $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$; thus $\sigma(u,\, u',\, u'')_m$ becomes:
\[
  \sigma(u+2\widetilde{\omega} \cdots)_m= e^{\eta(u,\, u',\, u'';\, p,\, q)}
  (-1)^{\sum(p\epsilon^m-q\delta^m)} \sigma(u\cdots)_m.
\]
Thus along a \Example{50}period path the transcendental function $\sigma_m$ changes by an \Example{23}exponential factor whose exponent is a linear function of $u$, $u'$, $u''$, i.e., an integral of the first kind. \Pg{104}

These exponential factors neither vanish nor become infinite at any place. So the question ``At which points does the function $\sigma_m$ become zero?'' has a definite meaning. For if any branch of the function vanishes at a place of the configuration, every function element derived from it by \Example{6}analytic continuation must also have the definite value zero at that same place.

We know that every quotient $\dfrac{\sigma_m}{\sigma_0}$ vanishes at three points and becomes infinite at three places independent of the index $m$. Now the quotient $\dfrac{\sigma_m}{\sigma_0}$, since $\sigma_m$ and $\sigma_0$ never become infinite, can vanish only if the numerator vanishes and can become infinite only if the denominator vanishes. So for each index $m$ (including $m = 0$) we know from the outset three points at which $\sigma_m = 0$. We now have to prove that $\sigma_m$ vanishes only at these three places.

If we regard this function as depending on $x$, $y$, $z$, the logarithmic differential of $\sigma_m$ can be expressed as follows:
\[
d(\log\sigma_m) =
\frac{\partial\log\sigma_m}{\partial u}\, dU  +
\frac{\partial\log\sigma_m}{\partial u'}\, dU'  +
\frac{\partial\log\sigma_m}{\partial u''}\, dU''.
\]
Here the derivatives are to be formed as though $u$, $u'$, $u''$ were independent quantities, but their restricted values are then to be substituted. If it can now be proved that the three quantities
\[
\frac{\partial\log\sigma_m}{\partial u}, \quad
\frac{\partial\log\sigma_m}{\partial u'}, \quad
\frac{\partial\log\sigma_m}{\partial u''}
\]
become infinite only at the three known points belonging to the index $m$, then, since $dU,\, dU',\, dU''$ are differentials of functions that never become infinite, it follows that $\log(\sigma_m)$ too becomes infinite only at the three known places. We now form in the same way:
\[
d\left(\frac{\partial\log\sigma_m}{\partial u}\right) =
\frac{\partial^2\log\sigma_m}{\partial u^2}\, dU  +
\frac{\partial^2\log\sigma_m}{\partial u\partial u'}\, dU'  +
\frac{\partial^2\log\sigma_m}{\partial u\partial u''}\, dU''.
\]
Here the three expressions multiplied by $dU,\, dU',\, dU''$ are periodic functions of the arguments if we regard $u$, $u'$, $u''$ as unrestricted variables. For $\log(\sigma_m)$ is a function of $u$, $u'$, $u''$ that changes by the addition of a linear function $2\widetilde{\eta}u + 2\widetilde{\eta}'u' + 2\widetilde{\eta}'' u'' \,+ $ const. when the arguments are increased by a system of periods. The first derivatives $\dfrac{\partial\log\sigma_m}{\partial u}$ etc.\ therefore change only by the constants $2\widetilde{\eta},\, 2\widetilde{\eta}',\, 2\widetilde{\eta}''$, while the second derivatives, $\dfrac{\partial^2\log\sigma_m}{\partial u^2}$ etc., remain unchanged. Moreover, these second derivatives have the property that the product of each of them with $\sigma^2_m$ is a \Pg{105} function that always remains finite, for each of these products can be expressed as an integral function of $\sigma_m$ and its derivatives. Now the squares of all the $64$ functions $\sigma_m$ have the property that they are multiplied by the same exponential factor when the arguments are increased by a system of periods:
\[
\left\{\sigma ( u + 2\widetilde{\omega} \cdots )_{m}\right\}^2=
e^{2\eta (u \cdots;\, p,\, q)} \left\{ \sigma (u \cdots )_{m}\right\}^2.
\]
Thus these $64$ functions $\sigma^2_m$, like the products
\[
\sigma^2_m \frac{\partial^2 \log \sigma_m}{\partial u^2}, \quad
\sigma^2_m \frac{\partial^2 \log \sigma_m}{\partial u \partial u'}\text{ etc.,}
\]
are, by the definition in \Go{\Here-s-1-2}{§~2} of the first part, theta functions of the second degree with a characteristic whose elements $\mu,\, \nu$ are all zero. But since, as is shown there, there are only $r^\rho$ linearly independent theta functions of the $r$th degree with a given characteristic, a homogeneous linear equation must hold between $\sigma^2_m \dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ and eight squares of theta functions. We choose the eight squares:
\[
\sigma_0^2,\ \sigma_1^2,\ \sigma_2^2 \cdots \sigma_7^2.
\]
There is no linear equation between these eight quantities of the form
\[
A \sigma_0^2 + A_1 \sigma_1^2 + \cdots + A_7 \sigma_7^2 = 0,
\]
as long as the arguments are regarded as unrestricted. For if there were such an equation, then setting the arguments equal to zero would make all terms but the first vanish; consequently $A = 0$ must hold. If we next set the arguments equal to the system of half-periods $\omega^1,\, \omega^{1}{}',\, \omega^{1}{}''$, all terms but the second vanish; consequently $A_1 = 0$ must hold. In this way one sees that all the coefficients $A,\, A_1 \cdots A_7$ must equal zero. It follows that $\sigma^2_m \dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ must be expressible as a linear aggregate:
\[
\sum_{\alpha =0}^7 (A_{\alpha}\sigma_{\alpha}^2);
\]
so that $\dfrac{\partial^2 \log \sigma_m}{\partial u^2}$ must be expressible in the form:
\[
\frac{\partial^2 \log \sigma_m}{\partial u^2} = \sum_{\alpha =0}^7
\left(A_{\alpha}\frac{\sigma_{\alpha}^2}{\sigma_m^2}\right).
\]
The same holds for the other five second derivatives. If we now substitute for the $\sigma$-quotients their expressions in terms of $x$, $y$, $z$ and $x',\, y',\, z'$, each term $A_{\alpha} \dfrac{\sigma_{\alpha}^2}{\sigma_m^2}$ becomes a rational function of \Pg{106} $x$, $y$, $z$ that becomes infinite only at the three known points belonging to the index $m$. It follows that all six second derivatives, considered as functions of $x$, $y$, $z$, become infinite only at those same three points. It follows in turn that the integrals
\[
 \frac{\partial \log \sigma_m}{\partial u}, \quad
 \frac{\partial \log \sigma_m}{\partial u'}, \quad
 \frac{\partial \log \sigma_m}{\partial u''}, \quad
\]
and finally $\log \sigma_m$ itself become infinite only at the three points belonging to the index $m$, so that $\sigma_m$ vanishes only at these three points. It is also clear that $\sigma_m$ can vanish only to first order at these three points; for otherwise the quotient $\dfrac{\sigma_m}{\sigma_n}$ would likewise have to vanish to an order higher than the first.

\Sect{2-19}{§~19}{}{§ 19 [Summary; the factors η]}

The investigation conducted in \Go{\Here-s-2-17}{§~17} has shown the precise meaning of the restriction imposed in \Go{\Here-s-2-5}{§~5}\Sic{87} on the variables $u$, $u'$, $u''$. We saw that when the determinant equation between the quantities $L_{11}$, $L_{12}$ etc.\ holds, the arguments $u$, $u'$, $u''$ are no longer arbitrary, but can be expressed by the three normal integrals, each taken from a definite lower limit $(x',\, y',\, z')$ to a definite upper limit $(x,\, y,\, z)$. The expressions for the $\sigma$-quotients that we have found are thus the values taken by the functions
\[
 \frac{\sigma(u,\, u',\, u'')_m}
      {\sigma(u,\, u',\, u'')_n}
\]
when the arguments $u$, $u'$, $u''$ are replaced by the three integrals
\[
 \int dU, \quad \int dU', \quad \int dU'',
\]
taken between these two limits. We shall take the lower limit $(x',\, y',$ $z')$ to be fixed; we can then denote the three integrals by $U(x,\, y,\, z)$, $U'(x,\, y,\, z)$, $U''(x,\, y,\, z)$ or more briefly by $U$, $U'$, $U''$. We can then summarize the results of the preceding investigations as follows:

If the integrals $U$, $U'$, $U''$ are substituted for the arguments $u$, $u'$, $u''$ of the $\sigma$-functions, each of the $64$ $\sigma$-functions becomes a transcendental function of $x$, $y$, $z$ that vanishes at three places of the configuration, and does so to first order. For the even functions $\sigma_m$, these three places depend algebraically on the lower limit of the integrals. More precisely, for the function $\sigma_0$ they are defined as the common zeros of the seven functions $\Omega_{\kappa}$, and for $\sigma_{\kappa\lambda\mu}$ as those zeros of the function $\Omega_{\kappa, \lambda\mu}$ that are not \Pg{107} double points and do not satisfy the equation $F_{\kappa} = 0$. For the odd functions $\sigma_m$, by contrast, they are given directly: for these functions one of the three zeros always coincides with the lower limit $(x',\, y',\, z')$; the other two are the pair of points $m$, independent of $(x',\, y',\, z')$, at which $H_m$ vanishes.

The quotient of two $\sigma$-functions
\[
\frac{\sigma (U,\, U',\, U'')_m}{\sigma (U,\, U',\, U'')_n}
\]
is an algebraic function that can be expressed in the form
\[
\eta_{mn}R(x,\, y,\, z),\]
where $R(x,\, y,\, z)$ denotes a rational function. The quantities $\eta$ are square roots of rational functions. There is a certain freedom in the definition of these quantities: each of them can be multiplied by a rational function without changing the essential theorems about them. We can therefore, if we wish, put
\[
\eta_0 =1, \quad
\eta_{\kappa \lambda}=\eta_{\kappa} \eta_{\lambda}, \quad
\eta_{\kappa \lambda \mu}=\eta_{\kappa} \eta_{\lambda} \eta_{\mu};
\]
finally, the product of all seven quantities $\eta_{\kappa}$ is also a rational function. We can therefore put
\begin{align*}
&\eta_{\kappa} = \frac{\sqrt{\smash[b]{H_{\kappa1}\Sic{88}}}}{\sqrt{\smash[b]{H_1}}}\quad (\kappa = 2,\, 3 \cdots 7),\\
&\eta_1= \eta_2 \eta_3 \eta_4 \eta_5 \eta_6 \eta_7,
\end{align*}
which now determines all the quantities $\eta$.

If $m$ is an odd index, two of the zeros of the function $\sigma (U,\, U',\, U'')_m$ are independent of the lower limit. If one therefore changes the lower limit and lets $\overline{U}$, $\overline{U}'$, $\overline{U}''$ denote the normal integrals taken from a new arbitrary place $x''$, $y''$, $z''$ to $x$, $y$, $z$, it is evident that the quotient
\[
\frac{\sigma (U,\, U',\, U'')_m}
{\sigma (\overline{U}, \overline{U}', \overline{U}'')_m}
\]
vanishes only at the place $x'$, $y'$, $z'$ and becomes infinite only at the place $x''$, $y''$, $z''$, in both cases to first order. In fact, this function changes only by a constant factor if we replace the index $m$ by another odd index $n$. This follows directly from the equation $\dfrac{\sigma_m} {\sigma_n} = c\, \dfrac{\sqrt{\smash[b]{H_m}}} {\sqrt{\smash[b]{H_n}}}$.

\Sect{2-20}{§~20}{}{§ 20 [Products of σ-quotients as algebraic functions]}

The following theorem now leads to a representation of the general $\sigma$-functions.

Let \Pg{108}
\[
  U  = \Int{a,\, b,\, c}{x,\, y,\, z} dU, \quad
  U' = \Int{a,\, b,\, c}{x,\, y,\, z} dU', \quad
  U''= \Int{a,\, b,\, c}{x,\, y,\, z} dU''
\]
be the three normal integrals of the first kind, taken from a fixed lower limit $(a,\, b,$ $c)$ to the arbitrary point $(x,\, y,\, z)$; further, let
\begin{gather*}
v_0,\, v_0',\,  v_0''; \quad
v_1,\, v_1',\,  v_1''\cdots v_{r-1},\,  v'_{r-1},\, v''_{r-1}, \\
w_0,\, w_0',\,  w_0''; \quad
w_1,\, w_1',\,  w_1''\cdots w_{r-1},\,  w'_{r-1},\, w''_{r-1}
\end{gather*}
be $2 r$ systems of three constants each that satisfy the three conditions
\[
\sum_{\alpha =0}^{r-1}(v_{\alpha}-w_{\alpha}) =0, \quad
\sum_{\alpha =0}^{r-1}(v'_{\alpha}-w'_{\alpha}) =0, \quad
\sum_{\alpha =0}^{r-1}(v''_{\alpha}-w''_{\alpha}) =0
\]
but are otherwise arbitrary; finally, let
\[
k_0,\,  k_1,\, k_2 \cdots k_{r-1}; \quad l_0,\,  l_1, \cdots l_{r-1}
\]
be $2r$ arbitrary indices, and let $m$ be the index obtained by composing them all. Then the product
\[
Q = \prod_{\alpha=0}^{r-1} \left\{
\frac{\sigma (U+v_{\alpha}\cdots)_{k\alpha}}
     {\sigma (U+w_{\alpha}\cdots)_{l\alpha}}
\right\}
\]
can be represented by an algebraic function of $x$, $y$, $z$ that becomes rational on multiplication by the factor $\eta_m$.

We prove this theorem step by step using the addition theorem: first for the case in which the product consists of a single quotient, then for the case $r = 2$. The general result then follows from this.

In the addition theorem contained in equation~\FR{23-39}{(39)} of the first part, we set the index $m=0$. We then obtain:
\FA{108-51}\begin{gather*}
\tag{51}
c_0 \, \Theta (2v\cdots)_{kl}
\, \Theta (u+w \cdots)_{k}\, \Theta (u-w\cdots)_{l} \\
= \sum_{\alpha =0}^{7} \left[± \, \Theta (v+w\cdots)_{kl\alpha} \, \Theta (v-w\cdots)_{\alpha}
\, \Theta (u+v\cdots)_{k\alpha} \, \Theta (u-v\cdots)_{l\alpha} \right].
\end{gather*}
Here we further assume that the two indices $k$, $l$ are such that their composition $kl$ is even. We then set $v$, $v'$, $v''$ equal to zero and express the theta functions in terms of the $\sigma$. The theorem then takes the following form:
\[
\sigma(u+w\cdots)_{k}\, \sigma(u-w\cdots)_{l} =
 \sum_{\alpha =0}^{7} [A_{\alpha}\sigma(u \cdots)_{k\alpha}\,
 \sigma(u\cdots)_{l\alpha}],
\]
where $A_0,\, A_1\cdots A_7$ denote factors independent of $u$, $u'$, $u''$. We now set $u = U$, $u'=U'$, $u'' = U''$ and divide the equation by $\{\sigma(U \cdots)_{0}\}^2$. Then each term of the expression on \Pg{109} the right-hand side becomes a function affected with the factor $\eta_{kl}$; hence the quotient
\[
  \frac{\sigma(U+w\cdots)_k\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
is represented in the form
\[
  \eta_{kl}R(x,\, y,\, z),
\]
where $R(x,\, y,\, z)$ denotes a rational function. This rests on the assumption that the index $kl$ is even, since otherwise $c_{kl}$ vanishes, making the equation vacuous.

Now let $k,m$ be two arbitrary indices. In any case a third index, $l$, can be chosen so that both $kl$ and $ml$ are even. If $km$ is even, we need only put $l=k$; then $kl=0$, $ml=km\Sic{89}$, so both indices are even, as required. But if $km$ is odd, hence of either the form $\kappa$ or the form $\kappa\lambda$, we put $l=\lambda\alpha\beta k$ ($\kappa$, $\lambda$, $\alpha$, $\beta$ are to denote any four distinct members of the seven primitive indices). In the first case we then have
\[
  kl=\lambda\alpha\beta, \quad ml=\kappa\lambda\alpha\beta;
\]
in the second,
\[
  kl=\lambda\alpha\beta, \quad ml=\kappa\alpha\beta;
\]
hence $kl$ and $ml$ are even in both cases. It has now been proved that
\[
  \frac{\sigma(U+w\cdots)_k\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
can be expressed by a function affected with the factor $\eta_{kl}$, and that
\[
  \frac{\sigma(U+w\cdots)_m\, \sigma(U-w\cdots)_l}{\{\sigma(U\cdots)_0\}^2}
\]
can be expressed by a function affected with the factor $\eta_{ml}$, both being algebraic functions of $x,\, y,\, z$. The quotient of the two quantities
\[
  \frac{\sigma(U+w\cdots)_k}{\sigma(U+w\cdots)_m}
\]
is thus a function of $x,\, y,\, z$ that becomes rational on multiplication by the factor $\eta_{km}$; the indices $k,\, m$ are subject to no restriction here. This proves the stated theorem for the case in which the product reduces to a single factor.

We now increase the variables $u$ by the quantities $v$ in equation~\FR{108-51}{(51)} and put $v+w=v_1,v-w=v_2$. We then obtain:
\begin{gather*}
  c_0\, \Theta (v_1+v_2\cdots)_{kl} \, \Theta (u+v_1\cdots)_k
  \, \Theta (u+v_2\cdots)_l\\
  =\sum_{\alpha=0}^7[±\, \Theta (v_1\cdots)_{kl\alpha}
  \, \Theta (v_2\cdots)_\alpha \, \Theta (u+v_1+v_2\cdots)_{k\alpha}
  \, \Theta (u\cdots)_{l\alpha}].
\end{gather*}
\Pg{110} Here we again substitute the integrals $U$, $U'$, $U''$ for the arguments $u$, $u'$, $u''$ and replace the $\Theta $ by the $\sigma$ affected with constants. We then obtain an equation of the following form:
\[
  \sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l= \sum_{\alpha=0}^7
  [B_\alpha\sigma(U+v_1+v_2\cdots)_{k\alpha}\, \sigma(U\cdots)_{l\alpha}].
\]
Here $B_0,\, B_1\cdots B_7$ denote factors independent of $x,\, y,\, z$. If we divide this equation by
\[
  \sigma(U+v_1+v_2\cdots)_0\, \sigma(U\cdots)_0,
\]
then, as has already been proved, the quotient
\[
  \frac{\sigma(U+v_1+v_2\cdots)_{k\alpha}}{\sigma(U+v_1+v_2\cdots)_0}
\]
is an algebraic function affected with the factor $\eta_{k\alpha}$, and the quotient
\[
  \frac{\sigma(U\cdots)_{l\alpha}}{\sigma(U\cdots)_0}
\]
is an algebraic function affected with the factor $\eta_{l\alpha}$. Thus the product of the two quotients is an algebraic function of $x,\, y,\, z$ affected with the factor $\eta_{kl}$. This holds for every term, and hence for the sum; we therefore have
\[
  \frac{\sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l}{
  \sigma(U+v_1+v_2\cdots)_0\, \sigma(U\cdots)_0}= \eta_{kl}R(x,\, y,\, z).
\]
We form the following quotient in the same way:
\[
  \frac{\sigma(U+w_1\cdots)_m\, \sigma(U+w_2\cdots)_n}{
  \sigma(U+w_1+w_2\cdots)_0\, \sigma(U\cdots)_0}.
\]
This must be expressible by an algebraic function of $x,\, y,\, z$ affected with the factor $\eta_{mn}$. If we now assume that the four systems of three constants each
\[
  v_1,\, v_1',\, v_1''; \quad
  v_2,\, v_2',\, v_2''; \quad
  w_1,\, w_1',\, w_1''; \quad
  w_2,\, w_2',\, w_2''
\]
satisfy the three relations
\begin{align*}
  v_1+v_2&=w_1+w_2,\\
  v_1'+v_2'&=w_1'+w_2',\\
  v_1''+v_2''&=w_1''+w_2'',
\end{align*}
the denominators of the two quotients become equal; we therefore obtain:
\[
  \frac{\sigma(U+v_1\cdots)_k\, \sigma(U+v_2\cdots)_l}{
  \sigma(U+w_1\cdots)_m\, \sigma(U+w_2\cdots)_n}= \eta_{klmn}R(x,\, y,\, z).
\]
This proves the theorem stated at the outset for $r=2$.

To arrive now at the proof of the general theorem, we assume it has been proved for the case in which the product consists of $r-1$ factors. We separate one factor from the numerator of $Q$ and two from the denominator: \Pg{111}
\[
  Q=\frac{\sigma(U+v_0\cdots)_{k_0}
    \prod\limits_{\alpha=1}^{r-1}
    \left\{ \sigma(U+v_\alpha\cdots)_{k\alpha} \right\}
	}{
    \sigma(U+w_0\cdots)_{l_0}\sigma(U+w_1\cdots)_{l_1}
    \prod\limits_{\alpha=2}^{r-1}
    \left\{ \sigma(U+w_\alpha\cdots)_{l\alpha} \right\}
	}.
\]
Thus by introducing into the numerator and denominator a factor
\[
  \sigma(U+w_0+w_1-v_0\cdots)_0,
\]
we can decompose the expression $Q$ into the two factors:
\begin{align*}
  Q_1&=\frac{\sigma(U+v_0\cdots)_{k_0}\, \sigma(U+w_0+w_1-v_0\cdots)_0}{
    \sigma(U+w_0\cdots)_{l_0}\, \sigma(U+w_1\cdots)_{l_1}},\\
  Q_2&=\frac{\sigma(U+v_1\cdots)_{k_1}}{\sigma(U+w_0+w_1-v_0\cdots)_0}
    \prod_{\alpha=2}^{r-1}
    \left\{\frac{\sigma(U+v_\alpha\cdots)_{k\alpha}}{
    \sigma(U+w_\alpha\cdots)_{l\alpha}}\right\}\Sic{90}.
\end{align*}
If we now put
\[
  k_0l_0l_1=m_1; \quad k_1k_2\cdots k_{r-1}l_2l_3\cdots l_{r-1}=m_2,
\]
we see first that the three assumptions of the theorem are satisfied for the first expression $Q_1$; and since we have proved the theorem for $r=2$, $Q_1$ is an algebraic function of $x$, $y$, $z$ affected with the factor $\eta_{m_1}$. But the assumptions are also satisfied for the second factor; for since we have assumed
\[
  \sum_{\alpha=0}^{r-1}(v_\alpha-w_\alpha)=0,
\]
we have
\[
  v_1-w_0-w_1+v_0+\sum_{\alpha=2}^{r-1}(v_\alpha-w_\alpha)=0.
\]
If, then, we assume the theorem for products of $r-1$ factors to have been proved, it follows that $Q_2$ is an algebraic function affected with the factor $\eta_{m_2}$. Now $m_1m_2=m$; so $\eta_{m_1}\eta_{m_2}$ is a function of $(x,\, y,\, z)$ affected with $\eta_m$. From this we see that the product $Q$ becomes a rational function of $x$, $y$, $z$ on multiplication by the factor $\eta_m$. Thus if the theorem holds for products of $r-1$ factors, it also holds for products of $r$ factors. Since it has now been proved for $r=1$ and $r=2$, it holds in general.

\Sect{2-21}{§~21}{}{§ 21 [The Abelian functions]}

We now turn to the definition of Abelian functions of three independent variables $u$, $u'$, $u''$. If in the function
\[
  \sigma(u,\, u',\, u'')_k
\]
we increase the arguments by a system of periods $2\widetilde{\omega}$, $2\widetilde{\omega}'$, $2\widetilde{\omega}''$, it changes by the factor:
\[
  (-1)^{\sum(p\epsilon^k-q\delta^k)} e^{\eta(u,\, u',\, u'';pq)}.
\]
\Pg{112} Thus the quotient
\[
 \frac{\sigma(u,\, u',\, u'')_k}{\sigma(u,\, u',\, u'')_l}
\]
can change only in sign; specifically,
\[
 \frac{\sigma(u + 2\widetilde{\omega} \cdots)_k}
      {\sigma(u + 2\widetilde{\omega} \cdots)_l}
 = (-1)^{\sum \left[ p(\epsilon^k - \epsilon^l)
                    - q(\delta^k - \delta^l)  \right]}
   \frac{\sigma(u \cdots)_k}{\sigma (u \cdots)_l}.
\]
If we now form a product of arbitrarily many $\sigma$-quotients and set up for each factor the equation
\begin{gather*}
 \frac{\sigma(u + 2\widetilde{\omega} \cdots)_{k\alpha}}
      {\sigma(u + 2\widetilde{\omega} \cdots)_{l\alpha}}
 = (-1)^{\sum \left[ p(\epsilon^{k\alpha} - \epsilon^{l\alpha})
                    - q(\delta^{k\alpha} - \delta^{l\alpha})
               \right]}
   \frac{\sigma(u \cdots)_{k\alpha}}{\sigma(u \cdots)_{l\alpha}}   \\
 (\alpha = 0, \quad 1 \cdots r-1),
\end{gather*}
then, if we denote by $m$ the index obtained by composing all the indices $k_{\alpha}$, $l_{\alpha}$, the $r$ sums
\[
 \sum \left[ p(\epsilon^{k\alpha} - \epsilon^{l\alpha})
           - q(\delta^{k\alpha} - \delta^{l\alpha})      \right]
\]
combine into a single sum:
\[
 \sum \left[ p\epsilon^m - q\delta^m \right];
\]
so that, if we denote the product
\[
 \prod_{\alpha=0}^{r-1} \left\{\frac{\sigma_{k\alpha}}
                                     {\sigma_{l\alpha}} \right\}
\]
by $Q(u,\, u',\, u'')$, we have:
\[
 Q(u + 2\widetilde{\omega},\
   u' + 2\widetilde{\omega}',\
   u'' + 2\widetilde{\omega}'')
= (-1)^{\sum \left[ p\epsilon^m - q\delta^m \right]}
 Q(u,\, u',\, u'').
\]
The same equations hold if we take $Q(u,\, u',\, u'')$ to denote the more general function
\[
 \prod_{\alpha=0}^{r-1}
 \left\{ \frac{\sigma(u + v_{\alpha} \cdots)_{k\alpha}}
              {\sigma(u + w_{\alpha} \cdots)_{l\alpha}}
 \right\},
\]
provided only that the constants $v$ and $w$ satisfy the equations:
\begin{align*}
 \sum_{\alpha=0}^{r-1} (v_{\alpha}   &- w_{\alpha} ) = 0,   \\
 \sum_{\alpha=0}^{r-1} (v_{\alpha}'  &- w_{\alpha}'\Sic{91} ) = 0,   \\
 \sum_{\alpha=0}^{r-1}\Sic{92} (v_{\alpha}'' &- w_{\alpha}'' ) = 0.
\end{align*}
This is just as easy to prove.

Suppose now that the $2r$ indices $k_{\alpha}$, $l_{\alpha}$ are chosen so that their composition gives the index zero; then the six quantities $\epsilon^m$ and $\delta^m$ are all zero. It follows that under this assumption the function $Q$ is periodic. \Pg{113}

We call every periodic function formed in this way, and every function formed rationally from such quotients, an Abelian function of the arguments.

This definition immediately yields the following theorem:

If $\phi (u,\, u',\, u'')$ is an arbitrary Abelian function and $w,\, w',\, w''$ are three arbitrary constants, then $\phi (u+w,\, u'+w',\, u''+w'')$ is likewise an Abelian function.

The theorem proved in the preceding section now leads directly to the algebraic representation of the Abelian functions in terms of a number of systems of quantities $(x_0,\, y_0,\, z_0)$, $(x_1,\, y_1,\, z_1)$, etc., satisfying the equation $L = 0$. For we can conclude the following from this theorem:

If in the expression for any Abelian function $\phi (u,\, u',\, u'')$ we substitute for the arguments the integrals of the first kind $\int dU$, $\int dU'$, $\int dU''$, taken from a lower limit $(a,\, b,\, c)$ regarded as fixed to an arbitrary upper limit $(x,\, y,\, z)$, the Abelian function becomes a rational function of $(x,\, y,\, z)$.

If we now substitute for each argument not a single integral, but a sum of integrals all arising from the same differential function:
\begin{align*}
 u   &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU \right), \displaybreak[1]  \\
 u'  &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU' \right), \displaybreak[1]  \\
 u'' &= \sum_{\alpha} \quad
        \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
            {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU'' \right),
\end{align*}
the Abelian function becomes a rational function of all the upper limits $(x_{\alpha},$ $y_{\alpha},\, z_{\alpha})$. For if from the sums just written we separate those integrals whose upper limit is the point $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$, we obtain:
\begin{align*}
 u &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU \right) + w, \displaybreak[1] \\[1pt]
 u' &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU' \right) + w', \displaybreak[1] \\[1pt]
\Pg{114}
 u'' &= \quad \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})} {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
              \left( dU'' \right) + w''.
\end{align*}

If we now take only $x_{\alpha}$, $y_{\alpha}$, $z_{\alpha}$ to be variable and the other systems of values to be constant, then $w$, $w'$, $w''$ are also three constant quantities, and $\phi(\overline{u}+w$, $\overline{u}'+w'$, $\overline{u}''+w'')$ is in any case an Abelian function of $\overline{u},\, \overline{u}',\, \overline{u}''$. If here, for $\overline{u}$, $\overline{u}'$, $\overline{u}''$, we substitute the integrals taken from $(a_{\alpha}, b_{\alpha}, c_{\alpha})$ to $(x_{\alpha}, y_{\alpha}, z_{\alpha})$, then by the stated theorem $\phi(\overline{u} + w \cdots)$ becomes a rational function of $(x_{\alpha}, y_{\alpha}, z_{\alpha})$. But then $\overline{u} + w = u$, $\overline{u}' + w' =u'$, $\overline{u}'' + w'' = u''$; consequently we see that on substituting the sums of integrals for the arguments, the Abelian function $\phi(u,\, u',\, u'')$ becomes a rational function of $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$.

We can now write the formulas for the representation of the arguments in the following way:
\begin{align*}
 u &= \sum_{\alpha} \left\{ U(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                            U(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'} \right\},   \\
 u' &= \sum_{\alpha} \left\{ U'(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                           U'(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'} \right\},   \\
 u'' &= \sum_{\alpha} \left\{ U''(x_{\alpha}, y_{\alpha}, z_{\alpha}) -
                           U''(a_{\alpha}, b_{\alpha}, c_{\alpha})
                   \vphantom{{x'}'}  \right\},
\end{align*}
if by $U(x,\, y,\, z)$, $U'(x,\, y,\, z)$, $U''(x,\, y,\, z)$ we mean the three integrals:
\[
 \int \frac{H \Delta}{2kg R},\qquad
 \int \frac{\overline{H} \Delta}{2kg R},\qquad
 \int \frac{\overline{\overline{H}} \Delta}{2kg R}.
\]
From this it follows, if we take into account the full \Example{68}multivaluedness of the integrals, that the arguments $u$, $u'$, $u''$ change only by a system of periods if two of the systems of values $(x_{\alpha}, y_{\alpha}, z_{\alpha})$ are interchanged. Hence the Abelian functions remain entirely unchanged if the systems of values $(x_{\alpha}, y_{\alpha}, z_{\alpha})$ are interchanged arbitrarily. The result is the following theorem:

If for the arguments $u$, $u'$, $u''$ of any Abelian function $\phi(u,\, u',\, u'')$ one substitutes the sums of integrals
\[
 u = \sum \biggl\{ \quad
       \Int{(a_{\alpha}, b_{\alpha}, c_{\alpha})}
           {(x_{\alpha}, y_{\alpha}, z_{\alpha})}
               \left( dU \right) \biggr\}
   = \sum \biggl\{ U(x_{\alpha}, y_{\alpha}, z_{\alpha})
                 - U(a_{\alpha}, b_{\alpha}, c_{\alpha})
          \biggr\}  \text{ etc.},
\]
the Abelian function becomes a rational and symmetric function of all the systems of values $(x_{\alpha},\, y_{\alpha},\, z_{\alpha})$. Thus the Abelian functions are now not only defined in general, but the basis has also been provided for their representation by symmetric functions of a number of systems of values satisfying the equation $L = 0$.

\Sect{2-22}{\Pg{115}§~22}{}{§ 22 [The general σ-functions in terms of root functions]}

It is clear that the representation of the Abelian functions must vary with the number of integrals used to represent the arguments and the choice of their lower limits. The arguments retain their full variability if we express them as sums of three integrals each, with arbitrarily chosen but fixed lower limits. If we allow one of the lower limits, or both, to vary arbitrarily as well, even two integrals would suffice. The method we will use below to represent the $\sigma$-functions applies under all these particular assumptions. We make the assumption that leads to the representation of the $\sigma$-quotients in Weber's form, because with this assumption we meet no algebraic difficulties of any kind. Let
\begin{gather*}
(x_0,\, y_0,\, z_0), \quad (x_1,\, y_1,\, z_1), \quad
  (x_2,\, y_2,\, z_2), \quad (x_3,\, y_3,\, z_3);   \\
(a_0,\, b_0,\, c_0), \quad (a_1,\, b_1,\, c_1), \quad
  (a_2,\, b_2,\, c_2), \quad (a_3,\, b_3,\, c_3)
\end{gather*}
be eight systems of values satisfying the equation $L = 0$; we take the upper four as variable and the others as fixed points of the configuration. We then set
\FA{115-52}\[
\tag{52}
\left\{
\begin{aligned}
 u   =& \sum_{h=0}^3 \left\{ U(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U(a_h,\,  b_h,\,  c_h) \right\},   \\
 u'  =& \sum_{h=0}^3 \left\{ U'(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U'(a_h,\,  b_h,\,  c_h) \right\},   \\
 u'' =& \sum_{h=0}^3 \left\{ U''(x_h,\,  y_h,\,  z_h) \vphantom{\sum}
                        - U''(a_h,\,  b_h,\,  c_h) \right\}.
\end{aligned}
\right..
\]
It would be permissible -- though we make no use of it -- to take one of the four systems of values $(x_h,\, y_h,\, z_h)$ as constant without restricting the variability of the arguments. We are free to choose the four lower limits. We restrict that choice by requiring that there be a homogeneous function of the third order $\mathsf{H}$ that vanishes at these four points and also at all the double points. This function must have the form
\FA{115-53}\[
\tag{53}
 \mathsf{H} = A H + B \overline{H} + C \overline{\overline{H}}\Sic{95};
\]
so if we take the other equation $M = 0$ as our basis, we are taking as the lower limits of the integrals the four points of intersection of the curve $M = 0$ with a given straight line $\mathsf{H} = 0$.

For brevity we now put:
\[
 U(x_h,\, y_h,\, z_h) = U_h; \quad
 U(a_h,\, b_h,\, c_h) = V_h  \quad
 (h = 0,\, 1,\, 2,\, 3);
\]
\Pg{116} likewise
\begin{gather*}
  U'(x_h,\, y_h,\, z_h) = U_h', \ \quad
  U'(a_h,\, b_h,\, c_h) = V_h',   \\
  U''(x_h,\, y_h,\, z_h\Sic{96}) = U_h'', \quad
  U''(a_h,\, b_h,\, c_h) = V_h''.
\end{gather*}

In all the integrals the same fixed point is taken as lower limit. Then:
\FA{116-54}\[
\tag{54}
 u = \sum_{h=0}^3 (U_h - V_h), \quad
 u' = \sum_h (U_h' - V_h'), \quad
 u'' = \sum_h (U_h'' - V_h'').
\]
We suppose these expressions substituted into any one of the $64$ functions $\sigma(u,\, u',\, u'')_m$. If we take the last three systems of values $(x_h,\, y_h,\, z_h)$ to be constant, $\sigma(u,\, u',\, u'')_m$ is a function of $(x_0,\, y_0,\, z_0)$ alone, and can be represented as
\[
 \sigma(u,\, u',\, u'')_m = \sigma(U_0+w,\, U_0'+w',\, U_0''+w'')_m,
\]
where
\[
 U_0 = U(x_0,\, y_0,\, z_0), \quad
 U_0' = U'(x_0,\, y_0,\, z_0), \quad
 U_0'' = U''(x_0,\, y_0,\, z_0),
\]
and $w$, $w'$, $w''$ denote three constants defined by the equations:
\begin{gather*}
 U_1 + U_2 + U_3 - (V_0 + V_1 + V_2 + V_3) = w,   \\
 U_1' + U_2' + U_3' - (V_0' + V_1' + V_2' + V_3') = w',   \\
 U_1'' + U_2'' + U_3'' - (V_0'' + V_1'' + V_2'' + V_3'') = w''.
\end{gather*}

Now let $n$ denote any one of the $28$ odd indices, and let us form the quotient:
\FA{116-55}\[
\tag{55}
 Q = \frac{\sigma(U_0 + w \cdots)_m   \, \sigma(U_0 - U_1 \cdots)_n \,
            \sigma(U_0 - U_2 \cdots)_n \, \sigma(U_0 - U_3 \cdots)_n}
          {\sigma(U_0 - V_0 \cdots)_n \, \sigma(U_0 - V_1 \cdots)_n \,
            \sigma(U_0 - V_2 \cdots)_n \, \sigma(U_0 - V_3 \cdots)_n}.
\]
Since the equations
\[
 w - U_1 - U_2 - U_3 + V_0 + V_1 + V_2 + V_3 = 0 \text{, etc.}
\]
are satisfied, by the theorem proved in \Go{\Here-s-2-20}{§~20} this quotient must be representable by an algebraic function of $(x_0,\, y_0,\, z_0)$ that becomes rational on multiplication by the factor $\eta_{mn}^0$. (By $\eta_{mn}^0$ we mean the same function of $(x_0,\, y_0,\, z_0)$ as $\eta_{mn}$ is of $(x,\, y,\, z)$.)

We shall write $(x,\, y,\, z)$ in place of the variable system of values $(x_0,\, y_0,\, z_0)$, and correspondingly $U$, $U'$, $U''$ for $U_0$, $U_0'$, $U_0''$. Let us now examine at which places the quotient $Q$ vanishes and becomes infinite. Apart from the factor $\sigma(U + w \cdots)_m$, which nowhere becomes infinite, all the quantities occurring in the expression $Q$ are special $\sigma$-functions of the kind considered earlier. They vanish at the pair of points $(n)$, and each vanishes at just one other place: namely, $\sigma(U - U_1 \cdots)_n$ at the point $(x_1,\, y_1,\, z_1)$, $\sigma(U - U_2 \cdots)_n$ at the point $(x_2,\, y_2,\, z_2)$, $\sigma(U - V_0 \cdots)_n$ at the point $(a_0,\, b_0,\, c_0)$, etc. Thus the denominator of $Q$ vanishes to first order at the four zeros of the function $\mathsf{H}$ \Pg{117} distinct from the double points, and to fourth order at the pair of points $(n)$; the numerator vanishes to third order at the pair of points $(n)$ and to first order at the three points $(x_h,\, y_h,\, z_h)$ $(h=1,\, 2,\, 3)$. The quotient is an algebraic function that everywhere has the character of a rational function; hence the number of its zeros must equal the number of places at which it becomes infinite. It follows that the function $\sigma(u,\, u',\, u'')_m$, regarded as depending on one of the systems of values $(x_h,\, y_h,\, z_h)$, vanishes at three points.

Accordingly, the quotient $Q$, as a function of $(x,\, y,\, z)$, is defined by the following conditions:

First.\quad On multiplication by the factor $\eta_{mn}$, $Q$ becomes a rational function of $(x,\, y,\, z)$.

Second.\quad $Q$ becomes infinite only at six points, and there to first order: the four points, distinct from the double points, at which $\mathsf{H}=0$, and the pair of points $(n)$.

Third.\quad $Q$ vanishes at the three arbitrarily given places $(x_h,\, y_h,\, z_h)$ $(h=1,\,2,\,3)$.

These conditions determine the function $Q$ up to a factor independent of $(x,\, y,\, z)$. This is proved as follows:

Suppose the conditions we have set up do not yet determine the function $Q$; no matter how the points $(x_h,\, y_h,\, z_h)$ are chosen, there would then have to be two functions $Q$ and $Q'$ satisfying the conditions and having a nonconstant ratio. We first determine one such function $Q$. It vanishes at six places, so besides the places $(x_h,\, y_h,\, z_h)$ it vanishes at three further places $(x_h',\, y_h',\, z_h')$ $(h=1,\,2,\,3)$. If we now substitute these three new places for the points $(x_h,\, y_h,\, z_h)$ in the given conditions, then $Q$ itself is, to begin with, a function of the required kind. But there would also have to be a second function $Q'$ that satisfies the conditions and whose ratio to $Q$ is not constant. The quotient $\dfrac{Q'}{Q}$ would then be a rational function that becomes infinite only at the three arbitrarily chosen places, and there to first order. But no such function exists.

We now solve the problem of representing the function $Q$ by setting up four particular functions
\[
  P_m, \quad Q_m, \quad R_m, \quad S_m
\]
among which there is no linear equation and which meet the first two conditions. This is very easy if we use the notion of \Example{71}root functions that Mr. Weber introduced into the theory. Here we take not $x,\, y,\, z$ but $H,\overline{H},\overline{\overline{H}}$ as the original variables. \Pg{118}

Let $r$ be a given positive integer. We can then decompose the index $m$ in various ways into a product of $r$ odd indices:
\[
  m=abc\cdots e, \quad m=a'b'c'\cdots e' \text{ etc.}
\]
Corresponding to these decompositions one can form the products:
\[
  P=\sqrt{\smash[b]{H_a}}\sqrt{\smash[b]{H_b}}\sqrt{\smash[b]{H_c}}\cdots \sqrt{\smash[b]{H_e}}, \quad
  P'=\sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}}\cdots \sqrt{\smash[b]{H_{e'}}}, \text{ etc.}
\]
Mr. Weber calls each of these products and every linear aggregate $cP+c'P'+$ etc.\ of them a root function of the $r$th order with index $m$.

For $r=1$ there are root functions only if the index $m$ is odd, and even then the only quantity is $\sqrt{\smash[b]{H_m}}$ itself or $c\, \sqrt{\smash[b]{H_m}}$. For $r=2$, if $m=0$, the root functions are identical with the expressions formed linearly from $H$, $\overline{H}$, $\overline{\overline{H}}$; thus for $m=0,\,r=2$ there are three linearly independent root functions. If, on the other hand, $r=2$ and $m$ is different from $0$, we know from \Go{\Here-s-2-9}{§~9} that six products
\[
  \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}, \quad
  \sqrt{\smash[b]{H_{a'}}}\sqrt{\smash[b]{H_{b'}}} \text{ etc.}
\]
can be formed with the property that $ab=a'b'$ etc.\ $=m$, but that any three of them satisfy a linear equation. The number of linearly independent root functions of the second order with index $m$ is therefore equal to 3 if $m=0$, $=2$ if $m$ is different from $0$.

The following general theorems hold for root functions:

I. \quad The quotient of two root functions of the same order, one with index $m$ and the other with index $n$, is an algebraic function affected with the factor $\eta_{mn}$, and hence a rational function if $m=n$.

This is immediately clear, since the quotient of any term of the numerator by any term of the denominator is a function affected with the factor $\eta_{mn}$. Further, if we divide a root function of the $r$th order by one of its terms,
\[
  \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}\cdots \sqrt{\smash[b]{H_e}},
\]
the denominator vanishes at exactly $2r$ points, namely the points of contact of the $r$ double tangents $H_a=0, H_b=0\cdots H_e=0$; since the quotient is a rational function, the numerator too must vanish at just as many points. So we have the following theorem:

II. \quad Every root function of the $r$th order vanishes at $2r$ points.

From this in turn it follows, for $r>2$, that:

III. \quad The number of linearly independent root functions of the $r$th order with index $m$ is no greater than $2r-2$. Or: any $2r-1$ functions of this kind satisfy a homogeneous linear equation. \Pg{119}

For if there really are $2r-2$ linearly independent functions of this kind, one can determine a root function of the $r$th order with index $m$ that vanishes at $2r-3$ arbitrarily chosen points $p_1,\, p_2,\cdots p_{2r-3}$. It then vanishes at just three other points $p_{2r-2}$, $p_{2r-1}$, $p_{2r}$. We call this function $W$ and form a second function $W'$ of the same kind that vanishes at the $2r-3$ places $p_{2r}$, $p_{2r-1}$, $p_{2r-2}$, $p_{2r-3},\cdots p_{4}$. Now if the theorem above were not correct, we could determine $W'$ so that the ratio $\dfrac{W'}{W}$ is not constant. But by the first theorem this ratio is in any case a rational function. We would thus have a rational function that becomes infinite only at the three arbitrary places $p_1$, $p_2$, $p_3$, and there to first order. This is impossible.

For $r = 3$, the last theorem shows that there are no more than four linearly independent root functions of the third order with index $m$. We can form them as follows.

We choose any index $p$ such that $p m$ is even and decompose $p$ into two odd indices $k$, $l$. Then $k m$ and $l m$ are different from $0$: for if, for example, $km = 0$, then $klm = l,$ which is impossible, since $klm$ is assumed even and $l$ odd. Hence there are exactly two linearly independent root functions of the second order with index $km$ and two with index $lm$. Of these four functions, which can otherwise be chosen arbitrarily, we denote the first two by $A_{km}$, $B_{km}$ and the last two by $A_{lm}$, $B_{lm}$. Then
\FA{119-56}\[
\tag{56}
p_m = A_{km}\sqrt{\smash[b]{H_k}}, \quad
q_m = B_{km} \sqrt{\smash[b]{H_k}}, \quad
r_m = A_{lm}\sqrt{\smash[b]{H_l}}, \quad
s_m = B_{lm}\sqrt{\smash[b]{H_l}}
\]
are four root functions of the third order that we claim are linearly independent of one another.

For if a linear equation held between them, there would be an equation of the form:
\[
W_{km}\sqrt{\smash[b]{H_k}} + W_{lm}\sqrt{\smash[b]{H_l}}=0,
\]
where $W_{km}$ denotes a root function of the second order with index $km$ and $W_{lm}$ one with index $lm$. It follows from this equation that $W_{km}$ would have to vanish at both points of contact of the tangent $H_l = 0$. If we now decompose the index $km$ into two odd indices $a, b$ and form the product
\[
W_{km}\sqrt{\smash[b]{H_a}}\sqrt{\smash[b]{H_b}},
\]
then according to a theorem proved in \Go{\Here-s-2-9}{§~9} (\Go{\Here-p-63}{p.~63}) this product can be represented by a homogeneous quadratic function of the quantities $H$, $\overline{H}$, $\overline{\overline{H}}$. There would thus have to be a homogeneous quadratic function $G$ of these quantities vanishing at the six points of contact of the \Pg{120} tangents $H_a$, $H_b$, $H_l$. Let $d$ be a new odd index. If we then form the quotient
\[
 \frac{G^2}{H_a H_b H_l H_d},
\]
we would have in it a rational function of the ratios $H: \overline{H}: \overline{\overline{H}}$ that becomes infinite only at the points of contact of the tangent $H_d = 0$, and there to second order. The functions
\[
 \frac{H}{H_d}, \quad
 \frac{\overline{H}}{H_d}, \quad
 \frac{\overline{\overline{H}}}{H_d}.
\]
are of the same kind. A homogeneous linear relation must hold between these four quantities. For otherwise we could form an aggregate of them that is only of the second degree. Hence we must have
\[
\frac{G^2}{H_a H_b H_l H_d}
= A \frac{H}{H_d} + B \frac{\overline{H}}{H_d}
+ C \frac{\overline{\overline{H}}}{H_d},
\]
or:
\[
G^2 = H_a H_b H_l( A H + B\overline{H} + C\overline{\overline{H}} )
\]
where $A$, $B$, $C$ denote constant coefficients. It follows from this equation that the line $A H + B\overline{H} + C\overline{\overline{H}} = 0$ must likewise be a double tangent. But since there are only the $28$ double tangents, we must have $A H + B\overline{H} + C\overline{\overline{H}} = H_c$, where $c$ denotes one of the $28$ odd indices.

We therefore obtain
\[
G = \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}}
\sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}},
\]
or, since $G = \sqrt{\smash[b]{H_a}} \sqrt{\smash[b]{H_b}} A_{km}$,
\[
A_{km} = \sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}}.
\]
Now
\[
\frac{A_{km}}{\sqrt{\smash[b]{H_c}} \sqrt{\smash[b]{H_l}}}
\]
is a function affected with the factor $\eta_{klmc}$. If it is constant, then we must have $klmc = 0$, or $klm = c$. But this contradicts our assumptions, for we have assumed the index $klm$ to be even, and the index $c$ is odd.

This proves that there is no linear equation between the four quantities $p_m$, $q_m$, $r_m$, $s_m$ that we have constructed. If we now divide each of them by the product $\mathsf{H} \sqrt{\smash[b]{H_n}}$, which is a root function of the third order with index $n$, then each of the quotients
\FA{120-56}\[
\tag{56}
 P_m = \frac{p_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 Q_m = \frac{q_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 R_m = \frac{r_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}, \quad
 S_m = \frac{s_m}{\mathsf{H}\sqrt{\smash[b]{H_n}}}
\]
\Pg{121} is, by the first theorem, an algebraic function affected with the factor $\eta_{mn}$ and obviously becomes infinite only at the four points of intersection of the line $\mathsf{H} = 0$ and at the two points of contact of the tangent $H_n = 0$, at all six points only to first order. So these four functions satisfy the first two conditions we set for the function $Q$. The same holds for any linear aggregate of them; and since there is no homogeneous linear equation among $P_m$, $Q_m$, $R_m$, $S_m$, we can choose the coefficients of this aggregate,
\[
AP_m + BQ_m + CR_m + DS_m,
\]
so that it vanishes at the points $(x_h,\, y_h,\, z_h)\, (h=1,\, 2,\, 3)$. And that determines the function $Q$ up to a factor independent of $(x,\, y,\, z)$.

We denote by
\[
p^{(h)}_m, \quad q^{(h)}_m, \quad r^{(h)}_m, \quad s^{(h)}_m
\]
the values taken by the root functions $p_m$, $q_m$, $r_m$, $s_m$ when $(x_h,\, y_h,\, z_h)$ is substituted for $(x,\, y,\, z)$. The ratios of the coefficients $A$, $B$, $C$, $D$ are then determined by the three equations:
\[
Ap^{(h)}_m + Bq^{(h)}_m + Cr^{(h)}_m + Ds^{(h)}_m = 0 \quad (h = 1,\, 2,\, 3).
\]
The function $Q$ therefore takes the form:
\[
Q = \frac{Q_0}{\mathsf{H}\sqrt{\smash[b]{H_n}}}
\begin{vmatrix}
 p_m       &q_m   &r_m   &s_m  \\
 p^{(1)}_m &\cdot &\cdot &\cdot\\
 p^{(2)}_m &\cdot &\cdot &\cdot\\
 p^{(3)}_m &\cdot &\cdot &\cdot
\end{vmatrix},
\]
where $Q_0$ denotes a factor independent of $x$, $y$, $z$. We now reintroduce $(x_0$, $y_0$, $z_0)$ in place of $(x$, $y$, $z)$ and denote the determinant
\FA{121-57}\[
\tag{57}
\begin{vmatrix}
p^0_m &q^0_m &r^0_m &s^0_m \\
p^1_m &q^1_m &r^1_m &s^1_m \\
p^2_m &q^2_m &r^2_m &s^2_m \\
p^3_m &q^3_m &r^3_m &s^3_m
\end{vmatrix}
\text{ by } D_m.
\]
This determinant is an alternating function of the four systems of values. Regarded as a function of $(x_0,\, y_0,\, z_0)$, it vanishes at six points, since it is a root function of the third order. Three of these are known, namely the points $(x_h,\, y_h,\, z_h)\, (h = 1,\, 2,\, 3)$; the other three must be the zeros of the function $\sigma(U_0 + w \cdots)_m$, or $\sigma(u,\, u',$ $u'')_m$. Now the determinant expression $D_m$ does not contain the four points $(a_h,\, b_h,\, c_h)$ at all. This yields the following conclusion: \Pg{122}

The three points at which the function $\sigma(u,\, u',\, u'')_m$, regarded as depending on $(x_0$, $y_0$, $z_0)$, vanishes are independent of the position of the line $\mathsf{H} = 0$ intersecting the curve $M = 0$.

Thus we now have the following equation for the representation of the general $\sigma$-function:
\[
 \frac{\sigma(u,\, u',\, u'')_m
        \prod\limits_{h=1}^3 \left\{ \sigma(U_0 - U_h \cdots)_n \right\}}
      {\prod\limits_{k=0}^3 \left\{ \sigma(U_0 - V_k \cdots)_n \right\}}
=  \frac{Q_0 D_m}{\mathsf{H}^0 \sqrt{\smash[b]{H_n^0}}}.
\]

We multiply the numerator in this equation by
\[
 \sigma(U_1 - U_2 \cdots)_n \,
 \sigma(U_1 - U_3 \cdots)_n \,
 \sigma(U_2 - U_3 \cdots)_n,
\]
and the denominator by
\[
 \prod_{k=0}^3 \left\{ \sigma(U_1 - V_k \cdots)_n \right\} \,
 \prod_{k=0}^3 \left\{ \sigma(U_2 - V_k \cdots)_n \right\} \,
 \prod_{k=0}^3 \left\{ \sigma(U_3 - V_k \cdots)_n \right\}.
\]
All these factors are independent of $(x_0,\, y_0,\, z_0)$; thus on the right-hand side only the value of the factor $Q_0$ independent of $(x_0,\, y_0,\, z_0)$ changes. Finally, we replace $\mathsf{H}^0$ (or $\mathsf{H}(x_0,\, y_0,\, z_0)$) by the product
\[
  \prod_{k=0}^3 \{ \mathsf{H}(x_k, y_k, z_k) \}
= \prod_{k=0}^3 \{ \mathsf{H}^{(k)} \},
\]
and $\sqrt{\smash[b]{H_n^0}}$ by $\prod\limits_{k=0}^3 \left\{ \sqrt{\smash[b]{H_n^{(k)}}}\Sic{97} \right\}$. This likewise introduces into $Q$ only a factor independent of $(x_0,\, y_0,\, z_0)$. In this way we obtain:
\[
 \sigma(u,\, u',\, u'')_m \,
 \frac{\prod\limits_{h>k} \left\{ \sigma(U_k - U_h \cdots)_n \right\}}
      {\prod\limits_{k=0}^3 \prod\limits_{h=0}^3
                    \left\{ \sigma(U_h - V_k \cdots)_n \right\}}
=
 \frac{\overline{Q}_0 D_m\Sic{98}}
      {\prod\limits_{k=0}^3
           \left\{ \mathsf{H}^{(k)} \sqrt{\smash[b]{H_n^{(k)}}} \right\}},
\]
where $\overline{Q}_0$, like $Q_0$ before, denotes a factor independent of $(x_0,\, y_0,\, z_0)$, and $\mathsf{H}^{(k)}$, $\sqrt{\smash[b]{H_n^{(k)}}}$ are the same functions of $(x_k,\, y_k,\, z_k)$ as $\mathsf{H}$ and $\sqrt{\smash[b]{H_n}}$ are of $(x,\, y,\, z)$.

Now it is easy to see that the factor $\overline{Q}_0$ is independent not only of $(x_0,\, y_0,\, z_0)$ but also of the other three variable systems of values. For
\[
 \sigma(U_k - U_h \cdots)_n = -\sigma(U_h - U_k \cdots)_n
\]
is an alternating function of the two systems of values $(x_k,\, y_k,\, z_k)$ and $(x_h,\, y_h,\, z_h)$; hence the product
\[
 \prod_{h>k} \left\{ \sigma(U_k - U_h \cdots)_n \right\}
\]
\Pg{123} is an alternating function of all four systems of values. The determinant $D_m$ has the same property. The other factors
\begin{align*}
  &\sigma(u,\, u',\, u'')_m,\\
  &\prod_{k=0}^3\prod_{h=0}^3\left\{\sigma(U_h-V_k\cdots)_n\right\},\\
  &\prod_{k=0}^3\left\{\mathsf{H}^{(k)}\sqrt{\smash[b]{H_n^{(k)}}}\right\}
\end{align*}
are, by contrast, symmetric in the four systems of values. So the factor $\overline{Q}_0$ must remain unchanged when we interchange the four systems of values $(x_h,\, y_h,\, z_h)$ in any way. Now $\overline{Q}_0$ is independent of $(x_0,\, y_0,\, z_0)$; so it is also independent of the other three systems of values, that is, it is a constant independent of the arguments $u$, $u'$, $u''$. Up to this constant factor, then, the function $\sigma(u,\, u',\, u'')_m$ is completely determined and is given by the expression
\FA{123-58}\[
\tag{58}
  \sigma(u,\, u',\, u'')_m  = \frac{\overline{Q}_0D_m}
{\prod\limits_{k=0}^3 \left\{\mathsf{H}^{(k)}\sqrt{\smash[b]{H_n^{(k)}}}\right\}}
  \frac{\prod\limits_{k=0}^3 \prod\limits_{h=0}^3
  \left\{\sigma(U_h-V_k\cdots)_n \right\}}
    {\prod\limits_{h>k} \left\{\sigma(U_k-U_h\cdots)_n \right\}}.
\]
This expresses the general $\sigma$-function in terms of the particular ones defined earlier, in which each argument is represented by an integral. What is essential in this representation is that it begins with a factor that is an algebraic -- and specifically alternating -- function of the four systems of values and becomes infinite only at fixed places; that the numerator then contains four transcendental functions
\[
  \phi(x_h,\, y_h,\, z_h)=
  \prod_{k=0}^3 \left\{\sigma(U_h-V_k\cdots)_n \right\} \quad
  (h=0,\, 1,\, 2,\, 3),
\]
each depending on only one system of values; and finally that the denominator contains six transcendental functions, each depending on only two systems of values:
\[
  \phi(x_h,\, y_h,\, z_h;\, x_k,\, y_k,\, z_k)=\sigma(U_h-U_k\cdots)_n.
\]
Each of these changes sign when the two systems of values are interchanged.

If we now form the quotient of two functions $\sigma(u,\, u',\, u'')_m$, we get
\FA{123-59}\[
\tag{59}
  \frac{\sigma_m}{\sigma_n} = C\, \frac{D_m}{D_n},
\]
where $C$ denotes a constant factor. $D_m$ and $D_n$ are alternating functions of the four systems of values, and when we regard them as depending \Pg{124} on one of these systems, they are characterized as the root functions of the third order with indices $m$ and $n$ that vanish at the other three places. These functions can therefore be expressed in widely different forms, but all these forms differ only by constant factors. Once we have chosen a particular form of representation, it remains to determine the factor $C$. We will show how this can be done, but we will not carry out the investigation, since it would hardly be of much use. For although the quantities $D_m$ have an intrinsically simple definition, their form is so unsymmetrical and complicated that using these expressions for the $\sigma$-quotients in algebraic problems -- such as verifying the $\sigma$-relations -- would offer no advantage.

\Sect{2-23}{§~23}{}{§ 23 [Converse of the theorem of § 20; Abel's theorem]}

Some of the theorems that follow now rest on a \Example{64}converse of the theorem proved in \Go{\Here-s-2-20}{§~20}. Again let $U$, $U'$, $U''$ be the three normal integrals taken from a fixed lower limit $(a,\, b,\, c)$ to the point $(x,\, y,\, z)$, and let us again form a product of $\sigma$-quotients
\[
Q=\prod^{r-1}_{\alpha=0}\left\{
\frac{\sigma (U+v_{\alpha} \cdots)_{k_{\alpha}}}
     {\sigma (U+w_{\alpha} \cdots)_{l_{\alpha}}}  \right\}.
\]
The $2r$ systems of three constants each
\[
v_{\alpha},\, v_{\alpha}',\, v_{\alpha}''; \quad
w_{\alpha},\, w_{\alpha}',\, w_{\alpha}'' \quad
(\alpha = 0,\,1 \cdots r-1)
\]
are for the time being to remain entirely undetermined; the product of all the indices $k$, $l$ is again to be denoted by $m$. We now suppose that this quotient can be represented in the form
\[
\Phi\, \eta_m R(x,\, y,\, z),
\]
where $\eta_m R(x,\, y,\, z)$ is to denote an algebraic function of $x$, $y$, $z$ affected with the factor $\eta_m$, while $\Phi$ denotes a function that becomes neither zero nor infinite at any place. It can then be proved that the sums
\[
 \sum (v_{\alpha} - w_{\alpha} ), \quad
 \sum (v_{\alpha}' - w_{\alpha}' ), \quad
 \sum (v_{\alpha}'' - w_{\alpha}'' )
\]
are equal to a complete system of periods, and that the factor $\Phi$ must be an exponential quantity whose exponent is an integral of the first kind.

To show this we multiply $Q$ by one more $\sigma$-quotient:
\[
\frac{\sigma (U+v \cdots )_0}{\sigma (U+w \cdots )_0},
\]
we take the constants $w$, $w'$, $w''$ arbitrarily, but determine $v$, $v'$, $v''$ so as to satisfy the equations \Pg{125}
\begin{align*}
  v  - w  +\sum_{\alpha=0}^{r-1}({v_\alpha}  -{w_\alpha}  )&=0,\\
  v' - w' +\sum_{\alpha=0}^{r-1}({v'_\alpha} -{w'_\alpha} )&=0,\\
  v''- w''+\sum_{\alpha=0}^{r-1}({v''_\alpha}-{w''_\alpha})&=0.
\end{align*}
The product
\[
  Q\, \frac{\sigma(U+v\cdots)_0}{\sigma(U+w\cdots)_0}
\]
is then, by the theorem proved, an algebraic function of $(x,\, y,\, z)$ affected with the factor $\eta_m$. Now since
\[
  Q = \Phi\, \eta_m R(x,\, y,\, z),
\]
it follows that:
\[
  \Phi\, \frac{\sigma(U+v\cdots)_0}{\sigma(U+w\cdots)_0}=R'(x,\, y,\, z),
\]
where $R'(x,\, y,\, z)$ denotes a rational function. If we now substitute for $(x,\, y,\, z)$ the system of values $(x_0,\, y_0,\, z_0)$, which we regard as variable -- so that $U$ becomes $U_0$, $U'$ becomes $U_0'$, and $U''$ becomes $U_0''$ -- and substitute for $w$ the expression
\[
  U_1+U_2+U_3-V_0-V_1-V_2-V_3
\]
and the corresponding expressions for $w'$, $w''$, and denote by $h$, $h'$, $h''$ the constants $v-w$, $v'-w'$, $v''-w''$ determined by the three equations
\[
  v-w+\sum_{\alpha=0}^{r-1}(v_\alpha-w_\alpha)=0, \text{ etc.},
\]
we obtain:
\[
  \Phi^0\, \frac{\sigma(u+h\cdots)_0}{\sigma(u\cdots)_0}=R'(x_0,\, y_0,\, z_0).
\]
Here $\Phi^0\Sic{99}$ denotes a function of $(x_0,\, y_0,\, z_0)$ that never becomes infinite; thus the rational function $R'(x_0,\, y_0,\, z_0)$ could become infinite only if $\sigma(u,\, u',\, u'')_0$ vanishes. The three points at which this happens are determined algebraically, namely as the zeros $(x_1',\, y_1',\, z_1')$, $(x_2',\, y_2',\, z_2')$, $(x_3',\, y_3',\, z_3')$ of the function $D_0$ distinct from $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$. The two systems of three points each, $(x_h,\, y_h,\, z_h)$ and $(x_h',\, y_h',\, z_h')$, determine one another; either system can therefore equally well be regarded as independent. Thus $R'(x_0,\, y_0,\, z_0)$ is a rational function that can become infinite only at three points of arbitrary position. No such function exists other than the constant function; hence we must have \Pg{126}
\[
  R'(x_0,\, y_0,\, z_0)=c
\]
where $c$ denotes a constant. It now follows that the quotient
\[
  \frac{\sigma(u+h\cdots)_0}{\sigma(u \cdots)_0\Sic{100}},
\]
regarded as depending on $(x_0,\, y_0,\, z_0)$, becomes neither zero nor infinite at any place. Now since this quotient is symmetric with respect to the four systems of values $(x_h$, $y_h$, $z_h)$, it follows that, regarded also as a function of $u$, $u'$, $u''$, the quotient has a finite, nonzero value for all finite values of these arguments.

If one now increases the arguments of this function by a system of periods, it changes only by a constant factor. From the two properties together it follows that this quotient must be an exponential quantity whose exponent is a linear function of $u$, $u'$, $u''$. But from this it follows that the system of quantities $h$, $h'$, $h'' $ must be a system of periods. We thus obtain:
\begin{gather*}
 h=2\widetilde{\omega}, \quad h'= 2 \widetilde{\omega}', \quad h''=2\widetilde{\omega}'';  \\
\frac{\sigma(u+h\cdots)_0}{\sigma(u\cdots)_0} = e^{\eta(u,\, u',\, u'';\, p\, q)};
\end{gather*}
hence
\begin{align*}
 \Phi^0\Sic{101} &=  c\, e^{-\eta(u,\, u',\, u'';\, p\, q)}, \\
 &= c' e^{-(2\widetilde{\eta}U_0+2\widetilde{\eta}'U'_0
           +2\widetilde{\eta}'' U''_0  )}.
\end{align*}
This proves the converse. We see at the same time that by adding a system of periods to any one of the $2 r$ systems of quantities $(v_{\alpha}$, $v_{\alpha}'$, $v_{\alpha}'')$, $(w_{\alpha}$, $w_{\alpha}'$, $w_{\alpha}'')$, we can ensure that we actually have
\[
   \sum_{\alpha =0}^{r-1} (v_{\alpha}-w_{\alpha}\Sic{102})=0, \quad
   \sum_{\alpha =0}^{r-1} (v_{\alpha}'-w_{\alpha}')=0, \quad
   \sum_{\alpha =0}^{r-1} (v_{\alpha}''-w_{\alpha}'')=0;
\]
the factor $\Phi$ then becomes a constant.

From this theorem we first obtain \Example{2}Abel's theorem. If we denote by
\[
(x_{\alpha},\, y_{\alpha},\, z_{\alpha}) \ (\alpha =0,\, 1\cdots r-1)
\]
the points at which a rational function of the $r$th degree in $(x,\, y,\, z)$ vanishes, and by
\[
 (x'_{\alpha},\, y'_{\alpha},\, z'_{\alpha})\ (\alpha =0,\, 1\cdots r-1)
\]
those at which it becomes infinite, and if we form the product:
\[
Q= \prod_{\alpha =0}^{r-1}\left\{\frac{\sigma
(U(x,\, y,\, z)-U(x_{\alpha},\, y_{\alpha},\, z_{\alpha})\cdots)_n} {\sigma
(U(x,\, y,\, z)-U(x'_{\alpha},\, y'_{\alpha},\, z'_{\alpha})\cdots)_n} \right\}
\]
(by $\sigma_n$ we mean any odd function), then this quotient becomes zero \Pg{127} and infinite at precisely the same places and to the same order as the given rational function $R(x,\, y,\, z)$ itself. For we know that if in the function $\sigma(u,\, u',\, u'')_n$ we substitute for the arguments $u$, $u'$, $u''$ the differences
\begin{gather*}
 U(x,\, y,\, z)   - U(x',\, y',\, z'),\qquad
 U'(x,\, y,\, z)  - U'(x',\, y',\, z'),   \\
 U''(x,\, y,\, z) - U''(x',\, y',\, z'),
\end{gather*}
then $\sigma_n$ becomes a function of $(x,\, y,\, z)$ that vanishes only at the point $(x',\, y',\, z')$ and at the fixed pair of points $(n)$. Accordingly,
\[
 Q = \Phi\, R(x,\, y,\, z),
\]
where $\Phi$ denotes a factor that nowhere vanishes or becomes infinite. If we now apply the theorem proved above, we obtain:
\FA{127-60}\[
\tag{60}
\left\{
 \begin{aligned}
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U(x_{\alpha}',\,  y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega},   \\
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U'( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U'(x_{\alpha}',\, y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega}',   \\
&   \sum_{\alpha=0}^{r-1}
     \left\{
            U''( x_{\alpha},\,    y_{\alpha},\,    z_{\alpha})
          - U''(x_{\alpha}',\, y_{\alpha}',\, z_{\alpha}')
     \right\}
 = 2 \widetilde{\omega}'';
\end{aligned} \right.
\]
that is, Abel's theorem on integrals of the first kind. This is the reason why the expressions for the $\sigma$-quotients that we have set up are independent of the position of the line $\mathsf{H} = 0$, even though the lower limits of the integrals by which the arguments are expressed depend on that line. For if we apply Abel's theorem to the rational function
\[
  \frac{\mathsf{H}}{\mathsf{H}'}
= \frac{AH + B\overline{H} + C \overline{\overline{H}}}
       {A'H + B'\overline{H} + C'\overline{\overline{H}}},
\]
which equals zero at the four points $(a_h,\, b_h,\, c_h) (h = 0,\, 1,\, 2,\, 3)$ and becomes infinite at four others, $(a_h',\, b_h',\, c_h')$, we see that the sums of integrals
\begin{align*}
\sum_{h=0}^3 \left\{ U(a_h,\, b_h,\, c_h) \right\}&= \sum_{h=0}^3 (V_h),\\
\sum \left\{ U'(a_h,\, b_h,\, c_h) \right\}& = \sum ({V'_h}), \\
\sum \left\{ U''(a_h,\, b_h,\, c_h) \right\}& = \sum ({V''_h})
\end{align*}
either do not change at all or change only by a system of periods when the four zeros of the function $\mathsf{H}$ other than the double points are replaced by those of another linear function of $H$, $\overline{H}$, $\overline{\overline{H}}$. Hence the arguments, too, can change in this way only by periods. \Pg{128}

If in particular we let the linear expressions $\mathsf{H}$, $\mathsf{H'}$ coincide with two of the $28$ functions $H_n$, $H_m$ -- hence with two double tangents in the configuration $M=0$ -- then the points $(a_h,\, b_h,\, c_h)$ coincide in pairs, and so do the four points $({a'_h},\, {b'_h},\, {c'_h})$. We thus obtain:
\[
2\sum^1_{h=0}
\left\{U(a_h,\, b_h,\, c_h)-U({a'_h},\,  {b'_h},\,  {c'_h}) \right\} =
2\widetilde{\omega},
\]
or:
\[
\sum^1_{h=0}
\left\{U(a_h,\, b_h,\, c_h) - U({a'_h},\,  {b'_h},\,  {c'_h}\Sic{103}) \right\}
= \widetilde{\omega};
\]
and the corresponding equations hold for the other normal integrals $U'$ and $U''$.

Let us regard the integrals for the moment as functions of $H$, $\overline{H}$, $\overline{\overline{H}},$ and denote by $a_n$, ${a'_n}$, ${a''_n}$ the three normal integrals taken from a fixed point to one point of contact of the double tangent $H_n = 0$, and by $b_n$, ${b'_n}$, ${b''_n}$ those taken from the same fixed point to the other point of contact. It then follows that the sums, each of two definite integrals,
\begin{align*}
(a_n-a_m)    &+(b_n-b_m), \\
(a'_n-a'_m)  &+(b'_n-b'_m), \\
(a''_n-a''_m)&+(b''_n-b''_m),
\end{align*}
whose lower limits are the two points of contact of the tangent $H_m = 0$ and whose upper limits are the points of contact of the tangent $H_n=0$, represent a system of half-periods. We can determine this system of half-periods more precisely in the following way. We form the quotient:
\[
Q=\frac
{\sigma(U-a_m\cdots)_k\, \sigma(U-b_m\cdots)_k\, \sigma(U\cdots)_n}
{\sigma(U-a_n\cdots)_k\, \sigma(U-b_n\cdots)_k\, \sigma(U\cdots)_m};
\]
$k$ is to denote any odd index. It is easy to see that the numerator and denominator of this quotient vanish at the same places. For the first factor becomes zero only at one point of contact of the tangent $H_m=0$ and becomes infinite only at one point of contact of the double tangent $H_n=0$; the second factor becomes zero at the other point of contact of the tangent $H_m=0$ and infinite at the other point of contact of the tangent $H_n=0$. The third factor becomes infinite at the same points as those at which the first two factors vanish; and conversely the third factor vanishes at the two points where the first two become infinite. Thus $Q$ is a function of $x$, $y$, $z$ that becomes zero nowhere and infinite nowhere. We can now replace $\sigma(U\cdots)_n$ by the product of $\sigma(U-\omega^{mn}\cdots)_m$ with an exponential factor; this gives \Pg{129}
\[
\frac{\sigma(U-a_m\cdots)_k\, \sigma(U-b_m\cdots)_k\, \sigma(U-\omega^{mn}\cdots)_m}
{\sigma(U-a_n\cdots)_k\, \sigma(U-b_n\cdots)_k\, \sigma(U\cdots)_m}
=\Phi,
\]
where $\Phi$ denotes a function that becomes neither zero nor infinite. By the theorem we proved above, we must now have
\FA{129-61}\[
\tag{61}
\left\{
\begin{aligned}
&a_n - a_m + b_n - b_m = \omega^{mn} + 2\widetilde{\omega},\\
&a'_n - a'_m + b'_n - b'_m = \omega^{mn}{}' + 2\widetilde{\omega}',\\
&a''_n - a''_m + b''_n - b''_m = \omega^{mn}{}'' + 2\widetilde{\omega}''.
\end{aligned}
\right.
\]
This now determines the index belonging to the system of half-periods $\widetilde{\omega}$, $\widetilde{\omega}'$, $\widetilde{\omega}''$.

If one now wishes also to determine the constant factor $C$ in the representation of the quotient
\FA{129-59}\[
\tag{59}
\frac{\sigma(u,\, u',\, u'')_m}
     {\sigma(u,\, u',\, u'')_n} =
C \frac{D_m}{D_n},
\]
one should choose an index $r$ such that the composed indices $mr$ and $nr$ are even -- which, as already shown in \Go{\Here-s-2-20}{§~20}, is always possible -- and decompose $r$ into two odd indices $k$, $l$. One can then choose the four functions $p_m$, $q_m$, $r_m$, $s_m$ used to form $D_m$ so that $p_m$ and $q_m$ contain the factor $\sqrt{\smash[b]{H_k}}$ and $r_m$ and $s_m$ the factor $\sqrt{\smash[b]{H_l}}$, that is, so that
\begin{align*}
p_m &= A_{km}\sqrt{\smash[b]{H_k}},&\quad q_m &= B_{km}\sqrt{\smash[b]{H_k}},\\
r_m &= A_{lm}\sqrt{\smash[b]{H_l}},&\quad s_m &= B_{lm}\sqrt{\smash[b]{H_l}},
\end{align*}
where $A_{km}$ and $B_{km}$ are root functions of the second order with index $km$, and $A_{lm}$ and $B_{lm}$ are such functions with index $lm$. There is still some freedom in choosing these four functions, since every linear function of $A_{km}$ and $B_{km}$ is again a function of the same kind.

Similarly, since $nkl$ is also even, we can put:
\begin{align*}
&p_n = A_{kn}\sqrt{\smash[b]{H_k}},&\quad &q_n = B_{kn}\sqrt{\smash[b]{H_k}},\\
&r_n = A_{ln}\sqrt{\smash[b]{H_l}},&\quad &s_n = B_{ln}\sqrt{\smash[b]{H_l}}.
\end{align*}
We suppose the eight quantities $A$, $B$ determined in some way, so that $\dfrac{D_m}{D_n}$ is now a definite expression. We now substitute in formula~\FR{129-59}{(59)} particular points of the configuration $M = 0$ for the upper limits of the integrals $U_0$, $U_1$, $U_2$, $U_3$. Specifically, we require that the points $(x_0,\, y_0,\, z_0)$ and $(x_1,\, y_1,\, z_1)$ correspond to the two points of contact of the tangent $H_l = 0$, and $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ to the two points of contact of the tangent $H_k = 0$. Then $U_0 + U_1$ becomes $a_l + b_l$ and $U_2 + U_3$ becomes $a_k + b_k$. Further, by Abel's theorem, $V_0 + V_1 + V_2 + V_3 = 2a_l + 2b_l + 2\widetilde{\omega}$. We therefore have \Pg{130}
\[
u = \sum^{3}_{h=0}\left\{U_h - V_h\right\} = a_k - a_l + b_k - b_l -2\widetilde{\omega}.
\]
The same holds for the other arguments $u'$, $u''$. We therefore see that under the assumptions we have made, the arguments $u$, $u'$, $u''$ become a system of half-periods with index $kl$:
\begin{align*}
u &= \omega^{kl} + 2\widetilde{\omega},\\
u' &= \omega^{kl}{}' + 2\widetilde{\omega}',\\
u'' &= \omega^{kl}{}'' + 2\widetilde{\omega}''.
\end{align*}

The quotient $\dfrac{\sigma_m}{\sigma_n}$ therefore becomes:
\[
±\frac{\sigma(\omega^{kl}\cdots)_m}{\sigma(\omega^{kl}\cdots)_n},
\]
a quantity that can readily be expressed in terms of the moduli.

On the right-hand side of equation~\FR{129-59}{(59)} we must now put
\[
H_l^0 = 0, \quad H_l^1 = 0, \quad H_k^2 = 0, \quad H_k^3 = 0.
\]
This makes the quantities $r_m^0$, $s_m^0$, $r_m^1$, $s_m^1$, $p_m^2$, $q_m^2$, $p_m^3$, $q_m^3$ equal to zero; thus the determinant $D_m$ becomes
\[
\overline{D}_m =
\begin{vmatrix}
 p^0_m & q^0_m & 0     & 0      \\
 p^1_m & q^1_m & 0     & 0      \\
 0     & 0     & r^2_m & s^2_m  \\
 0     & 0     & r^3_m & s^3_m
\end{vmatrix}
=(p^0_m q^1_m - q^0_m p^1_m)(r^2_m s^3_m - s^2_m r^3_m).
\]
The other determinant $D_n$ splits in the same way. Dropping their common factor
\[
\sqrt{\smash[b]{H_k^0}} \sqrt{\smash[b]{H_k^1}}
\sqrt{\smash[b]{H_l^2}} \sqrt{\smash[b]{H_l^3}},
\]
we thus obtain:
\[
\frac{\overline{D}_m}{\overline{D}_n} =
\frac{A^0_{km}B^1_{km} - B^0_{km}A^1_{km}}
     {A^0_{kn}B^1_{kn} - B^0_{kn}A^1_{kn}}
\cdot
\frac{A^2_{lm}B^3_{lm} - B^2_{lm}A^3_{lm}}
     {A^2_{ln}B^3_{ln} - B^2_{ln}A^3_{ln}}.
\]
In the first factor the quantities $H^0$ and $H^1$ that occur satisfy the equations $H_l^0 = 0$ and $H_l^1 = 0$, and in the second the quantities $H^2$ and $H^3$ satisfy the equations $H_k^2 = 0$ and $H_k^3 = 0$. The expressions can be reduced by applying the relations established in \Go{\Here-s-2-9}{§~9} between the radicals. In this way we ultimately express $\dfrac{\overline{D}_m}{\overline{D}_n}$ in terms of the parameters alone. The coefficient $C$ is then given by the equation: \Pg{131}
\[
C = ±
\frac{\sigma(\omega^{kl}\cdots)_m}{\sigma(\omega^{kl}\cdots)_n} \,
\frac{\overline{D}_n}{\overline{D}_m}.
\]

The indeterminacy of the sign arises only because the quotient $\dfrac{\sigma_m}{\sigma_n}$ changes sign when the arguments are increased by a system of periods. In the representation of a product
\[
\frac{\sigma_m}{\sigma_n}
\, \frac{\sigma_{m'}}{\sigma_{n'}}\Sic{106},
\]
in which the indices $m$, $n$, $m'$, $n'$ satisfy the condition $mn = m'n'$, this indeterminacy disappears. Thus every Abelian function can be completely determined in this way, including its sign.

Mr. Weber treats the problem of determining the constants in greater detail in his Theorie der Abel'schen Functionen vom Geschlechte 3, from which this method is taken.

\Sect{2-24}{§~24}{}{§ 24 [The σ-functions as determinants in x, y, z]}

We obtained the function $\sigma_m$ in the form
\FA{131-62}\[
\tag{62}
\Psi\sigma_m = C_mD_m,
\]
where $\Psi$ is a factor common to all $64$ functions. We know further that the expressions for the quotients $\dfrac{\sigma_m}{\sigma_n}$ are independent of the position of the line $\mathsf{H} = 0$. Thus, by multiplying $\Psi$ by a further constant factor if necessary, we can assume that $C_m$ too is independent of the systems of quantities $(a_0,\, b_0,\, c_0)$, etc.

Regarded as a function of $(x_0,\, y_0,\, z_0)$ (or of the corresponding quantities $(H_0$, $\overline{H}_0$, $\overline{\overline{H}}_0)$), the product $\Psi\sigma_m$ is therefore defined in the first instance as a root function of the third order with index $m$ that vanishes at the other three points $(x_h,\, y_h,\, z_h)$.

This condition defines the function up to a factor independent of $(x_0,\, y_0,\, z_0)$. This factor is determined more precisely by the further requirement that $\Psi\sigma_m$ be an alternating function of the four systems of values.

We obtain expressions of quite a different form if we replace the root functions of the third order by functions of $x$, $y$, $z$. Here we must first distinguish the cases in which $m$ is odd from those in which $m$ is even. Among the cases in which $m$ is odd, we must in turn distinguish those in which $m$ has one constituent, $m = \kappa$, from those in which $m$ has two constituents, $m = \kappa\lambda$. Finally, for even indices, the two cases $m = 0$ and $m = \kappa\lambda\mu$ must be distinguished. \Pg{132}

I. \quad Let $m = \kappa$.

We then set up the following root functions, in terms of which we can express $\Psi\sigma_\kappa$:
\[
\sqrt{\smash[b]{H_{\kappa}}} H, \quad
\sqrt{\smash[b]{H_{\kappa}}} \overline{H}, \quad
\sqrt{\smash[b]{H_{\kappa}}} \overline{\overline{H}}, \quad
\sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}.
\]
We see that these are linearly independent as follows. We have
\[
\sqrt{\smash[b]{H_{\lambda}}}
\sqrt{\smash[b]{H_{\mu}}}
\sqrt{\smash[b]{H_{\lambda\mu}}} =
\sqrt{R}F_{\lambda\mu}, \quad
\sqrt{R}
\sqrt{\smash[b]{H_{\kappa\lambda}}} =
\sqrt{\smash[b]{H_{\kappa}}}
\sqrt{\smash[b]{H_{\lambda}}} G_{\kappa\lambda};
\]
hence:
\[
\sqrt{\smash[b]{H_{\kappa\lambda}}}
\sqrt{\smash[b]{H_{\mu}}}
\sqrt{\smash[b]{H_{\lambda\mu}}} =
\sqrt{\smash[b]{H_{\kappa}}} F_{\lambda\mu} G_{\kappa\lambda}.
\]
Thus, if there were a linear equation among the four functions just set up, there would have to be one among
\[
H, \quad
\overline{H}, \quad
\overline{\overline{H}}, \quad
F_{\lambda\mu}G_{\kappa\lambda}.
\]
But that is impossible: $H$, $\overline{H}$, $\overline{\overline{H}}$ are linearly independent, and the last function has a nonzero value at the point $\kappa$, while the other three vanish at this point.

On extracting the factor $\sqrt{\smash[b]{H_{\kappa}}}$, each of the four quantities just set up thus becomes a homogeneous function of the third order in $x$, $y$, $z$ that vanishes at all six points other than $\kappa$ in the sequence $1,\, 2 \cdots 7$. Now $\Psi\sigma_{\kappa}$, regarded as a function of $(x_0,\, y_0,\, z_0)$, must also satisfy the condition that it vanish at the three places $(x_h,\, y_h,\, z_h)$ $(h = 1,\, 2,\, 3)$; hence
\[
\Psi\sigma_{\kappa} = \sqrt{\smash[b]{H_{\kappa}^0}} P(x_0,\, y_0,\, z_0),
\]
where $P(x_0,\, y_0,\, z_0)$ denotes a homogeneous function of the third order in $(x_0,\, y_0,\, z_0)$ that vanishes at the three places $(x_h,\, y_h,\, z_h)$ and the six places $(a_{\alpha}, b_{\alpha}$, $c_{\alpha})$ other than $(a_{\kappa}, b_{\kappa}, c_{\kappa})$.

This likewise defines $P(x_0,\, y_0,\, z_0)$ up to a factor independent of $(x_0,\, y_0,\, z_0)$. We can now set up a function of the third order satisfying these nine conditions in the form of a determinant. Let its first \Example{32}row be formed by the quantities:
\[
x_0^3, \quad x_0^2 \, y_0, \quad x_0^2 \, z_0\Sic{108}, \quad x_0 \,y_0^2\cdots z_0^3,
\]
and the following rows by replacing $x_0$, $y_0$, $z_0$ in turn by $x_1$, $y_1$, $z_1$; $x_2$, $y_2$, $z_2$; $x_3$, $y_3$, $z_3$ and the six systems of values $(a_{\alpha},\, b_{\alpha},$ $c_{\alpha})$ other than $(a_{\kappa}, b_{\kappa}, c_{\kappa})$. Let these last six follow one another in the order of the indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\lambda$, $\mu$. This determinant is an alternating function of all ten systems of quantities that occur in it. To obtain from it an expression symmetric with respect to the primitive indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\lambda$, $\mu$ other than $\kappa$, we multiply it by the alternating sign: \Pg{133}
\[
\epsilon = (-1)^{
\alpha \mid \beta\gamma\delta\lambda\mu +
\beta \mid \gamma\delta\lambda\mu +
\gamma \mid \delta\lambda\mu +
\delta \mid \lambda\mu +
\lambda \mid \mu}
\]
and denote the product by $P_{\kappa}$.

We now obtain:
\[
\Psi\sigma_{\kappa} = C\sqrt{\smash[b]{H_{\kappa}^0}} P_{\kappa},
\]
where $C$ denotes a factor independent of $(x_0,\, y_0,\, z_0)$. We now set:
\[
C = r_{\kappa}
\sqrt{\smash[b]{H_{\kappa}^1}}\,
\sqrt{\smash[b]{H_{\kappa}^2}}\,
\sqrt{\smash[b]{H_{\kappa}^3}}.
\]
Then
\[
\Psi\sigma_{\kappa} = r_{\kappa}
\sqrt{\smash[b]{H_{\kappa}^0}}\,
\sqrt{\smash[b]{H_{\kappa}^1}}\,
\sqrt{\smash[b]{H_{\kappa}^2}}\,
\sqrt{\smash[b]{H_{\kappa}^3}}\,
P_{\kappa}.
\]
Here the factor $r_{\kappa}$ must be independent not only of $(x_0,\, y_0,\, z_0)$ but also of the other systems of values, since $\Psi\sigma_{\kappa}$ is to be an alternating function of the four systems of values and $P_{\kappa}$ is such a function. It must therefore be a constant expressible in terms of the parameters.

The ratios of these seven constants $r_{\kappa}$ (the only things that matter, since we wish to determine only the quotients of the $\sigma$) can be found by the following method. It is clear that any homogeneous function of the third order in $(x_0,\, y_0,\, z_0)$ that vanishes at the three points $(x_h,\, y_h,\, z_h)$ $(h=1,\,2,\,3)$ must be expressible as a linear aggregate of the seven functions $P_{\alpha}$:
\[
F(x_0,\, y_0,\, z_0) = \sum^{7}_{\alpha = 1}(A_{\alpha}P_{\alpha}).
\]

To determine the coefficients, we set $(x_0,\, y_0,\, z_0) = (a_{\kappa}, b_{\kappa}, c_{\kappa})$. Then all seven functions $P_{\alpha}$ vanish except $P_{\kappa}$; we shall denote by $P^{\kappa}_{\kappa}$ the value that $P_{\kappa}$ takes at the point $\kappa$. Thus
\[
F(a_{\kappa}, b_{\kappa}, c_{\kappa}) =
A_{\kappa}P^{\kappa}_{\kappa}.
\]
Now $P_{\kappa} = \epsilon D$, where $\epsilon$ denotes the sign given above and $D$ a determinant. If we set $(x_0,\, y_0,\, z_0) = (a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ in this equation, we obtain
\[
P^{\kappa}_{\kappa} = \epsilon\overline{D},
\]
where $\overline{D}$ denotes an alternating function of all ten systems of values $(x_h,\, y_h,\, z_h)\, (h=1,\,2,\,3)$, $(a_{\alpha}, b_{\alpha}, c_{\alpha})\, (\alpha = 1,\, 2\cdots 7)$. If we interchange $\kappa$ and $\alpha$ in this equation, the determinant $\overline{D}$ changes sign; thus we obtain
\[
P^{\alpha}_{\alpha} = -\epsilon'\overline{D}\Sic{109},
\]
where
\[
\epsilon' =
(-1)^{\kappa \mid \beta\gamma\delta\lambda\mu +
\beta \mid \gamma\delta\lambda\mu +
\gamma \mid \delta\lambda\mu +
\delta \mid \lambda\mu +
\lambda \mid \mu}.
\]
Now we have
\[
\epsilon\epsilon' =
(-1)^{\kappa\alpha \mid \beta\gamma\delta\lambda\mu} =
(-1)^{\kappa\alpha \mid \kappa\alpha} =
-1;
\]
\Pg{134} so that $-\epsilon' = \epsilon$, and hence:
\[
P^{\kappa}_{\kappa} = P^{\alpha}_{\alpha}.
\]
From this we see that the value of the expression $P^{\kappa}_{\kappa} = \epsilon\overline{D}\Sic{110}$ is independent of the index $\kappa$. We denote this quantity by $P$. We therefore obtain the identity:
\[
PF(x_0,\, y_0,\, z_0) =
\sum^{7}_{\alpha = 1}
\left\{
F(a_{\alpha}, b_{\alpha}, c_{\alpha})P_{\alpha}
\right\}.
\]

We apply this theorem to a particular function of the third order vanishing at the given points, namely, to the product of determinants
\[
F(x_0,\, y_0,\, z_0) =
\begin{vmatrix}
 x_0        &y_0        &z_0         \\
 x_1        &y_1        &z_1         \\
 a_{\kappa} &b_{\kappa} &c_{\kappa}
\end{vmatrix}
\quad
\begin{vmatrix}
 x_0         &y_0         &z_0          \\
 x_2         &y_2         &z_2          \\
 a_{\lambda} &b_{\lambda} &c_{\lambda}
\end{vmatrix}
\quad
\begin{vmatrix}
  x_0     &y_0     &z_0      \\
  x_3     &y_3     &z_3      \\
  a_{\mu} &b_{\mu} &c_{\mu}
\end{vmatrix}.
\]
Here we have
\[
F(a_{\kappa}, b_{\kappa}, c_{\kappa}) = 0, \quad
F(a_{\lambda}, b_{\lambda}, c_{\lambda}) = 0, \quad
F(a_{\mu}, b_{\mu}, c_{\mu}) = 0;
\]
whereas
\[
F(a_{\alpha}, b_{\alpha}, c_{\alpha}) =
(-1)^{\kappa\lambda\mu \mid \alpha}
F(x_1,\, y_1,\, z_1)_{\alpha\kappa}
F(x_2,\, y_2,\, z_2)_{\alpha\lambda}
F(x_3,\, y_3,\, z_3)_{\alpha\mu},
\]
if $\alpha$ is different from $\kappa$, $\lambda$, $\mu$. For brevity we write:
\[
F(x_{h},\, y_{h},\, z_{h})_{\kappa\lambda} = F^{(h)}_{\kappa\lambda}.
\]
Then the following identity holds:
\[
F(x_0,\, y_0,\, z_0)P =
\sum_{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\kappa\lambda\mu \mid \alpha}
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
P_{\alpha}\right\}.
\]

We now suppose that the three systems of values $(x_{h},\, y_{h},\, z_{h})\, (h = 1,\,2,\,3)$ are restricted so that the equation
\[
P = 0
\]
is satisfied. The vanishing of the expression $P$ -- or, equivalently, of the determinant $\overline{D}$ -- means that it is possible to form a function of the third order in three quantities $x$, $y$, $z$ that vanishes at the places $(x_{h},\, y_{h},\, z_{h})$ $(h = 1,\, 2,\, 3)$ and at the seven places $(a_{\alpha},\, b_{\alpha},\, c_{\alpha})\, (\alpha = 1,\, 2\cdots 7)$. Now all functions of the third order that vanish at the places $1,\, 2\cdots 7$ can be expressed linearly in terms of $H(x,\, y,\, z)$, $\overline{H}(x,\, y,\, z)$, $\overline{\overline{H}}(x,\, y,\, z)$. The condition we have imposed is therefore equivalent to the following: There must be a linear expression
\[
\mathsf{H} = AH + B\overline{H} + C\overline{\overline{H}}
\]
that vanishes at the points $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$. If the three systems of values are restricted in this way, the following equation holds: \Pg{135}
\[
\sum_{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\kappa\lambda\mu \mid \alpha}
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
P_{\alpha}\right\} = 0.
\]
Now, in the expressions for the arguments
\[
u = \sum^{3}_{h=0}
\left\{ U(x_h,\, y_h,\, z_h) - U(a_h,\, b_h,\, c_h)\right\}, \text{ etc.},
\]
we let $(x_1,\, y_1,\, z_1)$ coincide with $(a_1,\, b_1,\, c_1)$, $(x_2,\, y_2,\, z_2)$ with $(a_2,\, b_2,\, c_2)$, and $(x_3,\, y_3,\, z_3)$ with $(a_3,\, b_3,\, c_3)$. The required condition is then satisfied. But in this way $\sigma(u,\, u',\, u'')_{\kappa}$ becomes $\sigma(U(x_0,\, y_0,\, z_0) - U(a_0,\, b_0,\, c_0)\cdots)_{\kappa}$; hence
\[
p\sigma_{\kappa} =
\sqrt{\smash[b]{H(x_0,\, y_0,\, z_0)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_0,\, b_0,\, c_0)_{\kappa}}},
\]
where $p$ denotes a factor independent of the indices. Since at the same time
\[
\Psi\sigma_{\kappa} = r_{\kappa}
\sqrt{\smash[b]{H(x_0,\, y_0,\, z_0)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_1,\, b_1,\, c_1)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_2,\, b_2,\, c_2)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_3,\, b_3,\, c_3)_{\kappa}}}\, P_{\kappa},
\]
we therefore obtain:
\[
P_{\kappa} = \frac{\Psi}{r_{\kappa}p}\,
\frac{\sqrt{\smash[b]{H(a_0,\,b_0,\,c_0)_{\kappa}}}}
{
\sqrt{\smash[b]{H(a_1,\,b_1,\,c_1)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_2,\,b_2,\,c_2)_{\kappa}}}\,
\sqrt{\smash[b]{H(a_3,\,b_3,\,c_3)_{\kappa}}}
}.
\]
We thus obtain the relation:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
F^{(1)}_{\alpha\kappa}
F^{(2)}_{\alpha\lambda}
F^{(3)}_{\alpha\mu}
\sqrt{\smash[b]{H_{\alpha}^0}}
}
{
r_{\alpha}
\sqrt{\smash[b]{H_{\alpha}^1}}
\sqrt{\smash[b]{H_{\alpha}^2}}
\sqrt{\smash[b]{H_{\alpha}^3}}
}
\right\} = 0,
\]
which holds whenever the points labeled $0$, $1$, $2$, $3$ coincide with the zeros, other than the double points, of a function $\mathsf{H} = AH + B\overline{H} + C\overline{\overline{H}}$. We now replace the linear function $F$ by radicals:
\begin{align*}
&F^1_{\alpha\kappa} = \frac{\sqrt{\smash[b]{H^1_{\alpha}}}\,
\sqrt{\smash[b]{H^1_{\kappa}}}\, \sqrt{\smash[b]{H^1_{\alpha\kappa}}}}
{\sqrt{R^1}},\\
&F^2_{\alpha\lambda} = \frac{\sqrt{\smash[b]{H^2_{\alpha}}}\,
\sqrt{\smash[b]{H^2_{\lambda}}}\, \sqrt{\smash[b]{H^2_{\alpha\lambda}}}}
{\sqrt{R^2}},\\
&F^3_{\alpha\mu} = \frac{\sqrt{\smash[b]{H^3_{\alpha}}}\,
\sqrt{\smash[b]{H^3_{\mu}}}\, \sqrt{\smash[b]{H^3_{\alpha\mu}}}}
{\sqrt{R^3}}.
\end{align*}
The equation we have found then becomes:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^2_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^3_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]
This must hold whenever the points of the curve $M = 0$ labeled $0,\, 1,\, 2,\, 3$ lie on a straight line. We now let the straight line on which these points lie coincide with a double tangent $H_d = 0$. The points $0,\, 1,\, 2,\, 3$ then also coincide in pairs; specifically, let points $0$ and $2$ coincide with the \Pg{136} one point of contact, and $1$ and $3$ with the other. This gives:
\[
\sum_{\alpha,\beta,\gamma,\delta}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^1_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]
This equation holds whenever $0$, $1$ are understood to be the two points of contact of a double tangent $H_d = 0$. We now set $d = \delta$. Then
\[
H_{\delta}^0 = 0, \quad H_{\delta}^1 = 0;
\]
so the equation reduces to the following:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\kappa\lambda\mu \mid \alpha}
\frac
{
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}}\,
\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\,
\sqrt{\smash[b]{H^1_{\alpha\mu}}}
}
{
r_{\alpha}
}
\right\} = 0.
\]

But in general we have (by the first formula of the system established in \Go{\Here-s-2-9}{§~9}):
\[
\begin{split}
  (-1)^{\beta\delta \mid \alpha} f_{\beta\delta\lambda}  \sqrt{\smash[b]{H_{\alpha}}} \sqrt{\smash[b]{H_{\alpha\lambda}}}
+ (-1)^{\delta\alpha \mid \beta}f_{\alpha\delta\lambda} \sqrt{\smash[b]{H_{\beta}}} \sqrt{\smash[b]{H_{\beta\lambda}}} \\
+ (-1)^{\alpha\beta \mid \delta}f_{\alpha\beta\lambda} \sqrt{\smash[b]{H_{\delta}}} \sqrt{\smash[b]{H_{\delta\lambda}}} = 0;
\end{split}
\]
consequently, since $H_{\delta}^0 = 0$,
\[
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}} :
\sqrt{\smash[b]{H^0_{\beta}}}\,
\sqrt{\smash[b]{H^0_{\beta\lambda}}} =
(-1)^{\delta \mid \alpha}f_{\alpha\delta\lambda} :
(-1)^{\delta \mid \beta}f_{\beta\delta\lambda}.
\]
Likewise:
\[
\sqrt{\smash[b]{H^0_{\alpha}}}\,
\sqrt{\smash[b]{H^0_{\alpha\lambda}}} :
\sqrt{\smash[b]{H^0_{\gamma}}}\,
\sqrt{\smash[b]{H^0_{\gamma\lambda}}} =
(-1)^{\delta \mid \alpha}f_{\alpha\delta\lambda} :
(-1)^{\delta \mid \gamma}f_{\gamma\delta\lambda}.
\]
We can therefore write the equation last derived as follows:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\kappa\lambda\mu\delta \mid \alpha}
\frac{f_{\alpha\delta\lambda}\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}}
{r_{\alpha}}
\right\} = 0,
\]
or:
\[
\SumS{\alpha,\beta,\gamma}\left\{
(-1)^{\beta\gamma \mid \alpha}
\frac{f_{\alpha\delta\lambda}\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}}
{r_{\alpha}}
\right\} = 0;
\]
and this must hold when point $1$ denotes either of the two points of contact of the tangent $H_{\delta} = 0$. But we know from the system of equations established in \Go{\Here-s-2-9}{§~9} that the quantities
\[
\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}, \quad
\sqrt{\smash[b]{H^1_{\beta\kappa}}}  \sqrt{\smash[b]{H^1_{\beta\mu}}}, \quad
\sqrt{\smash[b]{H^1_{\gamma\kappa}}} \sqrt{\smash[b]{H^1_{\gamma\mu}}},
\]
quite independently of the position of point $1$, satisfy the relation:
\[
\sum\left\{
(-1)^{\beta\gamma \mid \alpha}
g_{\alpha} f_{\alpha\delta\lambda}
\sqrt{\smash[b]{H^1_{\alpha\kappa}}} \sqrt{\smash[b]{H^1_{\alpha\mu}}}
\right\} = 0.
\]
Now this relation must be identical to the preceding one. Otherwise we could express the quotient
\[
Q = \frac{\sqrt{\smash[b]{H^1_{\alpha\kappa}}}\sqrt{\smash[b]{H^1_{\alpha\mu}}}}
         {\sqrt{\smash[b]{H^1_{\beta\kappa}}}\sqrt{\smash[b]{H^1_{\beta\mu}}}}
\]
\Pg{137} in terms of the coefficients of the two equations; we would therefore obtain the same value whether we substituted the coordinates of one point of contact or the other. But we have
\[
 \frac{\sqrt{\smash[b]{H_{\alpha\kappa}^1}}}{\sqrt{\smash[b]{H_{\beta\kappa}^1}}}
= (-1)^{\delta \mid \alpha\beta}
  \frac{f_{\alpha\delta\kappa}}{f_{\beta\delta\kappa}}
  \frac{\sqrt{\smash[b]{H_{\beta}^1}}}{\sqrt{\smash[b]{H_{\alpha}^1}}}, \quad
 \frac{\sqrt{\smash[b]{H_{\alpha\mu}^1}}}{\sqrt{\smash[b]{H_{\beta\mu}^1}}}
= (-1)^{\delta \mid \alpha\beta}
  \frac{f_{\alpha\delta\mu}}{f_{\beta\delta\mu}}
  \frac{\sqrt{\smash[b]{H_{\beta}^1}}}{\sqrt{\smash[b]{H_{\alpha}^1}}};
\]
and hence:
\[
 Q = \frac{f_{\alpha\delta\kappa} f_{\alpha\delta\mu}}
          {f_{\beta\delta\kappa} f_{\beta\delta\mu}}
     \frac{H_{\beta}^1}{H_{\alpha}^1}.
\]
The quotient $\dfrac{H_{\beta}}{H_{\alpha}}$ would therefore have the same value at one point of contact as at the other. The same would hold for $\dfrac{H_{\gamma}}{H_{\alpha}}$. But this would mean that the two points of contact coincide. Since that is impossible, the two equations cannot differ. The coefficients must therefore agree; i.e., in general we must have
\[
 \frac{r_{\alpha}}{r_{\beta}} = \frac{g_{\beta}}{g_{\alpha}}.
\]
We can therefore set:
\[
 r_{\kappa} = \frac{1}{g_{\kappa}}.
\]
We thus obtain, with the constants fully determined:
\FA{137-63}\[
\tag{63}
 \Psi \sigma_{\kappa}
= \prod_{k=0}^3 \left\{ \sqrt{\smash[b]{H_{\kappa}^k}} \right\}
  \frac{1}{g_{\kappa}} P_{\kappa}.
\]

II. \quad Now let $m = \kappa\lambda$.

In this case the representation of $\Psi \sigma_m$ is similar, except that here a function $Q_{\kappa\lambda}$ of the fourth order takes the place of $P_{\kappa}$. We set up the system of root functions of the third order with index $\kappa\lambda$:
\[
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ H, \quad
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ \overline{H}, \quad
 \sqrt{\smash[b]{H_{\kappa\lambda}}} \ \overline{\overline{H}}, \quad
 \sqrt{\smash[b]{H_{\kappa\mu}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}.
\]
We multiply these by $\dfrac{1}{\sqrt{R}} \sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}}$. Then
\[
 \frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}}}
      {\sqrt{R}}
 = F_{\kappa\lambda}; \quad
 \frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\kappa\mu}}}}
      {\sqrt{R}} H_{\lambda}
 = F_{\kappa\mu} H_{\lambda};
\]
so the multiplication gives the following system:
\[
 F_{\kappa\lambda} H, \quad
 F_{\kappa\lambda} \overline{H}, \quad
 F_{\kappa\lambda} \overline{\overline{H}}, \quad
 F_{\kappa\mu} H_{\lambda}.
\]
From this we see first that the four quantities just set up really are linearly independent and can therefore be used to represent $\Psi \sigma_{\kappa\lambda}$. For there is obviously \Pg{138} no linear equation among $H$, $\overline{H}$, $\overline{\overline{H}}$. But if $F_{\kappa\mu}H_{\lambda}$ were expressible in terms of the quantities $F_{\kappa\lambda}H$ etc., we would have $F_{\kappa\mu}H_{\lambda} = F_{\kappa\lambda}\mathsf{H}$, where $\mathsf{H}$ denotes a homogeneous function of the third order. This equation would have to be an identity, because it is only of the fourth order, whereas the equation relating $x$, $y$, $z$ is of the sixth order. Thus $H_{\lambda}$ would have to be identically divisible by $F_{\kappa\lambda}$, which is not the case.

All four functions last set up, $F_{\kappa\lambda}H$ etc., are of the fourth order and have in common the property that they vanish at all the places $1,\, 2 \cdots 7$, and to the second order at the places $\kappa$, $\lambda$. This property carries over at once to the linear aggregate by which $\Psi \sigma_{\kappa\lambda}$ can be represented. We must have
\[
 \Psi \sigma_{\kappa\lambda}
 = \frac{\sqrt{R^0}}{\sqrt{\smash[b]{H_{\kappa}^0}} \sqrt{\smash[b]{H_{\lambda}^0}}}\,
   Q(x_0,\, y_0,\, z_0)
\]
where $Q(x_0,\, y_0,\, z_0)$ denotes a homogeneous function of the fourth order in $(x_0,\, y_0,\, z_0)$ that vanishes at the places $1,\, 2 \cdots 7$, and to the second order at the places $\kappa$, $\lambda$. This function must also vanish when we set $(x_0,\, y_0,\, z_0) = (x_h,\, y_h,\, z_h)$ $(h = 1,\, 2,\, 3)$. We can give these conditions the following form:
\begin{align*}
 Q(x_h,\, y_h,\, z_h)
&= 0 \quad (h = 1,\, 2,\, 3);   \\
 Q(a_{\alpha}, b_{\alpha}, c_{\alpha})
&= 0 \quad (\alpha \lessgtr \kappa, \lambda),
\end{align*}
and finally
\begin{gather*}
 \frac{\partial}{\partial x} Q(x,\, y,\, z) = 0, \quad
 \frac{\partial}{\partial y} Q(x,\, y,\, z) = 0, \quad
 \frac{\partial}{\partial z} Q(x,\, y,\, z) = 0  \\
\text{for } x = a_{\kappa},\, y = b_{\kappa},\, z = c_{\kappa}
\text{ and for }x = a_{\lambda},\, y = b_{\lambda},\, z = c_{\lambda}.
\end{gather*}
These are $14$ homogeneous linear equations among the $15$ coefficients of the function $Q(x,\, y,\, z)$. The function is therefore determined by these conditions up to a factor independent of $(x_0,\, y_0,\, z_0)$.

We again represent this function by a determinant. Let the first row be:
\[
 x_0^4, \quad x_0^3 y_0, \quad x_0^3 z_0, \quad
 x_0^2 y_0^2, \quad x_0^2 y_0 z_0 \cdots z_0^4.
\]
The next eight rows are to be obtained by replacing $(x_0,\, y_0,$ $z_0)$ in the first row in turn by
\begin{gather*}
 (x_1,\, y_1,\, z_1), \quad
 (x_2,\, y_2,\, z_2), \quad
 (x_3,\, y_3,\, z_3), \quad
 (a_{\alpha},\, b_{\alpha},\, c_{\alpha}), \quad
 (a_{\beta},\, b_{\beta},\, c_{\beta}),   \\
 (a_{\gamma},\, b_{\gamma},\, c_{\gamma}), \quad
 (a_{\delta},\, b_{\delta},\, c_{\delta}), \quad
 (a_{\mu},\, b_{\mu},\, c_{\mu});
\end{gather*}
the next six by differentiating the terms of the first row with respect to $x_0$, $y_0$, $z_0$, and then replacing $(x_0,\, y_0,\, z_0)$ first by $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ and then by $(a_{\lambda},\, b_{\lambda},\, c_{\lambda})$. The last row is therefore:
\[
 0, \quad 0, \quad a_{\lambda}^3, \quad 0, \quad
 a_{\lambda}^2 b_{\lambda} \cdots 4 c_{\lambda}^3.
\]
This determinant is an alternating function of the nine systems of values:
\[
 (x_h,\, y_h,\, z_h)\  (h = 0,\, 1,\, 2,\, 3), \quad
 (a_{\alpha},\, b_{\alpha},\, c_{\alpha})\
 (\alpha \text{ with } \kappa,\, \lambda \text{ excluded}),
\]
\Pg{139} and is of the fourth order in each of them. It is also an alternating function of the two systems of quantities $(a_{\kappa},\, b_{\kappa},\, c_{\kappa})$ and $(a_{\lambda},\, b_{\lambda},\, c_{\lambda})$, and is of the ninth order in each of them. To obtain from it a quantity symmetric with respect to the indices $\alpha$, $\beta$, $\gamma$, $\delta$, $\mu$ on the one hand and $\kappa$, $\lambda$ on the other, we multiply it by the sign:
\[
\epsilon = (-1)^{\alpha \mid \beta\gamma\delta\mu +
\beta \mid \gamma\delta\mu +
\gamma \mid \delta\mu +
\delta \mid \mu +
\kappa \mid \lambda}.
\]
We can then denote the product by $Q_{\kappa\lambda}$. Now $Q_{\kappa\lambda}$ is an alternating function of the four systems of values $(x_h,\, y_h,\, z_h)$; $\Psi\sigma_{\kappa\lambda}$ is to have the same property. It follows that we must set:
\FA{139-64}\[
\tag{64}
\Psi\sigma_{\kappa\lambda} = r_{\kappa\lambda}
\prod^{3}_{k=0}\left\{
\frac{\sqrt{R^{(k)}}}
{\sqrt{\smash[b]{H^{(k)}_{\kappa}}} \sqrt{\smash[b]{H^{(k)}_{\lambda}}}}
\right\}Q_{\kappa\lambda},
\]
where the factor $r_{\kappa\lambda}$ must be independent both of $(x_0,\, y_0,\, z_0)$ and of the other variables, and must therefore be a constant expressible in terms of the parameters.

The form in which we have represented the $28$ odd $\sigma$-functions shows that there are relations among them. Some of these even become determinant identities, valid for unrestricted values of the quantities $(x_h,\, y_h,\, z_h)$ and similar in nature to the relations we found among the determinant expressions $F_{\kappa\lambda}$, $G_{\kappa\lambda}$, and $H_{\kappa}$ by examining the relations among the special $\sigma$-functions.

If we take the relation among the odd $\sigma$ from which we started:
\[
\SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa} f_{\beta\gamma\kappa}
\sigma_{\alpha}\sigma_{\alpha\kappa}\right\} = 0,
\]
then, by substituting the expressions found for the $\sigma$, this becomes
\FA{139-65}\[
\tag{65}
\SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
\rho_{\alpha\kappa}f_{\gamma\delta\kappa} f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
P_{\alpha}Q_{\alpha\kappa}\right\} = 0,
\]
where $\rho_{\alpha\kappa}$ has been put for $r_{\alpha}r_{\kappa}r_{\alpha\kappa}$.

We first assert that this equation is an identity. Suppose that $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$ satisfy the equation $L = 0$, but that $x_0$, $y_0$, $z_0$ are independent quantities, and under this assumption denote the left-hand side of equation~\FR{139-65}{(65)} by $M(x_0,\, y_0,\, z_0)$. Then we must have
\[
M(x_0,\, y_0,\, z_0) = F(x_0,\, y_0,\, z_0)\, L(x_0,\, y_0,\, z_0)
\]
because $M$ always vanishes when the system of values $(x_0,\, y_0,\, z_0)$ is taken to satisfy the equation $L = 0$. The function $F(x_0,\, y_0,\, z_0)$ must be linear, since $P_{\alpha}$ is of the third dimension and $Q_{\alpha\kappa}$ of the fourth, \Pg{140} whereas $L$ is of the sixth dimension. Now $L(x_0,\, y_0,\, z_0)$ does vanish at the places $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$, but only to the first order, since these are not double points of the equation, while $M(x_0,\, y_0,\, z_0)$ vanishes to the second order at these places. The linear function $F(x_0,\, y_0,\, z_0)$ would therefore have to vanish at the three places as well. This is possible only if $F$ -- and hence also $M$ -- vanishes identically.

With this in hand, we can now draw the same conclusion, treating $(x_0$, $y_0,\, z_0)$ and $(x_1,\, y_1,\, z_1)$ as independent quantities; and by continuing in this way we see that equation~\FR{139-65}{(65)} holds when the quantities $(x_h,\, y_h,\, z_h)$, as well as the parameters $(a_{\alpha}, b_{\alpha}, c_{\alpha})$, are treated as independent quantities.

It is also easy to show that the ratios of the quantities $\rho_{\alpha\kappa}$, $\rho_{\beta\kappa}$, $\rho_{\gamma\kappa}$, $\rho_{\delta\kappa}$ do not contain the parameters $a_{\lambda}$, $b_{\lambda}$, $c_{\lambda}$; $a_{\mu}$, $b_{\mu}$, $c_{\mu}$. For suppose the contrary, and interchange $(a_{\lambda}, b_{\lambda}, c_{\lambda})$ in turn with $(x_0,\, y_0,\, z_0)$, $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2), (x_3,\, y_3,\, z_3)\Sic{112}$. The determinant expressions $P_{\alpha}$ and $Q_{\alpha\kappa}$ thereby merely change sign. We would then obtain four, or five with the original one, homogeneous linear equations among the products $P_{\alpha}Q_{\alpha\kappa}$, $P_{\beta}Q_{\beta\kappa}$, $P_{\gamma}Q_{\gamma\kappa}$, $P_{\delta}Q_{\delta\kappa}$, which would obviously have to be independent of one another. This is impossible. Thus the quotient $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ cannot contain the quantities $(a_{\lambda}, b_{\lambda}, c_{\lambda})$. This holds, of course, for all four indices $\lambda$ other than $\alpha$, $\beta$, and $\kappa$. A closer examination of the equation now shows that this quotient cannot depend on $(a_{\alpha}, b_{\alpha}, c_{\alpha})$, $(a_{\beta}, b_{\beta}, c_{\beta})$, $(a_{\kappa}, b_{\kappa}, c_{\kappa})$ either. For if we write the equation in the form:
\begin{multline*}
(-1)^{\beta\gamma\delta \mid \alpha} \frac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}
f_{\gamma\delta\kappa}f_{\delta\beta\kappa} f_{\beta\gamma\kappa}P_{\alpha}Q_{\alpha\kappa}\\
= - \frac{1}{\rho_{\beta\kappa}}
\SumS{\beta,\gamma,\delta}\left\{ (-1)^{\gamma\delta\alpha \mid \beta}
\rho_{\beta\kappa}f_{\delta\alpha\kappa} f_{\delta\gamma\kappa}f_{\alpha\gamma\kappa}
P_{\beta} Q_{\beta\kappa}\right\},
\end{multline*}
then every term on the right-hand side is a homogeneous integral function of the ninth dimension in $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$. It follows that
\[
\frac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}
P_{\alpha} Q_{\alpha\kappa}
\]
is a homogeneous integral function of the ninth dimension in $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$. Since the determinants $P_{\alpha}$ and $Q_{\alpha\kappa}$ have no divisors that would themselves be integral functions of $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$, this function must be divisible by $P_{\alpha}$ and $Q_{\alpha\kappa}$ in such a way that the quotient is again an integral function. Now $P_{\alpha}$ is independent of $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$, whereas $Q_{\alpha\kappa}$ is of the ninth dimension. It follows that $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ is an integral function of the $0$th \Pg{141} dimension in $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$. That is, $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ does not contain $a_{\alpha}$, $b_{\alpha}$, $c_{\alpha}$ at all, nor, of course, does it contain $a_{\beta}$, $b_{\beta}$, $c_{\beta}$.

Thus $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ could at most depend on $(a_{\kappa}, b_{\kappa}, c_{\kappa})$. But this too is impossible, for one can decompose $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ into $\dfrac{\rho_{\alpha\kappa}}{\rho_{\alpha\beta}}$ and $\dfrac{\rho_{\beta\alpha}}{\rho_{\beta\kappa}}$. What precedes shows that both factors are independent of $a_{\kappa}$, $b_{\kappa}$, $c_{\kappa}$; the same therefore holds for $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$. Now the equation that must completely determine this quotient contains, besides the variables and parameters, the alternating signs. But these too disappear as soon as we introduce the determinants alone in place of the quantities $P_{\alpha}$, $Q_{\alpha\kappa}$, etc., and the quantities $f_{\gamma\delta\kappa}$, $f_{\delta\beta\kappa}$, etc. Hence $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ must have a purely numerical value. It obviously follows that $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}} =\dfrac{\rho_{\beta\kappa}}{\rho_{\alpha\kappa}}$ must hold. Now $\dfrac{\rho_{\alpha\kappa}}{\rho_{\beta\kappa}}$ cannot equal $-1$, for then one would obtain $\rho_{\alpha\kappa} = - \rho_{\beta\kappa}$, $\rho_{\alpha\kappa} = - \rho_{\gamma\kappa}$, $\rho_{\beta\kappa} = - \rho_{\gamma\kappa}$, which would entail a contradiction. Hence we must have $\rho_{\alpha\kappa} = \rho_{\beta\kappa}$; i.e., all $21$ quantities $\rho_{\kappa\lambda}$ must have the same value. Now
\[
\rho_{\kappa\lambda} = r_{\kappa}r_{\lambda}r_{\kappa\lambda} = c; \quad
 r_{\kappa} = \frac{1}{g_{\kappa}};
\]
hence we obtain:
\FA{141-66}\begin{gather*}
r_{\kappa\lambda} = \frac{c}{g_{\kappa}g_{\lambda}},   \\
\tag{66}
\Psi\sigma_{\kappa\lambda} =
\frac{c\, Q_{\kappa\lambda}}{g_{\kappa}g_{\lambda}}
\prod^{3}_{k = 0}\left\{
\frac{\sqrt{R^{(k)}}}
{\sqrt{\smash[b]{H^{(k)}_{\kappa}}} \sqrt{\smash[b]{H^{(k)}_{\lambda}}}}
\right\},
\end{gather*}
where $c$ now denotes the same factor for all $21$ functions $\sigma_{\kappa\lambda}$. At the same time we see that the following relation between the determinant expressions $P$ and $Q$ holds identically:
\[
\SumS{\alpha,\beta,\gamma,\delta}
\left\{
(-1)^{\beta\gamma\delta \mid \alpha}f_{\gamma\delta\kappa}
f_{\delta\beta\kappa}f_{\beta\gamma\kappa}
P_{\alpha}Q_{\alpha\kappa}
\right\} = 0.
\]

III. \quad Let $m = \kappa\lambda\mu$.

For the even $\sigma$-functions, we cannot set up expressions of exactly analogous form. The situation here is similar to that in the theory of Abelian functions of two arguments, \Pg{142} where the quotients $\dfrac{\sigma_{\kappa\lambda}}{\sigma_0}$ are likewise represented in a form quite different from that of the quantities $\dfrac{\sigma_{\kappa}}{\sigma_0}$ (there we use $\sigma_m$ to mean the function $\Theta (u,\, u';$ $\mu^{m\epsilon},\, \nu^{m\epsilon})$ or a function that differs from it only by a constant factor we may choose arbitrarily).

For $m = \kappa\lambda\mu$ we set up the following root functions:
\begin{gather*}
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}, \quad
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\lambda\kappa}}}, \quad
\sqrt{\smash[b]{H_{\mu}}}    \sqrt{\smash[b]{H_{\mu\kappa}}} \sqrt{\smash[b]{H_{\mu\lambda}}},\\
\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}.
\end{gather*}

We multiply all of these by the factor:
\[
\frac{\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}}{R}.
\]

Since the product of this factor and $\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\kappa\lambda}}} \sqrt{\smash[b]{H_{\kappa\mu}}}$ is equal to $F_{\kappa\lambda} F_{\kappa\mu}$, we obtain the following system:
\[
F_{\kappa\lambda}F_{\kappa\mu}, \quad
F_{\lambda\mu}F_{\lambda\kappa}, \quad
F_{\mu\kappa}F_{\mu\lambda}, \quad
\frac{H_{\kappa}H_{\lambda}H_{\mu}}{R},
\]
whose individual quantities are easily seen to be linearly independent of one another. For there is obviously no relation among the first three terms, which are quadratic functions of $x$, $y$, $z$ that vanish at the points $\kappa$, $\lambda$, $\mu$. But since
\[
H_{\kappa}H_{\lambda}G_{\kappa\lambda} = RF_{\kappa\lambda},
\]
we can give the last one the form:
\[
\frac{H_{\mu}F_{\kappa\lambda}}{G_{\kappa\lambda}}.
\]
If this could be expressed in terms of the first three, there would have to be an equation of the form:
\[
H_{\mu}F_{\kappa\lambda} = G_{\kappa\lambda}\overline{G},
\]
where $\overline{G}$ denotes a homogeneous quadratic function. Since this equation is only of the fourth order, it would have to be an identity. Thus $H_{\mu}$ would have to be divisible by $G_{\kappa\lambda}$, which is not the case. The function $\Psi\sigma_{\kappa\lambda\mu}$ must therefore be representable in the form:
\[
\Psi\sigma_{\kappa\lambda\mu} =
\frac{R^0}
{\sqrt{\smash[b]{H^0_{\kappa}}} \sqrt{\smash[b]{H^0_{\lambda}}} \sqrt{\smash[b]{H^0_{\mu}}}}\,
\left\{ G(x_0,\, y_0,\, z_0)
 + C\, \frac{H^0_{\kappa} H^0_{\lambda} H^0_{\mu}}{R^0}
\right\},
\]
where $G(x_0,\, y_0,\, z_0)$ denotes a quadratic function that vanishes at the points $\kappa$, $\lambda$, $\mu$. This expression for $\Psi\sigma_{\kappa\lambda\mu}$ must further be determined \Pg{143} so that it vanishes when we set $(x_0,\, y_0,\, z_0) = (x_h,\, y_h,\, z_h)\, (h = 1,\, 2,\, 3)$. To this end we form a determinant of order six whose first row is formed by the quantities
\[
x_0^2, \quad
x_0 y_0, \quad
x_0 z_0, \quad
y_0^2, \quad
y_0 z_0, \quad
z_0^2.
\]
The subsequent rows are to be obtained from this one by replacing $(x_0,\, y_0,$ $z_0)$ in turn by
\[
(x_1,\, y_1,\, z_1), \quad
(x_2,\, y_2,\, z_2), \quad
(a_{\kappa},\, b_{\kappa},\, c_{\kappa}), \quad
(a_{\lambda},\, b_{\lambda},\, c_{\lambda}), \quad
(a_{\mu},\, b_{\mu},\, c_{\mu}).
\]
To make this determinant symmetric with respect to the indices $\kappa$, $\lambda$, $\mu$, we multiply it by the sign
\[
\epsilon = (-1)^{\kappa \mid \lambda\mu + \lambda\mid \mu}
\]
and denote the product by
\[
G(0,\, 1,\, 2)_{\kappa\lambda\mu}.
\]
By $G(0,\, 1,\, 3)_{\kappa\lambda\mu}$ we shall then mean the quantity obtained from $G(0,\, 1,\, 2)_{\kappa\lambda\mu}$ by interchanging the system of values $(x_2,\, y_2,\, z_2)$ with $(x_3,\, y_3,\, z_3)$, and so forth. We then obviously have:
\begin{align*}
&G(0,\, 1,\, 2) = - G(1,\, 0,\, 2), \\
&G(0,\, 0,\, 2) = 0, \text{ etc.}
\end{align*}
It must then be possible to put the function $G(x_0,\, y_0,\, z_0)$ in the form:
\[
G(x_0,\, y_0,\, z_0) =
a\, G(0,\, 2,\, 3)_{\kappa\lambda\mu} +
b\, G(0,\, 3,\, 1)_{\kappa\lambda\mu} +
c\, G(0,\, 1,\, 2)_{\kappa\lambda\mu},
\]
where $a$, $b$, $c$ denote coefficients independent of $(x_0,\, y_0,\, z_0)$. These coefficients must be determined so that the expression
\[
G(x_0,\, y_0,\, z_0) +
C\, \frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
\]
vanishes when $(x_0,\, y_0,\, z_0)$ is set equal to one of the other three systems of values. We thus obtain:
\[
G(x_1,\, y_1,\, z_1) +
C\, \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1} = 0.
\]
On the other hand, since $G(0,\, 3,\, 1)_{\kappa\lambda\mu}$ and $G(0,\, 1,\, 2)_{\kappa\lambda\mu}$ vanish when we set $(x_0$, $y_0,\, z_0) = (x_1,\, y_1,\, z_1)$, we have:
\[
G(x_1,\, y_1,\, z_1) = a\, G(1,\, 2,\, 3)_{\kappa\lambda\mu}.
\]
We can therefore set:
\begin{align*}
 C &= G(1,\, 2,\, 3)_{\kappa\lambda\mu},\\
 a &= - \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1}.
\end{align*}
\Pg{144} In the same way we obtain:
\begin{align*}
 b &= - \frac{H^2_{\kappa}H^2_{\lambda}H^2_{\mu}}{R^2},\\
 c &= - \frac{H^3_{\kappa}H^3_{\lambda}H^3_{\mu}}{R^3}.
\end{align*}

We denote the function obtained in this way by $R_{\kappa\lambda\mu}$:
\FA{144-67}\[
\tag{67}
\left\{
\begin{aligned}
R_{\kappa\lambda\mu} &= \frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
G(1,\, 2,\, 3)_{\kappa\lambda\mu} - \frac{H^1_{\kappa}H^1_{\lambda}H^1_{\mu}}{R^1}
G(2,\, 3,\, 0)_{\kappa\lambda\mu}\\
&+ \frac{H^2_{\kappa}H^2_{\lambda}H^2_{\mu}}{R^2}
G(3,\, 0,\, 1)_{\kappa\lambda\mu} -
\frac{H^3_{\kappa}H^3_{\lambda}H^3_{\mu}}{R^3}
G(0,\, 1,\, 2)_{\kappa\lambda\mu}\\
&= \sum\left\{±\frac{H^0_{\kappa}H^0_{\lambda}H^0_{\mu}}{R^0}
G(1,\, 2,\, 3)_{\kappa\lambda\mu}\right\},
\end{aligned}
\right.
\]
in which sum each term is obtained from the preceding one by cyclic interchange of the systems of values $(x_0,\, y_0,\, z_0) \cdots (x_3,\, y_3,\, z_3)$ and a change of sign. In this formula the quantity $R$ denotes the cube root of the product of all seven quantities $H_{\alpha}$:
\[
R = \sqrt[3]{H_1 H_2 H_3 H_4 H_5 H_6 H_7};
\]
it can, however, also be represented rationally.

Since $R_{\kappa\lambda\mu}$ is obviously an alternating function of the four systems of values, we now obtain:
\FA{144-68}\[
\tag{68}
\Psi\sigma_{\kappa\lambda\mu} = c \prod^{3}_{k=0}\Sic{114}\left\{
\frac{R^{(k)}}{\sqrt{\smash[b]{H^{(k)}_{\kappa}}}
\sqrt{\smash[b]{H^{(k)}_{\lambda}}} \sqrt{\smash[b]{H^{(k)}_{\mu}}}}\right\}\,
R_{\kappa\lambda\mu},
\]
where $c$ denotes a factor independent of all the systems of values. It may, however, still depend on the index $\kappa\lambda\mu$.

IV. \quad $m = 0$.

Here we start from the system:
\[
\sqrt{\smash[b]{H_{\kappa}}}\sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\kappa\lambda}}},\
\sqrt{\smash[b]{H_{\lambda}}}\sqrt{\smash[b]{H_{\mu}}} \sqrt{\smash[b]{H_{\lambda\mu}}}, \
\sqrt{\smash[b]{H_{\mu}}}\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\mu\kappa}}}, \
\sqrt{\smash[b]{H_{\kappa\lambda}}}\sqrt{\smash[b]{H_{\lambda\mu}}} \sqrt{\smash[b]{H_{\mu\kappa}}},
\]
or:
\[
\sqrt{R}F_{\kappa\lambda}, \quad
\sqrt{R}F_{\lambda\mu}, \quad
\sqrt{R}F_{\mu\kappa}, \quad
\sqrt{R}\frac{F_{\kappa\lambda}F_{\kappa\mu}G_{\lambda\mu}}
{H_{\kappa}}.
\]
These quantities can be shown to be linearly independent in the same simple way as before. It must therefore be possible to represent any root function of the third order with index $0$ in the form:
\[
\sqrt{R}\frac{(Ax + By + Cz)H_{\kappa} + DF_{\kappa\lambda}F_{\kappa\mu}G_{\lambda\mu}}{H_{\kappa}}.
\]
\Pg{145} The numerator of this quotient is a homogeneous function of the fourth order that vanishes at all the double points, but to the second order at the place $\kappa$. Here the index $\kappa$ has been singled out, but we can represent the same function in the three forms:
\[
 \sqrt{R}\, \frac{G_1}{H_{\kappa}}, \quad
 \sqrt{R}\, \frac{G_2}{H_{\lambda}}, \quad
 \sqrt{R}\, \frac{G_3}{H_{\mu}},
\]
and therefore also in the form:
\[
 \sqrt{R}\, \frac{AG_1 + BG_2 + CG_3}
               {AH_{\kappa}+ BH_{\lambda}+ CH_{\mu}}
\]
where $A$, $B$, $C$ denote arbitrary coefficients, and $G_1$, $G_2$, $G_3$ denote homogeneous functions of the fourth order, all of which vanish at the seven double points. We can thus introduce as denominator an arbitrary linear function of the quantities $H$, $\overline{H}$, $\overline{\overline{H}}$, for example the one on which we made the lower limits of the integrals depend. It is then clear that the numerator must also vanish at the four points $(a_h,\, b_h,\, c_h)\, (h = 0,\, 1,\, 2,\, 3)$. For
\[
 (AG_1 + BG_2 + CG_3)H_{\kappa} = \mathsf{H} G_1;
\]
if we now set $(x,\, y,\, z) = (a_h,\, b_h,\, c_h)$, we have $\mathsf{H} = 0$, while $H_{\kappa}$ is nonzero (unless we make a special choice of the points $(a_h,\, b_h,\, c_h)$). It follows that we can represent any root function of the third order with index $0$ in the form:
\[
 \sqrt{R}\, \frac{G}{\mathsf{H}},
\]
where $G$ denotes a homogeneous function of the fourth order that vanishes at the seven double points and at the four points $(a_h,\, b_h,\, c_h)$ $(h = 0,\, 1,\, 2,\, 3)$. For the function $\Psi\sigma_0$ there is now the additional condition that it must vanish at three further places: $(x_1,\, y_1,\, z_1)$, $(x_2,\, y_2,\, z_2)$, $(x_3,\, y_3,\, z_3)$. These $14$ conditions, all of exactly the same kind, define the function up to a factor independent of $(x_0,\, y_0,\, z_0)$. We must form a function of the fourth order in the form of a determinant whose $15$ rows are obtained from the row
\[
 x^4, \quad x^3 y, \quad x^3 z \cdots z^4
\]
by substituting for $x$, $y$, $z$ the quantities
\begin{gather*}
 (x_h,\, y_h,\, z_h)\, (h = 0,\, 1,\, 2,\, 3), \quad
 (a_h,\, b_h,\, c_h)\, (h = 0,\, 1,\, 2,\, 3),   \\
 (a_{\alpha}, b_{\alpha}, c_{\alpha})\, (\alpha = 1,\, 2 \cdots 7\Sic{115}).
\end{gather*}
We take this determinant, which is an alternating function of all $15$ systems of quantities, to be affected in addition with an alternating sign. The product is then independent of the indices and can be denoted by $S_0$. Since $\Psi\sigma_0$ is to be an alternating function, we must set: \Pg{146}
\FA{146-68}\[
\tag{68}
\Psi\sigma_0 = c \prod^{3}_{k=0}\left\{
\frac{\sqrt{R^{(k)}}}{\mathsf{H}^{(k)}}\right\}\, S_0,
\]
where $c$ denotes a constant. This is therefore the only case in which we have included the lower limits of the integrals in the expression for $\Psi\sigma_m$. Even here it is immediately clear from the way the expression is formed that a change in the lower limits has no effect on the function $\sigma_0$, provided only that the new lower limits are chosen so that the corresponding points of the curve $M = 0$ lie on a straight line.

\setcounter{footnote}{0}\PaperStart{4}{Supplement. On the hyperelliptic functions of three variables}
\PartTitle{\Pg{147}Supplement.}{On the hyperelliptic functions of three variables.}
The general derivations rest on the assumption that none of the even $\Theta$-functions vanishes when the arguments vanish, and hence that all $36$ quantities $c_0$, $c_{\kappa\lambda\mu}$ are nonzero. For the sake of completeness let us now look at the case in which one of these $36$ constants is zero.

If $c_{\kappa\lambda\mu} = 0$, we set $\kappa\lambda\mu = \epsilon$ and denote the indices $\kappa$, $\lambda$, $\mu$, $\beta\gamma\delta$, $\gamma\delta\alpha$, $\delta\alpha\beta$, $\alpha\beta\gamma$, in any order, by $1',\, 2',\, 3'\cdots 7'$. If $a$ then denotes any combination of the new primitive indices and we set $\Theta_{\epsilon a} = \overline{\, \Theta}_a$, then $\overline{\, \Theta}_0$, $\overline{\, \Theta}_{\kappa'\lambda'\mu'}$ again denote all the even theta functions, and $\overline{\, \Theta}_{\kappa'}$ and $\overline{\, \Theta}_{\kappa'\lambda'}$ all the odd theta functions, and we have $\overline{\, \Theta}_0 = 0$ when the arguments are set equal to zero. The case in which one of the $35$ quantities $c_{\kappa\lambda\mu}$ has the value zero can therefore always be reduced, by changing the system of primitive indices, to the case where $c_0 = 0$.

We therefore assume that $c_0 = 0$, while the other $35$ quantities $c_{\kappa\lambda\mu}$ are different from $0$. In all other respects, the relations among the theta functions established on \Go{\Here-p-23}{pp.~23} and \Go{\Here-p-25}{25} obviously remain in force. Thus:
\FA{147-1}\begin{gather*}
\tag{1}
\begin{split}
\sum^{7}_{\alpha=0}\!\left[(-1)^{(k\alpha,l\alpha,m\alpha)}
 \Theta(v+w\cdots)_{klm\alpha}
 \Theta(v-w\cdots)_{m\alpha}
 \Theta(u+v\cdots)_{k\alpha}
 \Theta(u-v\cdots)_{l\alpha}\right]\\
 = 0,
\end{split}   \\
\FArow{147-2}\tag{2}
\sum^{7}_{\alpha=0}\left[(-1)^{(k\alpha,l\alpha,m\alpha)}
c_{klm\alpha}
c_{m\alpha}
\, \Theta_{k\alpha}
\, \Theta_{l\alpha}\right] = 0.
\end{gather*}

The equation just set up differs from the earlier one only when the index $kl$ is even, and hence either $= 0$ or $= \kappa\lambda\mu$. We therefore obtain the equations characteristic of this case by setting $l = k$ or $l = k\kappa\lambda\mu\Sic{116}$: \Pg{148}
\FA{148-3}\begin{gather*}
\tag{3}
\sum^{7}_{\alpha=0}\left[
(-1)^{m\alpha \mid k\alpha} c^2_{m\alpha} \, \Theta^2_{k\alpha}
\right] = 0, \\
\FArow{148-4}\tag{4}
\sum^{7}_{\alpha=0}\left[
(-1)^{(k\alpha,k\alpha\kappa\lambda\mu,m\alpha)}
c_{m\alpha\kappa\lambda\mu}
c_{m\alpha}
\, \Theta_{k\alpha}
\, \Theta_{k\alpha\kappa\lambda\mu}
\right] = 0.
\end{gather*}
From the last equation it follows that the three products
\[
\, \Theta_{\kappa}\, \Theta_{\lambda\mu}, \quad
\, \Theta_{\lambda}\, \Theta_{\mu\kappa}, \quad
\, \Theta_{\mu}\, \Theta_{\kappa\lambda}
\]
and, more generally,
\FA{148-5}\[
\tag{5}
\, \Theta_{k\kappa}\, \Theta_{k\lambda\mu}, \quad
\, \Theta_{k\lambda}\, \Theta_{k\mu\kappa}, \quad
\, \Theta_{k\mu}\, \Theta_{k\kappa\lambda}
\]
are always linked by a homogeneous linear equation; the same holds for the three products
\FA{148-6}\[
\tag{6}
\, \Theta_{k\alpha\beta}\, \Theta_{k\gamma\delta}, \quad
\, \Theta_{k\beta\gamma}\, \Theta_{k\alpha\delta}, \quad
\, \Theta_{k\gamma\alpha}\, \Theta_{k\beta\delta}.
\]

Let us now denote the initial terms of the odd functions $\Theta_{\kappa}$, $\Theta_{\lambda\mu}$ by $u_{\kappa}$, $u_{\lambda\mu}$, and the initial term of the even function $\Theta_0$, which is a homogeneous quadratic function of the arguments, by $w_0$.

By setting $k = \delta$ in \FR{148-6}{(6)}, we obtain a homogeneous linear equation among:
\[
\, \Theta_{\alpha}\, \Theta_{\beta\gamma\delta}, \quad
\, \Theta_{\beta}\, \Theta_{\gamma\alpha\delta}, \quad
\, \Theta_{\gamma}\, \Theta_{\alpha\beta\delta}.
\]
The same equation must hold among the initial terms of these functions:
\[
c_{\beta\gamma\delta}u_{\alpha}, \quad
c_{\gamma\alpha\delta}u_{\beta}, \quad
c_{\alpha\beta\delta}u_{\gamma}.
\]
Thus a linear equation holds among the three homogeneous linear functions of the arguments $u_{\alpha}$, $u_{\beta}$, $u_{\gamma}$. We can state this as follows:

I. \quad The seven straight lines $u_{\kappa} = 0$ $(\kappa = 1,\, 2\cdots 7)$ all pass through one point. We denote this point by $(0)$.

If we further set $k = \delta\mu$ in system \FR{148-5}{$(5)$}, we obtain an equation among
\[
\, \Theta_{\kappa\delta\mu}\, \Theta_{\delta\lambda}, \quad
\, \Theta_{\lambda\delta\mu}\, \Theta_{\delta\kappa}, \quad
\, \Theta_{\kappa\delta\lambda\mu}\, \Theta_{\delta}.
\]
If we again go back to the initial terms, this gives a homogeneous linear equation among $u_{\delta\lambda}$, $u_{\delta\kappa}$, $u_{\delta}$. From this it is apparent that:

II. \quad The seven straight lines $u_{\kappa} = 0$ and $u_{\alpha\kappa} = 0$ $(\alpha = 1,\, 2\cdots 7$, but $\lessgtr\kappa)$ meet at one point. We denote it by $(\kappa)$.

Finally, we set $k = \kappa\lambda$ in system \FR{148-5}{$(5)$}. A homogeneous linear equation then follows among
\[
\, \Theta_{\lambda}\, \Theta_{\kappa\mu}, \quad
\, \Theta_{\kappa}\, \Theta_{\lambda\mu}, \quad
\, \Theta_{\kappa\lambda\mu}\, \Theta_0.
\]
It follows from this that an equation of the same kind must hold among the three quadratic functions: \Pg{149}
\[
u_\kappa u_{\lambda\mu}, \quad u_\lambda u_{\kappa\mu}, \quad w_0.
\]
This shows that the two straight lines $u_\kappa = 0$, $u_\lambda = 0$ meet on the conic $w_0 = 0$, as do the straight lines $u_\kappa = 0$ and $u_{\kappa \mu} = 0$. Thus we see that:

III. \quad The eight points $(0),\, (1),\, (2) \cdots (7)$ thus defined lie on the conic $w_0 = 0$.

These three theorems sufficiently characterize the positions of the $28$ straight lines $u_\kappa = 0$, $u_{\kappa \lambda} = 0$ relative to one another and to the conic $w_0 = 0$. The straight lines are the \Example{66}lines joining eight points of the conic: $u_\kappa = 0$ is the line joining the points $(0)$ and $(\kappa)$, and $u_{\kappa \lambda} = 0$ is the line joining the points $(\kappa)$ and $(\lambda)$. We now choose a particular coordinate system. Let $v = 0$ be the tangent to the conic at the point $(0)$, $v'' = 0$ any other tangent, and $v' = 0$ the line joining the two points of contact. We can then give the equation of the conic the form:
\[
vv''-v'^2 = 0.
\]
For the points on the conic we then have:
\[
\frac{v'}{v}=p, \quad \frac{v''}{v}=p^2;
\]
and to each point of the curve there corresponds one value of $p$, and conversely; in particular, the value $p = \infty$ corresponds to the point (0). We denote the values of $p$ corresponding to the remaining points $(1),\, (2) \cdots (7)$ by $a_1,\, a_2 \cdots a_7$. The line joining the points (0) and $(\kappa)$ then has the equation $a_\kappa v - v' = 0$, and the line joining the points $(\kappa)$ and $(\lambda)$ has the equation $a_\kappa a_\lambda v - (a_\kappa + a_\lambda )v' + v'' = 0$; we can therefore set
\FA{149-7}\[
\tag{7}
 w_0 = l_0 (vv'' - v'^2 ), \quad
 u_\kappa = l_\kappa v_\kappa, \quad
 u_{\kappa \lambda} = l_{\kappa \lambda} v_{\kappa \lambda};
\]
where
\FA{149-8}\[
\tag{8}
 v_\kappa = a_\kappa v - v'; \quad
 v_{\kappa \lambda} = a_\kappa a_\lambda v
 - (a_\kappa + a_\lambda) v' + v''
\]
and $l_0$, $l_\kappa$, $l_{\kappa \lambda}$ denote constants still to be determined more precisely.

We can arrange for two of the seven quantities $a_\kappa$ to take arbitrarily prescribed values. For example, we can make $a_1 = 0$ by letting the line $v'' = 0$ coincide with the tangent at the point (1). We can then still multiply $v$, $v'$, $v''$ by three constants $a$, $b$, $c$, which must, however, satisfy the condition $ac = b^2$ so that the equation of the conic remains unchanged. In this way we can make $a_2 = 1$; the remaining quantities $a_3,\, a_4 \cdots a_7$ are then the essential constants of the system. We therefore suppose that two of these quantities have been chosen arbitrarily; this completely determines the whole system of quantities $a_1,\, a_2 \cdots a_7$. There remains one change that one can \Pg{150} make without altering the equations of the straight lines or of the conic: one can multiply all three quantities $v$, $v'$, $v''$ by one and the same factor $k$. This takes $v_\kappa$ and $v_{\kappa \lambda}$ into $v_{\kappa}' = kv_\kappa$, $v_{\kappa \lambda}' = kv_{\kappa \lambda}$, and $w_0$ into $w_0'= k^2 w_0$; the factors $l_0$, $l_\kappa$, $l_{\kappa \lambda}$ are thus replaced by the following: $l_0' = l_0 k^2$, $l_\kappa' = l_\kappa k$, $l_{\kappa \lambda}' = l_{\kappa \lambda} k$. We shall also choose this factor $k$; each of the quotients $\dfrac{l_\kappa}{l_0}$, $\dfrac{l_{\kappa \lambda}}{l_0}$, $\dfrac{c_{\kappa \lambda \mu}}{l_0}$ must then be expressible in terms of $a_1,\, a_2 \cdots a_7$ alone.

In equation~\FR{148-4}{(4)} we set $k = \kappa$, $m = \gamma \delta$ in one case, and $k = \gamma$, $m = \kappa \delta$ in the other. We then obtain the two formulas:
\begin{align*}
&\sum_{\alpha = 0}^7 \left[ (-1)^{(\alpha \kappa, \alpha \lambda \mu,
  \alpha \gamma \delta )} c_{\alpha \gamma \delta \kappa \lambda \mu}
  c_{\alpha \gamma \delta} \, \Theta_{\alpha \kappa} \, \Theta_{\alpha \lambda \mu}\right] = 0,   \\
&\sum_{\alpha = 0}^7 \left[ (-1)^{(\alpha \gamma, \alpha \gamma \kappa \lambda \mu,
  \alpha \delta \kappa )} c_{\alpha \delta \lambda \mu} c_{\alpha \delta \kappa}
  \, \Theta_{\alpha \gamma} \, \Theta_{\alpha \gamma \kappa \lambda \mu}\right] = 0,
\end{align*}
which, on omitting the vanishing terms and duly simplifying the signs, reduce to the following:
\begin{gather*}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} \, \Theta_0 \, \Theta_{\kappa \lambda \mu}
+ (-1)^{\lambda \mid \mu} c_{\alpha \beta \lambda} c_{\gamma \delta \lambda}
\, \Theta_{\kappa \lambda} \, \Theta_{\mu} + (-1)^{\mu \mid \lambda} c_{\alpha \beta \mu}
c_{\gamma \delta \mu} \, \Theta_{\kappa \mu} \, \Theta_{\lambda} = 0,   \\
c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} \, \Theta_{\alpha \gamma}
\, \Theta_{\beta \delta} - c_{\beta \delta \kappa} c_{\alpha \gamma \kappa}
\, \Theta_{\beta \gamma} \, \Theta_{\alpha \delta} = (-1)^{\alpha \mid \beta + \gamma \mid \delta}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} \, \Theta_0 \, \Theta_{\kappa \lambda  \mu}.
\end{gather*}
From this we obtain:
\begin{align*}
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\kappa \lambda \mu} l_0 (v v'' - v'^2)
&+ (-1)^{\lambda \mid \mu} c_{\alpha \beta \lambda} c_{\gamma \delta \lambda}
l_{\kappa \lambda} l_\mu v_{\kappa \lambda} v_\mu   \\
&+ (-1)^{\mu \mid \lambda}
c_{\alpha \beta \mu} c_{\gamma \delta \mu} l_{\kappa \mu} l_\lambda v_{\kappa \mu} v_\lambda = 0;
\end{align*}
\begin{align*}
c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} l_{\alpha \gamma}
l_{\beta \delta} v_{\alpha \gamma} v_{\beta \delta}
&- c_{\beta \delta \kappa} c_{\alpha \gamma \kappa} l_{\beta \gamma}
l_{\alpha \delta} v_{\beta \gamma} v_{\alpha \delta} \\
&= (-1)^{\alpha \mid \beta + \gamma \mid \delta} c_{\alpha \beta \kappa}
c_{\gamma \delta \kappa} c_{\kappa \lambda \mu} l_0 (v v'' - v'^2 ).
\end{align*}

In the first formula we set $v_\lambda = 0$, and hence $v' = a_\lambda v$. Then
\[
 v_\mu = (a_\mu - a_\lambda )v, \quad
 v_{\kappa \lambda} = v'' - a_{\lambda}^2 v, \quad
 vv''-v'^2 = v(v'' - a_\lambda^2 v).
\]
We therefore obtain:
\[
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\lambda \mu \kappa} l_0
= (-1)^{\lambda \mid \mu} (a_\lambda - a_\mu )c_{\alpha \beta \lambda}
c_{\gamma \delta \lambda} l_{\kappa \lambda} l_{\mu}.
\]
In the second we set $v_{\beta \gamma} = 0$, and hence $v'' = -a_\beta a_\gamma v + (a_\beta + a_\gamma )v'$. Then
\begin{gather*}
v_{\alpha \gamma} = (a_\alpha - a_\beta )(a_\gamma v - v'), \quad
v_{\beta \delta} = (a_\delta - a_\gamma )(a_\beta v - v'),   \\
vv'' - v'^2 = - (a_\gamma v - v')(a_\beta v - v');
\end{gather*}
hence
\[
c_{\alpha \beta \kappa} c_{\gamma \delta \kappa} c_{\lambda \mu \kappa} l_0
= (-1)^{\alpha \mid \beta + \gamma \mid \delta} (a_{\alpha} - a_\beta ) (a_{\gamma}
- a_{\delta}) c_{\beta \gamma \kappa} c_{\alpha \delta \kappa} l_{\alpha \gamma} l_{\beta \delta}.
\]
We now introduce the following notation:
\FA{150-9}\[
\tag{9}
(-1)^{\kappa \mid \lambda}(a_{\kappa} - a_{\lambda}) = a_{\kappa \lambda}.
\]
\Pg{151} Since $(-1)^{\kappa \mid \lambda}$ is an alternating sign, $a_{\lambda\kappa} = a_{\kappa\lambda}$. The two relations we have obtained are then:
\FA{151-10}\begin{align*}
\tag{10}
c_{\alpha\beta\kappa}c_{\gamma\delta\kappa} c_{\lambda\mu\kappa}l_0
&=
a_{\lambda\mu}c_{\alpha\beta\lambda}c_{\gamma\delta\lambda} l_{\kappa\lambda}l_{\mu},
\\
\FArow{151-11}\tag{11}
c_{\alpha\beta\kappa}c_{\gamma\delta\kappa} c_{\lambda\mu\kappa}l_0
&=
a_{\alpha\beta}a_{\gamma\delta}c_{\beta\gamma\kappa}
c_{\alpha\delta\kappa}l_{\alpha\gamma}l_{\beta\delta}.
\end{align*}
If one interchanges $\kappa$ and $\lambda$ in the first formula and multiplies the resulting formula by the original one, one obtains:
\FA{151-12}\[
\tag{12}
c^2_{\kappa\lambda\mu} l^2_0 =
a_{\kappa\mu}a_{\lambda\mu} l^2_{\kappa\lambda} l^2_{\mu}.
\]
If instead one interchanges $\kappa$, $\lambda$, $\mu$ cyclically and multiplies the three formulas thus obtained, one obtains:
\FA{151-13}\[
\tag{13}
c^3_{\kappa\lambda\mu} l^3_0 =
a_{\kappa\lambda} a_{\kappa\mu} a_{\lambda\mu} l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}
l_{\kappa} l_{\lambda} l_{\mu}.
\]
Dividing the two equations gives:
\[
c_{\kappa\lambda\mu}l_0 =
\frac{a_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu} l_{\kappa} l_{\lambda}}
{l_{\kappa\lambda}l_{\mu}}
=
\frac{a_{\kappa\lambda} l^2_{\kappa} l^2_{\lambda}}
{l^2_{\kappa\lambda}} \cdot
\frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
{l_{\kappa}l_{\lambda}l_{\mu}}.
\]
Written in this form, the equation shows that the quotient
\[
\frac{a_{\kappa\lambda} l^2_{\kappa} l^2_{\lambda}}
{l^2_{\kappa\lambda} l^2_0} = r
\]
must have a value independent of the indices $\kappa$, $\lambda$. We can set this value $r$ equal to $1$ by choosing the arbitrary factor $k$ mentioned above. We then obtain:
\FA{151-14}\begin{gather*}
\tag{14}
a_{\kappa\lambda} =
\frac{l^2_{\kappa\lambda} l^2_0}{l^2_{\kappa} l^2_{\lambda}};
\\
\FArow{151-15}\tag{15}
\frac{c_{\kappa\lambda\mu}}{l_0} =
\frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
{l_{\kappa} l_{\lambda} l_{\mu}}.
\end{gather*}
We substitute these expressions for the quantities $a_{\kappa\lambda}$ and $c_{\kappa\lambda\mu}$ in the two equations~\FR{151-10}{(10)} and \FR{151-11}{(11)}. They then become relations among the quantities $l$ alone:
\FA{151-16}\begin{gather*}
\tag{16}
\frac{l_{\alpha\kappa}l_{\beta\kappa}l_{\gamma\kappa} l_{\delta\kappa} l_{\lambda\kappa}l_{\mu\kappa}}
{l^3_{\kappa}} =
\frac{l_{\alpha\lambda}l_{\beta\lambda}l_{\gamma\lambda} l_{\delta\lambda}l_{\kappa\lambda}l_{\mu\lambda}}
{l^3_{\lambda}},
\\
\FArow{151-17}\tag{17}
\frac{l_{\alpha\beta}l_{\alpha\gamma}l_{\alpha\delta}l_{\beta\gamma} l_{\beta\delta}l_{\gamma\delta}}
{l_{\kappa\lambda}l_{\kappa\mu}l_{\lambda\mu}} =
\frac{l^2_{\alpha}l^2_{\beta}l^2_{\gamma}\Sic{118}l^2_{\delta}}
{l_{\kappa}l_{\lambda}l_{\mu}l^2_0}.
\end{gather*}
We now denote by $L_{\kappa}$ the product of all six quantities $l_{\alpha\kappa}$ obtained by taking for $\alpha$ the six primitive indices other than $\kappa$, and by $L$ the product of all $21$ quantities $l_{\kappa\lambda}$. From this definition it follows identically that:
\FA{151-18}\begin{gather*}
\tag{18}
L^2 = L_1 L_2 \cdots L_7,
\\
\FArow{151-19}\tag{19}
\frac{l_{\alpha\beta}l_{\alpha\gamma}l_{\alpha\delta}
l_{\beta\gamma} l_{\beta\delta}l_{\gamma\delta}}
{l_{\mu\lambda}l_{\mu\kappa}l_{\kappa\lambda}}=
\frac{L}{L_{\kappa}L_{\lambda}L_{\mu}}.
\end{gather*}
\Pg{152} The two equations~\FR{151-16}{(16)} and \FR{151-17}{(17)} accordingly become:
\FA{152-20}\[
\tag{20}
\frac{L_{\kappa}} {l^3_{\kappa}} =
\frac{L_{\lambda}} {l^3_{\lambda}}; \quad
\frac{L} {L_{\kappa}L_{\lambda}L_{\mu}} =
\frac{l^2_{\alpha}l^2_{\beta}l^2_{\gamma}l^2_{\delta}}
{l_{\kappa}l_{\lambda}l_{\mu}l^2_0}.
\]
From the first of these equations it follows that:
\FA{152-21}\[
\tag{21}
L_{\kappa} = ml_{\kappa}^3,
\]
where $m$ denotes a quantity independent of the index $\kappa$; from the second it then follows that:
\FA{152-22}\[
\tag{22}
L = \frac{m^3}{l_0^2} l_{\alpha}^2 l_{\beta}^2 l_{\gamma}^2\Sic{119} l_{\delta}^2 l_{\kappa}^2\Sic{120} l_{\lambda}^2 l_{\mu}^2
= \frac{m^3 l^2}{l_0^2},
\]
if by $l$ we mean the product of the seven quantities $l_\alpha$. Now since $L^2$ is equal to the product of the seven quantities $L_{\kappa}$, it follows from \FR{152-21}{(21)} that
\[
L^2 = m^7 l^3.
\]
Comparing this with \FR{152-22}{(22)}, we obtain
\[
m = \frac{l} {l_0^4}.
\]
Thus:
\FA{152-23}\[
\tag{23}
L_{\kappa} = \frac{l l^3_{\kappa}} {l^4_0}, \quad
L = \frac{l^5}{l^{14}_0}.
\]
It is now easy to express $\dfrac{l_{\kappa}}{l_0}$, $\dfrac{l_{\kappa\lambda}}{l_0}$, $\dfrac{c_{\kappa\lambda\mu}}{l_0}$ in terms of the $21$ quantities $a_{\alpha\beta}$, i.e., the differences of the seven parameters $a_1 \cdots a_7$. The last equation $L_{\kappa} = \dfrac{ll^3_{\kappa}}{l^4_0}$ can be written as follows:
\[
\prod_{\alpha}(l_{\alpha\kappa}) =
\frac{ll^3_{\kappa}}{l^4_0}, \quad \text{or: }
\prod_{\alpha}
\left(\frac{l_0l_{\alpha\kappa}}{l_{\alpha} l_{\kappa}}\right) =
\frac{l^2_0}{l^2_{\kappa}},
\]
where the product is to extend over all numbers $\alpha$ in the sequence\,$1, 2 \cdots 7$ other than $\kappa$. Now, since by \FR{151-14}{(14)} we have $\dfrac{l^2_0l^2_{\kappa\lambda}}{l^2_{\kappa}l^2_{\lambda}} = a_{\kappa\lambda}$, we obtain:
\FA{152-24}\[
\tag{24}
\frac{l^4_{\kappa}}{l^4_0} =
\frac{1}{\prod\limits_\alpha (a_{\alpha\kappa})}.
\]
From equation~\FR{151-14}{(14)} it further follows that:
\FA{152-25}\[
\tag{25}
\frac{l^4_{\kappa\lambda}}{l^4_0} =
\frac{a^2_{\kappa\lambda}}
{\prod\limits_\alpha (a_{\alpha\kappa})\,  \prod\limits_\alpha(a_{\alpha\lambda})},
\]
and from \FR{151-15}{(15)} that:
\FA{152-26}\[
\tag{26}
\frac{c^4_{\kappa\lambda\mu}}{l^4_0} =
\frac{a^2_{\kappa\lambda}a^2_{\kappa\mu}a^2_{\lambda\mu}}
{\prod (a_{\alpha\kappa})\, \prod (a_{\alpha\lambda})\,
 \prod (a_{\alpha\mu})}.
\]
\Pg{153} Now
\begin{align*}
\prod_\alpha (a_{\alpha\kappa}) &= -
\prod_\alpha (a_{\alpha}-a_{\kappa})\\
&= - (a_{\alpha} - a_{\kappa})(a_{\beta} - a_{\kappa})
   (a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
   (a_{\lambda} - a_{\kappa})(a_{\mu} - a_{\kappa});
\end{align*}
thus:
\FA{153-27}\[
\tag{27}
\left\{
\begin{aligned}
\frac{l^4_{\kappa}}{l^4_0}\Sic{121}
&= \frac{-1}
{
(a_{\alpha}  - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma}  - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\lambda} - a_{\kappa})(a_{\mu}    - a_{\kappa})
}, \\
\frac{l^4_{\kappa\lambda}} {l^4_0}
&= \frac{-1}
{
(a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\mu}    - a_{\kappa})(a_{\alpha} - a_{\lambda})},\\
& \phantom{{}= (a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})}
\ (a_{\beta}  - a_{\lambda})  (a_{\gamma} - a_{\lambda})
(a_{\delta} - a_{\lambda})  (a_{\mu}    - a_{\lambda})\\
\frac{c^4_{\kappa\lambda\mu}}{l^4_0}
&= \frac{-1}
{
(a_{\alpha} - a_{\kappa})(a_{\beta}  - a_{\kappa})
(a_{\gamma} - a_{\kappa})(a_{\delta} - a_{\kappa})
(a_{\alpha} - a_{\lambda})  (a_{\beta}  - a_{\lambda})}.\\
& \phantom{{}={}}\,\ {
(a_{\gamma} - a_{\lambda})  (a_{\delta} - a_{\lambda})
(a_{\alpha} - a_{\mu})      (a_{\beta}  - a_{\mu})
(a_{\gamma} - a_{\mu})      (a_{\delta} - a_{\mu})
}
\end{aligned}
\right.
\]
This solves the problem of expressing the constants that occur in the theory in terms of independent quantities.

We now proceed to set up some simple relations among the theta functions themselves, from which the nature of their algebraic connection can be clearly seen. The algebraic representation of the $\Theta$-quotients in terms of three independent quantities $x_1$, $x_2$, $x_3$ then follows almost of itself. First, however, we shall separate from the theta functions their irrational constant factors $l_0$, $l_{\kappa}$, $l_{\kappa\lambda}$, $c_{\kappa\lambda\mu}$ and set
\FA{153-28}\[
\tag{28}
 \, \Theta_0 = l_0\sigma_0, \quad
 \, \Theta_{\kappa} = l_{\kappa}\sigma_{\kappa}, \quad
 \, \Theta_{\kappa\lambda} = l_{\kappa\lambda}\sigma_{\kappa\lambda}, \quad
 \, \Theta_{\kappa\lambda\mu} = c_{\kappa\lambda\mu}\sigma_{\kappa\lambda\mu}
\]
so that the initial term in the expansion of $\sigma_0$ is now simply $= vv'' - v'^2$, that of $\sigma_{\kappa} = v_{\kappa}\Sic{122}$, that of $\sigma_{\kappa\lambda} = v_{\kappa\lambda}$, and the initial term of $\sigma_{\kappa\lambda\mu} = 1$.

We further divide all the other $63$ quantities $\sigma_m$ by $\sigma_0$ and denote the quotient by $p_m$. Thus
\FA{153-29}\[
\tag{29}
p_{\kappa} = \frac{\sigma_{\kappa}}{\sigma_0}, \quad
p_{\kappa\lambda} = \frac{\sigma_{\kappa\lambda}}{\sigma_0}, \quad
p_{\kappa\lambda\mu} = \frac{\sigma_{\kappa\lambda\mu}}{\sigma_0}.
\]

I. \quad We first derive a relation from equation~\FR{148-3}{(3)} by setting $k = 0$, $m = \kappa\lambda\mu$ there. For $\alpha = \kappa,\, \lambda,\, \mu$ the factor $c_{m\alpha}$ vanishes; thus:
\[
c^2_{\kappa\lambda\mu} \Theta^2_0 + \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\alpha\kappa\lambda\mu \mid \alpha} c^2_{\alpha\kappa\lambda\mu} \Theta^2_{\alpha}
\right\} = 0,
\]
or:
\[
c^2_{\kappa\lambda\mu} \Theta^2_0 + \SumS{\alpha,\beta,\gamma,\delta}
\left\{(-1)^{\beta\gamma\delta \mid \alpha}
c^2_{\beta\gamma\delta} \Theta^2_{\alpha}
\right\} = 0.
\]
Introducing the quantities $p$ here, we obtain: \Pg{154}
\[
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   (-1)^{\beta\gamma\delta \mid \alpha}
   \frac{-c_{\beta\gamma\delta}^2 l_{\alpha}^2}
        {c_{\kappa\lambda\mu}^2 l_0^2}
   p_{\alpha}^2
 \right\} = 1.
\]
Now by \FR{151-15}{(15)} we have
\[
 \frac{c_{\beta\gamma\delta}}{l_0}
 = \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
        {l_{\beta} l_{\gamma} l_{\delta}}, \quad
 \frac{c_{\kappa\lambda\mu}}{l_0}
 = \frac{l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
        {l_{\kappa} l_{\lambda} l_{\mu}};
\]
hence:
\[
 \frac{c_{\beta\gamma\delta} l_{\alpha}}
      {c_{\kappa\lambda\mu} l_0}
=\frac{l_{\alpha} l_{\kappa} l_{\lambda} l_{\mu}}
      {l_{\beta} l_{\gamma} l_{\delta} l_0}
 \ \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
      {l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}.
\]
If we apply formula~\FR{151-17}{(17)} here, it follows that:
\[
 \frac{l_{\beta\gamma} l_{\beta\delta} l_{\gamma\delta}}
      {l_{\kappa\lambda} l_{\kappa\mu} l_{\lambda\mu}}
 =
 \frac{l_{\alpha}^2 l_{\beta}^2 l_{\gamma}^2 l_{\delta}^2}
      {l_{\kappa} l_{\lambda} l_{\mu} l_0^2}
 \ \frac{1}{l_{\alpha\beta} l_{\alpha\gamma} l_{\alpha\delta}},
\]
hence:
\[
 \frac{c_{\beta\gamma\delta} l_{\alpha}}
      {c_{\kappa\lambda\mu} l_0}
 =
 \frac{l_{\alpha}^3 l_{\beta} l_{\gamma} l_{\delta}} {l_0^3}
 \ \frac{1}{l_{\alpha\beta} l_{\alpha\gamma} l_{\alpha\delta}}.
\]
If we square this formula, then by \FR{151-14}{(14)} we have:
\[
 \frac{l_0^6 l_{\alpha\beta}^2
        l_{\alpha\gamma}^2 l_{\alpha\delta}^2}
      {l_{\alpha}^6 l_{\beta}^2 l_{\gamma}^2 l_{\delta}^2}
 = a_{\alpha\beta} a_{\alpha\gamma} a_{\alpha\delta};
\]
thus:
\[
 \frac{c_{\beta\gamma\delta}^2 l_{\alpha}^2}
      {c_{\kappa\lambda\mu}^2 l_0^2\Sic{123}}
 =
 \frac{1}{a_{\alpha\beta} a_{\alpha\gamma} a_{\alpha\delta}}
 =
 \frac{(-1)^{\beta\gamma\delta \mid \alpha}}
      {(a_{\beta} - a_{\alpha})
        (a_{\gamma} - a_{\alpha})
        (a_{\delta} - a_{\alpha})};
\]
and so we obtain:
\FA{154-A}\[
\tag{A}
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   \frac{p_{\alpha}^2}
        {(a_{\alpha} - a_{\beta})
          (a_{\alpha} - a_{\gamma})
          (a_{\alpha} - a_{\delta})}
 \right\} = 1.
\]
Thus any four of the seven quantities $p_{\alpha}^2$ satisfy a nonhomogeneous linear equation.

II. \quad We go back to equation~\FR{147-2}{(2)}. From this it follows that there is a homogeneous linear equation among the four products $\sigma_{\alpha}\sigma_{\alpha\kappa}$, $\sigma_{\beta} \sigma_{\beta\kappa}$, $\sigma_{\gamma}\sigma_{\gamma\kappa}$, $\sigma_{\delta}\sigma_{\delta\kappa}$:
\[
   A\sigma_{\alpha}\sigma_{\alpha\kappa}
 + B\sigma_{\beta} \sigma_{\beta\kappa}
 + C\sigma_{\gamma}\sigma_{\gamma\kappa}
 + D\sigma_{\delta}\sigma_{\delta\kappa} = 0.
\]
One obtains this by setting $k = \kappa$, $l = 0$, $m = \lambda\mu$. We wish, however, to determine the coefficients in a different way. The same equation must obviously hold among the initial terms:
\[
   A v_{\alpha} v_{\alpha\kappa}
 + B v_{\beta}  v_{\beta\kappa}
 + C v_{\gamma} v_{\gamma\kappa}
 + D v_{\delta} v_{\delta\kappa} = 0.
\]
We now set $v = 1$, $v' = p$, $v'' = p^2$; this takes
\[
 v_{\kappa} \text{ to } a_{\kappa} - p, \quad
 v_{\kappa\lambda} \text{ to } (a_{\kappa} - p) (a_{\lambda} - p).
\]
Thus the following equation must hold for arbitrary values of $p$: \Pg{155}
\[
A(a_{\alpha} - p)^2 + B(a_{\beta} - p)^2 + C(a_{\gamma} - p)^2 + D(a_{\delta} - p)^2 = 0.
\]
It follows that any four functions $p_{\alpha}p_{\alpha\kappa}$, $p_{\beta}p_{\beta\kappa}$, $p_{\gamma}p_{\gamma\kappa}$, $p_{\delta}p_{\delta\kappa}$ satisfy an equation:
\FA{155-B}\[
\tag{B}
Ap_{\alpha}p_{\alpha\kappa} +
Bp_{\beta} p_{\beta\kappa} +
Cp_{\gamma}p_{\gamma\kappa} +
Dp_{\delta}p_{\delta\kappa} = 0,
\]
whose coefficients are determined by the formulas:
\begin{align*}
A\phantom{a_{\alpha}}      + B\phantom{a_{\beta}}
  + C\phantom{a_{\gamma}}  + D\phantom{a_{\delta}}  &= 0,\\
Aa_{\alpha}                + Ba_{\beta}
  + Ca_{\gamma}            + Da_{\delta}            &= 0,\\
Aa_\alpha^2                + Ba_\beta^2
  + Ca_\gamma^2            + Da_\delta^2            &= 0.
\end{align*}

III. \quad We know that an equation of the following form holds:
\[
A\sigma_{\kappa}\sigma_{\lambda\mu} +
B\sigma_{\lambda}\sigma_{\kappa\mu} +
C\sigma_{\mu}\sigma_{\kappa\lambda} = 0.
\]
Here too the coefficients can be determined by going back to the initial terms:
\[
Av_{\kappa}v_{\lambda\mu} +
Bv_{\lambda}v_{\kappa\mu} +
Cv_{\mu}v_{\kappa\lambda} = 0.
\]
Since no coefficient of $v''$ occurs in the quantities $v_{\alpha}$, whereas in the quantities $v_{\alpha\beta}$ it is equal to $1$, we obtain:
\[
Av_{\kappa} + Bv_{\lambda} + Cv_{\mu} =0,
\]
or:
\[
A(a_{\kappa}v - v') +
B(a_{\lambda}v - v') +
C(a_{\mu}v - v') = 0.
\]
From this it follows that:
\[
A = a_{\lambda} - a_{\mu}, \quad
B = a_{\mu} - a_{\kappa}, \quad
C = a_{\kappa} - a_{\lambda};
\]
hence:
\FA{155-C}\[
\tag{C}
(a_{\lambda} - a_{\mu})p_{\kappa}p_{\lambda\mu} +
(a_{\mu} - a_{\kappa})p_{\lambda}p_{\mu\kappa} +
(a_{\kappa} - a_{\lambda})p_{\mu}p_{\kappa\lambda} = 0.
\]

IV. \quad We now set up two more equations giving relations between the functions $p_{\kappa\lambda\mu}$ and the others. First, a linear relation must hold among $\sigma_0\sigma_{\kappa\lambda\mu}$, $\sigma_{\kappa\lambda}\sigma_{\mu}$, $\sigma_{\kappa\mu}\sigma_{\lambda}$; second, among $\sigma_0\sigma_{\kappa\lambda\mu}$, $\sigma_{\alpha\gamma}\sigma_{\beta\delta}$, and $\sigma_{\beta\gamma}\sigma_{\alpha\delta}$. Both relations were already set up when we were concerned with representing the moduli, and the simplest expressions for the coefficients are given by formulas~\FR{151-10}{(10)} and \FR{151-11}{(11)}. Thus
\begin{gather*}
a_{\lambda\mu}\sigma_0\sigma_{\kappa\lambda\mu} +
(-1)^{\lambda \mid \mu}\sigma_{\kappa\lambda}\sigma_{\mu} +
(-1)^{\mu \mid \lambda}\sigma_{\kappa\mu}\sigma_{\lambda} = 0,\\
(-1)^{\alpha \mid \beta+\gamma \mid \delta}
a_{\alpha\beta} a_{\gamma\delta}
\sigma_0\sigma_{\kappa\lambda\mu} =
\sigma_{\alpha\gamma}\sigma_{\beta\delta} - \sigma_{\beta\gamma}\sigma_{\alpha\delta};
\end{gather*}
or:
\begin{gather*}
p_{\kappa\lambda}p_{\mu} - p_{\kappa\mu}p_{\lambda} +
(a_{\lambda} - a_{\mu})p_{\kappa\lambda\mu} = 0,\\
p_{\alpha\gamma}p_{\beta\delta} - p_{\beta\gamma}p_{\alpha\delta} =
(a_{\alpha} - a_{\beta})(a_{\gamma} - a_{\delta}) p_{\kappa\lambda\mu}.
\end{gather*}
We thus obtain two different expressions for $p_{\kappa\lambda\mu}$: \Pg{156}
\FA{156-D}\begin{align*}
\tag{D}
p_{\kappa\lambda\mu}
 = \frac{p_{\lambda} p_{\kappa\mu} - p_{\mu} p_{\kappa\lambda}}
        {a_{\lambda} - a_{\mu}},   \\
\FArow{156-E}\tag{E}
p_{\kappa\lambda\mu}
 = \frac{p_{\alpha\gamma} p_{\beta\delta}
         - p_{\beta\gamma} p_{\alpha\delta}}
        {(a_{\alpha} - a_{\beta}) (a_{\gamma} - a_{\delta})}.
\end{align*}

The following conclusions can now be drawn from the five relations we have set up.

First it follows from \FR{154-A}{(A)} that the seven quantities $p_{\kappa}^2$ can be expressed in terms of three quantities $f_1$, $f_2$, $f_3$ in the following way:
\[
 p_{\kappa}^2
 = a_{\kappa}^3 - f_1 a_{\kappa}^2 + f_2 a_{\kappa} - f_3,
\]
so that, if we denote the integral function of the third order
\FA{156-30}\[
\tag{30}
 x^3 - f_1 x^2 + f_2 x - f_3 \text{ by } \phi(x),
\]
we have:
\FA{156-31}\[
\tag{31}
 p_{\kappa}^2 = \phi(a_{\kappa}).
\]
For this function obviously satisfies identically the relation
\[
 \SumS{\alpha, \beta, \gamma, \delta}
 \left\{
   \frac{\phi(a_{\alpha})}
        {(a_{\alpha} - a_{\beta})
          (a_{\alpha} - a_{\gamma})
          (a_{\alpha} - a_{\delta})}
 \right\} = 1.
\]
If we now determine $f_1$, $f_2$, $f_3$ by the three linear equations $\phi(a_1) = p_1^2$, $\phi(a_2) = p_2^2$, $\phi(a_3) = p_3^2$, it follows from this equation together with \FR{154-A}{(A)} that in general $\phi(a_{\delta}) = p_{\delta}^2$ must hold. The coefficients $f_1$, $f_2$, $f_3$ of the function $\phi(a_{\kappa})$ are therefore definite Abelian functions of the arguments, namely, linear functions of the quantities $p_{\kappa}^2$.

It further follows from equation~\FR{155-B}{(B)}, which we can write as:
\[
   A p_{\alpha} p_{\kappa} p_{\alpha\kappa}
 + B p_{\beta} p_{\kappa} p_{\beta\kappa}
 + C p_{\gamma} p_{\kappa} p_{\gamma\kappa}
 + D p_{\delta} p_{\kappa} p_{\delta\kappa} = 0,
\]
that the $21$ products $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$ $(\kappa,\, \lambda = 1,\, 2 \cdots 7$, $\kappa \lessgtr \lambda)$ can be expressed linearly and homogeneously in terms of six of them:
\[
 p_1 p_2 p_{12}, \quad
 p_1 p_3 p_{13}, \quad
 p_1 p_4 p_{14}, \quad
 p_2 p_3 p_{23}, \quad
 p_2 p_4 p_{24}, \quad
 p_3 p_4 p_{34}.
\]
If by $\phi(x,\, y)$ we mean an integral and symmetric function of the second degree with respect to $x$ and $y$, then exactly the same equations hold among the $21$ quantities $\phi(a_{\kappa}, a_{\lambda})$ as among the quantities $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$:
\[
   A \phi(a_{\alpha}, a_{\kappa})
 + B \phi(a_{\beta}, a_{\kappa})
 + C \phi(a_{\gamma}, a_{\kappa})
 + D \phi(a_{\delta}, a_{\kappa}) = 0,
\]
where
\begin{gather*}
  A + B + C + D = 0; \quad
  Aa_{\alpha} + Ba_{\beta} + Ca_{\gamma} + Da_{\delta} = 0,   \\
  Aa_{\alpha}^2 + Ba_{\beta}^2 + Ca_{\gamma}^2
 + Da_{\delta}^2 = 0.
\end{gather*}
Thus if we determine the six coefficients of this function $\phi(x,\, y)$ so that the six equations \Pg{157}
\[
 \phi(a_{\kappa}, a_{\lambda})
 = p_{\kappa} p_{\lambda} p_{\kappa\lambda} \quad
  (\kappa, \lambda = 1,\, 2,\, 3,\, 4)
\]
hold, then this equation must hold in general for all 21 combinations of the indices $1,\, 2 \cdots 7$. We can therefore express the 21 products $p_{\kappa} p_{\lambda} p_{\kappa\lambda}$ in general in terms of six quantities independent of the indices, in the following way:
\FA{157-32}\[
\tag{32}
  p_{\kappa} p_{\lambda} p_{\kappa\lambda}
 = \phi(a_{\kappa}, a_{\lambda})
 \left( \begin{aligned}
           \kappa, \lambda &= 1,\, 2 \cdots 7   \\
           \kappa &\lessgtr \lambda
        \end{aligned}
 \right),
\]
where $\phi(x,\, y)$ denotes an integral and symmetric function of $x$ and $y$ that is of the second degree in each of the two quantities and whose six coefficients are Abelian functions.

The third of the relations we have derived now gives a connection between the functions $\phi(x)$ and $\phi(x,\, y)$. By multiplying equation~\FR{155-C}{(C)} by $p_{\kappa} p_{\lambda} p_{\mu}$ and replacing $p_{\kappa}^2$ by $\phi(a_{\kappa})$, $p_{\lambda} p_{\mu} p_{\lambda\mu}$ by $\phi(a_{\lambda},\, a_{\mu})$, etc., we obtain:
\begin{gather*}
   (a_{\lambda} - a_{\mu}) \phi(a_{\kappa})
     \phi(a_{\lambda}, a_{\mu})
 + (a_{\mu}- a_{\kappa}) \phi(a_{\lambda})
     \phi(a_{\mu}, a_{\kappa})   \\
 + (a_{\kappa}- a_{\lambda}) \phi(a_{\mu})
     \phi(a_{\kappa}, a_{\lambda})         = 0.
\end{gather*}
If we replace $a_{\kappa}$, $a_{\lambda}$, $a_{\mu}$ on the left-hand side of this equation by $x$, $y$, $z$, we obtain an integral function $\Phi(x,\, y,\, z)$ of the third degree in each of the variables. This function has the property of vanishing when three quantities from the sequence $a_1,\, a_2 \cdots a_7$ are substituted for $x$, $y$, $z$. It follows that it must vanish identically. Thus we have the identity:
\[
 \phi(x,\, y)
 = \frac{(x-z)\phi(y)\phi(x,\, z) - (y-z)\phi(x)\phi(y,\, z)}
        {(x - y) \phi(z)}.
\]
If we give the quantity $z$ a constant value $c$ and denote
\[
 \frac{(x-c) \phi(x,\, c)}{\phi(c)}
 \text{ by } \overline{\psi}(x),
\]
then we have
\[
 \phi(x,\, y)
=\frac{\overline{\psi}(x)\phi(y) - \overline{\psi}(y)\phi(x)}
      {x - y}.
\]
$\overline{\psi}(x)$ is an integral function of the third degree in $x$. We can put it in the form:
\[
 \overline{\psi}(x) = c'\phi(x) - \psi(x),
\]
where $\psi(x)$ denotes an integral function of the second degree. Then:
\FA{157-33}\[
\tag{33}
 \phi(x,\, y)
= \frac{\phi(x) \psi(y) - \phi(y) \psi(x)}{x - y}.
\]
The functions $p_{\kappa}$ and $p_{\kappa\lambda}$ have now been expressed in terms of six auxiliary quantities, namely the coefficients $f_1$, $f_2$, $f_3$ of the cubic function $\phi(x)$ and those of the quadratic function $\psi(x)$: \Pg{158}
\FA{158-34}\[
\tag{34}
p^2_{\kappa} = \phi(a_{\kappa}); \quad
p_{\kappa}p_{\lambda}p_{\kappa\lambda} = \frac{\phi(a_{\kappa})\psi(a_{\lambda})-
\phi(a_{\lambda}) \psi(a_{\kappa})}
{a_{\kappa}-a_{\lambda}}.
\]
These are familiar formulas from the general theory of \Example{34}hyperelliptic functions established by Mr. Weierstrass.

We are now to introduce other quantities in place of these six auxiliary quantities: the values $x_1$, $x_2$, $x_3$ for which the cubic function $\phi(x)$ vanishes, and the values $y_1$, $y_2$, $y_3$ that the quadratic function $\psi(x)$ takes when $x_1$, $x_2$, $x_3$ are substituted for $x$. Thus $\phi(x_h) = 0$, $\psi(x_h) = y_h$ $(h = 1,\, 2,\, 3)$, and hence:
\FA{158-35}\begin{align*}
\tag{35}
\phi(x) &= (x-x_1)(x-x_2)(x-x_3), \\
\FArow{158-36}\tag{36}
\psi(x) &=\sum^{3}_{h=1} \left\{ \frac{y_h\phi(x)}{(x-x_h)\phi'(x_h)} \right\}.
\end{align*}
From this it follows that:
\begin{align*}
\phi(x,x') &= \frac{\phi(x)\psi(x')-\phi(x')\psi(x)}
{x-x'},\\
&= \phi(x)\phi(x')\sum^{3}_{h=1}\left\{
\frac{y_h}{(x-x_h)(x'-x_h)\phi'(x_h)}\right\}.
\end{align*}
We therefore obtain:
\FA{158-37}\[
\tag{37}
\begin{aligned}
p^2_{\kappa} &= (a_{\kappa}-x_1)(a_{\kappa}-x_2)(a_{\kappa}-x_3),\\
p_{\kappa\lambda} &=
p_{\kappa}p_{\lambda}\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)(a_{\lambda}-x_h) \phi'(x_h)} \right\}.
\end{aligned}
\]

Of the two equations~\FR{156-D}{(D)} and \FR{156-E}{(E)}, the first, when we substitute the expressions for the quantities $p_{\kappa\lambda}$ and $p_{\kappa\mu}$, gives the following representation of $p_{\kappa\lambda\mu}$:
\[
p_{\kappa\lambda\mu} = \frac{p_{\kappa}p_{\lambda}p_{\mu}}{a_{\lambda}-a_{\mu}}
\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)\phi'(x_h)}
\left[
\frac{1}{a_{\mu}-x_h} - \frac{1}{a_{\lambda}-x_h}\Sic{126}
\right]
\right\},
\]
hence:
\FA{158-38}\[
\tag{38}
p_{\kappa\lambda\mu} = p_{\kappa}p_{\lambda}p_{\mu}\sum^{3}_{h=1}\left\{
\frac{y_h}{(a_{\kappa}-x_h)(a_{\lambda}-x_h)(a_{\mu}-x_h)
\phi'(x_h)}
\right\}.
\]
The last equation gives another representation. For if one substitutes in it the expressions as sums for $p_{\alpha\gamma}$, $p_{\beta\delta}$, $p_{\beta\gamma}$, $p_{\alpha\delta}$, one obtains:
\begin{multline*}
\frac{(a_{\alpha}-a_{\beta})(a_{\gamma}-a_{\delta})}
{p_{\alpha} p_{\beta}p_{\gamma}p_{\delta}} p_{\kappa\lambda\mu}
\\
=\sum^{3}_{h=1}\sum^{3}_{k=1}\left\{
\frac{y_h y_k}{(a_{\gamma}-x_h)(a_{\delta}-x_k)
\phi'(x_h) \phi'(x_k)}
\left[\frac{1}{(a_{\alpha}-x_h)(a_{\beta}-x_k)} \right. \right.
\\
\left. \left.  - \frac{1}{(a_{\beta}-x_h)(a_{\alpha}-x_k)}\right]\right\}.
\end{multline*}
\Pg{159} If we carry out the subtraction under the summation sign and, for brevity, denote
\[
 (a_{\alpha} - x)(a_{\beta} - x)(a_{\gamma} - x)(a_{\delta} - x)
 \text{ by } P(x),
\]
then the identity
\[
   (a_{\beta} - x_h) (a_{\alpha} - x_k)
 - (a_{\alpha} - x_h) (a_{\beta} - x_k)
 = (a_{\alpha} - a_{\beta}) (x_k - x_h)
\]
gives:
\[
 \frac{a_{\gamma} - a_{\delta}}
      {p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
 p_{\kappa\lambda\mu}
=
 \sum_{h=1}^3 \sum_{k=1}^3
 \left\{
   \frac{(a_{\gamma} - x_k)(a_{\delta} - x_h)(x_k - x_h) y_h y_k}
        {P(x_h) P(x_k) \phi'(x_h) \phi'(x_k)}
 \right\}.
\]
The expression on the right-hand side is a homogeneous quadratic function of $y_1$, $y_2$, $y_3$. The coefficients of $y_1^2$, $y_2^2$, $y_3^2$ are obviously zero; the coefficient of $y_1 y_2$, on the other hand, is:
\[
 \frac{(a_{\gamma} - x_1)(a_{\delta} - x_2)(x_1 - x_2)}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}
+
 \frac{(a_{\gamma} - x_2)(a_{\delta} - x_1)(x_2 - x_1)}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}.
\]
This is
\[
 = \frac{(a_{\gamma} - a_{\delta}) (x_1 - x_2)^2}
      {P(x_1) P(x_2) \phi'(x_1) \phi'(x_2)}
 = \frac{- (a_{\gamma} - a_{\delta})}
        {P(x_1) P(x_2) \phi'(x_3)}.
\]
Now obviously
\[
 P(x_1) P(x_2) P(x_3)
 = p_{\alpha}^2 p_{\beta}^2 p_{\gamma}^2 p_{\delta}^2;
\]
hence:
\[
 \frac{a_{\gamma} - a_{\delta}}
      {P(x_1) P(x_2) \phi'(x_3)}
=
 \frac{(a_{\gamma} - a_{\delta}) P(x_3)}
       {p_{\alpha}^2 p_{\beta}^2
        p_{\gamma}^2 p_{\delta}^2 \phi'(x_3)}.
\]
The other two coefficients follow from this one by interchanging the indices. Accordingly we obtain:
\[
 p_{\kappa\lambda\mu}
=
 \frac{- y_1 y_2 y_3}{p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
 \sum_{h=1}^3 \left\{ \frac{P(x_h)}{y_h \phi'(x_h)} \right\}.
\]
We now denote by $R(x)$ the integral function of the seventh degree obtained by multiplying the seven linear factors $a_{\alpha} - x$:
\FA{159-39}\[
\tag{39}
 R(x) = (a_1 - x)(a_2 - x) \cdots (a_7 - x),
\]
and by $p$ the product of the seven quantities $p_1,\, p_2 \cdots p_7$. Then
\[
  P(x)
= \frac{R(x)}{(a_{\kappa} - x)(a_{\lambda} - x)(a_{\mu} - x)}, \quad
  \frac{1}{p_{\alpha} p_{\beta} p_{\gamma} p_{\delta}}
= \frac{p_{\kappa} p_{\lambda} p_{\mu}}{p};
\]
consequently:
\[
  p_{\kappa\lambda\mu}
= - p_{\kappa} p_{\lambda} p_{\mu}
 \frac{y_1 y_2 y_3}{p}
 \sum_{h=1}^3 \left\{ \frac{R(x_h)}
                    {(a_{\kappa} - x_h)(a_{\lambda} - x_h)
                      (a_{\mu} - x_h) y_h \phi'(x_h)}
              \right\}.
\]
Comparing this representation with the one given first, one sees that the two agree exactly, except that $y_h$ has been replaced by: \Pg{160}
\[
 -\frac{y_1 y_2 y_3}{p} \, \frac{R(x_h)}{y_h} = {y_h}' \quad
 (h = 1,\, 2,\, 3).
\]
This is obviously possible only if the quantities $y_h'$ are equal to the corresponding $y_h$; hence we must have
\[
 - y_1 y_2 y_3 R(x_h) = p y_h^2 \quad (h = 1,\, 2,\, 3).
\]
Multiplying the three equations, we therefore obtain:
\[
 - y_1 y_2 y_3 R(x_1) R(x_2) R(x_3) = p^3,
\]
and since the obvious identity
\[
 R(x_1) R(x_2) R(x_3) = p^2 \text{ holds:}
\]
\FA{160-40}\[
\tag{40}  - y_1 y_2 y_3 = p;
\]
hence:
\FA{160-41}\[
\tag{41}
 y_h^2 = R(x_h).
\]

It remains to express the arguments by integrals of the first kind. We shall take $v$, $v'$, $v''$ as arguments, which amounts to a linear transformation. We set:
\[
 F = A \frac{\partial \log p_{\kappa}}{\partial v}
   + B \frac{\partial \log p_{\kappa}}{\partial v'}
   + C \frac{\partial \log p_{\kappa}}{\partial v''};
\]
$A$, $B$, $C$ are to denote arbitrary constants. This expression $F$ has the property that, when multiplied by $\sigma_0 \sigma_{\kappa}$, it becomes an even theta function of the second degree with index $\kappa$, specifically one that vanishes when the arguments are set equal to zero. The six products $\sigma_{\alpha} \sigma_{\alpha\kappa}$ $(\alpha = 1,\, 2 \cdots 7$, but $\lessgtr \kappa)$ are functions of the same kind. The number of linearly independent even theta functions of the second degree with index $\kappa$ is four; a linear equation must therefore hold among any five of them. If, then, we set up the system
\[
 \sigma_{\alpha}  \sigma_{\alpha\kappa}, \quad
 \sigma_{\beta}   \sigma_{\beta\kappa}, \quad
 \sigma_{\gamma}  \sigma_{\gamma\kappa}, \quad
 \sigma_{\alpha\beta\gamma}  \sigma_{\delta\lambda\mu}, \quad
\]
there must be a homogeneous linear equation relating $F\sigma_0 \sigma_{\kappa}$ and these four products. In it the coefficient of the term $\sigma_{\alpha\beta\gamma} \sigma_{\delta\lambda\mu}$ must be zero, since this is the only term that does not vanish when the arguments are set equal to zero. We thus obtain:
\FA{160-43}\[
\tag{43}
 F \sigma_0 \sigma_{\kappa}
 = \sum_{\alpha,\beta,\gamma}
       (k_{\alpha} \sigma_{\alpha} \sigma_{\alpha\kappa} ).
\]
The coefficients $k_{\alpha}$, $k_{\beta}$, $k_{\gamma}$ are determined by the initial terms. The initial term of the function
\[
\begin{split}
  F \sigma_0 \sigma_{\kappa}
&= \sigma_0
   \left( A \frac{\partial \sigma_{\kappa}}{\partial v}
        + B \frac{\partial \sigma_{\kappa}}{\partial v'}
        + C \frac{\partial \sigma_{\kappa}}{\partial v''}
   \right)   \\
&- \sigma_{\kappa}
   \left( A \frac{\partial \sigma_0}{\partial v}
        + B \frac{\partial \sigma_0}{\partial v'}
        + C \frac{\partial \sigma_0}{\partial v''\Sic{127}}
   \right)
\end{split}
\]
\Pg{161} is obtained by substituting $a_{\kappa}v - v'$ for $\sigma_{\kappa}$ and $vv'' - v'^2$ for $\sigma_0$. It is therefore:
\[
(vv'' - v'^2)
(Aa_{\kappa} - B) -
(a_{\kappa}v - v')
(Av'' - 2Bv' + Cv).
\]
This expression must be
\[
= \sum_{\alpha,\beta,\gamma}(k_{\alpha}v_{\alpha}v_{\alpha\kappa}).
\]
If we now set $v = 1$, $v' = p$, $v'' = p^2$, we have
\begin{gather*}
vv'' - v'^2 = 0; \quad
Av'' - 2Bv' + Cv = Ap^2 - 2Bp + C;
\\
v_{\alpha}v_{\alpha\kappa} =
(a_{\kappa}v - v')(a_{\alpha} - p)^2;
\end{gather*}
so that we obtain for determining the coefficients the following formula
\FA{161-44}\[
\tag{44}
- (Ap^2 - 2Bp + C) =
\sum_{\alpha,\beta,\gamma}\left(k_{\alpha}(a_{\alpha} - p)^2\right),
\]
which holds identically for all values of $p$.

From \FR{160-43}{(43)} it follows that:
\[
F = \sum_{\alpha,\beta,\gamma}\left(
\frac{k_{\alpha}p_{\alpha} p_{\alpha\kappa}}{p_{\kappa}}
\right).
\]
We substitute the expression as a sum found for $p_{\alpha\kappa}$, and likewise substitute $(a_{\alpha} - x_1)(a_{\alpha} - x_2)(a_{\alpha} - x_3)$ for $p^2_{\alpha}$. This gives:
\[
F = \sum_{\alpha,\beta,\gamma}\left\{
k_{\alpha}(a_{\alpha} - x_1)(a_{\alpha} - x_2)(a_{\alpha} - x_3)
\sum^{3}_{h=1}
\frac{y_h}{(a_{\alpha} - x_h)(a_{\kappa} - x_h)\phi'(x_h)\Sic{128}}
\right\},
\]
or:
\[
F = \sum^{3}_{h=1}
\left\{
 \frac{y_h}{(a_{\kappa} - x_h)\phi'(x_h)}
 \sum_{\alpha,\beta,\gamma}
 \left\{
  k_{\alpha} \left( a_{\alpha} - x_k \right)
  \left( a_{\alpha} - x_l \right)
 \right\}
\right\}.
\]
Now, as is easy to see, the more general equation follows from equation~\FR{161-44}{(44)}:
\[
\sum_{\alpha,\beta,\gamma}\left\{
k_{\alpha}(a_{\alpha} - p)(a_{\alpha} - q)\right\} =
- \left\{Apq - B(p + q) + C\right\};
\]
therefore:
\[
\sum \left\{k_{\alpha}(a_{\alpha} - x_k)(a_{\alpha} - x_l)\right\}
= -\left\{Ax_kx_l - B(x_k + x_l) + C\right\},
\]
hence:
\[
F = - \sum^{3}_{h=1}\left\{
\frac{(Ax_kx_l - B(x_k + x_l) + C)y_h}
{(a_{\kappa} - x_h)\phi'(x_h)}\right\}.
\]
We now substitute the differentials $dv$, $dv'$, $dv''$ for $A$, $B$, $C$. Then $F$ becomes $d\log p_{\kappa}$, and since
\[
d \log p_{\kappa} = -
\sum^{3}_{h=1}\frac{dx_h}{2(a_{\kappa} - x_h)},
\]
\Pg{162} we obtain:
\[
 \sum_{h=1}^3 \left\{ \frac{dx_h}{2(a_{\kappa} - x_h)} \right\}
=
 \sum_{h=1}^3
     \left\{ \frac{\left(x_k x_l dv - (x_k+x_l)dv' + dv''\right)y_h}
                  {(a_{\kappa} - x_h) \phi'(x_h)}
     \right\}.
\]
This equation must hold for $\kappa = 1,\, 2 \cdots 7$. This is possible only if the individual terms in the two sums agree:
\[
\frac{dx_h}{2y_h}
= \frac{x_k x_l dv - (x_k + x_l)dv' + dv''}
       {(x_h - x_k) (x_h - x_l)}.
\]
Solving these three equations for $dv$, $dv'$, $dv''$, one obtains:
\begin{align*}
 dv   &= \sum_{h=1}^3 \left( \frac{dx_h}{2y_h} \right), \\
 dv'  &= \sum_{h=1}^3 \left( \frac{x_h  dx_h}{2y_h} \right), \\
 dv'' &= \sum_{h=1}^3 \left( \frac{x_h^2 dx_h}{2y_h} \right).
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{Errata}
\HEAD{Errata.}
\begin{multicols}{2}\raggedright
\ErrLine{14}{line 7 from the top: read $\alpha_{\frac{\rho+3}{2}}$ for $\alpha_{\frac{\rho+2}{2}}$.}
\ErrLine{21}{line 10 from the bottom: read $\epsilon^{\kappa_1} + \epsilon^{\kappa_2}$ for $\sigma^{\kappa_1} + \sigma^{\kappa_2}$.}
\ErrLine{25}{line 17 from the bottom: read $\Theta_\alpha$ for $\Theta$.}
\ErrLine{29}{line 7 from the bottom: read (59) for (60).}
\ErrLine{48}{line 9 from the top: read $f_{\delta\gamma\alpha}$ for $f_{\delta\gamma}$.}
\ErrLine{48}{line 1 from the bottom: read (b) for (6).}
\ErrLine{49}{line 11 from the top: read (11) for (4).}
\ErrLine{51}{line 13 from the top: read formula (f) $= 0$.}
\ErrLine{56}{line 9 from the top: read $QLH_\beta$ for $QLH$.}
\ErrLine{56}{line 16 from the top: read $H_\beta'$ for $H'$.}
\ErrLine{61}{line 6 from the bottom: read $c_\kappa$ for $c$.}
\ErrLine{69}{line 1 from the bottom: read $c_{\alpha\kappa\nu}$ for $c_{\kappa\nu}$.}
\ErrLine{72}{line 4 from the bottom: read $F'_{\alpha\mu}$ for $F_{\alpha\mu}$.}
\ErrLine{75}{line 13 from the bottom: read $f_{\gamma\alpha\kappa}$ for $f_{\gamma\kappa}$.}
\ErrLine{76}{line 13 from the top: read $\omega_{\beta\alpha\kappa}$ for $\omega_{\beta\alpha}$.}
\ErrLine{77}{line 10 from the bottom: read $g_\beta$ for $g$.}
\ErrLine{83}{line 11 from the top: read $p H_\alpha H_\beta H_\kappa H_\kappa'\Omega_\kappa$ for $p H_\alpha H_\beta H_\kappa\Omega_\kappa$.}
\ErrLine{109}{line 12 from the top: read $km$ for $hm$.}
\ErrLine{122}{line 15 from the bottom: read $\bigl\{\sqrt{\smash[b]{H_n^{(k)}}}\bigr\}$ for $\bigl\{\sqrt{\smash[b]{H_0^{(k)}}}\bigr\}$.}
\ErrLine{125}{line 12 from the bottom: read $\Phi^0$ for $\Phi$.}
\ErrLine{126}{line 19 from the top: read $\Phi^0$ for $\Phi_0$.}
\ErrLine{145}{line 6 from the bottom: read $(\alpha = 1,\, 2 \dcdot 7)$.}
\ErrLine{153}{line 5 from the top: read $l_0^4$ for $l_0^2$.}
\ErrLine{154}{line 17 from the bottom: read $l_0^2$ for $l_2^0$.}
\end{multicols}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{Abel'sche Function}{Abelian function}{\Go{ref-3}{Forsyth}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{2}{Abel'sches Theorem}{Abel's theorem}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{3}{Additionstheorem}{addition theorem}{\Go{ref-2}{Baker}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{4}{algebraisches Gebilde}{algebraic configuration}{\Go{ref-8}{Harkness--Morley 1893}; a curve together with the functions on it}
\TermRow{5}{alternirend}{alternating}{\Go{ref-8}{Harkness--Morley 1893}; of a function: it changes its sign when two indices or two systems of values are interchanged}
\TermRow{6}{analytische Fortsetzung}{analytic continuation}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-2}{Baker}}
\TermRow{7}{Anfangsglied}{initial term}{\Go{ref-3}{Forsyth}, \Go{ref-8}{Harkness--Morley 1893}; of a power series}
\TermRow{8}{Argument; Variable, Veränderliche}{argument; variable}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{9}{behaftet mit dem Factor $\eta_m$}{affected with the factor $\eta_m$}{our rendering; no established English word was found; the product of $\eta_m$ and a rational function}
\TermRow{10}{Berührungspunkt}{point of contact}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{11}{Charakter einer ganzen, einer rationalen Function}{character of an integral, of a rational function}{our rendering; no established English word was found; Weierstrass's phrase: to behave at a place like such a function}
\TermRow{12}{Charakteristik}{characteristic}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}; of a theta function}
\TermRow{13}{Combination}{combination}{of indices}
\TermRow{14}{Congruenz}{congruence}{\Go{ref-2}{Baker}, \Go{ref-1}{Smith}}
\TermRow{15}{Curve sechster, vierter Ordnung}{curve of the sixth, fourth order}{\Go{ref-1}{Smith}, \Go{ref-2}{Baker}; now “sextic”, “quartic”}
\TermRow{16}{cyklisch}{cyclic; cyclically}{\Go{ref-3}{Forsyth}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{17}{Determinante}{determinant}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{18}{Diagonalglied}{diagonal term}{in common use}
\TermRow{19}{Differentialquotient; Ableitung}{derivative}{\Go{ref-3}{Forsyth}, \Go{ref-4}{Goursat I}}
\TermRow{20}{Dimension}{dimension}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}; of a term: its degree in the variables}
\TermRow{21}{Doppelpunkt}{double point}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{22}{Doppeltangente}{double tangent}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}; also “bitangent”}
\TermRow{23}{Exponentialfactor}{exponential factor}{\Go{ref-2}{Baker}, \Go{ref-5}{Goursat II}}
\TermRow{24}{Fundamentalsatz; Fundamental-Gleichung}{fundamental theorem; fundamental equation}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{25}{ganze Function}{integral function}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}; of a stated degree: a polynomial}
\TermRow{26}{gerade Linie, die Grade}{straight line}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{27}{grade; ungrade}{even; odd}{\Go{ref-2}{Baker}, \Go{ref-6}{Whittaker--Watson}; of functions, characteristics and numbers; the noun \emph{die Grade} is a straight line}
\TermRow{28}{grösster gemeinsamer Theiler}{greatest common divisor}{\Go{ref-2}{Baker}, \Go{ref-1}{Smith}}
\TermRow{29}{halbe Periode}{half-period}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{30}{homogene Coordinaten}{homogeneous coordinates}{\Go{ref-2}{Baker}}
\TermRow{31}{homogene Function}{homogeneous function}{\Go{ref-8}{Harkness--Morley 1893}, \Go{ref-1}{Smith}}
\TermRow{32}{Horizontalreihe}{row}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}; of a determinant}
\TermRow{33}{Hülfsgrösse; Hülfssatz}{auxiliary quantity; lemma}{\Go{ref-2}{Baker}}
\TermRow{34}{hyperelliptische Function}{hyperelliptic function}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{35}{identisch Null; identisch verschwinden}{identically zero; to vanish identically}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{36}{Index; Indices}{index; indices}{Schottky's name for a characteristic of halves; in the works cited here “characteristic” is used for it}
\TermRow{37}{Integral erster Gattung}{integral of the first kind}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{38}{Integrationsweg}{path of integration}{\Go{ref-3}{Forsyth}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{39}{irrationaler Factor}{irrational factor}{our rendering; no established English word was found}
\TermRow{40}{Kegelschnitt}{conic}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{41}{lineare Gleichung, lineare Relation}{linear equation, linear relation}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{42}{lineares Aggregat}{linear aggregate}{\Go{ref-2}{Baker}; now “linear combination”}
\TermRow{43}{linear unabhängig}{linearly independent}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{44}{Modul; Moduln}{modulus; moduli}{\Go{ref-7}{Hancock}, \Go{ref-8}{Harkness--Morley 1893}; the quotients $\frac{c_{\kappa\lambda\mu}}{c_0}$}
\TermRow{45}{nach Potenzen, nach Dimensionen entwickeln; Entwickelung}{to expand in powers, in dimensions; expansion}{\Go{ref-2}{Baker}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{46}{Normal-Integral}{normal integral}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{47}{nothwendige und hinreichende Bedingung}{necessary and sufficient condition}{\Go{ref-4}{Goursat I}, \Go{ref-2}{Baker}}
\TermRow{48}{Nullpunkt}{zero}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}; of a function}
\TermRow{49}{Parameter; Constante}{parameter; constant}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{50}{Periodenweg}{period path}{our rendering; no established English word was found; a path along which the arguments change by periods}
\TermRow{51}{Periode; Periodensystem}{period; system of periods}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{52}{Potenzreihe; Convergenz}{power series; convergence}{\Go{ref-9}{Harkness--Morley 1898}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{53}{primitive Indices}{primitive indices}{our rendering; no established English word was found; a system of $2\rho+1$ indices whose combinations give all the others}
\TermRow{54}{Punktepaar}{pair of points}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{55}{quadratische Form}{quadratic form}{\Go{ref-2}{Baker}, \Go{ref-1}{Smith}}
\TermRow{56}{Rang; Geschlecht}{rank; genus}{\Go{ref-8}{Harkness--Morley 1893}; Schottky uses \emph{Rang}, Weierstrass's word; Harkness and Morley name “deficiency, rank, genus” side by side}
\TermRow{57}{rationale Function; algebraische Function}{rational function; algebraic function}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{58}{sich aufheben}{to cancel each other}{in common use}
\TermRow{59}{Stelle; Punkt}{place; point}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{60}{symmetrisch}{symmetric}{\Go{ref-2}{Baker}, \Go{ref-3}{Forsyth}}
\TermRow{61}{Theta-Function}{theta function}{\Go{ref-2}{Baker}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{62}{Theta-Function $r$ter Ordnung}{theta function of the $r$th order}{\Go{ref-2}{Baker}; also “of the $r$th degree”}
\TermRow{63}{Transcendente}{transcendental function}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-3}{Forsyth}}
\TermRow{64}{Umkehrung}{converse}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}; of a theorem}
\TermRow{65}{untere, obere Grenze}{lower, upper limit}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}; of an integral}
\TermRow{66}{Verbindungslinie}{line joining}{\Go{ref-2}{Baker}, \Go{ref-3}{Forsyth}; two points}
\TermRow{67}{vertauschen; Vertauschung}{to interchange; interchange}{in common use}
\TermRow{68}{Vieldeutigkeit}{multivaluedness}{our rendering; no established English word was found; “many-valued” is usual in the works cited here}
\TermRow{69}{Werthsystem}{system of values}{\Go{ref-4}{Goursat I}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{70}{willkürlich; beliebig}{arbitrary}{\Go{ref-2}{Baker}, \Go{ref-4}{Goursat I}}
\TermRow{71}{Wurzelfunction}{root function}{\Go{ref-2}{Baker}; Weber's word; Baker has “root function” and “radical function”}
\TermRow{72}{Wurzelgrösse}{radical}{\Go{ref-4}{Goursat I}, \Go{ref-1}{Smith}}
\TermRow{73}{zerfallen; zerlegen; Zerlegung}{to split; to decompose; decomposition}{in common use}
\TermRow{74}{Zusammensetzung}{composition}{our rendering; no established English word was found; of indices; in modern terms, addition modulo 2}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep the notation of the book. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which the sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right, in the print on the left. The footnotes are numbered; the print marks them with asterisks. Names of persons, which the print stresses by spaced letters, stand in ordinary type. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there.\par\smallskip
\noindent A number or letter in parentheses, as in “by formula (d)”, names a formula and leads to it. The numbers run from (1) to (82) in the first part, start again in the second part and again in the supplement. The letters (A), (B), (C) stand for formulas in §~2, §~4, §~9 and §~16 of the second part and in the supplement, the letters (a) to (g) for those of §~5. A reference means the last formula of that number before it, unless the text names another part or section. In the second part, numbers above (50) before §~20 belong to formulas of the first part. In §~22 and §~23 the numbers (56) and (59), and in §~24 the number (68), stand twice.\par\smallskip
\noindent A reference such as §~5 means the section of the same part. On p.~37, where the second part begins, §~3 is that of the first part.\par
\Subhead{General signs}
\Sym{7}{\(0,\ 1 \dcdot r-1\)}{Two points in the middle of the line, like three, stand for terms left out: \(0, 1, 2, \dots, r-1\).}
\Sym{3}{\(G(u_1 \dcdot n_1 + \nu_1 \dcdot)\)}{Of the arguments often only the first is written. The others are formed in the same way.}
\Sym{24}{\(\kappa \lessgtr \lambda\)}{\(\kappa\) is less or greater than \(\lambda\), that is, different from it: \(\kappa \neq \lambda\).}
\Sym{38}{\(\underset{\alpha,\beta,\gamma,\delta}{S}\{\ \}\)}{The sum of the different values that the expression in braces takes when the indices under the sign are interchanged. On p.~38 these are four values: each of the four indices takes the place of~\(\alpha\) once.}
\Sym{61}{\(\overline H,\ \overline{\overline H},\ \overline M\)}{A bar tells one quantity from another. It does not mean the conjugate.}
\Sym{47}{\(F',\ G',\ H',\ R'\)}{From §~5 of the second part on, a prime at one of these letters says that the function is formed with \(x', y', z'\) in place of \(x, y, z\). It does not mean a derivative. In \(u, u', u''\) the primes tell the three variables apart.}
\Subhead{Theta functions and their periods}
\Sym{1}{\(\rho\)}{The number of the variables \(u_1, \dots, u_\rho\), now called the genus and usually written~\(g\). From §~5 of the first part on, \(\rho = 3\) and the variables are \(u, u', u''\).}
\Sym{2}{\(\Theta(u_1 \cdots u_\rho;\, \mu, \nu)\)}{The theta function with the parameters \(\mu_1, \nu_1, \dots, \mu_\rho, \nu_\rho\), the elements of its characteristic. Its exponent contains the general quadratic form \(G\) in the variables and the integers of summation.}
\Sym{3}{\(2\omega_{\alpha\beta},\ 2\omega'_{\alpha\beta},\ 2\eta_{\alpha\beta},\ 2\eta'_{\alpha\beta}\)}{The periods of the first and of the second kind, in the notation of Weierstrass. The relations (6) hold among them (p.~4).}
\Sym{5}{\(2\widetilde\omega_\alpha,\ 2\widetilde\eta_\alpha\)}{A system of periods, formed with arbitrary integers \(p\) and \(q\).}
\Sym{3}{\(\eta(u_1 \cdots u_\rho;\, \mu', \nu')\)}{The function, linear in the~\(u\), in the exponent on the left side of (3'). It enters when \(2\overline\omega'_\alpha\) is added to the arguments. With integers \(p, q\) in place of \(\mu', \nu'\) it belongs to a system of periods.}
\Sym{6}{\(\Theta\)-function of the \(r\)th order}{A function that behaves like a product of \(r\) theta functions when periods are added to the arguments, by equation (9). On p.~9 and in later places it is also said to be of the \(r\)th degree.}
\Sym{8}{\(\Theta^r\)}{Not a power: the theta function in which \(\omega_{\alpha\beta}\) is replaced by \(\frac{\omega_{\alpha\beta}}{r}\) and \(\eta'_{\alpha\beta}\) by \(r\eta'_{\alpha\beta}\).}
\Subhead{Indices}
\Sym{12}{\(\delta^a_\alpha,\ \epsilon^a_\alpha\)}{The numbers 0 or 1 that form the characteristic \(\left(\tfrac12\delta^a, \tfrac12\epsilon^a\right)\) with the index~\(a\). An index is the short name of such a characteristic. The index 0 has all these numbers equal to zero. An index is even or odd when its theta function is even or odd.}
\Sym{12}{\(m = ab \cdots e\)}{Not a product of numbers: the composition of indices, the addition of the characteristics modulo~2. The order does not matter, two equal indices cancel each other, and 0 changes nothing.}
\Sym{19}{\(\kappa, \lambda, \mu, \nu, \alpha, \beta, \gamma, \delta\)}{For \(\rho = 3\), Greek letters are the primitive indices \(1, 2, \dots, 7\), different from each other in one formula. The 28 indices \(\kappa\) and \(\kappa\lambda\) are odd, the 36 indices \(0\) and \(\kappa\lambda\mu\) are even. If \(\alpha, \beta, \gamma, \delta\) are the four other primitive indices, then \(\kappa\lambda\mu = \alpha\beta\gamma\delta\).}
\Sym{12}{\(\omega^a_\alpha,\ \eta^a_\alpha\)}{The system of half-periods that belongs to the index~\(a\).}
\Sym{23}{\(a \mid b\)}{The number \(\sum \epsilon^a_\alpha\delta^b_\alpha\), taken modulo 2. It is additive in both indices, and \(a \mid a\) is 0 for an even and 1 for an odd index. It has nothing to do with divisibility.}
\Sym{24}{\((-1)^{\lambda \mid \kappa}\)}{Schottky's alternating sign for two primitive indices: \((-1)^{\kappa \mid \lambda} = -(-1)^{\lambda \mid \kappa}\) for different indices, and \((-1)^{\kappa \mid \kappa} = -1\). With compound indices, as in \((-1)^{\beta\gamma \mid \alpha}\), it is a product of such signs. It turns alternating expressions into symmetric ones.}
\Sym{23}{\((-1)^{(k\alpha,\, l\alpha,\, m\alpha)}\)}{The sign in the addition theorem. The rule for finding it is formula (40).}
\Sym{21}{\(\sigma^k\)}{With an upper index, in §~5 of the first part only: the sum of the \(\epsilon\) of the primitive indices that make up \(k\), an even number of them. It is not one of the functions \(\sigma_m\).}
\Subhead{Constants}
\Sym{23}{\(\Theta_a,\ \Theta(u, u', u'')_a\)}{The theta function with the index~\(a\), multiplied by the power \(i^{-(a)}\), where \((a) = \sum \delta^a\sigma^a\) (p.~22).}
\Sym{24}{\(c_a\)}{The value of the even function \(\Theta_a\) for \(u = u' = u'' = 0\), now called a theta constant.}
\Sym{24}{\(e_{\kappa\lambda\mu}\)}{The quotient \(\frac{c_{\kappa\lambda\mu}}{c_0}\). These quotients are called the moduli.}
\Sym{24}{\(u_a = A_a u + B_a u' + C_a u''\)}{The initial term of the odd function \(\Theta_a\), that is, the terms of the first dimension in its expansion.}
\Sym{26}{\(F_{\kappa\lambda\mu},\ F_{\kappa\lambda},\ F_\kappa,\ F\)}{In the first part: \(F_{\kappa\lambda\mu}\) is the determinant of the coefficients of \(u_\kappa, u_\lambda, u_\mu\) with a sign that makes it symmetric. The others are products of such determinants, of which those with the indices \(\kappa, \lambda\), or with \(\kappa\), or all are taken (p.~27). The products \(e_{\kappa\lambda}, e_\kappa, e\) are formed in the same way.}
\Sym{27}{\(r\)}{In §~6 of the first part and the formulas that follow from it, a constant that does not depend on the indices, defined by (51). Elsewhere \(r\) is the order of a function or the number of factors.}
\Sym{30}{\(a_\kappa, b_\kappa, c_\kappa;\ l_\kappa;\ v_\kappa\)}{\(u_\kappa = l_\kappa v_\kappa\) with \(v_\kappa = a_\kappa u + b_\kappa u' + c_\kappa u''\). The three numbers \(a_\kappa, b_\kappa, c_\kappa\) are later the coordinates of the point~\(\kappa\) of the plane. In the same way \(u_{\kappa\lambda} = l_{\kappa\lambda} v_{\kappa\lambda}\) (p.~34).}
\Sym{30}{\(f_{\kappa\lambda\mu},\ f_{\kappa\lambda},\ f_\kappa,\ f;\ g_\rho\)}{The expressions \(F_{\kappa\lambda\mu}, F_{\kappa\lambda}, F_\kappa, F\) and \(G_\rho\), formed with \(a_\kappa, b_\kappa, c_\kappa\) in place of \(A_\kappa, B_\kappa, C_\kappa\). Here \(\rho\) is an index. The products \(l_1 l_2 \cdots l_7\) and \(g_1 g_2 \cdots g_7\) are called \(l\) and~\(g\). See also p.~36.}
\Subhead{Second part: the odd functions and the two curves}
\Sym{36}{\(\sigma_m\)}{The function \(\Theta_m\) divided by a constant, by \(c_m\) for an even and by \(l_m\) for an odd index. Its expansion begins with 1 or with \(v_m\).}
\Sym{45}{\(\widetilde\omega,\ \phi_{\kappa\lambda},\ \chi_{\kappa\lambda},\ \psi_m\)}{Products of odd \(\sigma\)-functions, defined by (6). Here \(\widetilde\omega\) without an index is the product \(\sigma_1\sigma_2\cdots\sigma_7\) and not a period.}
\Sym{44}{\(L_{11}, L_{12}, \dots, L_{33}\)}{The six coefficients of the quadratic form by which all products \(\phi_{\kappa\lambda}\) are expressed. From §~5 on, the determinant of the form is zero.}
\Sym{47}{\(F_{\kappa\lambda} = F(x, y, z)_{\kappa\lambda}\)}{From §~5 of the second part on: the linear function that vanishes on the straight line through the points \(\kappa\) and~\(\lambda\), a determinant with a sign.}
\Sym{49}{\(G_{\lambda\mu}\)}{The function of the second order that vanishes on the conic through the five points other than \(\lambda\) and~\(\mu\).}
\Sym{53}{\(H_\kappa,\ H_{\kappa\lambda}\)}{Functions of the third order that vanish at all seven points. \(H_\kappa\) vanishes at the point \(\kappa\) to the second order, and \(H_{\kappa\lambda} = F_{\kappa\lambda} G_{\kappa\lambda}\) (p.~54).}
\Sym{55}{\(L(x, y, z) = 0\)}{The curve of the sixth order with the double points \(1, 2, \dots, 7\).}
\Sym{57}{\(R\)}{The quantity defined by \(H_\kappa H_\lambda G_{\kappa\lambda} = R F_{\kappa\lambda}\). Its cube is \(H_1 H_2 \cdots H_7\).}
\Sym{57}{rank}{The genus of an algebraic curve. Schottky uses the word \emph{Rang} of Weierstrass and names the genus in brackets.}
\Sym{58}{the pair of points \(\kappa\lambda\)}{The two points of the curve \(L = 0\), apart from the double points, at which \(F_{\kappa\lambda}\) and \(G_{\kappa\lambda}\) vanish together. The double point \(\kappa\), counted twice, is the pair of points~\(\kappa\).}
\Sym{61}{\(H,\ \overline H,\ \overline{\overline H}\)}{Three functions of the third order such that \(H_m = a_m H + b_m\overline H + c_m\overline{\overline H}\) for all 28 odd indices~\(m\).}
\Sym{62}{\(M(H, \overline H, \overline{\overline H}) = 0\)}{The curve of the fourth order, with \(H, \overline H, \overline{\overline H}\) as homogeneous coordinates. The lines \(H_m = 0\) are its 28 double tangents.}
\Sym{66}{\(\Delta\)}{The differential \(x\,dH + y\,d\overline H + z\,d\overline{\overline H}\). From p.~97 on, \(\Delta'\) is the same with \(x', y', z'\).}
\Subhead{Second part: even functions, integrals, Abelian functions}
\Sym{71}{\(\omega_{\kappa\lambda\mu}\)}{The quotient \(\frac{\sigma_\kappa\sigma_\lambda\sigma_\mu\sigma_{\kappa\lambda\mu}}{\sigma_0}\), which is not a period.}
\Sym{76}{\(M_{\beta,\alpha\kappa},\ \overline M_{\beta,\alpha\kappa}\)}{Linear functions of \(x, y, z\) that vanish at the point~\(\beta\). They differ by a constant factor (p.~77).}
\Sym{77}{\(F_\kappa\)}{From §~13 of the second part on: the determinant of \((x, y, z)\), \((x', y', z')\) and \((a_\kappa, b_\kappa, c_\kappa)\).}
\Sym{79}{\(\Omega_\kappa,\ \Omega_{\kappa,\alpha\beta}\)}{Functions of the third and of the fourth order in \(x, y, z\) and also in \(x', y', z'\), symmetric in the two systems. Their quotient is \(\omega_{\alpha\beta\kappa}\) (p.~81).}
\Sym{80}{\(J\)}{The quotient \(\frac{H_\kappa H'_\kappa \Omega_\kappa}{F_\kappa}\), which is the same for every~\(\kappa\).}
\Sym{84}{\(\eta_m\)}{An irrational factor \(\frac{\sqrt{H_a}}{\sqrt{H_b}}\) with \(ab = m\). A function \emph{affected with} the factor \(\eta_m\) is the product of \(\eta_m\) and a rational function.}
\Sym{100}{\(U,\ U',\ U''\)}{The three normal integrals of the first kind, with a fixed lower limit. The limits \(x, y, z\) and \(x', y', z'\) at an integral sign stand for points of the curve.}
\Sym{113}{Abelian function}{A periodic function formed as a product of quotients \(\frac{\sigma(u + v_\alpha \cdots)_{k_\alpha}}{\sigma(u + w_\alpha \cdots)_{l_\alpha}}\), or formed rationally from such products.}
\Sym{115}{\(\mathsf H\)}{Upright: the linear function \(AH + B\overline H + C\overline{\overline H}\) whose four zeros are the lower limits of the integrals.}
\Sym{118}{root function of the \(r\)th order with index \(m\)}{A product of \(r\) roots \(\sqrt{H_a}\sqrt{H_b} \cdots \sqrt{H_e}\) with \(ab \cdots e = m\), or a linear aggregate of such products. The word is Weber's.}
\Sym{121}{\(D_m\)}{The determinant of four root functions of the third order with index~\(m\), taken at four points of the curve.}
\Sym{133}{\(P_\kappa,\ Q_{\kappa\lambda},\ R_{\kappa\lambda\mu},\ S_0\)}{Determinants, or sums of determinants, in the coordinates of points of the plane. They represent the functions \(\sigma_\kappa\), \(\sigma_{\kappa\lambda}\) (p.~139), \(\sigma_{\kappa\lambda\mu}\) (p.~144) and \(\sigma_0\) (p.~145).}
\Subhead{Supplement}
\Sym{148}{\(w_0\)}{The initial term of the even function \(\Theta_0\), here of the second dimension, because \(c_0 = 0\). The equation \(w_0 = 0\) is that of a conic.}
\Sym{148}{\((0),\ (1),\ (2) \cdots (7)\)}{Eight points of the conic, not numbers of formulas.}
\Sym{149}{\(a_1, a_2 \cdots a_7\)}{In the supplement: the values of the parameter \(p\) of the conic at the points \((1), (2), \dots, (7)\). The numbers \(a_{\kappa\lambda} = (-1)^{\kappa \mid \lambda}(a_\kappa - a_\lambda)\) are defined on p.~150.}
\Sym{153}{\(p_\kappa,\ p_{\kappa\lambda},\ p_{\kappa\lambda\mu}\)}{The functions \(\sigma_\kappa\), \(\sigma_{\kappa\lambda}\), \(\sigma_{\kappa\lambda\mu}\) divided by \(\sigma_0\).}
\Sym{156}{\(\phi(x),\ \phi(x, y),\ \psi(x)\)}{Integral functions with Abelian functions as coefficients. The zeros of \(\phi(x)\) are \(x_1, x_2, x_3\) (p.~158).}
\Sym{159}{\(R(x)\)}{The product \((a_1 - x)(a_2 - x)\cdots(a_7 - x)\). The hyperelliptic curve is \(y^2 = R(x)\) (p.~160).}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-14}{14}, \Go{g-15}{15}, \Go{g-28}{28}, \Go{g-31}{31}, \Go{g-55}{55}, \Go{g-72}{72}}
\GRef{2}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, including the Theory of the Theta Functions}. Cambridge: University Press, 1897; and \emph{An Introduction to the Theory of Multiply Periodic Functions}. Cambridge: University Press, 1907.}{\Go{g-2}{2}, \Go{g-3}{3}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-62}{62}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-70}{70}, \Go{g-71}{71}}
\GRef{3}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.}{\Go{g-1}{1}, \Go{g-7}{7}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-38}{38}, \Go{g-60}{60}, \Go{g-63}{63}, \Go{g-66}{66}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-17}{17}, \Go{g-19}{19}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-32}{32}, \Go{g-35}{35}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-72}{72}}
\GRef{5}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-23}{23}}
\GRef{6}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-3}{3}, \Go{g-6}{6}, \Go{g-27}{27}, \Go{g-38}{38}, \Go{g-45}{45}, \Go{g-52}{52}, \Go{g-61}{61}, \Go{g-63}{63}}
\GRef{7}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.}{\Go{g-44}{44}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-16}{16}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-29}{29}, \Go{g-31}{31}, \Go{g-34}{34}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-51}{51}, \Go{g-54}{54}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-69}{69}}
\GRef{9}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.}{\Go{g-52}{52}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading. Twenty-four of these places are in the author's own list on p.~162, in \Go{de-5}{German} and \Go{en-5}{English}.\par\smallskip\noindent Where the print has a wrong number in a reference to a formula, the link leads to the formula that is meant.\par\medskip
\MisHead
\Mis{1}{3}{$\left[ 2\overline{\eta}_{\alpha}' (u_{\alpha} + \overline{\omega}_{\alpha}') - \pi i \mu_{\alpha}' \;\; {}_{\alpha} \right.$}{$\left[ 2\overline{\eta}_{\alpha}' (u_{\alpha} + \overline{\omega}_{\alpha}') - \pi i \mu_{\alpha}' \nu_{\alpha}' \right]$}{}
\Mis{2}{4}{$2\omega_1'$}{$2\overline{\omega}_1'$}{}
\Mis{3}{5}{$2q_\beta\omega_{\alpha\beta}$}{$2q_\beta\omega_{\alpha\beta}'$}{}
\Mis{4}{5}{$2q_\alpha\eta_{\alpha\beta}'$}{$2q_\beta\eta_{\alpha\beta}'$}{}
\Mis{5}{6}{$p_\alpha\nu$}{$p_\alpha\nu_\alpha$}{}
\Mis{6}{7}{$q_{\alpha}\mu$}{$q_{\alpha}\mu_{\alpha}$}{}
\Mis{7}{8}{$q_\beta\omega_{\alpha\beta}'$}{$2q_\beta\omega_{\alpha\beta}'$}{}
\Mis{8}{8}{Formel~(15)}{Formel~(16)}{(16) is the equation for $S$}
\Mis{9}{8}{Gleichung~(15)}{Gleichung~(16)}{(16) is the equation for $S$}
\Mis{10}{10}{$\Theta \left( u_1 \dcdot u_{\rho};\, \mu, \frac{\nu + n'}{r} \right)$}{$\Theta^r \left( u_1 \dcdot u_{\rho};\, \mu, \frac{\nu + n'}{r} \right)$}{}
\Mis{11}{10}{$n_{\alpha}' + \nu'_{\alpha}$}{$n_{\alpha}' + \nu_{\alpha}$}{}
\Mis{12}{10}{$\Theta \left( u_1 \dcdot u_{\rho}; \mu, \frac{\nu + n'}{r} \right)$}{$\Theta^r \left( u_1 \dcdot u_{\rho}; \mu, \frac{\nu + n'}{r} \right)$}{}
\Mis{13}{12}{$\delta_\alpha^a\omega_{\alpha\beta}+ \epsilon_\alpha^a\omega'_{\alpha\beta}$}{$\delta_\beta^a\omega_{\alpha\beta}+ \epsilon_\beta^a\omega'_{\alpha\beta}$}{}
\Mis{14}{12}{$\delta_\alpha^a\eta_{\alpha\beta} =\epsilon_\alpha^a\eta'_{\alpha\beta}$}{$\delta_\beta^a\eta_{\alpha\beta} +\epsilon_\beta^a\eta'_{\alpha\beta}$}{}
\Mis{15}{13}{$\eta(u_1 \dcdot u_\rho)b$}{$\eta(u_1 \dcdot u_\rho)_b$}{}
\Mis{16}{13}{$u\dcdot$}{$u_1\dcdot$}{}
\Mis{17}{14}{$c_{\frac{\rho+5}{4}}$}{$c_{\frac{\rho+5}{2}}$}{}
\Mis{18}{14}{$\alpha_{\frac{\rho+2}{2}}$}{$\alpha_{\frac{\rho+3}{2}}$}{in the author's list of errata}
\Mis{19}{15}{(24)}{(25)}{(25) defines the indices; (24) defines $b\,;a$}
\Mis{20}{17}{$\epsilon^n_{\alpha} + \epsilon^m_{\alpha}$}{$\epsilon^l_{\alpha} + \epsilon^m_{\alpha}$}{}
\Mis{21}{17}{$\epsilon^l_{\alpha}\delta^l$}{$\epsilon^l_{\alpha}\delta^l_{\alpha}$}{}
\Mis{22}{18}{$\left( \kappa \lambda \right)$}{$\left[ \kappa \lambda \right]$}{}
\Mis{23}{19}{$\epsilon^{lm}$}{$\tfrac{1}{2}\epsilon^{lm}$}{}
\Mis{24}{19}{$\tfrac{1}{2}{}^{k\alpha}$}{$\tfrac{1}{2}\epsilon^{k\alpha}$}{}
\Mis{25}{19}{$\eta (u_1 \dcdot) l\beta$}{$\eta (u_1 \dcdot)_{l\beta}$}{}
\Mis{26}{21}{$\sigma^{\kappa_1}+\sigma^{\kappa_2}$}{$\epsilon^{\kappa_1}+\epsilon^{\kappa_2}$}{in the author's list of errata}
\Mis{27}{22}{$\sigma^p + 2\epsilon^{rptu}$}{$\sigma^l + 2\epsilon^{rptu}$}{}
\Mis{28}{23}{$(-1)^{(k\alpha,\, la,\, m\alpha)}$}{$(-1)^{(k\alpha,\, l\alpha,\, m\alpha)}$}{}
\Mis{29}{23}{$(-1)^{(k\alpha,la,ma)}$}{$(-1)^{(k\alpha,l\alpha,m\alpha)}$}{}
\Mis{30}{23}{$(-1)^{(k\alpha,l\alpha,ma)}$}{$(-1)^{(k\alpha,l\alpha,m\alpha)}$}{}
\Mis{31}{23}{$(-1)^{(k\alpha, la, ma)}$}{$(-1)^{(k\alpha, l\alpha, m\alpha)}$}{}
\Mis{32}{25}{$\Theta _{\lambda\mu\alpha}\, \Theta$}{$\Theta _{\lambda\mu\alpha}\, \Theta _{\alpha}$}{in the author's list of errata}
\Mis{33}{29}{Ausdruck~(60)}{Ausdruck~(59)}{in the author's list of errata}
\Mis{34}{31}{$r^4 l^6$}{$r^{14} l^6$}{by (69); needed for (72)}
\Mis{35}{31}{Daraus folg:}{Daraus folgt:}{}
\Mis{36}{32}{$\Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}]$}{$\Theta _{\kappa\lambda\alpha}\, \Theta _{\alpha}] = 0$}{}
\Mis{37}{35}{$-1)^{(k\alpha,l\alpha,m\alpha)}$}{$(-1)^{(k\alpha,l\alpha,m\alpha)}$}{}
\Mis{38}{38}{$-1)^{\alpha\kappa\lambda\mu \mid \alpha}$}{$(-1)^{\alpha\kappa\lambda\mu \mid \alpha}$}{}
\Mis{39}{45}{Gleichungen~(3)}{Gleichungen~(4)}{(4) contains the relations (A), (B), (C)}
\Mis{40}{45}{Systems~(3)}{Systems~(4)}{(4) contains the relations (A), (B), (C)}
\Mis{41}{47}{$F'_{\beta\gamma}F_{\alpha}'{}^{\delta}$}{$F'_{\beta\gamma}F'_{\alpha\delta}$}{}
\Mis{42}{47}{$b_{\delta},\, c$}{$b_{\delta},\, c_{\delta}$}{}
\Mis{43}{48}{$f_{\delta\beta\gamma} f_{\delta\gamma}$}{$f_{\delta\beta\gamma} f_{\delta\gamma\alpha}$}{in the author's list of errata}
\Mis{44}{48}{$(-1)^{\gamma\beta \mid \alpha}$}{$(-1)^{\gamma\alpha \mid \beta}$}{only so does the sign on the right side come out}
\Mis{45}{48}{$\epsilon_3 p_2$}{$\epsilon_3 p_3$}{}
\Mis{46}{48}{aus (6)}{aus (b)}{in the author's list of errata}
\Mis{47}{49}{aus (4)}{aus (11)}{in the author's list of errata}
\Mis{48}{49}{aus (2)}{aus (3)}{(3) contains the definition of $g_\rho$}
\Mis{49}{49}{$f_{\kappa\gamma\alpha}f_{\kappa\beta\gamma}$}{$f_{\kappa\gamma\alpha}f_{\kappa\beta\delta}$}{}
\Mis{50}{51}{$\left\{ (-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda} \right\}$}{$\left\{ (-1)^{\beta\gamma \mid \alpha} g_{\alpha} f_{\alpha\mu\nu} F_{\alpha\kappa} G_{\alpha\lambda} \right\} = 0$}{in the author's list of errata}
\Mis{51}{51}{Formel~(e)}{Formel~(c)}{(e) is the relation between three functions $G$}
\Mis{52}{52}{$f^2_{\gamma\kappa\lambda}f^2_{\beta\kappa\lambda}$}{$f^2_{\alpha\kappa\lambda}f^2_{\beta\kappa\lambda}$}{}
\Mis{53}{53}{$\epsilon_{\beta}m_{\beta}M_{\alpha}$}{$\epsilon_{\beta}m_{\beta}M_{\beta}$}{}
\Mis{54}{56}{$QLH$}{$QLH_{\beta}$}{in the author's list of errata}
\Mis{55}{56}{$H'_{\alpha},\, H'$}{$H'_{\alpha},\, H'_{\beta}$}{in the author's list of errata}
\Mis{56}{61}{$b_\kappa,\, c$}{$b_\kappa,\, c_\kappa$}{in the author's list of errata}
\Mis{57}{63}{$\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\gamma\kappa}}}$}{$\sqrt{\smash[b]{H_{\gamma}}} \sqrt{\smash[b]{H_{\gamma\kappa}}}, \quad \sqrt{\smash[b]{H_{\delta}}} \sqrt{\smash[b]{H_{\delta\kappa}}}$}{six quantities are announced}
\Mis{58}{63}{$\sqrt{\smash[b]{H_{\gamma\kappa}}}\sqrt{\smash[b]{H_{\gamma\lambda}}}$}{$\sqrt{\smash[b]{H_{\gamma\kappa}}}\sqrt{\smash[b]{H_{\gamma\lambda}}}, \quad \sqrt{\smash[b]{H_{\delta\kappa}}}\sqrt{\smash[b]{H_{\delta\lambda}}}$}{six products are meant}
\Mis{59}{66}{$\left\{ (-1)^{\lambda\mu \mid \kappa} \frac{\sqrt{R} F_{\lambda\mu}\, dH_{\kappa}} {\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}} \right.$}{$\left\{ (-1)^{\lambda\mu \mid \kappa} \frac{\sqrt{R} F_{\lambda\mu}\, dH_{\kappa}} {\sqrt{\smash[b]{H_{\kappa}}} \sqrt{\smash[b]{H_{\lambda}}} \sqrt{\smash[b]{H_{\mu}}}} \right\}$}{}
\Mis{60}{67}{$d H^{\beta}$}{$d H_{\beta}$}{}
\Mis{61}{68}{Qnotienten}{Quotienten}{}
\Mis{62}{69}{$c_{\alpha\kappa\mu}c_{\kappa\nu}$}{$c_{\alpha\kappa\mu}c_{\alpha\kappa\nu}$}{in the author's list of errata}
\Mis{63}{71}{$\omega_{\beta\gamma}$}{$\omega_{\beta\gamma\kappa}$}{}
\Mis{64}{72}{gegegeben}{gegeben}{}
\Mis{65}{72}{$F_{\alpha\mu}F'_{\alpha\nu}$}{$F'_{\alpha\mu}F'_{\alpha\nu}$}{in the author's list of errata}
\Mis{66}{75}{$g_{\gamma}f_{\gamma\kappa}$}{$g_{\gamma}f_{\gamma\alpha\kappa}$}{in the author's list of errata}
\Mis{67}{76}{$\omega_{\beta\alpha}$}{$\omega_{\beta\alpha\kappa}$}{in the author's list of errata}
\Mis{68}{77}{Ausdrck}{Ausdruck}{}
\Mis{69}{77}{$g f_{\beta\alpha\kappa}$}{$g_{\beta}f_{\beta\alpha\kappa}$}{in the author's list of errata}
\Mis{70}{80}{für die Zähler}{für den Zähler}{}
\Mis{71}{83}{$H_{\kappa}\Omega_{\kappa}$}{$H_{\kappa}H'_{\kappa}\Omega_{\kappa}$}{in the author's list of errata}
\Mis{72}{88}{$(-1)^{\beta\gamma \mid \alpha}$}{$(-1)^{\beta\gamma \mid \alpha\delta}$}{}
\Mis{73}{89}{$f_{\delta\gamma\mu} H'$}{$f_{\delta\gamma\mu} H'_{\kappa}$}{}
\Mis{74}{90}{$g_{\alpha} g$}{$g_{\alpha} g_{\delta}$}{}
\Mis{75}{92}{$h_{\alpha\beta}H_{\alpha}H$}{$h_{\alpha\beta}H_{\alpha}H_{\beta}$}{}
\Mis{76}{92}{$G'_{\gamma\kappa} G_{\delta\kappa}$}{$G'_{\gamma\kappa} G'_{\delta\kappa}$}{}
\Mis{77}{92}{Formel~(9)}{Formel~(g)}{the identities of §~5 are lettered (a) to (g)}
\Mis{78}{92}{$g_{\alpha} g_{\beta} g_{\gamma}$}{$g_{\alpha} g_{\beta} g_{\lambda}$}{by formula (g)}
\Mis{79}{93}{$a_{\alpha},\, b$}{$a_{\alpha},\, b_{\alpha}$}{}
\Mis{80}{96}{$\tfrac{1}{2}\psi_{\alpha\kappa}$}{$\tfrac{1}{2}\phi_{\alpha\kappa}$}{(48) has $\phi$}
\Mis{81}{97}{$\sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H_{\delta\mu}}}$}{$\sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H'_{\delta\mu}}}$}{}
\Mis{82}{97}{$\sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H_{\delta\mu}}}$}{$\sqrt{\smash[b]{H'_{\delta\lambda}}} \sqrt{\smash[b]{H'_{\delta\mu}}}$}{}
\Mis{83}{98}{$\vartheta',\, \vartheta'$}{$\vartheta',\, \vartheta''$}{}
\Mis{84}{99}{$G'_{\kappa\lambda} = F'_{\kappa\lambda}$}{$G'_{\kappa\lambda} = R' F'_{\kappa\lambda}$}{the factor $R'$ is missing}
\Mis{85}{101}{Formel~(29)}{Formel~(27)}{(27) defines $\Delta$}
\Mis{86}{104}{periodischen}{periodische}{}
\Mis{87}{106}{der im §~3 festgesetzten}{der im §~5 festgesetzten}{§~5 restricts the variables; so on p.~94}
\Mis{88}{107}{$H_{k1}$}{$H_{\kappa1}$}{}
\Mis{89}{109}{$ml=hm$}{$ml=km$}{in the author's list of errata}
\Mis{90}{111}{$\left\{\frac{\sigma(U+v_\alpha\cdots)_{k\alpha}}{ \sigma(U+w_\alpha\cdots)_{l\alpha}}\right.$}{$\left\{\frac{\sigma(U+v_\alpha\cdots)_{k\alpha}}{ \sigma(U+w_\alpha\cdots)_{l\alpha}}\right\}$}{}
\Mis{91}{112}{$w_{a}'$}{$w_{\alpha}'$}{}
\Mis{92}{112}{$\sum_{a=0}^{r-1}$}{$\sum_{\alpha=0}^{r-1}$}{}
\Mis{93}{113}{Contanten}{Constanten}{}
\Mis{94}{114}{sämmmtlicher}{sämmtlicher}{}
\Mis{95}{115}{$A H + B H'+ C H''$}{$A H + B \overline{H} + C \overline{\overline{H}}$}{compare pp.~114 and 117}
\Mis{96}{116}{$x_h,\, y_h,\, y_h$}{$x_h,\, y_h,\, z_h$}{}
\Mis{97}{122}{$\sqrt{\smash[b]{H_0^{(k)}}}$}{$\sqrt{\smash[b]{H_n^{(k)}}}$}{in the author's list of errata}
\Mis{98}{122}{$Q_0 D_m$}{$\overline{Q}_0 D_m$}{}
\Mis{99}{125}{$\Phi$}{$\Phi^0$}{in the author's list of errata}
\Mis{100}{126}{$\sigma(u \cdots)$}{$\sigma(u \cdots)_0$}{}
\Mis{101}{126}{$\Phi_0$}{$\Phi^0$}{in the author's list of errata}
\Mis{102}{126}{$v-w_{\alpha}$}{$v_{\alpha}-w_{\alpha}$}{}
\Mis{103}{128}{${b'_h},\, {c'}$}{${b'_h},\, {c'_h}$}{}
\Mis{104}{128}{diejenige}{diejenigen}{}
\Mis{105}{129}{st}{ist}{}
\Mis{106}{131}{$\frac{\sigma'_m}{\sigma'_n}$}{$\frac{\sigma_{m'}}{\sigma_{n'}}$}{the indices $m'$, $n'$ are meant}
\Mis{107}{131}{welchen}{welchem}{}
\Mis{108}{132}{$x_0^2 \, y, \quad x_0^2 \, z$}{$x_0^2 \, y_0, \quad x_0^2 \, z_0$}{}
\Mis{109}{133}{$-\epsilon'D$}{$-\epsilon'\overline{D}$}{}
\Mis{110}{134}{$P^{\kappa}_{\kappa} = \epsilon D$}{$P^{\kappa}_{\kappa} = \epsilon\overline{D}$}{compare p.~133}
\Mis{111}{137}{Dartellung}{Darstellung}{}
\Mis{112}{140}{$(x_2,\, y_2,\, z_2)$}{$(x_2,\, y_2,\, z_2), (x_3,\, y_3,\, z_3)$}{the text speaks of four interchanges}
\Mis{113}{141}{dassselbe}{dasselbe}{}
\Mis{114}{144}{$\prod^{3}_{k=6}$}{$\prod^{3}_{k=0}$}{}
\Mis{115}{145}{$\alpha = 0,\, 1,\, \cdots 7$}{$\alpha = 1,\, 2 \cdots 7$}{in the author's list of errata}
\Mis{116}{147}{$k_{\kappa\lambda\mu}$}{$k\kappa\lambda\mu$}{}
\Mis{117}{148}{bezeichen}{bezeichnen}{}
\Mis{118}{151}{$l^2_{\beta}l_{\gamma}$}{$l^2_{\beta}l^2_{\gamma}$}{}
\Mis{119}{152}{$l_{\beta}^2 l^2$}{$l_{\beta}^2 l_{\gamma}^2$}{}
\Mis{120}{152}{$l_0^2 l_{\kappa}^2$}{$l_{\delta}^2 l_{\kappa}^2$}{$l$ is the product of all seven $l_\alpha$}
\Mis{121}{153}{$\frac{l^4_{\kappa}}{l^2_0}$}{$\frac{l^4_{\kappa}}{l^4_0}$}{in the author's list of errata}
\Mis{122}{153}{$\sigma_{\kappa} = v$}{$\sigma_{\kappa} = v_{\kappa}$}{}
\Mis{123}{154}{$c_{\kappa\lambda\mu}^2 l_2^0$}{$c_{\kappa\lambda\mu}^2 l_0^2$}{in the author's list of errata}
\Mis{124}{156}{sich linear}{linear}{“sich” stands twice in the sentence}
\Mis{125}{157}{abhängigen}{unabhängigen}{the six quantities are the same for all $\kappa$, $\lambda$}
\Mis{126}{158}{$\frac{1}{a_{\lambda}-x}$}{$\frac{1}{a_{\lambda}-x_h}$}{}
\Mis{127}{160}{$v'$}{$v''$}{}
\Mis{128}{161}{$\phi' x_h$}{$\phi'(x_h)$}{}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Friedrich Schottky's \emph{Abriss einer Theorie der Abel'schen Functionen von drei Variabeln}, published in Leipzig by B.~G.~Teubner in 1880, with the author's list of errata. The title page names him as \emph{Privatdocent} at the University of Breslau. The book has 162~pages. It has no preface; a short introduction stands at the head of p.~1.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each section in both languages. The letters at the head of a page open the same part in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, sections and pages in the text are links. The author's list of errata, in \Go{de-5}{German} and \Go{en-5}{English}, leads to the pages it corrects.\par

\Subhead{The printed text}
\noindent The German text goes back to the \LaTeX{} transcription that Quikquak, Joshua Hutchinson and the Online Distributed Proofreading Team made for \href{https://www.gutenberg.org/ebooks/33317}{Project Gutenberg} in 2010, from page images of the Cornell University Library. For this edition the whole of it was compared with a \href{https://archive.org/details/abrisseinertheor00schouoft}{scan of the print}, page by page and formula by formula. 41~errors were corrected, and eight changes that the volunteers had made on purpose and noted in their file were taken back. Full stops and commas at the end of displayed formulas were not compared. The 128~misprints of the book that were found are kept and \Go{misprints}{listed}. The volunteers had already corrected 79 of these places, and noted most of them in their file; 24 stand in the author's own list of corrections. The old spelling is kept. The page and line breaks follow the layout of this reader.\par\smallskip
\noindent The English text is an AI translation of the whole book. The formulas were carried over from the German by a program. The English was read whole beside the German.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-6.2 Sol at reasoning effort max translated the book in December 2026 (Batch API). On 22~December 2026 three readers, Anthropic Claude Opus 5.6 at effort high, compared the German with the scan. A fourth, the same model at the same effort, judged their findings on the scan. Three further readers, the same model at the same effort, read the whole English text beside the German. Claude Opus 5.6 at effort max corrected both texts and made the glossary's list of sources. Claude Opus 5.6 at effort high compiled the printed glossary, the notation guide and the reader, and gave the parts and sections the titles in square brackets. On 23~December 2026 GPT-6.2 Sol at reasoning effort max translated the prose in which the author speaks anew (the introduction and the remarks between the calculations, 50 paragraphs), with a description of the author's way of writing, and Claude Opus 5.6 at effort xhigh read the new paragraphs beside the German.\par\smallskip
\noindent Friedrich Schottky died in 1935, and the book appeared in 1880. It is in the public domain in the European Union and in the United States. The transcription of Project Gutenberg is in the public domain as well. The project dedicates its rights in the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}